\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[ngerman,english]{babel}
\usepackage[leqno]{amsmath}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{array}
\usepackage{enumitem}
\usepackage{multicol}
\usepackage{newunicodechar}
\usepackage{needspace}
\usepackage{tikz}
\usepackage{url}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=1,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\newunicodechar{§}{\S{}}
\newunicodechar{“}{``}
\newunicodechar{”}{''}
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Paul Gordan, Lectures on Invariant Theory, edited by Georg Kerschensteiner. Volume I: Determinants (1885). AI-transcribed German text and English AI translation},
pdfsubject={Vorlesungen über Invariantentheorie, Erster Band: Determinanten. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Paul Gordan, edited by Georg Kerschensteiner},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\newcommand{\BookName}{Gordan-Invariantentheorie-I-bi-}

\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\BookName#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\raggedright\hyphenpenalty=10000\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newcommand{\THead}{\noindent{\sffamily\footnotesize\bfseries\color{Ink}\makebox[.099\linewidth][l]{}TITLE\hfill\makebox[.109\linewidth][r]{GERMAN}\makebox[.109\linewidth][r]{ENGLISH}}\par\vskip 6pt\Rule}
\newcommand{\TRow}[5]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=.099\linewidth\raggedright\leavevmode\sffamily\color{Ochre}\bfseries\strut #2\par\vskip 1pt{\normalfont\sffamily\footnotesize\leavevmode\color{Ink}\strut #3\par}}%
\parbox[t]{.678\linewidth}{\raggedright\Go{de-#1}{\strut\foreignlanguage{ngerman}{#4}}\par\vskip 1pt\Go{en-#1}{\itshape\strut#5}}%
\hfill\makebox[.109\linewidth][r]{\sffamily\bfseries\Go{de-#1}{\PageFor{de-#1}}}\makebox[.109\linewidth][r]{\sffamily\bfseries\Go{en-#1}{\PageFor{en-#1}}}}\par\vfil\Rule}
\newcommand{\ARow}[3]{\par\vfil\noindent\hbox to\linewidth{\makebox[.099\linewidth][l]{}\Go{#1}{#2}\hfil{\sffamily\bfseries\Go{#1}{\PageFor{#1}}}}\par\vfil\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{First Part}\qquad\Go{list-2}{Second Part}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newmarks\PlaceMarks
\newmarks\FolioMarks
\newcommand{\OtherName}{English}
\newcommand{\HereName}{German}
\newcommand{\Here}{de}
\newcommand{\Other}{en}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}%
 \edef\TopFolio{\firstmarks\FolioMarks}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Gordan, Invariant Theory I}\quad\HereName\enspace\textcolor{Hairline}{/}\enspace\firstmarks\PlaceMarks%
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad
 \Go{\Other-f-\TopFolio}{\OtherName\enspace\(\rightarrow\)}}\kern4pt\Rule}\endgroup}
\makeatletter
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\vbox{\hbox to\textwidth{\sffamily\footnotesize\Go{cover}{\bfseries Gordan, Invariant Theory I}\quad\textcolor{Ink}{Editorial appendix}\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newcommand{\PlacePrint}[4]{\csgappto{GorSide@#3}{\put(192mm,\dimexpr#4sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2}{#2}}}}}
\AddToHook{shipout/foreground}{\csname GorSide@\number\c@page\endcsname}
\newcommand{\WriteFolio}[1]{\AtKey{\Here-f-#1}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X}
\newcommand{\Folio}[1]{\leavevmode\marks\FolioMarks{#1}\WriteFolio{#1}\ignorespaces}
\newcommand{\FolioM}[1]{\ifmeasuring@\else\marks\FolioMarks{#1}\hbox to 0pt{\WriteFolio{#1}\hss}\fi}
\newcommand{\PendingFolio}{}
\newcommand{\NextFolio}[1]{\gdef\PendingFolio{\Folio{#1}}}
\newcommand{\TakeFolio}{\PendingFolio\gdef\PendingFolio{}}
\makeatother
\newcommand{\Example}[1]{\AtKey{\Here-example-#1}}
\newcounter{GorPart}
\newcommand{\GTheil}[2]{\par\addvspace{30pt plus 4pt}\Needspace{14\baselineskip}\stepcounter{GorPart}%
 {\centering\TakeFolio\Drop{\Here-part-\arabic{GorPart}}{1}{#1 #2}\Go{\Other-part-\arabic{GorPart}}{\large\gesperrt{#1}}\par\nobreak\vskip 6pt{\large\bfseries #2\par}}\nobreak\vskip 8pt\relax}
\newcommand{\GSec}[3][]{\par\addvspace{22pt plus 4pt}\Needspace{7\baselineskip}\marks\PlaceMarks{\S\,#2}%
 {\centering\TakeFolio\Drop{\Here-s-#2}{2}{§ #2. \SecMarkText}\Go{\Other-s-#2}{\S\,#2.}\enspace\textbf{#3}\par\ifstrempty{#1}{}{\nobreak\vskip 2pt #1\par}}\nobreak\vskip 9pt\relax}
\newcommand{\SecMarkText}{}\newcommand{\SecMark}[1]{\gdef\SecMarkText{#1}}
\newcommand{\Art}[3]{\par\Needspace*{3\baselineskip}\marks\PlaceMarks{no.\,#2}\leavevmode\TakeFolio\Drop{\Here-#1}{3}{#3}\Go{\Other-#1}{#2.}\enspace\ignorespaces}
\newcommand{\XR}[1]{\Go{\Here-#1}{#1}}
\newcommand{\FrontTitle}[1]{\thispagestyle{reading}\marks\PlaceMarks{Title page}\Folio{I}\AtKey{\Here-title}\begin{center}#1\end{center}\clearpage}
\newcommand{\FrontDedication}[1]{\marks\PlaceMarks{Dedication}\begin{center}\Folio{III}\AtKey{\Here-dedication}#1\end{center}\vskip 40pt plus 10pt}
\newcommand{\FrontHeading}[3]{\par\addvspace{24pt}\Needspace{8\baselineskip}\marks\PlaceMarks{\csname Name@\Here @#1\endcsname}%
 {\centering\Folio{#2}\Drop{\Here-#1}{1}{\csname Name@\Here @#1\endcsname}\Go{\Other-#1}{\large\gesperrt{#3}}\par\nobreak\vskip 5pt\rule{2.5em}{0.4pt}\par}\nobreak\vskip 8pt\relax}
\makeatletter\expandafter\def\csname Name@de@preface\endcsname{Vorwort}\expandafter\def\csname Name@en@preface\endcsname{Preface}%
\expandafter\def\csname Name@de@contents\endcsname{Inhaltsverzeichniss}\expandafter\def\csname Name@en@contents\endcsname{Contents of the volume}\makeatother
\newcommand{\InhKopf}[2]{\par\noindent{\scriptsize #1\hfill #2}\par}
\newcommand{\InhTheil}[2]{\par\addvspace{12pt}\Needspace{6\baselineskip}{\centering\TakeFolio{\large\gesperrt{#1}}\par\nobreak\vskip 4pt{\bfseries #2\par}}\nobreak\vskip 3pt}
\newcommand{\InhPar}[3][]{\par\addvspace{8pt}\Needspace{3\baselineskip}{\centering\TakeFolio\Go{\Here-s-#2}{\S\,#2.}\ \gesperrt{#3}\par\ifstrempty{#1}{}{\nobreak #1\par}}\nobreak\vskip 2pt}
\newcommand{\Inh}[4]{{\leftskip=4.6em\rightskip=2.6em\parfillskip=-2.6em\parindent=0pt\leavevmode\TakeFolio\llap{\makebox[4.1em][r]{\Go{\Here-#1}{#2.}}\hspace{0.5em}}#3\nobreak\dotfill\nobreak\makebox[2.6em][r]{\Go{\Here-#1}{#4}}\par}}
\newcommand{\InhEnd}{\par\addvspace{16pt}}
\renewcommand{\thefootnote}{\arabic{footnote})}
\setlist[enumerate]{topsep=2pt,itemsep=0pt,parsep=0pt,partopsep=0pt}
\newcommand{\GInd}[2]{\begin{subarray}{l}#1\\#2\end{subarray}}
\newcommand{\gesperrt}[1]{\textls[130]{#1}}
\newcommand{\weq}[2]{\begin{equation}\tag{#1}#2\end{equation}}
\newcommand{\GTag}[2]{\begin{equation}\tag*{#1}#2\end{equation}}
\newcommand{\GNote}[1]{\begingroup\renewcommand{\thefootnote}{*)}\footnote{#1}\addtocounter{footnote}{-1}\endgroup}
\newcommand{\GDots}{\mskip\medmuskip\xleaders\hbox to 0.8em{\hss.\hss}\hskip 3.2em plus 1fill\mskip\medmuskip}
\newcommand{\GDeg}[2]{\overset{#1}{(#2)}}
\AtBeginDocument{\frenchspacing}
\newcommand{\GOrnament}{\par\begin{center}\begin{tikzpicture}\draw[line width=0.4pt](-1.6,0)--(1.6,0);\fill(-0.11,0)--(0,0.075)--(0.11,0)--(0,-0.075)--cycle;\foreach\x in{-0.2,0.2}{\fill(\x-0.08,0)--(\x,0.05)--(\x+0.08,0)--(\x,-0.05)--cycle;}\end{tikzpicture}\end{center}}
\let\Gamma\varGamma \let\Delta\varDelta \let\Theta\varTheta \let\Lambda\varLambda \let\Xi\varXi \let\Pi\varPi
\let\Sigma\varSigma \let\Upsilon\varUpsilon \let\Phi\varPhi \let\Psi\varPsi \let\Omega\varOmega \let\rho\varrho
\DeclareTextSymbol{\textlongs}{TS1}{115}\DeclareTextSymbolDefault{\textlongs}{TS1}
\DeclareUnicodeCharacter{017F}{\textlongs}
\makeatletter\renewenvironment{vmatrix}{\left|\mkern4mu\env@matrix}{\endmatrix\mkern4mu\right|}\makeatother
\makeatletter\def\hdots@for#1#2{\multicolumn{#2}c{\m@th\dotsspace@1.5mu\mkern-#1\dotsspace@
 \xleaders\hbox{$\m@th\mkern#1\dotsspace@.\mkern#1\dotsspace@$}\hskip 2.1em plus 1fill\mkern-#1\dotsspace@}}\makeatother
\allowdisplaybreaks[1]
\AtBeginDocument{\mathchardef\GorMathComma=\mathcode`\,\relax\mathcode`\,="8000\relax}
{\catcode`\,=\active\gdef,{\GorMathComma\penalty\relpenalty}}
\begin{document}
\Drop{cover}{0}{Paul Gordan, Lectures on Invariant Theory I}
\noindent\Series{BILINGUAL READING EDITION}\hfill{\sffamily\small\color{Sea}1885}\par
\vspace*{15mm}
\noindent{\LARGE\color{Ink}Paul Gordan}\par
\vskip 6mm
\noindent{\fontsize{31}{36}\selectfont\color{Ink}Lectures on Invariant Theory\par}
\vskip 5mm
\noindent{\Large\color{Ink}Volume I: Determinants\par}
\vskip 3mm
\noindent{\large\color{Ink}Edited by Georg Kerschensteiner\par}
\vskip 7mm\Rule\vskip 6mm
\noindent{\large The theory of determinants and its use for linear equations, Jacobians, the greatest common factor, resultants and discriminants, with many worked examples.\par}
\vskip 12mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 12pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{21}{25}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 12pt\Rule}
\noindent\Series{READ THE TEXTS}\par\vskip 7pt\Rule
\ReadingChoice{de-title}{AI-transcribed German text}{\foreignlanguage{ngerman}{Vorlesungen über Invariantentheorie, Erster Band: Determinanten}}
\ReadingChoice{en-title}{English translation}{AI translation of the whole volume}
\endgroup
\vskip 11mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt
\large\raggedright
\Go{list-1}{First Part: Theory of determinants}\par\smallskip
\Go{list-2}{Second Part: Applications}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{German–English glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints of the print}\par\smallskip
\Go{edition}{Texts, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The numbers in the margin are the pages of the print of 1885. A page number, an article number or the language name at the head of a page opens the same place in the other language.\par
\end{minipage}
\vskip 6mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents: First Part}
\Banner{CONTENTS\quad / \quad 1}{First Part. Theory of Determinants}
\THead
\TRow{preface}{}{S.~V}{Vorwort}{Preface}
\TRow{contents}{}{S.~VIII}{Inhaltsverzeichniss}{Contents of the volume, with all articles}
\TRow{s-1}{§ 1}{S.~1}{Permutation und Substitution}{Permutation and Substitution}
\TRow{s-2}{§ 2}{S.~15}{Begriff der Determinanten}{Concept of determinants}
\TRow{s-3}{§ 3}{S.~31}{Unterdeterminanten erster Ordnung}{First-order subdeterminants}
\TRow{s-4}{§ 4}{S.~47}{Partialdeterminanten höherer Ordnung}{Partial determinants of higher order}
\TRow{s-5}{§ 5}{S.~59}{Entwicklung der Determinante in eine Summe von Producten correspondirender Determinanten}{Expansion of the determinant into a sum of products of corresponding determinants}
\TRow{s-6}{§ 6}{S.~73}{Multiplication von Determinanten}{Multiplication of determinants}
\TRow{s-7}{§ 7}{S.~88}{Adjungirte Determinanten und correspondirende Matrices}{Adjoint determinants and corresponding matrices}
\ContentsFoot\clearpage
\Drop{list-2}{0}{Contents: Second Part}
\Banner{CONTENTS\quad / \quad 2}{Second Part. Applications of Determinant Theory}
\THead
\TRow{s-8}{§ 8}{S.~101}{Systeme linearer Gleichungen und deren Auflösung}{Systems of linear equations and their solution}
\TRow{s-9}{§ 9}{S.~120}{Functionaldeterminanten}{Jacobians}
\TRow{s-10}{§ 10}{S.~131}{Der grösste gemeinsame Factor}{The greatest common factor}
\TRow{s-11}{§ 11}{S.~145}{Eigenschaften der Resultante $R_{f,\varphi}$}{Properties of the resultant $R_{f,\varphi}$}
\TRow{s-12}{§ 12}{S.~166}{Fundamentalsatz der Algebra}{Fundamental theorem of algebra}
\TRow{s-13}{§ 13}{S.~174}{Zusammenhang der Resultante mit den Wurzeln der Gleichungen}{Connection of the resultant with the roots of equations}
\TRow{s-14}{§ 14}{S.~185}{Die Discriminante}{The discriminant}
\TRow{s-15}{§ 15}{S.~196}{Simultanes System homogener linearer diophantischer Gleichungen}{Simultaneous system of homogeneous linear Diophantine equations}
\ARow{glossary}{German–English glossary}{}
\ARow{symbols}{Notation}{}
\ARow{misprints}{Misprints of the print}{}
\ARow{edition}{Texts, sources and credits}{}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\renewcommand{\Here}{de}\renewcommand{\Other}{en}\renewcommand{\HereName}{German}\renewcommand{\OtherName}{English}
\bookmark[dest=\BookName de-title,level=0]{AI-transcribed German text}
\selectlanguage{ngerman}\setcounter{footnote}{0}\setcounter{GorPart}{0}\FrontTitle{\vspace*{1.5\baselineskip}
{\large D\textsc{r}. PAUL GORDAN'S VORLESUNGEN}\\[1.1em]
{\scriptsize ÜBER}\\[1.1em]
{\LARGE INVARIANTENTHEORIE.}\\[1.5em]
\rule{3em}{0.4pt}\\[1.5em]
{\small HERAUSGEGEBEN}\\[0.9em]
{\scriptsize VON}\\[0.9em]
{\bfseries D{\footnotesize R}. GEORG KERSCHENSTEINER.}\\[1.5em]
\rule{3em}{0.4pt}\\[1.5em]
{\small ERSTER BAND:}\\[0.7em]
\gesperrt{DETERMINANTEN.}
\vfill
\vfill
\gesperrt{LEIPZIG,}\\[0.5em]
{\scriptsize\bfseries\gesperrt{DRUCK UND VERLAG VON B. G. TEUBNER.}}\\[0.5em]
1885.}
\FrontDedication{\vspace*{3\baselineskip}
HERRN\\[1.6em]
{\Large\gesperrt{CHARLES HERMITE}}\\[1.4em]
{\scriptsize WIDMET}\\[1.4em]
ALS ZEICHEN SEINER VEREHRUNG\\[1.6em]
{\scriptsize DIESE VORLESUNG}\\[1.4em]
{\bfseries\gesperrt{PAUL GORDAN.}}}
\FrontHeading{preface}{V}{Vorwort.}
Vor wenigen Jahren wurde die deutsche mathematische Litteratur durch eine Bearbeitung von Faà di Bruno's \glqq Einleitung in die Theorie der \Example{6}binären Formen\grqq{} bereichert, so dass wir nunmehr im Besitze dreier Werke sind — Salmon, Clebsch und Faà di Bruno --, deren Inhalt sich über die moderne Theorie der In- und Covarianten verbreitet. Das vorliegende Werk steht im engen Anschlusse an Clebsch, ja es ist aus jenen Ideen hervorgegangen, die schon damals, als jenes Buch erschien, Gordan in demselben niedergelegt hatte. Was aber zu dieser Zeit als coordinirte Frage auftrat, ist nunmehr zum Hauptziel dieses Werkes geworden; ich meine nämlich die grundlegenden Untersuchungen über die Endlichkeit des \Example{28}Formensystems und die damit eng verknüpften Fragen über die Relationen zwischen den einzelnen Formen. Das ist der fundamentale Standpunkt dieser Vorlesungen geworden, um den sich alle andern invariantentheoretischen Fragen gruppiren und von dem aus sie hier ihre Beleuchtung und Bedeutung erhalten sollen. Derselbe hat sich in jeder Richtung als sehr fruchtbar erwiesen. Durch ihn aber wurden andererseits die Grenzen bestimmt, inwieweit das vorliegende Werk eine Theorie der Invarianten werden, d.\,h. inwieweit die sich nun bereits mannigfach gliedernde Disciplin eine erschöpfende Behandlung erfahren soll.

Es ist hiebei natürlich, dass bei dem unverrückten Festhalten gerade dieses Zieles sich Gordan bei all seinen Untersuchungen der von Aronhold begründeten \Example{65}Symbolik bediente, und diese Vorlesungen sich somit auch der Form nach an das treffliche Werk von Clebsch anschliessen. Seit dem Tode dieses Meisters ist die Invariantentheorie aber völlig selbständig geworden. Während sie sich nach ihrem Entstehen aus der Zahlentheorie zunächst an die analytische Geometrie der Ebene anschloss, ist heute ihre Bedeutung wesentlich gewachsen. Sie ist sich selbst zum Zwecke geworden, und darf somit heute als jene Disciplin angesehen werden, welche die rein formalen Gesetze der
\Folio{VI}Algebra zum Ausdrucke bringt. Dies möge festgehalten werden, wenn im vorliegenden Werke die Gesetze der Invariantentheorie vorzugsweise nur auf Fragen der Lehre von den algebraischen Gleichungen Anwendung finden, insoweit nicht, wie im dritten Bande, die Theorie der \Example{68}ternären Formen hin und wieder zu geometrischen Interpretationen Veranlassung giebt, oder die Theorie der Primformen diese Gesetze mit der Lehre von den Differentialgleichungen in Verbindung setzt. Ihr Zusammenhang mit Problemen der Variationsrechnung und gewissen Aufgaben der Physik konnte natürlich um so weniger berührt werden, als ja auch alle die wesentlichen Dienste, welche sie der Geometrie geleistet hat, in diesen Vorlesungen keine Erörterungen erfahren.

Insoweit aber die Vorlesungen sich in den so markirten Grenzen bewegen, werden sie nicht nur eine Einführung in die Theorie der Invarianten sein, sondern den Leser bis zu dem heutigen Standpunkte geleiten, zu welchem diese Disciplin durch die hervorragenden Arbeiten von \textbf{Hermite} und \textbf{Brioschi, Cayley, Sylvester} und \textbf{Salmon, Aronhold, Clebsch} und \textbf{Gordan} gefördert wurde.

Von jenen Fragen aber, die hier nicht berücksichtigt werden konnten, sind die wichtigeren in Salmon's \glqq Vorlesungen über die Algebra der linearen Transformationen\grqq{} aufgenommen, so dass beide Vorlesungen zusammen ein vollständiges Bild der Entwicklungsstufe liefern, auf welcher sich die Invariantentheorie gegenwärtig befindet.

Der \textit{erste} Theil dieses Werkes, der sich mit der Lehre von den Determinanten beschäftigt, möge als Vorbereitung für die beiden andern Theile angesehen werden. Die symbolischen Methoden legen das Bedürfniss nach einer vorauszuschickenden Theorie der Determinanten unabweisbar nahe, und anderntheils sind es gerade Determinantenbeziehungen, welche zum öftern zu Relationen zwischen Formen Veranlassung geben.

Dieses Ziel des ersten Theiles, mit den Mitteln vertraut zu machen, die in der Theorie der Invarianten vorausgesetzt werden müssen, legte für denselben einige Beschränkung im Stoffe auf; dafür fand aber die Rechnung mit Matrices eine weit eingehendere Behandlung als in andern Determinantenwerken. Der Disposition nach steht dieser erste Theil in innigem Zusammenhange mit dem längst anerkannten gleichbenannten Werke Baltzer's. Das letztere geht jedoch in vielen Untersuchungen weiter, wie es das Ziel des Baltzer'schen Werkes, das sich allgemeinere Aufgaben stellt, erheischt.

Hier werden in dem theoretischen Theile nur die Determinanten im Allgemeinen behandelt und deren Eigenschaften vollzählig entwickelt; specielle Determinanten aber, wie z.\,B. symmetrische und
\Folio{VII}Kettenbruchdeterminanten, finden keine eingehende Besprechung. Ihren Abschluss findet die Theorie in der Betrachtung correspondirender Matrices, die gerade in einigen neuesten invariantentheoretischen Arbeiten eine bemerkenswerthe Rolle spielen.

Auch der Anwendung der Theorie waren natürlich mit Rücksicht auf den Zweck dieses Theiles feste Grenzen gesteckt. Eine eingehende Behandlung erfährt nur die Theorie der linearen Gleichungen, die Eigenschaften der Functionaldeterminanten und der Resultanten wegen ihrer hervorragenden Bedeutung für die Invariantentheorie. Von den ursprünglich geplanten Quellencitaten musste ich im Allgemeinen absehen; es liegt auch nicht mehr das grosse Bedürfniss vor, nachdem für die Determinanten in \textbf{Baltzer}'s und \textbf{Günther}'s diesbezüglichen Werken und für die Invarianten in den Lehrbüchern \textbf{Salmon}'s und der deutschen Bearbeitung \textbf{Faà di Bruno}'s diese Quellen in ausführlicher Weise angegeben sind.

Ich möchte diese einleitenden Bemerkungen damit schliessen, dass ich Herrn Professor Gordan meinen wärmsten Dank ausspreche, mich zur Herausgabe seiner Vorlesungen aufgefordert zu haben. Ich habe mich einer freien selbständigen Bearbeitung derselben mit aller Beschränkung des eigenen Ich's unterzogen und bin zufrieden, wenn es mir gelungen ist, die Ideen, welche seine Vorlesungen beherrschen, zum klaren Ausdruck zu bringen, sei es durch die Anordnungen und die Entwicklungen selbst, oder durch die zahlreichen Beispiele und Anwendungen, die ich nach meinem Bedürfniss in dieselben eingeflochten habe.

\gesperrt{Nürnberg}, im Juli 1885.

\noindent\hspace*{\fill}\textbf{Georg Kerschensteiner.}

\FrontHeading{contents}{VIII}{Inhaltsverzeichniss.}
\InhKopf{Absatz.}{Seite}
\InhTheil{Erster Theil.}{Theorie der Determinanten.}
\InhPar{1}{Permutation und Substitution.}
\Inh{1}{1}{Permutation}{1}
\Inh{2}{2}{Derangement}{1}
\Inh{3}{3}{Abzählung der Derangements durch Theilung}{2}
\Inh{4}{4}{Begriff der Substitution}{3}
\Inh{5}{5}{Arten der Substitutionen}{5}
\Inh{6}{6—9}{Herstellung der verschiedenen Substitutionen durch einander}{7}
\Inh{10}{10—12}{Classification der verschiedenen Substitutionen}{11}
\InhPar{2}{Begriff der Determinanten.}
\Inh{13}{13}{Verwendung der Substitutionen zur Herstellung aller Glieder einer Determinante}{15}
\Inh{14}{14}{Definition der Determinante}{17}
\Inh{15}{15}{Berechnung des Werthes einer Determinante aus ihrer Matrix}{19}
\Inh{16}{16}{Methode zur Aufstellung von Lehrsätzen über Determinanten}{21}
\Inh{17}{17}{Transposition}{21}
\Inh{18}{18}{Bezeichnungen einer Determinante}{23}
\Inh{19}{19—20}{Vertauschung von Colonnen und Zeilen}{24}
\Inh{21}{21—23}{Beispiele zur Vertauschung von Colonnen und Zeilen}{28}
\InhPar{3}{Unterdeterminanten erster Ordnung.}
\Inh{24}{24}{Begriff der Unterdeterminante erster Ordnung $A_{ik}$}{31}
\Inh{25}{25—26}{Berechnung der Unterdeterminante $A_{ik}$}{32}
\Inh{27}{27}{Beispiele}{33}
\Inh{28}{28—29}{Entwicklung der Determinante nach Unterdeterminanten}{34}
\Inh{30}{30}{Beispiele}{35}
\Inh{31}{31—33}{Beziehungen zwischen den Minoren erster Ordnung $A_{ik}$}{36}
\Inh{34}{34}{Anwendungen dieser Beziehungen}{38}
\Inh{35}{35—36}{Addition von Determinanten}{40}
\Inh{37}{37}{Beispiele}{40}
\Inh{38}{38}{Multiplication der Determinante mit einem Factor $\lambda$}{42}
\Inh{39}{39}{Verbindung des Additions- und Multiplicationsgesetzes}{42}
\Inh{40}{40}{Anwendungen der Sätze dieses \S}{43}
\NextFolio{IX}\InhPar{4}{Partialdeterminanten höherer Ordnung.}
\Inh{41}{41}{Begriff der Unterdeterminante zweiter Ordnung}{47}
\Inh{42}{42}{Beziehung des Minors zweiter Ordnung zum Minor erster Ordnung}{48}
\Inh{43}{43}{Beispiel}{49}
\Inh{44}{44—45}{Begriff des Minors $p^{\mathrm{ter}}$ Ordnung}{50}
\Inh{46}{46—48}{Berechnung des Minors $p^{\mathrm{ter}}$ Ordnung}{51}
\Inh{49}{49—51}{Correspondirende Determinante des Minors $p^{\mathrm{ter}}$ Ordnung}{53}
\Inh{52}{52}{Beispiele}{57}
\InhPar[(Satz von Laplace.)]{5}{Entwicklung der Determinante in eine Summe von Producten correspondirender Determinanten.}
\Inh{53}{53}{Entwicklung in eine Summe von Producten aus Minoren $(n-2)^{\mathrm{ter}}$ Ordnung und deren correspondirenden Unterdeterminanten}{59}
\Inh{54}{54}{Entwicklung in eine Summe von Producten aus Minoren $(n-3)^{\mathrm{ter}}$ Ordnung und deren correspondirenden Minoren}{61}
\Inh{55}{55}{Allgemeiner Fall}{61}
\Inh{56}{56—58}{Anwendungen des Laplace'schen Satzes zur Bildung von Relationen zwischen Minoren}{62}
\Inh{59}{59—61}{Berechnung von Determinanten mit Hilfe des Laplace'schen Satzes}{65}
\Inh{62}{62}{Entwicklung der Determinante nach Producten von Elementen zweier sich schneidender Reihen}{67}
\Inh{63}{63—66}{Entwicklung der Determinante nach Producten von Elementen zweier Paare sich schneidender Reihen}{68}
\Inh{67}{67}{Begriff der Ränderung}{72}
\InhPar{6}{Multiplication von Determinanten.}
\Inh{68}{68—71}{Erste Art Determinanten zu multipliciren}{73}
\Inh{72}{72}{Zweite Art der Multiplication}{77}
\Inh{73}{73}{Symmetrische Determinanten}{77}
\Inh{74}{74}{Lineare Relationen zwischen Minoren symmetrischer Determinanten}{78}
\Inh{75}{75—84}{Multiplication von Matrices, welche keine Determinanten darstellen}{79}
\InhPar{7}{Adjungirte Determinanten und correspondirende Matrices.}
\Inh{85}{85}{Definition der adjungirten Determinante}{88}
\Inh{86}{86}{Werth der adjungirten Determinante}{89}
\Inh{87}{87—88}{Werth eines Minors der adjungirten Determinante}{89}
\Inh{89}{89}{Beispiel}{93}
\Inh{90}{90}{Definition der correspondirenden Matrices}{94}
\Inh{91}{91—94}{Lehrsatz über correspondirende Matrices}{95}
\Inh{95}{95}{Beispiel}{99}
\InhTheil{Zweiter Theil.}{Anwendungen der Determinantentheorie.}
\InhPar{8}{Systeme linearer Gleichungen und deren Auflösung.}
\Inh{96}{96—97}{Auflösung eines Systemes (I) von $n$ linearen homogenen Gleichungen mit $n$ Unbekannten}{101}
\Inh{98}{98}{Begriff der Resultante homogener linearer Gleichungen}{102}
\NextFolio{X}\Inh{99}{99—101}{Auflösung des Systemes (I), wenn dessen Resultante nebst allen Minoren $(\mu-1)^{\mathrm{ter}}$ Ordnung verschwinden}{103}
\Inh{102}{102}{Auflösung von $n-1$ homogenen Gleichungen mit $n$ Unbekannten}{106}
\Inh{103}{103}{Eindeutigkeit dieser Lösung}{107}
\Inh{104}{104}{Beispiele}{108}
\Inh{105}{105—110}{Auflösung von $\mu$ homogenen Gleichungen mit $n$ Unbekannten, wenn $n>\mu+1$ (mit einem zweiten Beweis des Lehrsatzes über correspondirende Matrices)}{109}
\Inh{111}{111}{Auflösung eines Systemes von $n$ nicht homogenen Gleichungen mit $n$ Unbekannten}{117}
\Inh{112}{112}{Discussion der Lösung}{118}
\Inh{113}{113}{Beispiele}{118}
\InhPar{9}{Functionaldeterminanten.}
\Inh{114}{114}{Definition der Functionaldeterminante}{120}
\Inh{115}{115}{Die Functionaldeterminante ist eine alternirende Function}{121}
\Inh{116}{116}{Darstellung eines Minors der Functionaldeterminante}{121}
\Inh{117}{117—118}{Productsatz für Functionaldeterminanten}{122}
\Inh{119b}{119}{Die Functionaldeterminante als ein Product partieller Differentialquotienten}{125}
\Inh{120}{120}{Differentialquotienten von Minoren der Functionaldeterminante}{127}
\Inh{121}{121—125}{Functionaldeterminante eines Systems von Functionen, zwischen denen eine Relation besteht}{128}
\InhPar{10}{Der grösste gemeinsame Factor.}
\Inh{126}{126—127}{Euclid'sches Verfahren für zwei ganze Zahlen $a$ und $b$}{131}
\Inh{128}{128}{Grösster gemeinschaftlicher Theiler von $f\GDeg{m}{x}$ und $\varphi\GDeg{n}{x}$}{133}
\Inh{129}{129}{Exposition der in diesem \S\ zu lösenden Aufgaben}{135}
\Inh{130}{130—131}{Definition und Berechnung der Resultante $R_{f,\varphi}$ von $f$ und $\varphi$}{136}
\Inh{132}{132—136}{Berechnung eines gemeinschaftlichen Factors $(\varrho+1)^{\mathrm{ten}}$ Grades von $f$ und $\varphi$}{139}
\Inh{137}{137}{Beispiel}{143}
\InhPar{11}{Eigenschaften der Resultante $R_{f,\varphi}$ zweier Functionen $f\GDeg{m}{x}$ und $\varphi\GDeg{n}{x}$.}
\Inh{138}{138}{Darstellung der Methode zur Ermittlung dieser Eigenschaften}{145}
\Inh{139}{139}{Beweis: $R_{f,\varphi}=(-1)^{n\cdot m}R_{\varphi,f}$}{146}
\Inh{140}{140}{Beweis: $R_{f,\varphi}=R_{x^n\varphi(1/x),\,x^mf(1/x)}$}{146}
\Inh{141}{141}{Beweis: $R_{f(\lambda x),\,\varphi(\lambda x)}=\lambda^{m\cdot n}R_{f,\varphi}$}{147}
\Inh{142}{142}{Schnittpunkte zweier Curven $m^{\mathrm{ter}}$ und $n^{\mathrm{ter}}$ Ordnung}{148}
\Inh{143}{143—144}{Die Resultante als Functionaldeterminante}{148}
\Inh{145}{145}{Beweis: $R_{f+\varphi\cdot\psi,\,\varphi}=R_{f,\varphi}$, wenn $\psi$ vom Grade $q$ in $x$, und $q+n\leqq m$}{150}
\Inh{146}{146}{Beispiel: $R_{f+\lambda\varphi,\,\varphi}=R_{f,\varphi}$}{149}
\Inh{147}{147}{Beweis: $R_{f(x+u),\,\varphi(x+u)}=R_{f,\varphi}$}{152}
\Inh{148}{148—150}{Reduction der \gesperrt{Sylvester}'schen Form von $R_{f,\varphi}$ auf die \gesperrt{Bézout}'sche Form}{153}
\NextFolio{XI}\Inh{151}{151}{\gesperrt{Cayley}'sche Methode für diese Reduction}{158}
\Inh{152}{152}{Beispiel}{161}
\Inh{153}{153—154}{Beweis: $R_{f,\varphi\cdot\psi}=R_{f,\varphi}\cdot R_{f,\psi}$, wenn $q+n\leqq m$}{162}
\Inh{155}{155}{Beispiele}{164}
\InhPar{12}{Fundamentalsatz der Algebra.}
\Inh{156}{156}{Transcendenter Theil des Beweises}{166}
\Inh{157}{157}{Gedankengang für den algebraischen Theil des Beweises}{167}
\Inh{158}{158}{Classification der Gleichungen nach dem Grade ihrer Auflösbarkeit}{167}
\Inh{159}{159—160}{Jede Gleichung besitzt einen \textbf{linearen} Factor, wenn sie überhaupt einen Factor hat}{168}
\Inh{161}{161—162}{Jede Gleichung muss einen Factor besitzen}{170}
\InhPar{13}{Zusammenhang der Resultante mit den Wurzeln der Gleichungen.}
\Inh{163}{163—164}{Berechnung der gemeinsamen Wurzel zweier Gleichungen}{174}
\Inh{165}{165—166}{Zusammenhang zwischen Coefficienten und Wurzeln einer Gleichung}{176}
\Inh{167}{167}{Potenzsummen der Wurzeln}{178}
\Inh{168}{168—172}{Die Resultante $R_{f,\varphi}$ als Product der Wurzeldifferenzen}{179}
\InhPar{14}{Die Discriminante.}
\Inh{173}{173}{Definition der Discriminante}{185}
\Inh{174}{174—177}{Berechnung derselben}{186}
\Inh{178}{178}{Ueber das Auftreten einer mehrfachen Wurzel von $f$ in der ersten Abgeleiteten von $f$}{190}
\Inh{179}{179—180}{Berechnung der Doppelwurzel einer Gleichung $f=0$}{191}
\Inh{181}{181}{Dritter Beweis, dass $R_{f_1,f}=R_{f_1,f_2}$}{193}
\Inh{182}{182—183}{Beispiele}{194}
\InhPar[(Anhang zu \S\,8.)]{15}{Simultanes System homogener linearer diophantischer Gleichungen.}
\Inh{184}{184}{Aufsuchung ganzzahliger Lösungen \gesperrt{Einer} Gleichung}{196}
\Inh{185}{185}{Beispiel}{198}
\Inh{186}{186}{Auflösung mehrerer simultaner diophantischer Gleichungen}{198}
\Inh{187}{187—189}{Ganzzahlige \textbf{positive} Lösungen}{199}
\InhEnd

\NextFolio{1}\GTheil{Erster Theil.}{Theorie der Determinanten.}

\SecMark{Permutation und Substitution}\GSec{1}{Permutation und Substitution.}

\Art{1}{1}{1. Permutation}\textit{\Example{56}Permutation.} Wenn man in einer Gruppe von $n$ Elementen — wir wollen sie mit $a, b, c \ldots h$ bezeichnen — alle möglichen Vertauschungen dieser Elemente vornimmt, so entsteht eine Reihe neuer Gruppen oder \Example{9}Complexionen, die sich nur durch die Anordnung ihrer Elemente unterscheiden, und die man bekanntlich Permutationen nennt. Die Anzahl dieser Permutationen ist $N = n(n-1)\ldots 3\cdot 2\cdot 1 = n!$, wie sich leicht erkennen lässt, wenn man bedenkt, dass jede Permutation von $n$ Elementen erhalten wird, indem man jedes der $n$ Elemente mit den sämmtlichen Permutationen von den übrigen $(n-1)$ Elementen verbindet. Dabei sieht man auch, dass von diesen $N$ Permutationen $(n-1)!$ mit $a$, ebenso viele mit $b$, $c$ u.\,s.\,w. beginnen, und wir wollen dahin übereinkommen, dass wir jede Permutation, die mit dem nämlichen Element beginnt, auch zur nämlichen Klasse rechnen, so dass wir dadurch die sämmtlichen Permutationen in $n$ Klassen getheilt haben.

\Art{2}{2}{2. Derangement}\Example{15}\textit{Derangement.} Anstatt die Elemente einer Permutation mit $a, b, c \ldots h$ zu bezeichnen, zieht man es vor, die Ausdrücke $a_1, a_2, a_3 \ldots a_n$ einzuführen, oder noch einfacher die dem Buchstaben $a$ angehängten Zahlen $1, 2, 3 \ldots n$, welche Indices oder Suffixe genannt werden. Wir nennen dann eine Permutation, in welcher kein höherer Index links vor einem niedern steht, \Example{37}gut geordnet. Wenn dagegen in einer Permutation ein höherer Index links vor einem niedrigeren sich befindet, so sagt man, dieselbe enthält eine Inversion oder ein Derangement, und zwar ist die Zahl dieser Derangements so gross, als die Zahl, welche angiebt, wie oft rechts von einem höhern Index sich niedrigere befinden. So sind z.\,B. die Permutationen
\[
(pqrs), \quad (1\ 2\ 3\ 4\ 5)
\]
gut geordnet; dagegen enthält die Permutation
\[
(7\ 4\ 1\ 2\ 3\ 6\ 5) \text{ Derangements: } 6 + 3 + 1 = 10
\]
\Folio{2}nämlich 6, von dem Index 7 herrührend, 3 in Folge der Stellung von 4, und 1 in Folge der Stellung des Index 6. Ebenso enthält die Permutation $(3\ 5\ 4\ 1\ 2)$ die Derangements $3\ 1$, $3\ 2$, $5\ 4$, $5\ 1$, $5\ 2$, $4\ 1$ und $4\ 2$, also im Ganzen 7 an der Zahl.

\Art{3}{3}{3. Abzählung der Derangements in einer Permutation durch Theilung}\textit{Abzählung der Derangements in einer Permutation durch Theilung.} Um in einer Permutation die Zahl der Derangements rasch zu bestimmen, kann man sich manchmal mit Vortheil folgender Methode bedienen, besonders wenn die Permutation viele Elemente enthält.

Wir theilen die Permutation in 2 beliebige Theile:
\[
\left.
\begin{array}{l}
\text{die erste Gruppe enthalte der Reihe nach die Indices } i_1\,i_2\ldots i_\mu\\[2pt]
\text{die zweite Gruppe enthalte der Reihe nach die Indices } k_1\,k_2\ldots k_\nu
\end{array}
\right\}\;\nu+\mu=n.
\]

Dann bildet sich die Zahl sämmtlicher Derangements

1) aus jenen, welche von der Gruppe der $i$ allein herrühren,

2) aus jenen, welche von der Gruppe der $k$ allein herrühren,

3) aus jenen, welche die Elemente $i$ in Bezug auf die $k$ bilden.

\noindent Für die Anzahl der Derangements dritter Gattung lässt sich nun eine einfache Formel angeben; addiert man hiezu sodann die Anzahl der Inversionen erster und zweiter Gattung, die, weil sie die betreffenden Gruppen weniger Elemente enthalten, leichter sich finden lassen, als die der ganzen Permutation, so erhält man die Gesammtzahl. Diese Summenformel liefert aber der Satz:
\begin{quote}
\glqq Die Anzahl der Derangements dritter Gattung ist gleich der Summe aller Indices der Gruppe der $i$ weniger der Summe der natürlichen Zahlen von 1 bis $\mu$, wo $\mu$ die Anzahl der Elemente der ersten Gruppe bedeutet.\grqq{}
\end{quote}

\textit{Beweis:} Die Anzahl dieser Derangements dritter Gattung ändert sich nicht, wenn ich zunächst die Gruppe der $i$ und die Gruppe der $k$ unter sich gut ordne. Die erste Gruppe sei dann $(J_1\,J_2\ldots J_\mu)$, die zweite $(K_1\,K_2\ldots K_\nu)$, also die Permutation gleich:
\[
(J_1\;J_2\ldots J_\mu \mid K_1\;K_2\ldots K_\nu) \qquad (\nu+\mu=n).
\]
Diese neue Permutation hat einerseits in den $J_\varrho$, andererseits in den $K_\varrho$ keine Derangements; dagegen noch alle Derangements dritter Gattung. Die Zahl derselben zerfällt in solche die von $J_1$, in solche die von $J_2$ u.\,s.\,w., bis in solche die von $J_\mu$ herrühren. Der erste Theil ist offenbar gleich $J_1-1$, da $J_1$ mit \textit{allen} kleineren Indices Inversionen bildet; der zweite Theil gleich $J_2-2$, da $J_2$ Inversionen bildet mit allen kleineren Indices, ausgenommen mit dem vorhergehenden $J_1$;
\Folio{3}ebenso endlich der $\mu^{\mathrm{te}}$ Theil gleich $J_\mu - \mu$; die Gesammtzahl wird also:
\[
\begin{aligned}
Z &= J_1+J_2+J_3\cdots+J_\mu-(1+2+\cdots \mu)\\
  &= i_1+i_2+i_3\cdots+i_\mu-\frac{\mu(\mu+1)}{2}.
\end{aligned}
\]

Beispiele: $\alpha$) Sei gegeben die Permutation
\[
(3\ 7\ 9\ 8\ 1\ 5\ 2\ 6\ 4).
\]
Wir theilen sie beliebig durch einen Verticalstrich in zwei Gruppen:
\[
(3\ 7\ 9\ 8 \mid 1\ 5\ 2\ 6\ 4) = (i_1\,i_2\,i_3\,i_4 \mid k_1\,k_2\,k_3\,k_4\,k_5)
\]
und machen jede derselben gut geordnet:
\[
(3\ 7\ 8\ 9 \mid 1\ 2\ 4\ 5\ 6) = (J_1\,J_2\,J_3\,J_4 \mid K_1\,K_2\,K_3\,K_4\,K_5).
\]

Nun ist
\begin{gather*}
i_1+i_2+i_3+i_4 = 3+7+8+9 = 27,\\
\frac{\mu(\mu+1)}{2} = \frac{4\cdot 5}{2} = 10,
\end{gather*}
also die Zahl der Inversionen $Z = 27-10=17$, wie man auch durch directes Abzählen findet. Zählt man hierzu die eine Inversion in der Gruppe der $i$, die drei in der Gruppe der $k$, so ist die Gesammtzahl $= 21$.

$\beta$) Sei gegeben die Permutation:
\[
(7\ 3\ 6\ 2\ 4\ 1\ 5);
\]
wir theilen sie in zwei Theile:
\[
(7\ 3\ 6 \mid 2\ 4\ 1\ 5),
\]
dann ist die Summe $7+3+6=16$, die Zahl der Elemente $=3$. Also die Zahl der Derangements dritter Gattung gleich:
\[
16 - \frac{3 \cdot 4}{2} = 10.
\]
In der That, wenn wir gut ordnen, so erhalten wir:
\[
(3\ 6\ 7 \mid 1\ 2\ 4\ 5),
\]
also 2 Derangements von 3 herrührend, 4 von 6 herrührend und $7-3=4$ von 7 herrührend, in Summa 10. Hierzu addirt die Derangements der $i=2$, die der $k=2$, liefert die Gesammtsumme 14.

\Art{4}{4}{4. Begriff der Substitution}\textit{Begriff der Substitution.} Die Ueberführung von einer Permutation in eine andere geschieht durch eine Operation, die man \Example{64}\textit{Substitution} nennt. Soll z.\,B. die Permutation $(5\ 1\ 2\ 4\ 3)$ übergeführt werden in $(4\ 5\ 1\ 3\ 2)$, so geschieht dies durch eine Operation, die wir bezeichnen mit:
\[
S = \begin{pmatrix}5 & 1 & 2 & 4 & 3 \\ 4 & 5 & 1 & 3 & 2\end{pmatrix},
\]
\Folio{4}welche die Wirkung hat, dass das Element 5 durch 4, das Element 1 durch 5, 2 durch 1, 4 durch 3 und 3 durch 2 ersetzt wird. Sie ist von der Permutation, auf welche sie angewendet wird, vollständig unabhängig, und die nämliche Substitution $S$, die wir oben mit
\[
\begin{pmatrix}5 & 1 & 2 & 4 & 3 \\ 4 & 5 & 1 & 3 & 2\end{pmatrix}
\]
bezeichneten, wird genau ebenso zum Ausdruck gebracht durch
\[
\begin{pmatrix}1 & 2 & 3 & 4 & 5 \\ 5 & 1 & 2 & 3 & 4\end{pmatrix} \text{ oder } \begin{pmatrix}3 & 2 & 1 & 4 & 5 \\ 2 & 1 & 5 & 3 & 4\end{pmatrix} \text{ u.\,s.\,w.}
\]
Daraus erkennt man, dass die verschiedenen Ausdrücke ein und derselben Substitution das eine Gemeinsame besitzen, dass die \textit{unter} einander stehenden Zahlenpaare ungeändert bleiben.

Das Zeichen
\[
S = \begin{pmatrix}5 & 1 & 2 & 4 & 3 \\ 4 & 5 & 1 & 3 & 2\end{pmatrix} = \begin{pmatrix}1 & 2 & 3 & 4 & 5 \\ 5 & 1 & 2 & 3 & 4\end{pmatrix} = \begin{pmatrix}3 & 2 & 1 & 4 & 5 \\ 2 & 1 & 5 & 3 & 4\end{pmatrix}
\]
ist also so zu nehmen, dass, welche Permutation wir auch anschreiben, über denselben Zahlen immer wieder die einmal festgesetzten Zahlen stehen.

Man kann die Substitutionen insbesondere auf zwei Arten anschreiben, indem man entweder die obere oder aber auch die untere Permutation in dem Ausdrucke $S$ gut ordnet, also z.\,B.
\[
\begin{pmatrix}1 & 2 & 3 & 4 & 5 \\ 5 & 1 & 2 & 3 & 4\end{pmatrix} \text{ oder } \begin{pmatrix}2 & 3 & 4 & 5 & 1 \\ 1 & 2 & 3 & 4 & 5\end{pmatrix}.
\]
Rechnet man die specielle Substitution
\[
\begin{pmatrix}1 & 2 & 3 & 4 & 5 \\ 1 & 2 & 3 & 4 & 5\end{pmatrix},
\]
wobei alles ungeändert bleibt, mit, so erkennt man, \textit{dass es bei $n$ Elementen ebenso viele Substitutionen als Permutationen von $n$ Elementen} giebt; denn ordnet man irgend einer Permutation eine andere zu, so kann diese Zuordnung als Ausdruck einer Substitution angesehen werden. Den $n$ oben erwähnten Klassen von Permutationen entsprechen also auch ebenso viele Klassen von Substitutionen; doch werden wir von dieser Eintheilung wenig Gebrauch machen.

Das wichtigste Eintheilungsprincip für die Substitutionen liefert in der Lehre von den Determinanten das \Example{18}Differenzenproduct:
\[
\begin{array}{@{}r@{\;}l@{}}
(a_1-a_2)(a_1-a_3)(a_1-a_4)\cdots\cdots\cdots(a_1-a_n)&\times\\
(a_2-a_3)(a_2-a_4)\cdots\cdots\cdots(a_2-a_n)&\times\\
(a_3-a_4)\cdots\cdots\cdots(a_3-a_n)&\times\\
\makebox[12em]{$\GDots$} & \\
(a_{n-2}-a_n)(a_{n-2}-a_n)&\times\\
(a_{n-1}-a_n)&.
\end{array}
\]
\Folio{5}Da nämlich dasselbe durch Vertauschung irgend zweier oder mehrerer seiner
Elemente entweder sich gar nicht ändert oder nur sein Vorzeichen, so
können wir alle Substitutionen in \textit{zwei \Example{39}Hauptklassen} theilen. In die
erste Klasse kommen jene Substitutionen, welche dasselbe nicht ändern, in
die zweite Klasse jene, welche es ändern.

\Art{5}{5}{5. Arten der Substitutionen}\textit{Arten der Substitutionen}. Die Substitutionen sind entweder
uneigentliche oder eigentliche. Die ersteren werden so genannt, weil sie
abhängig sind von der speciellen Permutation, auf welche sie angewendet
werden, während die eigentlichen, wie schon früher erwähnt, es nicht
sind. Zu den uneigentlichen Substitutionen gehört

$\alpha$) \textit{die \Example{23}einfache Vertauschung}, d.\,h. die Vertauschung
zweier neben einander stehender Elemente einer bestimmten Permutation.
So wird die Permutation $(4\ 5\ 1\ 2\ 6\ 3)$ in $(4\ 5\ 1\ 6\ 2\ 3)$
übergeführt durch die einfache Vertauschung $(2\ 6)$, wobei diese
Vertauschung speciell nur für die vorliegende Permutation zu denken ist.
Ebenso gehen die Permutationen $(7\ 3\ 2\ 5)$, $(6\ 1\ 4\ 9)$ durch die
einfachen Vertauschungen $(3\ 2)$, $(4\ 9)$ in die Permutationen $(7\ 2\ 3\ 5)$,
$(6\ 1\ 9\ 4)$ über.

$\beta$) \textit{der \Example{14}einfache Cyclus}, der entweder vorschreitend oder
rückschreitend sein kann. Vertauscht man nämlich \textit{$k$ neben einander}
stehende Elemente einer bestimmten Permutation in der Weise, dass an
Stelle des ersten Elementes das zweite, an Stelle des zweiten das dritte
u.\,s.\,w., an Stelle des letzten wieder das erste tritt, dann bilden
diese Vertauschungen einen vorschreitenden Cyclus; rückt dagegen das
vorletzte Element an Stelle des letzten, das zweitvorletzte an Stelle des
vorletzten u.\,s.\,w. und das letzte an die erste Stelle, so hat man
einen rückschreitenden Cyclus vor sich. So stellen z.\,B. die Ausdrücke
\[
\begin{pmatrix}2 & 4 & 3 & 5 \\ 4 & 3 & 5 & 2\end{pmatrix},\quad
\begin{pmatrix}1 & 7 & 6 & 4 & 8 & 3 \\ 7 & 6 & 4 & 8 & 3 & 1\end{pmatrix}
\]
vorschreitende, die Ausdrücke
\[
\begin{pmatrix}2 & 4 & 3 & 5 \\ 5 & 2 & 4 & 3\end{pmatrix},\quad
\begin{pmatrix}1 & 7 & 6 & 4 & 8 & 3 \\ 3 & 1 & 7 & 6 & 4 & 8\end{pmatrix}
\]
rückschreitende Cyclen dar, welche z.\,B. die speciellen Permutationen
$(1\ 2\ 4\ 3\ 5\ 6)$, $(9\ 2\ 0\ 5\ 1\ 7\ 6\ 4\ 8\ 3)$ überführen im ersten
Falle in $(1\ 4\ 3\ 5\ 2\ 6)$, $(9\ 2\ 0\ 5\ 7\ 6\ 4\ 8\ 3\ 1)$, im zweiten
Falle in $(1\ 5\ 2\ 4\ 3\ 6)$, $(9\ 2\ 0\ 5\ 3\ 1\ 7\ 6\ 4\ 8)$.

Man kann sich einen \textit{einfachen} Cyclus am besten in der Weise
klar machen, dass man sich etwa die sechs Elemente $1\ 7\ 6\ 4\ 8\ 3$
symmetrisch auf zwei concentrische Kreisringe in nebenstehender Weise
\Folio{6}angeordnet denkt. Dreht man den inneren Ring (oder auch den äusseren) um
$60^{\circ}$ nach links, so charakterisirt die neue Lage beider Ringe einen
vorschreitenden, bei einer gleichen Drehung nach rechts einen
rückschreitenden einfachen Cyclus.
\begin{center}
\begin{tikzpicture}
\draw[line width=0.9pt] (0,0) circle[radius=1.5] (0,0) circle[radius=1.14];
\foreach \w/\z in {90/1,30/3,-30/8,-90/4,-150/6,150/7}{\node[inner sep=0pt] at (\w:1.32) {\footnotesize\z}; \node[inner sep=0pt] at (\w:1.71) {\footnotesize\z};}
\draw[densely dotted] (90:1.05)--(-90:1.05) (30:1.05)--(-150:1.05) (150:1.05)--(-30:1.05);
\end{tikzpicture}
\end{center}

Zu den eigentlichen Substitutionen gehört:

$\alpha$) \textit{die gewöhnliche allgemeine Vertauschung} beliebig
zweier Elemente einer Permutation von $n$ Elementen (eigentliche
Substitution im engern Sinne). Ihr Ausdruck ist der bereits früher
erwähnte. Solche allgemeine Vertauschungen sind z.\,B. gegeben durch
\[
S_1=\begin{pmatrix}1 & 5 & 2 & 6 & 3 & 4 \\ 1 & 2 & 5 & 6 & 3 & 4\end{pmatrix},\qquad
S_2=\begin{pmatrix}3 & 4 & 6 & 7 & 5 & 1 & 2 \\ 3 & 1 & 6 & 7 & 5 & 4 & 2\end{pmatrix}
\]
und man kann die nämlichen Substitutionen $S_1$ und $S_2$ durch eine
ganze Reihe anderer Ausdrücke darstellen, z.\,B.
\[
S_1=\begin{pmatrix}4 & 5 & 6 & 3 & 2 & 1 \\ 4 & 2 & 6 & 3 & 5 & 1\end{pmatrix},\qquad
S_2=\begin{pmatrix}3 & 4 & 1 & 6 & 7 & 5 & 2 \\ 3 & 1 & 4 & 6 & 7 & 5 & 2\end{pmatrix},
\]
worauf wir schon früher aufmerksam gemacht haben.

$\beta$) \textit{Der allgemeine Cyclus}, durch welchen $k$ beliebige
Elemente einer Permutation in der Weise wie beim einfachen Cyclus ihre
Plätze ändern. Ist z.\,B. die Permutation $(3\ 5\ 6\ 2\ 1\ 4)$ von 6
Elementen gegeben, so schreiben wir zunächst, um den Ausdruck eines
allgemeinen Cyclus zu erhalten, einen einfachen an, etwa
\[
\begin{pmatrix}2 & 4 & 1 & 3 \\ 4 & 1 & 3 & 2\end{pmatrix}.
\]
Wenden wir dann diese Substitutionen auf die obige Permutation an, so
erhalten wir den allgemeinen Cyclus
\[
\begin{pmatrix}3 & 5 & 6 & 2 & 1 & 4 \\ 2 & 5 & 6 & 4 & 3 & 1\end{pmatrix}=
\begin{pmatrix}6 & 3 & 4 & 5 & 1 & 2 \\ 6 & 2 & 1 & 5 & 3 & 4\end{pmatrix}=\text{u.\,s.\,w.}
\]

\textit{Anmerkung} 1. Einfacher Cyclus sowohl als einfache Vertauschung
erhalten den allgemeinen Charakter der eigentlichen Substitutionen,
sobald wir die Beschränkung fallen lassen, dass sie nur für eine
bestimmte Permutation gelten sollen.

So werden wir unter $(3\ 5)$ eine einfache Vertauschung, angewendet etwa
auf $(4\ 2\ 3\ 5\ 1)$, verstehen, dagegen die allgemeine darstellen durch
\[
\begin{pmatrix}4 & 2 & 3 & 5 & 1 \\ 4 & 2 & 5 & 3 & 1\end{pmatrix}=
\begin{pmatrix}3 & 4 & 1 & 5 & 2 \\ 5 & 4 & 1 & 3 & 2\end{pmatrix}=\text{u.\,s.\,w.}
\]
So wird auch
\[
\begin{pmatrix}6 & 1 & 4 & 3 \\ 1 & 4 & 3 & 6\end{pmatrix}
\]
\Folio{7}den einfachen Cyclus bedeuten, der auf die Permutation $(5\ 2\ 6\ 1\ 4\ 3)$
anzuwenden ist, während der allgemeine charakterisirt ist durch
\[
\begin{pmatrix}5 & 2 & 6 & 1 & 4 & 3 \\ 5 & 2 & 1 & 4 & 3 & 6\end{pmatrix}=
\begin{pmatrix}1 & 6 & 4 & 5 & 2 & 3 \\ 4 & 1 & 3 & 5 & 2 & 6\end{pmatrix}=
\begin{pmatrix}2 & 1 & 6 & 5 & 3 & 4 \\ 2 & 4 & 1 & 5 & 6 & 3\end{pmatrix}=\text{u.\,s.\,w.}
\]

\textit{Anmerkung} 2. Eine \textit{beliebige Substitution} $S$ verlangt,
abgesehen von der einen
$S=\begin{pmatrix}1 & 2 & 3 & \ldots & n \\ 1 & 2 & 3 & \ldots & n\end{pmatrix}$,
die Alles ungeändert lässt, allgemeine gewöhnliche, oder auch, wie wir
gleich sehen werden, allgemeine cyclische Vertauschungen.

\Art{6}{6}{6. Herstellung der uneigentlichen Substitutionen durch einander}\textit{Herstellung der uneigentlichen Substitutionen durch
einander}. Der einfache Cyclus lässt sich herstellen durch einfache
Vertauschungen.

Beispiel 1. Sei gegeben der einfache Cyclus
\[
\begin{pmatrix}2 & 5 & 3 & 1 \\ 5 & 3 & 1 & 2\end{pmatrix}.
\]
Lassen wir nun das Element 2 successive nach rechts wandern, dann
entsteht aus $(2\ 5\ 3\ 1)$ durch die einfache Vertauschung $(2\ 5)$ zuerst
$(5\ 2\ 3\ 1)$, die nächste einfache Vertauschung $(2\ 3)$ führt zu
$(5\ 3\ 2\ 1)$, endlich die letzte $(2\ 1)$ zum gesuchten Resultat
$(5\ 3\ 1\ 2)$; also lässt sich ein einfacher Cyclus von 4 Elementen durch
3 einfache Vertauschungen ersetzen.

Beispiel 2. Der einfache Cyclus sei
\[
\begin{pmatrix}4 & 6 & 5 & 8 & 7 & 3 \\ 6 & 5 & 8 & 7 & 3 & 4\end{pmatrix}.
\]

Wir lassen wieder das erste Element 4 der Permutation wandern.
\[
\begin{array}{c@{\qquad}c}
\text{Einfache Vertauschung.} & \text{Permutation.}\\
(4\ 6)&6\ 4\ 5\ 8\ 7\ 3\\
(4\ 5)&6\ 5\ 4\ 8\ 7\ 3\\
(4\ 8)&6\ 5\ 8\ 4\ 7\ 3\\
(4\ 7)&6\ 5\ 8\ 7\ 4\ 3\\
(4\ 3)&6\ 5\ 8\ 7\ 3\ 4
\end{array}
\]
An Stelle des einfachen Cyclus von 6 Elementen treten somit 5 einfache
Vertauschungen.

Man erkennt also leicht die Richtigkeit des Satzes:
\begin{quote}
\glqq Ist die Differenz der Stellenzahl des ersten und letzten Elementes
eines einfachen Cyclus $\nu$, so kann man denselben durch $\nu$ einfache
Vertauschungen ersetzen; es spielen dann $\nu+1$ Elemente im Cyclus
mit.\grqq{}
\end{quote}

\Art{7}{7}{7. Die allgemeine Vertauschung lässt sich durch zwei einfache Cyclen herstellen}\textit{Die allgemeine Vertauschung lässt sich durch zwei einfache
Cyclen herstellen.} Sei gegeben 1) die allgemeine Vertauschung
\[
\FolioM{8}S=\begin{pmatrix}2 & 4 & 1 & 5 & 3 & 6 \\ 6 & 4 & 1 & 5 & 3 & 2\end{pmatrix},
\]
dann liefert der einfache Cyclus (gebildet aus allen 6 Elementen)
\[
\begin{pmatrix}2 & 4 & 1 & 5 & 3 & 6 \\ 4 & 1 & 5 & 3 & 6 & 2\end{pmatrix}
\]
zunächst die Permutation $(4\ 1\ 5\ 3\ 6\ 2)$.

Wendet man auf diese den einfachen Cyclus
\[
\begin{pmatrix}4 & 1 & 5 & 3 & 6 \\ 6 & 4 & 1 & 5 & 3\end{pmatrix}
\]
an, gebildet aus fünf Elementen, so führt er zum gesuchten Resultat
$(6\ 4\ 1\ 5\ 3\ 2)$.

Beispiel 2. Die Substitution
\[
S=\begin{pmatrix}5 & 7 & 8 & 2 & 4 & 1 & 3 & 6 \\ 5 & 4 & 8 & 2 & 7 & 1 & 3 & 6\end{pmatrix}
\]
lässt sich spalten in den einfachen vorschreitenden Cyclus von vier
Elementen
\[
\begin{pmatrix}7 & 8 & 2 & 4 \\ 8 & 2 & 4 & 7\end{pmatrix}.
\]
Durch ihn wird in der Permutation $(5\ 7\ 8\ 2\ 4\ 1\ 3\ 6)$ zunächst das
Element 7 an die durch $S$ angedeutete Stelle gebracht, so dass man
erhält $(5\ 8\ 2\ 4\ 7\ 1\ 3\ 6)$. Wendet man hierauf den
rückschreitenden einfachen Cyclus von drei Elementen
$\begin{pmatrix}8 & 2 & 4 \\ 4 & 8 & 2\end{pmatrix}$ an, so erhält man das
gewünschte Resultat $(5\ 4\ 8\ 2\ 7\ 1\ 3\ 6)$. Die weiteren Beispiele
werden wohl ohne weitere Erklärung verständlich sein.

3) Allgemeine Vertauschung:
$S=\begin{pmatrix}3 & 0 & 2 & 7 & 1 & 5 & 6 & 4 \\ 3 & 0 & 2 & 5 & 1 & 7 & 6 & 4\end{pmatrix}.$

Erster Cyclus: $\begin{pmatrix}7 & 1 & 5 \\ 1 & 5 & 7\end{pmatrix}$; Resultat:
$(3\ 0\ 2\ 1\ 5\ 7\ 6\ 4)$.

Zweiter Cyclus: $\begin{pmatrix}1 & 5 \\ 5 & 1\end{pmatrix}$; Resultat:
$(3\ 0\ 2\ 5\ 1\ 7\ 6\ 4)$.

4) Allgemeine Vertauschung:
$S=\begin{pmatrix}5 & 3 & 7 & 8 & 9 & 1 & 2 & 4 & 6 \\ 5 & 4 & 7 & 8 & 9 & 1 & 2 & 3 & 6\end{pmatrix}.$

Erster Cyclus:
$\begin{pmatrix}3 & 7 & 8 & 9 & 1 & 2 & 4 \\ 7 & 8 & 9 & 1 & 2 & 4 & 3\end{pmatrix}$;
Resultat: $(5\ 7\ 8\ 9\ 1\ 2\ 4\ 3\ 6)$.

Zweiter Cyclus:
$\begin{pmatrix}7 & 8 & 9 & 1 & 2 & 4 \\ 4 & 7 & 8 & 9 & 1 & 2\end{pmatrix}$;
Resultat: $(5\ 4\ 7\ 8\ 9\ 1\ 2\ 3\ 6)$.

\noindent Aus diesen vier Beispielen lässt sich leicht folgendes Gesetz
abstrahiren: \glqq Ist die Differenz der Stellenzahl der beiden zu vertauschenden
Elemente gleich $\nu$, dann spielen beim ersten Cyclus $\nu+1$ Elemente,
beim
\Folio{9}zweiten $\nu$ Elemente mit. Daher besteht nach dem vorigen Satze der erste Cyclus aus $\nu$ einfachen Vertauschungen, der zweite Cyclus aus $\nu-1$. Wenn man also auf \textit{diesem} Wege die allgemeine Vertauschung in einfache zerlegt, so ist Gesammtsumme der letzteren $2\nu-1$, also eine ungerade Zahl.\grqq{} Es sei hierbei bemerkt, dass diese Zahl $2\nu-1$ lediglich von dem oben eingeschlagenen Wege abhängig ist. Irgend ein systematisches oder auch willkürliches anderes Verfahren, die allgemeine Vertauschung auf einfache zurückzuführen, wird im Allgemeinen auf eine andere Zahl führen.

\Art{8}{8}{8. Herstellung des allgemeinen Cyclus aus der allgemeinen Vertauschung}\textit{Herstellung des allgemeinen Cyclus aus der allgemeinen Vertauschung.} Wir bestimmen den zum allgemeinen Cyclus gehörigen einfachen Cyclus, lösen diesen in seine einfachen Vertauschungen auf, und bilden alsdann die entsprechenden allgemeinen Vertauschungen. Diese ersetzen gerade den allgemeinen Cyclus.

Beispiel 1. Es sei gegeben der allgemeine Cyclus
\[
S = \begin{pmatrix}4 & 3 & 5 & 1 & 6 & 2 \\ 1 & 2 & 5 & 3 & 6 & 4\end{pmatrix}.
\]
Der zugehörige einfache ist $\begin{pmatrix}4 & 1 & 3 & 2 \\ 1 & 3 & 2 & 4\end{pmatrix}$, welcher selbst in die einfachen Vertauschungen $(4\ 1)$, $(4\ 3)$, $(4\ 2)$ aufgelöst werden kann.

Hierzu bilden wir der Reihe nach die zugehörigen allgemeinen Vertauschungen und erhalten so entsprechend $(4\ 1)$
\[
\begin{aligned}
S_1 &= \begin{pmatrix}\mathbf{4} & 3 & 5 & \mathbf{1} & 6 & 2 \\ \mathbf{1} & 3 & 5 & \mathbf{4} & 6 & 2\end{pmatrix}\text{, daraus entsprechend } (4\ 3)\\
S_2 &= \begin{pmatrix}1 & \mathbf{3} & 5 & \mathbf{4} & 6 & 3 \\ 1 & \mathbf{4} & 5 & \mathbf{3} & 6 & 2\end{pmatrix}\text{, daraus entsprechend } (4\ 2)\\
S_3 &= \begin{pmatrix}1 & \mathbf{4} & 5 & 3 & 6 & \mathbf{2} \\ 1 & \mathbf{2} & 5 & 3 & 6 & \mathbf{4}\end{pmatrix},
\end{aligned}
\]
womit das gewünschte Resultat erreicht ist.

Beispiel 2. Es ist der allgemeine Cyclus
\[
S = \begin{pmatrix}3 & 5 & 7 & 9 & 8 & 2 & 6 & 4 & 1 \\ 7 & 5 & 8 & 9 & 6 & 2 & 1 & 4 & 3\end{pmatrix}
\]
in allgemeine Vertauschungen zu zerlegen. Wir bestimmen aus $S$ den einfachen Cyclus
\[
\begin{pmatrix}3 & 7 & 8 & 6 & 1 \\ 7 & 8 & 6 & 1 & 3\end{pmatrix}.
\]
Ihm entsprechen die einfachen Vertauschungen:
\[
(3\ 7),\ (3\ 8),\ (3\ 6),\ (3\ 1).
\]
Also zerfällt $S$ in die vier allgemeinen Vertauschungen
\begin{gather*}
S_1 = \begin{pmatrix}3 & 5 & 7 & 9 & 8 & 2 & 6 & 4 & 1 \\ 7 & 5 & 3 & 9 & 8 & 2 & 6 & 4 & 1\end{pmatrix}, \qquad
S_2 = \begin{pmatrix}7 & 5 & 3 & 9 & 8 & 2 & 6 & 4 & 1 \\ 7 & 5 & 8 & 9 & 3 & 2 & 6 & 4 & 1\end{pmatrix},\\
\FolioM{10}S_3 = \begin{pmatrix}7 & 5 & 8 & 9 & 3 & 2 & 6 & 4 & 1 \\ 7 & 5 & 8 & 9 & 6 & 2 & 3 & 4 & 1\end{pmatrix}, \qquad
S_4 = \begin{pmatrix}7 & 5 & 8 & 9 & 6 & 2 & 3 & 4 & 1 \\ 7 & 5 & 8 & 9 & 6 & 2 & 1 & 4 & 3\end{pmatrix}.
\end{gather*}
Man erkennt aus diesen Beispielen, dass der allgemeine Cyclus sich genau in derselben Weise in allgemeine \Example{73}Vertauschungen auflösen lässt, wie der einfache Cyclus in einfache Vertauschungen. Spielen daher beim allgemeinen Cyclus $\nu+1$ Elemente mit, so kann man ihn in $\nu$ allgemeine Vertauschungen auflösen. (Im Beispiel 1 waren die Elemente des Cyclus an Zahl 4, die allgemeinen Vertauschungen 3; im Beispiel 2 spielten 5 Elemente im Cyclus mit, also ergaben sich 4 allgemeine Vertauschungen.)

\Art{9}{9}{9. Herstellung einer beliebigen Substitution durch allgemeine Cyclen}\textit{Herstellung einer beliebigen Substitution durch allgemeine Cyclen.} Sei z.\,B. die gegebene Substitution
\[
S = \begin{pmatrix}9 & 0 & 8 & 4 & 3 & 5 & 2 & 1 & 7 & 6 \\ 1 & 6 & 5 & 0 & 9 & 2 & 8 & 3 & 4 & 7\end{pmatrix}.
\]
Wir können sie uns entstanden denken dadurch, dass zunächst 9 durch 1, 1 durch 3, 3 wieder durch 9 ersetzt, d.\,h. dass die obere Permutation zuerst dem allgemeinen Cyclus:
\[
S_1 = \begin{pmatrix}\mathbf{9} & 0 & 8 & 4 & \mathbf{3} & 5 & 2 & \mathbf{1} & 7 & 6 \\ \mathbf{1} & 0 & 8 & 4 & \mathbf{9} & 5 & 2 & \mathbf{3} & 7 & 6\end{pmatrix}
\]
unterworfen wurde. In dem Resultat dieser Substitution, d.\,h. in der untern Permutation dieses Ausdruckes $S_1$, trat hierauf an Stelle der 0 der Index 6, an Stelle von 6 der Index 7, an Stelle von 7 der Index 4, endlich an Stelle von 4 wieder der Index Null, d.\,h. sie wurde einer Veränderung unterworfen, bewirkt durch den allgemeinen Cyclus:
\[
S_2 = \begin{pmatrix}1 & \mathbf{0} & 8 & \mathbf{4} & 9 & 5 & 2 & 3 & \mathbf{7} & \mathbf{6} \\ 1 & \mathbf{6} & 8 & \mathbf{0} & 9 & 5 & 2 & 3 & \mathbf{4} & \mathbf{7}\end{pmatrix}.
\]
Aus der untern Permutation der Substitution $S_2$ gelangt man endlich zur gesuchten untern Permutation im Ausdrucke $S$, indem man 8 durch 5, 5 durch 2 und 2 wieder durch 8 ersetzt, also auf sie den allgemeinen Cyclus anwendet:
\[
S_3 = \begin{pmatrix}1 & 6 & \mathbf{8} & 0 & 9 & \mathbf{5} & \mathbf{2} & 3 & 4 & 7 \\ 1 & 6 & \mathbf{5} & 0 & 9 & \mathbf{2} & \mathbf{8} & 3 & 4 & 7\end{pmatrix}.
\]
Wir sehen somit, die allgemeine Substitution $S$ lässt sich ersetzen durch die drei allgemeinen Cyclen $S_1$, $S_2$, $S_3$.

Die Anzahl der Cyclen, die für eine allgemeine Substitution eintreten können, lässt sich nicht von vornherein angeben; sie lässt sich aber rasch ermitteln, wenn man, etwa von der ersten Ziffer links ausgehend, nach der im vorstehenden Beispiele dreimal angegebenen Methode verfährt. Jedesmal wenn wir auf diese Weise zur Ausgangsziffer zurückkehren, ist der erste Cyclus geschlossen, und die Ermittlung
\Folio{11}des zweiten Cyclus kann dann mit dem nächsten Index, der nicht schon im ersten enthalten ist, begonnen werden.

Es kann natürlich eintreten, dass überhaupt nur Ein Cyclus auftritt, d.\,h. dass die allgemeine Substitution selbst einen einzigen Cyclus darstellt, wie in dem Beispiele:
\weq{2}{S = \begin{pmatrix}5 & 9 & 8 & 2 & 3 & 4 & 1 & 7 & 6 \\ 9 & 2 & 5 & 1 & 4 & 6 & 3 & 8 & 7\end{pmatrix}}
oder aber auch, dass $S$ Cyclen enthält mit einem einzigen Elemente, wie z.\,B. die Substitution
\weq{3}{S = \begin{pmatrix}5 & 1 & 8 & 2 & 3 & 4 & 7 & 6 \\ 2 & 1 & 5 & 4 & 3 & 6 & 8 & 7\end{pmatrix}.}

Sie zerfällt in den Cyclus $\begin{pmatrix}5 & 2 & 4 & 6 & 7 & 8 \\ 2 & 4 & 6 & 7 & 8 & 5\end{pmatrix}$ mit sechs Elementen und in die beiden eingliedrigen Cyclen $(1)$, $(3)$.

Hat man nun auf die angegebene Art die Zahl $\nu$ der Cyclen ermittelt, welche eine allgemeine Substitution vertreten können, so erhält man die Zahl der allgemeinen Vertauschungen in folgender Weise. Sei die Zahl der Elemente des ersten Cyclus $\alpha_1$, die des zweiten $\alpha_2 \ldots$ u.\,s.\,w., die des $\nu^{\mathrm{ten}}$ $\alpha_\nu$, dann ist, weil ja alle Elemente durch alle Cyclen erschöpft sein müssen, $\Sigma\alpha_\varrho = \alpha_1 + \alpha_2 + \cdots \alpha_\nu = n$. Nun besteht aber nach Nr.~\XR{8} der allgemeine Cyclus von $\alpha_\varrho$ Elementen aus $\alpha_\varrho - 1$ Vertauschungen, daher ist die Summe aller allgemeinen Vertauschungen, welche die allgemeine Substitution ersetzen können, gleich
\[
\Sigma\alpha_\varrho - (1 + 1 + \cdots \nu\ \text{mal}) = n - \nu.
\]
Es mag hier nochmals erwähnt werden, dass diese Anzahl lediglich abhängig ist von der hier eingeschlagenen Methode, sie zu ermitteln.

\Art{10}{10}{10. Bestimmung der Hauptklasse}\textit{Bestimmung der Hauptklasse} (siehe Nr.~\XR{4}), \textit{der eine Substitution angehört.} Diese Aufgabe könnte am Besten am Differenzenproduct direct erledigt werden, indem man an demselben der Reihe nach die einzelnen Vertauschungen vornimmt. Doch möchte sie vielleicht unter Berücksichtigung einzelner Merkmale der Substitutionen, die wir nun besprochen haben, leichter zu lösen sein. Wir sehen nämlich Folgendes:

$\alpha$) Da sich die einfache Vertauschung auf eine einzige bestimmte, wenn auch willkürlich gegebene Permutation bezieht, so können wir der Einfachheit halber annehmen, diese willkürlich gegebene sei die \textit{gut geordnete} Permutation. Dies vorausgesetzt, kann eine einfache Vertauschung zweier Nachbarindices $\alpha_\varrho$ und $\alpha_{\varrho+1}$, die also natürlich nur mehr um 1 verschieden sein können, angewendet auf das Differenzenproduct der Indices, nur das Vorzeichen der einzigen Differenz $(\alpha_\varrho - \alpha_{\varrho+1})$ ändern, da in allen übrigen Differenzen der Abstand der
\Folio{12}Indices von dem Index $\alpha_\varrho$ bezw. $\alpha_{\varrho+1}$ mindestens zwei Einheiten beträgt, also eine Veränderung des Minuenden oder Subtrahenden um 1 keine Vorzeichenänderung zur Folge haben kann. Demnach ändert mit diesem einzelnen Factor $(\alpha_\varrho - \alpha_{\varrho+1})$ das ganze Product sein Zeichen, d.\,h.: \glqq Die einfache Vertauschung gehört der zweiten Hauptklasse an.\grqq{} Damit ist aber auch die Classification der übrigen Substitutionen gewonnen.

$\beta$) Der einfache Cyclus von $\nu+1$ Elementen gehört nach (6) der ersten oder zweiten Hauptklasse an, je nachdem $\nu$ ($=$ der Zahl seiner einfachen Vertauschungen) gerade oder ungerade ist.

$\gamma$) Die allgemeine Vertauschung gehört immer der zweiten Hauptklasse an, da sie nach Nr.~\XR{7} aus $2\nu-1$, also einer ungeraden Zahl einfacher Vertauschungen besteht.

$\delta$) Der allgemeine Cyclus verhält sich wie der einfache, da ja die allgemeinen Vertauschungen, durch welche ersterer ersetzt werden kann, wie die einfachen Vertauschungen zur zweiten Hauptklasse gehören.

$\varepsilon$) Die beliebige Substitution endlich besteht aus $n-\nu$ allgemeinen Vertauschungen, wo $n$ gleich der Zahl der Elemente und $\nu$ gleich der Zahl der die Substitution ersetzenden allgemeinen Cyclen ist. Je nachdem diese Differenz also gerade oder ungerade ist, gehört die Substitution zur ersten oder zweiten Hauptklasse.

\Art{11}{11}{11. Classification der verschiedenen Substitutionen}Wir wenden diese Merkmale auf die bereits behandelten Beispiele an.

$\alpha$) In der Permutation $(5\ 3\ 4\ 2\ 1)$ ändert die einfache Vertauschung $(2\ 1)$ das Vorzeichen des Differenzenproductes
\[
\begin{aligned}
(1-2)(1-3)(1-4)(1-5) &= P \\
(2-3)(2-4)(2-5) & \\
(3-4)(3-5) & \\
(4-5) &
\end{aligned}
\]
denn in ihm ändert nur der erste Factor sein Zeichen, die übrigen gehen ineinander über; man erhält
\[
\begin{aligned}
(2-1)(2-3)(2-4)(2-5) &= -P. \\
(1-3)(1-4)(1-5) & \\
(3-4)(3-5) & \\
(4-5). &
\end{aligned}
\]

$\beta$) Der erste einfache Cyclus in Nr.~\XR{6}:
\[
\begin{pmatrix}2 & 5 & 3 & 1 \\ 5 & 3 & 1 & 2\end{pmatrix}
\]
setzte sich zusammen aus drei einfachen Vertauschungen $(2\ 5)$, $(2\ 3)$, $(2\ 1)$,
\Folio{13}also gehört er der zweiten Klasse an, während z.\,B. der einfache Cyclus
\[
\begin{pmatrix}2 & 5 & 3 & 1 & 4 \\ 2 & 3 & 1 & 4 & 2\end{pmatrix},
\]
da er aus den vier einfachen Vertauschungen $(2\ 5)$, $(2\ 3)$, $(2\ 1)$, $(2\ 4)$ besteht, unter die erste Hauptklasse zu rechnen ist.

$\gamma$) Die allgemeine Vertauschung
\[
S = \begin{pmatrix}2 & 4 & 1 & 5 & 3 & 6 \\ 6 & 4 & 1 & 5 & 3 & 2\end{pmatrix} \ \text{Nr.~\XR{7}, Beispiel 1,}
\]
wurde ersetzt durch die beiden einfachen Cyclen
\[
S_1 = \begin{pmatrix}2 & 4 & 1 & 5 & 3 & 6 \\ 4 & 1 & 5 & 3 & 6 & 2\end{pmatrix} \quad \text{und} \quad S_2 = \begin{pmatrix}4 & 1 & 5 & 3 & 6 \\ 6 & 4 & 1 & 5 & 3\end{pmatrix};
\]
der erste besteht aus fünf, der zweite aus vier einfachen Vertauschungen. Da die Summe derselben $= 9$ ist, so gehört $S$ zur zweiten Klasse der Substitutionen; die Behauptung läſst sich leicht direct am Differenzenproduct verificiren.

$\delta$) Die Substitution Nr.~\XR{7}, Beispiel 2,
\[
S = \begin{pmatrix}5 & 7 & 8 & 2 & 4 & 1 & 3 & 6 \\ 5 & 4 & 8 & 2 & 7 & 1 & 3 & 6\end{pmatrix}
\]
zerfiel in die Cyclen
\[
S_1 = \begin{pmatrix}7 & 8 & 2 & 4 \\ 8 & 2 & 4 & 7\end{pmatrix}, \qquad S_2 = \begin{pmatrix}8 & 2 & 4 \\ 4 & 8 & 2\end{pmatrix},
\]
deren erster aus den drei einfachen Vertauschungen $(7\ 8)$, $(7\ 2)$, $(7\ 4)$, deren zweiter aus den zwei Vertauschungen $(8\ 2)$, $(8\ 4)$ besteht, ihre Summe ist $= 5$, also wiederum eine ungerade Zahl.

$\varepsilon$) Der allgemeine Cyclus
\[
S = \begin{pmatrix}4 & 3 & 5 & 1 & 6 & 2 \\ 1 & 2 & 5 & 3 & 6 & 4\end{pmatrix}
\]
in Nr.~\XR{8} wurde zerlegt in die drei allgemeinen Vertauschungen
\[
S_1 = \begin{pmatrix}4 & 3 & 5 & 1 & 6 & 2 \\ 1 & 3 & 5 & 4 & 6 & 2\end{pmatrix}, \quad S_2 = \begin{pmatrix}1 & 3 & 5 & 4 & 6 & 2 \\ 1 & 4 & 5 & 3 & 6 & 2\end{pmatrix}, \quad S_3 = \begin{pmatrix}1 & 4 & 5 & 3 & 6 & 2 \\ 1 & 2 & 5 & 3 & 6 & 4\end{pmatrix}.
\]

Für $S_1$ ist die Differenz der zu vertauschenden Stellenzahlen $\nu_1 = 3$, daher die zugehörige Zahl der einfachen Vertauschungen $2\nu_1 - 1 = 5$. Ferner ist das zu $S_2$ gehörige $\nu_2 = 2$, die Zahl der einfachen Vertauschungen $2\nu_2 - 1 = 3$, endlich das zu $S_3$ gehörige $\nu_3 = 4$, die Zahl der einfachen Vertauschungen $2\nu_3 - 1 = 7$. Die Summe aller Vertauschungen ist also $5 + 3 + 7 = 15$.

Daher gehört $S$ der zweiten Hauptklasse an.

Analysiren wir auf die gleiche Weise das im nämlichen Abschnitt gegebene zweite Beispiel, so finden wir
\[
2\nu_1 - 1 = 3, \quad 2\nu_2 - 1 = 3, \quad 2\nu_3 - 1 = 3, \quad 2\nu_4 - 1 = 3.
\]
\Folio{14}Die Summe dieser vier ungeraden Zahlen giebt eine gerade, d.\,h. diese Substitution gehört der ersten Hauptklasse an.

$\zeta$) Betrachten wir endlich die beliebige Substitution
\[
S = \begin{pmatrix}9 & 0 & 8 & 4 & 3 & 5 & 2 & 1 & 7 & 6 \\ 1 & 6 & 5 & 0 & 9 & 2 & 0 & 3 & 4 & 7\end{pmatrix}
\]
in Nr.~\XR{9}. Wir zerlegten sie in die drei allgemeinen Cyclen
\begin{gather*}
S_1 = \begin{pmatrix}9 & 0 & 8 & 4 & 3 & 5 & 2 & 1 & 7 & 6 \\ 1 & 0 & 8 & 4 & 9 & 5 & 2 & 3 & 7 & 6\end{pmatrix},\\
S_2 = \begin{pmatrix}1 & 0 & 8 & 4 & 9 & 5 & 2 & 3 & 7 & 6 \\ 1 & 6 & 8 & 0 & 8 & 5 & 2 & 3 & 4 & 7\end{pmatrix},\\
S_3 = \begin{pmatrix}1 & 6 & 8 & 0 & 9 & 5 & 2 & 3 & 4 & 7 \\ 1 & 6 & 5 & 0 & 9 & 2 & 8 & 3 & 4 & 7\end{pmatrix},
\end{gather*}
deren einfache sind
\begin{gather*}
\begin{pmatrix}9 & 3 & 1 \\ 1 & 9 & 3\end{pmatrix},\\
\begin{pmatrix}0 & 4 & 7 & 6 \\ 6 & 0 & 4 & 7\end{pmatrix},\\
\begin{pmatrix}8 & 5 & 2 \\ 5 & 2 & 8\end{pmatrix}.
\end{gather*}
Zum ersten Cyclus gehören also zwei, zum zweiten drei, zum dritten wieder zwei allgemeine Vertauschungen. Die Anzahl derselben ist somit $= 7$, und weil jede allgemeine Vertauschung nur in eine ungerade Zahl von einfachen aufgelöst werden kann, so ist die Klasse dieser Substitution die zweite.

$\eta$) Dagegen gehört die Substitution
\[
S = \begin{pmatrix}5 & 6 & 7 & 3 & 4 & 2 \\ 3 & 4 & 6 & 2 & 7 & 5\end{pmatrix},
\]
welche sich in zwei allgemeine Cyclen spaltet, denen die drei einfachen
\[
\begin{pmatrix}5 & 3 & 2 \\ 3 & 2 & 5\end{pmatrix} \quad \text{und} \quad \begin{pmatrix}6 & 4 & 7 \\ 4 & 7 & 6\end{pmatrix}
\]
entsprechen, zur ersten Hauptklasse, weil in den zwei allgemeinen Cyclen je drei Elemente mitspielen, so daſs dieselben zusammen durch $2 + 2 = 4$, d.\,i. eine gerade Anzahl allgemeiner Vertauschungen ersetzt werden können.

\Art{12}{12}{12. Classification der Substitution durch Abzählung der Derangements}\textit{Classification der Substitution durch Abzählung der Derangements.} Ein weiteres Mittel die Klasse einer Substitution $S$ zu bestimmen, liefert auch die Abzählung der Derangements in den beiden Permutationen von $S$. Es gilt nämlich der Satz:
\begin{quote}
\glqq Gehört eine Substitution der ersten Klasse an, so ist die Differenz der Derangements in der obern und untern Permutation eine gerade, gehört sie der zweiten Klasse an, eine ungerade Zahl.\grqq{}
\end{quote}

\Folio{15}Wir können diese Behauptung mit den bisherigen Kriterien leicht in Einklang bringen. Jede einfache Vertauschung an der obern Permutation hat nämlich eine Vermehrung oder Verminderung der Anzahl der Derangements um eine und nur eine Einheit zur Folge. Lässt sich nun die Substitution durch $p$ einfache Vertauschungen ersetzen, so wird auch die Zahl der Derangements bei successiver Anwendung dieser $p$ Operationen stetig um eine Einheit immer vermehrt oder vermindert. Die algebraische Summe dieser Aenderungen ist also gleichzeitig mit $p$ gerade oder ungerade; und damit ist die Behauptung erwiesen.

Um die Klasse zu charakterisiren, welcher eine Substitution angehört, führen wir die Gröſse $\varepsilon_S$ ein, welche wir den \Example{49}\textit{Modul} der Substitution nennen wollen. Wir bestimmen dann denselben so, daſs er, wenn $S$ der ersten Klasse angehört, den Werth $\varepsilon_S = +1$, im andern Falle den Werth $\varepsilon_S = -1$ habe.

Die oben erwähnte Methode der Klassenbestimmung wollen wir noch am vorletzten Beispiel von Nr.~\XR{11} erläutern.

Die gegebene Substitution ist:
\[
S = \begin{pmatrix} 9 & 0 & 8 & 4 & 3 & 5 & 2 & 1 & 7 & 6 \\ 1 & 6 & 5 & 0 & 9 & 2 & 8 & 3 & 4 & 7 \end{pmatrix}.
\]
Wir bestimmen zuerst durch die in (3) erwähnte Theilung die Anzahl der Derangements in der obern Permutation.

Trennen wir:
\[
(9\ 0\ 8\ 4\ 3 \mid 5\ 2\ 1\ 7\ 6),
\]
dann ist: (1.) die Zahl der Derangements vor dem Verticalstrich $4 + 2 + 1 = 7$; (2.) hinter demselben gleich $2 + 1 + 1 = 4$; (3.) die Zahl jener, welche die erste Gruppe in Bezug auf die zweite bildet, gleich $9 + 0 + 8 + 4 + 3 - \tfrac{5 \cdot 6}{2} = 8$; also die Summe aller $= 19$. Ebenso findet man die Zahl der Derangements in der untern Permutation $= 12$.
Die Differenz beider Anzahlen ist $7$, was mit der dort gefundenen Zahl allgemeiner Vertauschungen übereinstimmt. Die Substitution gehört also zur zweiten Klasse und hat somit den Modul $\varepsilon_S = -1$.

\SecMark{Begriff der Determinanten}\GSec{2}{Begriff der Determinanten.}

\Art{13}{13}{13. Verwendung der Substitutionen zur Herstellung aller Glieder einer Determinante}\textit{Verwendung der Substitutionen zur Herstellung aller Glieder einer Determinante.} Es seien gegeben die $n^2$ Elemente:
\[
a_{11}, a_{12}, \ldots a_{1n}; \ a_{21}, a_{22}, \ldots a_{2n}; \ \ldots a_{i1}, a_{i2} \ldots a_{ik} \ldots a_{in}; \ \ldots a_{n1}, a_{n2} \ldots a_{nn},
\]
die wir also durch \textit{zwei} angehängte Zeiger, \textit{\Example{21}Doppelindices} genannt, von einander unterscheiden wollen. Jeder Substitution, gebildet aus den
\Folio{16}$n$ einfachen Indices $1, 2, 3, \ldots n$, kann man ein Product $G$, gebildet aus $n$ Elementen $a_{ik}$ zuordnen, wie es die folgenden Beispiele lehren mögen.

$\alpha$) Sei $n = 6$; die 36 Elemente sind alsdann:
\[
a_{11}, a_{12} \ldots a_{16}; \ a_{21}, a_{22} \ldots a_{26}; \ \ldots a_{i1}, a_{i2} \ldots a_{i6}; \ \ldots a_{61}, a_{62} \ldots a_{66};
\]
ferner sei gegeben die Substitution
\[
S = \begin{pmatrix} 5 & 6 & 2 & 1 & 3 & 4 \\ 3 & 6 & 2 & 4 & 1 & 5 \end{pmatrix},
\]
mit dem Modul
\[
\varepsilon_S = -1,
\]
da die Differenz der Derangements $9 - 8 = 1$ ist. Wir lassen der Substitution $S$ das Product entsprechen
\[
G = -a_{53} a_{66} a_{22} a_{14} a_{31} a_{45}.
\]
Da die Doppelindices der ausgewählten Elemente $a_{ik}$ gerade die untereinander stehenden Zahlenpaare der Substitution $S$ sind, so ist klar, dass allen $N$ Ausdrücken für ein und dieselbe Substitution immer ein und dasselbe Product $G$ auf diese Art zugeordnet ist. Dasselbe hängt also lediglich von der Substitution ab und nicht von der speciellen Permutation, auf welche diese etwa angewendet wurde.

$\beta$) $n = 5$,
\[
S = \begin{pmatrix} 4 & 1 & 2 & 5 & 3 \\ 1 & 2 & 5 & 3 & 4 \end{pmatrix}, \ \text{also} \ \varepsilon_S = +1;
\]
daher $G = +a_{41} a_{12} a_{25} a_{53} a_{34}$.

$\gamma$) $n = 7$,
\[
S = \begin{pmatrix} 0 & 1 & 3 & 6 & 5 & 4 & 2 \\ 1 & 0 & 6 & 4 & 2 & 3 & 5 \end{pmatrix}, \ \text{also} \ \varepsilon_S = -1;
\]
daher $G = -a_{01} a_{10} a_{36} a_{64} a_{52} a_{43} a_{25}$.

Den beiden Hauptklassen der Substitutionen $S$ entsprechen also auch zwei Hauptklassen von Producten $G$, die erste mit positivem Vorzeichen, die zweite mit negativem. Die Aufgabe, alle Producte $G$ zu bilden, können wir lösen, indem wir zunächst alle Substitutionen $S$ bestimmen. Dabei können wir unter anderm entweder die gut geordnete Permutation als die obere wählen — das liefert eine erste Art die Substitutionen aufzustellen; oder aber sie als die untere verwenden — das liefert eine zweite Art.

Haben wir alsdann den Modul $\varepsilon_S$ jeder Substitution ermittelt, so ordnen wir endlich jeder das Product jener Elemente $a_{ik}$ zu, deren Doppelindices gerade die untereinander stehenden Zahlenpaare in $S$ bilden.

Wir wollen in den folgenden Beispielen die Producte $G$ für $n = 2$, $n = 3$, $n = 4$ berechnen, indem wir dabei die Substitutionen nach der ersten Art aufstellen.
\[
\FolioM{17}\alpha)\quad n = 2.
\qquad
\left\{
\begin{aligned}
&\text{Substitutionen:}\quad \begin{pmatrix}1 & 2\\ 1 & 2\end{pmatrix}, \quad \begin{pmatrix}1 & 2\\ 2 & 1\end{pmatrix}.\\[4pt]
&\text{Modul } \varepsilon_S\text{:} \qquad\quad {}+1, \qquad -1.\\[4pt]
&\text{Product } G\text{:} \qquad {}+a_{11}a_{22}, \qquad -a_{12}a_{21}.
\end{aligned}
\right.
\]

$\beta)$ \quad $n = 3.$
\[
\begin{aligned}
&\textit{Substitutionen:}\quad \begin{pmatrix}1&2&3\\1&2&3\end{pmatrix} \begin{pmatrix}1&2&3\\1&3&2\end{pmatrix} \begin{pmatrix}1&2&3\\2&1&3\end{pmatrix} \begin{pmatrix}1&2&3\\2&3&1\end{pmatrix} \begin{pmatrix}1&2&3\\3&1&2\end{pmatrix} \begin{pmatrix}1&2&3\\3&2&1\end{pmatrix}.\\
&\textit{Modul } \varepsilon_S\textit{:}\qquad {}+1 \qquad -1 \qquad -1 \qquad {}+1 \qquad {}+1 \qquad -1.\\
&\textit{Producte } G\textit{:}\quad {}+a_{11}a_{22}a_{33}, \quad -a_{11}a_{23}a_{32}, \quad -a_{12}a_{21}a_{33}, \quad {}+a_{12}a_{23}a_{31},\\
&\hphantom{\textit{Producte } G\textit{:}}\quad {}+a_{13}a_{21}a_{32}, \quad -a_{13}a_{22}a_{31}.
\end{aligned}
\]

\Needspace*{31\baselineskip}$\gamma)$ \quad $n = 4.$
\begin{center}
\begin{tabular}{c|c|l||c|c|l}
Substit. & Modul & Product $G_i$ & Substit. & Modul & Product $G_i$ \\
\hline
$\begin{pmatrix}1&2&3&4\\1&2&3&4\end{pmatrix}$ & $+1$ & $+a_{11}a_{22}a_{33}a_{44}$ & $\begin{pmatrix}1&2&3&4\\3&1&2&4\end{pmatrix}$ & $+1$ & $+a_{13}a_{21}a_{32}a_{44}$ \\[8pt]
$\begin{pmatrix}1&2&3&4\\1&2&4&3\end{pmatrix}$ & $-1$ & $-a_{11}a_{22}a_{34}a_{43}$ & $\begin{pmatrix}1&2&3&4\\3&1&4&2\end{pmatrix}$ & $-1$ & $-a_{13}a_{21}a_{34}a_{42}$ \\[8pt]
$\begin{pmatrix}1&2&3&4\\1&3&2&4\end{pmatrix}$ & $-1$ & $-a_{11}a_{23}a_{32}a_{44}$ & $\begin{pmatrix}1&2&3&4\\3&2&1&4\end{pmatrix}$ & $-1$ & $-a_{13}a_{22}a_{31}a_{44}$ \\[8pt]
$\begin{pmatrix}1&2&3&4\\1&3&4&2\end{pmatrix}$ & $+1$ & $+a_{11}a_{23}a_{34}a_{42}$ & $\begin{pmatrix}1&2&3&4\\3&2&4&1\end{pmatrix}$ & $+1$ & $+a_{13}a_{22}a_{34}a_{41}$ \\[8pt]
$\begin{pmatrix}1&2&3&4\\1&4&2&3\end{pmatrix}$ & $+1$ & $+a_{11}a_{24}a_{32}a_{43}$ & $\begin{pmatrix}1&2&3&4\\3&4&1&2\end{pmatrix}$ & $+1$ & $+a_{13}a_{24}a_{31}a_{42}$ \\[8pt]
$\begin{pmatrix}1&2&3&4\\1&4&3&2\end{pmatrix}$ & $-1$ & $-a_{11}a_{24}a_{33}a_{42}$ & $\begin{pmatrix}1&2&3&4\\3&4&2&1\end{pmatrix}$ & $-1$ & $-a_{13}a_{24}a_{32}a_{41}$ \\[8pt]
\hline
$\begin{pmatrix}1&2&3&4\\2&1&3&4\end{pmatrix}$ & $-1$ & $-a_{12}a_{21}a_{33}a_{44}$ & $\begin{pmatrix}1&2&3&4\\4&1&2&3\end{pmatrix}$ & $-1$ & $-a_{14}a_{21}a_{32}a_{43}$ \\[8pt]
$\begin{pmatrix}1&2&3&4\\2&1&4&3\end{pmatrix}$ & $+1$ & $+a_{12}a_{21}a_{34}a_{43}$ & $\begin{pmatrix}1&2&3&4\\4&1&3&2\end{pmatrix}$ & $+1$ & $+a_{14}a_{21}a_{33}a_{42}$ \\[8pt]
$\begin{pmatrix}1&2&3&4\\2&3&1&4\end{pmatrix}$ & $+1$ & $+a_{12}a_{23}a_{31}a_{44}$ & $\begin{pmatrix}1&2&3&4\\4&2&1&3\end{pmatrix}$ & $+1$ & $+a_{14}a_{22}a_{31}a_{43}$ \\[8pt]
$\begin{pmatrix}1&2&3&4\\2&3&4&1\end{pmatrix}$ & $-1$ & $-a_{12}a_{23}a_{34}a_{41}$ & $\begin{pmatrix}1&2&3&4\\4&2&3&1\end{pmatrix}$ & $-1$ & $-a_{14}a_{22}a_{33}a_{41}$ \\[8pt]
$\begin{pmatrix}1&2&3&4\\2&4&1&3\end{pmatrix}$ & $-1$ & $-a_{12}a_{24}a_{31}a_{43}$ & $\begin{pmatrix}1&2&3&4\\4&3&1&2\end{pmatrix}$ & $-1$ & $-a_{14}a_{23}a_{31}a_{42}$ \\[8pt]
$\begin{pmatrix}1&2&3&4\\2&4&3&1\end{pmatrix}$ & $+1$ & $+a_{12}a_{24}a_{33}a_{41}$ & $\begin{pmatrix}1&2&3&4\\4&3&2&1\end{pmatrix}$ & $+1$ & $+a_{14}a_{23}a_{32}a_{41}$ \\[8pt]
\end{tabular}
\end{center}

\Art{14}{14}{14. Definition der Determinante}\textit{Definition der Determinante.} Man nennt nun die Summe aller Producte $G$, welche sich auf diese Weise durch die Substitutionen von $n$ Indices bilden lassen: die \Example{16}Determinante des Systemes der $n^2$
\Folio{18}Elemente $a_{ik}$. Eine solche Determinante, die wir mit $\Delta$ bezeichnen wollen, ist also dargestellt in dem Ausdrucke
\weq{1}{\Delta = \sum_{i=1}^{i=N} G_i,}
wobei die $G_i$ in der Weise gewonnen werden, daſs man zuerst alle möglichen Substitutionen der $n$ Indices bildet, den zugehörigen Modul bestimmt, und nun jeder Substitution das entsprechende $G$ zuordnet.

Statt nun aber eine Determinante durch die in (1) angegebene Summe auszudrücken, wählt man meist die folgende Schreibweise
\weq{2}{\Delta = \begin{vmatrix} a_{11} & a_{12} & a_{13} & \ldots & a_{1n} \\ a_{21} & a_{22} & \hdotsfor{2} & a_{2n} \\ a_{31} & \hdotsfor{4} \\ \hdotsfor{5} \\ \hdotsfor{5} \\ a_{n1} & a_{n2} & \hdotsfor{2} & a_{nn} \end{vmatrix}.}
So ist die Determinante der in Beispiel 4 des vorigen Absatzes entwickelten \Example{35}Glieder gegeben durch
\weq{3}{\Delta = \begin{vmatrix} a_{11} & a_{12} & a_{13} & a_{14} \\ a_{21} & a_{22} & a_{23} & a_{24} \\ a_{31} & a_{32} & a_{33} & a_{34} \\ a_{41} & a_{42} & a_{43} & a_{44} \end{vmatrix} = \Sigma G_i.}
Der rechts befindliche Ausdruck ist nur ein Schema, eine Form für die Anordnung der Elemente, und als solche Form belegen wir sie nicht mit dem Namen Determinante, sondern mit dem Namen \Example{48}\textit{Matrix}. Den wirklichen Werth derselben stellt dann der Ausdruck
\weq{1}{\Delta = \Sigma G_i}
dar. Es ist nicht nöthig, dass in einem solchen Schema stets ebenso viele horizontale \Example{75}Zeilen von Elementen auftreten als verticale Reihen (\Example{8}Colonnen). So kann man auch die Matrix bilden
\[
\begin{vmatrix} a_{11} & a_{12} & \hdotsfor{2} & a_{1n} \\ a_{21} & a_{22} & \hdotsfor{2} & a_{2n} \\ \hdotsfor{5} \\ a_{m2} & a_{m1} & \hdotsfor{2} & a_{mn} \end{vmatrix}
\]
wo $m \lessgtr n$ ist; in ihr ordnen die Elemente sich in $n$ Reihen, dagegen in $m$ Zeilen. In diesem Fall aber repräsentirt die Matrix keinen numerischen Werth, während, wenn die Zahl der Zeilen mit denen der Colonnen übereinstimmt, dieselbe einen solchen besitzt, den man mittels der Summe (1) darstellen kann. Die Producte $G_i$ nennt man Glieder,
\Folio{19}ihre Factoren $a_{ik}$ \Example{24}Elemente der Determinante. Der erste Index eines solchen Elementes zeigt an, welcher Zeile, der zweite, welcher Vertical-Reihe oder Colonne es angehört. Man sagt, die Determinante ist $n$-\Example{53}gliedrig oder $n^{\mathrm{ter}}$ Ordnung, so bald sie $n^2$ Elemente besitzt.

\Art{15}{15}{15. Berechnung des Werthes einer Determinante aus ihrer Matrix}\textit{Berechnung des Werthes einer Determinante aus ihrer Matrix.} Ist eine Matrix von $n$ Zeilen und $n$ Colonnen gegeben, so fragt sich, wie bestimmt man daraus den Werth derselben, also die zugehörige Determinante, d.\,h. wie findet man die einzelnen Glieder $G_i$ einer solchen Summe
\weq{1}{\Delta = \Sigma G_i.}
Nun sieht man aber leicht — man vergleiche z.\,B. die 24 Glieder im Beispiel $\gamma)$ Nr.~\XR{13} — dass, weil einmal alle ersten Indices der $n$ Elemente eines Gliedes von einander verschieden sind, dann aber, weil auch keine zwei der zweiten Indices in einem Gliede übereinstimmen, jede Zeile und jede Colonne nur durch ein einziges Element in einem Gliede vertreten sein kann. Also hat man das Gesetz: Jedes Glied enthält ein und nur ein Element jeder Zeile und jeder Colonne, und wir erhalten also alle $G_i$, wenn wir sämmtliche Producte bilden, in denen dieses Gesetz beachtet ist. Wir haben aber bereits in Nr.~\XR{13} gesehen, wie man systematisch zu diesen Producten gelangen kann, und können nach dieser an den Beispielen $\alpha)$, $\beta)$, $\gamma)$ entwickelten Methode direct die Summe aller Glieder einer Determinante schematisch anschreiben. Es ist also:
\GTag{$\alpha$)}{\Delta_2 = \begin{vmatrix} a_{11} & a_{12} \\ a_{21} & a_{22} \end{vmatrix} = \sum_{i=1}^{i=2!} \pm G_i = a_{11}a_{22} - a_{12}a_{21},}
wenn wir die Glieder aus solchen Substitutionen ableiten, bei denen die gut geordnete Permutation sich oben befindet; oder:
\[
= a_{11}a_{22} - a_{21}a_{12},
\]
wenn bei den entsprechenden Substitutionen die gut geordnete Permutation unten ist.
\begin{gather*}
\Delta_3 = \begin{vmatrix} a_{11} & a_{12} & a_{13} \\ a_{21} & a_{22} & a_{23} \\ a_{31} & a_{32} & a_{33} \end{vmatrix} \tag*{$\beta$)}\\
\begin{aligned}
&= \sum_{i=1}^{i=3!} \pm G_i = {}+a_{11}a_{22}a_{33} - a_{11}a_{23}a_{32} - a_{12}a_{21}a_{33}\\
&\hphantom{= \sum_{i=1}^{i=3!} \pm G_i =} {}+a_{12}a_{23}a_{31} + a_{13}a_{21}a_{32} - a_{13}a_{22}a_{31},
\end{aligned}
\end{gather*}
oder
\[
\begin{aligned}
&= {}+a_{11}a_{22}a_{33} - a_{11}a_{32}a_{23} - a_{21}a_{12}a_{33}\\
&\hphantom{=} {}+a_{21}a_{32}a_{13} + a_{31}a_{12}a_{23} - a_{31}a_{22}a_{13},
\end{aligned}
\]
\Folio{20}wo wieder in der ersten Summe Substitutionen mit geordneter Permutation oben, in der zweiten Summe solche mit gutgeordneten Permutanten benutzt wurden.
\GTag{$\gamma$)}{\Delta_4 = \begin{vmatrix} a_{11} & a_{12} & a_{13} & a_{14} \\ a_{21} & a_{22} & a_{23} & a_{24} \\ a_{31} & a_{32} & a_{33} & a_{34} \\ a_{41} & a_{42} & a_{43} & a_{44} \end{vmatrix} = \sum_{i=1}^{i=4!=24} \pm G_i.}
Die Glieder dieser Summe, nach der ersten Art ermittelt, sind bereits in Beispiel $\gamma)$ Nr.~\XR{13} angegeben.

Wir wollen sie hier noch in der Gestalt geben, wie sie die zweite Art liefert. Man erhält:
\[
\begin{aligned}
\Delta_4 = \Sigma \pm G_i &= a_{11}a_{22}a_{33}a_{44} - a_{21}a_{12}a_{33}a_{44} + a_{31}a_{12}a_{23}a_{44} - a_{41}a_{12}a_{23}a_{34}\\
&- a_{11}a_{22}a_{43}a_{34} + a_{21}a_{12}a_{43}a_{34} - a_{31}a_{12}a_{43}a_{24} + a_{41}a_{12}a_{33}a_{24}\\
&- a_{11}a_{32}a_{23}a_{44} + a_{21}a_{32}a_{13}a_{44} - a_{31}a_{22}a_{13}a_{44} + a_{41}a_{22}a_{13}a_{34}\\
&+ a_{11}a_{32}a_{43}a_{24} - a_{21}a_{32}a_{43}a_{14} + a_{31}a_{22}a_{34}a_{14} - a_{41}a_{22}a_{33}a_{14}\\
&+ a_{11}a_{42}a_{23}a_{34} - a_{21}a_{24}a_{31}a_{43} + a_{31}a_{42}a_{13}a_{24} - a_{41}a_{32}a_{13}a_{24}\\
&- a_{11}a_{42}a_{33}a_{24} + a_{21}a_{24}a_{33}a_{41} - a_{31}a_{42}a_{23}a_{14} + a_{41}a_{32}a_{23}a_{14}.
\end{aligned}
\]
Dabei sind die Glieder, welche der nämlichen Permutationsklasse angehören, immer unter einander geschrieben.

Mit Hilfe dieser Formeln $\alpha)$, $\beta)$, $\gamma)$ können wir nun leicht den Werth einer 2-, 3- oder 4gliederigen Determinante bestimmen.

\textit{Beispiele:}

1.\quad $\Delta = \begin{vmatrix} 3 & 5 \\ 6 & 12 \end{vmatrix} = 3\cdot 12 - 6\cdot 5 = 6.$

2.\quad $\Delta = \begin{vmatrix} 4 & 1 \\ 0 & 2 \end{vmatrix} = 4\cdot 2 - 1\cdot 0 = 8.$

3.\quad $\Delta = \begin{vmatrix} 0 & 3 \\ 6 & 1 \end{vmatrix} = 0 - 18 = -18.$

4.\quad $\begin{aligned}[t]
\Delta = \begin{vmatrix} 2 & 4 & 1 \\ 5 & 1 & -3 \\ 4 & 6 & 7 \end{vmatrix} &= 2\cdot 1\cdot 7 - (-2\cdot 3\cdot 6) - 5\cdot 4\cdot 7\\
&+ 5\cdot 6\cdot 1 + (4\cdot 4\cdot{-3}) - 4\cdot 1\cdot 1 = 14\\
&+ 36 - 140 + 30 - 48 - 4 = -112.
\end{aligned}$

5.\quad $\Delta = \begin{vmatrix} 1 & 0 & -2 \\ 0 & 3 & 5 \\ 2 & 4 & 4 \end{vmatrix} = 1\cdot 3\cdot 4 - 1\cdot 4\cdot 5 + 2\cdot 3\cdot 2 = {}+4.$

6.\quad $\displaystyle \Delta = \begin{vmatrix} 3 & 1 & 1 & 2 \\ 1 & 5 & 0 & 3 \\ 2 & -2 & 1 & 6 \\ 0 & 4 & -5 & 3 \end{vmatrix}$
\[
\FolioM{21}\begin{array}{@{}c@{\;}r@{\quad}c@{\;}r@{\quad}c@{\;}r@{\quad}c@{\;}r@{}}
=&3\cdot 5\cdot 1\cdot 3 &-&1\cdot 1\cdot 1\cdot 3 &+&2\cdot 1\cdot 0\cdot 3 &-&0\cdot 1\cdot 0\cdot 6\\
-&3\cdot 5\cdot{-5}\cdot 6 &+&1\cdot 1\cdot{-5}\cdot 6 &-&2\cdot 1\cdot{-5}\cdot 3 &+&0\cdot 1\cdot 1\cdot 3\\
-&3\cdot{-2}\cdot 0\cdot 3 &+&1\cdot{-2}\cdot 1\cdot 3 &-&2\cdot 5\cdot 1\cdot 3 &+&0\cdot 5\cdot 1\cdot 6\\
+&3\cdot{-2}\cdot{-5}\cdot 3 &-&1\cdot{-2}\cdot{-5}\cdot 2 &+&2\cdot 5\cdot{-5}\cdot 2 &-&0\cdot 5\cdot 1\cdot 2\\
+&3\cdot 4\cdot 0\cdot 6 &-&1\cdot 4\cdot 1\cdot 6 &+&2\cdot 4\cdot 1\cdot 3 &-&0\cdot{-2}\cdot 1\cdot 3\\
-&3\cdot 4\cdot 1\cdot 3 &+&1\cdot 4\cdot 1\cdot 2 &-&2\cdot 4\cdot 0\cdot 2 &+&0\cdot{-2}\cdot 0\cdot 2\\
=&\multicolumn{7}{@{}l@{}}{45 + 450 + 90 - 36 - 3 - 30 - 6 - 20 - 24 + 8}\\
&\multicolumn{7}{@{}l@{}}{{}+ 30 - 30 - 100 + 24 = 647 - 249 = 398.}
\end{array}
\]

7.\quad $\displaystyle \Delta = \begin{vmatrix} 1 & 2 & 3 & 4\\ 0 & 1 & 2 & 3\\ 0 & 5 & 1 & 2\\ 0 & 0 & 2 & 1 \end{vmatrix}
\begin{aligned}[t]&= 1\cdot 1\cdot 1\cdot 1 - 1\cdot 1\cdot 2\cdot 2 - 1\cdot 5\cdot 2\cdot 1\\ &{}+ 1\cdot 5\cdot 2\cdot 3 = 1 - 4 - 10 + 30 = 17.\end{aligned}$

\Art{16}{16}{16. Methode zur Aufstellung von Lehrsätzen über Determinanten}\textit{Methode zur Aufstellung von Lehrsätzen über Determinanten.} Diese Art der Werthbestimmung einer Determinante ist indess im Allgemeinen noch ziemlich mühevoll. Zahlreiche Determinantenlehrsätze werden den Weg wesentlich abkürzen. Um aber zu diesen Lehrsätzen über Determinanten zu gelangen, werden wir stets zwei Matrices von derselben Elementenzahl
\[
\Delta = \begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1n}\\
a_{21} & a_{22} & \hdotsfor{2} & a_{2n}\\
a_{31} & \hdotsfor{4}\\
\hdotsfor{5}\\
a_{n1} & a_{n2} & \hdotsfor{2} & a_{nn}
\end{vmatrix}
\quad\text{und}\quad
D = \begin{vmatrix}
b_{11} & b_{12} & b_{13} & \ldots & b_{1n}\\
b_{21} & b_{22} & \hdotsfor{2} & b_{2n}\\
b_{31} & \hdotsfor{4}\\
\hdotsfor{5}\\
b_{n1} & b_{n2} & \hdotsfor{2} & b_{nn}
\end{vmatrix}
\]
vergleichen. Beziehungen zwischen den einzelnen Elementen $a_{ik}$ und $b_{ik}$, werden sodann auch Veranlassung geben zu einer Relation zwischen den Determinanten $\Delta$ und $D$ selbst.

\Art{17}{17}{17. Die Transposition}\textit{Die Transposition.} Setzen wir fest, dass die Elemente in $D$ und $\Delta$ durch die Bedingung $a_{ik}=b_{ki}$ mit einander verknüpft seien, also dass z.\,B. für $n=3$ die 9 Relationen bestehen:
\[
\begin{aligned}
&a_{11}=b_{11}, \quad a_{12}=b_{21}, \quad a_{13}=b_{31}; \quad a_{21}=b_{12}, \quad a_{22}=b_{22}, \quad a_{32}=b_{23};\\
&a_{31}=b_{13}, \quad a_{32}=b_{23}, \quad a_{33}=b_{33},
\end{aligned}
\]
so lässt sich die Frage stellen: In welcher Beziehung stehen dann die Werthe $\Delta$ und $D$?

Um dieselbe zu erkennen, bilde ich einmal alle Glieder $G_i$ von $\Delta$, indem ich die Substitutionen zu Grunde lege mit gut geordneter Permutation oben; also für $n=3$ die Substitutionen:
\[
\begin{pmatrix}1&2&3\\1&2&3\end{pmatrix}, \quad
\begin{pmatrix}1&2&3\\1&3&2\end{pmatrix}, \quad
\begin{pmatrix}1&2&3\\2&1&3\end{pmatrix}, \quad
\begin{pmatrix}1&2&3\\2&3&1\end{pmatrix}, \quad
\begin{pmatrix}1&2&3\\3&1&2\end{pmatrix}, \quad
\begin{pmatrix}1&2&3\\3&2&1\end{pmatrix};
\]
\Folio{22}und folglich die Glieder $G_i$:
\[
\begin{gathered}
{}+a_{11}a_{22}a_{33}, \quad -a_{11}a_{23}a_{32}, \quad -a_{12}a_{21}a_{33}, \quad +a_{12}a_{23}a_{31},\\
{}+a_{13}a_{21}a_{32}, \quad -a_{13}a_{22}a_{31}.
\end{gathered}
\]
Sodann stelle ich die Glieder $\overline{G_i}$ von $\Delta$ auf unter Benützung der Substitutionen, welche die gut geordneten Permutationen unten haben; also die Substitutionen:
\[
\begin{pmatrix}1&2&3\\1&2&3\end{pmatrix}, \quad
\begin{pmatrix}1&3&2\\1&2&3\end{pmatrix}, \quad
\begin{pmatrix}2&1&3\\1&2&3\end{pmatrix}, \quad
\begin{pmatrix}2&3&1\\1&2&3\end{pmatrix}, \quad
\begin{pmatrix}3&1&2\\1&2&3\end{pmatrix}, \quad
\begin{pmatrix}3&2&1\\1&2&3\end{pmatrix},
\]
und folglich die Glieder $\overline{G_i}$:
\[
\begin{gathered}
{}+b_{11}b_{22}b_{33}, \quad -b_{11}b_{32}b_{23}, \quad -b_{21}b_{12}b_{33}, \quad +b_{21}b_{32}b_{13},\\
{}+b_{31}b_{12}b_{23}, \quad -b_{31}b_{22}b_{13}.
\end{gathered}
\]
Setzt man aber in diese Reihe der Glieder $\overline{G_i}$ die Werthe der $b_{ki}=a_{ik}$ ein, so stimmt dieselbe im Modul wie in den Doppelindices der Elemente gerade mit der Reihe der Glieder $G_i$ überein, und es ist daher nothwendig
\weq{1}{\sum_1^6 G_i = \sum_1^6 \overline{G_i}.}
Genau dieselbe Uebereinstimmung beider Reihen der $G_i$ und $\overline{G_i}$ hinsichtlich der Aufeinanderfolge dieser Glieder, ihrer Modul und der Doppelindices ihrer Elemente liefert diese Methode auch im allgemeinen Falle, d.\,h. es ist
\weq{2}{\sum_1^N G_i = \sum_1^N \overline{G_i}.}
Trägt man nun aber auch in die Matrix der Determinante $D$ die aus den $n^2$ Relationen sich bietenden Werthe von $b_{ik}$ ein, so kommt:
\[
D = \begin{vmatrix}
a_{11} & a_{21} & a_{31} & a_{41} & \ldots & a_{n1}\\
a_{12} & a_{22} & a_{32} & \hdotsfor{2} & a_{n2}\\
a_{13} & a_{23} & \hdotsfor{4}\\
\hdotsfor{6}\\
a_{1n} & a_{2n} & \hdotsfor{3} & a_{nn}
\end{vmatrix}.
\]
Vergleicht man diese Matrix mit der Matrix der Determinante
\[
\Delta = \begin{vmatrix}
a_{11} & a_{12} & a_{13} & a_{14} & \ldots & a_{1n}\\
a_{21} & a_{22} & a_{23} & \hdotsfor{2} & a_{2n}\\
a_{31} & a_{32} & \hdotsfor{4}\\
\hdotsfor{6}\\
a_{n1} & a_{n2} & \hdotsfor{3} & a_{nn}
\end{vmatrix}
\]
so erkennt man, dass nur die in der Diagonale dieses Schemas befind\Folio{23}lichen Elemente $a_{11}a_{22}\ldots a_{nn}$ ihre alten Plätze behalten haben, während alle übrigen an solchen Stellen in $D$ stehen, die man aus ihrer alten Lage dadurch erhält, dass man die Matrix von $\Delta$ um ihre erste Diagonale $a_{11}a_{22}\ldots a_{nn}$ umklappt. Dabei sind also die Colonnen zu Zeilen, die Zeilen zu Colonnen geworden, und eine solche Vertauschung der Elemente einer Matrix nennt man \Example{69}\textit{Transposition} der Matrix. Also hat man in Verbindung mit Gleichung (1) den Satz:
\begin{quote}
\textit{\glqq Der Werth einer Determinante ändert sich nicht, wenn man ihre Matrix transponirt.\grqq{}}
\end{quote}

\textit{Beispiele:}

1.\quad $\displaystyle \Delta = \begin{vmatrix}3 & 5\\6 & 12\end{vmatrix} = \begin{vmatrix}3 & 6\\5 & 12\end{vmatrix} = 3\cdot 12 - 5\cdot 6 = 6.$

2. Transponirt man die 4. Determinante unter den Beispielen zu Nr.~\XR{15}, so findet man
\[
\Delta = \begin{vmatrix} 2 & 5 & 4\\ 4 & 1 & 6\\ 1 & -3 & 7 \end{vmatrix} = -112.
\]

3.\quad $\displaystyle \Delta = \begin{vmatrix} a & b & c & d\\ 0 & e & f & g\\ p & q & r & s\\ 0 & u & v & w \end{vmatrix}
\begin{aligned}[t]
&= aerw - aevs - aqfw + aqvg\\
&{}+ aufs - aurg + pbfw - pbvg\\
&{}- pecw + pevd + pucg - pufd.
\end{aligned}$

\noindent Ganz ebenso liefert aber
\[
\Delta = \begin{vmatrix} a & 0 & p & 0\\ b & e & q & u\\ c & b & r & v\\ d & g & s & w \end{vmatrix}
\begin{aligned}[t]
&= aerw - aesv - afqw + afsu\\
&{}+ agqv - agur + bfpw - bpvg\\
&{}- cepw + cgpu + depv - dfpu.
\end{aligned}
\]

\Art{18}{18}{18. Andere übersichtliche Bezeichnungen für eine Determinante}\textit{Andere übersichtliche Bezeichnungen für eine Determinante.} Die Elemente der \textit{ersten Diagonale} $a_{11}, a_{22}, a_{33}\ldots a_{nn}$ behalten bei der Transposition, wie schon erwähnt, ihre Stellen bei. Sie bilden ein ausgezeichnetes Glied in der Summe $\Sigma G_i$, das man nach der Stellung seiner Elemente in der Matrix \textit{\Example{17}Diagonalglied} oder auch \textit{Hauptglied} nennt, aus dem alle andern Glieder durch Permutation aller ersten, oder auch der zweiten Indices abgeleitet werden können. Man schreibt daher eine Determinante auch in der Form
\[
\Delta = \Sigma \pm a_{11}a_{22}a_{33}\cdots a_{nn}.
\]
Häufig macht man auch noch von einer andern Schreibweise Gebrauch, die gleichfalls in einer Auszeichnung des Diagonalgliedes beruht und insbesondere dann angewendet wird, wenn die Elemente einer Matrix
\Folio{24}nicht durch Doppelindices, sondern durch einfache auseinandergehalten sind, dafür aber an Stelle eines zweiten Index ein anderer Buchstabe getreten ist.

So bezeichnet man die Determinanten
\[
\Delta_1 = \begin{vmatrix} a_1 & a_2\\ b_1 & b_2 \end{vmatrix}
\]
mit Rücksicht auf ihre Diagonale durch $\Delta = (a_1 b_2)$,
\[
\Delta_2 = \begin{vmatrix} a_1 & a_2 & a_3\\ b_1 & b_2 & b_3\\ c_1 & c_2 & c_3 \end{vmatrix}
\]
mit $\Delta = (a_1 b_2 c_3)$.

Kann kein Missverständniss eintreten, so lässt man selbst die einfachen Indices weg, und schreibt beispielsweise statt
\[
\Delta = \begin{vmatrix} a_1 & a_2\\ b_1 & b_2 \end{vmatrix} = a_1 b_2 - b_1 a_2,
\]
einfach
\[
\Delta = (ab).
\]

\Art{19}{19}{19. Vertauschung zweier Zeilen}\textit{Vertauschung zweier Zeilen.} Seien wieder die beiden Determinanten $\Delta$ und $D$ gegeben; zwischen den Elementen sollen alsdann die $n^2$ Relationen bestehen:
\begin{gather*}
1)\ \begin{cases} a_{1i} = b_{2i},\\ a_{2i} = b_{1i}, \end{cases}\\
2)\quad a_{ik} = b_{ik}, \ i>2,
\end{gather*}
d.\,h. es soll sein z.\,B. für $n=3$
\begin{gather*}
1)\quad a_{11} = b_{21}, \quad a_{12} = b_{22}, \quad a_{13} = b_{23};\\
2)\quad a_{21} = b_{11}, \quad a_{22} = b_{12}, \quad a_{23} = b_{13};\\
3)\quad a_{31} = b_{31}, \quad a_{32} = b_{32}, \quad a_{33} = b_{33}.
\end{gather*}

Wir bilden wiederum sowohl die Glieder $G_i$ als die $\overline{G_i}$, und zwar die $G_i$ unter Zugrundelegung der Substitutionen, deren obere Permutation die gut geordnete ist, die $\overline{G_i}$ aber durch Substitutionen, deren obere Permutation aus der gut geordneten durch die einfache Vertauschung (1 2) hervorgeht. So ist also in unserm Beispiel für $n=3$ die Substitutionenreihe für die Glieder $G_i$:
\[
\begin{pmatrix}1&2&3\\1&2&3\end{pmatrix}, \quad
\begin{pmatrix}1&2&3\\1&3&2\end{pmatrix}, \quad
\begin{pmatrix}1&2&3\\2&1&3\end{pmatrix}, \quad
\begin{pmatrix}1&2&3\\2&3&1\end{pmatrix}, \quad
\begin{pmatrix}1&2&3\\3&1&2\end{pmatrix}, \quad
\begin{pmatrix}1&2&3\\3&2&1\end{pmatrix},
\]
für die Glieder $\overline{G_i}$:
\[
\begin{pmatrix}2&1&3\\1&2&3\end{pmatrix}, \quad
\begin{pmatrix}2&1&3\\1&3&2\end{pmatrix}, \quad
\begin{pmatrix}2&1&3\\2&1&3\end{pmatrix}, \quad
\begin{pmatrix}2&1&3\\2&3&1\end{pmatrix}, \quad
\begin{pmatrix}2&1&3\\3&1&2\end{pmatrix}, \quad
\begin{pmatrix}2&1&3\\3&2&1\end{pmatrix}.
\]
\Folio{25}Bestimmt man nun zu jeder Substitution den Modul und bildet hierauf die entsprechenden Glieder $G_i$ und $\overline{G}_i$, so bemerkt man, dass immer nur die beiden ersten Factoren $a_{ik}$, bezw. $b_{ik}$ in ihren Doppelindices von einander abweichen bei je zwei Gliedern $G_i$ und $\overline{G}_i$, welche dieselbe Permutation der zweiten Indices haben, und dass, weil die Anfangssubstitutionen schon verschiedene Moduln haben und alle späteren durch die nämliche Anzahl einfacher Vertauschungen entstehen, die Vorzeichen je zweier solcher Glieder entgegengesetzt sein müssen. So sind in unserm Beispiel die Glieder
\[
\begin{aligned}
G_i &= + a_{11} a_{22} a_{33}, - a_{11} a_{23} a_{32}, - a_{12} a_{21} a_{33}, + a_{12} a_{21} a_{31}, \\
&\quad - a_{13} a_{21} a_{32}, + a_{13} a_{22} a_{31}, \\
\overline{G}_i &= - b_{21} b_{12} b_{33}, + b_{21} b_{13} b_{32}, + b_{22} b_{11} b_{33}, - b_{22} b_{13} b_{31}, \\
&\quad + b_{23} b_{11} b_{32}, - b_{33} b_{12} b_{31}.
\end{aligned}
\]
Trägt man aber in die Reihe der $\overline{G}_i$ die Werthe der $b_{ik}$ gemäss den Bedingungen ein, so erhalten gerade die beiden ersten Factoren jedes Gliedes $\overline{G}_i$ gleichfalls dieselben Doppelindices, wie die entsprechenden Glieder $G_i$, nur die entgegengesetzten Vorzeichen bleiben; nach dieser Substitution besteht also allgemein die Relation
\[
G_i = - \overline{G}_i,
\]
und folglich auch
\[
\sum G_i = - \sum \overline{G}_i,
\]
oder
\[
\Delta = - D.
\]
Ersetzt man nun aber auch in der Matrix $D$ die Elemente $b_{ik}$ durch ihre entsprechenden Elemente $a_{ik}$, so entsteht eine neue Matrix, die sich von der Matrix zu $\Delta$ nur dadurch unterscheidet, dass die erste Zeile mit der zweiten vertauscht ist. Während also in unserm Beispiele
\[
\Delta = \begin{vmatrix} a_{11} & a_{12} & a_{13} \\ a_{21} & a_{22} & a_{23} \\ a_{31} & a_{32} & a_{33} \end{vmatrix}
\]
ist, wird
\[
D = \begin{vmatrix} a_{21} & a_{22} & a_{23} \\ a_{11} & a_{12} & a_{13} \\ a_{31} & a_{32} & a_{33} \end{vmatrix}.
\]
Wir sehen also: \glqq Vertauscht man in einer Matrix die erste mit der zweiten Zeile, so ändert die Determinante ihr Vorzeichen.\grqq{} Ebenso kann man aber zeigen, dass die Vertauschung zweier beliebiger Zeilen, oder mit Rücksicht auf den ersten Lehrsatz (16) zweier beliebiger Colonnen die nämliche Wirkung haben muss. Daher der Lehrsatz:
\begin{quote}
\Folio{26}\textit{\glqq Vertauscht man in einer Matrix zwei beliebige Zeilen, oder zwei beliebige Colonnen, so ändert der Werth der zugehörigen Determinante nur das Vorzeichen.\grqq{}}
\end{quote}

Beispiel 1:
\[
\Delta = \begin{vmatrix} p & q & r \\ x & y & z \\ a & b & c \end{vmatrix} = pyc - pbz - xqc + xbr + aqz - ayr,
\]
dagegen:
\[
D = \begin{vmatrix} p & q & r \\ a & b & c \\ x & y & z \end{vmatrix} = pbz - pyc - aqz + ayz + xqc - xbr = - \Delta.
\]

Beispiel 2:
\[
\Delta = \begin{vmatrix} A & 0 & 0 & D \\ 0 & F & G & 0 \\ 0 & H & J & C \\ M & 0 & B & L \end{vmatrix} = AFJL - AFBC - AHGL - MFJD + MHGD.
\]
Dagegen:
\[
D = \begin{vmatrix} A & 0 & 0 & D \\ 0 & G & F & 0 \\ 0 & J & H & C \\ M & B & 0 & L \end{vmatrix} = AGHL - AFJL + AFBC + MFJD - MHGD = - \Delta.
\]

\textit{Zusatz: \glqq Besitzt die Matrix zwei \Example{59}gleiche Reihen oder Zeilen, so ist der Werth der zugehörigen Determinante Null.\grqq{}} Denn wenn man die beiden gleichen Zeilen oder Reihen vertauscht, so muss die Determinante ihr Zeichen ändern; die Matrix von $\Delta$ ändert sich aber nicht; folglich ist einmal $\Delta = + D$, nach der Vertauschung aber auch $\Delta = - D$; also $2 \Delta = 0$, oder $\Delta = 0$.

\Art{20}{20}{20. Iteration der Vertauschungen zweier Zeilen oder Colonnen}\textit{Iteration der Vertauschungen zweier Zeilen oder Colonnen.} Wenn man nun eine Reihe von Vertauschungen an einer Matrix $\Delta$ vorgenommen hat, bald von Zeilen mit Zeilen, bald von Colonnen mit Colonnen, ohne auf die Anzahl der Vertauschungen zu achten, so kann man gleichwohl aus dem Diagonalglied der zuletzt gewonnenen Matrix $D$ sofort ermitteln, ob das Vorzeichen der ursprünglichen Determinante sich dabei geändert hat oder nicht. Wir haben eben gezeigt, dass durch eine einfache Vertauschung von Zeilen mit Zeilen, oder Colonnen mit Colonnen, beide Determinanten Glied um Glied noch übereinstimmen müssen, d.\,h. dass keine Glieder nach der Vertauschung entstehen, deren Zusammensetzung aus den Elementen $a_{ik}$ eine andere
\Folio{27}sein könnte, als die vor der Vertauschung. Was sich geändert hat, ist nur das Vorzeichen der Glieder und etwa die Aufeinanderfolge in der Reihe der Glieder. Diese Erscheinung wiederholt sich aber mit jeder Vertauschung, und so sehen wir, dass auch die Glieder der letzten Determinante, die wir erhalten, nicht anders zusammengesetzt sein können, als die der ersten. Beide Determinanten müssen bei geeigneter Anordnung Glied um Glied — vom Vorzeichen abgesehen — übereinstimmen. Und wenn daher irgend zwei entsprechende Glieder entgegengesetztes Vorzeichen haben, so besitzen es \textit{alle} entsprechenden Glieder. Insbesondere wird das Diagonalglied $\overline{G}_1$ der Matrix $D$ einem Glied $G_i$ der Matrix $\Delta$ entsprechen. Während aber $\overline{G}_1$ in $D$ als Diagonalglied das Vorzeichen $+$ hat, wird $G_i$ in $\Delta$ im Allgemeinen den noch zu bestimmenden Modul $\varepsilon_S$ besitzen. Ist dieser Modul $\varepsilon_S = + 1$, dann ist auch $D = + \Delta$; dagegen ist $D = - \Delta$, wenn $\varepsilon_S = - 1$.

Um aber die Substitution, welche demjenigen Gliede $G_i$ in $\Delta$ zugehört, das dem Hauptgliede $\overline{G}_1$ in $D$ entspricht, zu bestimmen, und dadurch auch den betreffenden Modul, brauchen wir nur in $\overline{G}_1$ die Elemente $b$ durch jene $a_{ik}$ zu ersetzen, die ihnen vermöge ihrer ursprünglichen Plätze entsprechen; aus den Doppelindices des so erhaltenen Gliedes folgt die Substitution und daraus der Modul.

Beispiel. Es sei gegeben:
\[
\Delta = \begin{vmatrix} \alpha & \beta & \gamma & \delta \\ \varepsilon & \mu & \nu & \vartheta \\ \lambda & \varrho & \varkappa & \iota \\ \varphi & \psi & \chi & \tau \end{vmatrix}.
\]
Durch eine Reihe von Vertauschungen habe man erhalten:
\[
D = \begin{vmatrix} \vartheta & \varepsilon & \nu & \mu \\ \delta & \alpha & \gamma & \beta \\ \tau & \varphi & \chi & \psi \\ \iota & \lambda & \varkappa & \varrho \end{vmatrix}.
\]
Das Diagonalglied in $D$ ist:
\[
\overline{G}_1 = + \vartheta \alpha \chi \varrho.
\]
Dasselbe wird in der ursprünglichen Determinante repräsentirt durch:
\[
G_i = \varepsilon_S \cdot a_{24} a_{11} a_{43} a_{32}.
\]
Die zugehörige Substitution ist:
\[
S = \begin{pmatrix} 2 & 1 & 4 & 3 \\ 4 & 1 & 3 & 2 \end{pmatrix};
\]
\Folio{28}sie zerfällt in den dreigliedrigen Cyclus der zum einfachen $\begin{pmatrix} 2 & 4 & 3 \\ 4 & 3 & 2 \end{pmatrix}$ gehört und den eingliedrigen $(1)$. Die Zahl der allgemeinen Vertauschungen ist also $n - \nu = 4 - 2 = 2$, d.\,h. $\varepsilon_S = + 1$, und also $D = \Delta$.

\Art{21}{21}{21. Anwendung: Ein beliebiges Element aik soll durch Vertauschungen an die Stelle von a11 befördert werden}\textit{Anwendung: Ein beliebiges Element $a_{ik}$ soll durch Vertauschungen an die Stelle von $a_{11}$ befördert werden.} Die Aufgabe, eine Reihe von Vertauschungen zu machen, tritt insbesondere dann an uns heran, wenn wir gewisse Elemente an besondere Plätze der Matrix, etwa an die durch die Diagonale ausgezeichneten Stellen bringen wollen, ohne dabei — so weit es möglich ist — die andern Elemente aus ihrer gegenseitigen Lage und Anordnung zu bringen. Wir benutzen zu dem Zwecke die \Example{13}cyclische Vertauschung.

Haben wir zunächst nur ein Element $a_{ik}$ an die erste bisher durch $a_{11}$ ausgefüllte Stelle der Diagonalreihe zu bringen, dann vertauschen wir cyclisch die $i^{\mathrm{te}}$ Zeile mit der ersten, ebenso die $k^{\mathrm{te}}$ Colonne mit der ersten Colonne. Dabei ist in der That das Element $a_{ik}$ zum ersten Element in der Diagonale geworden, während sowohl alle Reihen und Colonnen — je die erste ausgeschlossen —, als auch insbesondere die Elemente der Diagonale, abgesehen von $a_{ik}$, noch immer gut geordnet sind. Dem Diagonalglied entspricht also die Substitution
\[
S = \begin{pmatrix} i & 1 & 2 & 3 & \ldots & h \\ k & 1 & 2 & 3 & \ldots & h \end{pmatrix},
\]
deren erste Permutation $i - 1$, deren zweite $k - 1$ Derangements aufweist. Ihre Differenz ist $i - k$, daher der Modul $\varepsilon_S = (-1)^{i-k}$, oder besser, da $i - k$ gleichzeitig mit $i + k = \nu$ gerade oder ungerade ist,
\[
\varepsilon_S = (-1)^{i+k} = (-1)^{\nu},
\]
also:
\[
\nu = i + k.
\]
Es ist daher:
\begin{gather*}
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1h} \\
a_{21} & a_{22} & a_{23} & \ldots & a_{2h} \\
a_{31} & a_{32} & & & \\
\vdots & & & & \\
a_{h1} & a_{h2} & & \ldots & a_{hh}
\end{vmatrix}
= (-1)^{\nu}
\begin{vmatrix}
a_{ik} & a_{i1} & a_{i2} & a_{i3} & \ldots & a_{i,k-1} & a_{i,k+1} & \ldots & a_{ih} \\
a_{1k} & a_{11} & a_{12} & a_{13} & \ldots & a_{1,k-1} & a_{1,k+1} & \ldots & a_{1h} \\
a_{2k} & a_{21} & a_{22} & a_{23} & \ldots & a_{2,k-1} & a_{2,k+1} & \ldots & a_{2h} \\
\vdots & \vdots & \vdots & \vdots & & \vdots & \vdots & & \vdots \\
a_{i-1,k} & a_{i-1,1} & \vdots & \vdots & & \vdots & \vdots & & \vdots \\
a_{i+1,k} & a_{i+1,1} & \vdots & \vdots & & \vdots & \vdots & & \vdots \\
\vdots & \vdots & \vdots & \vdots & & \vdots & \vdots & & \vdots \\
a_{hk} & a_{h1} & a_{h2} & \vdots & & a_{h,k-1} & a_{h,k+1} & & a_{hh}
\end{vmatrix}\\
= (-1)^{i+k} (a_{11} a_{22} \ldots a_{i-1,i-1} a_{i+1,i} a_{i+2,i+1} \ldots a_{k,k-1} a_{k+1,k+1} \ldots a_{hh}),
\end{gather*}
wenn $i < k$, oder
\[
= (-1)^{i+k} (a_{11} a_{22} \ldots a_{i-1,i-1} a_{i,i+1} a_{i+1,i+2} \ldots a_{k-1,k} a_{k+1,k+1} \ldots a_{hh}),
\]
wenn $k < i$.

\NextFolio{29}\Art{22}{22}{22. Wollen wir nun zwei Elemente aik und ars in die Diagonalreihe bringen,}\textit{Wollen wir nun zwei Elemente $a_{ik}$ und $a_{rs}$ in die Diagonalreihe
bringen,} und zwar $a_{ik}$ an die Stelle von $a_{11}$, $a_{rs}$ an die Stelle von
$a_{22}$, so ist nöthig, dass $i \gtrless r$ und $k \gtrless s$ ist, d.\,h. dass die beiden
Elemente weder derselben Zeile noch Colonne angehören. Ist dies der Fall, so haben
wir zunächst die $i^{\mathrm{te}}$ Zeile mit der ersten Zeile und die $k^{\mathrm{te}}$ Colonne mit
der ersten Colonne, dann die $r^{\mathrm{te}}$ Zeile mit der $2^{\mathrm{ten}}$ Zeile und die $s^{\mathrm{te}}$
Colonne mit der $2^{\mathrm{ten}}$ cyclisch zu vertauschen; die Elemente des übrigen Theiles
der Matrix behalten dabei ihre gegenseitige Lage möglichst ungeändert bei;
insbesondere sind im Diagonalglied, in welchem nun $a_{ik}$ die erste und $a_{rs}$
die zweite Stelle behauptet, die übrigen Elemente von $a_{11}$ bis $a_{hh}$ gut
geordnet. Ihm entspricht also die Substitution
\[
S = \begin{pmatrix}
i & r & 1 & 2 & \ldots & h \\
k & s & 1 & 2 & \ldots & h
\end{pmatrix}.
\]

Die Derangements der ersten Permutation setzen sich zusammen (nach Nr.~\XR{3})
\begin{enumerate}
\item[1)] aus den von der Permutation $(ir)$ herrührenden,
\item[2)] aus jenen, welche $i$ und $r$ mit $1\,2\,\dots\,h$ bilden, das sind $i - 1 + r - 2$.
\end{enumerate}
Ganz ebenso bestehen die Derangements der unteren Permutation
\begin{enumerate}
\item[1)] aus den von der Permutation $(ks)$ herrührenden,
\item[2)] aus jenen, welche $k$ und $s$ mit $1\,2\,\dots\,h$ bilden, d.\,s.
$k - 1 + s - 2$.
\end{enumerate}
Die Differenz derselben ist also, wenn wir mit $(ir)$ und $(ks)$ gleich die Zahl
0 oder 1 der zugehörigen Derangements bezeichnen:
\[
(ir) - (ks) + i + r - k - s;
\]
daher ist der Modul der Substitution dargestellt durch eine Potenz von $(-1)$,
welche diese Zahl zum Exponenten hat. Da aber dieselbe gleichzeitig mit
\[
(ir) + (ks) + i + r + k + s = \nu
\]
gerade oder ungerade ist, so können wir denselben in der Form $(-1)^{\nu}$
geben, wobei wir also unter $\nu$ stets diese Summe verstehen wollen. Es ist also:
\begin{gather*}
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1h} \\
a_{21} & a_{22} & a_{23} & \ldots & a_{2h} \\
a_{31} & a_{32} & a_{33} & \ldots & a_{3h} \\
\vdots & & & & \vdots \\
a_{h1} & a_{h2} & a_{h3} & \ldots & a_{hh}
\end{vmatrix}
=\\
\FolioM{30}= (-1)^{\nu}
\left|
\begin{array}{@{}*{12}{c}@{}}
a_{ik} & a_{is} & a_{i1} & a_{i2} & \ldots & a_{i,k-1} & a_{i,k+1} & \ldots & a_{i,s-1} & a_{i,s+1} & \ldots & a_{ih} \\
a_{rk} & a_{rs} & a_{r1} & a_{r2} & \ldots & a_{r,k-1} & a_{r,k+1} & \ldots & a_{r,s-1} & a_{r,s+1} & \ldots & a_{rh} \\
a_{1k} & a_{1s} & a_{11} & a_{12} & \ldots & a_{1,k-1} & a_{1,k+1} & \ldots & a_{1,s-1} & a_{1,s+1} & \ldots & a_{1h} \\
a_{2k} & a_{2s} & a_{21} & a_{22} & \ldots & a_{2,k-1} & \hdotsfor{5} & a_{2h} \\
\hdotsfor{12} \\
a_{i-1,k} & a_{i-1,s} & a_{i-1,1} & a_{i-1,2} & \hdotsfor{8} \\
a_{i+1,k} & a_{i+1,s} & a_{i+1,1} & \hdotsfor{9} \\
\vdots & \vdots & & & & & & & & & & \\
a_{r-1,k} & a_{r-1,s} & \hdotsfor{10} \\
a_{r+1,k} & a_{r+1,s} & \hdotsfor{10} \\
\vdots & \vdots & \vdots & \vdots & & & & & & & & \\
a_{hk} & a_{hs} & a_{h1} & a_{h2} & \ldots & a_{h,k-1} & a_{h,k+1} & \ldots & a_{h,s-1} & a_{h,s+1} & \ldots & a_{hh}
\end{array}
\right| \tag{$A$}
\end{gather*}
wobei $\nu = (ir) + (ks) + i + r + k + s.$

\Art{23}{23}{23. Wir sehen nun, wie sich analog der Zahlenwerth ν ergeben wird, wenn wir drei Elemente aik, ars, alm an die Plätze von resp. a11, a22, a33 durch cyclische Vertauschung bringen}\textit{Wir sehen nun, wie sich analog der Zahlenwerth $\nu$ ergeben wird,
wenn wir drei Elemente $a_{ik}$, $a_{rs}$, $a_{lm}$ an die Plätze von resp.
$a_{11}$, $a_{22}$, $a_{33}$ durch cyclische Vertauschung bringen.} Stellen wir
wieder die von den drei ersten Indices herrührende Zahl von Derangements durch
$(irl)$, die von den zweiten herrührende durch $(ksm)$ dar, eine Zahl, die
offenbar nur die Werthe $0, 1, 2, 3$ annehmen kann, dann ist der Modul der
Substitution, welche dem neuen Diagonalglied zugehört, durch eine Potenz
$(-1)^{\nu}$ dargestellt, wo
\[
\nu = (irl) + (ksm) + (i + r + l + k + s + m).
\]
Daraus lässt sich der Satz abstrahiren: \glqq Bringt man $p$ Elemente, von
denen keine zwei der nämlichen Colonne oder Zeile angehören dürfen, der
Reihe nach durch cyclische Vertauschung an die erste, zweite u.\,s.\,w.
$p^{\mathrm{te}}$ Stelle der Diagonale einer Matrix, dann setzt sich der Exponent $\nu$
des zum Diagonalglied gehörigen Substitutionsmoduls $\varepsilon_S = (-1)^{\nu}$
zusammen:
\begin{enumerate}
\item[1)] aus der Zahl der Derangements, welche die $p$ ersten Factoren
$a_{\varrho\sigma}$ durch die ersten Indices,
\item[2)] aus der Zahl, welche sie durch ihre zweiten Indices bilden,
\item[3)] aus der Summe ihrer Indices überhaupt.\grqq{}
\end{enumerate}

\textit{Beispiel.} Sei gegeben die Determinante:
\[
\Delta = \begin{vmatrix}
\varepsilon & \iota & \varphi & \omega & \sigma \\
\iota & \varphi & \omega & \sigma & \omega \\
\varphi & \omega & \sigma & \omega & \varphi \\
\omega & \sigma & \omega & \varphi & \iota \\
\sigma & \omega & \varphi & \iota & \varepsilon
\end{vmatrix}.
\]
\Folio{31}Wir stellen uns die Aufgabe, die fünf Elemente $\sigma$ der zweiten Diagonale
durch cyclische Vertauschung in die \Example{38}Hauptdiagonale zu bringen, so dass jedes
Element $\sigma$ in einer Zeile bleibt; wir erhalten der Reihe nach
\begin{gather*}
\Delta = (-1)^{\nu_1}
\begin{vmatrix}
\sigma & \varepsilon & \iota & \varphi & \omega \\
\omega & \iota & \varphi & \omega & \sigma \\
\varphi & \varphi & \omega & \sigma & \omega \\
\iota & \omega & \sigma & \omega & \varphi \\
\varepsilon & \sigma & \omega & \varphi & \iota
\end{vmatrix}
=
(-1)^{\nu_2}
\begin{vmatrix}
\sigma & \omega & \varepsilon & \iota & \varphi \\
\omega & \sigma & \iota & \varphi & \omega \\
\varphi & \omega & \varphi & \omega & \sigma \\
\iota & \varphi & \omega & \sigma & \omega \\
\varepsilon & \iota & \sigma & \omega & \varphi
\end{vmatrix}\\
= (-1)^{\nu_3}
\begin{vmatrix}
\sigma & \omega & \varphi & \varepsilon & \iota \\
\omega & \sigma & \omega & \iota & \varphi \\
\varphi & \omega & \sigma & \varphi & \omega \\
\iota & \varphi & \omega & \omega & \sigma \\
\varepsilon & \iota & \varphi & \sigma & \omega
\end{vmatrix}
=
(-1)^{\nu_4}
\begin{vmatrix}
\sigma & \omega & \varphi & \iota & \varepsilon \\
\omega & \sigma & \omega & \varphi & \iota \\
\varphi & \omega & \sigma & \omega & \varphi \\
\iota & \varphi & \omega & \sigma & \omega \\
\varepsilon & \iota & \varphi & \omega & \sigma
\end{vmatrix}.
\end{gather*}
Da die Elemente $\sigma$ ursprünglich die Plätze
\[
a_{51}, a_{42}, a_{33}, a_{24}, a_{15}
\]
inne hatten, so ist demgemäss
\begin{gather*}
\nu_4 = (5\,4\,3\,2\,1) + (1\,2\,3\,4\,5) + 2\sum_1^5 i\\
= 10 + 0 + 2\cdot\frac{5(5+1)}{2} = 40,
\end{gather*}
also
\[
(-1)^{\nu_4} = +1.
\]

\SecMark{Unterdeterminanten erster Ordnung}\GSec{3}{Unterdeterminanten erster Ordnung.}

\Art{24}{24}{24. Begriff der Unterdeterminante}\textit{Begriff der Unterdeterminante.} Aus den $N$ Gliedern der
Determinante $\Delta$ kann man insbesondere diejenigen herausgreifen, welche
den Factor $a_{ik}$ besitzen. Sie seien $G_{i_1}, G_{i_2}, \dots G_{i_\varrho}$,
wo $i_1, i_2, \dots i_\varrho$ irgendwelche Zahlen der Reihe $1, 2, 3 \dots$
bis $N = n!$ sind. Bezeichnet man das Product der andern Elemente in
$G_{i_\varrho}$ mit $H_{i_\varrho}$, dann ist:
\begin{gather*}
G_{i_1} = a_{ik} \cdot H_{i_1},\\
G_{i_2} = a_{ik} \cdot H_{i_2},\\
\dots\dots\dots\\
G_{i_\varrho} = a_{ik} \cdot H_{i_\varrho}.
\end{gather*}
Bildet man die Summe aller dieser Glieder, so erhält man
\[
G_{i_1} + G_{i_2} + \dots G_{i_\varrho} = a_{ik} H_{i_1} + a_{ik} H_{i_2} +
\dots a_{ik} H_{i_\varrho}
\]
oder
\[
\sum G_{i_\varrho} = a_{ik} \sum H_{i_\varrho}.
\]
\Folio{32}Bezeichnet man $\sum H_{i_\varrho}$ mit $A_{ik}$\GNote{Es ist $\dfrac{\partial \Delta}{\partial a_{ik}} = A_{ik}$.}, so erhält man
\[
\sum G_{i_\varrho} = a_{ik} \cdot A_{ik}.
\]
Die Grösse $A_{ik}$ nennt man \textit{\Example{71}Unterdeterminante (Minor)} des
Elementes $a_{ik}$.

\Art{25}{25}{25. Berechnung von A11}\textit{Berechnung von $A_{11}$.} Die Aufgabe, die Unterdeterminante
$A_{ik}$ zu berechnen, wollen wir zunächst an dem speciellen Falle von
$i = k = 1$ durchführen, d.\,h. wir wollen $A_{11}$ bestimmen. Jedem Glied,
das den Factor $a_{11}$ besitzt, muss eine Substitution zugeordnet sein, in
der die zwei Indices 1 stets über einander stehen, d.\,h. ein einziges Paar
bilden. Alle übrigen Indices, unter denen sich also 1 nicht mehr befindet,
liefern durch ihre Permutationen, die wir der Reihe nach mit der gut
geordneten $(2\,3\,\dots\,h)$ zu einer Substitution verbinden, diejenigen
Substitutionen, die an erster Stelle das Zahlenpaar $\binom{1}{1}$ haben. Den
Permutationen der $n-1$ Elemente $(2\,3\,\dots\,h)$ entsprechen aber die
$(n-1)!$ Substitutionen, welche zu den Gliedern $H_{i_\varrho}$ Veranlassung
geben. Die Summe aller dieser $H_{i_\varrho}$ ist also selbst eine
Determinante:
\[
\Delta' = \sum_{i_\varrho = 1}^{i_\varrho = (n-1)!} H_{i_\varrho},
\]
und zu ihr gehört die Matrix:
\[
\Delta' =
\begin{vmatrix}
a_{22} & a_{23} & a_{24} & \ldots & a_{2h} \\
a_{32} & a_{33} & a_{34} & \ldots & a_{3h} \\
a_{42} & a_{43} & a_{44} & \ldots & a_{4h} \\
\vdots & \vdots & \hdotsfor{3}\\
a_{h2} & a_{h3} & a_{h4} & \ldots & a_{hh}
\end{vmatrix}.
\]
Vergleicht man aber diese Matrix $\Delta'$ mit der Matrix der gegebenen
Determinante $\Delta$, so erkennt man: $\Delta'$ entsteht aus $\Delta$, indem
man die erste Zeile und erste Colonne streicht, oder: \textit{Die
Unterdeterminante $A_{11}$ des Elementes $a_{11}$ entsteht, indem man jene
Zeile und Colonne streicht, die sich in $a_{11}$ schneiden.}

\Art{26}{26}{26. Berechnung von Aik}\textit{Berechnung von $A_{ik}$.} Nun können wir die allgemeine Aufgabe,
$A_{ik}$ zu bestimmen, leicht auf diese zurückführen. Ich bringe zu dem
Zwecke durch zwei Cyclen das Element $a_{ik}$ an die Stelle von $a_{11}$. Zu
der dadurch entstehenden Matrix gehört eine Determinante vom Werthe
\[
D = (-1)^{\nu}\Delta, \quad \text{wo } \nu = i + k,
\]
\Folio{33}und wir sahen in Nr.~\XR{21}, dass bei einer solchen Reihe von Vertauschungen die
Glieder von $D$ in passender Ordnung genommen dieselben Werthe haben wie die
von $\Delta$, nur noch multiplicirt mit $(-1)^\nu$. Insbesondere entsprechen
den Gliedern mit dem Factor $a_{ik}$ in $\Delta$ die Glieder mit dem Factor
$b_{11}$ in $D$; ihre Summe
\[
G_{i_1}+G_{i_2}+\cdots G_{i_\varrho}=a_{ik}\sum H_{i_\varrho}=a_{ik}\cdot A_{ik}
\]
ist bis auf einen Factor $(-1)^\nu$ gleich der entsprechenden
\[
\overline{G}_{i_1}+\overline{G}_{i_2}+\cdots \overline{G}_{i_\varrho}=b_{11}\sum \overline{H}_{i_\varrho}=b_{11}\cdot B_{11},
\]
wenn die $B_{ik}$ die Unterdeterminanten der $b_{ik}$ bedeuten. Die Matrix zu
$B_{11}$ entsteht aber aus der Matrix zu $D$, wenn man die erste Zeile und
erste Colonne streicht; die nämliche Matrix erhält man aber aus $\Delta$,
wenn man in ihr jene Zeile und Colonne streicht, die sich in $a_{ik}$
schneiden. Daher der Satz: \glqq Lässt man in der Matrix zu $\Delta$ die
$i^{\mathrm{te}}$ Zeile und die $k^{\mathrm{te}}$ Colonne weg, so erhält man eine
neue Matrix $\Delta'$. Multiplicirt man den Werth der entsprechenden
Determinante mit $(-1)^\nu$, wo $\nu=i+k$, so erhält man die zum Element
$a_{ik}$ gehörige Unterdeterminante $A_{ik}$.\grqq{}

\Art{27}{27}{27. Beispiele}Beispiel: 1) Sei gegeben die Determinante
\[
\begin{vmatrix} p & q & r \\ u & v & w \\ x & y & z \end{vmatrix};
\]
dann ist die Unterdeterminante
\begin{gather*}
\text{zu } q=(-1)^{1+2}\begin{vmatrix} u & w \\ x & z \end{vmatrix}=-(uz-wx),\\
\text{zu } v=(-1)^{2+2}\begin{vmatrix} p & r \\ x & z \end{vmatrix}=+(pz-rx),\\
\text{zu } y=(-1)^{3+2}\begin{vmatrix} p & r \\ u & w \end{vmatrix}=-(pw-ur).
\end{gather*}
In der That, berechnen wir die Determinante nach dem in Nr.~\XR{13} oder \XR{15}
gegebenen Schema, so sieht man, dass $uz$, $wx$ die einzigen Producte sind,
die mit $q$ multiplicirt auftreten, ebenso $pz$ und $rx$ die einzigen mit $v$
multiplicirten u.\,s.\,w.

2) In der Determinante
\[
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & a_{14} \\
a_{21} & a_{22} & a_{23} & a_{24} \\
a_{31} & a_{32} & a_{33} & a_{34} \\
a_{41} & a_{42} & a_{43} & a_{44}
\end{vmatrix}
\]
\Folio{34}ist die Unterdeterminante zu $a_{32}$ dargestellt durch die Matrix
\begin{gather*}
(-1)^{3+2}\begin{vmatrix} a_{11} & a_{13} & a_{14} \\ a_{21} & a_{23} & a_{24} \\ a_{41} & a_{43} & a_{44} \end{vmatrix}\\
=(-1)^5\{a_{11}a_{23}a_{44}-a_{11}a_{43}a_{24}-a_{21}a_{13}a_{44}+a_{21}a_{43}a_{14}+a_{41}a_{13}a_{24}-a_{41}a_{23}a_{14}\}.
\end{gather*}
In der That, bilden wir die Substitutionen, die diesen Gliedern zugehören:
\[
\begin{pmatrix} 1 & 2 & 4 \\ 1 & 3 & 4 \end{pmatrix}
\begin{pmatrix} 1 & 4 & 2 \\ 1 & 3 & 4 \end{pmatrix}
\begin{pmatrix} 2 & 1 & 4 \\ 1 & 3 & 4 \end{pmatrix}
\begin{pmatrix} 2 & 4 & 1 \\ 1 & 3 & 4 \end{pmatrix}
\begin{pmatrix} 4 & 1 & 2 \\ 1 & 3 & 4 \end{pmatrix}
\begin{pmatrix} 4 & 2 & 1 \\ 1 & 3 & 4 \end{pmatrix},
\]
so erkennt man, dass \textit{sämmtliche} Permutationen der drei Indices
$1\,2\,4$ mit der gut geordneten $(1\,3\,4)$ verbunden sind, wie wir es auch
in unserer obigen Darstellung verlangten.

\Art{28}{28}{28. Berechnung des Werthes einer Determinante mittelst der Unterdeterminanten, welche den Elementen der ersten Zeile entsprechen}\textit{Berechnung des Werthes einer Determinante mittelst der
Unterdeterminanten, welche den Elementen der ersten Zeile entsprechen.}
Nach den Entwicklungen in Nr.~\XR{15} hat jedes Glied der Determinante stets ein
und nur ein Element der ersten Zeile unter seinen Factoren. Ordnen wir also
alle $N$ Glieder in Klassen, indem wir zuerst alle Glieder herausgreifen,
welche den Factor $a_{11}$, sodann alle, welche den Factor $a_{12}$
u.\,s.\,w., endlich jene, welche den Factor $a_{1n}$ besitzen, so ist die
Gesammtheit aller Glieder dadurch erschöpft. Nun bilden aber nach Nr.~\XR{24}
alle Glieder mit dem Factor $a_{11}$ zusammen die Unterdeterminante $A_{11}$,
alle mit dem Factor $a_{12}$ die Unterdeterminante $A_{12}$ u.\,s.\,w.,
endlich alle mit dem Factor $a_{1n}$ die Unterdeterminante $A_{1n}$; folglich
ist der Werth der Determinante $\Delta$ dargestellt durch die Summe
\weq{1}{\Delta = a_{11}A_{11}+\alpha_{12}A_{12}+a_{13}A_{13}+\cdots+a_{1n}A_{1n}.}
Die hierbei auftretenden Unterdeterminanten $A_{1i}$ sind entnommen aus der
Matrix von $n$ Colonnen und $(n-1)$ Zeilen:
\weq{$A$}{
\begin{vmatrix}
a_{21} & a_{22} & a_{23} & \ldots & a_{2,n} \\
a_{31} & a_{32} & a_{33} & \ldots & a_{3,n} \\
a_{41} & & & & \\
\vdots & & & & \\
a_{n1} & a_{n2} & a_{n3} & \ldots & a_{nn}
\end{vmatrix}.
}
Die Matrix der Unterdeterminante $A_{11}$ entsteht dann hieraus, indem man
die erste Colonne weglässt; analog ist $A_{12}$ dargestellt durch die nach
dem Streichen der zweiten Colonne übrig bleibende Matrix multiplicirt mit
$(-1)^\nu$, wo $\nu=1+2=3$ ist u.\,s.\,w., endlich die Unterdeterminante
$A_{1n}$ durch die Matrix, welche die letzte Colonne nicht enthält,
multiplicirt mit $(-1)^\nu$, wo $\nu=1+n$. Man
\Folio{35}sieht hiebei, indem man der Zahl $n$ alle Werthe von 1 bis $n$ beilegt, dass
der Factor $(-1)^\nu$ abwechselnd positiv und negativ ist, d.\,h. die
Glieder der Summe (1) haben abwechselnd das Zeichen plus und minus.

\Art{29}{29}{29. Entwicklung der Determinanten nach Unterdeterminanten der Elemente einer beliebigen Zeile oder Colonne}\textit{\Example{26}Entwicklung der Determinanten nach Unterdeterminanten der
Elemente einer beliebigen Zeile oder Colonne.} Ganz ebenso, wie wir hier den
Werth der Determinante $\Delta$ nach den Unterdeterminanten der ersten
Zeile entwickelt haben, können wir ihn auch berechnen nach den
Unterdeterminanten einer beliebigen Zeile oder Colonne, die wir ja nach den
vorausgehenden Sätzen jederzeit zur ersten Zeile oder Colonne machen können.

Wir haben also ganz allgemein für den Werth der Determinante $\Delta$ die
beiden Formeln
\weq{$B$}{
\left\{
\begin{array}{l}
\Delta = a_{i1}A_{i1}+a_{i2}A_{i2}+a_{i3}A_{i3}\cdots a_{in}A_{in}, \\
\Delta = a_{1i}A_{1i}+a_{2i}A_{2i}+a_{3i}A_{3i}\cdots a_{ni}A_{ni}.
\end{array}
\right.
}

\Art{30}{30}{30. Beispiele}\textit{Beispiele.} 1) Berechnen wir nach dieser Methode noch einmal die
viergliederige Determinante Beispiel 6 in Nr.~\XR{15} nach den
Unterdeterminanten, die zu den Elementen der ersten Zeile gehören. Wir
erhalten:
\begin{gather*}
\Delta=\begin{vmatrix} 3 & 1 & 1 & 2 \\ 1 & 5 & 0 & 3 \\ 2 & -2 & 1 & 6 \\ 0 & 4 & -5 & 3 \end{vmatrix}
=3\begin{vmatrix} 5 & 0 & 3 \\ -2 & 1 & 6 \\ 4 & -5 & 3 \end{vmatrix}
-1\begin{vmatrix} 1 & 0 & 3 \\ 2 & 1 & 6 \\ 0 & -5 & 3 \end{vmatrix}
+1\begin{vmatrix} 1 & 5 & 3 \\ 2 & -2 & 6 \\ 0 & 4 & 3 \end{vmatrix}
-2\begin{vmatrix} 1 & 5 & 0 \\ 2 & -2 & 1 \\ 0 & 4 & -5 \end{vmatrix}\\
=3\{15+150+30-12\}-\{3+30-30\}+\{-6-24-30+24\}\\
-2\{10-4+50\}=549-3-36-112=398,
\end{gather*}
was mit dem früheren Resultat übereinstimmt.

2) Fassen wir umgekehrt die einzelnen Glieder der ausgerechneten
viergliederigen Determinante Nr.~\XR{17} Beispiel 3 in der Weise zusammen, dass
wir sie nach den Elementen der ersten Colonne ordnen, so ergiebt sich:
\[
a[erw-evs-qfw+qvg+ufs-ury]
+p[bfw-bvg-ecw+evd+ucg-ufd].
\]
Die beiden Klammerfactoren dieser Summe sind aber offenbar nur die
Entwicklungen der beiden dreigliederigen Determinanten (vergleiche das
Schema in Nr.~\XR{15}, $\beta$)
\[
A_{11}=\begin{vmatrix} e & f & g \\ q & r & s \\ u & v & w \end{vmatrix}
\quad \text{und} \quad
A_{31}=\begin{vmatrix} b & c & d \\ e & f & y \\ u & v & w \end{vmatrix}.
\]

\Folio{36}\textit{Beispiel} 3. Sind in einer Zeile oder Reihe alle Elemente bis auf
eines gleich null, so wird man am Besten bei einer Berechnung der
Determinante zuerst nach dieser entwickeln, da sich die Summe $(B)$ dann auf
ein einziges Glied reducirt.

Es sei:
\[
\Delta=\begin{vmatrix} 3 & 2 & 5 & 1 \\ 0 & 0 & 4 & 0 \\ 4 & 6 & 2 & 3 \\ 1 & 2 & 1 & 0 \end{vmatrix}.
\]
Wir entwickeln nach der zweiten Zeile; es wird also:
\[
\Delta=(-1)^\nu 4\begin{vmatrix} 3 & 2 & 1 \\ 4 & 6 & 3 \\ 1 & 2 & 0 \end{vmatrix}, \quad \nu=2+3=5.
\]

\textit{Beispiel} 4. Sind alle Elemente auf einer Seite der Diagonale einer
Matrix null, so reducirt sich der Werth der Determinante auf das
Diagonalglied; denn man hat:
\[
\Delta=\begin{vmatrix}
a & b & c & d & e \\
0 & f & g & h & i \\
0 & 0 & k & l & m \\
0 & 0 & 0 & n & 0 \\
0 & 0 & 0 & 0 & p
\end{vmatrix}
=a\begin{vmatrix} f & g & h & i \\ 0 & k & l & m \\ 0 & 0 & n & 0 \\ 0 & 0 & 0 & p \end{vmatrix}
=af\begin{vmatrix} k & l & m \\ 0 & n & 0 \\ 0 & 0 & p \end{vmatrix}
=afk\begin{vmatrix} n & 0 \\ 0 & p \end{vmatrix}
=afknp.
\]

\textit{Beispiel} 5. Man kann umgekehrt jede Determinante als
Unterdeterminante betrachten, deren Element $a_{11}=1$, deren Elemente
$a_{i1}=0$, wenn $i>1$, und deren Elemente $a_{1i}$, wenn $i>1$, beliebig
sind; so ist offenbar:
\[
\Delta=\begin{vmatrix} p & q & r \\ u & v & w \\ x & y & z \end{vmatrix}
=\begin{vmatrix}
1 & \varkappa & \lambda & \mu \\
0 & p & r & q \\ 0 & u & v & w \\
0 & x & y & z
\end{vmatrix}.
\]

\Art{31}{31}{31. Beziehungen zwischen den Unterdeterminanten der Elemente der ersten Zeile}\textit{Beziehungen zwischen den Unterdeterminanten der Elemente der
ersten Zeile.} Bezeichnen wir wie früher mit $D$ eine Determinante von
$n^2$ Elementen $b_{ik}$, und setzen wir aber nun fest, dass zwischen den
Elementen von $D$ und den Elementen $a_{ik}$ der Determinante $\Delta$ die
Relationen bestehen:
\[
\alpha)\ b_{1i}=a_{2i}, \qquad \beta)\ b_{ki}=a_{ki},\ k>1.
\]
Dann ist, weil die Matrix zu $D$ zwei gleiche — nämlich die erste und
zweite — Zeilen hat, der Werth der Determinante $D$ gleich null.
\Folio{37}(Nr.~\XR{19}, Zusatz.) Entwickeln wir daher die Determinante $D$ nach den
Unterdeterminanten der ersten Zeile, so erhalten wir die Relation:
\weq{1}{b_{11}B_{11}+b_{12}B_{12}+\cdots+b_{1n}B_{1n}=0.}
Nun ist aber wegen der Bedingung ($\alpha$)
\[
b_{11}=a_{21},\ b_{12}=a_{22},\cdots b_{1n}=a_{2n}.
\]
Ebenso sind, wegen Bedingung ($\beta$), die Unterdeterminanten $B_{1i}$ der
gleichen Matrix
\weq{$A$}{
\begin{vmatrix}
b_{21} & b_{22} & b_{23} & \ldots & b_{2n} \\
b_{31} & b_{32} & b_{33} & \ldots & b_{3n} \\
\hdotsfor{5} \\
b_{n1} & b_{n2} & b_{n3} & \ldots & b_{nn}
\end{vmatrix}
=
\begin{vmatrix}
a_{21} & a_{22} & a_{23} & \ldots & a_{2n} \\
a_{31} & a_{32} & a_{33} & \ldots & a_{3n} \\
\hdotsfor{5} \\
a_{n1} & a_{n2} & a_{n3} & \ldots & a_{nn}
\end{vmatrix}
}
entnommen wie die Unterdeterminante $A_{1i}$, d.\,h. es ist auch
\[
B_{11}=A_{11},\ B_{12}=A_{12}\cdots B_{1n}=A_{1n}.
\]
Tragen wir also diese Werthe von $b_{1i}$ und $B_{1i}$ in die Relation (1)
ein, so erhalten wir:
\weq{2}{a_{21}A_{11}+a_{22}A_{12}+a_{23}A_{13}+\cdots a_{2n}A_{1n}=0.}
Diese Gleichung ist eine Identität, da ja zwischen den Elementen $a_{ik}$
der Determinante $\Delta$ keine Beziehungen bestehen sollen; sie sagt:
\begin{quote}
\glqq Multiplicirt man die $n$ Determinanten der Matrix $(A)$ Nr.~\XR{28} der
Reihe nach mit den Elementen der ersten Zeile dieser Matrix und summirt
diese Producte, so ist diese Summe identisch null.\grqq{}
\end{quote}

\Art{32}{32}{32. Verallgemeinerung der Relation}\textit{Verallgemeinerung der Relation} (2) Nr.~\XR{31}. Nun ist aber jede
Zeile einer Determinante mit $n^2$ willkürlichen Elementen
gleichberechtigt, und man kann schon daraus schliessen, dass die Elemente
$a_{2i}$ in (2) durch die Elemente jeder folgenden Zeile ersetzt werden
können, ohne dass unser Satz seine Gültigkeit verliert. Strenger folgt
dieses, wenn wir statt der Bedingung $\alpha$) $b_{1i}=a_{2i}$ die
Bedingung einführen
\[
b_{1i}=a_{\varrho i}.
\]
Dann bleiben immer noch die Matrix $(A)$ und mit ihr die
Unterdeterminanten $A_{1i}$ die nämlichen, und nur an Stelle der Elemente
$a_{2i}$ in (2) treten die Elemente $a_{\varrho i}$, $\varrho=3,4,5\cdots
n$. Wir haben sonach eine erste Erweiterung des Satzes:
\begin{quote}
\glqq Multiplicirt man die Determinanten der Matrix $(A)$ der Reihe nach
mit den Elementen einer beliebigen Zeile derselben, so ist die Summe
aller dieser Producte identisch null.\grqq{}
\end{quote}

\Folio{38}Wir haben bisher immer die Determinanten der Matrix $(A)$, d.\,i. die
Unterdeterminanten der ersten Zeile der Determinante $\Delta$
ausgezeichnet. Da wir aber jede Zeile oder Colonne zur ersten Zeile
machen können, ohne dass sich der absolute Werth von $\Delta$ ändert, so
sind wir berechtigt, ganz allgemein den Satz aufzustellen:
\begin{quote}
\glqq Multiplicirt man die Elemente einer Zeile bezw. Colonne mit der je
entsprechenden Unterdeterminante einer andern Zeile bezw. Colonne, so ist
die Summe aller dieser Producte identisch null.\grqq{}
\end{quote}
Wir erhalten also, wenn wir gleichzeitig das in Nr.~\XR{28} enthaltene
Resultat berücksichtigen, folgendes System von Relationen:
\weq{$C$}{
\begin{cases}
a_{i1}A_{k1}+a_{i2}A_{k2}+\cdots+a_{in}A_{kn}=\Delta, & \text{wenn } i=k,\\
a_{i1}A_{k1}+a_{i2}A_{k2}+\cdots+a_{in}A_{kn}=0, & \text{wenn } i\gtrless k,\\
a_{1i}A_{1k}+a_{2i}A_{2k}+\cdots+a_{ni}A_{nk}=\Delta, & \text{wenn } i=k,\\
a_{1i}A_{1k}+a_{2i}A_{2k}+\cdots+a_{ni}A_{nk}=0, & \text{wenn } i\gtrless k.
\end{cases}
}

\Art{33}{33}{33. Beispiel}\textit{Beispiel.} Sei gegeben die Determinante
\[
\Delta=
\begin{vmatrix}
a_{11} & a_{12} & a_{13} \\
a_{21} & a_{22} & a_{23} \\
a_{31} & a_{32} & a_{33}
\end{vmatrix};
\]
die zur letzten Colonne gehörige Matrix ist:
\[
\begin{vmatrix}
a_{11} & a_{12} \\
a_{21} & a_{22} \\
a_{31} & a_{32}
\end{vmatrix};
\]
sie enthält die Unterdeterminanten:
\[
A_{33}=\begin{vmatrix} a_{11} & a_{12} \\ a_{21} & a_{22} \end{vmatrix},\quad
A_{23}=-\begin{vmatrix} a_{11} & a_{12} \\ a_{31} & a_{32} \end{vmatrix},\quad
A_{13}=\begin{vmatrix} a_{21} & a_{22} \\ a_{31} & a_{32} \end{vmatrix}.
\]
Multipliciren wir sie mit den Elementen der ersten Colonne, so erhalten
wir:
\[
\begin{aligned}
a_{11}A_{13}+a_{21}A_{23}+a_{31}A_{33} &= a_{11}(a_{21}a_{32}-a_{31}a_{22})-a_{21}(a_{11}a_{32}-a_{12}a_{31})\\
&\quad{}+a_{31}(a_{11}a_{22}-a_{21}a_{12}).
\end{aligned}
\]
Die rechte Seite dieser Gleichung \Example{72}verschwindet aber identisch.

\Art{34}{34}{34. Anwendungen der Identitäten in (C)}\textit{Anwendungen der Identitäten in $(C)$.} Aus der zweiten
specielleren Fassung des soeben erhaltenen allgemeinen Satzes ergeben
sich für die $n$ Determinanten $A_{1k}$, welche in der Matrix $(A)$
enthalten sind, folgende $(n-1)$ Relationen. Bezeichnen wir nämlich mit
Ein\Folio{39}schluss des Vorzeichens diese $n$ Grössen der Reihe nach mit $p_1p_2\ldots
p_n$, so haben wir die Beziehungen:
\weq{$D$}{
\begin{cases}
a_{21}p_1+a_{22}p_2+\cdots+a_{2n}p_n=0,\\
a_{31}p_1+a_{32}p_2+\cdots+a_{3n}p_n=0,\\
a_{41}p_1+a_{42}p_2+\cdots+a_{4n}p_n=0,\\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\\
a_{n1}p_1+a_{n2}p_2+\cdots+a_{nn}p_n=0.
\end{cases}
}
Mit Hilfe dieser Relationen wollen wir noch zwei Identitäten ableiten,
die später von Wichtigkeit sein werden.

1) Sei gegeben die Matrix:
\[
\begin{vmatrix}
a_1 & b_1 & c_1 \\
a_2 & b_2 & c_2
\end{vmatrix};
\]
schreiben wir die mit $p_1p_2p_3$ bezeichneten Minoren in der Form
$(bc)$, $(ca)$, $(ab)$ — vergleiche Nr.~\XR{18} — so werden die Relationen
$(D)$:
\[
\begin{gathered}
a_1(bc)+b_1(ca)+c_1(ab)=0,\\
a_2(bc)+b_2(ca)+c_2(ab)=0.
\end{gathered}
\]
Multipliciren wir die erste Gleichung mit $x_1$, die zweite mit $x_2$ und
addiren, führen sodann für $a_1x_1+a_2x_2$, $b_1x_1+b_2x_2$,
$c_1x_1+c_2x_2$ bezw. die Symbole $a_x$, $b_x$, $c_x$ ein, so erhalten
wir die Identität
\weq{I}{a_x(bc)+b_x(ca)+c_x(ab)=0.}

2) Ebenso liefert die Matrix:
\[
\begin{vmatrix}
a_1 & b_1 & c_1 & d_1 \\
a_2 & b_2 & c_2 & d_2 \\
a_3 & b_3 & c_3 & d_3
\end{vmatrix},
\]
wenn wir wieder die Unterdeterminanten $p_1p_2p_3p_4$ mit $(bcd)$,
$-(cda)$, $(dab)$, $-(abc)$ bezeichnen, die drei Relationen:
\[
\begin{gathered}
a_1(bcd)-b_1(cda)+c_1(dab)-d_1(abc)=0,\\
a_2(bcd)-b_2(cda)+c_2(dab)-d_2(abc)=0,\\
a_3(bcd)-b_3(cda)+c_3(dab)-d_3(abc)=0.
\end{gathered}
\]
Multiplicirt man auch hier die drei Gleichungen der Reihe nach mit
$x_1x_2x_3$ und setzt $a_1x_1+a_2x_2+a_3x_3=a_x$,
$b_1x_1+b_2x_2+b_3x_3=b_x$, $c_1x_1+c_2x_2+c_3x_3=c_x$,
$d_1x_1+d_2x_2+d_3x_3=d_x$, nachdem man die drei Gleichungen addirt hat,
so kommt die Identität:
\weq{II}{a_x(bcd)-b_x(cda)+c_x(dab)-d_x(abc)=0.}

\NextFolio{40}\Art{35}{35}{35. Addition von zwei Determinanten}\textit{Addition von zwei Determinanten.} Ergänzt man die Matrix
$(A)$ auf drei verschiedene Arten zur Matrix einer Determinante

1) indem man zu den $(n-1)$ Zeilen die Zeile $a_{11}\,a_{12}\ldots
a_{1n}$,

2) indem man die Zeile $b_{11}\,b_{12}\ldots b_{1n}$, endlich

3) indem man die Zeile $a_{11}+b_{11},\,a_{12}+b_{12}\ldots
a_{1n}+b_{1n}$ hinzufügt,

\noindent so erhält man dadurch die Matrix von drei verschiedenen Determinanten
$\Delta_0$, $\Delta_1$, $\Delta_2$. Ihre Werthe sind nach 29 $(B)$
\[
\left.
\begin{aligned}
\Delta_0 &= a_{11}p_1+a_{12}p_2+\cdots a_{1n}p_n\\
\Delta_1 &= b_{11}p_1+b_{12}p_2+\cdots b_{1n}p_n\\
\Delta_2 &= (a_{11}+b_{11})p_1+(a_{12}+b_{12})p_2+\cdots (a_{1n}+b_{1n})p_n
\end{aligned}
\right\}
\quad (E).
\]
Man erkennt, dass der Werth der dritten Determinante gleich ist der
Summe der Werthe der beiden andern; daher der Satz:
\begin{quote}
\glqq Die Summe zweier Determinanten, deren Matrices in $(n-1)$ Zeilen
gleiche, in der $n^{\mathrm{ten}}$ Zeile aber verschiedene Elemente haben,
ist dargestellt durch Eine Determinante, deren Matrix die $(n-1)$
gemeinschaftlichen Zeilen besitzt und deren $n^{\mathrm{te}}$ Zeile die
Summe je zweier entsprechender Elemente der beiden nicht
gemeinschaftlichen Zeilen enthält.\grqq{}
\end{quote}

\Art{36}{36}{36. Addition von m Determinanten mit (n-1) gemeinschaftlichen Zeilen}\textit{Addition von $m$ Determinanten mit $(n-1)$ gemeinschaftlichen
Zeilen.} Wir hätten ebenso die Matrix $(A)$ auf $m$ Arten zu den
Matrices von $m$ verschiedenen Determinanten ergänzen können. Die Summe
aller dieser Determinanten ist dann dargestellt durch eine neue
Determinante, in deren einer Zeile jedes Element aus der Summe von $m$
entsprechenden Elementen der einzelnen Determinanten besteht, während
die übrigen Zeilen nur die allen gemeinschaftlichen Elemente enthalten.
Aus der Entwicklung des Satzes geht unmittelbar auch seine
Umkehrbarkeit hervor, d.\,h. tritt in einer Determinante eine Zeile auf,
deren Elemente algebraische Summen sind, so lässt sich dieselbe immer
in eine Summe von Determinanten zerlegen.

\Art{37}{37}{37. Beispiele}\textit{Beispiele.} 1) Es sei gegeben die Matrix
\[
\begin{vmatrix}
a_1 & b_1 & c_1 & d_1 \\
a_2 & b_2 & c_2 & d_3 \\
a_3 & b_3 & c_3 & d_3
\end{vmatrix}.
\]
Ergänzen wir sie durch 1) Anfügen der ersten Zeile
\[
\alpha_1\ \beta_1\ \gamma_1\ \delta_1
\]
zur Determinante $\Delta_1$, 2) durch Anfügen der ersten Zeile
\[
-\alpha_2,\ -\beta_2,\ -\gamma_2,\ -\delta_2
\]
\Folio{41}zur Determinante $\Delta_2$, 3) endlich durch Anfügen der Zeile
\[
+\alpha_3, - \beta_3, +\gamma_3, -\delta_3
\]
zur Determinante $\Delta_3$, dann ist
\[
\Delta = \Delta_1+\Delta_2+\Delta_2 =
\begin{vmatrix}
\alpha_1-\alpha_2+\alpha_3, & \beta_1-\beta_2-\beta_3, & \gamma_1-\gamma_1+\gamma_3, & \delta_1-\delta_2-\delta_3\\
a_1 & b_1 & c_1 & d_1\\
a_2 & b_2 & c_2 & d_2\\
a_3 & b_3 & c_3 & d_3
\end{vmatrix}.
\]

2) Die Determinante:
\[
\Delta = \begin{vmatrix} a+\lambda, & b, & c\\ p & q & r\\ u & v & w\end{vmatrix}
= \begin{vmatrix} a & b & c\\ p & q & r\\ u & v & w\end{vmatrix}
+ \begin{vmatrix} \lambda & 0 & 0\\ p & q & r\\ u & v & w\end{vmatrix}.
\]

3) Die Determinante:
\[
\Delta = \begin{vmatrix} a_{11}+\lambda, & a_{12}, & a_{13}\\ a_{21}, & a_{22}+\lambda, & a_{23}\\ a_{31} & a_{32} & a_{33}+\lambda\end{vmatrix}
= \begin{vmatrix} a_{11} & a_{12} & a_{13}\\ a_{21} & a_{22}+\lambda & a_{23}\\ a_{31} & a_{32} & a_{33}+\lambda\end{vmatrix}
+ \begin{vmatrix} \lambda & a_{12} & a_{13}\\ 0 & a_{22}+\lambda & a_{23}\\ 0 & a_{32} & a_{33}+\lambda\end{vmatrix}
= \Delta_1+\Delta_2.
\]
Jede dieser Determinanten $\Delta_1$ und $\Delta_2$ lässt sich wieder zerlegen:
\[
\Delta_1 = \begin{vmatrix} a_{11} & a_{12} & a_{13}\\ a_{21} & a_{22} & a_{23}\\ a_{31} & a_{32} & a_{33}+\lambda\end{vmatrix}
+ \begin{vmatrix} a_{11} & 0 & a_{13}\\ a_{21} & \lambda & a_{23}\\ a_{31} & 0 & a_{33}+\lambda\end{vmatrix}
= \Delta_1'+\Delta_1'',
\]
und
\[
\Delta_2 = \begin{vmatrix} \lambda & a_{12} & a_{13}\\ 0 & a_{22} & a_{23}\\ 0 & a_{32} & a_{33}+\lambda\end{vmatrix}
+ \begin{vmatrix} \lambda & 0 & a_{13}\\ 0 & \lambda & a_{23}\\ 0 & 0 & a_{33}+\lambda\end{vmatrix}
= \Delta_2'+\Delta_2''.
\]
Zerlegt man endlich jede dieser vier Determinanten, so erhält man $\Delta$ dargestellt durch die Summe:
\[
\begin{aligned}
\Delta ={}& \begin{vmatrix} a_{11} & a_{12} & a_{13}\\ a_{21} & a_{22} & a_{23}\\ a_{31} & a_{32} & a_{33}\end{vmatrix}
+ \begin{vmatrix} a_{11} & a_{12} & 0\\ a_{21} & a_{22} & 0\\ a_{31} & a_{32} & \lambda\end{vmatrix}
+ \begin{vmatrix} a_{11} & 0 & a_{13}\\ a_{21} & \lambda & a_{23}\\ a_{31} & 0 & a_{33}\end{vmatrix}
+ \begin{vmatrix} a_{11} & 0 & 0\\ a_{21} & \lambda & 0\\ a_{31} & 0 & \lambda\end{vmatrix}\\
&+ \begin{vmatrix} \lambda & a_{12} & a_{13}\\ 0 & a_{22} & a_{23}\\ 0 & a_{32} & a_{33}\end{vmatrix}
+ \begin{vmatrix} \lambda & a_{12} & 0\\ 0 & a_{22} & 0\\ 0 & a_{32} & \lambda\end{vmatrix}
+ \begin{vmatrix} \lambda & 0 & a_{13}\\ 0 & \lambda & a_{23}\\ 0 & 0 & a_{33}\end{vmatrix}
+ \begin{vmatrix} \lambda & 0 & 0\\ 0 & \lambda & 0\\ 0 & 0 & \lambda\end{vmatrix}.
\end{aligned}
\]

\NextFolio{42}\Art{38}{38}{38. Multiplication einer Determinante mit einer beliebigen Grösse λ}\textit{Multiplication einer Determinante mit einer beliebigen Grösse $\lambda$.} Gehen wir wiederum von der Matrix $(A)$ aus und ergänzen sie zur Matrix einer Determinante $\Delta_1$, indem wir die Elemente $\lambda a_{11}$, $\lambda a_{12}$, $\lambda a_{13} \ldots \lambda a_{1n}$ als erste Zeile anfügen. Dann erhalten wir nach Nr.~\XR{28}, (1)
\begin{gather*}
\Delta_1 = \lambda a_{11}\,p_1 + \lambda a_{12}\,p_2 + \lambda a_{13}\,p_3 + \cdots \lambda a_{1n}\,p_n\\
= \lambda(a_{11}\,p_1 + a_{12}\,p_2 + \cdots + a_{1n}\,p_n) = \lambda \cdot \Delta.
\end{gather*}
Andererseits ist $\Delta_1$ dargestellt durch die Matrix:
\[
\Delta_1 = \begin{vmatrix}
\lambda a_{11}, & \lambda a_{12}, & \lambda a_{13} & \ldots & \lambda a_{1n}\\
a_{21} & a_{22} & a_{23} & \ldots & a_{2n}\\
a_{31} & \hdotsfor{3} & a_{3n}\\
\hdotsfor{5}\\
a_{n1} & a_{n2} & a_{n3} & \ldots & a_{nn}
\end{vmatrix} = \lambda \cdot \Delta.
\]
Man sieht daraus: wenn alle Elemente der ersten Zeile einen gemeinschaftlichen Factor $\lambda$ besitzen, so ist die Determinante selbst ein Product, dessen einer Factor $\lambda$ ist. Dies gilt offenbar auch, wenn $\lambda$ Factor aller Elemente einer \textit{beliebigen} Zeile oder Colonne ist. Ebenso erkennt man umgekehrt den Satz:
\begin{quote}
\glqq Eine Determinante wird mit einem Factor $\lambda$ multiplicirt, indem man alle Elemente einer Zeile oder Colonne mit demselben multiplicirt.\grqq{}
\end{quote}

\Art{39}{39}{39. Verbindung des Additions- und Multiplicationssatzes}\textit{Verbindung des Additions- und Multiplicationssatzes.} Wir hatten in Nr.~\XR{35} die Gleichungen $(E)$ erhalten:
\begin{gather*}
\Delta_0 = a_{11}\,p_1 + a_{12}\,p_2 + \cdots a_{1n}\,p_n,\\
\Delta_1 = b_{11}\,p_1 + b_{12}\,p_2 + \cdots b_{1n}\,p_n,\\
\Delta_2 = \Delta_0 + \Delta_1.
\end{gather*}
Setzen wir nun fest, dass die Elemente $b_{ii}$ den Bedingungen genügen:
\GTag{$\alpha$)}{b_{11} = \lambda a_{21}, \quad b_{12} = \lambda a_{22}, \quad b_{13} = \lambda a_{23} \cdots b_{1n} = \lambda a_{2n},}
dann wird wegen der ersten Relation in Nr.~\XR{34} $(D)$
\[
\Delta_1 = \lambda(a_{21}\,p_1 + a_{22}\,p_2 + \cdots a_{2n}\,p_n) = 0,
\]
folglich
\[
\Delta_2 = \Delta_0;
\]
das heisst:
\begin{quote}
\glqq Addirt man die mit der willkürlichen Grösse $\lambda$ multiplicirt gedachten Elemente der zweiten Zeile zu den entsprechenden der ersten Zeile, so ändert sich der Werth der Determinante nicht.\grqq{}
\end{quote}

\Folio{43}Auch hier ist die Verallgemeinerung sofort einzusehen. Wir ersetzen die Bedingungen $\alpha$) durch die allgemeineren
\GTag{$\beta$)}{b_{11} = \lambda a_{\varrho 1}, \quad b_{12} = \lambda a_{\varrho 2} \cdots b_{1n} = \lambda a_{\varrho n},}
und erinnern uns an die Vertauschbarkeit von Zeilen und Colonnen. Dann ist der Satz evident:
\begin{quote}
\glqq Der Werth einer Determinante bleibt ungeändert, wenn man die mit dem nämlichen Factor multiplicirt gedachten Elemente einer Zeile oder Colonne zu den entsprechenden Elementen einer andern Zeile bezw. Colonne addirt.\grqq{}
\end{quote}

Dass dieser Process ohne Einfluss auf den Werth der Determinante beliebig wiederholt werden kann, bedarf wohl nur der Erwähnung.

\Art{40}{40}{40. Anwendungen}\textit{Anwendungen.} \textit{Beispiel} 1. Die Determinante
\begin{gather*}
\begin{vmatrix} x^2+y^2 & x & y & 1\\ a_3 & -a_2 & -a_1 & 1\\ b_3 & -b_2 & -b_1 & 1\\ c_3 & -c_2 & -c_1 & 1\end{vmatrix}
= \begin{vmatrix} 0 & x & y & 1\\ a_3+a_2 x+a_1 y & -a_2 & -a_1 & 1\\ b_3+b_2 x+b_1 y & -b_2 & -b_1 & 1\\ c_3+c_2 x+c_1 y & -c_2 & -c_1 & 1\end{vmatrix}\\
= \begin{vmatrix} 0 & x & y & 1\\ a_3+a_2 x+a_1 y & -(x+a_2) & -(y+a_1) & 0\\ b_3+b_2 x+b_1 y & -(x+b_2) & -(y+b_1) & 0\\ c_3+c_2 x+c_1 y & -(x+c_2) & -(y+c_1) & 0\end{vmatrix}\\
= -\begin{vmatrix} a_3+a_2 x+a_1 y & x+a_2 & y+a_1\\ b_3+b_2 x+b_1 y & x+b_2 & y+b_1\\ c_3+c_2 x+c_1 y & x+c_2 & y+c_1\end{vmatrix}.
\end{gather*}
Hier wurde die zweite Determinante aus der ersten erhalten, indem man die mit $x$ multiplicirt gedachte zweite Colonne und die mit $y$ multiplicirt gedachte dritte Colonne von der ersten subtrahirte. Daraus ging die dritte hervor durch Addition der mit $-1$ multiplicirten ersten Zeile zu den drei übrigen. Die letzte Determinante liefert die Entwicklung der eben erhaltenen nach den Elementen der letzten Colonne.

\textit{Beispiel} 2.
\begin{gather*}
\Delta = \begin{vmatrix} 1 & 1 & 1\\ \alpha & \beta & \gamma\\ \alpha^2 & \beta^2 & \gamma^2\end{vmatrix}
= \begin{vmatrix} 1 & 0 & 0\\ \alpha & \beta-\alpha & \gamma-\alpha\\ \alpha^2 & \beta^2-\alpha^2 & \gamma^2-\alpha^2\end{vmatrix}
=\\
\FolioM{44}= (\beta-\alpha)(\gamma-\alpha) \begin{vmatrix} 1 & 0 & 0\\ \alpha & 1 & 1\\ \alpha^2 & \beta+\alpha & \gamma+\alpha\end{vmatrix}\\
= (\beta-\alpha)(\gamma-\alpha) \begin{vmatrix} 1 & 0 & 0\\ \alpha & 1 & 0\\ \alpha^2 & \beta+\alpha & \gamma-\beta\end{vmatrix}\\
= (\beta-\alpha)(\gamma-\alpha)(\gamma-\beta) \begin{vmatrix} 1 & 0 & 0\\ \alpha & 1 & 0\\ \alpha^2 & \beta+\alpha & 1\end{vmatrix} = (\beta-\alpha)(\gamma-\alpha)(\gamma-\beta).
\end{gather*}
Ganz in derselben Weise erhält man der Reihe nach:

\textit{Beispiel} 3.
\begin{gather*}
\Delta = \begin{vmatrix} 1 & 1 & 1 & 1 & 1\\ \alpha_1 & \alpha_2 & \alpha_3 & \alpha_4 & \alpha_5\\ \alpha_1^2 & \alpha_2^2 & \alpha_3^2 & \alpha_4^2 & \alpha_5^2\\ \alpha_1^3 & \alpha_2^3 & \alpha_3^3 & \alpha_4^3 & \alpha_5^3\\ \alpha_1^4 & \alpha_2^4 & \alpha_3^4 & \alpha_4^4 & \alpha_5^4\end{vmatrix}
= \begin{vmatrix}
1 & 0 & 0 & 0 & 0\\
\alpha_1, & \alpha_2-\alpha_1, & \alpha_3-\alpha_1, & \alpha_4-\alpha_1, & \alpha_5-\alpha_1\\
\alpha_1^2, & \alpha_2^2-\alpha_1^2, & \alpha_3^2-\alpha_1^2, & \alpha_4^2-\alpha_1^2, & \alpha_5^2-\alpha_1^2\\
\alpha_1^3, & \alpha_2^3-\alpha_1^3, & \alpha_3^3-\alpha_1^3, & \alpha_4^3-\alpha_1^3, & \alpha_5^3-\alpha_1^3\\
\alpha_1^4, & \alpha_2^4-\alpha_1^4, & \alpha_3^4-\alpha_1^4, & \alpha_4^4-\alpha_1^4, & \alpha_5^4-\alpha_1^4
\end{vmatrix}\\
= (\alpha_2-\alpha_1)(\alpha_3-\alpha_1)(\alpha_4-\alpha_1)(\alpha_5-\alpha_1) \times\\
\times \begin{vmatrix}
1 & 0 & 0 & 0 & 0\\
\alpha_1 & 1 & 1 & 1 & 1\\
\alpha_1^2, & \alpha_1+\alpha_2, & \alpha_1+\alpha_3, & \alpha_1+\alpha_4, & \alpha_1+\alpha_5\\
\alpha_1^3, & \alpha_1^2+\alpha_1\alpha_2+\alpha_2^2, & \alpha_1^2+\alpha_1\alpha_3+\alpha_3^2, & \cdots, & \ldots\\
\alpha_1^4, & \alpha_1^3+\alpha_1^2\alpha_2+\alpha_1\alpha_2^2+\alpha_2^3, & \alpha_1^3+\alpha_1^2\alpha_3+\alpha_1\alpha_3^2+\alpha_3^3, & \cdots, & \ldots
\end{vmatrix}\\
= (\alpha_2-\alpha_1)(\alpha_3-\alpha_1)(\alpha_4-\alpha_1)(\alpha_5-\alpha_1) \times\\
\times \begin{vmatrix}
1 & 0 & 0 & 0 & 0\\
\alpha_1 & 1 & 0 & 0 & 0\\
\alpha_1^2, & \alpha_1+\alpha_2, & \alpha_3-\alpha_2, & \alpha_4-\alpha_2, & \alpha_5-\alpha_2\\[9pt]
\alpha_1^3, & \dfrac{\alpha_2^2-\alpha_1^2}{\alpha_2-\alpha_1}, & (\alpha_3-\alpha_2)\displaystyle\sum_{1}^{3}\alpha_i, & \alpha_4^2-\alpha_2^2+\alpha_1(\alpha_4-\alpha_2), & \ldots\\[12pt]
\alpha_1^4, & \dfrac{\alpha_2^4-\alpha_1^4}{\alpha_2-\alpha_1}, & \cdots, & \cdots, & \ldots
\end{vmatrix}\\
= (\alpha_2-\alpha_1)(\alpha_3-\alpha_1)(\alpha_4-\alpha_1)(\alpha_5-\alpha_1)(\alpha_3-\alpha_2)(\alpha_4-\alpha_2)(\alpha_5-\alpha_2) \times\\
\times \begin{vmatrix}
1 & 0 & 0 & 0 & 0\\
\alpha_1 & 1 & 0 & 0 & 0\\
\alpha_1^2, & \alpha_1+\alpha_2, & 1 & 1 & 1\\[9pt]
\alpha_1^3, & \dfrac{\alpha_2^2-\alpha_1^2}{\alpha_2-\alpha_1}, & \displaystyle\sum_{1}^{3}\alpha_i, & \alpha_1+\alpha_2+\alpha_4, & \alpha_1+\alpha_2+\alpha_5\\[12pt]
\alpha_1^4, & \dfrac{\alpha_2^3-\alpha_1^3}{\alpha_2-\alpha_1}, & \cdots, & \cdots, & \ldots
\end{vmatrix}\\
\FolioM{45}\begin{aligned}
={}& (\alpha_2-\alpha_1)(\alpha_3-\alpha_1)(\alpha_4-\alpha_1)(\alpha_5-\alpha_1)(\alpha_3-\alpha_2)(\alpha_4-\alpha_2)(\alpha_5-\alpha_2) \times\\
&{}\times
\left|
\begin{array}{lllll}
1 & 0 & 0 & 0 & 0 \\
\alpha_1 & 1 & 0 & 0 & 0 \\
\alpha_1^2, & \alpha_1+\alpha_2, & 1 & 0 & 0 \\[9pt]
\alpha_1^3, & \dfrac{\alpha_2^2-\alpha_1^2}{\alpha_2-\alpha_1}, & \displaystyle\sum_1^3\alpha_i, & \alpha_4-\alpha_3, & \alpha_5-\alpha_3 \\[12pt]
\alpha_1^4, & \dfrac{\alpha_2^4-\alpha_1^4}{\alpha_2-\alpha_1}, & \cdots, & (\alpha_4-\alpha_3)\displaystyle\sum_1^4\alpha_i, & (\alpha_5-\alpha_3)\left(\displaystyle\sum_1^5\alpha_i-\alpha_4\right)
\end{array}
\right|
\end{aligned}\\
= \prod_1^{\substack{5\\(i>k)}} \frac{(\alpha_i-\alpha_k)}{\alpha_5-\alpha_4} \times
\left|
\begin{array}{lllll}
1 & 0 & 0 & 0 & 0 \\
\alpha_1 & 1 & 0 & 0 & 0 \\
\alpha_1^2, & \alpha_1+\alpha_2, & 1 & 0 & 0 \\[9pt]
\alpha_1^3, & \dfrac{\alpha_2^2-\alpha_1^2}{\alpha_2-\alpha_1}, & \displaystyle\sum_1^3\alpha_i, & 1, & 1 \\[12pt]
\alpha_1^4, & \dfrac{\alpha_2^4-\alpha_1^4}{\alpha_2-\alpha_1}, & \cdots, & \displaystyle\sum_1^4\alpha_i, & \displaystyle\sum_1^5\alpha_i-\alpha_4
\end{array}
\right|\\
= \prod_1^{\substack{5\\(i>k)}} (\alpha_i-\alpha_k) \times
\left|
\begin{array}{lllll}
1 & 0 & 0 & 0 & 0 \\
\alpha_1 & 1 & 0 & 0 & 0 \\
\alpha_1^2, & \alpha_1+\alpha_2, & 1 & 0 & 0 \\[9pt]
\alpha_1^3, & \dfrac{\alpha_2^2-\alpha_1^2}{\alpha_2-\alpha_1}, & \displaystyle\sum_1^3\alpha_i, & 1, & 0 \\[12pt]
\alpha_1^4, & \dfrac{\alpha_2^4-\alpha_1^4}{\alpha_2-\alpha_1}, & \cdots, & \displaystyle\sum_1^4\alpha_i, & 1
\end{array}
\right|.
\end{gather*}

Die Determinante im letzten Ausdrucke besitzt aber (vergl. Nr.~\XR{30}, Beispiel 4) den Werth 1, also hat man
\[
\begin{aligned}
\Delta ={}& (\alpha_2-\alpha_1)(\alpha_3-\alpha_1)(\alpha_4-\alpha_1)(\alpha_5-\alpha_1)(\alpha_3-\alpha_2)(\alpha_4-\alpha_2)\\
& (\alpha_5-\alpha_2)(\alpha_4-\alpha_3)(\alpha_5-\alpha_3)(\alpha_5-\alpha_4).
\end{aligned}
\]

\textit{Anmerkung.} Dergleichen Determinanten wie (2) und (3) werden übrigens rascher auf folgende Weise berechnet. Man denkt sich $\alpha_1$ bis $\alpha_5$ als Veränderliche, und frägt sich, unter welcher Bedingung $\Delta=0$ wird. Dies geschieht aber, so oft zwei Colonnen in $\Delta$ einander gleich werden, d.\,i. also, wenn $\alpha_2=\alpha_1$, $\alpha_3=\alpha_1$ $\cdot$ $\cdot$ u.\,s.\,w., d.\,h. $\alpha_2-\alpha_1$, $\alpha_3-\alpha_1$ u.\,s.\,w. müssen Factoren von $\Delta$ sein. Auf diese Weise erhält man sofort
\[
\FolioM{46}\Delta = \varrho \prod_1^5 (\alpha_i-\alpha_k), \quad i>k.
\]
Es handelt sich noch $\varrho$ zu berechnen. In unserm Falle kann $\varrho$ nur noch eine Constante sein und zwar gleich $+1$, wie man durch Vergleichung des Diagonalgliedes von $\Delta$, mit dem Product aller Minuenden in $\Pi$ erkennt.

\textit{Beispiel} 4. Die Sätze dieses Paragraphen, insbesondere der letzte, leisten bei Berechnung von Determinanten, namentlich wenn die Elemente grosse Zahlen sind, werthvolle Dienste. Wir wollen dies in dem folgenden Beispiele zeigen.

Es ist:
\[
\Delta =
\begin{vmatrix}
18 & 36 & 58 & 50 \\
26 & 39 & 80 & 78 \\
17 & 39 & 55 & 45 \\
9 & 16 & 27 & 23
\end{vmatrix}
\]
zu berechnen.

Subtrahiert man die zweifache letzte Zeile von der ersten, ihr dreifaches von der zweiten und ihr zweifaches von der dritten, so kommt:
\[
\Delta =
\left|
\begin{array}{rrrr}
0 & 4 & 4 & 4 \\
-1 & -9 & -1 & 9 \\
-1 & 7 & 1 & -1 \\
9 & 16 & 27 & 23
\end{array}
\right|.
\]
Subtrahirt man von der letzten Zeile die vierfache erste, addirt sodann die dritte zur zweiten und subtrahirt endlich die letzte Colonne von der zweiten und dritten, dann erhält man der Reihe nach:
\begin{gather*}
\Delta =
\left|
\begin{array}{rrrr}
0 & 4 & 4 & 4 \\
-1 & -9 & -1 & 9 \\
-1 & 7 & 1 & -1 \\
9 & 0 & 11 & 7
\end{array}
\right|
=
\left|
\begin{array}{rrrr}
0 & 4 & 4 & 4 \\
-2 & -2 & 0 & 8 \\
-1 & 7 & 1 & -1 \\
9 & 0 & 11 & 7
\end{array}
\right|\\
=
\left|
\begin{array}{rrrr}
0 & 0 & 0 & 4 \\
-2 & -10 & -8 & 8 \\
-1 & 8 & 2 & -1 \\
9 & -7 & 4 & 7
\end{array}
\right|
= +4
\left|
\begin{array}{rrr}
2 & 10 & 8 \\
-1 & 8 & 2 \\
9 & -7 & 4
\end{array}
\right|.
\end{gather*}
Dividirt man in der letzten Determinante einmal die letzte Colonne, dann die erste Zeile durch den Factor 2, addirt alsdann die erste Zeile zur zweiten und subtrahirt das neunfache der ersten Zeile von der dritten, so erhält man endlich:
\begin{gather*}
\FolioM{47}\Delta = 16
\left|
\begin{array}{rrr}
1 & 5 & 2 \\
-1 & 8 & 1 \\
9 & -7 & 2
\end{array}
\right|
= 16
\left|
\begin{array}{rrr}
1 & 5 & 2 \\
0 & 13 & 3 \\
0 & -52 & -16
\end{array}
\right|
= -16
\left|
\begin{array}{rr}
13 & 3 \\
52 & 16
\end{array}
\right|\\
= -64
\left|
\begin{array}{rr}
13 & 3 \\
13 & 4
\end{array}
\right|
= -64\cdot 13
\left|
\begin{array}{rr}
1 & 3 \\
1 & 4
\end{array}
\right|
= -64\cdot 13(4-3) = -64\cdot 13 = -832.
\end{gather*}

\textit{Beispiel} 5. Man berechne die Determinante:
\[
\Delta =
\begin{vmatrix}
0 & \varrho & \sigma & \tau \\
\varrho & 0 & \tau & \sigma \\
\sigma & \tau & 0 & \varrho \\
\tau & \sigma & \varrho & 0
\end{vmatrix}.
\]
Addirt man die zweite, dritte und vierte Zeile zur ersten, so erhält man:
\[
\Delta =
\begin{vmatrix}
\varrho+\sigma+\tau & \varrho+\sigma+\tau & \varrho+\sigma+\tau & \varrho+\sigma+\tau \\
\varrho & 0 & \tau & \sigma \\
\sigma & \tau & 0 & \varrho \\
\tau & \sigma & \varrho & 0
\end{vmatrix}
= (\varrho+\sigma+\tau)
\begin{vmatrix}
1 & 1 & 1 & 1 \\
\varrho & 0 & \tau & \sigma \\
\sigma & \tau & 0 & \varrho \\
\tau & \sigma & \varrho & 0
\end{vmatrix}.
\]
Subtrahirt man ferner die zweite Colonne von der ersten, die dritte von der zweiten, die vierte von der dritten, so kommt:
\[
\Delta = (\varrho+\sigma+\tau)
\begin{vmatrix}
0 & 0 & 0 & 1 \\
\varrho & -\tau & \tau-\sigma & \sigma \\
\sigma-\tau & \tau & -\varrho & \varrho \\
\tau-\sigma & \sigma-\varrho & \varrho & 0
\end{vmatrix}
= (\varrho+\sigma+\tau)
\begin{vmatrix}
\varrho & -\tau & \tau-\sigma \\
\sigma-\tau & \tau & -\varrho \\
\tau-\sigma & \sigma-\varrho & \varrho
\end{vmatrix}.
\]
Addirt man hier die dritte zur zweiten Zeile, dann entsteht:
\begin{gather*}
\Delta = (\varrho+\sigma+\tau)
\begin{vmatrix}
\varrho & -\tau & \tau-\sigma \\
0 & \tau+\sigma-\varrho & 0 \\
\tau-\sigma & \sigma-\varrho & \varrho
\end{vmatrix}
= (\varrho+\sigma+\tau)(\tau+\sigma-\varrho)
\begin{vmatrix}
\varrho & \tau-\sigma \\
\tau-\sigma & \varrho
\end{vmatrix}\\
= (\varrho+\sigma+\tau)(\tau+\sigma-\varrho)(\varrho+\tau-\sigma)(\varrho-\tau+\sigma).
\end{gather*}

\SecMark{Partialdeterminanten höherer Ordnung}\GSec{4}{Partialdeterminanten höherer Ordnung.}

\Art{41}{41}{41. Begriff der Unterdeterminante zweiter Ordnung einer Determinante Δ}\textit{Begriff der Unterdeterminante zweiter Ordnung einer Determinante $\Delta$.} Es möge noch einmal daran erinnert werden, dass in keinem Gliede $G_\varrho$ einer Determinante zwei Elemente $a_{ik}$ und $a_{rs}$ als Factoren auftreten können, für welche $i=r$, oder $k=s$ wäre, da jedes Glied aus jeder Zeile und jeder Colonne ein und nur ein Element besitzt. Wählen wir nun aus allen $N$ Gliedern $G_\varrho$ diejenigen heraus, welche
\Folio{48}das Product $a_{ik}\cdot a_{rs}$ ($i\gtrless r$, $k\gtrless s$) als Factor haben und bezeichnen sie der Reihe nach mit
\weq{1}{G_{k_1},\ \ G_{k_2},\ \ G_{k_3},\ \cdots G_{k_\sigma}.}
Das Product aller übrigen Factoren eines dieser ausgewählten Glieder sei \textit{inclusive Modul} $\varepsilon_S$ mit $K_{k_\varrho}$ bezeichnet, so dass also die Beziehungen gelten:
\weq{2}{G_{k_1}=a_{ik}a_{rs}\cdot K_{k_1},\quad G_{k_2}=a_{ik}a_{rs}K_{k_2},\cdots \text{u.\,s.\,w.},\quad G_{k_\sigma}=a_{ik}a_{rs}K_{k_\sigma}.}
Die Summe aller dieser Glieder ist daher dargestellt durch
\weq{3}{\sum_{\varrho=1}^{\varrho=\sigma} G_{k_\varrho} = a_{ik}\,a_{rs}\sum_{\varrho=1}^{\varrho=\sigma} K_{k_\varrho},}
oder wenn wir
\weq{4}{\sum_{\varrho=1}^{\varrho=\sigma} K_{k_\varrho} = A_{\GInd{ir}{ks}}}
setzen, so erhalten wir:
\weq{5}{\sum_{\varrho=1}^{\varrho=\sigma} G_{k_\varrho} = a_{ik}\,a_{rs}\cdot A_{\GInd{ir}{ks}}.}
Wir nennen nun $A_{\GInd{ir}{ks}}$ die zum Producte $a_{ik}a_{rs}$ gehörige \textit{\Example{54}Partialdeterminante zweiter Ordnung} von $\Delta$, oder Minor zweiter Ordnung.

\Art{42}{42}{42. Beziehung des Minors zweiter Ordnung Air/ks zum Minor erster Ordnung Aik}\textit{Beziehung des Minors zweiter Ordnung $A_{\GInd{ir}{ks}}$} zum \textit{Minor erster Ordnung $A_{ik}$.} Die oben ausgewählten Glieder $G_{k_\varrho}$ müssen, da sie ja den Factor $a_{ik}$ enthalten, sämmtlich unter den bereits früher (Nr.~\XR{24}) herausgegriffenen Gliedern $G_{i_\varrho}$ auftreten, welche die Form besassen:
\weq{6}{G_{i_\varrho} = a_{ik}\cdot H_{i_\varrho}.}
Jedes Glied $G_{i_\varrho}$, dessen Factor $H_{i_\varrho}$ das Element $a_{rs}$ enthält, ist auch ein Glied $G_{k_\varrho}$. Bezeichnen wir also jeden solchen Factor $H_{i_\varrho}$, in welchem $a_{rs}$ auftritt, mit $H_{k_\varrho}$, dann besitzt dieser selbst wieder die Form
\weq{7}{H_{k_\varrho} = a_{rs}\cdot K_{k_\varrho},}
wenn wir unter $K_{k_\varrho}$ die Gesammtheit aller anderen Elemente in $H_{k_\varrho}$ verstehen, wie wir bereits in Nr.~\XR{41} festgesetzt haben.

Wir haben also auch wegen Gleichung (4) in Nr.~\XR{41} für die Summe aller dieser Factoren $H_{k_\varrho}$ die Beziehung
\[
\sum_{\varrho=1}^{\varrho=\sigma} H_{k_\varrho} = \sum_{\varrho=1}^{\varrho=\sigma} a_{rs} K_{k_\varrho} = a_{rs}\sum_{\varrho=1}^{\varrho=\sigma} K_{k_\varrho} = a_{rs}\,A_{\GInd{ir}{ks}}.
\]
\Folio{49}Nun ist aber anderntheils die Summe aller Grössen $H_{i_\varrho}$, aus denen die Grössen $H_{k_\varrho}$ gewählt sind, gerade die Determinante $A_{ik}$, und zwar der Minor zum Elemente $a_{ik}$ in der Determinante $\Delta$. Ganz ebenso ist die Summe aller Grössen $K_{k_\varrho}$ die Determinante $A_{\GInd{ir}{ks}}$, und zwar der Minor zum Elemente $a_{rs}$ in der Determinante $A_{ik}$. Wir erkennen sonach: \textit{Die Partialdeterminante $A_{\GInd{ir}{ks}}$ zweiter Ordnung von $\Delta$ ist Minor erster Ordnung von $A_{ik}$}, oder allgemeiner ausgesprochen: \textit{Unterdeterminanten von Unterdeterminanten sind selbst wieder Minoren der ursprünglichen Determinante.}

Es mag hierbei noch erwähnt sein, dass der Minor $A_{\GInd{ir}{ks}}$ nicht nur als Unterdeterminante zum Elemente $a_{rs}$ in der Determinante $A_{ik}$ dargestellt werden kann, sondern es kann genau ebenso gezeigt werden, dass $A_{\GInd{ir}{ks}}$ auch Unterdeterminante zu $a_{ik}$ in der Unterdeterminante $A_{rs}$ ist\GNote{Es ist also offenbar: $A_{\GInd{ir}{ks}} = \dfrac{\partial A_{ik}}{\partial a_{rs}} = \dfrac{\partial A_{rs}}{\partial a_{ik}} = \dfrac{\partial^2 \Delta}{\partial a_{ik}\,\partial a_{rs}}$.}.

\Art{43}{43}{43. Beispiel}\textit{Beispiel.} Greifen wir aus der Determinante
\[
\Delta = \begin{vmatrix} p & q & r & s\\ a & b & c & d\\ t & u & v & w\\ k & x & y & z \end{vmatrix}
\]
jene Glieder $G_{i_\varrho}$ heraus, welche das Element $r$ enthalten, so ist die Summe aller dieser Glieder nach Nr.~\XR{26} dargestellt durch
\[
\sum G_{i_\varrho} = r \cdot A_{13} = (-1)^{1+3} r \begin{vmatrix} a & b & d\\ t & u & w\\ k & x & z \end{vmatrix}
= r[auz - axw - tbz + txd + kbw - kud].
\]
Wählen wir nun aus diesen alle Glieder $G_{k_\varrho}$, die überdies das Element $d$ besitzen, so erhalten wir
\[
\sum G_{k_\varrho} = r[txd - kud] = rd[xt - ku] = rd \begin{vmatrix} x & u\\ k & t \end{vmatrix} = rd\, A_{\GInd{12}{34}}.
\]
Ganz ebenso gelangen wir zu dieser Summe, wenn wir aus $\Delta$ zunächst alle Glieder $\overline{G}_{i_\varrho}$ mit dem Factor $d$ entnehmen. Es ist dann:
\[
\FolioM{50}\sum \overline{G}_{i_\varrho} = d \cdot A_{24} = (-1)^{2+4} d \cdot \begin{vmatrix} p & q & r\\ t & u & v\\ k & x & y \end{vmatrix}
= d[puy - pxv - tqy + txr + kqv - kur].
\]
Sondert man in der letzten Form die Glieder mit dem Factor $r$ ab, so kommt:
\[
\sum G_{k_\varrho} = \sum \overline{G}_{k_\varrho} = d[txr - kur] = dr(tx - ku) = dr \begin{vmatrix} x & u\\ k & t \end{vmatrix}.
\]

\Art{44}{44}{44. Begriff des Minors dritter Ordnung}\textit{Begriff des Minors dritter Ordnung.} Die Erweiterung der vorhergehenden Entwicklung hat nun keine Schwierigkeiten mehr. Wählt man aus den $N$ Gliedern $G_\varrho$ jene aus, welche den Factor
\[
a_{ik}\, a_{rs}\, a_{lm}
\]
besitzen, wobei wieder $i, r, l$ einerseits und $k, s, m$ andrerseits von einander verschieden sein müssen, so bilden ganz wie vorhin die übrigen Factoren aller dieser Glieder selbst wieder eine Determinante, die wir analog incl. Vorzeichen mit $A_{\GInd{irl}{ksm}}$ bezeichnen. Wir nennen sie Partialdeterminante oder Minor dritter Ordnung, und die Summe aller dieser Glieder mit dem Factor $a_{ik} \cdot a_{rs} \cdot a_{lm}$ ist dargestellt durch
\[
a_{ik} . a_{rs} . a_{lm} . A_{\GInd{irl}{ksm}}.
\]
Wir können zu diesem Minor auf verschiedene Arten gelangen; man kann ihn auffassen als \textit{Minor erster Ordnung} zum Elemente $a_{lm}$ in der Partialdeterminante $A_{\GInd{ir}{ks}}$, oder zum Elemente $a_{rs}$ im Minor $A_{\GInd{il}{km}}$ oder zum Elemente $a_{ik}$ in der Unterdeterminante $A_{\GInd{rl}{sm}}$. Man kann ihn aber auch deuten als \textit{Minor zweiter Ordnung} von $A_{ik}$, oder von $A_{rs}$, oder von $A_{lm}$. Wir sehen also wieder den Satz bestätigt: Unterdeterminanten von Unterdeterminanten sind selbst Minoren der ursprünglichen Determinante.

\Art{45}{45}{45. Begriff des Minors pter Ordnung}\textit{Begriff des Minors $p^{\mathrm{ter}}$ Ordnung.} Greift man auf diese Weise ganz allgemein aus den $N$ Gliedern $G_\varrho$ diejenigen heraus, welche $p$ gemeinschaftliche Elemente als Factoren besitzen, etwa die Elemente:
\[
a_{i_1k_1}\ a_{i_2k_2}\ a_{i_3k_3} \ldots a_{i_pk_p},
\]
so umfasst die zugehörige Partialdeterminante $p^{\mathrm{ter}}$ Ordnung alle jene Elemente, welche die nicht gemeinschaftlichen Factoren der ausgewählten Glieder bilden. Diese Partialdeterminante $p^{\mathrm{ter}}$ Ordnung von $\Delta$, welche wir \textit{inclusive Vorzeichen} mit
\[
A_{\GInd{i_1 i_2 \ldots i_p}{ k_1 k_2 \ldots k_p}}
\]
\Folio{51}bezeichnen, ist Partialdeterminante $(p-1)^{\mathrm{ter}}$ Ordnung von $A_{i_1k_1}$, $(p-2)^{\mathrm{ter}}$ Ordnung von $A_{\GInd{i_1 i_2}{k_1 k_2}}$ u.\,s.\,w., kurz sie ist Minor jeder vorhergehenden Unterdeterminante, d.\,h. jedes Minors niedrigerer Ordnung.

\Art{46}{46}{46. Berechnung der Partialdeterminante zweiter Ordnung A12/12}\textit{Berechnung der Partialdeterminante zweiter Ordnung $A_{\GInd{12}{12}}$.} Der Minor zweiter Ordnung $A_{\GInd{12}{12}}$, also jener Minor, der zum Producte $a_{11}a_{22}$ gehört, kann nach den Entwicklungen in Nr.~\XR{42} aufgefasst werden als Unterdeterminante erster Ordnung des Elementes $a_{22}$ im Minor erster Ordnung $A_{11}$, dessen Matrix entsteht durch Unterdrückung der ersten Zeile und Colonne in $\Delta$. Es muss daher $A_{\GInd{12}{12}}$ genau ebenso aus $A_{11}$ erhalten werden, wie $A_{11}$ aus $\Delta$; d.\,h. da die Unterdeterminante $A_{11}$ dargestellt ist durch
\[
A_{11} = \begin{vmatrix} a_{22} & a_{23} & a_{24} & \ldots & a_{2n}\\ a_{32} & a_{33} & a_{34} & \ldots & a_{3n}\\ a_{42} & \hdotsfor{4}\\ \hdotsfor{5}\\ a_{n2} & a_{n3} & a_{n4} & & a_{nn} \end{vmatrix},
\]
so erhält man daraus die Matrix von $A_{\GInd{12}{12}}$ durch Unterdrückung der ersten Zeile und Colonne, d.\,i. jener beiden Reihen, die sich im Elemente $a_{22}$ schneiden. Dieselbe ist also:
\[
A_{\GInd{12}{12}} = \begin{vmatrix} a_{33} & a_{34} & a_{35} & \ldots & a_{3n}\\ a_{43} & a_{44} & a_{45} & \ldots & a_{4n}\\ a_{53} & \hdotsfor{4}\\ \hdotsfor{5}\\ a_{n3} & a_{n4} & a_{n5} & \ldots & a_{nn} \end{vmatrix},
\]
eine Matrix, die offenbar auch aus $\Delta$ erhalten werden kann durch Weglassung jener Zeilen und Colonnen, in deren Schnittpunkten die Elemente $a_{11}$ $a_{12}$ sich befinden.

\Art{47}{47}{47. Berechnung des Minors Air/ks}\textit{Berechnung des Minors $A_{\GInd{ir}{ks}}$.} Ist nun im allgemeinen Falle der Minor zweiter Ordnung $A_{\GInd{ir}{ks}}$ zu berechnen, so bringen wir zunächst durch cyclische Vertauschung die Elemente $a_{ik}$ und $a_{rs}$ in der Determinante $\Delta$ an die Stellen von $a_{11}$, bezw. $a_{22}$. Denken wir uns hierauf die erhaltene neue Determinante $D$ in den Elementen $b_{ik}$ geschrieben, so dass also
\[
\FolioM{52}D = \begin{vmatrix} b_{11} & b_{12} & b_{13} & \ldots & b_{1n}\\ b_{21} & b_{22} & \hdotsfor{2} & b_{2n}\\ b_{31} & \hdotsfor{4}\\ \hdotsfor{5}\\ b_{n1} & \hdotsfor{3} & b_{nn} \end{vmatrix},
\]
wobei
\weq{I}{
\begin{cases}
b_{11} = a_{ik},\quad b_{12} = a_{is},\quad b_{13} = a_{i1}\ldots\\
b_{21} = a_{rk},\quad b_{22} = a_{rs},\quad b_{23} = a_{r1}\ldots\\
b_{31} = a_{1k},\ldots\ \text{u.\,s.\,w.,}
\end{cases}
}
dann stimmen noch immer, wie wir früher (Nr.~\XR{20}) gesehen, beide Determinanten $D$ und $\Delta$ in allen einzelnen Gliedern überein, abgesehen im Allgemeinen vom Vorzeichen. Letzteres hat sich nach Nr.~\XR{22} um den Factor $(-1)^\nu$, wo
\[
\nu = (ir) + (ks) + i + k + r + s,
\]
geändert, indem $D$ durch Substitution der Werthe von $b_{ik}$ aus (I) bis auf diesen Factor $(-1)^\nu$ in $\Delta$ übergeht.

Während nun aber die Summe der Glieder, welche $b_{11}\,b_{22}$ in $D$ als Factor haben, dargestellt ist durch
\weq{1}{\sum \overline{G} = b_{11}\ b_{22} \cdot B_{\GInd{12}{12}},}
besitzen die nämlichen Glieder, entnommen aus der Determinante $\Delta$, die Factoren $a_{ik}\ a_{rs}$, und ihre Summe ist
\weq{2}{\sum G = a_{ik}\ a_{rs}\ A_{\GInd{ir}{ks}}.}
Nun ist aber anderntheils
\[
\sum G = (-1)^\nu \sum \overline{G},
\]
daher die Beziehung:
\[
a_{ik}\ a_{rs}\ A_{\GInd{ir}{ks}} = (-1)^\nu\ b_{11}\ b_{22}\ B_{\GInd{12}{12}},
\]
oder weil ja $a_{ik} = b_{11}$ und $a_{rs} = b_{22}$, so wird endlich:
\weq{3}{A_{\GInd{ir}{ks}} = (-1)^\nu\ B_{\GInd{12}{12}}, \quad \nu = (ir) + (ks) + i + k + r + s.}
Die Matrix des Minors $B_{\GInd{12}{12}}$ entsteht aber nach dem Vorigen durch Unterdrückung der ersten und zweiten Zeile und Colonne; das sind aber gerade jene Zeilen, die sich in $a_{ik}$ und $a_{rs}$ schneiden. Daher der Satz:
\begin{quote}
\Folio{53}\glqq Die Unterdeterminante zweiter Ordnung $A_{\GInd{ir}{ks}}$ zum Producte $a_{ik}\,a_{rs}$
in der Determinante $\Delta$ wird erhalten, wenn man in $\Delta$ die $i^{\mathrm{te}}$ und
$r^{\mathrm{te}}$ Zeile, die $k^{\mathrm{te}}$ und $s^{\mathrm{te}}$ Colonne unterdrückt und die
Determinante der so erhaltenen Matrix mit $(-1)^\nu$ multiplicirt, wo $\nu=(ir)+(ks)+i+k+r+s$.\grqq{}
\end{quote}

\Art{48}{48}{48. Berechnung des Minors pter Ordnung}\textit{Berechnung des Minors $p^{\mathrm{ter}}$ Ordnung.} Ganz auf dieselbe Weise zeigt man,
dass die Matrix des Minors $p^{\mathrm{ter}}$ Ordnung von $\Delta$, welcher zum Producte
\[
a_{i_1 k_1}\, a_{i_2 k_2}\, a_{i_3 k_3} \dots a_{i_p k_p}
\]
gehört, erhalten wird, indem man die $p$ Zeilen und Colonnen unterdrückt, die sich in diesen
Elementen schneiden. Die Determinante, deren Matrix sich aus den restirenden Colonnen und Zeilen
zusammensetzt, stellt, wenn man sie noch mit $(-1)^\nu$ multiplicirt, wo nach Nr.~\XR{23}
\[
\nu = (i_1\,i_2\,i_3 \cdots i_p) + (k_1\,k_2 \cdots k_p) + \sum_1^p i_\varrho + \sum_1^p k_\varrho,
\]
den Minor $p^{\mathrm{ter}}$ Ordnung dar.

\textit{Beispiel.} Der Minor vierter Ordnung zu dem Producte $a_{62}\,a_{53}\,a_{14}\,a_{31}$ in
\[
\Delta = \begin{vmatrix}
a_{11} & a_{12} & a_{13} & a_{14} & a_{15} & a_{16} \\
a_{21} & a_{22} & a_{23} & a_{24} & a_{25} & a_{26} \\
a_{31} & a_{32} & a_{33} & a_{34} & a_{35} & a_{36} \\
a_{41} & a_{42} & a_{43} & a_{44} & a_{45} & a_{46} \\
a_{51} & a_{52} & a_{53} & a_{54} & a_{55} & a_{56} \\
a_{61} & a_{62} & a_{63} & a_{64} & a_{65} & a_{66}
\end{vmatrix}
\]
ist dargestellt durch:
\[
A_{\GInd{6513}{2341}} = (-1)^\nu \begin{vmatrix} a_{25} & a_{26} \\ a_{45} & a_{46} \end{vmatrix},
\]
wo
\[
\begin{aligned}
\nu &= (6513)+(2341)+(6+5+1+3)+(2+3+4+1) \\
    &= 5+3+15+10 = 33,
\end{aligned}
\]
also:
\[
A_{\GInd{6513}{2341}} = -\left(a_{25}\,a_{46} - a_{45}\,a_{26}\right).
\]

\Art{49}{49}{49. Die correspondirende Determinante des Minors zweiter Ordnung}\textit{Die correspondirende Determinante des Minors zweiter Ordnung.} Wir hatten die Matrix
des Minors $A_{\GInd{ir}{ks}}$ erhalten durch Unterdrückung jenes Colonnen- und
Zeilenpaares, das sich in den Elementen $a_{ik}$ und $a_{rs}$ schneidet. Die nämlichen Zeilen
und Colonnen schneiden sich aber auch noch in zwei andern Elementen, nämlich in $a_{is}$ und
$a_{rk}$. Zum
\Folio{54}Producte dieser beiden gehört also ein Minor $A_{\GInd{ir}{sk}}$, der die nämliche Matrix
besitzt. Während aber die Unterdeterminante $A_{\GInd{ir}{ks}}$ den Factor $(-1)^\nu$, wo
\[
\nu = (ir)+(ks)+i+r+k+s,
\]
enthält, ist der Minor $A_{\GInd{ir}{sk}}$ multiplicirt mit $(-1)^{\bar\nu}$, wo
\[
\bar\nu = (ir)+(sk)+i+r+s+k.
\]
Die beiden Grössen $\nu$ und $\bar\nu$ sind nothwendig um eine und nur eine Einheit
verschieden, d.\,h. es besteht die Relation
\[
\bar\nu = \nu \pm 1,
\]
oder
\[
(-1)^{\bar\nu} = -(-1)^\nu.
\]
Daraus folgt, dass die beiden so erhaltenen Minoren nur durch das Vorzeichen sich unterscheiden,
d.\,h. dass
\[
A_{\GInd{ir}{ks}} = -A_{\GInd{ir}{sk}}.
\]
Sämmtliche Glieder der Determinante $\Delta$, welche die Glieder dieser beiden durch die
nämliche Matrix dargestellten Minoren zu Factoren haben, sind daher dargestellt durch den
Ausdruck:
\weq{$A$}{
\begin{aligned}
& a_{ik}\,a_{rs}\,A_{\GInd{ir}{ks}} + a_{is}\,a_{rk}\,A_{\GInd{ir}{sk}}
= \left(a_{ik}\,a_{rs} - a_{is}\,a_{rk}\right) A_{\GInd{ir}{ks}} \\
&= (-1)^\nu \begin{vmatrix} a_{ik} & a_{is} \\ a_{rk} & a_{rs} \end{vmatrix} \cdot
\begin{vmatrix}
a_{11} & a_{12} & \ldots & a_{1,k-1} & a_{1,k+1} & \ldots & a_{1,s-1} & a_{1,s+1} & \ldots & a_{1n} \\
a_{21} & a_{32} & \ldots & a_{2,k-1} & a_{2,k+1} & \ldots & a_{2,s-1} & a_{2,s+1} & \ldots & a_{2n} \\
a_{31} & \hdotsfor{9} \\
\hdotsfor{10} \\
a_{i-1,1} & a_{i-1,2} & \hdotsfor{7} & a_{i-1,n} \\
a_{i+1,1} & a_{i+1,1} & \hdotsfor{7} & a_{i+1,n} \\
\hdotsfor{10} \\
a_{r-1,1} & a_{r-1,2} & \hdotsfor{7} & a_{r-1,n} \\
a_{r+1,1} & a_{r+1,2} & \hdotsfor{7} & a_{r+1,n} \\
\hdotsfor{10} \\
a_{n1} & a_{n2} & a_{n3} & \hdotsfor{6} & a_{nn}
\end{vmatrix}.
\end{aligned}
}
Ist hierbei $i<r$, $k<s$ — eine Voraussetzung, die immer erlaubt ist und von der ich auch, wie
man erkennt, in der zweiten Matrix der Relation $(A)$ stillschweigend Gebrauch gemacht habe ---
so sind in beiden Matrices Reihen und Colonnen gut geordnet, in der ersten nach Voraussetzung, in
der zweiten a priori, da sie aus der gut ge\Folio{55}ordneten Matrix von $\Delta$ nur durch Unterdrückung von zwei Zeilen und Colonnen entsteht.
In diesem Falle reducirt sich $\nu$ auf die Summe der Indices allein, d.\,h. es ist:
\[
\nu = i+r+k+s,
\]
und man nennt nun die Determinante:
\[
(-1)^\nu \begin{vmatrix} a_{ik} & a_{is} \\ a_{rk} & a_{rs} \end{vmatrix}
\]
die \textit{\Example{11}correspondirende Determinante} zu der durch die Matrix von $A_{\GInd{ir}{ks}}$
dargestellten Determinante.

\Art{50}{50}{50. Die correspondirende Determinante des Minors dritter Ordnung}\textit{Die correspondirende Determinante des Minors dritter Ordnung.} Die Matrix des Minors
dritter Ordnung $A_{\GInd{irl}{ksm}}$ ergab sich aus der Matrix von $\Delta$ durch
Unterdrückung jener drei Zeilen und jener drei Colonnen, die sich in den Elementen $a_{ik}\,
a_{rs}\,a_{lm}$ schneiden. Genau auf dieselbe Matrix werden wir aber geführt, wenn wir die
Minoren zu irgend einem der Producte bestimmen, das aus $a_{ik}\cdot a_{rs}\cdot a_{lm}$ durch
Vertauschung der ersten oder auch der zweiten Indices entsteht, also zu den fünf weiteren
Producten:
\[
a_{ik}\,a_{ls}\,a_{rm}\,,\quad a_{rk}\,a_{is}\,a_{lm}\,,\quad a_{rk}\,a_{ls}\,a_{im}\,,\quad
a_{lk}\,a_{is}\,a_{rm}\,,\quad a_{lk}\,a_{rs}\,a_{im};
\]
denn dieselben enthalten keine andern Indices als die bereits in $a_{ik}\,a_{rs}\,a_{lm}$
auftretenden $i,\,r,\,l,\,k,\,s,\,m$, so dass bei Bildung der Matrix des jeweiligen Minors immer
dieselben Zeilen und Colonnen aus $\Delta$ zu streichen sind. Die Matrix zu
$A_{\GInd{irl}{ksm}}$ ist also auch Matrix für die Minoren, die aus $A_{\GInd{irl}{ksm}}$
durch Permutation etwa der ersten Indices entstehen, also zu:
\[
A_{\GInd{ilr}{ksm}}\,,\quad A_{\GInd{ril}{ksm}}\,,\quad A_{\GInd{rli}{ksm}}\,,\quad
A_{\GInd{lir}{ksm}}\,,\quad A_{\GInd{lri}{ksm}}.
\]
Während nun aber der Minor $A_{\GInd{irl}{ksm}}$ den Faktor $(-1)^\nu$ besitzt, wo
\[
\nu = (irl)+(ksm)+(i+r+l)+(k+s+m),
\]
muss das Vorzeichen der übrigen Minoren eben wegen der Permutation der Indices $(irl)$
wechseln, d.\,h. es müssen die Relationen bestehen:
\[
A_{\GInd{irl}{ksm}} = -A_{\GInd{ilr}{ksm}} = -A_{\GInd{ril}{ksm}} =
+A_{\GInd{rli}{ksm}} = +A_{\GInd{lir}{ksm}} = -A_{\GInd{lri}{ksm}}.
\]
Es ist daher die Summe aller jener Glieder, welche ein Glied irgend eines dieser sechs Minoren
als Factor haben, dargestellt durch den Ausdruck:
\begin{gather*}
\FolioM{56}\begin{aligned}
A_{\GInd{irl}{ksm}} \cdot \bigl( & a_{ik}\,a_{rs}\,a_{lm} - a_{ik}\,a_{ls}\,a_{rm} - a_{rk}\,a_{is}\,a_{lm} + a_{rk}\,a_{ls}\,a_{im}\\
& + a_{lk}\,a_{is}\,a_{rm} - a_{lk}\,a_{rs}\,a_{im} \bigr)
\end{aligned}\\
\setlength{\arraycolsep}{3pt}
= (-1)^\nu \begin{vmatrix} a_{ik} & a_{is} & a_{im} \\ a_{rk} & a_{rs} & a_{rm} \\ a_{lk} & a_{ls} & a_{lm} \end{vmatrix} \cdot
\setlength{\arraycolsep}{1.7pt}
\begin{vmatrix}
a_{11} & a_{22} & \ldots & a_{1,k-1} & a_{1,k+1} & \ldots & a_{1,s-1} & a_{1,s+1} & \ldots & a_{1,m-1} & a_{1,m+1} & \ldots & a_{1n} \\
\hdotsfor{13} \\
a_{i-1,1} & a_{i-1,2} & \hdotsfor{10} & a_{i-1,n} \\
a_{i+1,1} & a_{i+1,2} & \hdotsfor{10} & a_{i+1,n} \\
\hdotsfor{13} \\
a_{r-1,1} & a_{r-1,2} & \hdotsfor{10} & a_{r-1,n} \\
a_{r+1,1} & a_{r+1,2} & \hdotsfor{10} & a_{r+1,n} \\
\hdotsfor{13} \\
a_{l-1,1} & a_{l-1,2} & \hdotsfor{10} & a_{l-1,n} \\
a_{l+1,1} & a_{l+1,2} & \hdotsfor{10} & a_{l+1,n} \\
\hdotsfor{13} \\
a_{n1} & a_{n2} & \hdotsfor{4} & a_{n,s-1} & a_{n,s+1} & \hdotsfor{4} & a_{nn}
\end{vmatrix}
\end{gather*}
Ist hier wiederum $i<r<l$, und $k<s<m$, dann reducirt sich der Exponent $\nu$ auch hier auf die
Summe der Indices, so dass
\[
\nu = i+r+l+k+s+m,
\]
und die Determinante
\[
(-1)^\nu \begin{vmatrix} a_{ik} & a_{is} & a_{im} \\ a_{rk} & a_{rs} & a_{rm} \\
a_{lk} & a_{ls} & a_{lm} \end{vmatrix}
\]
wird dann die \textit{correspondirende Determinante} zu der durch die Matrix von
$A_{\GInd{irl}{ksm}}$ dargestellten Determinante genannt.

\Art{51}{51}{51. Die correspondirende Determinante des Minors pter Ordnung}\textit{Die correspondirende Determinante des Minors $p^{\mathrm{ter}}$ Ordnung.} Die beiden
vorhergehenden speciellen Fälle von correspondirenden Determinanten zeigen, dass deren Matrix
gerade durch jene Elemente gebildet ist, in welchen sich die bei Bildung des zugehörigen Minors
zweiter oder dritter Ordnung unterdrückten Zeilen und Colonnen schneiden. Die Erweiterung der
Definition einer correspondirenden Determinante ergiebt sich daher in folgender Weise. Greift man
aus der Matrix einer Determinante $\Delta$ irgend welche $\varrho$ Zeilen und $\varrho$
Colonnen heraus, so erhalten wir zwei kleinere Determinanten, und zwar 1) diejenige, deren Matrix
aus allen Elementen besteht, in welchen sich die $\varrho$ Colonnen und $\varrho$ Zeilen
schneiden; 2) diejenige, welche sich aus den in $\Delta$ übrig bleibenden Elementen
zusammensetzt. Die erste hat $\varrho$ Zeilen und $\varrho$ Colonnen, die zweite $\sigma$ Zeilen
und $\sigma$ Colonnen, so
\Folio{57}dass $\varrho + \sigma = n$. Bildet man das Product beider Determinanten, indem man die Summe der Glieder der einen mit der Summe der Glieder der andern multiplicirt, so bietet dasselbe — vom Vorzeichen abgesehen — alle Glieder der ursprünglichen Determinante, welche sowohl die Glieder der ersten als die der zweiten Determinante als Factor haben. Sind nun in den beiden Determinanten Zeilen und Colonnen gut geordnet und multiplicirt man die eine von ihnen mit der entsprechenden Potenz $(-1)^{\nu}$, so dass das Product derselben die betreffenden Glieder der ursprünglichen Determinanten \textit{inclusive} Vorzeichen liefert, dann nennt man die beiden Determinanten von $\varrho^2$, bezw. $\sigma^2$ Elementen \textit{correspondirende Determinanten}. Als Exponent $\nu$ kann hierbei die Summe aller Indices, welche entweder die Diagonalelemente der einen oder die der anderen Determinante besitzen, genommen werden.

Charakterisiren wir die Determinante $\Delta^{(\sigma)}$, deren Matrix nach Unterdrückung der $\varrho$ Colonnen und Zeilen sich aus den übrig bleibenden Elementen $a_{ik}$ zusammensetzt, durch die Elemente ihrer Diagonale setzen wir also
\[
\Delta^{(\sigma)} = + (a_{i_1 k_1}\, a_{i_2 k_2} \cdots a_{i_\sigma k_\sigma}),
\]
dann ist die correspondirende Determinante $\Delta^{(\varrho)}$ inclusive Vorzeichen dargestellt durch
\[
A_{\GInd{i_1 i_2 \cdots i_\sigma }{ k_1 k_2 \cdots k_\sigma}},
\]
so dass also:
\begin{gather*}
\Delta^{(\varrho)} = A_{\GInd{i_1 i_2 \cdots i_\sigma }{ k_1 k_2 \cdots k_\sigma}} = (-1)^{\nu} (a_{i'_1 k'_1}\, a_{i'_2 k'_2} \cdots a_{i'_\varrho k'_\varrho}),\\
\nu = \sum_1^\sigma i_\mu + \sum_1^\sigma k_\mu
\end{gather*}
und
\[
\varrho + \sigma = n.
\]

\Art{52}{52}{52. Beispiel}\textit{Beispiel} 1. Sei gegeben die Determinante
\[
\Delta = \begin{vmatrix} a_{11} & a_{12} & a_{13} & x_1 \\ a_{21} & a_{22} & a_{23} & x_2 \\ a_{31} & a_{32} & a_{33} & x_3 \\ x_1 & x_2 & x_3 & 0 \end{vmatrix}.
\]
Entwickelt man die Determinante in die Summe ihrer 24 Glieder, so werden Glieder mit $x_1^2$, $x_2^2$, $x_3^2$ auftreten. Interessirt es uns nur, die Coefficienten von $x_1^2$, $x_2^2$, $x_3^2$ kennen zu lernen, so werden sie uns rascher durch die in Nr.~\XR{49} gegebene Methode geliefert. Darnach sind die Glieder mit $x_1^2$ enthalten in
\[
\FolioM{58}(-1)^{\nu_1} b_{14}\, b_{41} \cdot B_{\GInd{14 }{ 41}} = (-1)^{\nu_1} x_1^2 \begin{vmatrix} a_{22} & a_{23} \\ a_{32} & a_{33} \end{vmatrix},
\]
wo
\[
\nu_1 = (14) + (41) + 1 + 4 + 4 + 1 = 11,
\]
es ist also der Coefficient von $x_1^2$
\[
= - (a_{22} a_{33} - a_{32} a_{23});
\]
die Glieder, welche $x_2^2$ und $x_3^2$ enthalten, werden geliefert durch
\begin{gather*}
(-1)^{\nu_2} b_{24}\, b_{42} \cdot B_{\GInd{24 }{ 42}} = (-1)^{\nu_2} x_2^2 \begin{vmatrix} a_{11} & a_{13} \\ a_{31} & a_{33} \end{vmatrix},\\
\nu_2 = (24) + (42) + 2 + 4 + 4 + 2 = 13;\\
(-1)^{\nu_3} b_{34}\, b_{43} \cdot B_{\GInd{34 }{ 43}} = (-1)^{\nu_3} x_3^2 \begin{vmatrix} a_{11} & a_{12} \\ a_{21} & a_{22} \end{vmatrix},\\
\nu_3 = (34) + (43) + 3 + 4 + 4 + 3 = 15.
\end{gather*}
Daher ist der Coefficient von $x_2^2$:
\[
- (a_{11} a_{33} - a_{31} a_{13}),
\]
und der Coefficient von $x_3^2$:
\[
- (a_{11} a_{22} - a_{21} a_{12}).
\]

\textit{Beispiel} 2. Sei gegeben die Determinante:
\[
\Delta = \begin{vmatrix}
a_1 & a_2 & a_3 & +\lambda^3 & 0 \\
b_1 & b_2 & b_3 & -3\lambda^2 & +\lambda^3 \\
c_1 & c_2 & c_3 & +3\lambda & -3\lambda^2 \\
d_1 & d_2 & d_3 & -1 & +3\lambda \\
e_1 & e_2 & e_3 & 0 & -1
\end{vmatrix}.
\]
Wir bestimmen die correspondirenden Determinanten zu den Minoren zweiter Ordnung
\GTag{1)}{
\Delta_1^{(2)} = \begin{vmatrix} b_1 & b_2 & b_3 \\ c_1 & c_2 & c_3 \\ d_1 & d_2 & d_3 \end{vmatrix} = + (bcd)
}
und
\[
\Delta_2^{(2)} = \begin{vmatrix} c_1 & c_2 & c_3 \\ d_1 & d_2 & d_3 \\ e_1 & e_2 & e_3 \end{vmatrix} = + (cde).
\]
Die correspondirende Determinante zu $\Delta_1^{(2)}$ ist
\begin{gather*}
A_{\GInd{234 }{ 123}} = \Delta_1^{(3)} = (-1)^{\nu_1} \begin{vmatrix} \lambda^3 & 0 \\ 0 & -1 \end{vmatrix},\\
= + \lambda^3\\
\nu_1 = 2 + 3 + 4 + 1 + 2 + 3 = 15,
\end{gather*}
\Folio{59}oder auch
\[
\nu_1 = 1 + 5 + 4 + 5 = 15.
\]
Die correspondirende Determinante zu $\Delta_2^{(2)}$ ist
\begin{gather*}
A_{\GInd{345 }{ 123}} = \Delta_2^{(3)} = (-1)^{\nu_2} \begin{vmatrix} \lambda^3 & 0 \\ -3\lambda^2 & +\lambda^3 \end{vmatrix},\\
= \lambda^6\\
\nu_2 = 3 + 4 + 5 + 1 + 2 + 3 = 18,
\end{gather*}
oder auch
\[
\nu_2 = 1 + 2 + 4 + 5 = 12.
\]

\SecMark{Entwicklung der Determinante in eine Summe von Producten correspondirender Determinanten}\GSec{5}{Entwicklung der Determinante in eine Summe von Producten correspondirender Determinanten.}

\Art{53}{53}{53. Summe aus Producten von Minoren (n-2)ter Ordnung und ihren correspondirenden Air / ks}\textit{Summe aus Producten von Minoren $(n-2)^{\mathrm{ter}}$ Ordnung und ihren correspondirenden $A_{\GInd{ir }{ ks}}$.} Wir hatten in Nr.~\XR{28} und \XR{29} bereits Entwicklungen der Determinante nach Minoren erster Ordnung gegeben und erhielten als eine derselben:
\weq{1}{
\Delta = a_{11} A_{11} + a_{12} A_{12} + \cdots a_{1n} A_{1n}.
}
Die Grössen $A_{1,k}$ sind nun aber selbst Determinanten und wir können sie wie die Determinante $\Delta$ nach ihren ersten Minoren, d.\,h. nach den zweiten Minoren der ursprünglichen Determinante entwickeln. Es ist dann:
\weq{2}{
\left\{\begin{aligned}
A_{11} &= a_{22} A_{\GInd{12}{12}} + a_{23} A_{\GInd{12}{13}} + \cdots\cdots a_{2n} A_{\GInd{12}{1n}} \\
A_{12} &= a_{21} A_{\GInd{12}{21}} + a_{23} A_{\GInd{12}{23}} + \cdots\cdots a_{2n} A_{\GInd{12}{2n}} \\
A_{13} &= a_{21} A_{\GInd{12}{31}} + a_{22} A_{\GInd{12}{32}} + a_{24} A_{\GInd{12}{34}} \cdots a_{2n} A_{\GInd{12}{3n}} \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
A_{1k} &= a_{21} A_{\GInd{12}{k1}} + \cdots a_{2,k-1} A_{\GInd{12}{k,k-1}} + a_{2,k+1} A_{\GInd{12}{k,k+1}} + \cdots a_{2n} A_{\GInd{12}{kn}} \ \text{u.\,s.\,w.}
\end{aligned}\right.
}
Tragen wir die so erhaltenen Entwicklungen für die Minoren $A_{1k}$ in Gleichung (1) ein, so bekommen wir:
\weq{3}{
\begin{aligned}
\Delta = a_{11} a_{22} A_{\GInd{12}{12}} &+ a_{11} a_{23} A_{\GInd{12}{13}} + \cdots + a_{11} a_{2n} A_{\GInd{12}{1n}} \\
{}+ a_{12} a_{21} A_{\GInd{12}{21}} &+ a_{12} a_{23} A_{\GInd{12}{23}} + \cdots \\
\cdots + a_{1k} a_{21} A_{\GInd{12}{k1}} \cdots\cdots &+ a_{1n} a_{2n-1} A_{\GInd{12}{n,n-1}}.
\end{aligned}
}
\Folio{60}Fragen wir uns, welche Elemente treten als Factoren der Minoren zweiter Ordnung in dieser Entwicklung auf, so erkennen wir, sie sind dadurch charakterisirt, dass ihre ersten Indices 1 und 2 sind, während in ihren zweiten Indices alle Amben der $n$ Zahlen $1\,2\cdots$ bis $n$ und zwar doppelt vertreten sind, einmal als Combination $(ik)$, dann als Combination $(ki)$. Fassen wir also je zwei Glieder $a_{2k}$ in der Summe
\weq{4}{
\Delta = \sum_{\substack{i=1\\k=1}}^{\substack{i=n\\k=n}} a_{1i}\, a_{2k}\, A_{\GInd{12}{ik}},
}
wo
\[
i \gtrless k,
\]
geeignet zusammen, nämlich solche zwei Glieder, deren eines die Elemente $a_{1i}\, a_{2k}$, und deren anderes die Elemente $a_{1k}\, a_{2i}$ als Factoren besitzt, so lässt sich die Gleichung (4) wegen
\[
A_{\GInd{12}{ik}} = - A_{\GInd{12}{ki}} \quad \text{(vgl. Nr.~\XR{49})}
\]
schreiben:
\weq{5}{
\Delta = \sum (a_{1i} a_{2k} - a_{1k} a_{2i}) A_{\GInd{12}{ik}} = \sum_{\substack{i=1\\k=2}}^{\substack{k=n\\i=n-1}} \begin{vmatrix} a_{1i} & a_{2i} \\ a_{1k} & a_{2k} \end{vmatrix} \cdot A_{\GInd{12}{ik}}, \quad k > i.
}
Diese Darstellung der Determinante $\Delta$ ist aber nichts Anderes, als eine Entwicklung derselben in eine Summe von Producten je zweier Minoren. Die erste Reihe der Minoren geht aus der Matrix hervor
\weq{$A$}{
\begin{vmatrix} a_{11} & a_{12} & \ldots & a_{1n} \\ a_{21} & a_{22} & \ldots & a_{2n} \end{vmatrix},
}
die zweite Reihe wird von den mit diesen Determinanten correspondirenden gebildet, deren Werth \textit{inclusive} Vorzeichen $(-1)^{\nu}$ dargestellt ist durch $A_{\GInd{12}{ik}}$, so dass
\[
A_{\GInd{12}{ik}} = (-1)^{\nu} (a_{3\varrho_1}\, a_{4\varrho_2} \cdots a_{n\varrho_{n-2}}),
\]
wo
\[
\varrho_1 < \varrho_2 \cdots < \varrho_{n-2}
\]
und von $i$ und $k$ verschieden,
und
\[
\nu = 1 + 2 + i + k \ \text{ist}.
\]
Die Summe aller Producte je zweier solcher correspondirender Determinanten liefert $\Delta$.

\NextFolio{61}\Art{54}{54}{54. Entwicklung in eine Summe von Producten aus Minoren (n-3)ter Ordnung und deren correspondirenden Determinanten}\textit{Entwicklung in eine Summe von Producten aus Minoren $(n-3)^{\mathrm{ter}}$
Ordnung und deren correspondirenden Determinanten.} Ganz ebenso lässt
sich $\Delta$ in eine Summe von Producten entwickeln, deren einer Factor
eine Determinante der dreizeiligen Matrix
\[
\begin{vmatrix}
a_{11} & a_{12} & \ldots & a_{1n} \\
a_{21} & a_{22} & \ldots & a_{2n} \\
a_{31} & a_{32} & \ldots & a_{3n}
\end{vmatrix},
\]
und deren anderer Factor die correspondirende Determinante
\[
A_{\GInd{1\ 2\ 3}{ i\ k\ r}} = (-1)^{\nu}\left(a_{4\varrho_1}\, a_{5\varrho_2}\cdots a_{n\varrho_{n-3}}\right), \quad \varrho_1 < \varrho_2 \cdots < \varrho_3
\]
und von $i$, $k$, $r$ verschieden,
\begin{equation*}
\tag*{und} \nu = 1+2+3+i+k+r
\end{equation*}
ist. Wir ersetzen zu dem Zwecke in der Gleichung (3) die Minoren
zweiter Ordnung durch ihre Entwicklung nach Minoren dritter Ordnung:
\[
A_{\GInd{1\ 2}{ i\ k}} = a_{31}A_{\GInd{1\ 2\ 3}{ i\ k\ 1}} + a_{32}A_{\GInd{1\ 2\ 3}{ i\ k\ 2}} + \cdots,
\]
dann treten in der Summe nur solche drei Elemente als Factoren der
Minoren dritter Ordnung auf, welche 1) als erste Indices 1, 2, 3 besitzen,
2) als zweite Indices irgend welche Ternen der Zahlen $(1\,2\cdots n)$,
und zwar ist jede solche Combination zu dreien sechs Mal vertreten,
entsprechend der Anzahl der Permutationen, welche drei Indices bilden
können. Fasst man wieder je sechs solche zusammengehörige Glieder
in der Entwicklung von $\Delta$ zusammen, so kommt, unter Berücksichtigung
der Resultate in Nr.~\XR{50}:
\begin{gather*}
\Delta = \sum_{\substack{i=1\\ k=1\\ r=1}}^{\substack{i=n\\ k=n\\ r=n}} \bigl(a_{1i}a_{2k}a_{3r} - a_{1i}a_{2r}a_{3k} - a_{1k}a_{2i}a_{3r} + a_{1k}a_{2r}a_{3i}
+ a_{1r}a_{2i}a_{3k} - a_{1r}a_{2k}a_{3i}\bigr)A_{\GInd{1\ 2\ 3}{ i\ k\ r}}\\
= \sum \begin{vmatrix}
a_{1i} & a_{2i} & a_{3i} \\
a_{1k} & a_{2k} & a_{3k} \\
a_{1r} & a_{2r} & a_{3r}
\end{vmatrix} \cdot A_{\GInd{1\ 2\ 3}{ i\ k\ r}},
\end{gather*}
wie oben behauptet wurde.

\Art{55}{55}{55. Allgemeiner Fall}\textit{Allgemeiner Fall.} So kann endlich jede Determinante $\Delta$ in
eine Summe von Producten entwickelt werden, deren Factoren Unterdeterminanten
beliebigen Grades sind. Man nimmt eine Matrix von
\Folio{62}$p$ Zeilen — oder etwa auch von $p$ Colonnen —, bildet daraus die
$\binom{n}{p}$ Determinanten $p^{\mathrm{ten}}$ Grades
\[
\Delta^{(p)} = \left(a_{i_1k_1}\, a_{i_2k_2}\, a_{i_3k_3}\cdots a_{i_pk_p}\right);
\]
zu jeder derselben bestimmt man die correspondirende Determinante
$(n-p)^{\mathrm{ten}}$ Grades
\[
\Delta^{(n-p)} = A_{\GInd{i_1\,i_2\cdots i_p}{ k_1\,k_2\cdots k_p}} = (-1)^{\nu}\left(a_{i_{p+1},\,k_{p+1}},\, a_{i_{p+2},\,k_{p+2}}\cdots a_{i_n,\,k_n}\right),
\]
wobei
\[
\nu = \sum_1^p i_\varrho + \sum_1^p k_\varrho.
\]
Die Summe aller Producte je zweier correspondirender Determinanten
liefert die ursprüngliche Determinante $\Delta$. Man hat also:
\[
\Delta = \sum \left(a_{i_1k_1}\, a_{i_2k_2}\cdots a_{i_pk_p}\right) \cdot A_{\GInd{i_1\,i_2\cdots i_p}{ k_1\,k_2\cdots k_p}}.
\]
Diese Entwicklung von $\Delta$ nach Producten ihrer Minoren hat zuerst
Laplace gegeben. (Recherches sur le calcul intégral et sur le système
du monde, 1772, Seite 304.)

\Art{56}{56}{56. Anwendungen des Laplace'schen Satzes bei Bildung von Relationen zwischen Unterdeterminanten}\textit{Anwendungen des Laplace'schen Satzes bei Bildung von Relationen
zwischen Unterdeterminanten.} Wir hatten in Nr 32 Relationen aufgestellt,
welche zwischen den Elementen einer Zeile oder Colonne und
Unterdeterminanten $1^{\mathrm{ter}}$ Ordnung bestehen, oder, wie wir uns jetzt auch
ausdrücken können, zwischen Minoren $(n-1)^{\mathrm{ter}}$ Ordnung und ihren
correspondirenden Determinanten. Die Methode, welche wir dort benutzten,
bestand darin, dass wir die Matrix $(A)$ in Nr.~\XR{28}, oder eine
ihr analoge durch eine Zeile erweiterten, die bereits in der Matrix
auftrat, und die so erhaltene Determinante nach den Elementen dieser
Zeile entwickelten. Der Satz von Laplace setzt uns nun in den Stand,
auf dieselbe Weise Relationen zwischen Minoren beliebigen Grades
herzustellen. Wir nehmen eine beliebige Matrix $(B)$ von $p$ Zeilen und
$n$ Colonnen, erweitern sie zu einer Matrix von $n$ Zeilen und $n$ Colonnen,
indem wir $n-p$ Zeilen hinzufügen, unter denen wenigstens eine bereits
in der Matrix $(B)$ selbst auftritt. Die durch diese neue Matrix
dargestellte Determinante verschwindet wegen der gleichen Zeilen.
Entwickelt man also dieselbe in eine Summe von Producten, deren
Factoren etwa die $\binom{n}{n-p}$ Determinanten der hinzugefügten Matrix
und die correspondirenden sind, so erhält man eine Relation zwischen
\Folio{63}Minoren $p^{\mathrm{ter}}$ und $n-p^{\mathrm{ter}}$ Ordnung irgend einer Determinante $\Delta$, von
deren Matrix die oben erwähnte Matrix $(B)$ ein Theil ist.

\Art{57}{57}{57. Beispiel}\textit{Beispiel} 1. Sei gegeben die fünfgliedrige Determinante:
\[
\Delta = \begin{vmatrix}
\alpha_1 & \beta_1 & \gamma_1 & \delta_1 & \varepsilon_1 \\
\alpha_2 & \beta_2 & \gamma_2 & \delta_2 & \varepsilon_2 \\
\alpha_3 & \beta_3 & \gamma_3 & \delta_3 & \varepsilon_3 \\
\alpha_4 & \beta_4 & \gamma_4 & \delta_4 & \varepsilon_4 \\
\alpha_5 & \beta_5 & \gamma_5 & \delta_5 & \varepsilon_5
\end{vmatrix} .
\]
Wir erhalten eine Relation zwischen Minoren zweiter und dritter Ordnung
derselben, wenn wir etwa die Matrix der zweiten, dritten und
vierten Zeile durch die Matrix der ersten und zweiten Zeile zu einer
neuen Matrix
\[
\Delta' = \begin{vmatrix}
\alpha_1 & \beta_1 & \gamma_1 & \delta_1 & \varepsilon_1 \\
\alpha_2 & \beta_2 & \gamma_2 & \delta_2 & \varepsilon_2 \\
\alpha_2 & \beta_2 & \gamma_2 & \delta_2 & \varepsilon_2 \\
\alpha_3 & \beta_3 & \gamma_3 & \delta_3 & \varepsilon_3 \\
\alpha_4 & \beta_4 & \gamma_4 & \delta_4 & \varepsilon_4
\end{vmatrix}
\]
erweitern; die durch sie dargestellte Determinante $\Delta'$ ist Null wegen
der Gleichheit der zweiten und dritten Zeile. Man kann sie nun wieder
mit der Determinante
\[
D = \left(b_{11}\ b_{22}\ b_{33}\ b_{44}\ b_{55}\right)
\]
vergleichen, letztere nach den Determinanten der beiden ersten Zeilen,
also nach den Determinanten der Matrix
\weq{$C$}{
\begin{vmatrix}
b_{11} & b_{12} & b_{13} & b_{14} & b_{15} \\
b_{21} & b_{22} & b_{23} & b_{24} & b_{25}
\end{vmatrix}
}
entwickeln, und in der Entwicklung hernach die Elemente $b_{ik}$ durch
die entsprechenden Elemente in $\Delta'$ ersetzen. Bezeichnen wir die zehn
Determinanten der Matrix $(C)$ mit
\[
(b_1b_2)_{12},\ (b_1b_2)_{13},\ (b_1b_2)_{14},\ (b_1b_2)_{15},\ (b_1b_2)_{23},\ (b_1b_2)_{24}\cdots (b_1b_2)_{45},
\]
dann ist die Entwicklung dargestellt durch
\[
D = \sum_{\substack{i=1\\ k=2}}^{\substack{k=5\\ i=4}} (b_1b_2)_{ik}\cdot B_{\GInd{1\ 2}{ i\ k}};
\]
hier ist
\[
B_{\GInd{1\ 2}{ i\ k}} = (-1)^{\nu_{ik}}\left(b_{3\varrho_1}\, b_{4\varrho_2}\, b_{5\varrho_3}\right),
\]
\Folio{64}wobei
\[
\begin{aligned}
&1)\quad \nu_{ik} = 1+2+i+k = 3+i+k,\\
&2)\quad \varrho_1,\ \varrho_2,\ \varrho_3 \gtrless i \text{ oder } k,\\
&3)\quad \varrho_1 < \varrho_2 < \varrho_3.
\end{aligned}
\]
Wir erhalten also:
\[
\begin{aligned}
D = {}& (-1)^{3+3}(b_1b_2)_{12}(b_{33}b_{44}b_{55}) + (-1)^{3+4}(b_1b_2)_{13}(b_{32}b_{44}b_{55}) \\
& + (-1)^{3+5}(b_1b_2)_{14}(b_{32}b_{43}b_{55}) + (-1)^{3+6}(b_1b_2)_{15}(b_{32}b_{43}b_{54}) \\
& + (-1)^{3+5}(b_1b_2)_{23}(b_{31}b_{44}b_{55}) + (-1)^{3+6}(b_1b_2)_{24}(b_{31}b_{43}b_{55}) \\
& + (-1)^{3+7}(b_1b_2)_{25}(b_{31}b_{43}b_{54}) + (-1)^{3+7}(b_1b_2)_{34}(b_{31}b_{42}b_{55}) \\
& + (-1)^{3+8}(b_1b_2)_{35}(b_{31}b_{42}b_{54}) + (-1)^{3+9}(b_1b_2)_{45}(b_{31}b_{42}b_{53}) .
\end{aligned}
\]
Ersetzt man hier die Werthe von $b_{ik}$ durch die entsprechenden Elemente in $\Delta'$, so kommt:
\[
\begin{aligned}
0 = {}& (\alpha_1\beta_2)(\gamma_2\delta_3\varepsilon_4) - (\alpha_1\gamma_2)(\beta_2\delta_3\varepsilon_4) + (\alpha_1\delta_2)(\beta_2\gamma_3\varepsilon_4) - (\alpha_1\varepsilon_2)(\beta_2\gamma_3\delta_4) \\
& + (\beta_1\gamma_2)(\alpha_2\delta_3\varepsilon_4) - (\beta_1\delta_2)(\alpha_2\gamma_3\varepsilon_4) + (\beta_1\varepsilon_2)(\alpha_2\gamma_3\delta_4) \\
& + (\gamma_1\delta_2)(\alpha_2\beta_3\varepsilon_4) - (\gamma_1\varepsilon_2)(\alpha_2\beta_3\delta_4) \\
& + (\delta_1\varepsilon_2)(\alpha_2\beta_3\gamma_4) .
\end{aligned}
\]

\Art{58}{58}{58. Beispiel}\textit{Beispiel} 2. Die viergliedrige Determinante
\[
D = \begin{vmatrix}
b_{11} & b_{12} & b_{13} & b_{14} \\
b_{21} & b_{22} & b_{23} & b_{24} \\
b_{31} & b_{32} & b_{33} & b_{34} \\
b_{41} & b_{42} & b_{43} & b_{44}
\end{vmatrix}
\]
giebt nach zweigliedrigen Unterdeterminanten entwickelt:
\[
\begin{aligned}
D = {}& \sum (b_1b_2)_{ik}B_{\GInd{1\,2}{ i\,k}} \\
= {}& (-1)^{3+3}(b_1b_2)_{12}(b_3b_4)_{34} + (-1)^{3+4}(b_1b_2)_{13}(b_3b_4)_{24} \\
& + (-1)^{3+5}(b_1b_2)_{14}(b_3b_4)_{23} + (-1)^{3+5}(b_1b_2)_{23}(b_3b_4)_{14} \\
& + (-1)^{3+6}(b_1b_2)_{24}(b_3b_4)_{13} + (-1)^{3+7}(b_1b_2)_{34}(b_3b_4)_{12} .
\end{aligned}
\]
Setzen wir nun
\[
b_{1i} = b_{3i} = a_i, \quad b_{2i} = b_{4i} = b_i,
\]
dann erhält $D$ zwei Paar gleiche Zeilen und geht über in
\begin{gather*}
\Delta = \begin{vmatrix}
a_1 & a_2 & a_3 & a_4 \\
b_1 & b_2 & b_3 & b_4 \\
a_1 & a_2 & a_3 & a_4 \\
b_1 & b_2 & b_3 & b_4
\end{vmatrix}
\begin{aligned}
&= (ab)_{12}(ab)_{34} - (ab)_{13}(ab)_{24} + (ab)_{14}(ab)_{23}\\
&\quad + (ab)_{23}(ab)_{14} - (ab)_{24}(ab)_{13} + (ab)_{34}(ab)_{12}
\end{aligned}\\
= 2\left\{(ab)_{12}(ab)_{34} - (ab)_{13}(ab)_{24} + (ab)_{14}(ab)_{23}\right\} = 0 .
\end{gather*}
\Folio{65}Bezeichnen wir noch kürzer $(-1)^\nu (ab)_{ik}$ mit $p_{ik}$, so liefert die Matrix $\Delta$
die Relation:
\[
p_{12}p_{34} + p_{13}p_{42} + p_{14}p_{23} = 0.
\]
Sie entsteht aus ihrem ersten Gliede $p_{12}p_{34}$, indem man die 3 Indices 2 3 4 cyclisch
vertauscht.

\Art{59}{59}{59. Berechnung des Werthes einer Determinante mit Hilfe der Laplace'schen Entwicklung}\textit{Berechnung des Werthes einer Determinante mit Hilfe der Laplace'schen
Entwicklung.} \textit{Beispiel} 1. Wir berechnen zunächst unter Anwendung dieser
Entwicklung von $\Delta$ noch einmal den Werth der Determinante (6) in Nr.~\XR{15}:
\[
\begin{aligned}
\Delta &= \begin{vmatrix} 3 & 1 & 1 & 2 \\ 1 & 5 & 0 & 3 \\ 2 & -2 & 1 & 6 \\ 0 & 4 & -5 & 3 \end{vmatrix}
= \begin{vmatrix} 3 & 1 \\ 1 & 5 \end{vmatrix} \cdot \begin{vmatrix} 1 & 6 \\ -5 & 3 \end{vmatrix}
- \begin{vmatrix} 3 & 1 \\ 1 & 0 \end{vmatrix} \cdot \begin{vmatrix} -2 & 6 \\ 4 & 3 \end{vmatrix}\\
&\quad + \begin{vmatrix} 3 & 2 \\ 1 & 3 \end{vmatrix} \cdot \begin{vmatrix} -2 & 1 \\ 4 & -5 \end{vmatrix}
+ \begin{vmatrix} 1 & 1 \\ 5 & 0 \end{vmatrix} \cdot \begin{vmatrix} 2 & 6 \\ 0 & 3 \end{vmatrix}
- \begin{vmatrix} 1 & 2 \\ 5 & 3 \end{vmatrix} \cdot \begin{vmatrix} 2 & 1 \\ 0 & -5 \end{vmatrix}
+ \begin{vmatrix} 1 & 2 \\ 0 & 3 \end{vmatrix} \cdot \begin{vmatrix} 2 & -2 \\ 0 & 4 \end{vmatrix}\\
&= (15-1)(3+30) - (0-1)(-6-24) + (9-2)(10-4)\\
&\quad + (0-5)(6-0) - (3-10)(-10-0) + (3-0)(8-0)\\
&= 14\cdot 33 - 30 + 42 - 30 - 70 + 24 = 398.
\end{aligned}
\]

\Art{60}{60}{60. Beispiel}\textit{Beispiel} 2. Wesentliche Vortheile für die Berechnung des Werthes einer
Determinante gewährt die Methode von Laplace dann, wenn die Matrix der Determinante eine
grössere Zahl von Elementen enthält, welche Null sind. Hierher gehört in erster Linie
der Fall, wobei jene Elemente verschwinden, in welchen sich $p$ Verticalreihen mit $q$
Zeilen schneiden. Wir können dann durch Vertauschung von Zeilen mit Zeilen und Colonnen mit
Colonnen die Elemente in der Matrix der gegebenen Determinante so ordnen, dass alle
verschwindenden Elemente selbst eine zusammenhängende Matrix von $p$ Colonnen und $q$
Zeilen bilden. Nehmen wir zunächst an $q = n - p$; die gegebene Determinante ist dann:
\[
\Delta = \begin{vmatrix}
a_{11} & \ldots & a_{1p} & a_{1p} & a_{1,p+1} & \ldots & a_{1n} \\
\hdotsfor{7} \\
a_{p1} & \ldots & a_{pp} & a_{p,p+1} & \hdotsfor{2} & a_{pn} \\
0 & \ldots & 0 & a_{p+1,p+1} & \hdotsfor{2} & a_{p+1,n} \\
0 & \ldots & 0 & \hdotsfor{4} \\
0 & \ldots & 0 & a_{n,p+1} & \hdotsfor{2} & a_{nn}
\end{vmatrix}.
\]
\Folio{66}Entwickeln wir sie nach der Methode von Laplace, indem wir die Determinanten aus der Matrix
\weq{$A$}{
\begin{vmatrix}
a_{11} & a_{12} & \ldots & a_{1p}\\
a_{21} & \hdotsfor{2} & a_{2p}\\
\hdotsfor{4}\\
a_{p1} & \hdotsfor{2} & a_{pp}\\
0 & 0 & \ldots & 0\\
0 & \hdotsfor{2} & 0\\
\hdotsfor{4}\\
0 & \hdotsfor{2} & 0
\end{vmatrix}
}
bilden, jede mit der correspondirenden Determinante multipliciren und die Summe über alle
Producte nehmen, so erkennt man, dass diese Summe sich auf das einzige Product
\[
\begin{vmatrix}
a_{11} & \ldots & a_{1p}\\
a_{21} & \ldots & a_{2p}\\
\hdotsfor{3}\\
a_{p1} & \ldots & a_{pp}
\end{vmatrix}
\cdot
\begin{vmatrix}
a_{p+1,p+1} & \ldots & a_{p+1,n}\\
a_{p+2,p+1} & \ldots & a_{p+2,n}\\
\hdotsfor{3}\\
a_{n,p+1} & \ldots & a_{nn}
\end{vmatrix}
= \Delta^{(p)} \cdot \Delta^{(n-p)}
\]
reducirt, weil ja alle Determinanten der Matrix $(A)$ — die in diesem Producte auftretende
ausgenommen — verschwinden.

\Art{61}{61}{61. Beispiel}\textit{Beispiel} 3. Nehmen wir zweitens an $q = n - p + 1$, dann enthält die Matrix
$(A)$ nicht mehr wie vorhin $p$ Colonnen und $p$ Zeilen nicht verschwindender Elemente,
sondern sie enthält nun eine Zeile mehr als sie Colonnen hat. Wir können dann aus ihr
\[
\binom{p+1}{p} = p+1
\]
nicht verschwindender Determinanten bilden und die zugehörigen correspondirenden
ermitteln; die Summe der $(p+1)$ Producte liefert dann die Determinante $\Delta$.

Sei z.\,B. gegeben:
\[
\Delta = \begin{vmatrix}
a_1 & b_1 & c_1 & d_1 & e_1 \\
a_2 & b_2 & c_2 & d_2 & e_2 \\
a_3 & b_3 & c_3 & d_3 & e_3 \\
0 & 0 & c_4 & d_4 & e_4 \\
0 & 0 & c_5 & d_5 & e_5
\end{vmatrix},
\]
\Folio{67}dann liefert die Entwicklung nach den Determinanten der Matrix der beiden ersten Colonnen:
\[
\begin{aligned}
\Delta &= \begin{vmatrix} a_1 & b_1 \\ a_2 & b_2 \end{vmatrix} \cdot
\begin{vmatrix} c_3 & d_3 & e_3 \\ c_4 & d_4 & e_4 \\ c_5 & d_5 & e_5 \end{vmatrix}
+ (-1)^{\nu_1} \begin{vmatrix} a_1 & b_1 \\ a_3 & b_3 \end{vmatrix} \cdot
\begin{vmatrix} c_2 & d_2 & e_2 \\ c_4 & d_4 & e_4 \\ c_5 & d_5 & e_5 \end{vmatrix}\\
&\quad + (-1)^{\nu_2} \begin{vmatrix} a_2 & b_2 \\ a_3 & b_3 \end{vmatrix} \cdot
\begin{vmatrix} c_1 & d_1 & e_1 \\ c_4 & d_4 & e_4 \\ c_5 & d_5 & e_5 \end{vmatrix},
\end{aligned}
\]
wobei
\begin{gather*}
\nu_1 = 1 + 2 + 1 + 3 = 7\\
\nu_2 = 1 + 2 + 2 + 3 = 8,
\end{gather*}
also:
\[
\Delta = (ab)_{12}(cde)_{345} - (ab)_{13}(cde)_{245} + (ab)_{23}(cde)_{145}.
\]

\Art{62}{62}{62. Entwicklung einer Determinante nach Producten von Elementen zweier sich schneidender Reihen}\textit{Entwicklung einer Determinante nach Producten von Elementen zweier sich
schneidender Reihen.} Manche Aufgaben lassen es wünschenswerth erscheinen, eine
Determinante nach den Elementen einer Zeile und Colonne gleichzeitig zu entwickeln. Wir
wollen dabei der Einfachheit halber annehmen, diese Elemente würden
die erste Zeile und Colonne bilden, die sich also in dem Elemente $a_{11}$ schneiden. Um zur
Entwicklungsformel zu gelangen, gehen wir wieder aus von der Gleichung in Nr.~\XR{28}:
\weq{1}{\Delta = a_{11}A_{11} + a_{12}A_{12} + \cdots a_{1n}A_{1n}.}
Von den darin auftretenden Minoren $A_{1i}$ entwickeln wir den ersten $A_{11}$ nicht weiter,
die übrigen aber nach den Unterdeterminanten der Elemente in der ersten \textit{Colonne}
(während wir sie in Nr.~\XR{53} (2) nach den Unterdeterminanten der Elemente in der ersten
\textit{Zeile} geordnet hatten).

Wir erhalten also:
\weq{2}{
\left\{
\begin{aligned}
A_{12} &= a_{21}A_{\GInd{12}{21}} + a_{31}A_{\GInd{13}{21}} + a_{41}A_{\GInd{14}{21}} + \cdots a_{n1}A_{\GInd{1n}{21}}\\
A_{13} &= a_{21}A_{\GInd{12}{31}} + a_{31}A_{\GInd{13}{31}} + a_{41}A_{\GInd{14}{31}} + \cdots a_{n1}A_{\GInd{1n}{31}}\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
A_{1k} &= a_{21}A_{\GInd{12}{k1}} + a_{31}A_{\GInd{13}{k1}} + \cdots + a_{k1}A_{\GInd{1k}{k1}} + \cdots + a_{n1}A_{\GInd{1n}{k1}}\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
A_{1n} &= a_{21}A_{\GInd{12}{n1}} + a_{31}A_{\GInd{13}{n1}} + a_{41}A_{\GInd{14}{n1}} \cdots + a_{n1}A_{\GInd{1n}{n1}}
\end{aligned}
\right.
}
\Folio{68}Tragen wir diese Werthe in $\Delta$ ein, so kommt:
\weq{3}{
\begin{aligned}
\Delta &= a_{11}A_{11} + a_{21}a_{12}A_{\GInd{12}{21}} + a_{31}a_{12}A_{\GInd{13}{21}} + \cdots + a_{n1}a_{12}A_{\GInd{1n}{21}}\\
&\quad + a_{21}a_{13}A_{\GInd{12}{31}} + a_{31}a_{13}A_{\GInd{13}{31}} + \cdots\\
&\quad \cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
&\quad + a_{21}a_{1,k-1}A_{\GInd{12}{k1}} + \cdots + a_{n1}a_{1n}A_{\GInd{1n}{n1}}.
\end{aligned}
}
Man erkennt, dass in dieser Summe durchgehends die Factoren der Minoren $A_{\GInd{1i}{k1}}$
Producte von Elementen sind, welche der ersten Zeile und ersten Colonne angehören, und zwar
tritt jedes solche Product $a_{i1}a_{1k}$ nur einmal auf, indem jedes der $(n-1)$ Elemente der
ersten Zeile mit jedem der $(n-1)$ Elemente der ersten Colonne — $a_{11}$ ist ja
ausgeschlossen — multiplicirt wird. Wir können also, die $(n-1)^2$ Glieder der obigen
Entwicklung zusammenfassend, die Gleichung (3) schreiben:
\weq{4}{\Delta = a_{11}A_{11} + \sum a_{i1}a_{1k}A_{\GInd{1i}{k1}},}
oder, weil
\[
A_{\GInd{1i}{k1}} = -A_{\GInd{1i}{1k}}\quad \text{(vergleiche Nr.~\XR{49})},
\]
so wird endlich die gesuchte Entwicklung dargestellt durch
\begin{gather*}
\Delta = a_{11}A_{11} - \sum a_{i1}a_{1k}A_{\GInd{1i}{1k}}, \tag{5}\\
k\ \text{und}\ i > 1,
\end{gather*}
wobei erinnert sei, dass $A_{\GInd{1k}{1i}}$ der Minor erster Ordnung des Elements
$a_{ik}$ in der Determinante $A_{11}$ ist. Wir erhalten sonach die Regel:
\begin{quote}
\glqq Um eine Determinante nach den Producten der Elemente zweier sich schneidender Reihen zu
entwickeln, bilde man die Determinante $A_{11}$, so wie ihre $(n-1)^2$ ersten Minoren
$A_{\GInd{1k}{1i}}$. Jeden derselben multiplicire man mit dem entsprechenden Producte $a_{i1}a_{1k}$, addire alle
Producte und subtrahire die Summe von $a_{11}A_{11}$\grqq{}.
\end{quote}

\Art{63}{63}{63. Entwicklung einer Determinante nach den Producten von Elementen zweier Paare sich schneidender Reihen}\textit{Entwicklung einer Determinante nach den Producten von Elementen zweier Paare
sich schneidender Reihen.} Bisweilen tritt auch die Frage auf, wie lässt sich eine
Determinante in der Weise entwickeln, dass sie nach Producten geordnet ist, deren beide erste
Factoren zweigliedrige Determinanten sind, entnommen aus der Matrix der zwei ersten Zeilen
und der Matrix der zwei ersten Colonnen. Mit Hilfe der
\Folio{69}Zerlegung einer Determinante nach der Methode von Laplace können wir auch diese Frage erledigen.

Wir können zunächst nach Laplace die Determinante entwickeln nach den zweigliedrigen Determinanten der Matrix
\[
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1n}\\
a_{21} & a_{22} & a_{23} & \ldots & a_{2n}
\end{vmatrix}.
\]
Sondern wir hier von vornherein in dieser Summe die Producte
\[
\begin{vmatrix} a_{11} & a_{12}\\ a_{21} & a_{22}\end{vmatrix}\cdot A_{\GInd{12}{12}},\quad
\sum\begin{vmatrix} a_{11} & a_{1i}\\ a_{21} & a_{2i}\end{vmatrix}\cdot A_{\GInd{12}{1i}},\quad
\sum\begin{vmatrix} a_{12} & a_{1i}\\ a_{22} & a_{2i}\end{vmatrix}\cdot A_{\GInd{12}{2i}}
\]
ab, dann sind die übrigen nur Producte von Determinanten der Matrix
\weq{$B$}{
\begin{vmatrix} a_{13} & a_{14} & \ldots & a_{1n}\\ a_{23} & a_{24} & \ldots & a_{2n}\end{vmatrix}
}
in die entsprechenden correspondirenden Determinanten
\[
A_{\GInd{12}{ik}} = (-1)^{\nu}\,(a_{3\varrho_1} a_{4\varrho_2} a_{5\varrho_3} \cdots a_{n\varrho_{n-2}}),
\]
wobei
\[
\begin{aligned}
&\text{1)}\quad \nu = 1+2+i+k,\\
&\text{2)}\quad k>i>2,\\
&\text{3)}\quad \varrho_1<\varrho_2<\varrho_3\cdots<\varrho_{n-2},
\end{aligned}
\]
und alle $\varrho_n$ von $k$ und $i$ verschieden sind.

Wir haben somit als erstes Resultat:
\weq{1}{
\begin{aligned}
\Delta = {}& \begin{vmatrix} a_{11} & a_{12}\\ a_{21} & a_{22}\end{vmatrix}\cdot A_{\GInd{12}{12}}
+ \sum_{i=3}^{i=n}\begin{vmatrix} a_{11} & a_{1i}\\ a_{21} & a_{2i}\end{vmatrix}\cdot A_{\GInd{12}{1i}}\\
&+ \sum_{i=3}^{i=n}\begin{vmatrix} a_{12} & a_{1i}\\ a_{22} & a_{2i}\end{vmatrix}\cdot A_{\GInd{12}{2i}}
+ \sum_{\substack{i=3\\k=4}}^{\substack{k=n\\i=n-1}}\begin{vmatrix} a_{1i} & a_{1k}\\ a_{2i} & a_{2k}\end{vmatrix}\cdot A_{\GInd{12}{ik}},\quad k>i>2.
\end{aligned}
}
Jeder der in der letzten Form dieser Entwicklung auftretenden Minoren zweiter Ordnung lässt sich nun aber wieder in eine Summe von Producten entwickeln, deren einer Factor eine Determinante der Matrix
\weq{$C$}{
\begin{vmatrix}
a_{31} & a_{32}\\
a_{41} & a_{42}\\
a_{51} & a_{52}\\
\hdotsfor{2}\\
a_{n1} & a_{n2}
\end{vmatrix}
}
ist, während der andere von der entsprechenden correspondirenden
\Folio{70}Determinante, einem Minor vierter Ordnung von $\Delta$, gebildet wird. Diese Minoren vierter Ordnung sind also der Determinante entnommen
\[
A_{\GInd{12}{12}} = \begin{vmatrix}
a_{33} & a_{34} & \ldots & a_{3n}\\
a_{43} & \alpha_{44} & \ldots & a_{4n}\\
a_{53} & a_{54} & \ldots & a_{5n}\\
\hdotsfor{4}\\
a_{n3} & a_{n4} & \ldots & a_{nn}
\end{vmatrix};
\]
sie sind die sämmtlichen Unterdeterminanten zweiter Ordnung von $A_{\GInd{12}{12}}$. Trägt man nun diese Entwicklungen der Minoren $A_{\GInd{12}{ik}}$ in den vierten Term der Gleichung (1) ein, so erhalten wir:
\[
\begin{aligned}
\Delta = {}& \begin{vmatrix} a_{11} & a_{12}\\ a_{21} & a_{22}\end{vmatrix}\cdot A_{\GInd{12}{12}}
+ \sum_{i=3}^{i=n}\begin{vmatrix} a_{11} & a_{1i}\\ a_{21} & a_{2i}\end{vmatrix}\cdot A_{\GInd{12}{1i}}
+ \sum_{i=3}^{i=n}\begin{vmatrix} a_{12} & a_{1i}\\ a_{22} & a_{2i}\end{vmatrix}\cdot A_{\GInd{12}{2i}}\\
&+ \sum \begin{vmatrix} a_{1i} & a_{1k}\\ a_{2i} & a_{2k}\end{vmatrix}\cdot \begin{vmatrix} a_{\varrho1} & a_{\varrho2}\\ a_{\sigma1} & a_{\sigma2}\end{vmatrix}\cdot A_{\GInd{12\varrho\sigma}{ik12}},
\end{aligned}
\]
wo
\[
\begin{aligned}
&\sigma>\varrho,\\
&k>i,
\end{aligned}
\]
und $i\varrho$ einestheils, $k\sigma$ anderntheils alle Werthe von 3, resp. 4 bis $n-1$, resp. $n$ annimmt.

Der letzte Term enthält die gesuchte Entwicklung. Er entsteht, indem man einmal alle Determinanten der Matrix $(B)$, und dann alle Determinanten der Matrix $(C)$ bildet, jedesmal also
\[
\binom{n-2}{2} = \frac{(n-2)(n-3)}{2}
\]
an der Zahl. Jede Determinante des einen Systems multiplicire man mit jeder des andern Systems und füge zum Product noch als dritten Factor jene Unterdeterminante vierter Ordnung von $\Delta$, deren Matrix entsteht, wenn man im Minor $A_{\GInd{12}{12}}$ die beiden Zeilen und Colonnen streicht, denen die beiden vorhergehenden Factoren entnommen sind. Die Summe aller Producte liefert das gewünschte Resultat.

\Art{64}{64}{64. Specielle Fälle}\textit{Specielle Fälle.} Man wird sich natürlich im Allgemeinen nicht der in 62 und 63 klargelegten Methoden bedienen, um eine Determinante zu berechnen, sondern die bereits früher gegebenen, bequemeren vorziehen. Am interessantesten sind diese Entwicklungen, sobald jene Elemente verschwinden, in welchen sich die betreffenden Zeilen und Colonnen, nach denen zu entwickeln ist, schneiden; also im
\Folio{71}ersten Falle, wenn $a_{11}=0$, im zweiten, wenn $a_{11}=a_{12}=a_{21}=a_{22}=0$. Diese Fälle treten in der That bei manchen Problemen der analytischen Geometrie auf. Ist $a_{11}=0$, so reducirt sich die Entwicklung in Nr.~\XR{62} (5) auf
\[
\Delta = -\sum a_{1i}\,a_{k1}\cdot A_{\GInd{1k}{1i}},
\]
und im zweiten Falle, sind $a_{11}=a_{12}=a_{21}=a_{22}=0$, so wird
\[
\Delta = \sum \begin{vmatrix} a_{1i} & a_{1k}\\ a_{2i} & a_{2k}\end{vmatrix}\cdot \begin{vmatrix} a_{\varrho1} & a_{\varrho2}\\ a_{\sigma1} & a_{\sigma2}\end{vmatrix}\cdot A_{\GInd{12\varrho\sigma}{ik12}},
\]
da ja die zweigliederigen Determinanten in den vorausgehenden Formen stets eine Colonne von verschwindenden Elementen besitzen.

\Art{65}{65}{65. Beispiel}\textit{Beispiel} 1. Die bereits in Nr.~\XR{52} als Beispiel verwendete Determinante
\[
\Delta = \begin{vmatrix}
a_{11} & a_{12} & a_{13} & x_1\\
a_{21} & a_{22} & a_{23} & x_2\\
a_{31} & a_{32} & a_{33} & x_3\\
x_1 & x_2 & x_3 & 0
\end{vmatrix}
\]
wollen wir direct nach den Variabeln $x_1\,x_2\,x_3$, also nach den Elementen der letzten Zeile und Colonne, gleichzeitig entwickeln. Die Entwicklungsformel ist gegeben durch:
\[
\Delta = a_{44}\,A_{44} - \sum a_{i4}\,a_{4k}\,A_{\GInd{4i}{4k}},
\]
oder weil hier $a_{44}=0$
\[
\Delta = -\sum a_{i4}\,a_{4k}\,A_{\GInd{4i}{4k}},\quad i \text{ und } k<4.
\]
Wir erhalten sonach, wenn wir die Summe entsprechend $x_i^2$ und $x_i x_k$ in zwei Theile trennen,
\[
\Delta = -\sum_{i=3}^{i=1} a_{i4}\,a_{4i}\,A_{\GInd{4i}{4i}} - \sum_{i\gtrless k}^{\substack{i=1\,2\,3\\k=1\,2\,3}} a_{i4}\,a_{4k}\,A_{\GInd{4i}{4k}}.
\]
Hierin ist:
\[
\begin{gathered}
A_{\GInd{41}{41}} = (-1)^{\nu_1}(a_{22}a_{33}),\quad \nu_1=(41)+(41)+2(4+1)=12,\\
A_{\GInd{42}{42}} = (-1)^{\nu_2}(a_{11}a_{33}),\quad \nu_2=(42)+(42)+2(4+2)=14,\\
A_{\GInd{43}{43}} = (-1)^{\nu_3}(a_{11}a_{22}),\quad \nu_3=(43)+(43)+2(4+3)=16,\\
\begin{aligned}
A_{\GInd{41}{42}} &= (-1)^{\nu_4}(a_{21}a_{33}-a_{31}a_{23}), & \ \nu_4&=13, & \quad A_{\GInd{42}{43}} &= (-1)^{\nu_7}(a_{11}a_{32}-a_{31}a_{12}), & \ \nu_7&=15,\\
A_{\GInd{41}{43}} &= (1-)^{\nu_5}(a_{21}a_{32}-a_{31}a_{22}), & \nu_5&=14, & A_{\GInd{43}{41}} &= (-1)^{\nu_8}(a_{12}a_{23}-a_{13}a_{22}), & \nu_8&=14,\\
A_{\GInd{42}{41}} &= (-1)^{\nu_6}(a_{12}a_{33}-a_{13}a_{32}), & \nu_6&=13, & A_{\GInd{43}{42}} &= (-1)^{\nu_9}(a_{11}a_{23}-a_{13}a_{21}), & \nu_9&=15,
\end{aligned}
\end{gathered}
\]
also
\[
\FolioM{72}\begin{aligned}
\Delta ={}& -\{x_1^{2}(a_{22}a_{33}-a_{23}a_{32})+x_2^{2}(a_{11}a_{33}-a_{31}a_{13})+x_3^{2}(a_{11}a_{22}-a_{21}a_{12})\}\\
&+\{x_1x_2(a_{21}a_{33}-a_{31}a_{23}+a_{12}a_{33}-a_{32}a_{13})-x_1x_3(a_{21}a_{32}-a_{31}a_{22}\\
&\quad +a_{12}a_{23}-a_{22}a_{13})+x_2x_3(a_{11}a_{32}-a_{31}a_{12}+a_{11}a_{23}-a_{21}a_{13})\}.
\end{aligned}
\]

\Art{66}{66}{66. Beispiel}\textit{Beispiel} 2. Für die Determinante
\[
\Delta = \begin{vmatrix}
a_1 & a_2 & a_3 & x_1 & y_1\\
b_1 & b_2 & b_3 & x_2 & y_2\\
c_1 & c_2 & c_3 & x_3 & y_3\\
x_1 & x_2 & x_3 & 0 & 0\\
y_1 & y_2 & y_3 & 0 & 0
\end{vmatrix}
\]
liefert die Entwicklung
\[
\Delta = \sum \begin{vmatrix} a_{4i} & a_{4k}\\ a_{5i} & a_{5k}\end{vmatrix}\cdot \begin{vmatrix} a_{\varrho4} & a_{\varrho5}\\ a_{\sigma4} & a_{\sigma5}\end{vmatrix}\cdot A_{\GInd{45\varrho\sigma}{ik45}},\quad \left\{\begin{array}{l}\varrho<\sigma<4\\ i<k<4\end{array}\right.
\]
folgenden Werth:
\begin{gather*}
\begin{aligned}
\Delta = {}& (-1)^{\nu_1}\begin{vmatrix} x_1 & y_1\\ x_2 & y_2\end{vmatrix}^2 c_3
+ (-1)^{\nu_2}\begin{vmatrix} x_1 & y_1\\ x_3 & y_3\end{vmatrix}^2 b_2
+ (-1)^{\nu_3}\begin{vmatrix} x_2 & y_2\\ x_3 & y_3\end{vmatrix}^2 a_1\\
&+ \begin{vmatrix} x_1 & y_2\\ x_2 & y_2\end{vmatrix}\left\{(-1)^{\nu_4}\begin{vmatrix} x_1 & y_2\\ x_3 & y_3\end{vmatrix} b_3 + (-1)^{\nu_5}\begin{vmatrix} x_2 & y_2\\ x_3 & y_3\end{vmatrix} a_3\right\}\\
&+ \begin{vmatrix} x_1 & y_1\\ x_3 & y_3\end{vmatrix}\left\{(-1)^{\nu_6}\begin{vmatrix} x_1 & y_1\\ x_2 & y_2\end{vmatrix} c_2 + (-1)^{\nu_7}\begin{vmatrix} x_2 & y_2\\ x_3 & y_3\end{vmatrix} a_2\right\}\\
&+ \begin{vmatrix} x_2 & y_2\\ x_3 & y_3\end{vmatrix}\left\{(-1)^{\nu_8}\begin{vmatrix} x_1 & y_1\\ x_2 & y_2\end{vmatrix} c_1 + (-1)^{\nu_9}\begin{vmatrix} x_1 & y_1\\ x_3 & y_3\end{vmatrix} b_1\right\};
\end{aligned}\\
\begin{aligned}
\nu_1&=(4512)+(1245)+24=4+0+24=28,\quad \nu_2=30,\quad \nu_3=32\\
\nu_4&=(4513)+(1245)+25=4+0+25=29,\quad \nu_5=30\\
\nu_6&=(4512)+(1345)+25=4+0+25=29,\quad \nu_7=31\\
\nu_8&=(4512)+(2345)+26=4+0+26=30,\quad \nu_9=31,\\
\Delta &= c_3(x_1y_2)^2 + b_2(x_1y_3)^2 + a_1(x_2y_3)^2 - (b_3+c_2)(x_1y_2)(x_1y_3)\\
&\quad + (a_3+c_1)(x_1y_2)(x_2y_3) - (a_2+b_1)(x_2y_3)(x_1y_3).
\end{aligned}
\end{gather*}

\Art{67}{67}{67. Begriff der Ränderung einer Determinante}\textit{Begriff der Ränderung einer Determinante.} Die in Beispiel 1 und 2 aufgestellten Determinanten bezeichnet man als \Example{33}\textit{geränderte} Determinanten. Die Ränderung besteht darin, dass man eine Matrix von $n^2$ Elementen durch eine Zeile und Colonne von $n$ Elementen erweitert und in den Schnittpunkt der beiden Reihen Null setzt. Dabei ist es nicht nothwendig, dass, wie in den beiden Beispielen, die zugefügte Zeile und Colonne dieselben Elemente enthalten. Die Ränderung kann wie in Beispiel (2) mehr als einmal vollzogen werden; man spricht dann von einem zwei- und dreifachen Saum der Determinante, deren
\Folio{73}sämmtliche Elemente in den Schnittpunkten der Saumreihen Null sind.
Die Determinante in Beispiel 1 ist also entstanden durch Ränderung
der Determinante
\[
D = \begin{vmatrix} a_{11} & a_{12} & a_{13} \\ a_{21} & a_{22} & a_{23} \\ a_{31} & a_{32} & a_{33} \end{vmatrix}
\]
mit $x_1\ x_2\ x_3$. Ebenso ist die Determinante in Beispiel 2 durch
Ränderung der nämlichen Determinante $D$ mit $x_1\ x_2\ x_3$, $y_1\ y_2\ y_3$
entstanden.

\SecMark{Multiplication von Determinanten}\GSec{6}{\Example{50}Multiplication von Determinanten.}

\Art{68}{68}{68. Darstellung des Gedankenganges}\textit{Darstellung des Gedankenganges.} Bereits in Nr.~\XR{60} wurde ein
Fall besprochen, in welchem eine $n$-gliederige Determinante $\Delta$ in ein
einziges Product zweier Determinanten von $p^2$, bezw. $(n-p)^2$ Elementen
zerfiel. Die Bedingung war, dass sämmtliche Elemente, in denen sich $p$
Colonnen und $(n-p)$ Zeilen schneiden, verschwinden mussten. Man sieht
leicht, dass umgekehrt das Product zweier Determinanten vom $r^{\mathrm{ten}}$
und $s^{\mathrm{ten}}$ Grade immer durch eine einzige Determinante
$(r+s)^{\mathrm{ten}}$ Grades sich darstellen lässt, indem man etwa in der
Matrix der ersten Determinante noch $s$ Zeilen mit verschwindenden
Elementen an die $r^{\mathrm{te}}$ Zeile anfügt, dagegen die Matrix der
zweiten Determinante durch $r$ an die erste angesetzte Zeile mit
Elementen, welche beliebig gewählt werden können, erweitert, und die
beiden so erhaltenen Matrices von $r+s$ Zeilen und $r$ bezw. $s$ Colonnen
zu einer einzigen Matrix mit $r+s$ Colonnen und $r+s$ Zeilen verbindet.
Dabei kann $r \gtreqqless s$ sein; 
ist speciell $r=1$, also $\Delta = a_{11}$, so haben wir den bereits in Nr.~\XR{30}
Beispiel 5 erwähnten Fall vor uns: wir erweitern die Matrix der
Determinante mit den $s^2$ Elementen um eine Colonne von $s$ Elementen
Null und um eine Zeile von $s$ beliebigen Elementen. An die Stelle, wo
sich Colonne und Zeile schneiden, tritt das eine Element $a_{11}$ der
ersten Determinante $\Delta$. Ist $r=s=n$, dann sind die Erweiterungen
einer wie der andern Matrix selbst Determinantenmatrices, und zwar die
eine mit $n^2$ Elementen Null, die andere mit $n^2$ beliebigen Elementen.

Diese Art Determinanten zu multipliciren hat aber das eine Missliche an
sich, dass das Product eine Determinante höheren Grades ist, als die
beiden Determinanten der Factoren, und es entsteht die Frage, ob es
nicht gelingt, sie auf einen niedrigeren Grad zu reduciren. In der That
zeigt sich, dass es ganz allgemein möglich ist, die Determinante des
Productes bis auf den Grad jener Determinante zu redu\Folio{74}ciren, welche die höhere unter den beiden Factoren ist. Zum Beweise
setzen wir zunächst voraus $r=s=n$, d.\,h. dass beide Determinanten von
gleichem Grade sind, was immer erlaubt ist, da ja nach Beispiel 5 Nr.~\XR{30}
die Matrix jeder Determinante zur Matrix einer Determinante beliebig
hohen Grades sich erweitern lässt, ohne dass der Werth der Determinante
sich ändert.

\Art{69}{69}{69. Aufstellung der Matrix der Productdeterminante}\textit{Aufstellung der Matrix der Productdeterminante.} Sei also
gegeben:
\[
\Delta = \begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1n} \\
a_{21} & a_{22} & \hdotsfor{2} & a_{2n} \\
a_{31} & \hdotsfor{4} \\
\hdotsfor{5} \\
a_{n1} & a_{n2} & a_{n3} & \ldots & a_{nn}
\end{vmatrix},
\quad
D = \begin{vmatrix}
b_{11} & b_{12} & b_{13} & \ldots & b_{1n} \\
b_{21} & b_{22} & \hdotsfor{2} & b_{2n} \\
b_{31} & \hdotsfor{4} \\
\hdotsfor{5} \\
b_{n1} & b_{n2} & \hdotsfor{2} & b_{nn}
\end{vmatrix}.
\]

Wir transponiren zunächst die Determinante $\Delta$ und erweitern die
Matrix von $\Delta$ um $n$ Horizontalreihen von $n^2$ Elementen Null,
die wir an die letzte Zeile ansetzen. Sodann wählen wir die
Determinante der $n^2$ willkürlichen Elemente, wodurch die Matrix von
$D$ erweitert werden soll, so dass die Diagonalglieder durchgehends
$-1$, alle übrigen null sein sollen. Die beiden so erhaltenen Matrices
von $2n$ Zeilen und je $n$ Colonnen vereinigen wir zu einer einzigen
\[
J = \begin{vmatrix}
a_{11} & a_{21} & a_{31} & a_{41} & \ldots & a_{n1} & -1 & 0 & 0 & 0 & \ldots & 0 \\
a_{12} & a_{22} & a_{32} & \hdotsfor{2} & a_{n2} & 0 & -1 & 0 & \hdotsfor{2} & 0 \\
a_{13} & a_{23} & \hdotsfor{4} & 0 & 0 & -1 & \hdotsfor{2} & 0 \\
\vdots & \hdotsfor{5} & \vdots & & & & & \\
a_{1n} & a_{2n} & \hdotsfor{3} & a_{nn} & 0 & 0 & 0 & \hdotsfor{2} & -1 \\
0 & 0 & 0 & 0 & \ldots & 0 & b_{11} & b_{12} & b_{13} & \hdotsfor{2} & b_{1n} \\
0 & 0 & 0 & \hdotsfor{2} & 0 & b_{21} & b_{22} & b_{23} & \hdotsfor{2} & b_{2n} \\
0 & 0 & \hdotsfor{3} & 0 & b_{31} & b_{32} & \hdotsfor{3} & b_{3n} \\
\vdots & & & & & & \vdots & & & & & \\
0 & 0 & 0 & \hdotsfor{2} & 0 & b_{n1} & b_{n2} & \hdotsfor{3} & b_{nn}
\end{vmatrix}.
\]
Die Determinante $J$ ist also nach dem \Example{45}Satze von Laplace gleich dem
Producte $\Delta \cdot D$.

\Art{70}{70}{70. Reduction der Productdeterminante J}\textit{Reduction der Productdeterminante $J$.} Um sie nun auf eine
$n$-gliederige zu reduciren, addiren wir:
\begin{enumerate}
\item[1)] die mit $b_{11}, b_{12}, b_{13} \dots b_{1n}$ bezw.
multiplicirte erste, zweite, dritte $\dots$ $n^{\mathrm{te}}$ Zeile von
$J$ zur $(n+1)^{\mathrm{ten}}$ Zeile,
\item[2)] die mit $b_{21}, b_{22}, b_{23} \dots b_{2n}$ bezw.
multiplicirte erste, zweite, dritte $\dots$ $n^{\mathrm{te}}$ Zeile zur
$(n+2)^{\mathrm{ten}}$ Zeile,
\item[3)]\Folio{75} die mit $b_{31}, b_{32}, b_{33} \dots b_{3n}$ bezw.
multiplicirte erste, zweite, dritte $\dots$ $n^{\mathrm{te}}$ Zeile zur
$(n+3)^{\mathrm{ten}}$ Zeile u.\,s.\,w.,
\item[] endlich: die mit $b_{n,1}, b_{n,2} \dots b_{nn}$ bezw.
multiplicirte $n^{\mathrm{te}}$ Zeile zur $2n^{\mathrm{ten}}$ Zeile.
\end{enumerate}
Dadurch erhalten wir die Matrix: $J=$
\[
\setlength{\arraycolsep}{2pt}
\begin{vmatrix}
a_{11}, & a_{21}, & \ldots, & a_{n,1}, & -1 & 0 & \ldots & 0 \\
a_{12}, & a_{22}, & \ldots, & a_{n,2}, & 0 & -1 & \ldots & 0 \\
a_{13}, & a_{23}, & \ldots, & a_{n,3}, & 0 & 0 & \ldots & 0 \\
\vdots & \vdots & & \vdots & \vdots & \vdots & & \\
a_{1n}, & a_{2n}, & \ldots, & a_{n,n}, & 0 & 0 & \ldots & -1 \\
a_{11}b_{11}+a_{12}b_{12}\cdots a_{1n}b_{1n}, & a_{21}b_{11}+a_{22}b_{12}\cdots a_{2n}b_{1n}, & \ldots, & a_{n1}b_{11}+a_{n2}b_{12}\cdots a_{nn}b_{1n}, & 0 & 0 & \ldots & 0 \\
a_{11}b_{21}+a_{12}b_{22}\cdots a_{1n}b_{2n}, & a_{21}b_{21}+a_{22}b_{22}\cdots a_{2n}b_{2n}, & \ldots, & a_{n1}b_{21}+a_{n2}b_{22}\cdots a_{nn}b_{2n}, & 0 & 0 & \ldots & 0 \\
a_{11}b_{31}+a_{12}b_{31}\cdots a_{1n}b_{3n}, & a_{21}b_{31}+a_{22}b_{32}\cdots a_{2n}b_{3n}, & \ldots, & a_{n1}b_{31}+a_{n2}b_{32}\cdots a_{nn}b_{3n}, & 0 & 0 & \ldots & 0 \\
a_{11}b_{41}+a_{12}b_{42}\cdots a_{1n}b_{4n}, & \hdotsfor{6} & 0 \\
\hdotsfor{8} \\
\hdotsfor{8} \\
a_{11}b_{n1}+a_{12}b_{n2}\cdots a_{1n}b_{nn}, & a_{21}b_{n1}+a_{22}b_{n2}\cdots a_{2n}b_{nn}, & \ldots, & a_{n1}b_{n1}+a_{n2}b_{n2}\cdots a_{nn}b_{nn}, & 0 & 0 & \ldots & 0
\end{vmatrix}.
\]
Entwickeln wir aber mit Hilfe des Laplace'schen Satzes diese Determinante nach den
Determinanten der $n$ letzten Colonnen, so sieht man, dass die Summe der Producte sich wieder
auf das einzige reducirt:
\[
\setlength{\arraycolsep}{3pt}
\begin{gathered}
J = (-1)^\nu
\begin{vmatrix}
-1 & 0 & 0 & \ldots & 0 \\
0 & -1 & 0 & \ldots & 0 \\
0 & 0 & -1 & \ldots & 0 \\
\hdotsfor{5} \\
0 & 0 & 0 & \ldots & -1
\end{vmatrix}
\cdot\\
\begin{vmatrix}
a_{11}b_{11}+a_{12}b_{12}+\cdots+a_{1n}b_{1n}, & a_{21}b_{11}+a_{22}b_{12}\cdots+a_{2n}b_{1n}, & \ldots & a_{n1}b_{n1}+\cdots a_{nn}b_{1n} \\
a_{11}b_{21}+a_{12}b_{22}\cdots a_{1n}b_{2n}, & \hdotsfor{3} \\
a_{11}b_{31}+a_{12}b_{32}\ldots\ldots, & a_{21}b_{31}\ldots\ldots, & \hdotsfor{2} \\
\hdotsfor{4} \\
\hdotsfor{4} \\
a_{11}b_{n1}+a_{12}b_{n2}\cdots a_{1n}b_{nn}, & a_{21}b_{n1}+\cdots a_{2n}b_{nn}, & \ldots & a_{n1}b_{n1}\cdots+a_{nn}b_{nn}
\end{vmatrix}.
\end{gathered}
\]
Die erste Determinante reducirt sich, wie wir in Beispiel 4 Nr.~\XR{30}
gezeigt haben, auf das Diagonalglied $(-1)^n$; der Exponent $\nu$ aber
hat den Werth
\[
\begin{aligned}
\nu &= (1+2+3\dots+n)+[(n+1)+(n+2)+\dots+2n] \\
&= n(n+1)+n^2 = 2n^2+n.
\end{aligned}
\]
\Folio{76}Es wird somit
\[
(-1)^{\nu}
\begin{vmatrix}
-1 & 0 & 0 & \ldots & 0 \\
0 & -1 & 0 & \ldots & 0 \\
0 & 0 & -1 & \ldots & 0 \\
\hdotsfor{5} \\
0 & 0 & \hdotsfor{2} & -1
\end{vmatrix}
= (-1)^{2n^2+n} \cdot (-1)^n = (-1)^{2(n^2+n)} = +1.
\]
Daher ist das Product der beiden Determinanten:
\[
J = \Delta \cdot D =
\begin{vmatrix}
a_{11}b_{11}+a_{12}b_{12}+\dots a_{1n}b_{1n}, & a_{21}b_{11}\dots+a_{2n}b_{1n}, & \dots, & a_{n1}b_{11}+\dots+a_{nn}b_{1n} \\
a_{11}b_{21}+a_{12}b_{22}+\dots a_{1n}b_{2n}, & a_{21}b_{21}\dots+a_{2n}b_{2n}, & \dots, & a_{n1}b_{21}+\dots a_{nn}b_{2n} \\
a_{11}b_{31}+a_{12}b_{32}+\dots a_{1n}b_{3n}, & \hdotsfor{3} \\
\hdotsfor{4} \\
a_{11}b_{n1}+a_{12}b_{n2}+\dots a_{1n}b_{nn}, & a_{21}b_{n1}\dots+a_{2n}b_{nn}, & \dots, & a_{n1}b_{n1}+\dots a_{nn}b_{nn}
\end{vmatrix}.
\]

\Art{71}{71}{71. Beispiel}\textit{Beispiel} 1. Es seien gegeben die beiden Determinanten
\[
\Delta = \begin{vmatrix} a_1 & b_1 & c_1 \\ a_2 & b_2 & c_2 \\ a_3 & b_3 & c_3 \end{vmatrix}, \quad
D = \begin{vmatrix} \alpha_1 & \beta_1 & \gamma_1 \\ \alpha_2 & \beta_2 & \gamma_2 \\ \alpha_3 & \beta_3 & \gamma_3 \end{vmatrix},
\]
alsdann ist das Product der beiden Determinanten
\[
J = \Delta \cdot D =
\begin{vmatrix}
a_1\alpha_1+b_1\beta_1+c_1\gamma_1, & a_2\alpha_1+b_2\beta_1+c_2\gamma_1, & a_3\alpha_1+b_3\beta_1+c_3\gamma_1 \\
a_1\alpha_2+b_1\beta_2+c_1\gamma_2, & a_2\alpha_2+b_2\beta_2+c_2\gamma_2, & a_3\alpha_2+b_3\beta_2+c_3\gamma_2 \\
a_1\alpha_3+b_1\beta_3+c_1\gamma_3, & a_2\alpha_3+b_2\beta_3+c_2\gamma_3, & a_3\alpha_3+b_3\beta_3+c_3\gamma_3
\end{vmatrix}.
\]

\textit{Beispiel} 2. Es seien gegeben die beiden Determinanten
\[
\Delta = \begin{vmatrix} x_1 & x_2 & x_3 & x_4 \\ y_1 & y_2 & y_3 & y_4 \\ z_1 & z_2 & z_3 & z_4 \\ u_1 & u_2 & u_3 & u_4 \end{vmatrix}
\quad \text{und} \quad
D = \begin{vmatrix} r_1 & r_2 \\ s_1 & s_2 \end{vmatrix}.
\]
Um das Product zu bilden, erweitern wir zuerst die Matrix von $D$, so
dass
\[
D = D' = \begin{vmatrix} r_1 & r_2 & 0 & 0 \\ s_1 & s_2 & 0 & 0 \\ 0 & 0 & 1 & 0 \\ 0 & 0 & 0 & 1 \end{vmatrix},
\]
sodann erhalten wir
\[
J = D \cdot \Delta =
\begin{vmatrix}
x_1 r_1 + x_2 r_2, & y_1 r_1 + y_2 r_2, & z_1 r_1 + z_2 r_2, & u_1 r_1 + u_2 r_2 \\
x_1 s_1 + x_2 s_2, & y_1 s_1 + y_2 s_2, & z_1 s_1 + z_2 s_2, & u_1 s_1 + u_2 s_2 \\
x_3, & y_3, & z_3, & u_3 \\
x_4, & y_4, & z_4, & u_4
\end{vmatrix}.
\]

\NextFolio{77}\Art{72}{72}{72. Zweite Art, die Productdeterminante zu bilden}\textit{Zweite Art, die Productdeterminante zu bilden.} Wir haben in diesen beiden Beispielen nach dem Muster der reducirten Determinante $J$ die Determinante des Productes auf eine erste Art in der Weise hergestellt, dass wir die Elemente der ersten \textit{Zeile} von $\Delta$ der Reihe nach multiplicirten mit den entsprechenden Elementen aller $n$ \textit{Zeilen} von $D$; das lieferte die $n$ Elemente der ersten \textit{Colonne} des Productes $J$; die $n$ Elemente der zweiten Colonne in $J$ entstanden durch Multiplication der zweiten Zeile in $\Delta$, mit den entsprechenden aller $n$ Zeilen von $D$, u.\,s.\,f., endlich die Elemente der $k^{\mathrm{ten}}$ Colonne, durch Multiplication der Elemente in der $k^{\mathrm{ten}}$ Zeile von $\Delta$, mit den entsprechenden aller $n$ Zeilen von $D$. Wir hätten aber auch die Determinante $J$ auf eine \textit{zweite} Art erhalten, wenn wir die Elemente der ersten Colonne von $\Delta$ mit den entsprechenden aller Colonnen von $D$ multipliciren; dadurch entstehen die Elemente der ersten \textit{Zeile} von $J$; ihre zweite Zeile entsteht dann durch Multiplication der Elemente der zweiten Colonne von $\Delta$ mit den entsprechenden aller Colonnen von $D$ u.\,s.\,w.

Die Berechtigung dazu erhalten wir unmittelbar durch das Gesetz, dass die Transposition die beiden Determinanten $D$ und $\Delta$ nicht ändert; durch Transposition ordnen sich aber die Elemente einer bestimmten Colonne in eine Zeile, so dass die zweite Methode nur die auf die transponirten Determinanten angewendete erste ist.

\Art{73}{73}{73. Anmerkung}\textit{Anmerkung} 1. \textit{Symmetrische Determinanten.} Bilden wir ähnlich das Quadrat einer Determinante vierten Grades, etwa indem wir Colonnen mit Colonnen multipliciren, so erhalten wir:
\[
\Delta^2 =
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & a_{14}\\
a_{21} & a_{22} & a_{23} & a_{24}\\
a_{31} & a_{32} & a_{33} & a_{34}\\
a_{41} & a_{42} & a_{43} & a_{44}
\end{vmatrix}^{2}
=
\begin{vmatrix}
\sum a_{i1}^{2}, & \sum a_{i1}a_{i2}, & \sum a_{i1}a_{i3}, & \sum a_{i1}a_{i4}\\[3pt]
\sum a_{i2}a_{i1}, & \sum a_{i2}^{2}, & \sum a_{i2}a_{i3}, & \sum a_{i2}a_{i4}\\[3pt]
\sum a_{i3}a_{i1}, & \sum a_{i3}a_{i2}, & \sum a_{i3}^{2}, & \sum a_{i3}a_{i4}\\[3pt]
\sum a_{i4}a_{i1}, & \sum a_{i4}a_{i2}, & \sum a_{i4}a_{i3}, & \sum a_{i4}^{2}
\end{vmatrix}.
\]
Die so erhaltene Matrix hat die Eigenschaft, dass je zwei Elemente, welche zur Hauptdiagonale symmetrisch liegen, einander gleich sind.
\Folio{78}Jede Determinante, in deren Matrix also
\[
b_{ik} = b_{ki},
\]
heisst \Example{66}symmetrische Determinante, und das Beispiel lehrt: \glqq{}\textit{Das Quadrat einer Determinante ist eine symmetrische Determinante.}\grqq{} Ist $b_{ik} = -b_{ki}$, also $b_{ii}=0$, so nennt man die Determinante \Example{62}schiefsymmetrisch oder hemisymmetrisch. Es existiren über diese und ähnliche specielle Fälle von Determinanten zahlreiche Sätze, die sich hauptsächlich auf die Auswerthung derselben beziehen; vgl. Salmon: Vorlesungen über die Algebra der linearen Transformationen, fünfte Vorlesung; Mansion, Elemente der Determinantentheorie, Seite 10, 23, 26, 31, 34, 38; Günther, Determinanten Capitel III. Hier sei nur einer Eigenschaft symmetrischer Determinanten Erwähnung gethan, die in den erwähnten Werken nicht besprochen ist.

\Art{74}{74}{74. Anmerkung}\textit{Anmerkung} 2. \textit{Lineare Relationen zwischen den Minoren von symmetrischen Determinanten.} Wir haben in Nr.~\XR{56} gesehen, wie es immer gelingt, beliebige Relationen zwischen Minoren einer Determinante herzustellen, und dies auch an drei Beispielen dargethan. So ist die in Beispiel 2 erhaltene Relation:
\[
(ab)_{12}(ab)_{14} - (ab)_{13}(ab)_{24} + (ab)_{14}(ab)_{23} = 0
\]
eine Beziehung der vier Minoren zweiter Ordnung, gebildet aus den zwei Zeilen einer Determinante:
\[
\Delta =
\begin{vmatrix}
a_1 & a_2 & a_3 & a_4\\
b_1 & b_2 & b_3 & b_4\\
u & v & w & m\\
x & y & z & n
\end{vmatrix}.
\]
Während aber die Relationen, zu welchen die Minoren beliebiger Determinanten Veranlassung geben, immer von höherem als vom ersten Grade sind in den Unterdeterminanten, giebt es, wie sich leicht finden lässt (vgl. Kronecker, Monatsber. der Berl. Akad. 1882), bei \textit{symmetrischen} Determinanten auch \textit{lineare} Relationen zwischen Minoren. Wir wollen dies nur an einem einfachen Falle zeigen. Sei die symmetrische Determinante:
\[
\Delta =
\begin{vmatrix}
x & a & b & c\\
a & y & o & l\\
b & o & z & m\\
c & l & m & u
\end{vmatrix};
\]
\Folio{79}greifen wir irgend einen Minor zweiter Ordnung aus derselben heraus, der kein Diagonalglied enthält, etwa
\[
\begin{vmatrix} b & c\\ o & l\end{vmatrix},
\]
so existiren in doppelter Weise noch zwei andere Minoren, deren jeder ein und nur ein Elementenpaar desselben enthält, nämlich
\[
\begin{vmatrix} a & b\\ l & m\end{vmatrix} \text{ und } \begin{vmatrix} o & a\\ m & c\end{vmatrix}.
\]
Die Summe aller drei Determinanten giebt eine der erwähnten Relationen, nämlich:
\[
\begin{vmatrix} b & c\\ o & l\end{vmatrix} + \begin{vmatrix} a & b\\ l & m\end{vmatrix} + \begin{vmatrix} o & a\\ m & c\end{vmatrix} = 0.
\]

\Art{75}{75}{75. Multiplication von Matrices, welche keine Determinanten darstellen; Gedankengang}\textit{Multiplication von Matrices, welche keine Determinanten darstellen; Gedankengang.} Wenn man in der Weise, wie es der Productsatz (Nr.~\XR{71} erste Art) für zwei Matrices von je $n^2$ Elementen vorschreibt, aus den beiden Matrices
\[
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1n}\\
a_{21} & a_{22} & \hdotsfor{2} & a_{2n}\\
a_{31} & \hdotsfor{3} & a_{3n}\\
\hdotsfor{5}\\
a_{\nu 1} & a_{\nu 2} & \hdotsfor{2} & a_{\nu n}
\end{vmatrix}
\text{ und }
\begin{vmatrix}
b_{11} & b_{12} & b_{13} & \ldots & b_{1n}\\
b_{21} & b_{22} & \hdotsfor{2} & b_{2n}\\
b_{31} & \hdotsfor{4}\\
\hdotsfor{5}\\
b_{\nu 1} & \hdotsfor{3} & b_{\nu n}
\end{vmatrix},\ \nu \gtrless n,
\]
eine neue bildet, so unterscheiden wir die beiden Fälle, dass die dadurch repräsentirte Determinante von $\nu^2$ Elementen entweder identisch Null oder von Null verschieden ist. Wir werden zunächst den Fall besprechen, in welchem dieselbe \textit{nicht} verschwindet. Zu dem Zwecke bilden wir zuerst
nach der in Nr.~\XR{68} angegebenen Weise aus beiden Matrices, indem wir die erste vorher transponiren, eine Determinante $R$ von $(n+\nu)^2$ Elementen und reduciren sie nach der Methode in Nr.~\XR{70}. In zweiter Linie entwickeln wir die noch nicht reducirte Determinante $R$ nach der Methode von Laplace, wodurch wir ihren Werth ausgedrückt erhalten durch eine Summe von Producten je zweier entsprechender Determinanten der beiden gegebenen Matrices. Da im Allgemeinen keine dieser Determinante $\nu^{\mathrm{ten}}$ Grades verschwindet, so ist der Werth von $R$ in der That von Null verschieden. Hierbei ist jedoch immer vorausgesetzt, dass $\nu < n$, und dass die Elemente der reducirten Productdeterminante $R$, wie wir sehen werden, gebildet sind durch Multiplication von \textit{Zeilen mit Zeilen} der beiden Matrices.

\NextFolio{80}\Art{76}{76}{76. Aufstellung der Productdeterminante R}\textit{Aufstellung der Productdeterminante $R$.} Wir setzen also voraus $\nu < n$; erweitern sodann die erste Matrix, die wir vorher in die Matrix transponiren:
\[
\begin{vmatrix}
a_{11} & a_{21} & \ldots & a_{\nu 1}\\
a_{12} & a_{22} & \hdotsfor{2}\\
a_{13} & \hdotsfor{3}\\
a_{14} & \hdotsfor{3}\\
\hdotsfor{4}\\
\hdotsfor{4}\\
a_{1n} & a_{2n} & \ldots & a_{\nu n}
\end{vmatrix},
\]
durch $\nu$ Zeilen mit je $\nu$ verschwindenden Elementen. Die zweite Matrix der Elemente $b_{ik}$ erweitern wir durch $n$ Zeilen von je $n$ willkürlichen Elementen, die wir aber wieder so wählen, dass die Diagonalelemente den Werth $-1$ haben, alle übrigen null sind. Aus den beiden so erhaltenen Matrices bilden wir nun die Determinante
\[
R =
\begin{vmatrix}
a_{11} & a_{21} & a_{31} & \ldots & a_{\nu 1} & -1 & 0 & 0 & 0 & \ldots & 0\\
a_{12} & a_{22} & \hdotsfor{2} & a_{\nu 2} & 0 & -1 & 0 & \hdotsfor{2} & 0\\
a_{13} & \hdotsfor{3} & a_{\nu 3} & 0 & 0 & -1 & \hdotsfor{2} & 0\\
\hdotsfor{11}\\
a_{1n} & a_{2n} & a_{3n} & \ldots & a_{\nu n} & 0 & 0 & 0 & \hdotsfor{2} & -1\\
0 & 0 & 0 & \ldots & 0 & b_{11} & b_{12} & b_{13} & \hdotsfor{2} & b_{1n}\\
0 & 0 & \hdotsfor{2} & 0 & b_{21} & b_{22} & b_{23} & \hdotsfor{2} & b_{2n}\\
0 & \hdotsfor{3} & 0 & b_{31} & b_{32} & \hdotsfor{3} & b_{3n}\\
\hdotsfor{11}\\
\hdotsfor{11}\\
0 & 0 & 0 & \ldots & 0 & b_{\nu 1} & b_{\nu 2} & \hdotsfor{3} & b_{\nu n}
\end{vmatrix}.
\]

\Art{77}{77}{77. Reduction der Determinante R}\textit{Reduction der Determinante $R$.} Wir können nun genau wie früher die Matrix der Determinante $J$ so jetzt die der Determinante $R$ auf weniger Zeilen und Colonnen reduciren. Man addirt zu dem Zwecke wieder die mit $b_{11}, b_{12} \ldots b_{1n}$ bezw. multiplicirt gedachte erste, zweite $\ldots n^{\mathrm{te}}$ Zeile insgesammt zur $n+1^{\mathrm{ten}}$; ebenso dieselben $n$ ersten Zeilen der Reihe nach mit $b_{21}, b_{22} \ldots b_{2n}$ multiplicirt gedacht, zur $n+2^{\mathrm{ten}}$ und so weiter, endlich die mit $b_{\nu 1}, b_{\nu 2} \ldots b_{\nu n}$ multiplicirte erste bis $n^{\mathrm{te}}$ Zeile zur $n+\nu^{\mathrm{ten}}$ Zeile.

Das Resultat dieser Operationen ist dann die Determinante:
\[
\FolioM{81}\setlength{\arraycolsep}{1pt}
\begin{aligned}
&R=\\
&\begin{vmatrix}
a_{11}, & a_{21}, & \ldots, & a_{\nu 1}, & -1 & 0 & 0 & \ldots & 0\\
a_{12}, & a_{22}, & \ldots, & a_{\nu 2}, & 0 & -1 & 0 & \ldots & 0\\
a_{13}, & a_{23}, & \ldots, & a_{\nu 3}, & 0 & 0 & -1 & \hdotsfor{2}\\
\vdots & \vdots & & \vdots & \hdotsfor{5}\\
a_{1,n}, & a_{2,n}, & \ldots, & a_{\nu n}, & 0 & 0 & 0 & \ldots & (-1)\\
a_{11}b_{11}+a_{12}b_{12}+\cdots a_{1n}b_{1n}, & a_{21}b_{11}+a_{22}b_{12}\cdots+a_{2n}b_{1n}, & \ldots, & a_{\nu 1}b_{11}+\cdots a_{\nu n}b_{1n}, & 0 & 0 & 0 & \ldots & 0\\
a_{11}b_{21}+a_{12}b_{22}+\cdots a_{1n}b_{2n}, & a_{21}b_{21}+a_{22}b_{22}\cdots a_{2n}b_{2n}, & \ldots, & a_{\nu 1}b_{21}+\cdots a_{\nu n}b_{2n}, & 0 & 0 & 0 & \ldots & 0\\
a_{11}b_{31}+a_{12}b_{32}\cdots a_{1n}b_{3n}, & a_{21}b_{31}+\cdots+a_{2n}b_{3n}, & \ldots, & a_{\nu 1}b_{31}+\cdots a_{\nu n}b_{3n}, & 0 & 0 & \hdotsfor{3}\\
a_{11}b_{41}\cdots+a_{1n}b_{4n}, & \hdotsfor{3} & 0 & \hdotsfor{3} & 0\\
\hdotsfor{9}\\
a_{11}b_{\nu 1}+a_{12}b_{\nu 2}\cdots a_{1n}b_{\nu n}, & a_{21}b_{\nu n}+\cdots a_{2n}b_{\nu n}, & \ldots, & a_{\nu 1}b_{\nu n}+\cdots a_{\nu n}b_{\nu n}, & 0 & 0 & 0 & \ldots & 0
\end{vmatrix}.
\end{aligned}
\]
Entwickelt man diese Determinante nach den letzten $n$ Colonnen, so
zerfällt sie nach dem Satze von Laplace wieder in das Product zweier
Determinanten, und zwar erhält man:
\begin{gather*}
R=(-1)^{\bar\nu}\cdot
\begin{vmatrix}
-1 & 0 & 0 & \ldots & 0\\
0 & -1 & 0 & \ldots & 0\\
0 & 0 & -1 & \ldots & 0\\
\hdotsfor{4} & \\
\hdotsfor{4} & 0\\
0 & 0 & 0 & \ldots & -1
\end{vmatrix}\\
\cdot
\begin{vmatrix}
a_{11}b_{11}\cdots+a_{1n}b_{1n}, & a_{21}b_{11}+\cdots+a_{2n}b_{1n}, & \ldots, & a_{\nu 1}b_{11}+\cdots a_{\nu n}b_{1n}\\
a_{11}b_{21}\cdots+a_{1n}b_{2n}, & a_{21}b_{21}+\cdots+a_{2n}b_{2n}, & \ldots, & a_{\nu 1}b_{21}+\cdots a_{\nu n}b_{2n}\\
a_{11}b_{31}\cdots+a_{1n}b_{3n}, & a_{21}b_{31}+\cdots+a_{2n}b_{3n}, & \ldots, & a_{\nu 1}b_{31}+\cdots a_{\nu n}b_{3n}\\
a_{11}b_{41}\cdots+a_{1n}b_{1n}, & \hdotsfor{3}\\
\hdotsfor{4}\\
a_{11}b_{\nu 1}\cdots a_{1n}b_{\nu n}, & a_{21}b_{\nu 1}\cdots a_{2n}b_{\nu n}, & \ldots, & a_{\nu 1}b_{\nu 1}\cdots a_{\nu n}b_{\nu n}
\end{vmatrix}.
\end{gather*}
Dabei ist der Werth der Determinante mit den Diagonalgliedern $(-1)$
gegeben durch $(-1)^n$; und anderntheils ist der Exponent $\bar\nu$ gleich der
Summe aller ersten plus der Summe aller zweiten Indices des Diagonalgliedes
dieser Determinante, also (vgl. Nr.~\XR{55})
\[
\begin{aligned}
\bar\nu&=[1+2+3\cdots+n]+[(\nu+1)(\nu+2)+\cdots(\nu+n)]\\
&=\frac{n(n+1)}{2}+n\cdot\nu+\frac{n(n+1)}{2}=n(n+1)+n\nu.
\end{aligned}
\]
Nun ist aber $n(n+1)$ jedenfalls eine gerade Zahl; daher können wir setzen:
\[
(-1)^{\bar\nu}=(-1)^{n(n+1)+n\nu}=(-1)^{n\cdot\nu}.
\]
\Folio{82}Es wird somit
\[
(-1)^{\bar\nu}\cdot
\begin{vmatrix}
(-1) & 0 & 0 & \ldots & 0\\
0 & (-1) & 0 & \ldots & 0\\
0 & 0 & (-1) & \ldots & 0\\
\hdotsfor{5}\\
0 & 0 & 0 & \ldots & (-1)
\end{vmatrix}
=(-1)^{n\cdot\nu}\cdot(-1)^n=(-1)^{n(\nu+1)}.
\]
Wir erhalten also: $R=$
\[
\setlength{\arraycolsep}{2pt}
(-1)^{n(\nu+1)}
\begin{vmatrix}
a_{11}b_{11}+a_{12}b_{12}\cdots+a_{1n}b_{1n}, & a_{21}b_{11}+\cdots+a_{2n}b_{1n}, & \ldots, & a_{\nu 1}b_{11}+\cdots a_{\nu n}b_{1n}\\
a_{11}b_{21}+a_{12}b_{22}\cdots+a_{1n}b_{2n}, & a_{21}b_{21}+\cdots+a_{2n}b_{2n}, & \ldots, & a_{\nu 1}b_{21}+\cdots a_{\nu n}b_{2n}\\
a_{11}b_{31}+a_{12}b_{32}\cdots a_{1n}b_{3n}, & \hdotsfor{3}\\
a_{11}b_{41}+a_{12}b_{42}\cdots+a_{1n}b_{4n}, & \hdotsfor{3}\\
\hdotsfor{4}\\
a_{11}b_{\nu 1}+a_{12}b_{\nu 2}\cdots+a_{1n}b_{\nu n}, & a_{21}b_{\nu 1}+\cdots a_{2n}b_{\nu n}, & \ldots, & a_{\nu 1}b_{\nu 1}+\cdots a_{\nu n}b_{\nu n}
\end{vmatrix}
\]

\Art{78}{78}{78. Entwicklung der Determinante R nach Laplace}\textit{Entwicklung der Determinante $R$ nach Laplace.} Wir können
nun aber auch die Determinante $R$, ohne sie vorher auf niedrigeren Grad zu
reduciren, unter Anwendung der Methode von Laplace direct auf eine zweite
Art darstellen. Entwickeln wir sie nämlich nach den Determinanten der $\nu$
ersten Colonnen, so erhalten wir eine Summe von Producten je zweier
Determinanten, deren eine aus der Matrix der $\nu$ ersten Colonnen, deren
andere aus der Matrix der $n$ letzten Colonnen entnommen ist. Die Zahl
dieser Producte ist gleich der Anzahl nicht verschwindender Determinanten,
welche die Matrix der $\nu$ ersten Colonnen liefert, also gleich
$\binom{n}{\nu}$. Wir erhalten, wenn wir die Determinanten jeder der
beiden Matrices mit $\Delta_\varrho^{(\nu)}$ bezw. $D_\varrho^{(n)}$ bezeichnen,
\weq{$A$}{
R=\sum_{\varrho=1}^{\varrho=\binom{n}{\nu}}(-1)^\varrho\cdot\Delta_\varrho^{(\nu)}\cdot D_\varrho^{(n)},
}
wobei der Factor $(-1)^\varrho$ der jeweiligen correspondirenden Determinante
$D_\varrho^{(n)}$ entspricht. Enthält $\Delta_\varrho^{(\nu)}$ die Zeilen
\[
i_1,\ i_2,\ i_3\cdots i_\nu,
\]
ist also die Matrix dieser aus den $\nu$ ersten Colonnen entnommenen
Determinante gegeben durch:
\weq{$B$}{
\Delta_\varrho^{(\nu)}=
\begin{vmatrix}
a_{1i_1} & a_{2i_1} & a_{3i_1} & \ldots & a_{\nu i_1}\\
a_{1i_2} & a_{2i_2} & a_{3i_2} & \ldots & a_{\nu i_3}\\
a_{1i_2} & a_{2i_3} & a_{3i_3} & \ldots & a_{\nu i_3}\\
\hdotsfor{5}\\
a_{1i_\nu} & a_{2i_\nu} & a_{3i_\nu} & \ldots & a_{\nu i_\nu}
\end{vmatrix}
}
\Folio{83}so ist in dem Factor $(-1)^\varrho$ der Exponent
\weq{$C$}{
\begin{aligned}
\varrho&=(1+2\cdots\nu)+(i_1+i_2\cdots+i_\nu)\\
&=\frac{\nu(\nu+1)}{2}+\sum_{\varrho=1}^{\varrho=\nu}i_\varrho
\end{aligned}
}
(vergleiche Nr.~\XR{55}).

\Art{79}{79}{79. Berechnung von Dϱ\^{}(n)}\textit{Berechnung von $D_\varrho^{(n)}$.} Die Determinanten $D_\varrho^{(n)}$
haben nun aber durchgehends die Eigenschaft, dass ihre $(n-\nu)$ ersten
Zeilen:
\[
i_{\nu+1},\ i_{\nu+2}\cdots i_n
\]
nur verschwindende Elemente besitzen, abgesehen von dem in jeder Zeile
einmal auftretenden Elemente $(-1)$, das in der Zeile $i_\varrho$ von
einer Colonne ausgeschnitten wird, die in der ursprünglichen Determinante
den Index $\nu+i_\varrho$ hat. Denkt man sich also in einer solchen
Determinante $D_\varrho^{(n)}$ die Colonnen in der Weise vertauscht, dass
diejenigen, in welchen sich das Element $(-1)$ befindet, die $(n-\nu)$
ersten bilden, wobei indes die Indices der Colonnen, so weit es geht, gut
geordnet bleiben mögen, dann ist die Matrix einer solchen Determinante:
\[
\setlength{\arraycolsep}{3pt}
D_\varrho^{(n)}=
\begin{vmatrix}
-1 & 0 & 0 & \ldots & 0 & 0 & 0 & 0 & \ldots & 0\\
0 & -1 & 0 & \ldots & 0 & 0 & 0 & 0 & \ldots & 0\\
0 & 0 & -1 & \ldots & 0 & 0 & 0 & 0 & \ldots & 0\\
\vdots & \vdots & \vdots & & & & & & &\\
0 & 0 & 0 & \ldots & -1 & 0 & 0 & 0 & \ldots & 0\\
b_{1i_{\nu+1}} & b_{1i_{\nu+2}} & b_{1i_{\nu+3}} & \ldots & b_{1i_n} & b_{1i_1} & b_{1i_2} & b_{1i_2} & \ldots & b_{1i_\nu}\\
b_{2i_{\nu+1}} & b_{2i_{\nu+3}} & b_{2i_{\nu+3}} & \ldots & b_{2i_n} & b_{2i_1} & b_{2i_2} & \hdotsfor{2} & b_{2i_\nu}\\
\vdots & \vdots & & & & & & & &\\
b_{\nu i_{\nu+1}} & b_{\nu i_{\nu+2}} & b_{\nu i_{\nu+3}} & \ldots & b_{\nu i_n} & b_{\nu i_1} & b_{\nu i_2} & \hdotsfor{2} & b_{\nu i_\nu}
\end{vmatrix}.
\]
Sie zerfällt nach der Entwicklung von Laplace selbst wieder in ein
Product von zwei Determinanten, nämlich in das Product
\weq{$D$}{
D_\varrho^{(n)}=
\begin{vmatrix}
-1 & 0 & 0 & \ldots & 0\\
0 & -1 & 0 & \ldots & 0\\
0 & 0 & -1 & \ldots & 0\\
\hdotsfor{5}\\
0 & 0 & 0 & \ldots & -1
\end{vmatrix}
\cdot B_{\GInd{1\ 2\ 3\ \ldots\ n-\nu}{i_{\nu+1},\ i_{\nu+2}\ \cdots\ i_n}},
}
\Folio{84}wobei die Matrix der correspondirenden Determinante
\[
B_{\GInd{1\ 2\ 3\ \ldots\ n-\nu}{i_{\nu+1},\ i_{\nu+2}\ \cdots\ i_n}}
=(-1)^{\bar\nu}
\begin{vmatrix}
b_{1i_1} & b_{1i_2} & \ldots & b_{1i_\nu}\\
b_{2i_2} & b_{2i_2} & \ldots & b_{2i_\nu}\\
\hdotsfor{4}\\
b_{\nu i_1} & b_{\nu i_2} & \ldots & b_{\nu i_\nu}
\end{vmatrix}.
\]
Die Determinante in Gleichung $(D)$, deren Diagonalreihe durch die $(n-\nu)$
Elemente $(-1)$ ausgefüllt ist, hat den Werth
\[
\begin{vmatrix}
-1 & 0 & 0 & 0 & \ldots & 0\\
0 & -1 & 0 & \hdotsfor{2} & 0\\
0 & 0 & -1 & \hdotsfor{2} & 0\\
\hdotsfor{6}\\
0 & 0 & 0 & 0 & \ldots & -1
\end{vmatrix}
=(-1)^{n-\nu}.
\]
Es handelt sich also nur noch, den Exponenten $\bar\nu$ des Factors
$(-1)^{\bar\nu}$ zu ermitteln. Nach Nr.~\XR{48} \S\,4 ist derselbe aber dargestellt
durch:
\[
\begin{aligned}
\bar\nu&=(1\ \ 2\ \ 3\cdots\ (n-\nu))+(i_{\nu+1}\ \ i_{\nu+2}\ \ \cdots\ i_n)\\
&\quad+[1+2+3\cdots+(n-\nu)]+[i_{\nu+1}+i_{\nu+2}+\cdots i_n).
\end{aligned}
\]
Die beiden ersten Terme in dieser Summe haben den Werth Null, da in ihnen
die Indices gut geordnet sind; also wird
\[
\begin{aligned}
\bar\nu&=[1+2+3\cdots+(n-\nu)]+[i_{\nu+1}+i_{\nu+2}\cdots+i_n]\\
&=\frac{(n-\nu)(n-\nu+1)}{2}+\sum_{\varrho=1}^{\varrho=n-\nu}i_{\nu+\varrho}.
\end{aligned}
\]
Demnach wird die Determinante $D_\varrho^{(n)}$ dargestellt durch
\[
D_\varrho^{(n)}=(-1)^k
\begin{vmatrix}
b_{1i_1} & b_{1i_2} & \ldots & b_{1i_\nu}\\
b_{2i_1} & b_{2i_2} & \ldots & b_{2i_\nu}\\
\hdotsfor{4}\\
b_{\nu i_1} & b_{\nu i_2} & \ldots & b_{\nu i_\nu}
\end{vmatrix},
\]
wobei
\weq{$E$}{
k=(n-\nu)+\frac{(n-\nu)(n-\nu+1)}{2}+\sum_{\varrho=1}^{\varrho=n-\nu}i_{\nu+\varrho}.
}

\Art{80}{80}{80. Substitution der Werthe von Dϱ\^{}(n) und Δϱ\^{}(ν) in die Laplace'sche Entwicklung von R}\textit{Substitution der Werthe von $D_\varrho^{(n)}$ und $\Delta_\varrho^{(\nu)}$ in
die Laplace'sche Entwicklung von $R$.} Tragen wir nun diese Werthe von
$D_\varrho^{(n)}$ und $D_\varrho^{(\nu)}$ in die Gleichung $(A)$ ein, so
erhalten wir:
\[
R=\sum(-1)^\varrho\cdot(-1)^k
\begin{vmatrix}
a_{1i_1} & a_{2i_1} & \ldots & a_{\nu i_1}\\
a_{1i_2} & a_{2i_2} & \ldots & a_{\nu i_2}\\
\vdots & \hdotsfor{3}\\
a_{1i_\nu} & a_{2i_\nu} & \ldots & a_{\nu i_\nu}
\end{vmatrix}
\cdot
\begin{vmatrix}
b_{1i_1} & b_{1i_2} & \ldots & b_{1i_\nu}\\
b_{2i_2} & b_{2i_2} & \ldots & b_{2i_\nu}\\
\hdotsfor{4}\\
b_{\nu i_1} & b_{\nu i_2} & \ldots & b_{\nu i_\nu}
\end{vmatrix}.
\]

\Folio{85}Es erübrigt nur noch, den Exponenten von $(-1)^{\varrho+k}$ zu vereinfachen. Wegen der Relationen $(C)$ und $(E)$ ist aber
\[
\varrho+k=\frac{\nu(\nu+1)}{2}+\sum_{\varrho=1}^{\varrho=\nu}i_\varrho+\sum_{\varrho=1}^{\varrho=n-\nu}i_{r+\varrho}+\frac{(n-\nu)(n-\nu+1)}{2}+n-\nu.
\]
Da der zweite und dritte Term rechts zusammen nichts anderes ist, als die Summe aller Indices von 1 bis $n$, so erhalten wir
\[
\begin{aligned}
\varrho+k&=\frac{\nu(\nu+1)}{2}+\frac{n(n+1)}{2}+\frac{(n-\nu)(n-\nu+1)}{2}+n-\nu\\
&=(\nu^2+\nu+n^2+n+n^2-2\nu n+\nu^2+n-\tfrac{1}{2})+n-\nu\\
&=(\nu^2+n^2+n-n\cdot\nu)+n-\nu\\
&=(\nu^2-\nu+n^2+n)+n(1-\nu).
\end{aligned}
\]
Das erste Glied dieser Summe: $(\nu^2-\nu+n^2+n)$ ist jedenfalls eine gerade Zahl, kann also unberücksichtigt bleiben, das zweite Glied $n(1-\nu)$ gerade oder ungerade, ebenso wie $n(1+\nu)$; wir können daher $\varrho+k$ durch $n(1+\nu)$ ersetzen, so dass wir nun als Endresultat erhalten:
\[
R=(-1)^{n(\nu+1)}\sum
\begin{vmatrix}
a_{1i_1} & a_{2i_1} & \ldots & a_{\nu i_1}\\
a_{1i_2} & a_{2i_2} & \ldots & a_{\nu i_2}\\
\hdotsfor{4}\\
a_{1i_\nu} & a_{2i_\nu} & \ldots & a_{\nu i_\nu}
\end{vmatrix}
\cdot
\begin{vmatrix}
b_{1i_1} & b_{1i_2} & \ldots & b_{1i_\nu}\\
b_{2i_1} & b_{2i_2} & \ldots & b_{2i_\nu}\\
\hdotsfor{4}\\
b_{\nu i_1} & b_{\nu i_2} & \ldots & b_{\nu i_\nu}
\end{vmatrix},
\]
oder, wenn wir noch die Matrix mit den Elementen $a_{k i_\varrho}$ transponiren
\weq{$F$}{
R=(-1)^{n(\nu+1)}\sum
\begin{vmatrix}
a_{1i_1} & a_{1i_2} & \ldots & a_{1i_\nu}\\
a_{2i_1} & a_{2i_2} & \ldots & a_{2i_\nu}\\
\hdotsfor{4}\\
a_{\nu i_1} & a_{\nu i_2} & \ldots & a_{\nu i_\nu}
\end{vmatrix}
\cdot
\begin{vmatrix}
b_{1i_1} & b_{1i_2} & \ldots & b_{1i_\nu}\\
a_{2i_1} & b_{2i_2} & \ldots & b_{2i_\nu}\\
\hdotsfor{4}\\
b_{\nu i_1} & b_{\nu i_2} & \ldots & b_{\nu i_\nu}
\end{vmatrix}
}

\Art{81}{81}{81. Zusammenfassung der Resultate der letzten Untersuchungen}\textit{Zusammenfassung der Resultate der letzten Untersuchungen.} Wir haben somit für die Determinante $R$ zwei der Form nach verschiedene Entwicklungen erhalten, die beide mit den zwei Matrices
\[
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1n}\\
a_{21} & a_{22} & a_{23} & \ldots & a_{2n}\\
\hdotsfor{5}\\
a_{\nu 1} & a_{\nu 2} & a_{\nu 3} & \ldots & a_{\nu n}
\end{vmatrix}
\quad\text{und}\quad
\begin{vmatrix}
b_{11} & b_{12} & b_{13} & \ldots & b_{1n}\\
b_{21} & b_{22} & b_{23} & \ldots & b_{2n}\\
\hdotsfor{5}\\
b_{\nu 1} & b_{\nu 2} & b_{\nu 3} & \ldots & b_{\nu n}
\end{vmatrix},
\]
wo $n>\nu$, in einer gewissen Beziehung stehen. Verbindet man nämlich die beiden Matrices einmal in der Weise, wie sie das Gesetz über
\Folio{86}Multiplication von Determinanten gebietet, so erhält man die zuerst gegebene (Nr.~\XR{77}) Darstellung von $R$; multiplicirt man andrerseits je eine Determinante der ersten Matrix mit der entsprechenden, d.\,h. jener, die aus Colonnen mit gleichem Index gebildet ist, der andern Matrix, und summirt die so erhaltenen $\binom{n}{\nu}$ Producte, so erhält man die zweite Darstellung von $R$ (Nr.~\XR{80}, $F$). In beiden Entwicklungen tritt der Factor $(-1)^{n(\nu+1)}$ auf, so dass wir also nach Division mit diesem Factor die Beziehung erhalten:
\begin{gather*}
\begin{vmatrix}
a_{11}b_{11}+a_{12}b_{12}+\cdots a_{1n}b_{1n}, & a_{21}b_{11}+\cdots a_{2n}b_{1n}, & \cdots, & a_{\nu 1}b_{11}+\cdots a_{\nu n}b_{1n}\\
a_{11}b_{21}+a_{12}b_{22}+\cdots a_{1n}b_{2n}, & a_{21}b_{21}+\cdots a_{2n}b_{2n}, & \cdots, & a_{\nu 1}b_{21}+\cdots a_{\nu n}b_{2n}\\
a_{11}b_{31}\GDots, & a_{21}b_{31}+\GDots, & \cdots, & a_{\nu 1}b_{31}\GDots\\
\hdotsfor{4}\\
a_{11}b_{\nu 1}+a_{12}b_{\nu 2}+\cdots a_{1n}b_{\nu n}, & a_{21}b_{\nu 1}\cdots a_{2n}b_{\nu n}, & \cdots, & a_{\nu 1}b_{\nu 1}+\cdots a_{\nu n}b_{\nu n}
\end{vmatrix}\\
=\sum
\begin{vmatrix}
a_{1i_1} & a_{2i_2} & \ldots & a_{1i_\nu}\\
a_{2i_1} & a_{2i_2} & \ldots & a_{2i_\nu}\\
\hdotsfor{4}\\
a_{\nu i_1} & a_{\nu i_2} & \ldots & a_{\nu i_\nu}
\end{vmatrix}
\cdot
\begin{vmatrix}
b_{1i_1} & b_{1i_2} & \ldots & b_{1i_\nu}\\
b_{2i_1} & b_{2i_2} & \ldots & b_{2i_\nu}\\
\hdotsfor{4}\\
b_{\nu i_1} & b_{\nu i_2} & \ldots & b_{\nu i_\nu}
\end{vmatrix}\\
=
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1n}\\
a_{21} & a_{22} & a_{23} & \ldots & a_{2n}\\
\hdotsfor{5}\\
a_{\nu 1} & a_{\nu 2} & \hdotsfor{2} & a_{\nu n}
\end{vmatrix}
\cdot
\begin{vmatrix}
b_{11} & b_{12} & b_{13} & \ldots & b_{1n}\\
b_{21} & b_{22} & b_{23} & \ldots & b_{2n}\\
\hdotsfor{5}\\
b_{\nu 1} & b_{\nu 2} & b_{\nu 3} & \ldots & b_{\nu n}
\end{vmatrix}.
\end{gather*}
Dabei hat das letzte Product, also das Product der beiden Matrices, natürlich nur symbolische Bedeutung, insofern damit die unmittelbar vorhergehende Summe von Producten je zweier entsprechender Determinanten $\nu^{\mathrm{ten}}$ Grades der beiden Matrices ausgedrückt sein soll. So lange also $n>\nu$, liefert das Product der beiden Matrices, gebildet durch Multiplication von Zeilen mit Zeilen, eine Determinante $R$, welche im Allgemeinen nicht verschwindet.

\Art{82}{82}{82. Besprechung des Falles, bei welchem in beiden Matrices die Zahl der Zeilen jene der Colonnen überschreitet}\textit{Besprechung des Falles, bei welchem in beiden Matrices die Zahl der Zeilen jene der Colonnen überschreitet.} Ist nun aber $n<\nu$, d.\,h. die Zahl der Zeilen grösser als die der Colonnen, dann führt der durch
\weq{$G$}{
\begin{vmatrix}
a_{11} & a_{12} & \ldots & a_{1n}\\
a_{21} & a_{22} & \ldots & a_{2n}\\
\hdotsfor{4}\\
\hdotsfor{4}\\
a_{\nu 1} & a_{\nu 2} & \ldots & a_{\nu n}
\end{vmatrix}
\cdot
\begin{vmatrix}
b_{11} & b_{12} & \ldots & b_{1n}\\
b_{21} & b_{22} & \ldots & b_{2n}\\
\hdotsfor{4}\\
\hdotsfor{4}\\
b_{\nu 1} & b_{\nu 2} & \ldots & b_{\nu n}
\end{vmatrix}
}
\Folio{87}symbolisch angedeutete Multiplicationsprocess (wenn wir wieder die Elemente der Productdeterminante durch Multiplication von Zeilen mit Zeilen entstehen lassen) auf eine Determinante
\[
R=
\begin{vmatrix}
a_{11}b_{11}\cdots+a_{1n}b_{1n}, & a_{21}b_{11}\cdots+a_{2n}b_{1n}, & \cdots, & a_{\nu 1}b_{11}\cdots+a_{\nu n}b_{1n}\\
a_{11}b_{21}\cdots+a_{1n}b_{2n}, & a_{21}b_{21}\cdots+a_{2n}b_{2n}, & \cdots, & a_{\nu 1}b_{21}\cdots+a_{\nu n}b_{2n}\\
a_{11}b_{31}\cdots+a_{1n}b_{3n}, & \hdotsfor{3}\\
\hdotsfor{4}\\
a_{11}b_{\nu 1}\cdots+a_{1n}b_{\nu n}, & a_{21}b_{\nu 1}\cdots+a_{2n}b_{\nu n}, & \cdots, & a_{\nu 1}b_{\nu 1}\cdots+a_{\nu n}b_{\nu n}
\end{vmatrix},
\]
welche aber identisch verschwindet. Denn genau dieselbe Determinante würden wir erhalten, wenn wir vorher jede der beiden Matrices in $(G)$ durch die nöthige Zahl von Colonnen, deren sämmtliche Elemente Null sind, zu Matrices erweitern, welche Determinanten repräsentiren, und nun die beiden Determinanten in der angegebenen Weise multipliciren. Da aber hier die Factoren den Werth Null besitzen, so verschwindet auch das Product, d.\,h. die Determinante $R$ ist identisch Null, wenn $\nu>n$.

Fassen wir also die erhaltenen Resultate zusammen, so gelangen wir zu dem Satze:
\begin{quote}
\glqq Die Determinante $R$ ist gleich dem Producte zweier $n$-gliederiger Determinanten, wenn $\nu=n$; sie zerfällt in die Summe von $\binom{n}{\nu}$ Producten je zweier entsprechender $\nu$-gliederiger Determinanten, wenn $n>\nu$; sie ist endlich identisch Null, wenn $n<\nu$.\grqq{}
\end{quote}

\Art{83}{83}{83. Beispiel}\textit{Beispiel} 1.
\begin{gather*}
\begin{vmatrix}
x_1 & x_2 & x_3\\
a_1 & a_2 & a_3
\end{vmatrix}
\cdot
\begin{vmatrix}
y_1 & y_2 & y_3\\
b_1 & b_2 & b_3
\end{vmatrix}\\
=
\begin{vmatrix}
x_1y_1+x_2y_2+x_3y_3, & a_1y_1+a_2y_2+a_3y_3\\
x_1b_1+x_2b_2+x_3b_3, & a_1b_1+a_2b_2+a_3b_3
\end{vmatrix}\\
=
\begin{vmatrix}x_1 & x_2\\ b_1 & b_2\end{vmatrix}\cdot\begin{vmatrix}y_1 & y_2\\ b_1 & b_2\end{vmatrix}
+\begin{vmatrix}x_1 & x_3\\ a_1 & a_3\end{vmatrix}\cdot\begin{vmatrix}y_1 & y_3\\ b_1 & b_3\end{vmatrix}
+\begin{vmatrix}x_2 & x_3\\ a_2 & a_3\end{vmatrix}\cdot\begin{vmatrix}y_2 & y_3\\ b_2 & b_3\end{vmatrix}.
\end{gather*}

\textit{Beispiel} 2.
\begin{gather*}
\begin{vmatrix}u_1 & v_1\\ u_2 & v_2\\ u_3 & v_3\end{vmatrix}
\cdot
\begin{vmatrix}a_1 & b_1\\ a_2 & b_2\\ a_3 & b_3\end{vmatrix}
=
\begin{vmatrix}
v_1a_1+v_1b_1, & u_2a_1+v_2b_1, & u_3a_1+v_3b_1\\ v_1a_2+v_1b_2, & u_2a_2+v_2b_2, & u_3a_2+v_3b_2\\
v_1a_3+v_1b_3, & u_2a_3+v_2b_3, & u_3a_3+v_3b_3
\end{vmatrix}\\
=
\begin{vmatrix}u_1 & v_1 & 0\\ u_2 & v_2 & 0\\ u_3 & v_3 & 0\end{vmatrix}
\cdot
\begin{vmatrix}a_1 & b_1 & 0\\ a_2 & b_2 & 0\\ a_3 & b_3 & 0\end{vmatrix}
=0.
\end{gather*}

\Art{84}{84}{84. Beispiel}\textit{Beispiel} 3. Die Darstellung einer Determinante wie in Beispiel 1 durch eine Summe von Producten wollen wir noch verwenden,
\Folio{88}um eine Formel der analytischen Geometrie aufzustellen. Bekanntlich erfüllen die drei Richtungscosinusse einer Geraden im Raume die Relation
\[
1=\cos^2\alpha+\cos^2\beta+\cos^2\gamma,
\]
und ferner ist der Neigungswinkel dieser Geraden mit einer zweiten von den Richtungscosinussen $\cos\alpha_1$, $\cos\beta_1$, $\cos\gamma_1$ gegeben durch
\[
\cos v=\cos\alpha\cos\alpha_1+\cos\beta\cos\beta_1+\cos\gamma\cos\gamma_1.
\]
Gemäss diesen beiden Relationen kann man die Determinante
\[
\begin{vmatrix}\cos v & 1\\ 1 & \cos v\end{vmatrix}=\sin^2 v
\]
auch schreiben
\[
\begin{vmatrix}
\cos^2\alpha+\cos^2\beta+\cos^2\gamma, & \cos\alpha\cos\alpha_1+\cos\beta\cos\beta_1+\cos\gamma+\cos\gamma_1\\
\cos\alpha\cos\alpha_1+\cos\beta\cos\beta_1+\cos\gamma\cos\gamma_1, & \cos^2\alpha_1+\cos^2\beta_1+\cos^2\gamma_1
\end{vmatrix}. \]
Diese zerfällt aber nach Beispiel 1 in die drei Producte je zweier Determinanten, so dass man erhält
\[
\sin^2v=
\begin{vmatrix}\cos\alpha & \cos\beta\\ \cos\alpha_1 & \cos\beta_1\end{vmatrix}^2
+\begin{vmatrix}\cos\beta & \cos\gamma\\ \cos\beta_1 & \cos\gamma_1\end{vmatrix}^2
+\begin{vmatrix}\cos\gamma & \cos\alpha\\ \cos\gamma_1 & \cos\alpha_1\end{vmatrix}^2.
\]

\SecMark{Adjungirte Determinanten und correspondirende Matrices}\GSec{7}{Adjungirte Determinanten und correspondirende Matrices.}

\Art{85}{85}{85. Definition der adjungirten Determinante}\textit{Definition der adjungirten Determinante.} Eine Determinante von $n^2$ Elementen $a_{ik}$ besitzt auch $n^2$ Unterdeterminanten $A_{ik}$, aus welchen man, wie aus den Elementen $a_{ik}$ selbst, die Matrix einer Determinante zusammensetzen kann. Ist die Matrix der ursprünglichen Determinante
\[
\Delta=
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1n}\\
a_{21} & a_{22} & \hdotsfor{2} & a_{2n}\\
a_{31} & \hdotsfor{4}\\
\hdotsfor{5}\\
a_{n1} & a_{n2} & \hdotsfor{2} & a_{nn}
\end{vmatrix},
\]
so ist die aus den entsprechenden Unterdeterminanten gebildete
\[
D=
\begin{vmatrix}
A_{11} & A_{12} & A_{13} & \ldots & A_{1n}\\
A_{21} & A_{22} & \hdotsfor{2} & A_{2n}\\
A_{31} & \hdotsfor{4}\\
\hdotsfor{5}\\
A_{n1} & A_{n2} & \hdotsfor{2} & A_{nn}
\end{vmatrix}.
\]
Man nennt $D$ die \Example{2}\textit{adjungirte} Determinante zu $\Delta$. Bei der Untersuchung dieser adjungirten Determinante drängen sich zunächst zwei Fragen
\Folio{89}auf: 1) Welches ist der Werth der Determinante selbst, 2) welches sind die Werthe der Unterdeterminanten sowohl der ersten als auch der übrigen Ordnungen?

\Art{86}{86}{86. Berechnung des Werthes der adjungirten Determinante}\textit{Berechnung des Werthes der adjungirten Determinante.} Zur Beantwortung der ersten Frage bilden wir das Product der beiden Determinanten $D$ und $\Delta$. Wir erhalten:
\begin{gather*}
\setlength{\arraycolsep}{2pt}
\begin{vmatrix}
a_{11}A_{11}+a_{12}A_{12}+\cdots a_{1n}A_{1n}, & a_{11}A_{21}+a_{12}A_{22}+\cdots+a_{1n}A_{2n}, & \ldots, & a_{11}A_{n1}\cdots+a_{1n}A_{nn} \\
a_{21}A_{11}+a_{22}A_{12}\cdots+a_{2n}A_{1n}, & a_{21}A_{21}+a_{22}A_{22}\cdots+a_{2n}A_{2n}, & \ldots, & a_{21}A_{n1}\cdots+a_{2n}A_{nn} \\
a_{31}A_{11}+\cdots+a_{3n}A_{1n}, & \hdotsfor{3} \\
\hdotsfor{4} \\
a_{n1}A_{11}\cdots+a_{nn}A_{1n}, & a_{n1}A_{21}+a_{n2}A_{22}\cdots+a_{nn}A_{1n}, & \ldots, & a_{n1}A_{n1}+a_{nn}A_{nn}
\end{vmatrix}\\
= D\cdot\Delta.
\end{gather*}
In dieser Determinante verschwinden aber wegen der Relationen $(C)$ Nr.~\XR{32} alle ausserhalb der Diagonale stehenden Elemente, während die $n$ in ihr befindlichen Elemente den Werth $\Delta$ besitzen; sie reducirt sich also auf ihr Diagonalglied, so dass die Beziehung entsteht
\weq{1}{D\cdot\Delta=\Delta^n,}
oder
\[
D=\Delta^{n-1}.
\]

\Art{87}{87}{87. Berechnung eines Minors beliebiger Ordnung der adjungirten Determinante}\textit{Berechnung eines Minors beliebiger Ordnung der adjungirten Determinante.} Auch die zweite Frage lässt sich mit Hilfe des Productsatzes für Determinanten erledigen. Wir erweitern zu diesem Zwecke nur zuerst die Matrix der Unterdeterminante $(n-\varrho)^{\mathrm{ter}}$ Ordnung zu einer Matrix von $n^2$ Elementen, wozu ja der Satz von Laplace in einfacher Weise die Mittel liefert.

Sei in erster Linie die gegebene Unterdeterminante von $D$ dargestellt durch
\[
D^{(n-\varrho)}=
\begin{vmatrix}
A_{11} & A_{12} & A_{13} & \ldots & A_{1\varrho} \\
A_{21} & A_{22} & \hdotsfor{2} & A_{2\varrho} \\
A_{31} & \hdotsfor{4} \\
\hdotsfor{5} \\
A_{\varrho 1} & A_{\varrho 2} & \hdotsfor{2} & A_{\varrho\varrho}
\end{vmatrix},
\]
so bildet man die Erweiterung dieser Matrix dadurch, dass man zunächst in der Richtung der Diagonale noch $(n-\varrho)$ Elemente vom Werthe $1$ anfügt; die übrigen Stellen unterhalb der $\varrho^{\mathrm{ten}}$ Zeile füllt man mit dem Elemente $0$ aus, während in die rechts der $\varrho^{\mathrm{ten}}$ Colonne befindlichen Stellen diejenigen Elemente $A_{ik}$ einrücken, welche bereits in der ursprünglichen Determinante $D$ dieselben innehaben. Dadurch wird die Matrix von $D^{(n-\varrho)}$:
\weq{2}{\FolioM{90}D^{(n-\varrho)}=
\begin{vmatrix}
A_{11} & A_{12} & \ldots & A_{1\varrho} & A_{1,\varrho+1} & \multicolumn{2}{c}{\ldots} & A_{1n} \\
A_{21} & A_{22} & \ldots & A_{2\varrho} & A_{2,\varrho+1} & \multicolumn{2}{c}{\ldots} & A_{2n} \\
\vdots & \vdots & & \vdots & \vdots & & & \vdots \\
A_{\varrho 1} & A_{\varrho 2} & \ldots & A_{\varrho\varrho} & A_{\varrho,\varrho+1} & \multicolumn{2}{c}{\ldots} & A_{\varrho n} \\
0 & 0 & \ldots & 0 & 1 & 0 & \ldots & 0 \\
0 & 0 & \ldots & 0 & 0 & 1 & \ldots & 0 \\
\hdotsfor{8} \\
0 & 0 & \ldots & 0 & 0 & 0 & \ldots & 1
\end{vmatrix}.}
Die so erhaltene Determinante multipliciren wir nun wieder mit der Determinante $\Delta$.

Das Product ist dargestellt durch:
\begin{gather*}
\setlength{\arraycolsep}{3pt}
\Delta\cdot D^{(n-\varrho)}=
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1n} \\
a_{21} & a_{22} & a_{23} & \ldots & a_{2n} \\
a_{31} & \hdotsfor{3} & a_{3n} \\
\hdotsfor{5} \\
a_{\varrho 1} & a_{\varrho 2} & a_{\varrho 3} & \ldots & a_{\varrho n} \\
a_{\varrho+1,1} & \hdotsfor{3} & a_{\varrho+1,n} \\
\hdotsfor{5} \\
a_{n1} & a_{n2} & \hdotsfor{2} & a_{nn}
\end{vmatrix}
\cdot
\begin{vmatrix}
A_{11} & A_{12} & \ldots & A_{1\varrho} & A_{1,\varrho+1} & \multicolumn{2}{c}{\ldots} & A_{1n} \\
A_{21} & A_{22} & \ldots & A_{2\varrho} & A_{2,\varrho+1} & \multicolumn{2}{c}{\ldots} & A_{2n} \\
A_{31} & \hdotsfor{7} \\
\hdotsfor{8} \\
A_{\varrho 1} & A_{\varrho 2} & \ldots & A_{\varrho\varrho} & A_{\varrho,\varrho+1} & \multicolumn{2}{c}{\ldots} & A_{\varrho n} \\
0 & 0 & \ldots & 0 & 1 & 0 & \ldots & 0 \\
0 & 0 & \ldots & 0 & 0 & 1 & \ldots & 0 \\
0 & 0 & \ldots & 0 & 0 & 0 & \ldots & 1
\end{vmatrix}\\
\setlength{\arraycolsep}{2pt}
=
\begin{vmatrix}
a_{11}A_{11}\cdots+a_{1n}A_{1n}, & \ldots, & a_{11}A_{\varrho1}\cdots+a_{1n}A_{\varrho n}, & a_{1,\varrho+1}, & a_{1,\varrho+2}, & \ldots, & a_{1n} \\
a_{21}A_{11}\cdots+a_{2n}A_{1n}, & \ldots, & a_{21}A_{\varrho1}\cdots+a_{2n}A_{\varrho n}, & a_{2,\varrho+1}, & a_{2,\varrho+2}, & \ldots, & a_{2n} \\
a_{31}A_{11} & \hdotsfor{2} & a_{3,\varrho+1}, & \cdots, & \ldots, & a_{3n} \\
\hdotsfor{7} \\
a_{\varrho1}A_{11}\cdots+a_{\varrho n}A_{1n}, & \ldots, & a_{\varrho1}A_{\varrho,1}\cdots+a_{\varrho n}A_{\varrho n}, & a_{\varrho,\varrho+1}, & a_{\varrho,\varrho-2}, & \ldots, & a_{\varrho n} \\
a_{\varrho+1,1}A_{11} & \hdotsfor{2} & a_{\varrho+1,\varrho+1} & \hdotsfor{2} & a_{\varrho+1,n} \\
\hdotsfor{7} \\
a_{n1}A_{11}\cdots+a_{nn}A_{1n}, & \ldots, & a_{n1}A_{\varrho1}\cdots+a_{nn}A_{\varrho n}, & a_{n,\varrho+1}, & a_{n,\varrho+2}, & \ldots, & a_{nn}
\end{vmatrix}\\
=
\begin{vmatrix}
\Delta & 0 & 0 & \ldots & 0, & a_{1,\varrho+1}, & a_{1,\varrho+2}, & \ldots, & a_{1n} \\
0 & \Delta & 0 & \ldots & 0, & a_{2,\varrho+1}, & a_{2,\varrho+2}, & \ldots, & a_{2n} \\
0 & 0 & \Delta & \ldots & 0, & a_{3,\varrho+1}, & \hdotsfor{3} \\
\hdotsfor{9} \\
0 & 0 & 0 & \ldots & \Delta, & a_{\varrho,\varrho+1}, & \hdotsfor{2} & a_{\varrho n} \\
0 & 0 & 0 & \ldots & 0, & a_{\varrho+1,\varrho+1}, & \hdotsfor{2} & a_{\varrho+1,n} \\
\hdotsfor{4} & 0 & \hdotsfor{4} \\
& & & & \vdots & & & & \\
0 & 0 & 0 & \ldots & 0, & a_{n,\varrho+1}, & \hdotsfor{2} & a_{nn}
\end{vmatrix}.
\end{gather*}
\Folio{91}Die zuletzt erhaltene Determinante reducirt sich nach Laplace auf das Product $\Delta^\varrho\cdot A_{\GInd{12\ldots\varrho}{12\ldots\varrho}}$, so dass wir erhalten:
\weq{3}{
\begin{aligned}
\Delta\cdot D^{(n-\varrho)}&=\Delta\cdot
\begin{vmatrix}
A_{11} & A_{12} & \ldots & A_{1\varrho} \\
A_{21} & A_{22} & \ldots & A_{2\varrho} \\
\hdotsfor{4} \\
\hdotsfor{4} \\
A_{\varrho 1} & A_{\varrho 2} & \ldots & A_{\varrho\varrho}
\end{vmatrix}\\
&=\Delta^\varrho\cdot
\begin{vmatrix}
a_{\varrho+1,\varrho+1}, & a_{\varrho+1,\varrho+2}, & \ldots, & a_{\varrho+1,n} \\
a_{\varrho+2,\varrho+1}, & a_{\varrho+2,\varrho+2}, & \ldots, & a_{\varrho+2,n} \\
\hdotsfor{4} \\
a_{n,\varrho+1}, & a_{n,\varrho+2}, & \ldots, & a_{nn}
\end{vmatrix}
\end{aligned}}
oder nach Division mit $\Delta$:
\weq{4}{D^{(n-\varrho)}=A_{\GInd{12\ldots\varrho}{12\ldots\varrho}}\cdot\Delta^{\varrho-1}.}
Die Determinante $A_{\GInd{12\ldots\varrho}{12\ldots\varrho}}$ entsteht aber aus $\Delta$ durch Unterdrückung derjenigen Zeilen und Colonnen, welche sich in den Elementen der Matrix
\[
\begin{vmatrix}
a_{11} & a_{12} & \ldots & a_{1\varrho} \\
a_{21} & a_{22} & \ldots & a_{2\varrho} \\
\hdotsfor{4} \\
a_{\varrho 1} & a_{\varrho 2} & \ldots & a_{\varrho\varrho}
\end{vmatrix}
\]
schneiden, d.\,h. in jenen Elementen von $\Delta$, deren Minoren erster Ordnung gerade die Elemente des Minors $D^{(n-\varrho)}$ bilden.

\Art{88}{88}{88. Besprechung des allgemeinen Falles}\textit{Besprechung des allgemeinen Falles.} Die Relation (4) gilt zunächst für den speciellen Minor $(n-\varrho)^{\mathrm{ter}}$ Ordnung, dessen Elemente die $\varrho^2$ ersten Plätze in $D$ einnehmen.
Ist der Minor beliebig gewählt, etwa
\[
D^{(n-\varrho)}=
\begin{vmatrix}
A_{i_1k_1}, & A_{i_1k_2} & \ldots & A_{i_1k_\varrho} \\
A_{i_2k_1}, & A_{i_2k_2} & \ldots & A_{i_2k_\varrho} \\
A_{i_3k_1} & \hdotsfor{3} \\
\hdotsfor{4} \\
A_{i_\varrho k_1}, & A_{i_\varrho k_2} & \ldots & A_{i_\varrho k_\varrho}
\end{vmatrix},
\]
dann können wir auf ganz analogem Wege seinen Werth berechnen. Wir erweitern wieder die Matrix dieses Minors in der unter Nr.~\XR{87}
\Folio{92}geschilderten Weise zu einer Matrix von $n^2$ Elementen, indem wir zunächst jene $(n-\varrho)$ Colonnen anfügen, durch deren Unterdrückung die Colonnen des Minors entstanden sind, natürlich möglichst gut geordnet unter Beachtung der Anordnung ihrer Elemente nach Zeilen, welche jenen des Minors entsprechen. Sodann erweitern wir die Anzahl der Zeilen der so erhaltenen Matrix gerade so wie im speciellen Falle. Die Determinante $D^{(n-\varrho)}$ ist alsdann inclusive Vorzeichen durch die Matrix dargestellt:
\[
\setlength{\arraycolsep}{3pt}
D^{(n-\varrho)}=
\begin{vmatrix}
A_{i_1k_1} & A_{i_1k_2} & A_{i_1k_3} & \ldots & A_{i_1k_\varrho} & A_{i_1k_{\varrho+1}} & A_{i_1k_{\varrho+2}} & \ldots & A_{i_1k_n} \\
A_{i_2k_1} & A_{i_2k_2} & \hdotsfor{2} & A_{i_2k_\varrho} & A_{i_2k_{\varrho+1}} & \hdotsfor{2} & A_{i_2k_n} \\
A_{i_3k_1} & \hdotsfor{8} \\
\hdotsfor{9} \\
A_{i_\varrho k_1} & A_{i_\varrho k_2} & \hdotsfor{2} & A_{i_\varrho k_\varrho} & A_{i_\varrho k_{\varrho+1}} & A_{i_\varrho k_{\varrho+2}} & \ldots & A_{i_\varrho k_n} \\
0 & 0 & \hdotsfor{2} & 0 & 1 & 0 & \ldots & 0 \\
0 & 0 & \hdotsfor{2} & 0 & 0 & 1 & \ldots & 0 \\
\hdotsfor{9} \\
0 & 0 & \hdotsfor{2} & 0 & 0 & 0 & \ldots & 1
\end{vmatrix}.
\]
Bringen wir nun auch in der Determinante $\Delta$ die den Elementen $A_{i_\mu k_\mu}$ des Minors $D^{(n-\varrho)}$ entsprechenden Elemente $a_{i_\mu k_\mu}$ durch cyclische Vertauschung an die $\varrho^2$ ersten Plätze, dann hat gemäss den Entwicklungen in Nr.~\XR{48} die so erhaltene Matrix den Werth
\[
\begin{vmatrix}
a_{i_1k_1} & a_{i_1k_2} & \ldots & a_{i_1k_\varrho} & a_{i_1k_{\varrho+1}} & \ldots & a_{i_1k_n} \\
a_{i_2k_1} & a_{i_2k_2} & \ldots & a_{i_2k_\varrho} & a_{i_2k_{\varrho+1}} & \ldots & a_{i_2k_n} \\
a_{i_3k_1} & \hdotsfor{6} \\
\hdotsfor{7} \\
a_{i_nk_1} & a_{i_nk_2} & \ldots & a_{i_nk_\varrho} & a_{i_nk_{\varrho+1}} & \ldots & a_{i_nk_n}
\end{vmatrix}
=(-1)^\nu\cdot\Delta,
\]
wo
\[
\nu=(i_1\ i_2\ i_3\ \ldots\ i_\varrho)+(k_1\ k_2\ \ldots\ k_\varrho)+\sum_{\sigma=1}^{\sigma=\varrho}i_\sigma+\sum_{\sigma=1}^{\sigma=\varrho}k_\sigma.
\]
Bildet man jetzt das Product der beiden Determinanten $D^{(n-\varrho)}$ und $(-1)^\nu\Delta$, indem man die so umgestalteten Matrices derselben zu Grunde legt, so erhält man durch Multiplication der Elemente nach ihren Zeilen
\[
\FolioM{93}(-1)^{\nu}\cdot \Delta \cdot D^{(n-\varrho)} =
\setlength{\arraycolsep}{4pt}
\begin{vmatrix}
\Delta & 0 & 0 & \ldots & 0 & a_{i_1 k_{\varrho+1}} & a_{i_1 k_{\varrho+2}} & \ldots & a_{i_1 k_n} \\
0 & \Delta & 0 & \ldots & 0 & a_{i_2 k_{\varrho+1}} & a_{i_2 k_{\varrho+2}} & \ldots & a_{i_2 k_n} \\
0 & 0 & \Delta & \ldots & 0 & a_{i_3 k_{\varrho+1}} & \hdotsfor{3} \\
\hdotsfor{9} \\
0 & 0 & 0 & \ldots & \Delta & a_{i_\varrho k_{\varrho+1}} & a_{i_\varrho k_{\varrho+2}} & \ldots & a_{i_\varrho k_n} \\
0 & 0 & 0 & \ldots & 0 & a_{i_{\varrho+1} k_{\varrho+1}} & a_{i_{\varrho+1} k_{\varrho+2}} & \ldots & a_{i_{\varrho+1} k_n} \\
0 & \hdotsfor{3} & 0 & a_{i_{\varrho+2} k_{\varrho+1}} & \hdotsfor{3} \\
\hdotsfor{9} \\
0 & 0 & 0 & \ldots & 0 & a_{i_n k_{\varrho+1}} & a_{i_n k_{\varrho+2}} & \ldots & a_{i_n k_n}
\end{vmatrix}.
\]
Diese Determinante spaltet sich nach dem Satze von Laplace wieder in das Product zweier anderer, so dass wir erhalten:
\weq{$A$}{
(-1)^{\nu}\cdot \Delta \cdot D^{(n-\varrho)} = \Delta^{\varrho}\cdot
\begin{vmatrix}
a_{i_{\varrho+1} k_{\varrho+1}} & a_{i_{\varrho+1} k_{\varrho+2}} & \ldots & a_{i_{\varrho+1} k_n} \\
a_{i_{\varrho+2} k_{\varrho+1}} & a_{i_{\varrho+2} k_{\varrho+2}} & \ldots & a_{i_{\varrho+2} k_n} \\
a_{i_{\varrho+3} k_{\varrho+1}} & \hdotsfor{3} \\
\hdotsfor{4} \\
a_{i_n k_{\varrho+1}} & a_{i_n k_{\varrho+2}} & \ldots & a_{i_n k_n}
\end{vmatrix}
}
Die Matrix rechts stellt aber mit $(-1)^{\nu}$ multiplicirt gerade den Minor $A_{\GInd{i_1 i_2 \ldots i_\varrho}{k_1 k_2 \ldots k_\varrho}}$ dar, d.\,h. die correspondirende Determinante zu jener Unterdeterminante von $\Delta$, deren Elemente den Elementen des Minors $D^{(n-\varrho)}$ entsprechen. Multipliciren wir also die Gleichung $(A)$ mit $(-1)^{\nu}$, und dividiren wir sie mit $\Delta$, so kommt
\[
D^{(n-\varrho)} = \Delta^{\varrho-1}\cdot A_{\GInd{i_1 i_2 \ldots i_\varrho}{k_1 k_2 \ldots k_\varrho}}.
\]
Wir können daher den Satz aufstellen:
\begin{quote}
\glqq Ein Minor $\varrho^{\mathrm{ten}}$ Grades der zu $\Delta$ adjungirten Determinante $D$ ist gleich dem Producte der $(\varrho-1)^{\mathrm{ten}}$ Potenz von $\Delta$ in die correspondirende Determinante jenes Minors von $\Delta$, dessen Elemente $a_{ik}$ den Elementen $A_{ik}$ des Minors von $D$ entsprechen.\grqq{}
\end{quote}

\Art{89}{89}{89. Beispiel}\textit{Beispiel.} Es seien
\[
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{15} \\
a_{21} & a_{22} & \hdotsfor{2} & a_{25} \\
a_{31} & \hdotsfor{4} \\
\hdotsfor{5} \\
a_{51} & \hdotsfor{3} & a_{55}
\end{vmatrix}
\quad\text{und}\quad
\begin{vmatrix}
A_{11} & A_{12} & \ldots & A_{15} \\
A_{21} & \hdotsfor{2} & A_{25} \\
\hdotsfor{4} \\
\hdotsfor{4} \\
A_{51} & A_{52} & \ldots & A_{55}
\end{vmatrix}.
\]
\Folio{94}die Determinante $\Delta$ und ihre adjungirte $D$; der Werth des Minors
\[
D^{(3)} =
\begin{vmatrix}
A_{31} & A_{32} \\
A_{41} & A_{42}
\end{vmatrix}
\]
bestimmt sich dann aus dem Producte
\begin{align*}
(-1)^{\nu}\, \Delta \cdot D^{(3)} &=
\begin{vmatrix}
a_{31} & a_{32} & a_{33} & a_{34} & a_{35} \\
a_{41} & a_{42} & a_{43} & a_{44} & a_{45} \\
a_{11} & a_{12} & a_{13} & a_{14} & a_{15} \\
a_{21} & a_{22} & a_{23} & a_{24} & a_{25} \\
a_{51} & a_{52} & a_{53} & a_{54} & a_{55}
\end{vmatrix}
\cdot
\begin{vmatrix}
A_{31} & A_{32} & A_{33} & A_{34} & A_{35} \\
A_{41} & A_{42} & A_{43} & A_{44} & A_{45} \\
0 & 0 & 1 & 0 & 0 \\
0 & 0 & 0 & 1 & 0 \\
0 & 0 & 0 & 0 & 1
\end{vmatrix} \\
&=
\begin{vmatrix}
\Delta & 0 & a_{33} & a_{34} & a_{35} \\
0 & \Delta & a_{43} & a_{44} & a_{45} \\
0 & 0 & a_{13} & a_{14} & a_{15} \\
0 & 0 & a_{23} & a_{24} & a_{25} \\
0 & 0 & a_{53} & a_{54} & a_{55}
\end{vmatrix}
=
\Delta^2
\begin{vmatrix}
a_{13} & a_{14} & a_{15} \\
a_{23} & a_{24} & a_{25} \\
a_{53} & a_{54} & a_{55}
\end{vmatrix},
\end{align*}
\[
\nu = (34) + (12) + (3+4) + (1+2) = 10.
\]
Daher: $D^{(3)} = \Delta \cdot A_{\GInd{34}{12}}$, oder:
\[
\begin{vmatrix}
A_{31} & A_{32} \\
A_{41} & A_{42}
\end{vmatrix}
=
\begin{vmatrix}
a_{11} & a_{12} & \ldots & a_{15} \\
a_{21} & a_{22} & \ldots & a_{25} \\
a_{31} & \hdotsfor{3} \\
\hdotsfor{4} \\
a_{51} & \hdotsfor{2} & a_{55}
\end{vmatrix}
\cdot
\begin{vmatrix}
a_{13} & a_{14} & a_{15} \\
a_{23} & a_{24} & a_{25} \\
a_{53} & a_{54} & a_{55}
\end{vmatrix}.
\]

\Art{90}{90}{90. Definition der correspondirenden Matrices}\textit{Definition der \Example{12}correspondirenden Matrices.} Ehe wir zu den Anwendungen der Determinantentheorie übergehen, wollen wir noch einen Satz beweisen, der die Determinanten zweier solcher Matrices in Beziehung setzt, zwischen deren Elementen gewisse Relationen bestehen. Seien die beiden Matrices, deren eine $n$ Colonnen und $\mu$ Zeilen, deren andere $n$ Colonnen und $\nu$ Zeilen besitzen, dargestellt durch
\[
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1n} \\
a_{21} & a_{22} & \hdotsfor{2} & a_{2n} \\
\hdotsfor{5} \\
a_{\mu 1} & a_{\mu 2} & \hdotsfor{2} & a_{\mu\nu}
\end{vmatrix}
\quad\text{und}\quad
\begin{vmatrix}
b_{11} & b_{12} & b_{13} & \ldots & b_{1n} \\
b_{21} & b_{22} & \hdotsfor{2} & b_{2n} \\
\hdotsfor{5} \\
b_{\nu 1} & b_{\nu 2} & \hdotsfor{2} & b_{\nu n}
\end{vmatrix},
\]
wobei $\mu + \nu = n$ vorausgesetzt ist, dann können wir aus ihnen nach der Methode der Multiplication für Determinantenmatrices eine neue Matrix bilden, indem wir die Elemente jeder Zeile der ersten mit dem
\Folio{95}entsprechenden jeder der zweiten multipliciren. Diese neue Matrix enthält in $\mu$ Colonnen und $\nu$ Zeilen $\mu\cdot\nu$ Elemente von der Form:
\begin{gather*}
a_{\varrho 1}\, b_{\sigma 1} + a_{\varrho 2}\, b_{\sigma 2} + a_{\varrho 3}\, b_{\sigma 3} + \cdots + a_{\varrho n}\, b_{\sigma n} \tag{1}\\
\varrho = 1, 2, \cdots \mu; \quad \sigma = 1, 2, \cdots \nu.
\end{gather*}

Wir setzen nun im Folgenden fest, dass die Elemente $a_{ik}$, $b_{ik}$ solche Werthe besitzen, dass jede Summe, wie sie in (1) dargestellt ist, den Werth Null habe. Die Zahl der Relationen, die hierdurch zwischen den Elementen $a_{ik}$ und $b_{ik}$ bestehen soll, ist $\mu\cdot\nu$. Nun können wir aber die beiden gegebenen Matrices zu einer einzigen Matrix zusammenfügen, welche, da $\mu+\nu=n$, eine Determinante $\Delta$ repräsentirt. Jeder ihrer Unterdeterminanten von der Ordnung $\mu=n-\nu$, die nur Elemente $a_{ik}$ enthält, entspricht eine correspondirende Unterdeterminante $\nu^{\mathrm{ter}}$ Ordnung, die nur Elemente $b_{ik}$ besitzt. Wir werden demgemäss je eine Determinante der ersten und je eine der zweiten Matrix correspondirende (complementäre) nennen, wenn die Determinante der Elemente $b_{ik}$ durch Colonnen gebildet ist mit solchen Indices, die bei Bildung der ersten Determinante der Elemente $a_{ik}$ nicht verwendet werden. Beide Matrices werden überdies selbst als \textit{correspondirende} bezeichnet, wenn zwischen ihren Elementen die $\mu\cdot\nu$ Relationen bestehen:
\[
a_{\varrho 1}\, b_{\sigma 1} + a_{\varrho 2}\, b_{\sigma 2} + \cdots a_{\varrho n}\, b_{\sigma n} = 0.
\]

\Art{91}{91}{91. Lehrsatz über correspondirende Matrices}\textit{Lehrsatz über correspondirende Matrices.} Der oben erwähnte Satz lautet nun:
\begin{quote}
\glqq Die correspondirenden Determinanten zweier correspondirender Matrices sind einander proportional.\grqq{}
\end{quote}

Wir geben zunächst von dem Satze einen ersten Beweis; ein zweiter Beweis wird sich später (vgl. Nr.~\XR{106}) darbieten.

Die Matrix der Elemente $a_{ik}$ ergänzen wir durch Anfügung von $\nu$ Zeilen willkürlicher Elemente $a_{ik}$ zur Matrix einer Determinante $\Delta$, ebenso erweitern wir die zweite Matrix durch $\mu$ Zeilen willkürlicher Elemente $b_{ik}$ zur Matrix der Determinante $D$, so dass wir erhalten:
\[
\Delta =
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1n} \\
a_{21} & a_{22} & \hdotsfor{2} & a_{2n} \\
\hdotsfor{5} \\
a_{\mu 1} & a_{\mu 2} & \hdotsfor{2} & a_{\mu n} \\
a_{\mu+1,1} & a_{\mu+1,2} & \hdotsfor{2} & a_{\mu+1,n} \\
\vdots & \hdotsfor{4} \\
a_{n1} & \hdotsfor{3} & a_{nn}
\end{vmatrix}
\quad\text{und } D=
\begin{vmatrix}
b_{11} & b_{12} & b_{13} & \ldots & b_{1n} \\
b_{21} & b_{22} & \hdotsfor{2} & b_{2n} \\
\hdotsfor{5} \\
b_{\nu 1} & b_{\nu 2} & \hdotsfor{2} & b_{\nu n} \\
b_{\nu+1,1} & b_{\nu+1,2} & \hdotsfor{2} & b_{\nu+1,n} \\
\vdots & \hdotsfor{4} \\
b_{n1} & \hdotsfor{3} & b_{nn}
\end{vmatrix}.
\]
\Folio{96}Das Product beider Determinanten — wir wollen es durch Multiplication von Zeilen mit Zeilen entstehen lassen — enthält Elemente von der Form
\[
c_{\varrho\sigma} = a_{\varrho 1}\, b_{\sigma 1} + a_{\varrho 2}\, b_{\sigma 2} \ldots + a_{\varrho n}\, b_{\sigma n}.
\]
Diese sind null, wenn sowohl $\varrho\leqq\mu$ als auch $\sigma\leqq\nu$ ist; die Matrix des Productes enthält somit als einen Theil die schon Eingangs erwähnte Matrix von $\mu\nu$ Elementen, welche verschwinden. Sie ist nämlich dargestellt durch:
\[
\Delta\cdot D =
\begin{vmatrix}
0 & 0 & 0 & \ldots & 0, & c_{1,\mu+1}, & c_{1,\mu+2} & \ldots & c_{1n} \\
0 & 0 & \hdotsfor{2} & 0, & c_{2,\mu+1}, & c_{2,\mu+2} & \ldots & c_{2n} \\
0 & \hdotsfor{4} & c_{3,\mu+1} & \hdotsfor{3} \\
\hdotsfor{9} \\
0 & 0 & 0 & \ldots & 0, & c_{\nu,\mu+1} & \hdotsfor{2} & c_{\nu n} \\
c_{\nu+1,1} & c_{\nu+1,2} & \hdotsfor{2} & c_{\nu+1,\mu}, & c_{\nu+1,\mu+1} & \hdotsfor{2} & c_{\nu+1,n} \\
c_{\nu+2,1} & c_{\nu+2,2} & \hdotsfor{6} & c_{\nu+2,n} \\
c_{\nu+3,1} & \hdotsfor{8} \\
\hdotsfor{9} \\
c_{n1} & c_{n2} & \hdotsfor{2} & c_{n\mu}, & c_{n,\mu+1} & \hdotsfor{2} & c_{nn}
\end{vmatrix}.
\]

\Art{92}{92}{92. Lehrsatz über correspondirende Matrices}Daher zerfällt sie nach dem Satze von Laplace in das Product der beiden Determinanten
\[
B =
\begin{vmatrix}
c_{1,\mu+1}, & c_{1,\mu+2} & \ldots & c_{1n} \\
c_{2,\mu+1}, & c_{2,\mu+2} & \ldots & c_{2n} \\
c_{3,\mu+1} & \hdotsfor{3} \\
\hdotsfor{4} \\
c_{\nu,\mu+1}, & c_{\nu,\mu+2} & \ldots & c_{\nu n}
\end{vmatrix}
\]
und
\[
A =
\begin{vmatrix}
c_{\nu+1,1}, & c_{\nu+1,2} & \ldots & c_{\nu+1,\mu} \\
c_{\nu,+2,1}, & c_{\nu+2,2} & \ldots & c_{\nu+2,\mu} \\
c_{\nu+3,1}, & c_{\nu+3,2} & \ldots & c_{\nu+3,\mu} \\
\hdotsfor{4} \\
c_{n1}, & c_{n2} & \ldots & c_{n\mu}
\end{vmatrix}.
\]
Die Determinante $A$ besitzt $\mu^2$ Elemente
\[
c_{\varrho\sigma} = a_{\varrho 1}\, b_{\nu+\sigma,1} + a_{\varrho 2}\, b_{\nu+\sigma,2} \cdots + a_{\varrho n}\, b_{\nu+\sigma,n}
\begin{cases}
\varrho = 1 \text{ bis } \mu \\
\nu + \sigma = \nu \text{ bis } n.
\end{cases}
\]
Die Determinante $B$ enthält $\nu^2$ Elemente
\[
c_{\varrho\sigma} = a_{\mu+\varrho,1}\, b_{\sigma 1} + a_{\mu+\varrho,2}\, b_{\sigma 2} \ldots + a_{\mu+\varrho,n}\, b_{\sigma n}
\begin{cases}
\mu + \varrho = \mu \text{ bis } n \\
\sigma = 1 \text{ bis } \nu.
\end{cases}
\]
\Folio{97}Wir erhalten somit als Product von $D \cdot \Delta$ den Werth
\weq{2}{\Delta \cdot D = (-1)^{\bar\nu} A \cdot B.}
Der Exponent $\bar\nu$ bestimmt sich dabei nach Nr.~\XR{52} aus der Relation
\[
\bar\nu = \sum_{\varrho=1}^{\varrho=\nu}(\mu+\varrho) + \sum_{1}^{\nu}\varrho = \nu\cdot\mu + \nu(\nu+1),
\]
oder auch aus
\[
\bar\nu = \sum_{1}^{\mu}\varrho + \sum_{\varrho=1}^{\varrho=\mu}(\nu+\varrho) = \mu(\mu+1) + \nu\mu.
\]
Da sowohl $\nu(\nu+1)$ als $\mu(\mu+1)$ eine gerade Zahl, so kann der Exponent $\bar\nu = \mu\cdot\nu$ gesetzt werden. Die Relation (2) wird also:
\weq{3}{\Delta \cdot D = (-1)^{\mu\cdot\nu} A \cdot B}
oder
\weq{4}{\frac{\Delta}{B} = (-1)^{\mu\cdot\nu}\,\frac{A}{D}.}

\Art{93}{93}{93. Lehrsatz über correspondirende Matrices}Nun enthält aber die linke Seite dieser Gleichung weder im Nenner noch im Zähler die willkürlich später zugefügten Elemente $b_{\nu+\sigma,i}$. Setzen wir also diesen Bruch gleich $\lambda$, so ist $\lambda$ unabhängig von diesen Elementen; die Gleichung (4) aber wird:
\weq{5}{\lambda = (-1)^{\mu\cdot\nu}\cdot\frac{A}{D}\,,\ \text{oder}\ (-1)^{\mu\cdot\nu} A = \lambda\cdot D,}
worin nun $A$ und $D$ Functionen der willkürlichen Elemente $b_{\nu+\sigma,i}$ sind, über die wir nun passend verfügen können. Wählen wir nämlich die Elemente $b_{\nu+1,i_1}\ b_{\nu+2,i_2}\cdots b_{\nu+\mu,i_\mu}$ gleich 1, alle übrigen aber gleich null, dann reducirt sich durch Unterdrückung der Zeilen und Colonnen, welche das Element 1 enthalten, die Determinante
\[
D =
\begin{vmatrix}
b_{11} & b_{12} & b_{13} & \ldots & b_{1n} \\
b_{21} & b_{22} & \hdotsfor{2} & b_{2n} \\
b_{31} & \hdotsfor{4} \\
\hdotsfor{5} \\
b_{n1} & b_{n2} & b_{n3} & \ldots & b_{nn}
\end{vmatrix}
\]
auf eine Determinante von $\nu^2$ Elementen der zweiten correspondirenden Matrix, nämlich auf:
\[
D' = B_{\GInd{\nu+1,\,\nu+2,\,\ldots\,\nu+\mu}{i_1\ i_2\ \ldots\ i_\mu}} = (-1)^{\nu_1}
\begin{vmatrix}
b_{1i_{\mu+1}}, & b_{1i_{\mu+2}} & \ldots & b_{1i_{\mu+\nu}} \\
b_{2i_{\mu+1}}, & b_{2i_{\mu+2}} & \ldots & b_{2i_{\mu+\nu}} \\
\hdotsfor{4} \\
b_{\nu i_{\mu+1}}, & b_{\nu i_{\mu+2}} & \ldots & b_{\nu i_{\mu+\nu}}
\end{vmatrix},
\]
wobei:
\[
\FolioM{98}\nu_1 = (\nu+1,\ \nu+2,\ \ldots \nu+\mu) + (i_1\ i_2 \ldots i_\mu) + \sum_{\sigma=1}^{\sigma=\mu}(\nu+\sigma) + \sum_{\sigma=1}^{\sigma=\mu} i_\sigma,
\]
oder, weil die Indices $\nu+1,\ \nu+2,\ \ldots \nu+\mu$ a priori gut geordnet sind, und die Reihenfolge der Indices $i_1 i_2 \ldots i_\mu$ stets als gut geordnet vorausgesetzt werden kann:
\[
\nu_1 = \sum_{\sigma=1}^{\sigma=\mu}(\nu+\sigma) + \sum_{\sigma=1}^{\sigma=\mu} i_\sigma = \mu\cdot\nu + \frac{\mu(\mu+1)}{2} + \sum_{\sigma=1}^{\sigma=\mu} i_\sigma = \mu\nu + k.
\]
wobei
\[
k = \frac{\mu(\mu+1)}{2} + \sum_{1}^{\mu} i_\sigma\ \text{ist.}
\]

\Art{94}{94}{94. Lehrsatz über correspondirende Matrices}Nun ist anderntheils die Determinante $A$ dargestellt durch die Matrix:
\[
\setlength{\arraycolsep}{2pt}
A =
\begin{vmatrix}
a_{11}b_{\nu+1,1}+\cdots a_{1n}b_{\nu+1,n}, & a_{11}b_{\nu+2,1}+\cdots a_{1n}b_{\nu+2,n}, & \ldots, & a_{11}b_{n1}+\cdots a_{1n}b_{nn} \\
a_{21}b_{\nu+1,1}+\cdots a_{2n}b_{\nu+1,n}, & a_{21}b_{\nu+2,1}+\cdots a_{2n}b_{\nu+2,n}, & \ldots, & a_{21}b_{n1}+\cdots a_{2n}b_{nn} \\
a_{31}b_{\nu+1,1}+\cdots a_{3n}b_{\nu+1,n}, & a_{32}b_{\nu+2,1}+\cdots a_{3n}b_{\nu+2,n}, & \ldots, & a_{31}b_{n1}+\cdots a_{3n}b_{nn} \\
\hdotsfor{4} \\
a_{\mu 1}b_{\nu+1,1}\cdots a_{\mu n}b_{\nu+1,n}, & a_{\mu 1}b_{\nu+2,1}\cdots a_{\mu n}b_{\nu+2,n}, & \ldots, & a_{\mu 1}b_{n1}+\cdots a_{\mu n}b_{nn}
\end{vmatrix}.
\]
Setzen wir in ihr alle Elemente $b_{\nu+\sigma,\varrho}$, ausgenommen die oben erwähnten, gleich null, so reducirt sie sich auf
\[
\setlength{\arraycolsep}{3pt}
A' =
\begin{vmatrix}
a_{1i_1}\cdot b_{\nu+1,i_1}, & a_{1i_2}\cdot b_{\nu+2,i_2}, & a_{1i_3}\cdot b_{\nu+3,i_3} & \ldots & a_{1i_\mu}\cdot b_{\nu+\mu,i_\mu} \\
a_{2i_1}\cdot b_{\nu+1,i_1}, & a_{2i_2}\cdot b_{\nu+2,i_2}, & \hdotsfor{2} & a_{2i_\mu}\cdot b_{\nu+\mu,i_\mu} \\
a_{3i_1}\cdot b_{\nu+1,i_1}, & a_{3i_2}\cdot b_{\nu+2,i_2} & \hdotsfor{2} & a_{3i_\mu}\cdot b_{\nu+\mu,i_\mu} \\
\hdotsfor{5} \\
a_{\mu i_1}\cdot b_{\nu+1,i_1}, & a_{\mu i_2}\cdot b_{\nu+2,i_2} & \hdotsfor{2} & a_{\mu i_\mu}\cdot b_{\nu+\mu,i_\mu}
\end{vmatrix},
\]
und weil die darin noch auftretenden Factoren $b$ durchgehends gleich 1 sind, so wird endlich
\[
A' =
\begin{vmatrix}
a_{1i_1}, & a_{1i_2}, & a_{1i_3} & \ldots & a_{1i_\mu} \\
a_{2i_1}, & a_{2i_2} & \hdotsfor{2} & a_{2i_\mu} \\
\hdotsfor{5} \\
a_{\mu i_1}, & a_{\mu i_2} & \hdotsfor{2} & a_{\mu i_\mu}
\end{vmatrix},
\]
d.\,h. $A$ reducirt sich auf eine Determinante der ersten correspondirenden Matrix, und zwar auf diejenige, deren Colonnen Indices führen, welche gerade bei Bildung der Determinante aus der zweiten Matrix nicht
\Folio{99}benutzt werden. Tragen wir also die so berechneten Werthe für $D$ und $A$ in die Gleichung (5) ein, so erhalten wir:
\weq{6}{
\begin{aligned}
&(-1)^{\mu\nu}
\begin{vmatrix}
a_{1i_1} & a_{1i_2} & a_{1i_3} & \ldots & a_{1i_\mu} \\
a_{2i_1} & a_{2i_2} & a_{2i_3} & \ldots & a_{2i_\mu} \\
a_{3i_1} & \hdotsfor{4} \\
\vdots & \hdotsfor{4} \\
a_{\mu i_1} & a_{\mu i_2} & \hdotsfor{2} & a_{\mu i_\mu}
\end{vmatrix}\\
&\quad = (-1)^{\mu\nu + k}\cdot\lambda
\begin{vmatrix}
b_{1 i_{\mu+1}} & b_{1 i_{\mu+2}} & b_{1 i_{\mu+3}} & \ldots & b_{1 i_{\mu+\nu}} \\
b_{2 i_{\mu+1}} & b_{2 i_{\mu+2}} & \hdotsfor{2} & b_{2 i_{\mu+\nu}} \\
b_{3 i_{\mu+1}} & \hdotsfor{4} \\
\vdots & \hdotsfor{4} \\
b_{\nu i_{\mu+1}} & b_{\nu i_{\mu+2}} & \hdotsfor{2} & b_{\nu i_{\mu+\nu}}
\end{vmatrix},
\end{aligned}}
oder nach Division mit dem Factor $(-1)^{\mu\nu}$:
\weq{7}{(a_{1i_1}\ a_{2i_2} \cdots a_{\mu i_\mu}) = (-1)^k\cdot\lambda\cdot(b_{1i_{\mu+1}}\ b_{2i_{\mu+2}} \cdots b_{\nu i_{\mu+\nu}}),}
wobei
\[
k = \frac{\mu(\mu+1)}{2} + \sum_{1}^{\mu} i_\sigma,
\]
das ist gleich der Summe aller Doppelindices des Diagonalgliedes in $(a_{1i_1}\ a_{2i_2}\ \ldots a_{\mu i_\mu})$. Dadurch ist der aufgestellte Satz bewiesen; der \Example{58}Proportionalitätsfactor $\lambda$ ist natürlich unbestimmt.

\Art{95}{95}{95. Beispiel}\textit{Beispiel.} Seien gegeben die beiden Matrices, für welche $\mu = \nu = 2$ ist,
\[
\begin{vmatrix}
x_1 & x_2 & x_3 & x_4 \\
y_1 & y_2 & y_3 & y_4
\end{vmatrix}
\ \text{und}\
\begin{vmatrix}
u_1 & u_2 & u_3 & u_4 \\
v_1 & v_2 & v_3 & v_4
\end{vmatrix}.
\]
Zwischen den Elementen derselben sollen die vier Relationen
\[
u_x = 0\,,\quad u_y = 0\,,\quad v_x = 0\,,\quad v_y = 0
\]
bestehen, wobei
\[
u_x = u_1 x_1 + u_2 x_2 + u_3 x_3 + u_4 x_4
\]
zu setzen ist, und
\[
u_y,\ v_x\ \text{und}\ v_y,
\]
Symbole analoger Ausdrücke sind.

Dann ist nach dem vorigen Satze:
\[
\begin{vmatrix}
x_1 & x_2 \\
y_1 & y_2
\end{vmatrix}
= +\lambda
\begin{vmatrix}
u_3 & u_4 \\
v_3 & v_4
\end{vmatrix},\quad
\begin{vmatrix}
x_1 & x_3 \\
y_1 & y_3
\end{vmatrix}
= -\lambda
\begin{vmatrix}
u_2 & u_4 \\
v_2 & v_4
\end{vmatrix},\ \text{u.\,s.\,w.,}
\]
\Folio{100}oder wenn wir der Kürze halber setzen
\[
p_{ik} = (x_i y_k - y_i x_k),
\]
und
\[
q_{ik} = (u_i v_k - v_i u_k),
\]
so bestehen die sechs Relationen:
\[
\begin{array}{llll}
1) & p_{12} = \lambda q_{34}, & p_{13} = \lambda q_{42}, & p_{14} = \lambda q_{23}, \\
2) & p_{23} = \lambda q_{14}, & p_{42} = \lambda q_{13}, & p_{34} = \lambda q_{12}.
\end{array}
\]
Man kann die Grössen $p_{ik}$, resp. $q_{ik}$ als Coordinaten der geraden Linie auffassen, welche als Schnitt der beiden Ebenen
\[
u_x = 0\,,\quad v_x = 0
\]
auftritt, und erkennt somit den Satz: Die \Example{63}Strahlencoordinaten $p_{ik}$ sind proportional den \Example{4}Axencoordinaten $q_{ik}$.

\NextFolio{101}\GTheil{Zweiter Theil.}{Anwendungen der Determinantentheorie.}

\SecMark{Systeme linearer Gleichungen und deren Auflösung}\GSec{8}{Systeme linearer Gleichungen und deren Auflösung.}

\Art{96}{96}{96. Auflösung eines Systemes von n linearen homogenen Gleichungen mit n Unbekannten}\textit{Auflösung eines Systemes von $n$ \Example{40}linearen homogenen Gleichungen
mit $n$ Unbekannten.} Die Aufgabe, ein lineares System von Gleichungen
mit mehreren Unbekannten aufzulösen, war es zunächst, welche Leibnitz
und Cramer auf die Determinantenrechnung führten. Betrachtet man
nämlich das folgende System linearer homogener Gleichungen
\weq{I}{\left\{\begin{array}{l}
a_{11}x_1+a_{12}x_3+a_{13}x_3\cdots+a_{1n}x_n=0\\
a_{21}x_1+a_{22}x_2+a_{23}x_3\cdots+a_{2n}x_n=0\\
a_{31}x_1+a_{32}x_2+a_{33}x_3\cdots+a_{3n}x_n=0\\
\hdotsfor{1}\\
a_{n1}x_1+a_{n2}x_2+a_{n3}x_3\cdots+a_{nn}x_n=0,
\end{array}\right.}
so erkennt man, dass in demselben gerade $n^2$ willkürliche Grössen $a_{ik}$
auftreten, die wir zur Matrix einer Determinante zusammensetzen können.
Wir wollen sie die Determinante $\Delta$ des simultanen Systemes (I)
nennen. Fragen wir uns nun nach denjenigen Werthen der Unbekannten
$x_1x_2\cdots x_n$, welche dieses System befriedigen, so sehen wir zunächst
unmittelbar, dass durch das System von Lösungen
\[
x_1=x_2=x_3= \text{u.\,s.\,w.} =x_n=0,
\]
das System der Gleichungen (I) in der That erfüllt wird. Wir nennen \Example{41}diese
Lösung eine identische, und sehen von ihr, da sie kein weiteres Interesse
erweckt, in den folgenden Betrachtungen ab.

\Art{97}{97}{97. Aufsuchung anderweitiger Lösungen}\textit{Aufsuchung anderweitiger Lösungen.} Indem wir uns nun die
Aufgabe stellen, andere Lösungen des Systemes (I) zu finden, können wir
auf irgend einem elementaren Wege der gewöhnlichen Eliminationsmethoden
vorgehen. Am besten nach der Methode von Bézout, indem wir die
Gleichungen des Systemes (I) mit solchen Factoren $\lambda_1\lambda_2\cdots\lambda_n$
\Folio{102}multipliciren, dass nach Addition der so erhaltenen Producte die
Coefficienten aller Unbekannten, mit Ausnahme desjenigen von $x_\mu$,
verschwinden. Solche Factoren sind gerade die Unterdeterminanten
\[
A_{1\mu},\quad A_{2\mu},\quad A_{3\mu}\cdots A_{n\mu}
\]
der Elemente der $\mu^{\mathrm{ten}}$ Colonne in der Determinante
\[
\Delta=
\begin{vmatrix}
a_{11} & a_{12} & \ldots & a_{1\mu} & \ldots & a_{1n}\\
a_{21} & a_{22} & \ldots & a_{2\mu} & \ldots & a_{2n}\\
a_{31} & \hdotsfor{4} & a_{3n}\\
\hdotsfor{6}\\
a_{n1} & a_{n2} & \ldots & a_{n\mu} & \ldots & a_{nn}
\end{vmatrix}.
\]
Multipliciren wir also die Gleichungen des Systemes (I) der Reihe nach
mit den erwähnten Unterdeterminanten und addiren, so erhalten wir:
\[
\begin{aligned}
&x_1(a_{11}A_{1\mu}+a_{21}A_{2\mu}\cdots a_{n1}A_{n\mu})+x_2(a_{12}A_{1\mu}+a_{22}A_{2\mu}+\cdots a_{n2}A_{n\mu})\\
&\qquad+\cdots+x_\mu(a_{1\mu}A_{1\mu}+a_{2\mu}A_{2\mu}+\cdots a_{n\mu}A_{n\mu})+\cdots\\
&\qquad+x_n(a_{1n}A_{1\mu}+a_{2n}A_{2\mu}+\cdots a_{nn}A_{n\mu})=0.
\end{aligned}
\]
Gemäss den Relationen $(C)$ in Nr.~\XR{32} reducirt sich diese Gleichung auf
\weq{II}{x_\mu\cdot\Delta = x_\mu(a_{1\mu}A_{1\mu}+a_{2\mu}A_{2\mu}+\cdots a_{n\mu}A_{n\mu})=0.}
Ist hier die Determinante $\Delta$ von Null verschieden, so wird diese
Gleichung nur befriedigt für $x_\mu=0$, d.\,h. die Gleichungen des
Systemes (I) haben, wenn $\Delta \gtrless 0$, keine andere Lösung als
die identische. Verschwindet dagegen die Determinante $\Delta$, so kann
dem Systeme (I) ein System von Werthen der Unbekannten genügen, und
die Aufgabe ist, unter dieser Bedingung dasselbe zu ermitteln.

\Art{98}{98}{98. Resultante des Systemes}\textit{\Example{61}Resultante des Systemes} (I). Man nennt die Determinante
$\Delta$ die Resultante des Systemes der linearen Gleichungen und aus
dem eben Erwähnten folgt eine erste Eigenschaft derselben, dass sie
nämlich verschwinden muss, sobald die Gleichungen (I) eine
gemeinschaftliche Lösung haben. Umgekehrt werden wir sogleich auch
eine zweite Eigenschaft derselben erkennen, dass, wenn sie verschwindet,
ein gemeinschaftliches Lösungssystem wirklich vorhanden ist.

\textit{Anmerkung.} Doch ist die Resultante durch diese beiden
Eigenschaften nicht eindeutig definirt. Denn einerseits erkennt man aus
Gleichung (II), dass wenn $x_\mu \gtrless 0$, d.\,h. wenn eine Lösung
vorhanden, nicht nur $\Delta$, sondern auch $\Delta\cdot\varphi$
verschwindet, wo $\varphi$ eine beliebige \Example{31}ganze Function der
Coefficienten $a_{ik}$, so dass man also nicht be\Folio{103}haupten kann: Jene ganze Function der Coefficienten, die beim
Vorhandensein einer gemeinschaftlichen Lösung des Systemes (I)
verschwindet, ist die Resultante des Systemes. Andrerseits kann man
zwar nicht behaupten, dass mit $\Delta\cdot\varphi=0$ ein
Lösungssystem existirt, so lange $\varphi$ eine Function der
Coefficienten $a_{ik}$, die von $\Delta$ selbst verschieden ist. Wenn
aber
\[
\varphi=c, \quad \text{oder} \quad \varphi=c\cdot\Delta^{\varrho},
\]
d.\,h. also eine von Null verschiedene Constante oder eine Potenz von
$\Delta$ multiplicirt mit einer solchen Constanten, dann haben die
Gleichungen (I) auch eine gemeinschaftliche Lösung, wenn
\[
c\cdot\Delta^{\varrho}=0.
\]
Mit andern Worten: Beide Eigenschaften selbst zusammengenommen
definiren nicht bloss $\Delta$, sondern $c\cdot\Delta$, resp.
$c\cdot\Delta^{\varrho}$. Es ist aber $c\cdot\Delta^{\varrho}$
Resultante jedes Gleichungssystemes, das aus (I) hervorgeht, wenn wir
die Coefficienten dieses Systemes irgendwie linear transformiren. Eine
also definirte Resultante ist daher keine bestimmte lineare Function
der Coefficienten speciell dieser Gleichungen.

\Art{99}{99}{99. Die gemeinschaftlichen Lösungen des Systemes (I), wenn die Resultante verschwindet}\textit{Die gemeinschaftlichen Lösungen des Systemes} (I), \textit{wenn die Resultante verschwindet.} Wir nehmen nun im Folgenden an, dass
\[
\Delta=
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1n}\\
a_{21} & a_{22} & \hdotsfor{2} & a_{2n}\\
a_{31} & \hdotsfor{4}\\
\hdotsfor{5}\\
a_{n1} & \hdotsfor{3} & a_{nn}
\end{vmatrix}=0,
\]
und überdies der Allgemeinheit halber, dass sämmtliche Minoren dieser
Determinante von der ersten bis zur $(\mu-1)^{\mathrm{ten}}$ Ordnung
ebenfalls verschwinden. Dagegen soll von den Minoren der
$\mu^{\mathrm{ten}}$ Ordnung wenigstens einer von Null verschieden sein.

Dieser nicht verschwindende Minor $\mu^{\mathrm{ter}}$ Ordnung sei etwa
\[
D^{(\mu+1)}=
\begin{vmatrix}
a_{\mu+1,\mu+1} & a_{\mu+1,\mu+2} & \ldots & a_{\mu+1,n}\\
a_{\mu+2,\mu+1} & a_{\mu+2,\mu+2} & \ldots & a_{\mu+2,n}\\
\hdotsfor{4}\\
a_{n,\mu+1}, & a_{n,\mu+2} & \ldots & a_{nn}
\end{vmatrix}.
\]
Wir betrachten dann zunächst das System der $(n-\mu+1)$ letzten
Gleichungen des Systemes (I) in Nr.~\XR{96}
\weq{III}{\FolioM{104}\left\{\begin{array}{l}
a_{\mu1}x_1+a_{\mu2}x_2+\cdots a_{\mu,\mu}x_\mu+a_{\mu,\mu+1}x_{\mu+1}\cdots\cdots+a_{\mu n}x_n=0\\
a_{\mu+1,1}x_1+a_{\mu+1,2}x_2+\cdots a_{\mu+1,\mu}x_\mu+a_{\mu+1,\mu+1}x_{\mu+1}\cdots+a_{\mu+1,n}x_n=0\\
a_{\mu+2,1}x_1+a_{\mu+2,2}x_2+\cdots a_{\mu+2,\mu}x_\mu+a_{\mu+2,\mu+1}x_{\mu+1}\cdots+a_{\mu+2,n}x_n=0\\
\hdotsfor{1}\\
a_{n1}x_1+a_{n2}x_2+\cdots a_{n\mu}x_\mu+a_{n\mu+1}x_{\mu+1}\cdots+a_{nn}x_n=0
\end{array}\right.}
Die Matrix der Coefficienten dieses Systemes ist dargestellt durch
\weq{$A$}{
\begin{vmatrix}
a_{\mu1} & a_{\mu2} & a_{\mu3} & \ldots & a_{\mu\mu} & a_{\mu\mu+1} & \ldots & a_{\mu n}\\
a_{\mu+1,1} & a_{\mu+1,2} & \hdotsfor{2} & a_{\mu+1,\mu} & a_{\mu+1,\mu+1} & \ldots & a_{\mu+1,n}\\
a_{\mu+2,1} & \hdotsfor{3} & a_{\mu+2,\mu} & a_{\mu+2,\mu+1} & \ldots & a_{\mu+2,n}\\
\hdotsfor{8}\\
a_{n1} & a_{n2} & a_{n3} & \ldots & a_{n\mu} & a_{n,\mu+1} & \ldots & a_{nn}
\end{vmatrix}
}
und die sämmtlichen Determinanten dieser Matrix sind nach Voraussetzung
identisch null, unter ihnen insbesondere die Determinante
\[
D^{(\mu)}=
\begin{vmatrix}
a_{\mu\mu} & a_{\mu,\mu+1} & \ldots & a_{\mu n}\\
a_{\mu+1,\mu} & a_{\mu+1,\mu+1} & \ldots & a_{\mu+1,n}\\
a_{\mu+2,\mu} & a_{\mu+2,\mu+1} & \ldots & a_{\mu+2,n}\\
\hdotsfor{4}\\
a_{n\mu} & a_{n,\mu+1} & \ldots & a_{nn}
\end{vmatrix}=0.
\]
Von ihren Unterdeterminanten ist wie oben vorausgesetzt, die zum
Elemente $a_{\mu\mu}$ gehörige
\[
A_{\mu\mu}=D^{(\mu+1)}
\]
von null verschieden, während alle übrigen, also auch die den Elementen
der ersten Colonne entsprechenden
\[
A_{\mu+1,\mu},\quad A_{\mu+2,\mu},\quad A_{\mu+3,\mu}\cdots A_{n\mu}
\]
beliebige Werthe, null nicht ausgeschlossen, besitzen können.

\Art{100}{100}{100. Erste Folgerung aus diesen Voraussetzungen: mindestens eine Gleichung ist eine Folge der übrigen}\textit{Erste Folgerung aus diesen Voraussetzungen: mindestens
eine Gleichung ist eine Folge der übrigen.} Multipliciren wir nun das
System der Gleichungen (III) der Reihe nach durch die
Unterdeterminanten der ersten Colonne von $D^{(\mu)}$
\[
A_{\mu\mu},\quad A_{\mu+1,\mu},\quad A_{\mu+2,\mu}\cdots A_{n\mu},
\]
und addiren dieselben, so erhalten wir die Gleichung
\weq{IV}{
\begin{aligned}
&(a_{\mu\mu}A_{\mu\mu}+a_{\mu+1,\mu}A_{\mu+1,\mu}\cdots+a_{n\mu}A_{n\mu})x_1\\
&\qquad+(a_{\mu,\mu+1}A_{\mu\mu}\cdots+a_{n,\mu+1}A_{n\mu})x_2+\cdots\\
&\qquad+(a_{\mu n}A_{\mu\mu}+a_{\mu+1,n}A_{\mu+1,\mu}\cdots+a_{nn}A_{n\mu})x_n=0.
\end{aligned}
}
\Folio{105}Hierin ist der Coefficient von $x_1$ gemäss der Voraussetzung null, alle
übrigen Coefficienten verschwinden identisch, gemäss den Relationen
($C$) Nr.~\XR{32}. Gleichung (IV) ist also eine Identität; wir können sie
auch, wenn wir die Gleichungen des Systemes (III) einen Augenblick mit
\[
f_\mu, \quad f_{\mu+1} \cdots f_n
\]
bezeichnen, in der Form schreiben
\weq{V}{A_{\mu\mu} f_\mu + A_{\mu+1,\mu} + \cdots A_{n\mu} f_n = 0.}
Aus dieser Identität schliesst man aber, dass eine der Gleichungen
$f_{\mu+i}$ eine Folge aller übrigen sein muss, und zwar etwa gerade die
erste des Systemes (II)
\[
f_\mu = a_{\mu 1} x_1 + a_{\mu 2} x_2 \cdots + a_{\mu n} x_n = 0,
\]
da sie mit einem Factor multiplicirt auftritt, von dem wir vorausgesetzt haben, dass er von Null verschieden sei.

\Art{101}{101}{101. Zweite Folgerung: μ Gleichungen sind eine Folge der n - μ übrigen}\textit{Zweite Folgerung: $\mu$ Gleichungen sind eine Folge der
$n - \mu$ übrigen.} Ersetzen wir in dem Systeme (III) die Gleichung
$f_\mu$ durch irgend eine der vorhergehenden Gleichungen $f_i$, dann ist
die Matrix dieses Systemes dargestellt durch
\weq{$B$}{
\begin{vmatrix}
a_{i1} & a_{i2} & a_{i3} & \ldots & a_{i\mu} & a_{i,\mu+1} & \ldots & a_{in} \\
a_{\mu+1,1} & a_{\mu+1,2} & \hdotsfor{2} & a_{\mu+1,\mu} & a_{\mu+1,\mu+1} & \ldots & a_{\mu+1,n} \\
a_{\mu+2,1} & \hdotsfor{3} & a_{\mu+2,\mu} & \hdotsfor{2} & a_{\mu+2,n} \\
\hdotsfor{8} \\
a_{n1} & \hdotsfor{3} & a_{n\mu} & a_{n,\mu+1} & \ldots & a_{nn}
\end{vmatrix}.
}
Ihre Determinanten sind noch immer nach Voraussetzung null, während die
Unterdeterminanten derselben nicht durchwegs verschwinden; insbesondere
ist noch immer der Minor
\[
A_{\mu\mu}
\]
von Null verschieden, und daher schliessen wir ganz auf dieselbe Weise
wie vorhin, dass auch $f_i$ eine Folge der letzten $n - \mu$ Gleichungen
sein muss.

Wir sind daher berechtigt, ganz allgemein den Satz aufzustellen:
\begin{quote}
\glqq Sind in einem Systeme homogener linearer Gleichungen sowohl die Determinante des Systemes selbst, als auch alle Unterdeterminanten bis zur $(\mu - 1)^{\mathrm{ten}}$ Ordnung inclus.\ gleich Null, aber nicht alle der nächsthöheren Ordnung, so sind $\mu$ Gleichungen die Folge der übrigen richtig gewählten $n - \mu$ Gleichungen.\grqq{}
\end{quote}

Aus diesen $n - \mu$ Gleichungen lassen sich aber die Werthe von
\Folio{106}$n - \mu$ Variabeln $x_i$ in Function der übrigen $\mu$ Variabeln
berechnen, wie wir sogleich sehen werden.

\Art{102}{102}{102. Auflösung eines Gleichungssystemes, in welchem die Zahl μ der Gleichungen kleiner ist als die Zahl n der Unbekannten. Erster Fall}\textit{Auflösung eines Gleichungssystemes, in welchem die Zahl
$\mu$ der Gleichungen kleiner ist als die Zahl $n$ der Unbekannten. Erster
Fall.} Wenn wir uns nun damit befassen, Werthsysteme $x_\mu$ aufzufinden,
welche diese $n - \mu$ Gleichungen mit $\mu$ Unbekannten befriedigen, so
dürfen wir zunächst die Annahme machen, dass nicht sämmtliche
Determinanten der Matrix dieses Systemes von $n - \mu$ Gleichungen
verschwinden. Denn würde dies eintreten, dann wäre nach dem eben
Erwähnten mindestens \gesperrt{eine} derselben eine Folge der übrigen, und die
Zahl der selbstständigen Gleichungen würde sich eben nur noch weiter
reduciren.

\textit{Wir beginnen mit dem ersten Falle $\mu = n - 1$.} Das System der
$n - 1$ Gleichungen mit $n$ Unbekannten können wir dann in der Form
aufstellen:
\weq{VI}{
\left\{\begin{array}{l}
a_{21} x_1 + a_{22} x_2 + a_{23} x_3 + \cdots a_{2n} x_n = 0 \\
a_{31} x_1 + a_{32} x_2 + a_{33} x_3 + \cdots a_{3n} x_n = 0 \\
a_{41} x_1 \GDots a_{4n} x_n = 0 \\
\hdotsfor{1} \\
a_{n1} x_1 + a_{n2} x_2 + a_{n3} x_3 + \cdots a_{nn} x_n = 0.
\end{array}\right.
}
Vergleichen wir alsdann dieses System von Gleichungen mit dem in Nr.~\XR{34}
aufgestellten System von Identitäten
\weq{$D$}{
\left\{\begin{array}{l}
a_{21} p_1 + a_{22} p_2 + a_{23} p_3 \cdots a_{2n} p_n = 0 \\
a_{31} p_1 + a_{32} p_2 \GDots a_{3n} p_n = 0 \\
a_{41} p_1 \GDots = 0 \\
\hdotsfor{1} \\
a_{n1} p_1 + a_{n2} p_2 + a_{n3} p_3 \cdots a_{nn} p_n = 0,
\end{array}\right.
}
wo die Grössen $p_1 p_2 \ldots p_n$ nichts anderes sind als die mit
wechselndem Vorzeichen genommenen Determinanten der Matrix:
\weq{$A$}{
\begin{vmatrix}
a_{21} & a_{22} & a_{23} & \ldots & a_{2n} \\
a_{31} & a_{32} & a_{33} & \ldots & a_{3n} \\
a_{41} & a_{42} & \hdotsfor{2} & a_{4n} \\
\hdotsfor{5} \\
a_{n1} & a_{n2} & a_{n3} & \ldots & a_{nn}
\end{vmatrix},
}
so erkennt man, dass das Gleichungssystem (VI) befriedigt wird durch
\[
x_i = \frac{1}{\varrho} \cdot p_i,
\]
\Folio{107}wo $\tfrac{1}{\varrho}$ ein beliebiger Factor und
\[ p_i = (-1)^{i-1}(a_{21}a_{32}\ldots a_{i,i-1}a_{i+1,i+1}\ldots a_{nn}) \text{ ist.} \]

\Art{103}{103}{103. Eindeutigkeit der erhaltenen Lösung}\textit{Eindeutigkeit der erhaltenen Lösung.} Dass diese Lösung die einzige ist, welche das System (VI) zulässt, kann man durch directe Berechnung derselben erweisen. Bezeichnet man nämlich die ersten Unterdeterminanten der Determinante
\[
p_n = (-1)^{n-1}
\begin{vmatrix}
a_{21} & a_{22} & a_{23} & \ldots & a_{2,n-1} \\
a_{31} & a_{32} & a_{33} & \ldots & a_{3,n-1} \\
a_{41} & \hdotsfor{4} \\
\hdotsfor{5} \\
a_{n1} & a_{n2} & \hdotsfor{2} & a_{n,n-1}
\end{vmatrix}
\]
mit $A_{ik}$, wo $i>1$, und $k<n$, dann können wir zunächst die Gleichungen (VI) mit den Minoren ihrer ersten Colonne der Reihe nach multipliciren und addiren; dies liefert, da die Coefficienten der Unbekannten $x_2$ bis $x_{n-1}$ verschwinden, und da einestheils
\[ (a_{21}A_{21}+a_{31}A_{31}\cdots a_{n1}A_{n1}) = (-1)^{n-1}p_n, \]
und anderntheils
\[ (a_{2\,n}A_{21}+a_{3\,n}A_{31}\cdots+a_{n\,n}A_{n1}) = (-1)^{n-2}p_1, \]
die Gleichung
\GTag{1)}{p_n x_1 - p_1 x_n = 0.}
Ganz ebenso liefern die Multiplicationen mit den Minoren der zweiten, dritten $\ldots(n-1)^{\mathrm{ten}}$ Colonne von $p_n$ und die darauffolgende Addition der Reihe nach die Gleichungen
\begin{gather*}
p_n x_2 - p_2 x_n = 0, \tag*{2)}\\
p_n x_3 - p_3 x_n = 0, \tag*{3)}\\
.\quad .\quad .\quad .\quad .\quad .\quad .\\
p_n x_{n-1} - p_{n-1} x_n = 0. \tag{$n$}
\end{gather*}
Aus diesen ($n$) Gleichungen folgt zunächst, dass $x_n$ proportional $p_n$ ist, so dass man hat:
\[ \varrho x_n = p_n. \]
Setzt man diesen Werth in die erhaltenen Gleichungen ein, so folgt der Reihe nach (wobei die geeigneten Vorzeichen bereits im Symbol $p_i$ mit inbegriffen)
\[ \varrho x_1 = p_1, \quad \varrho x_2 = p_2, \quad \varrho x_3 = p_3 \cdots \text{u.\,s.\,w.,} \]
also gerade die schon oben angeführten Werthe der Unbekannten. Aus
\Folio{108}diesem direct durch Berechnung erhaltenen Resultate folgt aber, dass die gewonnene Lösung die einzig mögliche ist. — Man kann daher den Satz aufstellen:
\begin{quote}
\glqq Ein System von $(n-1)$ homogenen linearen Gleichungen mit $n$ Unbekannten hat, wenn die Determinanten der Matrix des Systemes nicht durchwegs verschwinden, als einziges System von Lösungen die durch die continuirliche Proportion
\[ x_1:x_2:x_3\cdots:x_n = A_{11}:A_{12}:A_{13}\cdots:A_{1n} \]
gegebenen Werthe von $x$, wenn $A_{1i}$ die mit wechselndem Vorzeichen genommenen Determinanten der Matrix des Systemes sind.\grqq{}
\end{quote}

\Art{104}{104}{104. Anwendungen. Beispiel}\textit{Anwendungen. Beispiel} 1. Seien gegeben die beiden Gleichungen:
\begin{gather*}
u_1x_1+u_2x_2+u_3x_3=0, \tag*{1)}\\
v_1x_1+v_2x_2+v_3x_3=0, \tag*{2)}
\end{gather*}
dann ist nach dem erhaltenen Satze das System von Lösungen gegeben durch:
\[
\begin{aligned}
x_1:x_2:x_3 &= (u_2v_3-v_2u_3):-(u_1v_3-v_1u_3):(u_1v_2-u_2v_1)\\
&= (u_2v_3):(u_3v_1):(u_1v_2),
\end{aligned}
\]
was man unmittelbar durch die gewöhnlichen Methoden der \Example{25}Elimination verificiren kann. Deutet man die Gleichungen 1) und 2) geometrisch, so stellen sie zwei Gerade vor, und die Aufgabe ist, ihren Schnittpunkt suchen. Man erhält die Lösung: die Coordinaten des Schnittpunktes sind proportional den Determinanten der Liniencoordinaten beider Geraden, oder (vergleiche auch den Satz über correspondirende Matrices und Beispiel Nr.~\XR{95}) die Determinanten der Matrix
\[
\begin{vmatrix} u_1 & u_2 & u_3 \\ v_1 & v_2 & v_3 \end{vmatrix}
\]
sind proportional den correspondirenden Determinanten der Matrix
\[ \begin{vmatrix} x_1, & x_2, & x_3 \end{vmatrix}. \]

\textit{Beispiel} 2. Seien ferner gegeben die drei Gleichungen
\begin{gather*}
u_1x_1+u_2x_2+u_3x_3+u_4x_4=0, \tag*{1)}\\
v_1x_1+v_2x_2+v_3x_3+v_4x_4=0, \tag*{2)}\\
w_1x_1+w_2x_2+w_3x_3+w_4x_4=0. \tag*{3)}
\end{gather*}
Das gemeinschaftliche System der Lösungen ist dargestellt durch die Determinanten der Matrix
\[
\FolioM{109}\begin{vmatrix}
u_1 & u_2 & u_3 & u_4 \\
v_1 & v_2 & v_3 & v_4 \\
w_1 & w_2 & w_3 & w_4
\end{vmatrix},
\]
die wir bezeichnen mit
\begin{gather*}
A_{11}=(u_2v_3w_4), \quad A_{12}=-(u_1v_3w_4), \quad A_{13}=(u_1v_2w_4),\\
A_{14}=-(u_1v_2w_3);
\end{gather*}
daher sind die Coordinaten des Schnittpunktes der drei Ebenen 1), 2), 3) dargestellt durch
\[ x_1:x_2:x_3:x_4:=A_{11}:A_{12}:A_{13}:A_{14}, \]
wodurch abermals der Satz über correspondirende Matrices verificirt ist.

\Art{105}{105}{105. Zweiter Fall. Die Zahl μ der Gleichungen ist um mehr als 1 kleiner als die Zahl n der Unbekannten}\textit{Zweiter Fall. Die Zahl $\mu$ der Gleichungen ist um mehr als 1 kleiner als die Zahl $n$ der Unbekannten.} Gehen wir nun zum allgemeinen Falle über, in welchem
\[ n > \mu + 1, \]
so treten uns sofort zwei Fragen entgegen; nämlich: 1) Wie findet man Lösungen überhaupt? 2) Welches ist die allgemeinste Lösung eines solchen Systemes von homogenen Gleichungen? Wir beantworten zunächst die erste Frage, und nehmen dabei an, dass das System von Gleichungen die Form habe
\begin{gather*}
\left\{\begin{array}{l}
a_{11}x_1+a_{12}x_2+a_{13}x_3+\cdots a_{1n}x_n=0 \\
a_{21}x_2+a_{22}x_2+a_{23}x_3+\cdots a_{2n}x_n=0 \\
a_{31}x_1+a_{32}x_2 \GDots a_{3n}x_n=0 \\
\hdotsfor{1} \\
a_{\mu1}x_1+a_{\mu2}x_2+a_{\mu3}+x_3+\cdots a_{\mu n}x_n=0,
\end{array}\right. \tag{I}\\
\mu+1<n, \ \text{oder}\\
n-\mu=\nu>1.
\end{gather*}
Man kann nun eine Reihe von Lösungen dadurch finden, dass man eine Anzahl der Variabeln von vornherein gleich null setzt, etwa so viele, dass in den $\mu$ Gleichungen noch $\mu+1$ Unbekannte auftreten. Löst man dieselben hierauf nach der in Nr.~\XR{102} und \XR{103} gegebenen Methode auf, so erhält man in Verbindung mit den Variabeln, deren Werthe null sind, ein erstes Werthsystem, das die Gleichungen (I) befriedigt. Setzt man nun andere $n-(\mu+1)$ Unbekannte gleich null, so erhält man auf dieselbe Weise ein zweites System von Werthen, das vom ersten im Allgemeinen verschieden ist. Wir
\Folio{110}können uns so eine ganze Reihe von Werthsystemen verschaffen, und nehmen an, wir hätten $\nu$ von einander unabhängige Lösungen bereits gefunden, welche der Reihe nach durch die $\nu$ Zeilen der folgenden Matrix
\weq{1}{
\begin{vmatrix}
b_{11} & b_{12} & b_{13} & b_{14} & \ldots & b_{1n} \\
b_{21} & b_{22} & b_{23} & b_{24} & \ldots & b_{2n} \\
b_{31} & \hdotsfor{4} & b_{3n} \\
\hdotsfor{6} \\
b_{\nu1} & b_{\nu2} & b_{\nu3} & \hdotsfor{2} & b_{\nu n}
\end{vmatrix}
}
dargestellt sein sollen. Tragen wir der Reihe nach diese $\nu$ Werthsysteme in (I) ein, so erhalten wir $\mu\cdot\nu$ Identitäten von der Form
\weq{II}{
c_{ik}=a_{i1}b_{k1}+a_{i2}b_{k2}+a_{i3}b_{k3}\cdots+a_{in}b_{kn}=0,
}
wo $i$ die Werthe von 1 bis $\mu$, und $k$ die Werthe von 1 bis $\nu$ annehmen kann. Vermöge dieser Gleichungen (II) sind die Elemente der Matrix (2) mit denen der Matrix des Systemes (I)
\weq{2}{
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & a_{14} & \ldots & a_{1n} \\
a_{21} & a_{22} & a_{23} & a_{24} & \ldots & a_{2n} \\
a_{31} & \hdotsfor{4} & a_{3n} \\
\hdotsfor{6} \\
a_{\mu1} & a_{\mu2} & a_{\mu3} & a_{\mu4} & \ldots & a_{\mu n}
\end{vmatrix}
}
in eine Beziehung gesetzt, welche die beiden Matrices (1) und (2) als correspondirende erscheinen lässt. (Vergleiche Nr.~\XR{94}.)

\Art{106}{106}{106. Zweiter Beweis des Satzes über correspondirende Matrices}\textit{Zweiter Beweis des Satzes über correspondirende Matrices.} Wenn wir nun im Gleichungssystem (I) Nr.~\XR{105} setzen:
\[ x_\mu = lx_\mu, \quad x_{\mu+1}=lx_{\mu+1}, \quad x_{\mu+2}=lx_{\mu+2}\cdots x_n=lx_n, \]
wo $l$ den Werth 1 besitzt, dann erhalten wir
\[
\begin{array}{@{}l@{}l@{}}
a_{11}x_1+a_{12}x_2+\cdots a_{1,\mu-1}x_{\mu-1} & {}+l(a_{1\mu}x_\mu+a_{1,\mu+1}x_{\mu+1}+\cdots a_{1n}x_n)=0 \\
a_{21}x_1+a_{22}x_2+\cdots a_{2,\mu-1}x_{\mu-1} & {}+l(a_{2\mu}x_\mu+\GDots a_{2n}x_n)=0 \\
a_{31}x_1+a_{32}x_2+\GDots & {}+l(a_{3\mu}x_\mu+\GDots a_{3n}x_n)=0 \\
\hdotsfor{2} \\
a_{\mu1}x_1+a_{\mu2}x_2+\GDots & {}+l(a_{\mu\mu}x_\mu+\GDots a_{\mu n}x_n)=0.
\end{array}
\]
Diese Gleichungen, $\mu$ an der Zahl, sind homogen in den $\mu$ Variabeln
\[ x_1x_2x_3\cdots x_{\mu-1},\ l; \]
\Folio{111}sollen sie also ein gemeinschaftliches System von Lösungen besitzen, so muss ihre Resultante verschwinden, d.\,h. es muss sein:
\weq{III}{
\begin{vmatrix}
a_{11} & a_{12} & \ldots & a_{1,\mu-1}, & a_{1\mu}x_\mu + a_{1,\mu+1}x_{\mu+1}+\cdots a_{1n}x_n \\
a_{21} & a_{22} & \ldots & a_{2,\mu-1}, & a_{2\mu}x_\mu + a_{2,\mu+1}x_{\mu+1}+\cdots a_{2n}a_n \\
a_{31} & a_{32} & \ldots & a_{3,\mu-1}, & \hdotsfor{1} \\
\hdotsfor{5} \\
a_{\mu 1} & a_{\mu 2} & \ldots & a_{\mu,\mu-1}, & a_{\mu\mu}x_\mu + a_{\mu,\mu+1}x_{\mu+1}+\cdots a_{\mu n}x_n
\end{vmatrix}=0.
}
Da in dieser Resultante die letzte Colonne eine Summe von $n-\mu+1$ Gliedern ist, so können wir dieselbe nach dem Additionsgesetze (vergl. Nr.~\XR{35} und \XR{36}) für Determinanten in die Summe zerlegen:
\[
\sum_{k=0}^{k=n-\mu}
\begin{vmatrix}
a_{11} & a_{12} & \ldots & a_{1,\mu-1} & a_{1,\mu+k}\cdot x_{\mu+k} \\
a_{21} & a_{22} & \ldots & a_{2,\mu-1} & a_{2,\mu+k}\cdot x_{\mu+k} \\
a_{31} & a_{32} & \hdotsfor{3} \\
\hdotsfor{5} \\
a_{\mu 1} & a_{\mu 2} & \ldots & a_{\mu,\mu-1} & a_{\mu,\mu+k}\cdot x_{\mu+k}
\end{vmatrix}=0.
\]
Weil aber die letzte Colonne jeder Determinante dieser Summe mit $x_{\mu+k}$ multiplicirt ist, so können wir diese Entwicklung der Resultante unter Einführung der Bezeichnung
\[
A_{\mu+k}=
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1,\mu-1}, & a_{1,\mu+k} \\
a_{21} & a_{22} & \hdotsfor{2} & a_{2,\mu-1}, & a_{2,\mu+k} \\
a_{31} & a_{32} & \hdotsfor{4} \\
\hdotsfor{6} \\
a_{\mu 1} & a_{\mu 2} & \hdotsfor{2} & a_{\mu,\mu-1}, & a_{\mu,\mu+k}
\end{vmatrix}
\]
auch darstellen in der Form:
\weq{$\mathrm{III_a}$}{
\sum_{k=0}^{k=n-\mu} A_{\mu+k}x_{\mu+k} = A_\mu x_\mu + A_{\mu+1}x_{\mu+1} + A_{\mu+2}x_{\mu+2} + \cdots + A_n x_n = 0.
}
Diese Gleichung ($\mathrm{III_a}$) muss wie das System von Gleichungen (I) für die $\nu$ Werthsysteme bestehen, welche durch die Zeilen der Matrix (1) repräsentirt sind. Es folgen daher aus ($\mathrm{III_a}$) die $\nu$ Relationen:
\[
\begin{array}{l}
A_\mu b_{1\mu} + A_{\mu+1} b_{1\mu+1} + \cdots A_n b_{1n} = 0 \\
A_\mu b_{2\mu} + A_{\mu+1} b_{2\mu+1} + \cdots A_n b_{2n} = 0 \\
A_\mu b_{3\mu} + A_{\mu+1} b_{3\mu+1} + \cdots A_n b_{3n} = 0 \\
\hdotsfor{1} \\
A_\mu b_{\nu\mu} + A_{\mu+1} b_{\nu\mu+1} + \cdots A_n b_{\nu n} = 0.
\end{array}
\]
\Folio{112}Betrachtet man in diesen Relationen die $\nu+1$ Grössen
\[
A_\mu,\quad A_{\mu+1},\ \cdots A_n
\]
als Unbekannte und eliminirt dieselben, so erhält man nach Nr.~\XR{103}:
\weq{$A$}{
\begin{aligned}
\varrho A_\mu &= B_\mu \\
\varrho A_{\mu+1} &= B_{\mu+1} \\
\varrho A_{\mu+2} &= B_{\mu+2} \\
.\ .\ .\ &\ .\ .\ . \\
\varrho A_n &= B_n.
\end{aligned}
}
Dabei sind die Grössen $B_{\mu+k}$ (inclus. Vorzeichen) Determinanten der Matrix (1), und zwar ist $B_{\mu+k}$ dadurch entstanden, dass man die $n-1$ ersten und überdies die $n+k^{\mathrm{te}}$ Colonne in derselben unterdrückt hat, während die Grösse $A_{\mu+k}$ aus Matrix (2) gerade durch die hier unterdrückten Colonnen gebildet ist. Die Colonnen entsprechender Grössen $A$ und $B$ bilden also gerade eine Permutation der Zahlen
\[
1,\ 2,\ 3\ \cdots n;
\]
ihr Vorzeichen entspricht der Anzahl der Derangements dieser Permutation, wie man aus den Beziehungen ($A$) erkennt, in denen die Determinanten $A_{\mu+i}$ stets positiv, die Determinanten $B_{\mu+i}$ aber mit wechselndem Vorzeichen der Reihe nach zu nehmen sind. Die Determinanten
\[
A_{\mu+k}\quad \text{und}\quad B_{\mu+k}
\]
sind also correspondirende Determinanten gemäss unserer Definition in Nr.~\XR{90}.

Hätte man statt der $\nu+1$ Unbekannten
\[
x_\mu,\ x_{\mu+1}\ \cdots x_n
\]
andere des Systems (I) mit dem Factor $l$ multiplicirt und die übrigen auf die angegebene Weise eliminirt, so wäre man geradeso auf eine zweite Reihe von Relationen ($A$) gekommen, so dass man erkennt: Alle correspondirenden Determinanten beider correspondirender Matrices sind einander proportional, wie wir auch früher bereits bewiesen haben.

\Art{107}{107}{107. Allgemeinste Lösung des Systemes (I) homogener linearer Gleichungen}\textit{Allgemeinste Lösung des Systemes} (I) \textit{homogener linearer Gleichungen.} Nehmen wir nun an, die allgemeinste Lösung des Systemes (I) in Nr.~\XR{105} sei gefunden, und zwar soll das Werthsystem der $n$ Variabeln dargestellt sein durch Werthe:
\[
b_1,\ b_2,\ b_3\ \cdots b_n.
\]
Tragen wir diese Werthe in die Gleichungen (II) Nr.~\XR{105} ein, so müssen dieselben befriedigt werden. Es ist also auch die Matrix
\weq{3}{\FolioM{113}
\begin{vmatrix}
b_{11} & b_{12} & b_{13} & \ldots & b_{1n} \\
b_{21} & b_{22} & b_{23} & \ldots & b_{2n} \\
b_{31} & \hdotsfor{3} & b_{3n} \\
\hdotsfor{5} \\
b_1 & b_2 & b_3 & \ldots & b_n
\end{vmatrix},
}
die aus der Matrix (1) hervorgeht, indem man in ihr die letzte Zeile ersetzt durch die Elemente
\[
b_1\ b_2\ \cdots b_n,
\]
eine correspondirende Matrix mit Matrix (2), und ihre Determinanten sind proportional den correspondirenden der Matrix (2). Daher sind sie auch proportional den entsprechenden, d.\,h. den aus gleichen Colonnen gebildeten Determinanten der Matrix (1).

\Art{108}{108}{108. Auflösung von μ homogenen Gleichungen mit n Unbekannten, wenn n>μ+1 (mit einem zweiten Beweis des Lehrsatzes über correspondirende Matrices)}Erweitern wir also diese Matrix (1) durch Anfügung der Zeile
\[
b_1\ b_2\ b_2\ \cdots b_n
\]
zur Matrix
\weq{4}{
\begin{vmatrix}
b_{11} & b_{12} & b_{13} & \ldots & b_{1n} \\
b_{21} & b_{22} & b_{23} & \ldots & b_{2n} \\
b_{31} & \hdotsfor{3} & b_{3n} \\
\hdotsfor{5} \\
b_{\nu 1} & b_{\nu 2} & b_{\nu 3} & \ldots & b_{\nu n} \\
b_1 & b_2 & b_3 & \ldots & b_n
\end{vmatrix}
}
und entnehmen aus dieser Matrix irgend eine Determinante, etwa
\[
D=
\begin{vmatrix}
b_{11} & b_{12} & \ldots & b_{1,\nu+1} \\
b_{21} & b_{22} & \ldots & b_{2,\nu+1} \\
\hdotsfor{4} \\
b_{\nu 1} & b_{\nu 2} & \ldots & b_{\nu,\nu+1} \\
b_1 & b_2 & \ldots & b_{\nu+1}
\end{vmatrix},
\]
so sind in dieser Determinante die Minoren der $\nu^{\mathrm{ten}}$ Zeile proportional den entsprechenden Minoren der $\nu+1^{\mathrm{ten}}$ Zeile.

Es verhält sich:
\[
B_{\nu 1}:B_{\nu 2}:B_{\nu 3}\ \cdots B_{\nu,\nu+1} = B_{\nu+1,1}:B_{\nu+1,2}:B_{\nu+1,3}\ \cdots B_{\nu+1,\nu+1}.
\]
Folglich ist:
\[
B_{\nu+1,i}B_{\nu k} - B_{\nu+1,k}B_{\nu i} = 0.
\]
Nach den Lehrsätzen über adjungirte Determinanten und deren Minoren ist aber (vergl. Nr.~\XR{88})
\[
\FolioM{114}\begin{vmatrix} B_{\nu i} & B_{\nu k} \\ B_{\nu+1,i} & B_{\nu+1,k} \end{vmatrix}
= D\cdot B_{\GInd{\nu,\nu+1}{ i\ \ k}} = 0,\quad
\begin{cases} i=1\cdots n-1 \\ k=2\cdots n \end{cases},
\]
wo
\[
B_{\GInd{\nu,\nu+1}{ i\ \ k}}
\]
jede Determinante sein kann, die sich aus den $\nu-1$ ersten Zeilen von $D$ bilden lässt. Nehmen wir nun auch an
\[
B_{\GInd{\nu,\nu+1}{ i\ \ k}} = 0,
\]
so folgt immer auch $D=0$, da eine Determinante verschwinden muss, wenn alle ihre Minoren zweiter Ordnung verschwinden, nach welchen sie man ja hätte entwickeln können. In derselben Weise aber, wie wir gefunden haben $D=0$, können wir auch schliessen, dass überhaupt jede Determinante der Matrix (4) verschwinden muss. Daraus folgt, dass es immer Werthe $\lambda_i$ giebt, so beschaffen, dass
\[
\begin{array}{@{}l@{}}
b_1 = \lambda_1 b_{11} + \lambda_2 b_{21} + \lambda_3 b_{31} \GDots \lambda_\nu b_{\nu 1} \\
b_2 = \lambda_1 b_{12} + \lambda_2 b_{22} + \GDots \lambda_\nu b_{\nu 2} \\
b_3 = \lambda_1 b_{13} + \lambda_2 b_{23} + \GDots \lambda_\nu b_{\nu 3} \\
\hdotsfor{1} \\
b_n = \lambda_1 b_{1n} + \lambda_2 b_{2n} + \lambda_3 b_{3n} + \cdots \lambda_\nu b_{\nu n}.
\end{array}
\]
Denn tragen wir diese Werthe für $b_i$ in irgend eine der Determinanten $D$ ein, so ist dieselbe Null, gemäss den Sätzen in Nr.~\XR{35} bis \XR{39}.

Wir haben also den Satz gewonnen: \glqq Sind die Zeilen der Matrix (2) $\nu$ beliebige von einander \Example{46}linear unabhängige Lösungen, so ist die allgemeinste Lösung des Systemes von Gleichungen (I) eine lineare Function derselben.\grqq{}

\Art{109}{109}{109. Beispiel}\textit{Beispiel.} Es seien gegeben zwei Gleichungen mit vier Unbekannten, also
\[
n=4,\quad \mu=2,\quad \nu=2,
\]
etwa das System
\weq{I}{
\begin{aligned}
u_1 x_1 + u_2 x_2 + u_3 x_3 + u_3 x_4 &= 0 \\
v_1 x_1 + v_2 x_2 + v_3 x_3 + v_4 x_4 &= 0.
\end{aligned}
}
Wir nehmen an, dass sie befriedigt werden einmal durch das System von speciellen Werthen
\[
x_1\ x_2\ x_3\ x_4,
\]
dann aber auch durch das System von Werthen
\[
y_1\ y_2\ y_3\ y_4.
\]
\Folio{115}Während also die Matrix der Coefficienten des gegebenen Gleichungssystemes dargestellt ist durch
\weq{1}{\begin{vmatrix} u_1 & u_2 & u_3 & u_4 \\ v_1 & v_2 & v_3 & v_4 \end{vmatrix},}
ist die Matrix der beiden speciellen Werthsysteme, für welche die Gleichungen (I) bestehen sollen, gegeben durch
\weq{2}{\begin{vmatrix} x_1 & x_2 & x_3 & x_4 \\ y_1 & y_2 & y_3 & y_4 \end{vmatrix},}
sodass ausser den Relationen (I) auch noch die Relationen
\weq{II}{\begin{aligned} u_1y_1+u_2y_2+u_3y_3+u_4y_4&=0\\ v_1y_1+v_2y_2+v_3y_3+v_4y_4&=0 \end{aligned}}
vorhanden sind. Setzen wir dann im System (I)
\[ x_2=lx_2,\quad x_3=lx_3,\quad x_4=lx_4,\quad \text{wo } l=1, \]
so erhält man:
\[ \begin{aligned} u_1x_1+l(u_2x_2+u_3x_3+u_4x_4)&=0\\ v_1x_1+l(v_2x_2+v_3x_3+v_4x_4)&=0. \end{aligned} \]
Die Resultante dieser Gleichung muss verschwinden, wenn Werthe $x_1$ und $l$ vorhanden sein sollen, für welche sie bestehen; d.\,h. es muss sein:
\weq{III}{\begin{vmatrix} u_1 & u_2x_2+u_3x_3+u_4x_4 \\ v_1 & v_2x_2+v_3x_3+v_4x_4 \end{vmatrix} = 0.}
Bezeichnet man die Determinanten der Matrix (1) mit $q_{ik}$, so dass
\[ q_{ik} = u_iv_k - v_iu_k, \]
und setzt man ebenso die Determinanten der Matrix (2)
\[ p_{ik} = x_iy_k - y_ix_k, \]
so liefert die Gleichung (III) nach den Unbekannten geordnet:
\weq{$\mathrm{III^a}$}{x_2q_{12}+x_3q_{13}+x_4q_{14}=0,}
und ebenso folgt
\[ y_1q_{11}+y_3q_{13}+y_4q_{14}=0, \]
wenn wir mit dem System (II) ebenso verfahren, wie mit (I). Löst man diese Gleichungen nach den Determinanten $q_{ik}$ auf, so kommt:
\[ \begin{aligned} \varrho\cdot q_{12} &= p_{34}\\ \varrho\cdot q_{13} &= p_{42}\\ \varrho\cdot q_{14} &= p_{23}. \end{aligned} \]
\Folio{116}Ganz ebenso folgt aber, indem wir etwa $x_1=lx_1,\ x_3=lx_3,\ x_4=lx_4$ setzen, und entsprechend die Unbekannten $y_1=ly_1$ u.\,s.\,w.,
\[ \varrho\cdot q_{23}=p_{14},\quad \varrho\cdot q_{42}=p_{13},\quad \varrho\cdot q_{34}=p_{14}. \]
Dadurch ist zunächst die Proportionalität correspondirender Determinanten der beiden Matrices (1) und (2) nachgewiesen, wie wir sie schon in Nr.~\XR{95} erkannt haben.

\Art{110}{110}{110. Auflösung von μ homogenen Gleichungen mit n Unbekannten, wenn n>μ+1 (mit einem zweiten Beweis des Lehrsatzes über correspondirende Matrices)}Suchen wir nun die allgemeinste Lösung der beiden Gleichungen (I); sie sei gegeben durch
\[ z_1\ z_2\ z_3\ z_4. \]

Wir bilden die Matrix
\weq{3}{\begin{vmatrix} x_1 & x_2 & x_2 & x_4 \\ z_1 & z_2 & z_3 & z_4 \end{vmatrix},}
deren Determinanten dargestellt sein mögen durch
\[ \bar p_{ik} = x_iz_k - z_ix_k. \]
Dann bestehen auch die Gleichungen:
\[ \begin{aligned}
&\sigma\cdot q_{12}=\bar p_{34},\quad \sigma\cdot q_{13}=\bar p_{42},\quad \sigma\cdot q_{14}=\bar p_{23}\\
&\sigma\cdot q_{23}=\bar p_{14},\quad \sigma\cdot q_{42}=\bar p_{13},\quad \sigma\cdot q_{34}=\bar p_{14},
\end{aligned} \]
und folglich wenn wir setzen $\tfrac{\sigma}{\varrho}=\tau$:
\[ \tau\cdot p_{ik} = \bar p_{ik}. \]
Betrachten wir daher die Matrix
\weq{4}{\begin{vmatrix} x_1 & x_2 & x_3 & x_4 \\ y_1 & y_2 & y_3 & y_4 \\ z_1 & z_2 & z_3 & z_4 \end{vmatrix}}
und in dieser wiederum die Determinante
\[ D = \begin{vmatrix} x_1 & x_2 & x_3 \\ y_1 & y_2 & y_3 \\ z_1 & z_2 & z_3 \end{vmatrix}, \]
dann ist
\[ \tau\cdot p_{12}=\bar p_{12},\quad \tau\cdot p_{13}=\bar p_{13},\quad \tau\cdot p_{23}=\bar p_{23} \]
oder
\[ \tau\cdot \begin{vmatrix} x_1&x_2\\ y_1&y_2\end{vmatrix} = \begin{vmatrix} x_1&x_2\\ z_1&z_2\end{vmatrix},\quad
\tau\cdot \begin{vmatrix} x_1&x_3\\ y_1&y_3\end{vmatrix} = \begin{vmatrix} x_1&x_3\\ z_1&z_3\end{vmatrix},\quad
\tau\cdot \begin{vmatrix} x_2&x_3\\ y_2&y_3\end{vmatrix} = \begin{vmatrix} x_2&x_3\\ z_2&z_3\end{vmatrix}, \]
und folglich:
\[ x_1D=0,\quad x_2D=0,\quad x_3D=0, \]
d.\,h. $D=0$. Das Nämliche folgt für die drei andern Determinanten
\Folio{117}der Matrix (4). Folglich giebt es Werthe $\lambda$ und $\mu$, so dass die allgemeinste Lösung des Gleichungssystems (I) dargestellt ist durch:
\weq{$B$}{\begin{aligned} z_1&=\lambda x_1+\mu y_1,\quad z_2=\lambda x_2+\mu y_2\\ z_3&=\lambda x_3+\mu y_3,\quad z_4=\lambda x_4+\mu y_4. \end{aligned}}
Betrachtet man die Gleichungen (I) als die Gleichungen zweier Ebenen, und sind $(x_i)$ und $(y_i)$ zwei Punkte, welche in beiden gleichzeitig liegen, so liegt jeder andere Punkt der beiden Ebenen gemeinschaftlich auf der Verbindungslinie der beiden Punkte, eine Gerade, die in der That durch die vier Gleichungen ($B$) dargestellt ist.

\Art{111}{111}{111. Auflösung eines Systems nicht homogener linearer Gleichungen}\textit{Auflösung eines Systems nicht homogener linearer Gleichungen.} Die Aufgabe, ein System von Gleichungen zu lösen, die nicht homogen sind, lässt sich auf die Auflösung eines Systems von homogenen Gleichungen zurückführen. Wir behandeln daher nur den Fall, der zunächst von Interesse ist, nämlich die Auflösung von $n$ nicht homogenen Gleichungen mit $n$ Unbekannten. Sie seien:
\[ \begin{array}{@{}l@{}}
a_{11}y_1+a_{12}y_2+a_{13}y_3+\cdots a_{1n}y_n+a_{1,n+1}=0\\
a_{21}y_1+a_{22}y_2+a_{23}y_3+\cdots a_{2n}y_n+a_{2,n+1}=0\\
a_{31}y_1+a_{32}y_2+a_{33}y_3+\cdots a_{3n}y_n+a_{3,n+1}=0\\
\hdotsfor{1}\\
a_{n1}y_1+a_{n2}y_2+a_{n3}y_3+\cdots a_{nn}y_n+a_{n,n+1}=0.
\end{array} \]
Wir können dieselben in zweierlei Weise homogen machen, entweder, indem wir setzen
\[ y_k = \frac{x_k}{x_{n+1}}, \]
und mit $x_{n+1}$ jede Gleichung multipliciren, oder, indem wir den Coefficienten 1 der \Example{1}Absolutglieder als $n+1^{\mathrm{te}}$ Unbekannte $x_{n+1}$ betrachten.

Beide Male erhalten wir $n$ homogene Gleichungen mit $n+1$ Unbekannten. Da die Matrix des gegebenen Gleichungssystems dargestellt ist durch
\[ \begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1n} & a_{1,n+1}\\
a_{21} & a_{22} & a_{23} & \ldots & a_{2n} & a_{2,n+1}\\
a_{31} & \hdotsfor{4} & a_{3,n-1}\\
\hdotsfor{6}\\
a_{n1} & a_{n2} & a_{n3} & \hdotsfor{2} & a_{nn+1}
\end{vmatrix},\]
so erhalten wir als einziges Werthsystem, das die Gleichungen befriedigt, gemäss den Entwicklungen in Nr.~\XR{103}
\[ p_{n+1}x_1=p_1x_{n+1},\quad p_{n+1}x_2=p_2x_{n+1},\quad \cdots p_{n+1}x_n=p_nx_{n+1}, \]
\Folio{118}oder weil
\begin{gather*}
\frac{x_k}{x_{n+1}} = y,\\
y_1=\frac{p_1}{p_{n+1}},\quad y_2=\frac{p_2}{p_{n+1}},\quad \cdots y_n=\frac{p_n}{p_{n+1}},
\end{gather*}
wobei die Grössen $p_i$ die mit wechselndem Zeichen genommenen Determinanten der Matrix sind, welche man erhält, indem man in dieser Matrix die $i^{\mathrm{te}}$ Colonne unterdrückt.

\Art{112}{112}{112. Discussion der Lösung}\textit{Discussion der Lösung.} Ist die Determinante $p_{n+1}\gtrless 0$, so besitzen die Unbekannten $y_1\,y_2\,\ldots\,y_n$ endliche und bestimmte Werthe, für welche die Gleichungen zusammen bestehen können. Ist dagegen $p_{n+1}=0$, ohne dass sämmtliche übrige Determinanten verschwinden, so ergeben sich die Lösungen durchweg in der Form
\[ 0\cdot y_i = p_i; \]
da es aber keinen endlichen Werth von $y_i$ giebt, der diese Relation befriedigen kann, so müssen die Gleichungen unvereinbar sein. Sind endlich ausser $p_{n+1}$ auch die übrigen Grössen $p_i=0$, dann erscheinen die Werthe der Unbekannten in der unbestimmten Form
\[ 0\cdot y = 0. \]
Nun sahen wir aber in Nr.~\XR{100}, dass in diesem Falle, wo sämmtliche Determinanten der Matrix verschwinden, zum mindesten eine Gleichung eine Folge der $n-1$ übrigen ist.

Es giebt dann unendlich viele Werthsysteme $y_i$, welche zwar alle $n$ Gleichungen befriedigen, die aber schon durch die $n-1$ übrigen Gleichungen bestimmt sind.

\Art{113}{113}{113. Beispiel}\textit{Beispiel} 1. In den Gleichungen:
\[ \begin{aligned} 3x+7y-26&=0\\ 2x-y-6&=0, \end{aligned} \]
deren Matrix dargestellt ist durch
\[ \begin{vmatrix} 3 & 7 & -26 \\ 2 & -1 & -6 \end{vmatrix}, \]
ist die Determinante
\[
\begin{aligned}
p_1 &= \phantom{-}\begin{vmatrix} 7 & -26\\ -1 & -6 \end{vmatrix} = -68\\
p_2 &= -\begin{vmatrix} 3 & -26\\ 2 & -6 \end{vmatrix} = -34\\
p_3 &= \phantom{-}\begin{vmatrix} 3 & 7\\ 2 & -1 \end{vmatrix} = -17,
\end{aligned}
\]
also:
\[ x=\frac{p_1}{p_3}=4;\quad y=\frac{p_2}{p_3}=+2. \]

\Folio{119}2. Die drei Gleichungen:
\[
\begin{aligned}
4z-3y-2x-7&=0\\
7x-4y-1&=0\\
4z-9x-1&=0
\end{aligned}
\]
haben als Matrix
\[
\begin{vmatrix}
4 & -3 & -2 & -7\\
0 & -4 & +7 & -1\\
4 & 0 & -9 & -1
\end{vmatrix}.
\]
Deren Determinanten besitzen die Werthe:
\[
\begin{aligned}
p_1&=\begin{vmatrix} -3 & -2 & -7\\ -4 & 7 & -1\\ 0 & -9 & -1 \end{vmatrix}, &
p_2&=-\begin{vmatrix} 4 & -2 & -7\\ 0 & 7 & -1\\ 4 & -9 & -1 \end{vmatrix},\\
p_3&=\begin{vmatrix} 4 & -3 & -7\\ 0 & -4 & -1\\ 4 & 0 & -1 \end{vmatrix}, &
p_4&=-\begin{vmatrix} 4 & -3 & -2\\ 0 & -4 & -7\\ 4 & 0 & -9 \end{vmatrix},
\end{aligned}
\]
also:
\[
p_1=-196,\quad p_2=-140,\quad p_3=-84,\quad p_4=-28.
\]
Daher:
\[
z=7,\quad y=5,\quad x=3.
\]

3. In den beiden folgenden Gleichungen
\[
\begin{aligned}
6x-15y-7&=0\\
-14x+35y+3&=0,
\end{aligned}
\]
deren Matrix
\[
\begin{vmatrix}
6 & -15 & -7\\
-14 & 35 & 3
\end{vmatrix}
\]
ist, wird $p_3=0$, während $p_1=200$ und $p_2=-80$ ist; die Unbekannten stellen sich also in der Form $0\cdot x=200$, $0\cdot y=80$, es sind also beide Gleichungen unvereinbar. In der That, dividirt man die erste Gleichung mit 3, die zweite mit $-7$, so kommt
\[
\begin{aligned}
2x-5y&=\frac{7}{3}\\
2x-5y&=\frac{3}{7},
\end{aligned}
\]
woraus man erkennt, dass beide Gleichungen sich widersprechen.

4. Dagegen ist in dem System von Gleichungen
\[
\begin{aligned}
3x_3-4x_1-2&=0\\
4x_2+5x_3-1&=0\\
20x_1+12x_2-7&=0,
\end{aligned}
\]
\Folio{120}deren Matrix
\[
\begin{vmatrix}
-4 & 0 & 3 & -2\\
0 & 4 & 5 & -1\\
20 & 12 & 0 & -7
\end{vmatrix}
\]
ist,
\[
p_4=-\begin{vmatrix} 20 & 12 & 0\\ 0 & 4 & 5\\ -4 & 0 & 3 \end{vmatrix}=0,
\]
ebenso
\[
p_1=p_2=p_3=0.
\]
Es ist also eine der drei Gleichungen eine Folge der zwei andern, etwa die dritte eine Folge der beiden ersten. Daher wird das Werthsystem, das alle drei Gleichungen befriedigt, bereits durch Auflösung der beiden ersten Gleichungen gefunden, indem wir die Gleichungen zuerst mit $x_4$ homogen machen, und dann nach dem bereits in Nr.~\XR{109} gegebenen Beispiele verfahren.

\SecMark{Functionaldeterminanten}\GSec{9}{\Example{29}Functionaldeterminanten.}

\Art{114}{114}{114. Definition der Functionaldeterminante}\textit{Definition der Functionaldeterminante.} Eine zweite Reihe von Anwendungen der Lehre von den Determinanten eröffnet sich beim Studium der Eigenschaften gewisser Determinanten, die bereits von Jacobi aufgestellt und in einer Abhandlung \glqq de determinantibus functionalibus\grqq{} untersucht wurden. Bei der grossen Bedeutung derselben auf allen Gebieten der Algebra wurden sie bis in die neueste Zeit herein zum Gegenstand zahlreicher Forschungen gemacht, von denen wir im Folgenden die wichtigsten Resultate besprechen werden. Insbesondere aber werden wir uns damit beschäftigen, gewisse Aehnlichkeiten derselben mit Brüchen eingehender zu untersuchen.

Es seien gegeben $n$ Functionen
\[
y_1\;y_2\cdots y_n,
\]
deren jede von $n$ Variabeln
\[
x_1\;x_2\cdots x_n
\]
abhängig ist; etwa
\[
y_1=f_1(x_1x_2\ldots x_n),\quad y_2=f_2(x_1x_2\ldots x_n),\quad\cdots,\quad y_n=f_n(x_1x_2\ldots x_n).
\]
Man nennt alsdann die Grössen $x_i$ die \Example{70}unabhängigen Veränderlichen, im Gegensatz zu den abhängigen Grössen $y_i$.

Aus den sämmtlichen $n^2$ ersten \Example{55}partiellen Differentialquotienten dieser Functionen $y_i$ nach den $n$ unabhängigen Veränderlichen $x_i$ können wir eine Determinante
\[
\FolioM{121}R=\begin{vmatrix}
\dfrac{\partial y_1}{\partial x_1} & \dfrac{\partial y_1}{\partial x_2} & \dfrac{\partial y_1}{\partial x_3} & \cdots & \dfrac{\partial y_1}{\partial x_n}\\[2ex]
\dfrac{\partial y_2}{\partial x_1} & \dfrac{\partial y_2}{\partial x_2} & \dfrac{\partial y_2}{\partial x_3} & \cdots & \dfrac{\partial y_2}{\partial x_n}\\[9pt]
\hdotsfor{5}\\[9pt]
\dfrac{\partial y_n}{\partial x_1} & \dfrac{\partial y_n}{\partial x_2} & \dfrac{\partial y_n}{\partial x_3} & \cdots & \dfrac{\partial y_n}{\partial x_n}
\end{vmatrix}
\]
bilden, und diese Determinante bezeichnet man nach Jacobi mit dem Namen: Functionaldeterminante des Systems der Functionen. Wir werden uns im Folgenden einer kürzeren Schreibweise derselben bedienen, indem wir setzen
\[
R=\begin{pmatrix} y_1 & y_2 & y_3 & \cdots & y_n\\ x_1 & x_2 & x_3 & \cdots & x_n \end{pmatrix},
\]
wobei also die untere Reihe stets jene Veränderlichen enthält, nach welchen jede Grösse der oberen Reihe als partiell differenzirt gedacht werden muss. Späterhin werden wir öfters die obere Reihe als Zähler, die untere Reihe als Nenner von $R$ bezeichnen.

\Art{115}{115}{115. Die Functionaldeterminante ist eine alternirende Function}\textit{Die Functionaldeterminante ist eine \Example{3}alternirende Function.} Aus der Definition der Functionaldeterminante erkennt man unmittelbar einmal, dass dieselbe ihr Zeichen ändert, sobald man $y_i$ mit $y_k$ vertauscht, dann aber auch, dass sie ihr Zeichen ändert bei Vertauschung zweier Veränderlicher $x_i$ und $x_k$. Denn dadurch gehen nur zwei Zeilen, resp. zwei Colonnen in einander über. In unserer abgekürzten Bezeichnungsweise ist also z.\,B.
\[
\begin{pmatrix} y_1 & y_2 & y_3 & y_4\\ x_1 & x_2 & x_3 & x_4 \end{pmatrix}
=-\begin{pmatrix} y_2 & y_1 & y_3 & y_4\\ x_1 & x_2 & x_3 & x_4 \end{pmatrix}
=-\begin{pmatrix} y_1 & y_2 & y_3 & y_4\\ x_1 & x_4 & x_3 & x_2 \end{pmatrix}.
\]

\Art{116}{116}{116. Darstellung der Minoren der Functionaldeterminante}\textit{Darstellung der Minoren der Functionaldeterminante.} Wir wissen (vgl.\ Nr.~\XR{21} und \XR{26}), dass der Minor des Elementes $a_{ik}$ einer Determinante gegeben ist durch
\[
A_{ik}=(-1)^{i+k}(a_{11}a_{22}\ldots a_{i-1,i-1}a_{i+1,i}a_{i+2,i+1}\ldots a_{k,k-1}a_{k+1,k+1}\ldots a_{nn}).
\]
Daher ist der Minor des Elementes
\[
\frac{\partial y_i}{\partial x_k}
\]
hier symbolisch dargestellt durch
\weq{1}{A_{ik}=(-1)^{i+k}\begin{pmatrix} y_1 & y_2 & \cdots & y_{i-1}, & y_{i+1} & \cdots & y_n\\ x_1 & x_2 & \cdots & x_{k-1}, & x_{k+1} & \cdots & x_n \end{pmatrix},}
in welchem einmal alle partiellen Differentialquotienten nach $x_k$, dann
\Folio{122}aber auch jene von $y_i$ nach $x_1x_2\ldots x_n$ fehlen. Wir können indess diesen Minor auch in folgender Form schreiben:
\weq{2}{A_{ik}=(-1)^{i+k}\begin{pmatrix} y_1 & y_2 & \cdots & y_{i-1} & x_k & y_{i+1} & \cdots & y_n\\ x_1 & x_2 & \cdots & x_{k-1} & x_k & x_{k+1} & \cdots & x_n \end{pmatrix}.}
Denn in dieser Functionaldeterminante treten auch die partiellen Differentialquotienten von $x_k$ nach $x_1,x_2\ldots x_n$ genommen auf, die aber alle bis auf
\[
\frac{\partial x_k}{\partial x_k}=1
\]
verschwinden. Es sind also in derselben alle Elemente der $i^{\mathrm{ten}}$ Colonne bis auf das $k^{\mathrm{te}}$ Element, das den Werth 1 besitzt, null, so dass sich die in (2) dargestellte Determinante auf $A_{ik}$ reducirt.

Ganz ebenso kann man einen Minor zweiter Ordnung von $R$ etwa bezeichnen durch
\[
A_{\GInd{ir}{ks}}=(-1)^{\nu}\begin{pmatrix} y_1 & y_2 & \cdots & y_{i-1} & x_k & y_{i+1} & \cdots & y_{r-1} & x_s & y_{r+1} & \cdots & y_n\\ x_1 & x_2 & \cdots & x_{k-1} & x_k & x_{k+1} & \cdots & x_{s-1} & x_s & x_{s+1} & \cdots & x_n \end{pmatrix},
\]
wo
\[
\nu=i+k+r+s,
\]
und analog den Minor $\varrho^{\mathrm{ter}}$ Ordnung von $R$. Bei der Art unserer Bezeichnungsweise für eine Functionaldeterminante können wir also sagen:
\begin{quote}
\glqq Lässt man in dem Symbole
\[
R=\begin{pmatrix} y_1 & y_2 & \cdots & y_n\\ x_1 & x_2 & \cdots & x_n \end{pmatrix}
\]
zwei übereinanderstehende Grössen weg, so stellt der Rest einen Minor erster Ordnung von $R$ dar, und ferner: Sind in einer Functionaldeterminante zwei übereinanderstehende Grössen gleich, so kann man sie auch weglassen.\grqq{}
\end{quote}

\Art{117}{117}{117. Productsatz für Functionaldeterminanten}\textit{Productsatz für Functionaldeterminanten.} Stellen wir uns nun vor, dass auch $n$ Grössen $z_i$ gegeben seien, deren jede wiederum von allen Grössen $y_i$ abhängig ist, etwa:
\[
z_1=\varphi_1(y_1y_2\ldots y_n),\quad z_2=\varphi_2(y_1y_2\ldots y_n),\quad\cdots\quad z_n=\varphi_n(y_1y_2\ldots y_n).
\]
Diese $n$ Functionen $z_i$ besitzen eine Functionaldeterminante
\[
R'=\begin{vmatrix}
\dfrac{\partial z_1}{\partial y_1} & \dfrac{\partial z_1}{\partial y_2} & \dfrac{\partial z_1}{\partial y_3} & \cdots & \dfrac{\partial z_1}{\partial y_n}\\[2ex]
\dfrac{\partial z_2}{\partial y_1} & \dfrac{\partial z_2}{\partial y_2} & \dfrac{\partial z_2}{\partial y_3} & \cdots & \dfrac{\partial z_2}{\partial y_n}\\[9pt]
\hdotsfor{5}\\[9pt]
\dfrac{\partial z_n}{\partial y_1} & \dfrac{\partial z_n}{\partial y_2} & \dfrac{\partial z_n}{\partial y_3} & \cdots & \dfrac{\partial z_n}{\partial y_n}
\end{vmatrix}
=\begin{pmatrix} z_1 & z_2 & z_3 & \cdots & z_n\\ y_1 & y_2 & y_3 & \cdots & y_n \end{pmatrix}.
\]

\Folio{123}Denken wir uns nun aber in diese Functionen $z_i = \varphi_i(y)$ die Werthe
von $y_k = f_k(x)$ eingetragen, so können wir auch noch eine zweite
Functionaldeterminante der Functionen $z_i$
\[
R'' = \begin{vmatrix}
\dfrac{\partial z_1}{\partial x_1} & \dfrac{\partial z_1}{\partial x_2} & \dfrac{\partial z_1}{\partial x_3} & \cdots & \dfrac{\partial z_1}{\partial x_n} \\[2ex]
\dfrac{\partial z_2}{\partial x_1} & \dfrac{\partial z_2}{\partial x_2} & \hdotsfor{2} & \dfrac{\partial z_2}{\partial x_n} \\[9pt]
\hdotsfor{5} \\[9pt]
\dfrac{\partial z_n}{\partial x_1} & \dfrac{\partial z_n}{\partial x_2} & \hdotsfor{2} & \dfrac{\partial z_n}{\partial x_n}
\end{vmatrix}
=
\begin{pmatrix} z_1 & z_2 & z_3 & \ldots & z_n \\ x_1 & x_2 & x_3 & \ldots & x_n \end{pmatrix}
\]
bilden, und man kann leicht zeigen: Die Functionaldeterminante des
Systems der Grössen $z_i$ als Functionen von $x$ gedacht, ist gleich dem
Producte der Functionaldeterminante, welche zu den Systemen
\[
y_i = f_i(x)
\]
und
\[
z_i = \varphi_i(y)
\]
gehören; oder symbolisch
\weq{1}{
\begin{pmatrix} y_1 & y_2 & y_3 & \ldots & y_n \\ x_1 & x_2 & x_3 & \ldots & x_n \end{pmatrix}
\begin{pmatrix} z_1 & z_2 & \ldots & z_n \\ y_1 & y_2 & \ldots & y_n \end{pmatrix}
=
\begin{pmatrix} z_1 & z_2 & z_3 & \ldots & z_n \\ x_1 & x_2 & x_3 & \ldots & x_n \end{pmatrix}.
}
In der That, bildet man das Product der beiden Determinanten $R$
und $R'$, so erhält man (wenn man vorher noch die Determinante $R$
transponirt)
\begin{gather*}
\begin{vmatrix}
\dfrac{\partial z_1}{\partial y_1} & \dfrac{\partial z_1}{\partial y_2} & \cdots & \dfrac{\partial z_1}{\partial y_n} \\[2ex]
\dfrac{\partial z_2}{\partial y_1} & \dfrac{\partial z_2}{\partial y_2} & \cdots & \dfrac{\partial z_2}{\partial y_n} \\[9pt]
\hdotsfor{4} \\[9pt]
\dfrac{\partial z_n}{\partial y_1} & \hdotsfor{2} & \dfrac{\partial z_n}{\partial y_n}
\end{vmatrix}
\cdot
\begin{vmatrix}
\dfrac{\partial y_1}{\partial x_1} & \dfrac{\partial y_2}{\partial x_1} & \dfrac{\partial y_3}{\partial x_1} & \cdots & \dfrac{\partial y_n}{\partial x_1} \\[2ex]
\dfrac{\partial y_1}{\partial x_2} & \dfrac{\partial y_2}{\partial x_2} & \hdotsfor{2} & \dfrac{\partial y_n}{\partial x_2} \\[9pt]
\hdotsfor{5} \\[9pt]
\dfrac{\partial y_1}{\partial x_n} & \dfrac{\partial y_2}{\partial x_n} & \hdotsfor{2} & \dfrac{\partial y_n}{\partial x_n}
\end{vmatrix}\\
=
\left|
\begin{array}{lll}
\dfrac{\partial z_1}{\partial y_1}\dfrac{\partial y_1}{\partial x_1}+\dfrac{\partial z_1}{\partial y_2}\dfrac{\partial y_2}{\partial x_1}+\dfrac{\partial z_1}{\partial y_3}\dfrac{\partial y_3}{\partial x_1}+\cdots\dfrac{\partial z_1}{\partial y_n}\dfrac{\partial y_n}{\partial x_1}, & \cdots, & \dfrac{\partial z_1}{\partial y_1}\dfrac{\partial y_1}{\partial x_n}+\dfrac{\partial z_1}{\partial y_2}\dfrac{\partial y_2}{\partial x_n}+\cdots\dfrac{\partial z_1}{\partial y_n}\dfrac{\partial y_n}{\partial x_n} \\[2ex]
\dfrac{\partial z_2}{\partial y_1}\dfrac{\partial y_1}{\partial x_1}+\dfrac{\partial z_2}{\partial y_2}\dfrac{\partial y_2}{\partial x_1}+\cdots+\dfrac{\partial z_2}{\partial y^n}\dfrac{\partial y_n}{\partial x_1}, & \cdots, & \dfrac{\partial z_2}{\partial y_1}\dfrac{\partial y_1}{\partial x_n}+\cdots\cdots\dfrac{\partial z_2}{\partial y_n}\dfrac{\partial y_n}{\partial x_n} \\[2ex]
\hdotsfor{3} \\[9pt]
\dfrac{\partial z_n}{\partial y_1}\dfrac{\partial y_1}{\partial x_1}+\dfrac{\partial z_n}{\partial y_2}\dfrac{\partial y_n}{\partial x_1}+\cdots+\dfrac{\partial z_n}{\partial y_n}\dfrac{\partial y_n}{\partial x_1}, & \cdots, & \dfrac{\partial z_n}{\partial y_1}\dfrac{\partial y_1}{\partial x_1}+\dfrac{\partial z_n}{\partial y_2}\dfrac{\partial y_2}{\partial x_n}+\cdots\dfrac{\partial z_n}{\partial y_n}\dfrac{\partial y_n}{\partial x_n}
\end{array}
\right|.
\end{gather*}
Die Elemente der Determinante rechts sind aber nichts anderes als
die partiellen Differentialquotienten der Function $z_i$, wenn man sich
\Folio{124}in denselben die Veränderlichen $y_i$ durch ihre Functionen $f_1(x)$ ersetzt
denkt; denn nach den Regeln der Differentialrechnung ist
\weq{2}{
\dfrac{\partial z_k}{\partial x_i} = \dfrac{\partial z_k}{\partial y_1}\cdot\dfrac{\partial y_1}{\partial x_i} + \dfrac{\partial z_k}{\partial y_2}\cdot\dfrac{\partial y_2}{\partial x_i} + \dfrac{\partial z_k}{\partial y_3}\cdot\dfrac{\partial y_3}{\partial x_i} + \cdots \dfrac{\partial z_k}{\partial y_n}\cdot\dfrac{\partial y_n}{\partial x_i}.
}
Damit ist aber der aufgestellte Satz bewiesen.

\Art{118}{118}{118. Specieller Fall zi = xi}\textit{Specieller Fall $z_i = x_i$.} Sind die Functionen $z_i$ nichts
anderes als die inversen Functionen von $y_i = f_i(x_1\, x_2\, x_3 \ldots x_n)$, also
$z_i = \varphi(y_1\, y_2 \ldots y_n)$ mit $x_i$ übereinstimmend, dann ist
\[
\dfrac{\partial z_k}{\partial x_k} = \dfrac{\partial x_k}{\partial x_k} = 1, \quad \text{und} \quad \dfrac{\partial z_i}{\partial x_k} = \dfrac{\partial x_i}{\partial x_k} = 0 \quad (i \gtrless k),
\]
demnach auch die Functionaldeterminante
\[
\begin{pmatrix} z_1 & z_2 & z_3 & \ldots & z_n \\ x_1 & x_2 & x_3 & \ldots & x_n \end{pmatrix}
=
\begin{pmatrix} x_1 & x_2 & x_3 & \ldots & x_n \\ x_1 & x_2 & x_3 & \ldots & x_n \end{pmatrix}
= 1.
\]
Die Relation (1) in Nr.~\XR{117} geht alsdann über in
\[
\begin{pmatrix} y_1 & y_2 & y_3 & \ldots & y_n \\ x_1 & x_2 & x_3 & \ldots & x_n \end{pmatrix}
\begin{pmatrix} x_1 & x_2 & x_3 & \ldots & x_n \\ y_1 & y_2 & y_3 & \ldots & y_n \end{pmatrix}
= 1.
\]

\Art{119}{119}{119. Berechnung der Differentialquotienten ∂ xi/∂ yk}\textit{Berechnung der Differentialquotienten $\dfrac{\partial x_i}{\partial y_k}$.} In dem zweiten
Factor der letzten Gleichung treten die Differentialquotienten $\dfrac{\partial x_i}{\partial y_k}$ auf,
deren Werthe wir uns auf zwei verschiedenen Wegen verschaffen
können. Einmal, indem wir uns in der inversen Function $x_i = \varphi_i(y)$
die Veränderlichen $y$ durch die Functionen in $x_k$ ersetzt denken, und
diese inverse Function nach $x_k$ differentiiren. Wir erhalten dann die
$n^2$ Relationen
\weq{1}{
\dfrac{\partial x_i}{\partial x_k} = \dfrac{\partial x_i}{\partial y_1}\cdot\dfrac{\partial y_1}{\partial x_k} + \dfrac{\partial x_i}{\partial y_2}\cdot\dfrac{\partial y_2}{\partial x_k} + \cdots \dfrac{\partial x_i}{\partial y_n}\cdot\dfrac{\partial y_n}{\partial x_k} = 1 \text{ oder } 0,
}
je nachdem $i = k$, oder $i$ von $k$ verschieden ist. Aus diesen kann
man $n$ Gleichungen herausgreifen und für die $n$ Unbekannten $\dfrac{\partial x_i}{\partial y_k}$ die
Werthe aus ihnen berechnen. Rascher gelangen wir aber auf folgendem
Wege zum Ziele. Wir können $\dfrac{\partial x_i}{\partial y_k}$ darstellen durch die Functionaldeterminante
\[
\dfrac{\partial x_i}{\partial y_k} = \begin{pmatrix} y_1 & y_2 & \ldots & y_{k-1} & x_i & y_{k+1} & \ldots & y_n \\ y_1 & y_2 & \ldots & y_{k-1} & y_k & y_{k+1} & \ldots & y_n \end{pmatrix},
\]
gemäss den vorhin in Nr.~\XR{116} gemachten Bemerkungen. Multipliciren
wir aber dieselbe nun mit der Functionaldeterminante
\[
\FolioM{125}R = \begin{pmatrix} y_1 & y_2 & y_3 & \ldots & y_n \\ x_1 & x_2 & x_3 & \ldots & x_n \end{pmatrix},
\]
so erhalten wir gemäss unserm Satze über das Product zweier Functionaldeterminanten
Nr.~\XR{117} (1)
\weq{2}{
\begin{aligned}
&\begin{pmatrix} y_1 & y_2 & y_3 & \ldots & y_n \\ x_1 & x_2 & x_3 & \ldots & x_n \end{pmatrix}
\begin{pmatrix} y_1 & y_2 & \ldots & y_{k-1} & x_i & y_{k+1} & \ldots & y_n \\ y_1 & y_2 & \ldots & y_{k-1} & y_k & y_{k+1} & \ldots & y_n \end{pmatrix}\\[1ex]
&\qquad\qquad=
\begin{pmatrix} y_1 & y_2 & \ldots & y_{k-1} & x_i & y_{k+1} & \ldots & y_n \\ x_1 & x_2 & \ldots & x_{k-1} & x_k & x_{k+1} & \ldots & x_n \end{pmatrix}.
\end{aligned}
}
Die Determinante rechts ist aber nichts anderes als der Minor des
Elementes $\dfrac{\partial y_k}{\partial x_i}$ in der Determinante $R$ [vgl. Nr.~\XR{116} (2)]. Wir haben
somit für den partiellen Differentialquotienten
\weq{3}{
R \cdot \dfrac{\partial x_i}{\partial y_k} = \dfrac{\partial R}{\partial\!\left(\dfrac{\partial y_k}{\partial x_i}\right)} = A_{ik},
}
oder
\[
\dfrac{\partial x_i}{\partial y_k} = \dfrac{A_{ki}}{R}.
\]

\Art{119b}{119}{119. Die Functionaldeterminante als ein Product partieller Differentialquotienten}\textit{Die Functionaldeterminante als ein Product partieller Differentialquotienten.} Wenn $n$ Veränderliche $y$ gegeben sind, deren jede abhängig
ist von $n$ Veränderlichen $x$, so steht es uns frei, irgend $n$ von diesen
$2n$ Grössen als Function der übrigen zu betrachten. Nehmen wir
der Einfachheit halber zunächst drei Functionen $y_i$ abhängig von drei
Grössen $x_i$, etwa
\weq{1}{
y_1 = f_1(x_1\, x_2\, x_3), \quad y_2 = f_2(x_1\, x_2\, x_3), \quad y_3 = f_3(x_1\, x_2\, x_3),
}
so können wir festsetzen, $y_1$ als abhängig zu betrachten von $x_1\, x_2\, x_3$;
dagegen $y_2$ als Function von $y_1\, x_2\, x_3$, $y_3$ als Function von $y_1\, y_2$ und $x_3$,
etwa als Functionen:
\weq{2}{
y_1 = f(x_1\, x_2\, x_3), \quad y_2 = \varphi(y_1\, x_2\, x_3), \quad y_3 = \psi(y_1\, y_2\, x_3).
}
Bilden wir nun die Functionaldeterminante des gegebenen Systems (1),
so ist dieselbe
\[
R = \begin{pmatrix} y_1 & y_2 & y_3 \\ x_1 & x_2 & x_3 \end{pmatrix}.
\]
Bilden wir anderntheils die partiellen Differentialquotienten von $y_1$
nach $x_1$, $y_2$ nach $x_2$, $y_3$ nach $x_3$, indem wir die durch das System (2)
ausgedrückte Abhängigkeit zu Grunde legen, so können wir dieselben
gemäss unserer Uebereinkunft betreffs der abgekürzten Schreibweise
(vgl. Nr.~\XR{116}) darstellen durch
\weq{I}{\FolioM{126}
\dfrac{\partial y_1}{\partial x_1} = \begin{pmatrix} y_1 & x_2 & x_3 \\ x_1 & x_2 & x_3 \end{pmatrix}, \quad
\dfrac{\partial y_2}{\partial x_2} = \begin{pmatrix} y_1 & y_2 & x_3 \\ y_1 & x_2 & x_3 \end{pmatrix}, \quad
\dfrac{\partial y_3}{\partial x_3} = \begin{pmatrix} y_1 & y_2 & y_3 \\ x_1 & x_2 & x_3 \end{pmatrix},
}
wonach die Variabeln des Zählers als Functionen der Grössen im
Nenner stets nach denen des Nenners zu differenziren sind, und je zwei
übereinanderstehende gleiche unterdrückt werden können. Nun ist
aber [nach Nr.~\XR{117} (1)]
\weq{$a$}{
\begin{pmatrix} y_1 & y_2 & y_3 \\ y_1 & y_2 & x_3 \end{pmatrix} \begin{pmatrix} y_1 & y_2 & x_3 \\ y_1 & x_2 & x_3 \end{pmatrix} = \begin{pmatrix} y_1 & y_2 & y_3 \\ y_1 & x_2 & x_3 \end{pmatrix} = D;
}
und ebenso
\weq{$b$}{
\begin{pmatrix} y_1 & y_2 & y_3 \\ y_1 & x_2 & x_3 \end{pmatrix} \begin{pmatrix} y_1 & x_2 & x_3 \\ x_1 & x_2 & x_3 \end{pmatrix} = \begin{pmatrix} y_1 & y_2 & y_3 \\ x_1 & x_2 & x_3 \end{pmatrix} = R.
}
Substituiren wir also den Werth von $D$ in die Relation ($b$), so kommt
\weq{3}{
\begin{pmatrix} y_1 & y_2 & y_3 \\ x_1 & x_2 & x_3 \end{pmatrix}
=
\begin{pmatrix} y_1 & y_2 & y_3 \\ y_1 & y_2 & x_3 \end{pmatrix}
\begin{pmatrix} y_1 & y_2 & x_3 \\ y_1 & x_2 & x_3 \end{pmatrix}
\begin{pmatrix} y_1 & x_2 & x_3 \\ x_1 & x_2 & x_3 \end{pmatrix}
}
oder
\weq{II}{R = \dfrac{\partial y_1}{\partial x_1} \cdot \dfrac{\partial y_2}{\partial x_2} \cdot \dfrac{\partial y_3}{\partial x_3},}
wobei also jeder der drei Differentialquotienten der rechten Seite in
anderem Sinne zu nehmen ist, nämlich in jenem, der durch die Vorstellung
\[
y_1 = f(x_1\, x_2\, x_3), \quad y_2 = \varphi(y_1\, x_2\, x_3), \quad y_3 = \psi(y_1\, y_2\, x_3)
\]
bestimmt ist.

Von dieser Beziehung (II) wird bei der Transformation dreifacher
Integrale Gebrauch gemacht. Um nämlich in dem dreifachen Integrale
\[
\int F(y_1\, y_2\, y_3)\,dy_1\,dy_2\,dy_3
\]
an Stelle der Veränderlichen $y_i$ drei neue Veränderliche $x_i$ einzuführen,
welche mit den alten durch die Relation (1) verbunden sind, kann
man sich zunächst, indem man etwa die Integration nach $y_3$ zuerst
auszuführen gedenkt, $y_3$ als Function $\psi(y_1\, y_2\, x_3)$ vorstellen. In diesem
Falle darf man alsdann das Differential $dy_3$ ersetzen durch $\dfrac{\partial \psi}{\partial x_3}\,dx_3$.
In dem neuen dreifachen Integral kann man die Integration mit $y_2$
beginnen; stellt man sich daher $y_2$ als Function von $\varphi(y_1\, x_2\, x_3)$ vor,
so darf man $dy_2$ ersetzen durch $\dfrac{\partial \varphi}{\partial x_2}\,dx_2$. So kann man endlich an
Stelle von $dy_1$ auch $\dfrac{\partial f_1}{\partial x_1}\,dx_1$ einführen und erhält zum Schlusse:
\[
\begin{aligned}
\int F(y_1\, y_2\, y_3)\,dy_1\,dy_2\,dy_3 &= \int F(f_1(x_1\, x_2\, x_3)\cdots)\dfrac{\partial f_1}{\partial x_1}\cdot\dfrac{\partial \varphi}{\partial x_2}\cdot\dfrac{\partial \psi}{\partial x_3}\,dx_1\,dx_2\,dx_3\\
&= \int \Phi(x_1\, x_2\, x_3)\cdot R \cdot dx_1\,dx_2\,dx_3.
\end{aligned}
\]
\Folio{127}Allgemein ist, wenn $y_1 y_2 \ldots y_n$ Functionen der Grössen $x_1 x_2 \ldots x_n$ sind, die in (3) gegebene Relation dargestellt durch
\begin{gather*}
R = \begin{pmatrix} y_1 & y_2 & y_3 & \cdots & y_n \\ x_1 & x_2 & x_3 & \cdots & x_n \end{pmatrix}
= \begin{pmatrix} y_1 & y_2 & \cdots & y_n \\ y_1 & y_2 & \cdots & x_n \end{pmatrix}
\begin{pmatrix} y_1 & y_2 & \cdots & y_{n-1} & x_n \\ y_1 & y_2 & \cdots & x_{n-1} & x_n \end{pmatrix} \cdots \\
\cdots \begin{pmatrix} y_1 & y_2 & \cdots & y_{n-2} & x_{n-1} & x_n \\ y_1 & y_2 & \cdots & x_{n-2} & x_{n-1} & x_n \end{pmatrix}
\begin{pmatrix} y_1 & x_2 & x_3 & \cdots & x_{n-1} & x_n \\ x_1 & x_2 & x_3 & \hdotsfor{2} & x_n \end{pmatrix}.
\end{gather*}

\Art{120}{120}{120. Differentialquotienten von Minoren der Functionaldeterminante}\textit{Differentialquotienten von Minoren der Functionaldeterminante.} Bezeichnen wir die Minoren erster Ordnung von $R$ mit $A_{11} A_{12} \ldots A_{nn}$, dann sind die Minoren der Elemente, welche sich in der $k^{\mathrm{ten}}$ Zeile befinden, dargestellt durch
\[
A_{k1} = \pm \dfrac{\partial R}{\partial\,\dfrac{\partial y_k}{\partial x_1}}, \quad
A_{k2} = \mp \dfrac{\partial R}{\partial\,\dfrac{\partial y_k}{\partial x_2}}, \quad \ldots, \quad
A_{kn} = \pm \dfrac{\partial R}{\partial\,\dfrac{\partial y_k}{\partial x_n}}.
\]
Bildet man nun für jeden solchen Minor $A_{ki}$ den dem Index $i$ entsprechenden Differentialquotienten nach $x_i$: $\dfrac{\partial A_{ki}}{\partial x_i}$, so existirt der Satz:

\glqq Die Summe der partiellen Differentialquotienten
\[
\frac{\partial A_{ki}}{\partial x_i}, \quad i = 1, 2 \ldots n,
\]
ist identisch Null.\grqq{} Der Beweis lässt sich einfach rechnerisch führen\GNote{In der Invariantentheorie würde dieser Satz selbstverständlich erscheinen. Denn da dort die Functionaldeterminante symbolisch dargestellt ist durch
\[
R = (abc \ldots q)\, a_x^{n-1} b_x^{m-1} \cdots q_x^{s-1},
\]
so würde die Summe der entsprechenden Differentialquotienten aller Minoren einer Zeile nur den Ausdruck ergeben
\[
\sum \left[ (abc \ldots a)\, a_x^{n-2} b_x^{n-1} \cdots \right],
\]
von dem man aus den Klammerfactoren unmittelbar erkennt, dass er verschwindet. Ist z.\,B. $R = (abc)\, a_x^6 b_x^6 c_x^6$, so ist die Summe der Differentialquotienten aller Minoren der Elemente in der zweiten Zeile (immer von Zahlenfactoren abgesehen)
\[
\begin{aligned}
&- \frac{\partial(a_2 c_3)\, a_x^6 c_x^6}{\partial x_1} + \frac{\partial(a_1 c_3)\, a_x^6 c_x^6}{\partial x_2} - \frac{\partial(a_1 c_2)\, a_x^6 c_x^6}{\partial x_3}\\
&\qquad= -(a_1 a_2 c_3)\, a_x^5 c_x^6 - (c_1 a_2 c_3)\, a_x^6 c_x^5.
\end{aligned}
\]
In dem Ausdruck rechts ist aber jedes Glied Null, da die Determinanten $(a_1 a_2 c_3)$, $(c_1 a_2 c_3)$ gleiche Zeilen enthalten.}. Der Minor $A_{ik}$ ist eine Determinante von $(n-1)$ Colonnen und $(n-1)$ Zeilen, und in jedem Elemente $\dfrac{\partial y_l}{\partial x_m}$ derselben tritt im All\Folio{128}gemeinen noch $x_i$ auf. Wir differenziren also die Determinante $A_{ki}$ nach jedem ihrer Elemente und multipliciren jedesmal mit dem Differentialquotienten dieses Elementes nach $x_i$. Das Resultat ist dargestellt durch
\[
\frac{\partial A_{ki}}{\partial x_i} = \sum_{l,m} \frac{\partial A_{ki}}{\partial\left(\dfrac{\partial y_l}{\partial x_m}\right)} \cdot \frac{\partial^2 y_l}{\partial x_i \partial x_m} = \sum_{l,m} A_{\GInd{k\,l}{ i\,m}} \cdot \frac{\partial^2 y_l}{\partial x_i \partial x_m}.
\]
Geben wir nun dem Index $i$ alle Werthe von 1 bis $n$ und addiren die so erhaltenen Relationen, so gelangen wir zur Gleichung
\[
\sum_{i=1}^{i=n} \frac{\partial A_{ki}}{\partial x_i} = \sum_{i,l,m} A_{\GInd{k\,l}{ i\,m}} \frac{\partial^2 y_l}{\partial x_i \partial x_m}.
\]
Je zwei Glieder der Summe rechts sind aber bekanntlich gleich und entgegengesetzt; denn es ist $A_{\GInd{k\,l}{ i\,m}} = -A_{\GInd{k\,l}{ m\,i}}$ (vgl. Nr.~\XR{49}); die rechte Seite verschwindet demnach; also auch die linke Seite dieser Gleichung.

\Art{121}{121}{121. Die Functionaldeterminante eines Systemes von Functionen y, zwischen denen eine Relation besteht, verschwindet}\textit{Die Functionaldeterminante eines Systemes von Functionen $y$, zwischen denen eine Relation besteht, verschwindet.} Wenn $n$ Functionen $y_i$ von $n$ unabhängigen Variabeln $x_i$ gegeben sind, so kann man sich die Aufgabe stellen, $(n-1)$ der Grössen $x_i$ der Reihe nach zu eliminiren, etwa $x_1$ bis $x_{n-1}$, d.\,h. also eine der Functionen, etwa $y_1$, durch die übrigen $y_2 y_3 \ldots y_n$ und die Veränderliche $x_n$ darzustellen. Dabei kann der Fall eintreten, dass bei diesem Eliminationsprocess sich zugleich die $n^{\mathrm{te}}$ Veränderliche $x_n$ mit hinweghebt, d.\,h. dass sich $y_1$ darstellen lässt in Function der übrigen Grössen $y_2 y_3 \ldots y_n$ allein, etwa in der Form
\weq{1}{y_1 = F(y_i).}
Es besteht alsdann in diesem Falle eine Relation zwischen den Functionen $y$, die wir mit
\weq{2}{\Theta(y) = y_1 - F(y_2 y_3 \cdots y_n) = 0}
bezeichnen wollen. Wir können dann den Satz beweisen: \glqq Besteht zwischen den $n$ Functionen $y$ eine Relation $\Theta(y) = 0$, so ist ihre Functionaldeterminante $R$ identisch Null.\grqq{} Es möge dabei erwähnt sein, dass die Relation $\Theta(y) = 0$ als Function der Grössen $y$ keineswegs eine Identität ist, wie schon aus der Art und Weise hervorgeht, auf welcher wir zu ihr gelangt sind.

\Art{122}{122}{122. Beweis des Satzes}\textit{Beweis des Satzes.} Um nun den Satz zu beweisen, denken wir uns die Veränderlichen $y_i$ durch ihre Functionen $f_i(x)$ ersetzt;
\Folio{129}die entstehende Relation in $x_i$ ist aber dann identisch null, und daher auch alle ihre partiellen Differentialquotienten
\[
\frac{\partial \Theta}{\partial x_1} = 0, \quad \frac{\partial \Theta}{\partial x_2} = 0, \quad \cdots \frac{\partial \Theta}{\partial x_n} = 0.
\]
Dieselben geben also, da die Grössen $x_i$ nur in Functionen $y_i$ auftreten, Veranlassung zu den $n$ Relationen:
\[
\begin{array}{@{}l@{}}
\dfrac{\partial \Theta}{\partial y_1} \cdot \dfrac{\partial y_1}{\partial x_1} + \dfrac{\partial \Theta}{\partial y_2} \cdot \dfrac{\partial y_2}{\partial x_1} + \cdots \dfrac{\partial \Theta}{\partial y_n} \cdot \dfrac{\partial y_n}{\partial x_1} = 0 \\[2ex]
\dfrac{\partial \Theta}{\partial y_1} \cdot \dfrac{\partial y_1}{\partial x_2} + \dfrac{\partial \Theta}{\partial y_2} \cdot \dfrac{\partial y_2}{\partial x_2} + \cdots \dfrac{\partial \Theta}{\partial y_n} \cdot \dfrac{\partial y_n}{\partial x_2} = 0 \\[9pt]
\hdotsfor{1} \\[9pt]
\dfrac{\partial \Theta}{\partial y_1} \cdot \dfrac{\partial y_1}{\partial x_n} + \dfrac{\partial \Theta}{\partial y_2} \cdot \dfrac{\partial y_2}{\partial x_n} + \cdots \dfrac{\partial \Theta}{\partial y_n} \cdot \dfrac{\partial y_n}{\partial x_n} = 0.
\end{array}
\]
Wir können dieselben als $n$ homogene Gleichungen mit $n$ Unbekannten $\dfrac{\partial \Theta}{\partial y_k}$ betrachten; dann ist das Werthsystem, das diese Gleichungen befriedigt (nach Nr.~\XR{97}) dargestellt durch
\[
R \cdot \frac{\partial \Theta}{\partial y_k} = 0.
\]
Da nun aber die Grössen $\dfrac{\partial \Theta}{\partial y_k}$ nicht sämmtlich verschwinden können, — es ist ja beispielsweise $\dfrac{\partial \Theta}{\partial y_1} = 1$ wegen der Relation (1) — so muss der andere Factor verschwinden; d.\,h. in diesem Fall ist $R = 0$.

\Art{123}{123}{123. Umkehrung}\textit{Umkehrung.} Ist nun von vornherein die Functionaldeterminante $R$ identisch Null, so ist es immer möglich, bei geeignetem Vorgehen aus den Functionen $y_i$ alle Grössen $x$ zu eliminiren, d.\,h. in diesem Falle existirt eine Relation $\Theta(y) = 0$.

Um den Satz zu beweisen nehmen wir an, dass dessen Richtigkeit für $(n-1)$ Functionen von $(n-1)$ Variabeln bereits dargethan sei, und haben nur zu zeigen, dass er dann auch für $n$ Functionen mit $n$ Variabeln giltig ist. Denn für eine Function $y$ mit einer Variabeln $x$ ist er evident, da aus $\dfrac{\partial f}{\partial x} = 0$, $y = c$ hervorgeht.

Wir unterscheiden hierbei zwei Fälle, indem wir zunächst annehmen, dass neben $R = 0$ nicht zugleich alle Minoren erster Ordnung verschwinden sollen, dass also etwa
\[
\FolioM{130}A_{nn} = \begin{pmatrix} y_1 & y_2 & \cdots & y_{n-1} \\ x_1 & x_2 & \cdots & x_{n-1} \end{pmatrix} \gtrless 0
\]
sei. Benutzen wir alsdann den in Nr.~\XR{117} aufgestellten Productsatz, so ist, weil wir $A_{nn}$ auch darstellen können durch
\[
A_{nn} = \begin{pmatrix} y_1 & y_2 & \cdots & y_{n-1} & x_n \\ x_1 & x_2 & \cdots & x_{n-1} & x_n \end{pmatrix}
\]
die Functionaldeterminante $R$ gegeben durch
\[
\begin{pmatrix} y_1 & y_2 & y_3 & \cdots & y_n \\ x_1 & x_2 & x_3 & \cdots & x_n \end{pmatrix}
= \begin{pmatrix} y_1 & y_2 & \cdots & y_{n-1} & x_n \\ x_1 & x_2 & \cdots & x_{n-1} & x_n \end{pmatrix}
\begin{pmatrix} y_1 & y_2 & y_3 & \cdots & y_{n-1} & y_n \\ y_1 & y_2 & \hdotsfor{2} & y_{n-1} & x_n \end{pmatrix}.
\]
Nun ist die linke Seite nach Voraussetzung gleich Null, der erste Factor rechts dagegen nach Voraussetzung von Null verschieden. Daher muss nothwendig der zweite Factor verschwinden. Derselbe aber ist nichts anderes als der Differentialquotient von $y_n$ nach $x_n$, wobei $y_n$ gemäss der Bedeutung unserer Schreibweise als Function von
\[
y_1 y_2 \ldots y_{n-1} x_n
\]
zu betrachten ist. Wenn aber dieser Differentialquotient
\[
\frac{\partial y_n}{\partial x_n} = 0
\]
sein soll, dann kann $y_n$ nicht mehr abhängig sein von $x_n$, d.\,h. $y_n$ ist eine Function der übrigen Grössen
\[
y_1 y_2 \ldots y_{n-1}
\]
allein und es existirt somit nothwendig eine Relation zwischen den Grössen $y_i$.

\Art{124}{124}{124. Zweiter Fall}\textit{Zweiter Fall.} Nehmen wir nun an, es verschwinden neben $R = 0$ auch alle ihre Minoren erster Ordnung, deren einer gegeben ist durch
\[
\begin{pmatrix} y_1 & y_2 & \cdots & y_{k-1} & y_{k+1} & \cdots & y_n \\ x_1 & x_2 & \hdotsfor{4} & x_{n-1} \end{pmatrix} = 0.
\]
Dieser Ausdruck stellt aber nichts anderes dar, als eine Functionaldeterminante der $(n-1)$ Functionen $y_i$, die nur von $(n-1)$ der Veränderlichen $x_i$ als abhängig zu betrachten sind. Da unser Satz nach Voraussetzung für diesen Fall gilt, so besteht zwischen den $n-1$ Functionen
\[
y_1 y_2 \ldots y_{k-1} y_{k+1} \ldots y_n
\]
eine Relation, die natürlich auch noch die Grösse $x_n$ enthalten kann. Solche Relationen erhalten wir $n$ an der Zahl je nach der Grösse $y$,
\Folio{131}die wir in der ersten Zeile des symbolischen Ausdruckes unterdrücken. Dieselben können nicht durchwegs identisch gleich sein, da ja jede derselben eine andere Grösse $y$ nicht enthält. Es müssen daher mindestens zwei der Relationen verschiedener Art sein; sie seien
\[ F_1 = 0 \quad \text{und} \quad F_2 = 0. \]
Eliminiren wir aus diesen beiden aber die Grösse $x_n$, so erhalten wir eine einzige Relation $\Theta(y) = 0$, wie behauptet war.

\Art{125}{125}{125. Beispiel}\textit{Beispiel.} Sind $n$ lineare Functionen $y_i$ mit $n$ Unbekannten gegeben
\[ a_{i1} x_1 + a_{i2} x_2 + a_{i3} x_3 + \cdots a_{in} x_n = y_i, \]
so ist nach Nr.~\XR{111}
\[ p_{n+1} x_i = p_i = y_1 A_{i1} + y_2 A_{i2} + \cdots y_n A_{in}. \]
Nun ist $p_{n+1}$ nichts anderes als die Functionaldeterminante der gegebenen Functionen $y_i$; verschwindet sie, so besteht zwischen den gegebenen Functionen die lineare Relation
\[ y_1 A_{i1} + y_2 A_{i2} + \cdots y_n A_{in} = 0 \]
und wir wissen, dass in diesem Falle eine dieser Functionen $y_i$ eine Folge der übrigen ist.

\SecMark{Der grösste gemeinsame Factor}\GSec{10}{Der grösste gemeinsame Factor.}

\Art{126}{126}{126. Euclid'sches Verfahren für zwei ganze Zahlen a und b}\textit{Euclid'sches Verfahren für zwei ganze Zahlen $a$ und $b$.} Wenn zwei Zahlen $a$ und $b$ gegeben sind, $a > b$, so kann man sich die Aufgabe stellen, den \Example{36}grössten gemeinsamen Factor der beiden Zahlen zu bestimmen. Das Euclid'sche Verfahren, diese Aufgabe zu lösen, besteht einfach darin, dieselbe auf leichtere Aufgaben zurückzuführen. Man dividirt nämlich bekanntlich mit $b$ in $a$ und erhält so einestheils einen Quotienten $q$ und anderntheils \Example{60}einen Rest $b_1$, so dass die Beziehung besteht:
\[ a = bq + b_1. \]
Daraus erkennt man, dass jeder gemeinsame Factor — also auch der grösste —, welcher in $a$ und $b$ enthalten ist, auch in $b_1$ enthalten sein muss, d.\,h. dass wir ihn auch ermitteln können, indem wir den grössten gemeinsamen Factor von den beiden kleineren Zahlen $b$ und $b_1$ suchen. Verfahren wir hier auf die gleiche Weise und setzen diese Methode fort, bis wir endlich zu einem Reste $b_\varrho$ gelangen, über welchen hinaus keiner mehr auftritt, also $b_{\varrho+1} = 0$ ist, so erhalten wir $\varrho$ Divisionsgleichungen
\weq{I}{\FolioM{132}
\left\{\begin{array}{l}
a = bq + b_1 \\
b = b_1 q_1 + b_2 \\
b_1 = b_2 q_2 + b_3 \\
b_2 = b_3 q_3 + b_4 \\
\hdotsfor{1} \\
b_{\varrho-2} = b_{\varrho-1} q_{\varrho-1} + b_\varrho.
\end{array}\right.
}
In denselben nehmen die Reste $b_1 b_2 \ldots b_\varrho$ fortwährend ab und der letzte Rest $b_\varrho$ ist der gemeinschaftliche Factor aller vorhergehenden und also insbesondere auch von $a$ und $b$. Man hat dieses Verfahren auch mit dem Namen Kettenbruchsverfahren bezeichnet.

\Art{127}{127}{127. Darstellung der Reste b1 … bϱ als lineare Functionen von a und b}\textit{Darstellung der Reste $b_1 \ldots b_\varrho$ als lineare Functionen von $a$ und $b$.} Der Algorithmus (I) lehrt uns aber, dass die Grössen $b_1 b_2 b_3 \ldots b_\varrho$ sich ausdrücken lassen in der Form:
\weq{II}{ b_\mu = A_\mu a + B_\mu b. }
Der Beweis wird einfach durch Rechnung geführt. Es ist:
\GTag{1)}{b_1 = a - bq = A_1 a + B_1 b,}
wobei:
\begin{gather*}
A_1 = 1, \quad B_1 = -q;\\
b_2 = b - q_1(a - bq) = A_2 a + B_2 b, \tag*{2)}
\end{gather*}
wobei:
\begin{gather*}
A_2 = -q_1, \quad B_2 = +(1 + qq_1);\\
b_3 = (a - bq) - q_2[(b - q_1(a - bq)] = A_3 a + B_3 b, \tag*{3)}
\end{gather*}
wobei:
\begin{gather*}
A_3 = +(1 + q_1q_2), \quad B_3 = -(q + q_2 + qq_1q_2);\\
b_4 = [b - q_1(a - bq)] - q_3[(a - bq) - q_2(b - q_1(a - bq)] = A_4 a + B_4 b, \tag*{4)}
\end{gather*}
wobei:
\[
\begin{aligned}
A_4 &= -(q_1 + q_3 + q_1q_2q_3),\\
B_4 &= +(1 + qq_1 + qq_3 + q_2q_3 + qq_1q_2q_3) \text{ u.\,s.\,w.}
\end{aligned}
\]
Allgemein ist also:
\[ b_\mu = A_\mu a + B_\mu b, \]
wobei für $A_\mu$ und $B_\mu$ die Recursionsformeln gelten:
\[
\begin{aligned}
A_\mu &= A_{\mu-2} - q_{\mu-1} A_{\mu-1}\\
B_\mu &= B_{\mu-2} - q_{\mu-1} B_{\mu-1}.
\end{aligned}
\]
\Folio{133}Man folgert aus der Relation (II) direct, dass jeder gemeinsame Factor von $a$ und $b$ auch Factor des Restes $b_\mu$ ist. Denkt man sich mit demselben die Relation (II) dividirt, also $a$ und $b$ relativ prim zu einander, so kann man sie leicht direct beweisen mit Hilfe zweier einfacher Sätze der Lehre von den \Example{44}Kettenbrüchen. Sind nämlich $\frac{\beta_\mu}{\alpha_\mu}$ die \Example{51}Näherungswerthe des Bruches $\frac{b}{a}$, so ist nach bekannten Sätzen:
\begin{gather*}
\frac{b}{a} = \frac{\beta_\mu b_{\mu-1} + \beta_{\mu-1} b_\mu}{\alpha_\mu b_{\mu-1} + \alpha_{\mu-1} b_\mu}; \tag{1}\\
\alpha_\mu \beta_{\mu-1} - \alpha_{\mu-1} \beta_\mu = (-1)^\mu. \tag{2}
\end{gather*}
Subtrahirt man von Gleichung (1) $\frac{\beta_\mu}{\alpha_\mu}$ auf beiden Seiten, so ergiebt sich nach leichter Umformung mit Hilfe der Relation (2)
\weq{III}{ (-1)^\mu \cdot b_\mu = -\beta_\mu a + \alpha_\mu b, }
eine Relation, die direct mit (II) übereinstimmt und woraus man erkennt, dass die Coefficienten $A_\mu$ und $B_\mu$ nichts anderes sind als der Zähler und Nenner (absolut genommen) des $\mu^{\mathrm{ten}}$ Näherungswerthes von $\frac{b}{a}$.

\Art{128}{128}{128. Grösster gemeinschaftlicher Theiler zweier Functionen f(x) und φ(x)}\textit{Grösster gemeinschaftlicher Theiler zweier Functionen $f\GDeg{m}{x}$ und $\varphi\GDeg{n}{x}$.} Ganz in derselben Weise wie vorhin der Theiler zweier Zahlen ermittelt wurde, kann man verfahren, um den grössten gemeinschaftlichen Theiler zweier Functionen $f\GDeg{m}{x}$ und $\varphi\GDeg{n}{x}$ zu bestimmen.
Sei
\[
\left.\begin{aligned}
f\GDeg{m}{x} &= a_0 x^m + a_1 x^{m-1} + a_2 x^{m-2} + \cdots a_m \\
\varphi\GDeg{n}{x} &= b_0 x^n + b_1 x^{n-1} + b_2 x^{n-2} + \cdots b_n
\end{aligned}\right\} \quad m > n,
\]
wobei also der Index über der Variabeln hier wie im Folgenden stets den Grad der betreffenden Function in $x$ bedeuten soll und $a_m$ und $b_n$ von Null verschieden sind. — Dividiren wir $f(x)$ durch $\varphi(x)$, mit dem entstehenden Rest $f_1$ wieder in $\varphi$, mit dem weitern Rest $f_2$ in $f_1$ u.\,s.\,w., dann entstehen wieder eine Reihe von Divisionsgleichungen wie vorhin. Dabei wollen wir jene Grössen erst als Reste definiren, in denen der Coefficient der höchsten Potenz von $x$ die Zahl 1 ist, und ferner wollen wir zunächst alle Coefficienten $a_i$ und $b_i$ als Variable ansehen; dann
\Folio{134}ist jeder folgende Rest immer um einen Grad niedriger als der vorhergehende.

Unsere Divisionsgleichungen werden demnach:
\[
\begin{array}{@{}l@{}}
f\GDeg{m}{x} = q\GDeg{m-n}{x}\, \varphi\GDeg{n}{x} + c_1 f_1\GDeg{n-1}{x}\\[1ex]
\varphi\GDeg{n}{x} = q_1\GDeg{1}{x}\, f_1\GDeg{n-1}{x} + c_2 f_2\GDeg{n-2}{x}\\[1ex]
f_1\GDeg{n-1}{x} = q_2\GDeg{1}{x}\, f_2\GDeg{n-2}{x} + c_3 f_3\GDeg{n-3}{x}\\[1ex]
f_2\GDeg{n-2}{x} = q_3\GDeg{1}{x}\, f_3\GDeg{n-3}{x} + c_4 f_4\GDeg{n-4}{x}\\
\hdotsfor{1}\\[1ex]
f_{n-3}\GDeg{3}{x} = q_{n-2}\GDeg{1}{x}\, f_{n-2}\GDeg{2}{x} + c_{n-1} f_{n-1}\GDeg{1}{x}\\[1ex]
f_{n-2}\GDeg{2}{x} = q_{n-1}\GDeg{1}{x}\, f_{n-1}\GDeg{1}{x} + c_n f_n\GDeg{0}{x},
\end{array}
\]
wobei
\[ f_n\GDeg{0}{x} = 1 \]
und die Constanten $c_1 c_2 \ldots c_n$ davon herrühren, dass der Coefficient der höchsten Potenz jedes Restes gleich 1 genommen wurde. Wir wollen nun wieder aus diesen Divisionsgleichungen die Reste $f_1$ bis $f_n$ in der Form darstellen
\weq{I}{ f_\mu\GDeg{n-\mu}{x} = A_\mu\GDeg{\mu-1}{x}\, f\GDeg{m}{x} + B_\mu\GDeg{m-n+\mu-1}{x}\, \varphi\GDeg{n}{x}. }
Es ist:
\weq{1}{ f_1\GDeg{n-1}{x} = \frac{1}{c_1}\left\{ f\GDeg{m}{x} - q\GDeg{m-n}{x}\varphi\GDeg{n}{x} \right\} = A_1\GDeg{0}{x}\,f\GDeg{m}{x} + B_1\GDeg{m-n}{x}\,\varphi\GDeg{n}{x}, }
wobei
\begin{gather*}
A_1\GDeg{0}{x} = +\frac{1}{c_1}, \quad B_1\GDeg{n-m}{x} = -\frac{q\GDeg{m-n}{x}}{c_1};\\
\begin{aligned}
f_2\GDeg{n-2}{x} &= \frac{1}{c_2}\left\{ \varphi\GDeg{n}{x} - q_1\GDeg{1}{x}\left[ A_1\GDeg{0}{x}f\GDeg{m}{x} + B_1\GDeg{m-n}{x}\varphi\GDeg{n}{x} \right] \right\}\\
&= A_2\GDeg{1}{x}\,f\GDeg{m}{x} + B_2\GDeg{m-n+1}{x}\,\varphi\GDeg{n}{x},
\end{aligned} \tag{2}
\end{gather*}
wobei
\begin{gather*}
A_2\GDeg{1}{x} = -\frac{1}{c_1c_2}\cdot q_1\GDeg{1}{x}, \quad B_2\GDeg{m-n+1}{x} = +\frac{1}{c_1c_2}\left( c_1 + q\GDeg{m-n}{x}q_1\GDeg{1}{x} \right);\\
\begin{aligned}
f_3\GDeg{n-3}{x} &= \frac{1}{c_3}\left\{ f_1\GDeg{n-1}{x} - q_2\GDeg{1}{x}\left[ A_2\GDeg{1}{x}f\GDeg{m}{x} + B_2\GDeg{m-n+1}{x}\varphi\GDeg{n}{x} \right] \right\}\\
&= \frac{1}{c_3}\Bigl\{ A_1\GDeg{0}{x}f\GDeg{m}{x} + B_1\GDeg{m-n}{x}\varphi(x) - q_2\GDeg{1}{x}A_2\GDeg{1}{x}f\GDeg{m}{x}\\
&\qquad\quad - q_2\GDeg{1}{x}B_2\GDeg{m-n+1}{x}\varphi\GDeg{n}{x} \Bigr\} = A_3\GDeg{2}{x}f\GDeg{m}{x} + B_3\GDeg{m-n+2}{x}\varphi\GDeg{n}{x},
\end{aligned} \tag{3}
\end{gather*}
\Folio{135}wobei
\[
\begin{aligned}
A_3\GDeg{2}{x} &= \frac{1}{c_3}\left[ A_1\GDeg{0}{x} - q_2\GDeg{1}{x}A_2\GDeg{1}{x} \right] = +\frac{1}{c_1c_2c_3}\left[ c_2 + q_1\GDeg{1}{x}q_2\GDeg{1}{x} \right],\\
B_3\GDeg{2}{x} &= \frac{1}{c_3}\left[ B_1\GDeg{m-n}{x} - q_2\GDeg{1}{x}B_2\GDeg{m-n+1}{x} \right]\\
&= -\frac{1}{c_1c_2c_3}\left[ c_2q\GDeg{m-n}{x} + c_1q_2\GDeg{1}{x} + q\GDeg{n-m}{x}q_1\GDeg{1}{x}q_2\GDeg{1}{x} \right] \text{u.\,s.\,w.}
\end{aligned}
\]
Man sieht hieraus, dass die Grössen $A_\mu(x)$ und $B_\mu(x)$ sich wieder
durch die Recursionsformeln darstellen lassen:
\[
\begin{aligned}
A_\mu\GDeg{\mu-1}{x} &= \frac{1}{c_\mu}\left\{ A_{\mu-2}\GDeg{\mu-3}{x} - q_{\mu-1}\GDeg{1}{x}A_{\mu-1}\GDeg{\mu-2}{x} \right\}\\
B_\mu\GDeg{m-n+\mu-1}{x} &= \frac{1}{c_\mu}\left\{ B_{\mu-2}\GDeg{m-n+\mu-3}{x} - q_{\mu-1}\GDeg{1}{x}B_{\mu-1}\GDeg{m-n+\mu-2}{x} \right\}.
\end{aligned}
\]
Insbesondere erhalten wir als Ausdruck des letzten Restes
\weq{$n$}{f_n\GDeg{0}{x} = 1 = A_n\GDeg{n-1}{x}f\GDeg{m}{x} + B_n\GDeg{m-1}{x}\varphi\GDeg{n}{x}.}

\Art{129}{129}{129. Exposition der hier zu lösenden Aufgaben}\textit{Exposition der hier zu lösenden Aufgaben.} Die rechte Seite
der Gleichungen (1) bis ($n$) ist stets eine ganze Function der $x$, ebenso
wie die linke; dagegen ist sie als Function der Coefficienten betrachtet
im Allgemeinen eine gebrochene Function derselben, so lange $a_i$ und $b_i$
variabel sind. Bezeichnen wir in dem Ausdrucke für $f_\mu\GDeg{n-\mu}{x}$ den Hauptnenner der ganzen rechten Seite mit $D_{n-\mu}$, so können wir die
Gleichung (I) in Nr.~\XR{128} auch schreiben
\weq{II}{D_{n-\mu}f_\mu\GDeg{n-\mu}{x} = \overline{A}_\mu\GDeg{\mu-1}{x}f\GDeg{m}{x} + \overline{B}_\mu\GDeg{m-n+\mu-1}{x}\varphi\GDeg{n}{x},}
wo nun $\overline{A}_\mu$ und $\overline{B}_\mu$ andere Functionen der Grössen $a$ und $b$ sind,
also vorhin $A_\mu$ und $B_\mu$. In dieser Relation (II) sind aber nun sowohl
$D_{n-\mu}f\GDeg{n-\mu}{x}$, als auch $\overline{A}_\mu$, $\overline{B}_\mu$, $f(x)$ und $\varphi(x)$ ganze Functionen der
Coefficienten wie der Variabeln. Der Nenner $D_{n-\mu}$ kann verschwinden;
in diesem Falle tritt überhaupt kein Rest vom Grade $n-\mu$ in $x$ auf,
\Folio{136}sondern es folgt auf den Rest vom Grade $n-\mu+1$ ein Rest vom
Grade $n-\mu-1$, oder von noch niedrigerem Grade, wie wir sogleich
auch noch ausführlicher sehen werden. Ist dagegen der Nenner
$D_{n-\mu} \gtrless 0$, so können wir uns die Aufgabe stellen, den zugehörigen
Rest $f_\mu$, oder vielmehr das Product $D_\mu \cdot f_\mu$ zu bestimmen.

Es kann ferner eintreten, dass alle Nenner vom letzten $D_0$ an
gerechnet bis zum $\nu^{\mathrm{ten}}$ $D_{n-\nu+1}$ verschwinden, $D_{n-\nu}$ aber nicht; dann
verschwinden nach dem eben Erwähnten auch alle Reste
\[
f_n, f_{n-1}\cdots f_{n-\nu+1}.
\]
Der erste nicht verschwindende Rest ist $f_{n-\nu}$ vom Grade $\nu$ in $x$, und
dieser ist nothwendig der grösste gemeinsame Factor von $f\GDeg{m}{x}$ und
$\varphi\GDeg{n}{x}$. Daraus erkennt man: Es sind $\nu$ Bedingungen nöthig
\[
D_0 = 0, \quad D_1 = 0, \quad D_2 = 0 \cdots, \quad D_{n-\nu+1} = 0,
\]
damit $f$ und $\varphi$ einen gemeinsamen Factor vom Grade $\nu$ in $x$ besitzen
und dieser gemeinsame Factor ist der letzte Rest, der nicht verschwindet.

Wir haben also hier zwei Aufgaben zu lösen: einmal die Bedingungen aufzustellen, dass ein gemeinsamer Factor vom Grade $\nu$
vorhanden ist; sodann, diesen Factor selbst zu ermitteln.

\Art{130}{130}{130. Berechnung von D0}\textit{Berechnung von $D_0$.} Um zur Lösung der ersten Aufgabe zu
gelangen, berechnen wir zuerst
\[
D_0 = D_0f_n\GDeg{0}{x},
\]
indem wir dabei die Identität benutzen
\weq{I}{1 = A_n\GDeg{n-1}{x}f\GDeg{m}{x} + B_n\GDeg{m-1}{x}\varphi\GDeg{n}{x}.}
Wir folgen hierbei ganz den Entwicklungen der diesbezüglichen Arbeit
Nöther's, veröffentlicht in Faà di Bruno's Einleitung zur Invariantentheorie pag.\ 58 (deutsche Uebersetzung von Walter. Teubner 1881).
Die Bestimmung von $A_n$ und $B_n$, welche wir als Functionen vom
Grade $n-1$, bezw. $m-1$ darstellen können durch
\[
\begin{aligned}
A_n &= p_0 x^{n-1} + p_1 x^{n-2} + \cdots + p_{n-1}\\
B_n &= q_0 x^{m-1} + q_1 x^{m-2} + \cdots + q_{n-1}
\end{aligned}
\]
geschieht aus der Identität (I) durch Coefficientenvergleichung. Man
erhält aus ihr für die $m+n$ Unbekannten
\[
p_0, p_1, \cdots p_{n-1}, \quad q_0, q_1 \cdots q_{m-1}
\]
die $m+n$ linearen Gleichungen:
\weq{II}{\FolioM{137}
\left\{
\begin{array}{l}
0 = a_0 p_0 \GDots + b_0 q_0\\
0 = a_1 p_0 + a_0 p_1 \GDots + b_1 q_0 + b_0 q_1\\
0 = a_2 p_0 + a_1 p_1 + a_0 p_2 \GDots + b_2 q_0 + b_1 q_1 + b_2 q_2\\
\hdotsfor{1}\\
0 = a_n p_0 + a_{n-1} p_1 + \GDots\\
\hfill \cdots + b_n q_0 + b_{n-1} q_1 + b_{n-2} q_2\cdots + b_{n-m+1} q_{m-1}\\
0 = a_{n+1} p_0 + a_n p_1 + \GDots\\
\hfill {}+ b_n q_1 + b_{n-1} q_2 \cdots + b_{n-m+2} q_{m-1}\\
\hdotsfor{1}\\
0 = a_m p_0 + a_{m-1} p_1 + \cdots + a_{m-n+2} p_{n-2} + a_{m-n+1} p_{n-1}\\
\hfill {}+ b_n q_{m-n} + b_{n-1} q_{m-n+1}\cdots\\
0 = \hfill a_m p_1 + \cdots + a_{m-n+3} p_{n-2} + a_{m-n+2} p_{n-1}\\
\hfill {}+ b_n q_{m-n+1} + b_{n-1} q_{m-n+2}\cdots\\
\hdotsfor{1}\\
0 = \hfill a_m p_{n-2} + a_{m-1} p_{n-1}\\
\hfill {}+ b_n q_{m-2} + b_{n-1} q_{m-1}\\
1 = \hfill a_m p_{n-1}\\
\hfill {}+ b_n q_{m-1}
\end{array}
\right.
}
Löst man diese Gleichungen nach $p_i$ und $q_i$ auf, so haben die Werthe
von $p_i$ und $q_i$ durchwegs den Nenner:
\[
D_0 = \begin{vmatrix}
a_0 & 0 & 0 & \ldots & b_0 & 0 & 0 & 0 & \ldots & 0\\
a_1 & a_0 & 0 & \ldots & b_1 & b_0 & 0 & 0 & \ldots & 0\\
a_2 & a_1 & a_0 & \ldots & b_2 & b_1 & b_0 & 0 & \ldots & 0\\
\hdotsfor{10}\\
\hdotsfor{4} & b_n & b_{n-1} & b_{n-2} & \hdotsfor{3}\\
\hdotsfor{4} & 0 & b_n & b_{n-1} & \hdotsfor{3}\\
a_m & a_{m-1} & a_{m-2} & \ldots & 0 & 0 & b_n & \hdotsfor{3}\\
0 & a_m & a_{m-1} & \ldots & 0 & 0 & 0 & \hdotsfor{3}\\
0 & 0 & a_m & \ldots & 0 & 0 & 0 & \hdotsfor{3}\\
\hdotsfor{9} & b_{n-1}\\
\hdotsfor{10}\\
0 & 0 & 0 & \ldots & a_m & 0 & 0 & \hdotsfor{2} & b_n
\end{vmatrix}.
\]
\Folio{138}Transponirt man diese Determinante, so erhält man
\[
D_0 = \begin{vmatrix}
a_0 & a_1 & a_2 & \ldots & a_m & 0 & 0 & \hdotsfor{2} & 0\\
0 & a_0 & a_1 & \hdotsfor{2} & a_m & 0 & \hdotsfor{2} & 0\\
0 & 0 & a_0 & \hdotsfor{6} & 0\\
\hdotsfor{10}\\
0 & \hdotsfor{3} & a_0 & a_1 & a_2 & a_3 & \ldots & a_m\\
b_0 & b_1 & b_2 & \hdotsfor{2} & b_n & 0 & 0 & \ldots & 0\\
0 & b_0 & b_1 & \hdotsfor{3} & b_n & 0 & \ldots & 0\\
0 & 0 & b_0 & \hdotsfor{4} & b & \ldots & 0\\
\hdotsfor{10}\\
0 & 0 & \hdotsfor{4} & b_0 & b_1 & \ldots & b_n
\end{vmatrix} = R_{f,\varphi}.
\]

\Art{131}{131}{131. Definition der Resultante von f(x) und φ(x)}\textit{Definition der Resultante von $f(x)$ und $\varphi(x)$.} Dieser Nenner
kann im Allgemeinen nicht verschwinden, wenn die Identität (I) Nr.~\XR{130}
besteht, da ja sonst nicht die Gleichungen (II) Nr.~\XR{130} zusammen
existiren könnten (vergleiche Nr.~\XR{112}), die aus dieser Identität hervorgehen. Wir nennen diese Determinante $D_0$ \glqq die Resultante\grqq{} der beiden
Functionen $f(x)$ und $\varphi(x)$ und bezeichnen sie als solche mit $R_{f,\varphi}$.
Sie ist eine ganze Function der Coefficienten und offenbar auch homogen
sowohl in $a_i$ als $b_i$, und zwar in $a_i$ vom Grade $n$, in $b_i$ vom Grade $m$,
wie man aus der Anzahl der Zeilen in $D_0$ erkennt, die einestheils die
Elemente $a_i$, anderntheils die Elemente $b_i$ enthalten.

Ersetzt man in der Identität (I) alle Coefficienten $p$ und $q$ von
$A_n$ und $B_n$ durch jene Werthe, welche sich aus dem System (II) Nr.~\XR{130}
von linearen Gleichungen ergeben und multiplicirt mit dem Nenner
aller dieser Coefficienten die Identität, so erhält man die andere Form
derselben:
\[
D_0 = \overline{A}_n\GDeg{n-1}{x}f\GDeg{m}{x} + \overline{B}_n\GDeg{m-1}{x}\varphi(x) = R_{f,\varphi}.
\]
Diese Identität kann man auch direct aus der Determinante $R_{f,\varphi}$ selbst
herleiten, wenn man in dieser Determinante die erste Colonne mit
$x^{n-m-1}$, die zweite mit $x^{n-m-2}$ u.\,s.\,w. sich multiplicirt denkt und
zur letzten addirt. Es wird dann:
\[
R_{f,\varphi} = \begin{vmatrix}
a_0 & a_1 & a_2 & \hdotsfor{2} & x^{n-1}\cdot f(x)\\
0 & a_1 & a_2 & \hdotsfor{2} & x^{n-2}\cdot f(x)\\
\hdotsfor{6}\\
0 & 0 & \hdotsfor{2} & a_{m-1}, & f(x)\\
b_0 & b_1 & b_2 & \hdotsfor{2} & x^{m-1}\,\varphi(x)\\
0 & b_1 & b_2 & \hdotsfor{2} & x^{m-2}\,\varphi(x)\\
\hdotsfor{6}\\
\hdotsfor{4} & b_{n-1}, & \varphi(x)
\end{vmatrix}.
\]
\Folio{139}Entwickelt man diese Determinante nach der letzten Colonne, so erhält man gerade
\[
\begin{aligned}
R_{f,\varphi} = f\GDeg{m}{x}&\left\{\bar p_0 x^{n-1}+\bar p_1 x^{n-2}\cdots \bar p_{n-1}\right\}\\
&\qquad{}+ \varphi\GDeg{m}{x}\left\{\bar q_0 x^{m-1}+\bar q_1 x^{m-2}+\cdots \bar q_{m-1}\right\}
\end{aligned}
\]
oder
\[
R_{f,\varphi} = \bar A_n\GDeg{n-1}{x}\,f\GDeg{m}{x} + \bar B_n\GDeg{m-1}{x}\cdot \varphi\GDeg{n}{x}.
\]
Sind die Coefficienten $a_i$ und $b_i$ so beschaffen, dass $D_0$ identisch verschwindet, dann wird diese Identität
\[
0 = \bar A_n\GDeg{n-1}{x}\,f\GDeg{m}{x} + \bar B_n\GDeg{m-1}{x}\,\varphi\GDeg{n}{x}.
\]
Die Functionen $f$ und $\varphi$ haben alsdann einen gemeinschaftlichen linearen Factor $f_{n-1}$, vorausgesetzt dass — wie wir gleich noch eingehender untersuchen werden — $D_1$ nicht verschwindet.

\Art{132}{132}{132. Berechnung von D1}\textit{Berechnung von $D_1$.} Unsere nächste Aufgabe ist, den Nenner $D_1$ zu berechnen. Wir benutzen dazu wiederum die Identität (I) Nr.~\XR{128}, indem wir dort $n-1$ für $\mu$ substituiren; man erhält
\weq{II}{f_{n-1}\GDeg{1}{x} = A_{n-1}\GDeg{n-2}{x}\,f\GDeg{m}{x} + B_{n-1}\GDeg{m-2}{x}\,\varphi\GDeg{n}{x} = x + r.}
Die Functionen $A_{n-1}$, $B_{n-1}$ kann man in der Form annehmen:
\[
\begin{aligned}
A_{n-1} &= p_0 x^{n-2} + p_1 x^{n-3}\cdots + p_{n-2}\\
B_{n-1} &= q_0 x^{m-2} + q_1 x^{m-3}\cdots + q_{m-2}.
\end{aligned}
\]
Vergleicht man zunächst auf beiden Seiten die Coefficienten von $x^{m+n-2}$, $x^{m+n-3}\ldots$ bis herab zu $x^2$, so erhält man für die $m+n-2$ Unbekannten:
\[
p_0\ p_1\ p_2 \cdots p_{n-2},\ q_0,\ q_1 \cdots q_{m-2}
\]
$(m+n-3)$ lineare und homogene Gleichungen:
\weq{I}{
\left\{\begin{array}{l}
a_0p_0 \hfill {}+ b_0q_0 = 0\\
a_1p_0 + a_0p_1 \hfill {}+ b_1q_0 + b_1q_1 = 0\\
a_2p_0 + a_1p_1 + a_0p_2 \hfill {}+ b_2q_0 + b_1q_1 + b_0q_2 = 0\\
\hdotsfor{1}\\
a_mp_0 + a_{m-1}p_1 + \cdots + a_{m-n+2}p_{n-2} + \GDots + b_{m-n+2}q_{n-2} = 0\\
a_mp_1 + \cdots + a_{m-n+3}p_{n-2} + \GDots + b_{m-n+3}q_{n-2} = 0\\
\hdotsfor{1}\\
a_mp_{n-4} + a_{m-1}p_{n-3} + a_{m-2}p_{n-2} + b_nq_{n-4} + b_{n-1}q_{n-3} + b_{n-2}q_{n-2} = 0,
\end{array}\right.
}
\Folio{140}Hiezu tritt noch als weitere Gleichung jene, welche man durch Comparation des Coefficienten der ersten Potenz von $x$ in der Identität (II) gewinnt, d.\,i.
\weq{2}{1 = a_m\,p_{n-3} + a_{m-1}\,p_{n-2} + b_n\,q_{m-3} + b_{n-1}\,q_{n-2}.}
Beide Systeme zusammen liefern $(m+n-2)$ Gleichungen mit $m+n-2$ Unbekannten $p_i$ und $q_i$; die letzteren ergeben sich also aus ihnen in Bruchform mit dem gemeinsamen Nenner
\[
D_1 = \begin{vmatrix}
a_0 & a_1 & a_2 & \ldots & a_m & 0 & \hdotsfor{2} & 0\\
0 & a_0 & a_1 & \hdotsfor{2} & a_m & \hdotsfor{2} & 0\\
0 & 0 & a_0 & \hdotsfor{5} & 0\\
 & \hdotsfor{7} & a_m\\
0 & \hdotsfor{3} & a_0 & a_1 & a_2 & & a_{m-1}\\
b_0 & b_1 & b_2 & \ldots & b_n & 0 & 0 & \ldots & 0\\
0 & b_0 & b_1 & \hdotsfor{2} & b_n & 0 & \ldots & 0\\
0 & 0 & b_0 & \hdotsfor{3} & b_n & \ldots & 0\\
 & \hdotsfor{7} & \\
 & \hdotsfor{7} & b_n\\
0 & \hdotsfor{3} & b_0 & b_1\ b_2 & b_3 & \ldots & b_{n-1}
\end{vmatrix}.
\]
Derselbe ist nichts anderes als eine Unterdeterminante zweiter Ordnung von $D_0$; man erhält sie aus $D_0$, wenn in ihr die zwei letzten Colonnen und die letzte Zeile sowohl der Elemente $a$, als die letzte der Elemente $b$ unterdrückt werden. Die Unbekannten $p_i$ und $q_i$ sind dann, wenn man die Minoren der letzten Colonne in $D_1$ mit
\[
D_{10}\ D_{11} \ldots D_{1,n-2}\ \Delta_{10}\ \Delta_{11} \ldots \Delta_{1,m-2}
\]
bezeichnet, dargestellt durch
\[
p_i = \frac{D_{1i}}{D_1},\quad q_i = \frac{\Delta_{1i}}{D_1}.
\]
Trägt man diese Werthe in die Gleichung ein, welche durch Comparation des Coefficienten von $x^0$ aus der Identität (II) hervorgeht, also in
\weq{3}{r = a_m\,p_{n-2} + b_n\,q_{n-2},}
so erhält man auch den Werth dieser Grösse $r$, woraus hervorgeht, dass sie nur auf eine einzige Art bestimmt werden kann. Der Rest $x + r = f_{n-1}\GDeg{1}{x}$ ist somit eindeutig ermittelt.

\Folio{141}Die Determinante $D_1$ ist jene Grösse, deren Verschwinden ausdrückt, dass kein Rest vom ersten Grade in $x$ existirt. Denn tragen wir in die Identität
\[
f_{n-1}\GDeg{1}{x} = x + r = A_{n-1}\GDeg{n-2}{x}\,f\GDeg{m}{x} + B_{n-1}\GDeg{m-2}{x}\,\varphi\GDeg{n}{x}
\]
die Werthe von $p_i$ und $q_i$ ein und multipliciren mit dem gemeinsamen Nenner $D_1$, so erhalten wir
\[
D_1 \cdot f_{n-1}\GDeg{1}{x} = \bar A_{n-1}\GDeg{n-2}{x}\,f\GDeg{m}{x} + B_{n-1}\GDeg{m-2}{x}\,\varphi\GDeg{n}{x},
\]
woraus die Behauptung direct hervorgeht.

\Art{133}{133}{133. Berechnung von fn-1(x)}\textit{Berechnung von $f_{n-1}\GDeg{1}{x}$.} Verschwinden $D_0$ und $D_1$ gleichzeitig, so besitzen also die beiden Functionen $f(x)$ und $\varphi(x)$ einen gemeinsamen Factor zweiten Grades. Verschwindet nur $D_0$ allein, so existirt, wie schon in Nr.~\XR{130} erwähnt, ein gemeinsamer Factor ersten Grades, der erhalten wird, wenn wir in der Identität (II) Nr.~\XR{132} den Ausdruck auf der rechten Seite in zwei Glieder zusammenfassen, eines mit dem Factor $x^1$, das andere mit dem Factor $x^0$, also diese Identität (II) in der Form schreiben
\[
f_{(n-1)}\GDeg{1}{x} = M \cdot x^1 + N \cdot x^0
\]
und nun in $M$ und $N$ die Grössen $p_i$ und $q_i$ vermöge der Relationen
\[
p_i = \frac{D_{1i}}{D_1},\quad q_i = \frac{\Delta_{1i}}{D_1}
\]
eliminiren.

\Art{134}{134}{134. Berechnung von D2}\textit{Berechnung von $D_2$.} Wir gehen wieder aus von der Identität
\weq{III}{f_{n-2}\GDeg{2}{x} = A_{n-2}\GDeg{n-3}{x}\,f\GDeg{m}{x} + B_{n-2}\GDeg{m-3}{x}\,\varphi\GDeg{n}{x} = x^2 + rx + s}
und vergleichen darin zunächst die Coefficienten von $x^{m+n-1}$, $x^{m+n-2}\ldots$ bis $x^3$, wodurch wir $(m+n-5)$ homogene lineare Gleichungen mit den $m+n-4$ Unbekannten
\[
p_0\ p_1\ p_2 \cdots p_{n-3},\ q_0\ q_1\ q_2 \cdots q_{m-3}
\]
erhalten, nämlich die Gleichungen
\weq{1}{
\left\{\begin{array}{@{}l@{}l@{}}
0 = a_0p_0 & {}+ b_0q_0\\
0 = a_1p_0 + p_1a_0 & {}+ b_1q_0 + b_0q_1\\
0 = a_2p_0 + a_1p_1 + a_0p_2 & {}+ b_2q_0 + b_1q_1 + b_0q_2\\
\hdotsfor{2}\\
0 = a_mp_{n-5} + a_{m-1}p_{n-4} + a_{m-2}p_{n-3} & {}+ b_nq_{n-5} + b_{n-1}q_{n-4} + b_{n-2}q_{n-3}.
\end{array}\right.
}
Hiezu tritt als nächste Gleichung jene, welche durch Comparation der Coefficienten von $x^2$ entsteht, nämlich
\weq{2}{1 = a_m\,p_{n-4} + a_{m-1}\,p_{n-3} + b_n\,q_{n-4} + b_{n-1}\,q_{n-3}.}
\Folio{142}Beide Systeme zusammen geben die nöthige Zahl von Gleichungen, um die Grössen $p_i$ und $q_i$ zu berechnen. Der gemeinsame Nenner aller Werthe $p_i$ und $q_i$ ist die Determinante des Systems (1), nämlich
\[
D_2 = \begin{vmatrix}
a_0 & a_1 & a_2 & \ldots & a_m & 0 & 0\ \ldots & 0\\
 & a_0 & a_1 & \hdotsfor{2} & a_m & \hdotsfor{2}\\
\hdotsfor{8}\\
 & & & & a_0 & a_1 & \ldots & a_{m-2}\\
b_0 & b_1 & b_2 & \ldots & b_n & 0 & \ldots & 0\\
 & b_0 & b_1 & \hdotsfor{2} & b_n & \hdotsfor{2}\\
\hdotsfor{8}\\
 & & & & b_0 & b_1 & \ldots & b_{n-2}
\end{vmatrix},
\]
also ein Minor vierter Ordnung von $D_0$, den man erhält durch Unterdrückung der letzten vier Colonnen einestheils und der letzten Zeilenpaare mit den Elementen $a$ bezw. Elementen $b$ anderntheils.

\Art{135}{135}{135. Berechnung von fn-2(x)}\textit{Berechnung von $f_{n-2}\GDeg{2}{x}$.} Tragen wir die in Function von $a_i$ und $b_i$ berechneten Werthe von $p_i$ und $q_i$ in jene Gleichungen ein, die man durch Comparation der zweiten, ersten und nullten Potenz von $x$ aus der Identität (III) gewinnt, so werden dadurch die Coefficienten $r$ und $s$, und also auch der ganze Rest $f_{n-2}\GDeg{2}{x}$ eindeutig bestimmt. Zu demselben Resultate gelangt man, indem man die rechte Seite der Identität (III) Nr.~\XR{134} in drei Gliedern zusammenfasst, von der Form
\[
f_{n-2}\GDeg{2}{x} = Ax^2 + Bx + C
\]
und in den Coefficienten $A$, $B$ und $C$ die Grössen $p_i$ und $q_i$ eliminirt. Dabei erhält die rechte Seite durchweg den Nenner $D_2$, so dass nach Multiplication mit demselben die Gleichung entsteht
\[
D_2 \cdot f_{n-2}\GDeg{2}{x} = \bar A x^2 + \bar B x + \bar C,
\]
woraus man erkennt, dass mit $D_2 = 0$ auch kein Rest vom zweiten Grade in $x$ auftritt.

Wenn also die Reste $D_0$, $D_1$ und $D_2$ verschwinden, $D_3$ aber von Null verschieden ist, dann haben $f(x)$ und $\varphi(x)$ einen Factor dritten Grades in $x$ gemein.

\Art{136}{136}{136. Verallgemeinerung}\textit{Verallgemeinerung.} Aus den bisherigen Entwicklungen ist das Verfahren, nun zur Aufstellung des Restes vom Grade $\varrho$ in $x$ zu gelangen, leicht abzusehen. Man comparirt in der Identität
\[
f_{n-\varrho}\GDeg{\varrho}{x} = A_{n-\varrho}\GDeg{n-\varrho-1}{x}\,f\GDeg{m}{x} + B_{n-\varrho}\GDeg{m-\varrho-1}{x}\,\varphi\GDeg{n}{x}
\]
\Folio{143}die Coefficienten der $(m+n-\varrho-1)^{\mathrm{ten}}$ bis $\varrho^{\mathrm{ten}}$ Potenz von $x$; das giebt ein erstes Gleichungssystem. Hierzu tritt die Gleichung, die durch Comparation der $\varrho^{\mathrm{ten}}$ Potenz von $x$ selbst entsteht, zusammen $m+n-2\varrho$ Gleichungen mit $m+n-2\varrho$ Unbekannten, die sich sonach daraus berechnen lassen. Ihr gemeinsamer Nenner ist $D_\varrho$, und der Rest vom Grade $\varrho$ geht aus der Identität hervor, indem man die Werthe von $p_i$ und $q_i$ in dieselbe substituirt. Verschwinden alle Determinanten $D_0, D_1 \ldots D_\varrho$, dagegen $D_{\varrho+1}$ nicht, so existirt kein Rest von niedrigerem Grade als dem $(\varrho+1)^{\mathrm{ten}}$, und die beiden Functionen $f$ und $\varphi$ haben einen gemeinsamen Factor $(\varrho+1)^{\mathrm{ten}}$ Grades in $x$. Insbesondere haben wir gesehen, ist $D_0 = 0$ die nothwendige und hinreichende Bedingung, dass beide Functionen überhaupt einen linearen Factor gemein haben.

\Art{137}{137}{137. Beispiel}\textit{Beispiel.} Sei gegeben
\[
\begin{aligned}
f_x &= a_0x^4+a_1x^3+a_2x^2+a_3x+a_4,\\
\varphi_x &= b_0x^3+b_1x^2+b_2x\hphantom{{}^2}+b_3.
\end{aligned}
\]

Wir bestimmen zunächst $D_0$ aus der Identität:
\[
\begin{array}{l}
1 = (p_0x^2+p_1x+p_2)(a_0x^4+a_1x^3+a_2x^2+a_3x+a_4) \\
\hphantom{1} + (q_0x^3+q_1x^2+q_2x+q_3)(b_0x^3+b_1x^2+b_2x+b_3).
\end{array}
\]
Die Coefficientenvergleichung giebt:
\weq{1}{
\left.\begin{array}{@{}l@{}l@{}l@{}l@{}l@{}l@{}l@{}}
0 = a_0p_0 & & & {}+ b_0q_0\\
0 = a_1p_0 & {}+ a_0p_1 & & {}+ b_1q_0 & {}+ b_0q_1\\
0 = a_2p_0 & {}+ a_1p_1 & {}+ a_0p_2 & {}+ b_2q_0 & {}+ b_1q_1 & {}+ b_0q_2\\
0 = a_3p_0 & {}+ a_2p_1 & {}+ a_1p_2 & {}+ b_3q_0 & {}+ b_2q_1 & {}+ b_1q_2 & {}+ b_0q_3\\
0 = a_4p_0 & {}+ a_3p_1 & {}+ a_2p_2 & {}+ & {}+ b_3q_1 & {}+ b_2q_2 & {}+ b_1q_3\\
0 = & {}+ a_4p_1 & {}+ a_3p_2 & {}+ & & {}+ b_3q_2 & {}+ b_2q_3\\
1 = & & {}+ a_4p_2 & {}+ & & & {}+ b_3q_3
\end{array}\right\}.}

Die Determinante des Systems wird, wenn man sie transponirt:
\[
D_0 =
\begin{vmatrix}
a_0 & a_1 & a_2 & a_3 & a_4 & 0 & 0 \\
0 & a_0 & a_1 & a_2 & a_3 & a_4 & 0 \\
0 & 0 & a_0 & a_1 & a_2 & a_3 & a_4 \\
b_0 & b_1 & b_2 & b_3 & 0 & 0 & 0 \\
0 & b_0 & b_1 & b_2 & b_3 & 0 & 0 \\
0 & 0 & b_0 & b_1 & b_2 & b_3 & 0 \\
0 & 0 & 0 & b_0 & b_1 & b_2 & b_3
\end{vmatrix}.
\]
\Folio{144}Ihr Verschwinden drückt aus, dass $f$ und $\varphi$ einen gemeinsamen linearen Factor besitzen.

Ermitteln wir ferner $D_1$ aus der Identität:
\[
\begin{array}{l}
x+r = (p_0x+p_1)(a_0x^4+a_1x^3+a_2x^2+a_3x+a^4) \\
\hphantom{x+r} + (q_0x^2+q_1x+q_2)(b_0x^3+b_1x^2+b_2x+b_4), \end{array}
\]
indem wir zuerst die Coefficienten der Potenzen $x^5, x^4, x^3, x^2, x$ vergleichen, so kommt:
\weq{1}{
\left.\begin{array}{@{}l@{}l@{}l@{}l@{}l@{}}
0 = a_0p_0 & & {}+ b_0q_0 & {}+\\
0 = a_1p_0 & {}+ a_0p_1 & {}+ b_1q_0 & {}+ b_0q_1\\
0 = a_2p_0 & {}+ a_1p_1 & {}+ b_2q_0 & {}+ b_1q_1 & {}+ b_0q_2\\
0 = a_3p_0 & {}+ a_2p_1 & {}+ b_3q_0 & {}+ b_2q_1 & {}+ b_1q_2\\
1 = a_4p_0 & {}+ a_3p_1 & & {}+ b_3q_1 & {}+ b_2q_2
\end{array}\right\}.}
Die Determinante des Systems ist:
\[
D_1 =
\begin{vmatrix}
a_0 & a_1 & a_2 & a_3 & a_4 \\
0 & a_0 & a_1 & a_2 & a_3 \\
b_0 & b_1 & b_2 & b_3 & b_4 \\
0 & b_0 & b_1 & b_2 & b_3 \\
0 & 0 & b_0 & b_1 & b_2
\end{vmatrix}.
\]
Sie geht also in der That aus $D_0$ hervor durch Unterdrückung der beiden letzten Colonnen sowie der letzten Zeile der Elemente $a$ und der letzten Zeile der Elemente $b$.

Ebenso erhalten wir endlich $D_2$ aus der Identität
\[
\begin{array}{l}
x^2+rx+s = p_0x\cdot(a_0x^4+a_1x^3+a_2x^2+a_3x+a_4) \\
\hphantom{x^2+rx+s} + (q_0x+q_1)(b_0x^3+b_1x^2+b_2x+b_3),
\end{array}
\]
indem wir das Gleichungssystem
\weq{1}{
\left\{\begin{array}{@{}l@{}}
0 = a_0p_0+b_0q_0\\
0 = a_1p_0+b_1q_0+b_0q_1\\
1 = a_2p_0+b_2q_0+b_1q_1
\end{array}\right.}
nach $p_i$ und $q_i$ auflösen. Der Nenner aller Werthe $p_i$ und $q_i$ ist
\[
D_2 =
\begin{vmatrix}
a_0 & a_1 & a_2 \\
b_0 & b_1 & b_2 \\
0 & b_0 & b_1
\end{vmatrix},
\]
ein Minor vierter Ordnung der Determinante $D_0$. Die Werthe von $p_i$ und $q_i$ sind:
\[
\FolioM{145}D_2p_0 =
\begin{vmatrix}
0 & b_0 & 0 \\
0 & b_1 & 0 \\
1 & b_2 & b_1
\end{vmatrix}, \quad
D_2q_0 =
\begin{vmatrix}
a_0 & 0 & 0 \\
a_1 & 0 & b_0 \\
a_2 & 1 & b_1
\end{vmatrix}, \quad
D_2q_1 =
\begin{vmatrix}
a_0 & b_0 & 0 \\
a_1 & b_1 & 0 \\
a_2 & b_2 & 0
\end{vmatrix}.
\]
Trägt man diese Werthe in die Gleichungen
\[
\begin{aligned}
r &= a_3p_0+b_3q_0+b_2q_1\\
s &= a_4p_0+b_3q_1
\end{aligned}
\]
ein, so erhält man die Coefficienten des quadratischen Restes ausgedrückt in den Coefficienten der gegebenen Functionen $f$ und $\varphi$.

\SecMark{Eigenschaften der Resultante Rf,φ}\GSec{11}{Eigenschaften der Resultante $R_{f,\varphi}$.}

\Art{138}{138}{138. Darstellung der Methode zur Ermittelung dieser Eigenschaften}\textit{Darstellung der Methode zur Ermittelung dieser Eigenschaften.} Nach den Entwicklungen des vorhergehenden Paragraphen haben wir die Resultante zweier Functionen
\[
\left.
\begin{array}{l}
f\GDeg{m}{x} = a_0x^m+a_1x^{m-1}\ldots+a_m \\
\varphi\GDeg{n}{x} = b_0x^n\hphantom{{}^{'}}+b_1x^{n-1}\ldots+b_n
\end{array}
\right\} \quad m>n
\]
in Form einer Determinante vom Grade $m+n$ erhalten, nämlich:
\[
R_{f,\varphi} =
\begin{vmatrix}
a_0 & a_1 & a_2 & \ldots & a_m & 0 & \ldots & 0 \\
0 & a_0 & a_1 & \hdotsfor{2} & a_m & \ldots & 0 \\
\hdotsfor{8} \\
0 & \hdotsfor{3} & a_0 & a_1 & \ldots & a_m \\
b_0 & b_1 & b_2 & \ldots & b_n & 0 & \ldots & 0 \\
0 & b_0 & b_1 & \hdotsfor{2} & b_n & \ldots & 0 \\
\hdotsfor{8} \\
0 & \hdotsfor{3} & b_0 & b_1 & \ldots & b_n
\end{vmatrix}.
\]
Gerade aus diesem Umstande lassen sich zahlreiche Eigenschaften derselben einfach dadurch herleiten, dass wir diese Determinante geeignet umformen, ohne ihren Werth zu ändern. Die umgestaltete Determinante wiederum als Resultante anderer Functionen mit entsprechenden Coefficienten betrachtet, lässt dann direct die Eigenschaften erkennen. Diese Umformungen sind zweierlei Art; einmal lediglich Vertauschungen von Zeilen oder Reihen, dann aber auch Addition von Reihen, die mit gewissen Grössen multiplicirt gedacht werden, zu andern Reihen.

\NextFolio{146}\Art{139}{139}{139. Vertauschung der letzten m Zeilen mit den n ersten}\textit{Vertauschung der letzten $m$ Zeilen mit den $n$ ersten.} Bringt man in der Determinante $R_{f,\varphi}$ die Zeilen mit dem Index $n+1, n+2, \cdots n+m$ an die ersten Stellen, und fügt die $m$ ersten Zeilen an die so erhaltene letzte Zeile an, so entsteht
\[
\begin{vmatrix}
b_0 & b_1 & b_2 & \ldots & b_n & 0 & \ldots & 0 \\
0 & b_0 & b_1 & \hdotsfor{2} & b_n & \ldots & 0 \\
\hdotsfor{8} \\
0 & \hdotsfor{3} & b_0 & b_1 & \ldots & b_n \\
a_0 & a_1 & a_2 & \ldots & a_m & 0 & \ldots & 0 \\
0 & a_0 & a_1 & \hdotsfor{2} & a_m & \ldots & 0 \\
\hdotsfor{8} \\
0 & \hdotsfor{3} & a_0 & a_1 & \ldots & a_m
\end{vmatrix}.
\]
Das Diagonalglied hat in seinen ersten Indices die Permutation
\[
(n+1, n+2 \ldots n+m, 1\,2\,3 \ldots n),
\]
jede der $m$ ersten Zahlen bildet mit den folgenden $n$ Derangements, so dass die Anzahl aller $n\cdot m$ ist. Wir haben daher die Beziehung
\[
R_{f,\varphi} = (-1)^{n\cdot m} R_{\varphi,f}.
\]

\Art{140}{140}{140. Transposition der Resultante}\textit{Transposition der Resultante.} Wendet man auf die Resultante eine zweimalige Transposition an, zunächst durch eine Umklappung um die zweite Diagonale, sodann durch eine zweite Umklappung um die erste Diagonale der erhaltenen neuen Matrix, so erhalten wir eine Matrix, in welcher die Elemente genau in umgekehrter Reihenfolge auftreten, nämlich
\[
R =
\begin{vmatrix}
b_n & b_{n-1} & b_{n-2} & \ldots & b_0 & 0 & \ldots & 0 \\
0 & b_n & b_{n-1} & \hdotsfor{2} & b_0 & \ldots & 0 \\
\hdotsfor{8} \\
0 & \hdotsfor{3} & b_n & b_{n-1} & \ldots & b_0 \\
a_m & a_{m-1} & \hdotsfor{2} & a_0 & \hdotsfor{2} & 0 \\
0 & a_m & \hdotsfor{3} & a_0 & \hdotsfor{2} \\
\hdotsfor{8} \\
0 & \hdotsfor{3} & a_m & \hdotsfor{2} & a_0
\end{vmatrix}.
\]
Da die Transposition das Vorzeichen einer Determinante nicht ändert, so ist
\weq{I}{R = R_{f,\varphi}.}
Nun ist aber diese Determinante nichts anderes als die Resultante der Gleichungen
\[
\FolioM{147}\begin{aligned}
b_n x^n + b_{n-1}x^{n-1} + \cdots + b_0 &= x^n \cdot \varphi\left(\frac{1}{x}\right)\\
a_m x^m + a_{m-1}x^{m-1} + \cdots + a_0 &= x^m \cdot f\left(\frac{1}{x}\right).
\end{aligned}
\]
Die Relation (I) giebt daher den Satz:
\[ R_{f,\varphi} = R_{x^n\varphi\left(\frac{1}{x}\right),\ x^mf\left(\frac{1}{x}\right)} . \]

\Art{141}{141}{141. Resultante von f(λ x) und φ(λ x)}\textit{Resultante von $f(\lambda x)$ und $\varphi(\lambda x)$.} Ersetzen wir in den
Functionen $f(x)$ und $\varphi(x)$ die Veränderliche $x$ durch $\lambda \cdot x$, so erhalten
wir
\weq{I}{
\begin{cases}
f(\lambda x) = a_0\lambda^m x^m + a_1\lambda^{m-1}x^{m-1} + \cdots \lambda^0 a_m \\
\varphi(\lambda x) = b_0\lambda^n x^n + b_1\lambda^{n-1}x^{n-1} + \cdots \lambda^0 b_n.
\end{cases}
}

Dasselbe Resultat ergiebt sich, wenn wir in $f(x)$ und $\varphi(x)$ $a_0$ durch
$\lambda^m a_0$, $a_1$ durch $\lambda^{m-1}a_1 \ldots$ u.\,s.\,w., $b_0$ durch
$\lambda^n b_0$, $b_1$ durch $\lambda^{n-1} b_1$ u.\,s.\,w. ersetzen. Die Resultante der
Functionen $f(\lambda x)$ und $\varphi(\lambda x)$ ergiebt sich also aus der Resultante von
$f(x)$ und $\varphi(x)$, durch Substitution dieser Werthe für $a_i$ und $b_i$, d.\,h. es
wird
\[
R_{f(\lambda x),\ \varphi(\lambda x)} =
\begin{vmatrix}
\lambda^m a_0 & \lambda^{m-1}a_1 & \lambda^{m-2}a_2 & \hdotsfor{3} & 0 \\
0 & \lambda^m a_0 & \lambda^{m-1}a_2 & \hdotsfor{3} & 0 \\
\hdotsfor{7} \\
0 & 0 & \ldots & \lambda^m a_0 & \hdotsfor{2} & \lambda^0 a_m \\
\lambda^n b_0 & \lambda^{n-1}b_1 & \ldots & \lambda^0 b_n & 0 & \ldots & 0 \\
0 & \lambda^n b_0 & \lambda^{n-1}b_1 & \hdotsfor{3} & 0 \\
\hdotsfor{7} \\
0 & \hdotsfor{2} & \lambda^n b_0 & \hdotsfor{2} & \lambda_0 b_n
\end{vmatrix}.
\]

Genau dieselbe Resultante erhält man aber, wenn wir in $R_{f,\varphi}$ die erste Colonne
mit $\lambda^{m+n-1}$, die zweite mit $\lambda^{m+n-2}$, die letzte mit $\lambda^0$, also
insgesammt mit $\lambda^{\frac{(m+n)(m+n-1)}{2}}$ multipliciren und hierauf die erste Zeile
mit $\lambda^{n-1}$, die zweite mit $\lambda^{n-2}\ldots$, die $n^{\mathrm{te}}$ mit $\lambda^0$,
die $(n+1)^{\mathrm{te}}$ mit $\lambda^{m-1}\ldots$, die $(n+m)^{\mathrm{te}}$ mit $\lambda^0$,
also insgesammt mit $\lambda^{\frac{n(n-1)}{2}+\frac{m(m-1)}{2}}$ dividiren. Dadurch erhält
aber $R_{f,\varphi}$ schliesslich den Factor $\lambda^{m\cdot n}$, so dass wir zu dem
Resultate gelangen:
\[ R_{f(\lambda x),\ \varphi(\lambda x)} = \lambda^{m\cdot n} R_{f,\varphi}. \]
Daraus geht zunächst hervor, dass jedes Glied der Resultante $R_{f,\varphi}$ so beschaffen
sein muss, dass es bei Substitution von $a_0\lambda^m$, $a_1\lambda^{m-1}\ldots$,
\Folio{148}$a_m\lambda^0$, $b_0\lambda^n$, $b_1\lambda^{n-1}\ldots$, $b_n\lambda^0$ für
$a_0a_1\ldots a_m$, $b_0b_1\ldots b_n$ den Factor $\lambda^{m\cdot n}$ erhält. Aus
Gründen der Symmetrie folgt, dass das Nämliche eintritt bei den Substitutionen
$a_0\lambda^0$, $a_1\lambda^1\ldots a_m\lambda^m$, $b_0\lambda^0$, $b_1\lambda^1\ldots
b_n\lambda^n$ für $a_0a_1\ldots a_m$, $b_0b_1\ldots b_n$. Demgemäss haben alle Glieder der
Resultante die Eigenschaft, dass in ihnen die Summe aller Indices der darin auftretenden
Coefficienten $a_i$ und $b_i$ — jeden Index $i$ so oftmal genommen als der bezügliche
Exponent von $a_i$ oder $b_i$ angiebt — eine constante Zahl nämlich gleich $m\cdot n$
ist. Man nennt diese Zahl $m\cdot n$ das \Example{34}Gewicht der Resultante, und sagt, die Resultante
ist eine \Example{43}isobare Function der Coefficienten von $f(x)$ und $\varphi(x)$.

\Art{142}{142}{142. Schnittpuncte zweier Curven mter und nter Ordnung}\textit{Schnittpuncte zweier Curven $m^{\mathrm{ter}}$ und $n^{\mathrm{ter}}$ Ordnung.} Die
Eigenschaft der Resultante, eine isobare Function zu sein, können wir benutzen, in
einfacher Weise über die Zahl der Schnittpunkte zweier algebraischer Curven Aufschluss zu
erhalten. Denken wir uns nämlich, entsprechend den Factoren $\lambda^0$, $\lambda^1$,
$\lambda^2\ldots$ u.\,s.\,w., die Grössen $a_0$ und $b_0$ als Functionen nullten Grades in
$\xi$ und $\eta$, die Grössen $a_1$ und $b_1$ als homogene Functionen ersten, und allgemein
die Grössen $a_\varrho$ und $b_\varrho$ als homogene Functionen $\varrho^{\mathrm{ten}}$
Grades in $\xi$ und $\eta$, so ist jedes Glied der Resultante eine homogene Function
$m\cdot n^{\mathrm{ten}}$ Grades dieser zwei Veränderlichen, wie sein Gewicht $m\cdot n$
lehrt.

Sind nun $f\GDeg{m}{xy} = 0$ und $\varphi\GDeg{n}{xy} = 0$ zwei
Gleichungen, welche homogen geschrieben und nach $x_1$ geordnet die Form besitzen:
\[
\begin{aligned}
f\GDeg{m}{x_1x_2x_3} &= a_0x_1^m + a_1x_1^{m-1} + a_2x_1^{m-2}\ldots + a_m = 0\\
\varphi\GDeg{n}{x_1x_2x_3} &= b_0x_1^n + b_1x_1^{n-1} + b_2x_2^{n-2}\ldots + b_n = 0,
\end{aligned}
\]
dann sind in ihnen die Coefficienten $a_0$, $b_0$; $a_1$, $b_1$; $a_2$, $b_2$ u.\,s.\,w.
solche homogene Functionen von $x_2$ und $x_3$ vom bezw. $0^{\mathrm{ten}}$,
$1^{\mathrm{ten}}$, $2^{\mathrm{ten}}$ Grade u.\,s.\,w. Bildet man also die Resultante
$R_{f,\varphi}$ nach $x_1$, so erhält man in ihr eine homogene ganze Function von $x_2$
und $x_3$, die nach dem Vorausgehenden vom Grade $m\cdot n$ ist. Deutet man daher $f$ und
$\varphi$ geometrisch als Curvengleichungen, so hat man den Satz: Zwei Curven
$m^{\mathrm{ter}}$ bezw. $n^{\mathrm{ter}}$ Ordnung besitzen $m\cdot n$ gemeinsame
Schnittpuncte\GNote{Dieser Satz wurde hier auf rationalem Wege abgeleitet. Eine gleiche rationale Methode, zu zeigen dass drei Flächen bezw. $m^{\mathrm{ten}}$, $p^{\mathrm{ten}}$ und $q^{\mathrm{ten}}$ Grades sich in $mpq$ Punkten schneiden, besitzen wir noch nicht.}.

\Art{143}{143}{143. Die Resultante als Functionaldeterminante}\textit{Die Resultante als Functionaldeterminante.} Eine weitere Reihe von
Eigenschaften der Resultante lässt sich durch eine Betrachtungsweise derselben erkennen,
die zuerst von Sylvester hierbei eingeführt
\Folio{149}wurde. Bildet man sich aus den Functionen $f(x)$ und $\varphi(x)$ der Reihe nach die
Functionen
\[
\begin{array}{@{}l@{}}
x^0\cdot f,\quad x^1\cdot f,\quad x^2\cdot f,\quad x^3\cdot f \ldots x^{n-1}\cdot f\\[0.5ex]
x^0\cdot \varphi,\quad x^1\cdot \varphi,\quad x^2\cdot \varphi,\quad x^3\cdot \varphi \ldots x^{m-1}\cdot \varphi,
\end{array}
\]
so kann man sich darin die Potenzen $x^k$ durch $\xi_k$ ersetzt denken, wodurch wir $m+n$
lineare Functionen der $m+n$ Grössen
\[ \xi_0,\ \xi_1,\ \xi_2 \ldots \xi_k \ldots \xi_{n+m-1} \]
erhalten. Die partiellen Differentialquotienten nach diesen $m+n$ Grössen sind gerade die
Coefficienten der Functionen $f$ und $\varphi$, und es ist daher
\[
R_{f,\varphi} =
\begin{vmatrix}
\dfrac{\partial(x^{n-1}f)}{\partial\xi_{n+m-1}}, & \dfrac{\partial(x^{n-1}f)}{\partial\xi_{n+m-2}}, & \dfrac{\partial(x^{n-1}f)}{\partial\xi_{n+m-3}} & \ldots & \dfrac{\partial(x^{n-1}f)}{\partial\xi_0} \\[2.5ex]
\dfrac{\partial(x^{n-2}f)}{\partial\xi_{n+m-1}}, & \dfrac{\partial(x^{n-2}f)}{\partial\xi_{n+m-2}} & \hdotsfor{2} & \dfrac{\partial(x^{n-2}f)}{\partial\xi_0} \\[2ex]
\hdotsfor{5} \\[9pt]
\dfrac{\partial(x^{m-1}\varphi)}{\partial\xi_{n+m-1}}, & \dfrac{\partial(x^{m-1}\varphi)}{\partial\xi_{n+m-2}}, & \dfrac{\partial(x^{m-1}\varphi)}{\partial\xi_{n+m-3}} & \ldots & \dfrac{\partial(x^{m-1}\varphi)}{\partial\xi_0} \\[2.5ex]
\dfrac{\partial(x^{m-2}\varphi)}{\partial\xi_{n+m-1}} & \hdotsfor{4} \\[2ex]
\hdotsfor{5} \\[9pt]
\dfrac{\partial(x^0\varphi)}{\partial\xi_{n+m-1}}, & \dfrac{\partial(x^0\varphi)}{\partial\xi_{n+m-2}}, & \dfrac{\partial(x^0\varphi)}{\partial\xi_{n+m-3}} & \ldots & \dfrac{\partial(x^0\varphi)}{\partial\xi_0}
\end{vmatrix}.
\]
Man kann daher in diesem Sinne auch kürzer schreiben:
\[
R_{f,\varphi} =
\left(
\begin{array}{@{}lllllll@{}}
x^{n-1}f, & x^{n-2}f & \ldots & x^0f, & x^{m-1}\varphi, & x^{m-2}\varphi & \ldots\ x^0\varphi \\
x^{n+m-1}, & x^{n+m-2} & \ldots & x^n, & x^{n-1} & \multicolumn{2}{l}{\ldots\ldots\ x^0}
\end{array}
\right).
\]
Dabei ist also in der obern Reihe dieses Ausdruckes, den wir
früher mit Zähler bezeichnet haben, jede Potenz von $x$ durch $\xi$ mit dem
entsprechenden Index ersetzt zu denken, und die Grössen der untern Reihe, welcher wir
seinerzeit den Namen Nenner gaben, sind jene Grössen $\xi_{n+m-1}$, $\xi_{n+m-2}\ldots
\xi_0$, von welchen wir alle Functionen im Zähler als linear abhängig zu betrachten
haben. Wir werden im Folgenden auch noch Functionaldeterminanten betrachten, in deren Nenner
selbst lineare Functionen der $\xi_k$ sich befinden, so dass alsdann die Grössen des
Zählers nicht nur linear in $\xi_k$, sondern auch noch linear in diesen linearen
Functionen der $\xi_k$ zu denken sind. (Vergleiche auch das Beispiel in Nr.~\XR{149}.)

\Art{144}{144}{144. Methode für die folgenden Betrachtungen}\textit{Methode für die folgenden Betrachtungen.} Das wesentlichste Hilfsmittel bei
allen folgenden Untersuchungen wird der bereits in
\Folio{150}Nr.~\XR{117} aufgestellte Productsatz für Functionaldeterminanten bilden, welcher dort
dargestellt wurde durch
\[
\begin{pmatrix} y_1 & y_2 & y_3 & \ldots & y_n\\ x_1 & x_2 & x_3 & \ldots & x_n \end{pmatrix}
\begin{pmatrix} z_1 & z_2 & z_3 & \ldots & z_n\\ y_1 & y_2 & y_3 & \ldots & y_n \end{pmatrix}
= \begin{pmatrix} z_1 & z_2 & z_3 & \ldots & z_n\\ x_1 & x_2 & x_3 & \ldots & x_n \end{pmatrix}.
\]
Dabei werden wir jene Determinanten, mit denen wir multipliciren, stets so wählen, dass
sie den Werth 1 besitzen. Man erreicht dies durch solche Wahl der Functionen und ihrer
unabhängig Veränderlichen, dass diejenigen partiellen Differentialquotienten derselben,
welche in die Diagonale zu stehen kommen, den Werth 1, alle rechts davon befindlichen aber
oder alle links in der Matrix stehenden verschwinden. An Stelle der Multiplication tritt
bisweilen auch Division, d.\,h. anstatt mit der Functionaldeterminante
\weq{1}{\begin{pmatrix} z_1 & z_2 & z_3 & \ldots & z_n\\ y_1 & y_2 & y_3 & \ldots & y_n \end{pmatrix}}
zu multipliciren, nehmen wir die gleichsam gestürzte Form
\weq{2}{\begin{pmatrix} y_1 & y_2 & y_3 & \ldots & y_n\\ z_1 & z_2 & z_3 & \ldots & z_n \end{pmatrix}}
als Multiplicator, eine Determinante, die nothwendig gleichfalls den Werth 1 besitzt, wenn
ihn die ursprüngliche besass, wie ja aus dem Satze (vgl. Nr.~\XR{118})
\[
\begin{pmatrix} y_1 & y_2 & y_3 & \ldots & y_n\\ x_1 & x_2 & x_3 & \ldots & x_n \end{pmatrix}
\begin{pmatrix} x_1 & x_2 & x_3 & \ldots & x_n\\ y_1 & y_2 & y_3 & \ldots & y_n \end{pmatrix}
= 1
\]
direct hervorgeht.

\Art{145}{145}{145. Berechnung von Rf+φψ,φ}\textit{Berechnung von $R_{f+\varphi\psi,\varphi}$.} Sei $\psi$ irgend eine Function
von $x$
\[ \psi = c_0x^{q-1} + c_1x^{q-2}\ldots c_q, \]
wo $q \leqq m-n$ ist. Bilden wir die Producte
\[ \varphi\cdot\psi\cdot x^{n-1},\quad \varphi\cdot\psi\cdot x^{n-2}\ldots \varphi\cdot\psi\cdot x^0, \]
ersetzen darin die Potenzen $x^k$ durch $\xi_k$, so stellt die Functionaldeterminante
\[
A = \left(\begin{array}{@{}lllllll@{}}
x^{n-1}(f+\varphi\cdot\psi), & x^{n-2}(f+\varphi\cdot\psi) & \ldots & x^0(f+\varphi\cdot\psi), & x^{m-1}\varphi, & x^{m-2}\varphi & \ldots\ x^0\varphi\\
x^{n-1}f, & x^{n-2}f, & \ldots & x^0f, & x^{m-1}\varphi, & x^{m-2}\varphi & \ldots\ x^0\varphi
\end{array}\right)
\]
eine Determinante dar vom Werthe 1. Denn jede Grösse im Zähler ist eine lineare
Function aller Grössen im Nenner, und zwar so beschaffen, dass die partiellen
Differentialquotienten nach denselben für die Diagonalelemente die Werthe 1, für die
links gelegenen die Werthe Null liefern, wie dies ein einfaches Beispiel klar machen mag.
Ich nehme an $m=3$, $q=1$, $n=2$, dann ist die erste Function im
\Folio{151}Zähler, wenn wir uns die Grössen $\xi_k$ eingetragen denken, dargestellt
durch
\[
\begin{aligned}
z_1 = (a_0\xi_4 + \alpha_1\xi_3 + a_2\xi_2 + a_3\xi_1) + c_0(b_0\xi_4 + b_1\xi_3 + b_2\xi_2)\\
{} + c_1(b_0\xi_3 + b_1\xi_2 + b_2\xi_1).
\end{aligned}
\]
Die Variabeln der Nenner sind:
\[
\begin{aligned}
\eta_1 &= a_0\xi_4 + a_1\xi_3 + a_2\xi_2 + a_3\xi_1,\quad \eta_2 = a_0\xi_3 + a_1\xi_2 + a_2\xi_1 + a_3\xi_0,\\
\eta_3 &= b_0\xi_4 + b_1\xi_2 + b_2\xi_1,\quad \eta_4 = b_0\xi_3 + b_1\xi_2 + b_2\xi_1,\quad \eta_5 = b_0\xi_0 + b_1\xi_1 + b_2\xi_0.
\end{aligned}
\]
Die Differentiation nach diesen Grössen liefert als Elemente der ersten
Zeile der Reihe nach
\[
1,\ 0,\ c_0,\ c_1,\ 0
\]
u.\,s.\,w. Die Determinante $A$ ist also in der That eine Determinante
von der in Nr.~\XR{144} erwähnten Eigenschaft: sie hat den Werth 1.

Berechnen wir nun das Product
\[
A \cdot R_{f,\varphi} = 1 \cdot R_{f,\varphi},
\]
so entsteht gemäss dem Productsatze
\[
R_{f,\varphi} = \left(\begin{array}{@{}llll@{}}
x^{n-1}(f+\varphi\cdot\psi), & x^{n-2}(f+\varphi\cdot\psi)\ldots & x^0(f+\varphi\cdot\psi), & x^{m-1}\varphi\ldots\varphi\\
x^{m+n-1}, & x^{m+n-2} & \hdotsfor{1} & x^2,\ x^1,\ x^0
\end{array}\right),
\]
oder
\weq{I}{R_{f,\varphi} = R_{f+\varphi\cdot\psi,\varphi},}
d.\,h.: \glqq Die Resultante von $f$ und $\varphi$ ist auch gleich der
Resultante von $f+\varphi\cdot\psi$ und $\varphi$, wenn $\psi$ eine
beliebige Function vom Grade $q\leqq m-n$ ist.\grqq{}

\textit{Anmerkung.} Indem wir die Einschränkung machten $q\leqq m-n$,
setzen wir, wie schon mehrmals erwähnt, voraus $m>n$. Es wäre
eine schätzenswerthe Arbeit, auch den Fall zu untersuchen, in welchem
$m<n$ ist, d.\,h. allgemein die Frage zu behandeln: Wie hängen die
Resultante $R_{f+\varphi\cdot\psi,\varphi}$ und $R_{f,\varphi}$ zusammen,
wenn wir über den Grad der diesbezüglichen Functionen keinerlei
Voraussetzung machen?

\Art{146}{146}{146. Beispiel}\textit{Beispiel.} Ein besonders häufiger Fall, in welchem von
diesem Satze Gebrauch gemacht wird, ist jener, in welchem die Function
$\psi$ eine Constante $\lambda$ ist. Man hat alsdann:
\[
R_{f,\varphi} = R_{f+\lambda\varphi,\varphi}.
\]
In diesem Falle ist der Satz auch leicht durch Zerlegung der
Determinante $R_{f+\lambda\varphi,\varphi}$ zu erkennen. Sei z.\,B.
\[
\begin{aligned}
f &= a_0x^2 + a_1x + a_2\\
\varphi &= b_0x^2 + b_1x + b_2,
\end{aligned}
\]
dann ist
\[
R_{f+\lambda\varphi,\varphi} = \begin{vmatrix}
a_0+\lambda b_0, & a_1+\lambda b_1, & a_2+\lambda b_2, & 0\\
0 & a_0+\lambda b_0, & a_1+\lambda b_1, & a_2+\lambda b_2\\
b_0 & b_1 & b_2 & 0\\
0 & b_0 & b_1 & b_2
\end{vmatrix}.
\]
\Folio{152}Zerlegt man diese Determinante nach Nr.~\XR{37} in eine Summe von
Determinanten, so sieht man leicht, dass alle bis auf
\[
R_{f,\varphi} = \begin{vmatrix}
a_0 & a_1 & a_2 & 0\\
0 & a_0 & a_1 & a_2\\
b_0 & b_1 & b_2 & 0\\
0 & b_0 & b_1 & b_2
\end{vmatrix}
\]
identisch verschwinden, dass also die Beziehung besteht
\[
R_{f+\lambda\varphi,\varphi} = R_{f,\varphi}.
\]

\Art{147}{147}{147. Resultante von}\textit{Resultante von} $f(x+u)$ und $\varphi(x+u)$. Ersetzen wir
in den Functionen $f$ und $\varphi$ die Veränderliche $x$ durch $x+u$,
so erhalten wir
\[
\begin{aligned}
f(x+u) &= a_0(x+u)^m + a_1(x+u)^{m-1}\cdots + a^m\\
\varphi(x+u) &= b_0(x+u)^n + b_1(x+u)^{n-1}\cdots + b_n.
\end{aligned}
\]
Um die Resultante der so transformirten Functionen zu gewinnen, bilden
wir zunächst folgende drei Functionaldeterminanten:
\begin{gather*}
\left(\begin{array}{@{}llll@{}}
(x+u)^{m+n-1}, & (x+u)^{m+n-2}, & \ldots & (x+u)^0\\
x^{m+n-1}, & x^{m+n-2}, & \ldots & x^0
\end{array}\right)\\
\left(\begin{array}{@{}lllllll@{}}
(x+u)^{n-1}f, & (x+u)^{n-2}f, & \ldots(x+u)^0f, & x^{m-1}\varphi, & x^{m-2}\varphi & \ldots & x^0\varphi\\
x^{n-1}f, & x^{n-2}f, & \ldots\ x^0f, & x^{m-1}\varphi, & x^{m-2}\varphi & \ldots & x^0\varphi
\end{array}\right)\\
\left(\begin{array}{@{}llllll@{}}
(x+u)^{n-1}f, & (x+u)^{n-2}f, & \ldots(x+u)^0f, & (x+u)^{m-1}\varphi, & (x+u)^{m-2}\varphi & \ldots(x+u)^0\varphi\\
(x+u)^{n-1}f, & (x+u)^{n-2}f, & \ldots\ldots, & x^{m-1}\varphi, & x^{m-2}\varphi & \ldots x^0\varphi
\end{array}\right)
\end{gather*}
und bezeichnen die erste mit $A$, die zweite mit $B$, die dritte mit
$C$. Ersetzen wir wieder in allen darin auftretenden Grössen die
$x^k$ durch $\xi_k$ und denken uns die Differentiationen nach den
Grössen im Nenner ausgeführt, so sieht man, dass alle drei
Determinanten als Diagonalelemente die Zahl 1, und links davon nur
verschwindende Elemente besitzen. So sind z.\,B. die Elemente der ersten
Determinante den Zeilen nach
\[
\begin{array}{@{}lllll@{}}
1 & \binom{m+n-1}{1}u, & \binom{m+n-1}{2}u^2 & \ldots & u^{m+n-1}\\[4pt]
0 & 1 & \binom{m+n-2}{1}u & \ldots & u^{m+n-2}\\[4pt]
0 & 0 & 1 & \ldots & u^{m+n-3}
\end{array}
\]
u.\,s.\,w. Ebenso sind die ersten Zeilen der zweiten Determinante
\[
\begin{array}{@{}lllll@{}}
1 & \binom{n-1}{1}u, & \binom{n-1}{2}u^2 & \ldots & u^{n-1}\ 0\ 0\ldots 0\\[4pt]
0 & 1 & \binom{n-2}{1}u & \ldots & u^{n-2}\ 0\ 0\ldots\\[4pt]
0 & 0 & 1 & \ldots & u^{n-3}\ 0\ 0\ldots
\end{array}
\]
u.\,s.\,w. Multipliciren wir mit den beiden letzten Determinanten die
\Folio{153}Resultante $R_{f,\varphi}$, und dividiren wir das Product durch die
erste, so erhalten wir
\[
\begin{gathered}
R_{f,\varphi}\cdot B\cdot C : A = R_{f,\varphi}\\
= \left(\begin{array}{@{}lllll@{}}
(x+u)^{n-1}f, & (x+u)^{n-2}f & \ldots(x+u)^0f, & (x+u)^{m-1}\varphi & \ldots(x+u)^0\varphi\\
(x+u)^{n+m-1}, & (x+u)^{n+m-2} & \hdotsfor{2} & (x+u)^0
\end{array}\right).
\end{gathered}
\]
Der Ausdruck rechts ist aber nichts anderes als die Resultante der
beiden Functionen $f(x+u)$, $\varphi(x+u)$; daher das Resultat:
\weq{1}{R_{f,\varphi} = R_{f(x+u),\,\varphi(x+u)}.}
Diese Relation definirt in Verbindung mit den beiden früher
erhaltenen
\weq{2}{R_{f,\varphi} = \frac{1}{\lambda^{mn}}\cdot R_{f(\lambda x),\,\varphi(\lambda x)}}
und
\weq{3}{R_{f,\varphi} = R_{x^n f\left(\frac{1}{x}\right),\; x^m\varphi\left(\frac{1}{x}\right)}}
die Resultante als \Example{42}Invariante der beiden Formen $f$ und $\varphi$.

Eine Invariante $J$ ist, wie wir später noch eingehender betrachten
werden, eine solche homogene Function der Coefficienten von $f(x)$ und
$\varphi(x)$, welche sich bei linearer Transformation höchstens um
eine Potenz der Transformationsdeterminante
$\Delta = \alpha_1\beta_2 - \beta_1\alpha_2$ von jener Function
unterscheidet, die genau in derselben Weise aus den Coefficienten der
linear transformirten Functionen $f(\alpha_1\xi+\alpha_2\eta)$ und
$\varphi(\beta_1\xi+\beta_2\eta)$ gebildet ist wie $J$ selbst. Aus den
drei Substitutionen
\[
x = \xi + u,\quad x = \frac{1}{\xi},\quad x = \lambda\xi
\]
lässt sich aber jede lineare Transformation zusammensetzen.

\Art{148}{148}{148. Reduction der (m+n)reihigen Determinante Rf,φ}\textit{Reduction der $(m+n)$reihigen Determinante $R_{f,\varphi}$.}
Betrachten wir die Resultante
\[
A = \left(\begin{array}{@{}lllllll@{}}
x^{n-1}, & x^{n-2} & \ldots x^0, & x^{m-1}\varphi, & x^{m-2}\varphi & \ldots & x^0\varphi\\
x^{m+n-1}, & x^{m+n-2} & \hdotsfor{3} & x^1, & x^0
\end{array}\right)
\]
und wenden auf sie die in Nr.~\XR{139} durchgeführte Vertauschung der
Zeilen an, so erhalten wir
\[
A = (-1)^{m\cdot n}\left(\begin{array}{@{}lllllll@{}}
x^{m-1}\varphi, & x^{m-2}\varphi & \ldots x^0\varphi, & x^{n-1}, & x^{n-2} & \ldots & x^0\\
x^{m+n-1}, & x^{m+n-2} & \hdotsfor{3} & x^1, & x^0
\end{array}\right).
\]
Der Ausdruck rechts ist eine Determinante — immer vorausgesetzt, dass
$x^k$ durch $\xi_k$ ersetzt ist —, deren $m$ erste Diagonalelemente
den Werth $b_0$ und deren $n$ letzte Diagonalelemente den Werth 1
haben. Alle Elemente links der Diagonale sind null; sie reducirt sich
also auf
\[
A = (-1)^{m\cdot n}\,b_0^m.
\]
\Folio{154}Dividiren wir daher die Resultante $R_{f,\varphi}$ mit $A$, so erhalten
wir
\[
\begin{gathered}
R_{f,\varphi}\cdot\frac{1}{(-1)^{m\cdot n}b_0^m}\\
= \left(\begin{array}{@{}lllll@{}}
x^{m+n-1}, & x^{m+n-2} & \hdotsfor{2} & x^0\\
x^{n-1}, & x^{n-2}\ldots & x^{m-1}\varphi & \ldots & x^0\varphi
\end{array}\right)
\left(\begin{array}{@{}lllll@{}}
x^{n-1}f, & x^{n-2}f & \ldots f, & x^{m-1}\varphi & \ldots\varphi\\
x^{m+n-1}, & x^{m+n-2} & \hdotsfor{2} & x^0
\end{array}\right)\\
R_{f,\varphi} = (-1)^{mn}\cdot b_0^m\left(\begin{array}{@{}lllll@{}}
x^{n-1}f, & x^{n-2}f & \ldots x^0f, & x^{m-1}\varphi & \ldots x^0\varphi\\
x^{n-1}, & x^{n-2} & \ldots x^0, & x^{m-1}\varphi & \ldots x^0\varphi
\end{array}\right),
\end{gathered}
\]
oder endlich (vgl. Nr.~\XR{116}) nach Unterdrückung gleicher
übereinander stehender Grössen:
\weq{I}{R_{f,\varphi} = (-1)^{m\cdot n}\,b_0^m\left(\begin{array}{@{}llll@{}}
x^{n-1}f, & x^{n-2}f, & x^{n-3}f\ldots & x^0f\\
x^{n-1}, & x^{n-2} & \hdotsfor{1} & x^0
\end{array}\right).}

Hierbei sind die Functionen im Zähler noch immer als Function sowohl
der noch vorhandenen als der unterdrückten Grössen zu betrachten,
so dass also keineswegs der Ausdruck rechts, wie es auf den ersten
Blick erscheinen möchte, von den Coefficienten $b$ von $\varphi$
unabhängig ist. Die Resultante als Determinante vom Grade $m+n$ ist
somit reducirt auf eine vom Grade $n$.

\Art{149}{149}{149. Beispiel}\textit{Beispiel.} Ich will das eben erhaltene Resultat noch
durch ein Beispiel erläutern, indem ich die Resultante einer
cubischen und quadratischen Form auf Grund desselben aufstelle. Es sei
\[
\begin{aligned}
f(x) &= a_0x^3 + a_1x^2 + a_2x + a^3\\
\varphi(x) &= b_0x^2 + b_1x + b_2.
\end{aligned}
\]
Dann ist die Resultante der beiden Functionen dargestellt durch
\[
R_{f,\varphi} = (-1)^6\cdot b_0{}^3\left(\begin{array}{@{}lllll@{}}
x^1f, & x^0f, & x^2\varphi, & x^1\varphi, & x^0\varphi\\
x^1, & x^0, & x^2\varphi, & x^1\varphi, & x^0\varphi
\end{array}\right)
= b_0{}^3\left(\begin{array}{@{}ll@{}}
x^1f, & x^0f\\
x^1, & x^0
\end{array}\right).
\]
Bezeichnen wir also die Functionen im Zähler mit
$y_1\ y_2\ y_3\ y_4\ y_5$ und führen im Sylvester'schen Sinne $\xi_k$
ein, so erhalten wir
\[
\begin{aligned}
y_1 &= a_0\xi_4 + a_1\xi_3 + a_2\xi_2 + a_3\xi_1\\
y_2 &= a_0\xi_3 + a_1\xi_2 + a_2\xi_1 + a_3\xi_0\\
y_3 &= b_0\xi_4 + b_1\xi_3 + b_2\xi_2\\
y_4 &= b_0\xi_3 + b_1\xi_2 + b_2\xi_1\\
y_5 &= b_0\xi_2 + b_1\xi_1 + b_2\xi_0.
\end{aligned}
\]
Ich eliminire nun aus $y_1$ und $y_2$ die Grössen $\xi_1\ \xi_3\ \xi_2$
vermittelst der linearen Function $y_3\ y_4\ y_5$ in folgender Weise.
Es ist
\weq{1}{y_1 : y_3 = (a_0\xi_4 + a_1\xi_3\ldots) : (b_0\xi_4 + b_1\xi_3 + b_2\xi_2) = \frac{a_0}{b_0} + f_1,}
\Folio{155}wo mit $f_1$ der noch von $\xi_3$ und $\xi_2$ abhängige Rest
\[ f_1 = \frac{1}{b_0}(b_0a_1)\xi_3 + \frac{1}{b_0}(b_0a_2)\xi_2 + a_3\xi_1 \]
bezeichnet sei. Aus diesem Reste wird $\xi_3$ durch Division $y_4$ eliminirt. Man erhält
\weq{2}{f_1 : y_4 = \frac{(b_0a_1)}{b_0{}^2} + f_2,}
wobei $f_2$ der Rest ist:
\[ f_2 = \frac{b_0(b_0a_2) - b_1(b_0a_1)}{b_0{}^2}\,\xi_2 + \frac{b_0{}^2a_3 - b_2(b_0a_1)}{b_0{}^2}\,\xi_1. \]
Eliminirt man endlich hieraus durch Division mit $y_5$ auch $\xi_2$, so kommt:
\weq{3}{\begin{aligned}
f_2:y_5 &= \frac{b_0(b_0a_2)-b_1(b_0a_1)}{b_0{}^3} + \frac{1}{b_0{}^3}\{b_0{}^3a_3-b_0b_2(b_0a_1)-b_0b_1(b_0b_2)+b_1{}^2(b_0a_1)\}\xi_1\\
&\quad -\frac{1}{b_0{}^3}\{b_2b_0(b_0a_2)-b_2b_1(b_0a_1)\}\xi_0.
\end{aligned}}
Trägt man diese Reste in (2) und (1) successive ein, so kommt:
\weq{4}{\begin{aligned}
y_1 &= \frac{a_0}{b_0}y_3 + \frac{(b_0a_1)}{b_0{}^2}y_4 + \frac{b_0(b_0a_2)-b_1(b_0a_1)}{b_0{}^3}y_5\\
&\quad +\frac{1}{b_0{}^3}\Big\{[b_0{}^3a_3-b_0b_2(b_0a_1)-b_0b_1(b_0a_2)+b_1{}^2(b_0a_1)]\xi_1-[b_2b_0(b_0a_2)-b_2b_1(b_0a_1)]\xi_0\Big\}.
\end{aligned}}
Damit ist die erste Grösse $xf$ des Zählers als eine lineare Function der Grössen $\xi_k$ und anderer Grössen $y_i$, die selbst wieder linear in $\xi_k$ sind, dargestellt. Ebenso erhalten wir für die zweite Function $x^0\cdot f$
\weq{5}{y_2 = \frac{a_0}{b_0}y_4+\frac{(b_0a_1)}{b_0{}^2}y_5+\frac{1}{b_0{}^2}\Big\{[b_0(b_0a_2)-b_1(b_0a_1)]\xi_1+[a_3b_0{}^2-b_2(b_0a_1)]\xi_0\Big\}.}
Die Resultante der beiden Functionen ist also:
\[
\begin{aligned}
R_{f,\varphi} &= b_0{}^3 \begin{pmatrix} y_1 & y_2 \\ x^1 & x^0 \end{pmatrix}\\
&= \frac{b_0{}^3}{b_0{}^3b_0{}^2}\begin{vmatrix}
b_0{}^3a_3-b_0b_2(b_0a_1)-(b_0a_2)b_0b_1+b_1{}^2(b_0a_1), & b_2b_0(b_0a_2)-b_2b_1(b_0a_1)\\[4pt]
b_0(b_0a_2)-b_1(b_0a_1), & a_3b_0{}^2-b_2(b_0a_1)
\end{vmatrix}.
\end{aligned}
\]
Ersetzt man in den Gleichungen (4) und (5) $y_3$, $y_4$, $y_5$ durch $x^2\varphi$, $x\varphi$, $\varphi$ und hierauf $\xi_k$ wieder durch $x^k$, so erhält man:
\begin{gather*}
\begin{aligned}
x^1\cdot f &= \left\{\frac{a_0}{b_0}x^2+\frac{(b_0a_1)}{b_0{}^2}x+\frac{b_0(b_0a_2)-b_1(b_0a_1)}{b_0{}^3}\right\}\cdot\varphi+g_1(x)\\
&= p_1(x)\cdot\varphi + g_1(x),
\end{aligned} \tag{6}\\
x^0\cdot f = \left\{\frac{a_0}{b_0}x+\frac{(b_0a_1)}{b_0}\right\}\varphi+g_2(x) = p_2(x)\cdot\varphi+g_2(x). \tag{7}
\end{gather*}
Hier sind $g_1(x)$ und $g_2(x)$ Functionen vom ersten Grade in $x$, und zwar, wie aus (6) und (7) erkennbar ist, die Reste, welche sich bei Division von $x^1\cdot f$ bezw. $x^0\cdot f$ durch $\varphi$ ergeben.

\Folio{156}Gehe ich also von diesem speciellen Beispiele zum allgemeinen Falle über, der ja ganz in derselben Weise behandelt werden kann, so ergiebt sich die Bedeutung der Grössen, welche den Zähler der Resultante (I) in Nr.~\XR{148} bilden. Sie sind nichts anderes als die $n$ Reste $(n-1)^{\mathrm{ten}}$ Grades, welche man erhält durch Division von
\[ x^{n-1}f,\ x^{n-2}f,\ x^{n-3}f,\ x^0f \]
mit der Function $\varphi$, und die Resultante zweier Functionen $f$ und $\varphi$ ist bis auf einen Zahlenfactor gleich der Functionaldeterminante dieser $n$ Reste, wenn sie als lineare Functionen von $\xi_k$ gedacht werden.

\Art{150}{150}{150. Reduction der Determinante Rf,φ, wenn die beiden Functionen f und φ vom gleichen Grade sind}\textit{Reduction der Determinante $R_{f,\varphi}$, wenn die beiden Functionen $f$ und $\varphi$ vom gleichen Grade sind.} Wir sind im Vorhergehenden zu einem Resultate gelangt, das für den Fall, in welchem $f$ und $\varphi$ von gleichem Grade in $x$ bereits von Bézout erreicht wurde. Ist nämlich
\[
\begin{aligned}
f &= a_0x^n + a_1x^{n-1} + a_2x^{n-2} + \ldots + a_n\\
\varphi &= b_0x^n + b_1x^{n-1} + b_2x^{n-2} + \ldots + b_n,
\end{aligned}
\]
so gewinnen wir mit Bézout die Resultante
\[ R_{f,\varphi} = \left(\begin{array}{@{}lllllll@{}}
x^{n-1}f, & x^{n-2}f & \ldots x^0f, & x^{n-1}\varphi, & x^{n-2}\varphi & \ldots & x^0\varphi\\
x^{2n-1}, & x^{2n-2} & \ldots x^n, & x^{n-1} & \hdotsfor{2} & x^0
\end{array}\right) \]
in folgender Weise. Zunächst multipliciren wir die Determinante $R_{f,\varphi}$ mit der Functionaldeterminante
\[ \left(\begin{array}{@{}llllll@{}}
A_{n-1}\varphi-B_{n-1}f, & A_{n-2}\varphi-B_{n-2}f, & \ldots, & A_0\varphi-B_0f, & x^{n-1}\varphi, & \ldots\varphi\\
x^{n-1}f, & x^{n-2}f, & \ldots, & x^0f, & x^{n-1}\varphi, & \ldots\varphi
\end{array}\right) = B, \]
wobei
\[
\begin{array}{@{}l@{\quad}l@{}}
A_{n-1} = a_0x^{n-1}\cdots+a_{n-1}, & B_{n-1}=b^0x^{n-1}\cdots+b_{n-1}\\
A_{n-2} = a^0x^{n-2}\cdots+a_{n-2}, & B_{n-2}=b_0x^{n-2}\cdots+b_{n-2}\\
\hdotsfor{2}\\
A_0 = a_0, & B_0=b_0.
\end{array}
\]
Um den Werth der letzteren zu ermitteln, stürzen wir in dieser Determinante die Matrix der ersten $n$ Zeilen und die Matrix der letzten Zeilen und hierauf ebenso die der ersten $n$ Colonnen und die der letzten $n$ Colonnen. Dadurch wird aus $B$:
\[ \left(\begin{array}{@{}llllll@{}}
A_0\varphi-B_0f, & A_1\varphi-B_1f, & \cdots, & A_{n-1}\varphi-B_{n-1}f, & x^0\varphi, & \cdots x^{n-1}\varphi\\
x^0f, & x^1f, & \cdots, & x^{n-1}f, & x^0\varphi, & \cdots x^{n-1}\varphi
\end{array}\right) = B'. \]
Durch diese Vertauschung von Zeilen und Colonnen wird das Vorzeichen nicht geändert, wie man aus dem Diagonalglied der Determinante $B'$ leicht erkennt; es ist sonach
\[ B = B'. \]

\Folio{157}Führen wir nun die Differentiation nach den im Nenner befindlichen Grössen aus, so erhalten wir
\[
\setlength{\arraycolsep}{4pt}
B' = \begin{vmatrix}
-b_0 & 0 & \hdotsfor{2} & 0 & a_0 & 0 & \hdotsfor{2} & 0\\
-b_1 & -b_0 & 0 & \ldots & 0 & a_1 & a_0 & 0 & & \\
-b_2 & -b_1 & -b_0 & 0\ \ldots & 0 & a_2 & a_1 & a_0 & 0\ \ldots & 0\\
\hdotsfor{4} & 0 & \hdotsfor{4} & 0\\
-b_{n-1} & -b_{n-2} & \hdotsfor{2} & b_0 & a_{n-1} & \hdotsfor{2} & a_1 & a_0\\
0 & 0 & \hdotsfor{2} & 0 & 1 & 0 & \hdotsfor{2} & 0\\
0 & \hdotsfor{3} & 0 & 0 & 1 & \hdotsfor{3}\\
\hdotsfor{10}\\
0 & \hdotsfor{3} & 0 & 0 & 0 & \hdotsfor{2} & 1
\end{vmatrix}.
\]
Da diese Determinante in den letzten $n$ Zeilen, von den Diagonalelementen abgesehen, die durchweg 1 sind, nur verschwindende Elemente besitzt, so zerfällt sie nach dem Laplace'schen Satze in
\[
B' = \begin{vmatrix}
-b_0 & 0 & 0 & \ldots & 0\\
-b_1 & -b_0 & 0 & \ldots & 0\\
-b_2 & -b_1 & -b_0 & \ldots & 0\\
\hdotsfor{5}\\
-b_{n-1} & -b^{n-2} & \hdotsfor{2} & b_0
\end{vmatrix}
\cdot
\begin{vmatrix}
1 & 0 & 0 & \ldots & 0\\
0 & 1 & 0 & \ldots & 0\\
0 & 0 & 1 & \ldots & 0\\
\hdotsfor{5}\\
0 & 0 & 0 & \ldots & 1
\end{vmatrix}
= (-1)^n\cdot b_0{}^n.
\]
Bilden wir nun das Product $B\cdot R_{f,\varphi}$, so erhalten wir
\[
\begin{gathered}
(-1)^nb_0{}^n\cdot R_{f,\varphi}\\
= \left(\begin{array}{@{}llll@{}}
(a_0x^{n-1}\cdots+a_{n-1})\varphi-(b_0x^{n-1}\cdots+b_{n-1})f\cdots, & a_0\varphi-b_0f, & x^{n-1}\varphi, & \cdots, x^0\varphi\\
x^{2n-1}, \hfill x^{2n-2}\cdots, & x^n, & x^{n-1}, & \ldots, x^0
\end{array}\right).
\end{gathered}
\]
Um diese Determinante zu reduciren, dividiren wir sie mit der Determinante
\[ A = \left(\begin{array}{@{}lllllll@{}}
x^{n-1}, & x^{n-2} & \ldots x^0, & x^{n-1}\varphi, & x^{n-2}\varphi & \ldots & x^0\varphi\\
x^{2n-1}, & x^{2n-2} & \hdotsfor{1} & x^{n-1} & \hdotsfor{2} & x^0
\end{array}\right), \]
welche ebenfalls den Werth
\[ A = (-1)^{n^2}b_0 = (-1)^nb_0{}^n \]
besitzt.

Wir erhalten
\[
\begin{gathered}
\left((-1)^nb_0{}^n\cdot R_{f,\varphi}\right) : (-1)^nb_0{}^n\\
= \left(\begin{array}{@{}llll@{}}
(a_0x^{n-1}\cdots+a_{n-1})\varphi-(b_0x^{n-1}+\cdots b_{n-1})f\cdots, & a_0\varphi-b_0f, & x^{n-1}\varphi, & \ldots x^0\varphi\\
x^{n-1}, \hfill x^{n-2},\ \ldots\ldots & x^0, & x^{n-1}\varphi, & \ldots x^0\varphi
\end{array}\right),
\end{gathered}
\]
\Folio{158}oder, wenn wir die übereinanderstehenden gleichen Grössen unterdrücken und die Matrix der übrigbleibenden $n$ ersten Zeilen stürzen:
\[
\begin{gathered}
R_{f,\varphi} = (-1)^{\frac{n(n-1)}{2}}\\
\left(\begin{array}{@{}llll@{}}
a_0\varphi-b_0f, & (a_0x+a_1)\varphi-(b_0x+b_1f) & \cdots, & (a_0x^{n-1}\cdots+a_{n-1})\varphi-(b_0x^{n-1}+\cdots+b_{n-1})f\\
x_0, & x^1, \hfill x^2 & \cdots, & x^{n-1}
\end{array}\right).
\end{gathered}
\]
Führen wir die Differentiationen aus, so erhalten wir
\weq{I}{\begin{gathered}
R_{f,\varphi} = (-1)^{\frac{n(n-1)}{2}}\cdot\\
\left|\begin{array}{@{\,}lllll@{\,}}
(a_0b_n), & (a_0b_{n-1}), & (a_0b_{n-2}) & \ldots, & (a_0b_1)\\
(a_1b_n), & (a_1b_{n-1})+(a_0b_n), & (a_1b_{n-2})+(a_0b_{n-1}) & \ldots, & (a_0b_2)\\
(a_2b_n), & (a_2b_{n-1})+(a_1b_n), & (a_2b_{n-2})+(a_1b_{n-1})+(a_0b_n) & \ldots, & (a_0b_3)\\
(a_3b_n) & \hdotsfor{4}\\
\hdotsfor{5}\\
\hdotsfor{5}\\
(a_{n-1}b_n), & (a_{n-2}b_n), & (a_{n-3}b_n) & \ldots, & (a_0b_n)
\end{array}\right|.
\end{gathered}}
Das Gesetz, nach welchem die Elemente der Determinante gebildet werden, ist hieraus bereits erkenntlich. So ist für $n=5$
\[
\setlength{\arraycolsep}{3.5pt}
\begin{gathered}
R_{f,\varphi} =\\
\left|\begin{array}{@{\,}lllll@{\,}}
(a_0b_5), & (a_0b_4), & (a_0b_3), & (a_0b_2), & (a_0b_1)\\
(a_1b_5), & (a_1b_4)+(a_0b_5), & (a_1b_3)+(a_0b_4), & (a_1b_2)+(a_0b_3), & (a_0b_2)\\
(a_2b_5), & (a_2b_4)+(a_1b_5), & (a_2b_3)+(a_1b_4)+(a_0b_5), & (a_1b_3)+(a_0b_4), & (a_0b_3)\\
(a_3b_5), & (a_3b_4)+(a_2b_5), & (a_2b_4)+(a_1b_5), & (a_1b_4)+(a_0b_5), & (a_0b_4)\\
(a_4b_5), & (a_3b_5), & (a_2b_5), & (a_1b_5), & (a_0b_5)
\end{array}\right|.
\end{gathered}
\]
Man nennt diese Determinante die \Example{5}Bézout'sche Determinante. Sie ist rücksichtlich der zweiten Diagonale symmetrisch; denn es ist das Element
\[ a_{n-i,k} = a_{n-k,i}. \]
Für alle wirklichen Berechnungen mittelst Determinanten ist die Darstellung der Resultante in dieser Form die wichtigste, und wir wollen daher dieselbe noch auf eine zweite Art berechnen.

\Art{151}{151}{151. Cayley'sche Methode für die Berechnung der Bézout'schen Determinante}\textit{\Example{7}Cayley'sche Methode für die Berechnung der Bézout'schen Determinante.} Vertauschen wir in der Determinante $R_{f,\varphi}$ Nr.~\XR{150} (I) die letzte Colonne mit der ersten, die vorletzte mit der zweiten u.\,s.\,w., dann kommen die Elemente der zweiten Diagonale in die erste zu stehen, und die Determinante ist nun symmetrisch nach dem Gesetze
\[ a_{ik} = a_{ki}. \]
\Folio{159}Das Vorzeichen der Determinante ändert sich hierbei nicht (vergl.
Beispiel 3 Nr.~\XR{23}). Bezeichnen wir nun die $n^2$ Elemente dieser letzten
Determinante der Reihe nach mit
\[
\begin{matrix}
c_{00} & c_{01} & c_{02} & \ldots & c_{0\,n-1}\\
c_{10} & c_{11} & c_{12} & \ldots & c_{1\,n-1}\\
c_{20} & c_{21} & c_{22} & \ldots & c_{2\,n-1}\\
\hdotsfor{5}\\
c_{n-1,0} & c_{n-2,0} & \hdotsfor{2} & c_{n-1,\,n-1},
\end{matrix}
\]
indem wir einstweilen von der noch nicht streng bewiesenen Symmetrie
absehen, so können wir zur Berechnung dieser Elemente den von Cayley
angegebenen Weg einschlagen. Cayley bemerkte nämlich, dass der Zähler
in $R_{f,\varphi}$ folgende Eigenschaft besitzt. Bildet man die
Determinante
\[
\begin{aligned}
\frac{1}{y-x}
\begin{vmatrix} f(x), & \varphi(x) \\ f(y), & \varphi(y) \end{vmatrix}
&= \begin{vmatrix} f(x), & \varphi(x) \\[9pt]
\dfrac{f(y)-f(x)}{y-x}, & \dfrac{\varphi(y)-\varphi(x)}{y-x} \end{vmatrix}\\
&= \begin{vmatrix}
f(x), & a_0 y^{n-1} + (a_0 x + a_1) y^{n-2} \cdots + (a_0 x_{n-1} + \cdots a_{n-1}) y^0 \\
\varphi(x), & b_0 y^{n-1} + (b_0 x + b_1) y^{n-2} \cdots + (b_0 x^{n-1} + \cdots b_{n-1}) y^0
\end{vmatrix},
\end{aligned}
\]
und ordnet ihre Entwicklung nach Potenzen von $y$, so sind, wie man
sieht, die Coefficienten dieser Entwicklung gerade die Grössen im
Zähler der Determinante $R_{f,\varphi}$. Wir können daher schreiben:
\begin{gather*}
\begin{aligned}
&\frac{1}{y-x}\left\{f(x)\varphi(y) - \varphi(x)f(y)\right\}\\
&= (c_{00}x^{n-1}+c_{01}x^{n-2}+\cdots+c_{0,n-1})y^{n-1}+(c_{10}x^{n-1}+c_{11}x^{n-2}+\cdots c_{1,n-1})x^{n-2}\\
&\quad + \cdots + (c_{n-1,0}x^{n-1} + c_{n-1,1}x^{n-2} + \cdots + c_{n-1,n-1}x^0)y^0
\end{aligned}\\
= \sum_{\varrho=0,\,\sigma=0}^{\varrho=n-1,\,\sigma=n-1} c_{\varrho\sigma}\, x^{n-\varrho-1}\, y^{n-\sigma-1}. \tag{I}
\end{gather*}
Wir können aber die Determinante $f(x)\varphi(y) - f(y)\varphi(x)$ auch noch
auf eine andere Weise entwickeln, wodurch wir Relationen für die
Coefficienten $c_{ik}$ gewinnen. Es ist nämlich (vgl. Nr.~\XR{82})
\[
\begin{aligned}
f(x)\varphi(y) - \varphi(x)f(y) &=
\begin{vmatrix} a_0 & a_1 & a_2 & \ldots & a_n \\ b_0 & b_1 & b_2 & \ldots & b_n \end{vmatrix}
\cdot
\begin{vmatrix} x^n & x^{n-1} & x^{n-2} & \ldots & x^0 \\ y^n & y^{n-1} & y^{n-2} & \ldots & y^0 \end{vmatrix}\\
&= \sum d_{ik}(x^{n-i}y^{n-k} - x^{n-k}y^{n-i}) = \sum d_{ik}\, x^{n-k}y^{n-k}(x^{k-i}-y^{k-i}),
\end{aligned}
\]
wobei
\[
d_{ik} = a_i b_k - b_i a_k \quad \text{und} \quad k > i.
\]
\Folio{160}Dividiren wir diese Relation mit $(x-y)$, so erhalten wir
\[
\begin{aligned}
\frac{f(x)\varphi(y)-f(y)\varphi(x)}{x-y} &= \sum_{\lambda=k-i-1}^{\lambda=0} d_{ik} \cdot x^{n-k}y^{n-k} \cdot x^{k-i-\lambda-1} \cdot y^{\lambda}\\
&= \sum_{\lambda=k-i-1}^{\lambda=0} d_{ik} \cdot x^{n-i-\lambda-1} \cdot y^{n-k+\lambda},
\end{aligned}
\]
wo nun $\Sigma$ eine dreifache Summe bedeutet: über $i$, über $k$ und über $\lambda$.

Setzt man in dieser Summe
\begin{align*}
n-i-\lambda-1 &= n-1-\varrho\\
\tag*{und} n-k+\lambda &= n-1-\sigma,\\
\tag*{also} i &= \varrho-\lambda\\
\tag*{und} k &= \sigma+\lambda+1,
\end{align*}
dann wird
\weq{II}{
\frac{1}{x-y} \cdot \left\{f(x)\varphi(y) - \varphi(x)f(y)\right\} = \sum d_{\varrho-\lambda,\,\sigma+\lambda+1}\, x^{n-1-\varrho}\, y^{n-1-\sigma}.
}
Vergleichen wir diese Entwicklung (II) mit der Entwicklung (I), so
erhalten wir die Relation
\weq{III}{
c_{\varrho\sigma} = \sum_{\lambda=0}^{\lambda=\varrho-\sigma} d_{\varrho-\lambda,\,\sigma+\lambda+1}.
}
Dabei kann $\lambda$ sich über positive oder negative Zahlenwerthe
erstrecken, je nachdem $\varrho \gtrless \sigma$ ist; nur ist zu beachten, dass
gemäss ihrer Definition
\[
d_{\varrho\varrho} = 0\,, \quad \text{und} \quad d_{\varrho\sigma} = -d_{\sigma\varrho}.
\]
Aus der Relation (III) geht überdies hervor, dass
\[
c_{\varrho\sigma} = c_{\sigma\varrho},
\]
d.\,h., dass in der That die Bézout'sche Determinante eine symmetrische
ist. Denn es ist gemäss dieser Formel:
\weq{IV}{
\left.
\begin{aligned}
c_{\varrho\sigma} &= d_{\varrho,\sigma+1} + d_{\varrho-1,\sigma+2} + \cdots d_{\sigma,\varrho+1} \\
c_{\sigma\varrho} &= d_{\sigma,\varrho+1} + d_{\sigma-1,\varrho+2} + \cdots d_{\varrho,\sigma+1}
\end{aligned}
\right\}.
}
Die Differenz beider Relationen aber ist Null.

\textit{Anmerkung.} Aus der Bézout'schen Form der Resultante geht
unmittelbar eine wichtige Eigenschaft der Resultante hervor. Sind $f$
und $\varphi$ zwei Functionen $m^{\mathrm{ten}}$ Grades und $F$ und $\Phi$
irgend zwei lineare Combinationen derselben, etwa:
\begin{align*}
F &= \varkappa f + \lambda\varphi\\
\Phi &= \mu f + \nu\varphi,\\
\tag*{so ist:} R_{F,\Phi} &= \Delta^m\cdot R_{f,\varphi},\\
\tag*{wobei} \Delta &= \begin{vmatrix} \varkappa, & \lambda \\ \mu, & \nu \end{vmatrix}.
\end{align*}
\Folio{161}Denn $R_{F,\Phi}$ geht direct aus $R_{f,\varphi}$ hervor, wenn wir in der
Determinante das Element
\[
d_{ik} = a_i b_k - b_i a_k
\]
ersetzen durch
\[
D_{ik} = A_i B_k - B_i A_k.
\]
Es ist aber:
\[
\begin{aligned}
D_{ik} &= \begin{vmatrix} \varkappa a_i + \lambda b_i, & \mu a_i + \nu b_i \\ \varkappa a_k + \lambda b_k, & \mu a_k + \nu b_k \end{vmatrix}
= \begin{vmatrix} \varkappa & \lambda \\ \mu & \nu \end{vmatrix} \cdot \begin{vmatrix} a_i & b_i \\ a_k & b_k \end{vmatrix}\\
&= \Delta \cdot d_{ik}.
\end{aligned}
\]
Jedes Element der $m$-zeiligen Determinante $R_{F,\Phi}$ enthält also
den Factor $\Delta$, folglich $R_{F,\Phi}$ selbst den Factor $\Delta^m$.

\Art{152}{152}{152. Beispiel}\textit{Beispiel.} Wir ermitteln unter Anwendung der ersten Formel
(IV) Nr.~\XR{151} die Elemente der Bézout'schen Determinante zweier
Functionen sechsten Grades
\[
\setlength{\arraycolsep}{3pt}
\begin{gathered}
(-1)^{15}\left(\begin{array}{@{}lll@{}}
a_0\varphi-b_0f, & (a_0x+a_1)\varphi-(b_0x-b_1)f, & \cdots\ (a_0x^5+a_1x^4\cdots+a_5)\varphi-(b_0x^5+b_1x^4\cdots+b_5)f\\
x^5, & x^4, \hfill x^3, & x^2, \hfill x, \hfill x^0
\end{array}\right)\\
= -(c_{00}\ c_{11}\ c_{22}\ c_{33}\ c_{44}\ c_{55}).
\end{gathered}
\]
Dabei genügt es, wegen der Symmetrie der Determinante jene Elemente
$c_{\varrho\sigma}$ zu berechnen, für welche $\varrho \geqq \sigma$ ist.
Berücksichtigt man, dass
\[
d_{ii} = 0\,, \quad d_{-i,k} = 0\,, \quad d_{ik} = -d_{ki} \quad \text{und} \quad i,k \leqq \sigma,
\]
so erhält man aus der Formel
\begin{gather*}
c_{\varrho\sigma} = d_{\varrho,\sigma+1} + d_{\varrho-1,\sigma+2} + d_{\varrho-2,\sigma+3} + d_{\varrho-3,\sigma+4} \cdots + d_{\sigma,\varrho+1}\\
\begin{array}{@{}llll@{}}
c_{00} = d_{01} & & & c_{33} = d_{34}+d_{25}+d_{16}\\
c_{10} = d_{02}, & c_{11} = d_{12}+d_{03}, & & c_{43} = d_{35}+d_{26}\\
c_{20} = d_{03}, & c_{21} = d_{13}+d_{04}, & c_{22} = d_{23}+d_{14}+d_{05}, & c_{53} = d_{36}\\
c_{30} = d_{04}, & c_{31} = d_{14}+d_{05}, & c_{32} = d_{24}+d_{15}+d_{06}, & c_{44} = d_{45}+d_{36}\\
c_{40} = d_{05}, & c_{41} = d_{15}+d_{06}, & c_{42} = d_{25}+d_{16}, & c_{54} = d_{46}\\
c_{50} = d_{06}, & c_{51} = d_{16}, & c_{52} = d_{26}, & c_{55} = d_{56}.
\end{array}
\end{gather*}

Die Resultante wird also:
\[
R_{f,\varphi} = -
\begin{vmatrix}
d_{01} & d_{02} & d_{03} & d_{04} & d_{05} & d_{06} \\
d_{02} & d_{12}+d_{03} & d_{13}+d_{04} & d_{14}+d_{05} & d_{15}+d_{06} & d_{16} \\
d_{03} & d_{13}+d_{04} & d_{23}+d_{14}+d_{05} & d_{24}+d_{15}+d_{06} & d_{25}+d_{16} & d_{26} \\
d_{04} & d_{14}+d_{05} & d_{24}+d_{15}+d_{06} & d_{34}+d_{25}+d_{16} & d_{35}+d_{26} & d_{36} \\
d_{05} & d_{15}+d_{06} & d_{25}+d_{16} & d_{35}+d_{26} & d_{45}+d_{36} & d_{46} \\
d_{06} & d_{16} & d_{26} & d_{36} & d_{46} & d_{56}
\end{vmatrix}.
\]

\NextFolio{162}\Art{153}{153}{153. Resultante aus einer Function f und dem Producte zweier Functionen}\textit{Resultante aus einer Function $f$ und dem Producte zweier Functionen} $\varphi$ und $\psi$. Es sei
\[
\begin{aligned}
f &= a_0 x^m + a_1 x^{m-1} + \cdots + a_m\\
\varphi &= b_0 x^p + b_1 x^{p-1} + \cdots + b_p\\
\psi &= c_0 x^q + c_1 x^{q-1} + \cdots + c_q,
\end{aligned}
\]
wobei die Summe $p+q$ der Grade von $\varphi$ und $\psi$ den Grad $m$
von $f$ nicht übersteigen soll. Die Resultante zu $f$ und
$\varphi \cdot \psi$ ist dann dargestellt durch
\[
R_{f,\varphi\cdot\psi} =
\left(\begin{array}{@{}llllllll@{}}
x^{p+q-1}f, & x^{p+q-2} & \ldots, & x^0f, & x^{m-1}\varphi\cdot\psi, & x^{m-2}\varphi\cdot\psi & \ldots, & x^0\cdot\varphi\psi\\
x^{m+p+q-1}, & x^{m+p+q-2} & \ldots, & x^m, & x^{m-1}, & x^{m-2} & \ldots, & x^0
\end{array}\right).
\]
Diese Resultante hat die Eigenschaft, in zwei Factoren sich zu
spalten, nämlich in die Resultanten $R_{f,\varphi}$ und $R_{f,\psi}$.
Um dies zu zeigen, werden wir $R_{f,\varphi\cdot\psi}$ zunächst so
transformiren, dass sich unter Anwendung des Laplace'schen Satzes in
erster Linie die Factorenzerfällung ergiebt; es erübrigt dann nur
noch nachzuweisen, dass die erhaltenen Factoren in der That mit
$R_{f,\varphi}$ und $R_{f,\psi}$ übereinstimmen.

Die Transformationen erreichen wir, nachdem wir in $R_{f,\varphi\psi}$
eine passende Vertauschung von Zeilen mit Zeilen vorgenommen haben,
durch Multiplication mit $A =$
\[
\setlength{\arraycolsep}{2.5pt}
\left(\begin{array}{@{}lllllllll@{}}
x^{p-1}f\cdot\psi, & x^{p-2}f\cdot\psi, & ..x^0\cdot f\psi, & x^{m-1}\varphi\cdot\psi, & x^{m-2}\varphi\cdot\psi & ..x^0\varphi\cdot\psi, & x^{q-1}f, & x^{q-2}f, & ..x^0f\\
x^{p+q-1}f, & x^{p+q-2}f, & ..x^q\cdot f, & x^{m-1}\varphi\cdot\psi, & x^{m-2}\varphi\cdot\psi & ..x^0\varphi\cdot\psi, & x^{q-1}f, & x^{q-2}f, & ..x^0f
\end{array}\right)
\]
und durch Division mit
\[
B = \left(\begin{array}{@{}llllll@{}}
x^{m+p-1}\psi, & x^{m+p-2}\psi & \ldots x^0\psi, & x^{q-1}, & x^{q-2}, & \ldots x^0\\
x^{m+p+q-1}, & x^{m+p+q-2}, & \ldots x^m, & x^{q-1}, & x^{q-2}, & \ldots x^0
\end{array}\right).
\]
Man überzeugt sich leicht, dass die Determinante $A$ den Werth
$c_0{}^p$, die Determinante $B$ den Werth $c_0{}^{m+p}$ besitzt.

Vertauschen wir nun in $R_{f,\varphi\psi}$ die Zeilen so, dass die $m$
letzten Zeilen sich direct an die $p$ ersten Zeilen anschliessen,
während die $q$ dazwischen liegenden Zeilen die letzten werden, dann
ändert sich $R_{f,\varphi\psi}$ nach Nr.~\XR{139} um den Factor $(-1)^{mq}$;
die Reihenfolge der Grössen im Zähler von $R_{f,\varphi\psi}$
stimmt aber alsdann mit der Reihenfolge der Grössen im Nenner von
$A$ überein, und wir erhalten daher durch Multiplication mit $A$
\[
\begin{gathered}
c_0{}^p\cdot R_{f,\varphi\cdot\psi} =\\
(-1)^{mq}\left(\begin{array}{@{}lllllllll@{}}
x^{p-1}f\psi, & x^{p-2}f\psi, & .., & x^0f\psi, & x^{m-1}\varphi\psi, & .., & x^0\varphi\psi, & x^{q-1}f, & ..x^0f\\
x^{m+p+q-1}, & x^{m+p+q-2}, & .., & \hdotsfor{5} & \hfill x^0
\end{array}\right).
\end{gathered}
\]
\Folio{163}Dividiren wir diese Determinante mit $B = c_0{}^{m+p}$, so kommt:
\[
\setlength{\arraycolsep}{3pt}
\frac{c_0{}^p\cdot R_{f,\varphi\cdot\psi}}{c_0{}^{m+p}} =
(-1)^{mq}\left(\begin{array}{@{}lllllll@{}}
x^{p-1}f\cdot\psi, & x^{p-2}f\cdot\psi, & \ldots x^0\cdot f\psi, & x^{m-1}\varphi\cdot\psi & \ldots x^0\cdot\varphi\psi, & x^{q-1}f & ..x^0f\\
x^{m+p-1}\psi, & x^{m+p-2}\psi, & \ldots x^m\psi, & x^{m-1}\psi & \ldots x^0\cdot\psi, & x^{q-1} & \ldots x^0
\end{array}\right).
\]

\Art{154}{154}{154. Berechnung und Zerfällung von Rf,φ·ψ}\textit{Berechnung und Zerfällung von $R_{f,\varphi\cdot\psi}$.} Führt man hier die Differentiation nach den Grössen im Nenner aus, so erhält man folgendes Resultat:
\weq{I}{\setlength{\arraycolsep}{2.5pt}\begin{gathered}
R_{f,\varphi\cdot\psi} = (-1)^{m\cdot q}\cdot c_0{}^m\times\\
\begin{vmatrix}
a_0 & a_1 & a_2 & \hdotsfor{2} & a_m & 0 & 0 & \hdotsfor{2} & 0 & 0 & 0..0\\
0 & a_0 & a_1 & \hdotsfor{2} & a_{m-1} & a_m & 0 & \hdotsfor{2} & 0 & 0 & 0..0\\
0 & 0 & a_0 & \hdotsfor{2} & a_{m-2} & a_{m-1} & a_m & \hdotsfor{2} & 0 & 0 & 0..0\\
\hdotsfor{13}\\
0 & 0 & 0.. & a_0 & a_1 & \hdotsfor{3} & a_{m-2} & a_{m-1} & a_m & 0 & 0...\\
b_0 & b_1 & b_2.. & b_p & 0 & 0 & 0 & 0 & \hdotsfor{2} & 0 & 0 & 0...\\
0 & b_0 & b_1.. & b_{p-1} & b_p & 0 & 0 & 0 & \hdotsfor{2} & 0 & 0 & 0...\\
0 & 0 & b_0 & \ldots & b_{p-1} & b_p & 0 & 0 & \hdotsfor{2} & 0 & 0 & 0..0\\
\hdotsfor{13}\\
0 & 0 & \hdotsfor{4} & b_0 & \ldots & b_{p-2} & b_{p-1} & b_p & 0 & 0..0\\
0 & 0 & 0 & \ldots & e_{11} & e_{12} & e_{13} & \hdotsfor{3} & e_{1m} & e_{1,m+1} & ..e_{1,m+q}\\
0 & 0 & 0 & \ldots & 0 & e_{22} & e_{23} & \hdotsfor{3} & e_{2m} & e_{2,m+1} & ..e_{2,m+q}\\
0 & 0 & \hdotsfor{2} & 0 & 0 & e_{33} & \hdotsfor{3} & e_{3m} & e_{3,m+1} & ..e_{3,m+q}\\
\hdotsfor{13}\\
0 & 0 & 0 & \hdotsfor{5} & e_{qq} & e_{q,q+1} & \hdotsfor{2} & e_{q,m+q}
\end{vmatrix}.
\end{gathered}}
Die Elemente $e_{ik}$ der letzten $q$ Zeilen dieser Determinante sind die Differentialquotienten der Grössen $x^{q-1}\cdot f,\ x^{q-2}\cdot f\ldots x^0\cdot f$ nach $x^{m-1}\cdot\psi,\ x^{m-2}\cdot\psi\ldots x^0\cdot\psi,\ x^{q-1},\ x^{q-2}\ldots x^0$ und man erhält dieselben, indem man wie in Nr.~\XR{149} die Functionen $x^\nu\cdot f$ sich dargestellt denkt in der Form
\[
x^\nu\cdot f = \psi\cdot g_\nu(x) + h_\nu(x),
\]
wobei $g_\nu(x)$ vom Grade $m+\nu-q$ und $h_\nu(x)$ vom Grade $q-1$ ist. Insbesondere sind die $q^2$ Elemente, welche von den letzten $q$ Colonnen ausgeschnitten werden, die Differentialquotienten der $q$ Reste $h_\nu(x)$ nach $x^{q-1},\ x^{q-2}\ldots x^0$.

Zerfällt man daher nach dem Satze von Laplace die erhaltene Determinante in ihre beiden Factoren, so ist der erste, wie man unmittelbar erkennt, die Resultante
\weq{II}{\FolioM{164}
R_{f,\varphi} = \begin{vmatrix}
a_0 & a_1 & a_2 & \ldots & a_m & 0 & 0 & \ldots & 0\\
0 & a_0 & a_1 & \hdotsfor{2} & a_m & 0 & \ldots & 0\\
0 & 0 & a_0 & \hdotsfor{2} & a_{m-1} & a_m & \ldots & 0\\
\hdotsfor{9}\\
0 & 0 & 0 & \ldots & a_0 & a_1 & a_2 & \ldots & a_m\\
b_0 & b_1 & b_2 & \ldots & b_p & 0 & 0 & \hdotsfor{2}\\
0 & b_0 & b_1 & \ldots & b_{p-1} & b_p & 0 & \hdotsfor{2}\\
0 & 0 & b_0 & \ldots & b_{p-2} & b_{p-1} & b_p & \hdotsfor{2}\\
\hdotsfor{9}\\
0 & 0 & 0 & \hdotsfor{3} & b_0 & b_1\ \ldots & b_p
\end{vmatrix}.
}
Der zweite Factor aber ist — vergleiche Nr.~\XR{149} — als Functionaldeterminante der $q$ Reste vom Grade $q-1$, die sich bei Division von $x^{q-1}\cdot f,\ x^{q-2}\cdot f\ldots,\ x^0\cdot f$ mit $\psi$ ergeben, nichts anderes als die Resultante von $f$ und $\psi$ bis auf einen Zahlenfactor. Es ist nämlich nach Nr.~\XR{148}
\weq{III}{
R_{f,\psi} = (-1)^{mq}\cdot c_0{}^m\cdot
\left(\begin{array}{@{}lll@{}}
x^{q-1}\cdot f, & x^{q-2}\cdot f\ldots & x^0f\\
x^{q-1}, & x^{q-2} \GDots & x^0
\end{array}\right).
}
Die Functionaldeterminante rechts ist gerade der zweite Factor der Determinante (I), so dass wir, wenn wir in (I) für die Factoren ihre Werthe aus (II) und (III) einsetzen, erhalten:
\[
R_{f,\varphi\cdot\psi} = (-1)^{mq}\cdot c_0{}^m\cdot R_{f,\varphi}\cdot R_{f,\psi}\cdot \frac{1}{(-1)^{mq}c_0{}^m}
\]
oder:
\[
R_{f,\varphi\cdot\psi} = R_{f,\varphi}\cdot R_{f,\psi}.
\]

\Art{155}{155}{155. Beispiel}\textit{Beispiel} 1. Ich nehme die Resultante der Function
\[
f = a_0x^3 + a_1x^2 + a_1x + a_3
\]
und des Productes $\varphi\cdot\psi$, wo
\[
\begin{aligned}
\varphi &= b_0x^2+b_1x+b_2\\
\psi &= c_0x+c_1.
\end{aligned}
\]
Dieselbe ist zunächst dargestellt durch
\[
R_{f,\varphi\cdot\psi} =
\left(\begin{array}{@{}llllll@{}}
x^2f, & xf, & f, & x^2\varphi\psi, & x\varphi\psi, & \varphi\psi\\
x^5, & x^4, & x^3, & x^2, & x^1, & x^0
\end{array}\right),
\]
oder nach den geeigneten Transformationen durch
\[
R_{f,\varphi\cdot\psi} = (-1)^3\cdot c_0{}^3
\left(\begin{array}{@{}llllll@{}}
xf\psi, & f\psi, & x^2\varphi\psi, & x\varphi\psi, & x^0\varphi\psi, & f\\
x^4\psi, & x^3\psi, & x^2\psi, & x^1\psi, & x^0\psi, & x^0
\end{array}\right).
\]
Wir bezeichnen die Grössen des Zählers mit $y_1,\ y_2\ldots y_6$, und schreiben dieselben in der Form:
\[
\FolioM{165}\begin{aligned}
y_1 &= \psi\,(x^4a_0+x^3a_1+x^2a_2+xa_3)\\
y_2 &= \psi\,(x^3a_0+x^2a_1+xa_2+a_3)\\
y_3 &= \psi\,(x^4b_0+x^3b_1+x^2b_2)\\
y_4 &= \psi\,(x^3b_0+x^2b_1+xb_2)\\
y_5 &= \psi\,(x^2b_0+xb_1+b_2)\\
y_6 &= \psi\left(x^2\frac{a_0}{c_0}+x\frac{(a_1c_0)}{c_0{}^2}+\frac{c_0{}^2a_2-(c_0a_1)c_1}{c_0{}^3}\right)+\frac{a^3c_0{}^3-a_2c_0{}^2c_1+c_1{}^2c_0a_1-c_1{}^3a_0}{c_0{}^3}\\
&= \psi\,(x^2e_{11}+xe_{12}+e_{13})+e_{14}.
\end{aligned}
\]
Die partiellen Differentialquotienten dieser sechs Grössen nach $x^4\psi,\ x^3\psi,\ x^2\varphi,\ x^1\psi,\ x^0\psi,\ x^0$ liefern daher die Determinante:
\[
\Delta =
\begin{vmatrix}
a_0 & a_1 & a_2 & a_3 & 0 & 0 \\
0 & a_0 & a_1 & a_2 & a_3 & 0 \\
b_0 & b_1 & b_2 & 0 & 0 & 0 \\
0 & b_0 & b_1 & b_2 & 0 & 0 \\
0 & 0 & b_0 & b_1 & b_2 & 0 \\
0 & 0 & e_{11} & e_{12} & e_{13} & e_{14}
\end{vmatrix}
\]
oder
\[
\Delta = e_{14}\cdot
\begin{vmatrix}
a_0 & a_1 & a_2 & a_3 & 0 \\
0 & a_0 & a_1 & a_2 & a_3 \\
b_0 & b_1 & b_2 & 0 & 0 \\
0 & b_0 & b_1 & b_2 & 0 \\
0 & 0 & b_0 & b_1 & b_2
\end{vmatrix}.
\]
Der erste Factor $e_{14}$ ist aber nichts anderes als $\dfrac{(-1)^3\cdot R_{f,\psi}}{c_0{}^3}$; denn
\[
R_{f,\psi} =
\begin{vmatrix}
a_0 & a_1 & a_2 & a_3 \\
c_0 & c_1 & 0 & 0 \\
0 & c_0 & c_1 & 0 \\
0 & 0 & c_0 & c_1
\end{vmatrix}
= a_0c_1{}^3 - c_0c_1{}^2a_1 + c_0{}^2a_2c_0 - c_0{}^3a_3.
\]
Wir erhalten daher in der That:
\[
R_{f,\varphi\cdot\psi} =
\begin{vmatrix}
a_0 & a_1 & a_2 & a_3 & 0 \\
0 & a_0 & a_1 & a_2 & a_3 \\
b_0 & b_1 & b_2 & 0 & 0 \\
0 & b_0 & b_1 & b_2 & 0 \\
0 & 0 & b_0 & b_1 & b_2
\end{vmatrix}
\cdot
\begin{vmatrix}
a_0 & a_1 & a_2 & a_3 \\
c_0 & c_1 & 0 & 0 \\
0 & c_0 & c_1 & 0 \\
0 & 0 & c_0 & c_1
\end{vmatrix}
= R_{f,\varphi}\cdot R_{f,\psi}.
\]

\Folio{166}\textit{Beispiel} 2. Ist \textit{insbesondere} $\varphi$ eine Constante etwa gleich $\lambda$, so erhalten wir:
\[
R_{f,\lambda\varphi} = R_{f,\varphi}\cdot R_{f,\lambda}.
\]
Die Resultante aus einer Function $m^{\mathrm{ten}}$ Grades und einer Constante $\lambda$ ist aber dargestellt durch
\[
R_{f,\lambda} =
\begin{vmatrix}
\lambda & 0 & 0 & \hdotsfor{2} & 0\\
0 & \lambda & 0 & \hdotsfor{2} & 0\\
0 & 0 & \lambda & \hdotsfor{2} & 0\\
\hdotsfor{6}\\
\hdotsfor{6}\\
0 & 0 & \hdotsfor{2} & 0 & \lambda
\end{vmatrix}
= \lambda^m.
\]
Denn gemäss der Definition der Resultante in Nr.~\XR{130} und \XR{131} ist dieselbe eine Determinante, welche die Constanten der einen Function in so vielen Zeilen enthält, als der Grad der andern Function angiebt; in unserem Falle muss sie also die Coefficienten von $f$ in Null Zeilen, die von $\lambda$ in $m$ Zeilen enthalten. Demnach ist
\[
R_{f,\lambda\varphi} = \lambda^m\cdot R_{f,\varphi}.
\]

\SecMark{Fundamentalsatz der Algebra}\GSec{12}{\Example{30}Fundamentalsatz der Algebra.}

\Art{156}{156}{156. Transcendenter Theil des Beweises}\textit{Transcendenter Theil des Beweises.} Gauss hat bekanntlich den Satz bewiesen: \glqq Ist
\[
f(x) = x^n + a_1x^{n-1} + a_2x^{n-2} + \cdots + a^n = 0
\]
eine Gleichung $n^{\mathrm{ten}}$ Grades mit durchweg reellen Coefficienten, so giebt es immer einen reellen oder imaginären Werth $x=\xi_1$, für welchen die Gleichung identisch verschwindet.\grqq{}

Wir folgen hier dem dritten Beweise, den Gauss für diesen Satz erbracht und den Gordan wesentlich auf Eliminations- also Determinantenprocesse reducirt hat. (Vergl. M. A. Bd. X. 252.) Man weiss, dass der Beweis nicht durch rein algebraische Betrachtungen allein geliefert werden kann. Wir können jedoch den Beweis von dem Augenblicke an im Gebiete der Algebra weiter führen, wo wir uns überzeugt haben, dass jede Gleichung ungeraden Grades jedenfalls einen Werth von $x$ besitzt, für welchen sie besteht. Um aber dies zu erkennen, brauchen wir nur für $x$ einen Werth $\xi_1 > \Sigma a_g$ in $f$ zu substituiren, wo $\Sigma a_g$ die Summe aller absolut genommenen Coefficienten sein möge,
\Folio{167}dann überragt das erste Glied $(\Sigma a_g)^n$ der Gleichung alle andern an
absolutem Werthe. Je nachdem man also $x=+\Sigma a_g$ oder $x=-\Sigma a_g$
einträgt, wird das Substitutionsresultat positiv oder negativ. Es muss
also jedenfalls zwischen $+\Sigma a_g$ und $-\Sigma a_g$ ein Werth liegen, welcher
$f(x)$ verschwinden macht, und den wir dadurch ermitteln können, dass
wir diese Grenzen successive immer enger und enger ziehen. Hierin,
also in der Angabe der beiden Grenzen und der Möglichkeit sie zu
verengern, liegt das Charakteristische für die Transcendenz des Beweises.

Von hier ab jedoch können wir das Gebiet des Transcendenten
verlassen und unter der Voraussetzung, dass jede Gleichung \textit{ungeraden}
Grades mit reellen Coefficienten einen \Example{47}linearen Factor besitzt, in rein
algebraischer Weise zeigen:
\begin{quote}
\glqq Jede Gleichung besitzt einen linearen Factor.\grqq{}
\end{quote}

\Art{157}{157}{157. Gedankengang für den algebraischen Theil des Beweises}\textit{Gedankengang für den algebraischen Theil des Beweises.} Unsere
Aufgabe ist, die Operationen anzugeben, wie wir zum linearen Factor
gelangen. Damit ist dann auch der Beweis geliefert, dass derselbe
existirt. Wir bedienen uns dabei eines gewissen Recursionsverfahrens,
indem wir die Gleichungen ordnen in Bezug auf die Schwierigkeit sie
aufzulösen. Setzen wir dann voraus, dass jede leichter auflösbare
Gleichung einen linearen Factor besitzt, so können wir zeigen, dass
auch jede schwieriger zu lösende Gleichung einen solchen haben muss.
Zu dem Zwecke werden wir den Beweis erbringen, dass jede Gleichung
$f(x)=0$ sich immer in zwei Factoren spalten lässt, deren
mindestens einer gleich null gesetzt, leichter lösbar ist, als die Gleichung
$f(x)=0$ selbst, ausgenommen in einem einzigen Falle, den
wir besonders behandeln werden.

\Art{158}{158}{158. Classification der Gleichungen nach dem Grade ihrer Auflösbarkeit}\textit{Classification der Gleichungen nach dem Grade ihrer Auflösbarkeit.}
Wir können jede ganze Zahl $n$ in der Form schreiben:
\[ n = 2^{\mu}\cdot \nu, \]
wo $\nu$ eine ungerade Zahl, und $\mu$ alle Werthe von 0 bis $\infty$ annehmen
kann. Für $\mu=0$ erhalten wir alle ungeraden Zahlen. Alle Gleichungen,
deren Grad
\[ n = 2^{0}\cdot \nu \]
ist, sind nach Nr.~\XR{156} als leichter auflösbar zu erachten, als alle
übrigen und zwar um so leichter, je kleiner die ungerade Zahl $\nu$ ist.

An diese schliessen sich alle Gleichungen an vom Grade
\[ n = 2^{1}\cdot \nu, \]
sodann jene vom Grade
\[ n = 2^{2}\cdot \nu\, , \quad \text{u.\,s.\,w.,} \]
\Folio{168}bis endlich allgemein die Gleichungen folgen vom Grade
\[ n = 2^{\mu}\cdot \nu. \]
Es ist also in diesem Sinne beispielsweise eine Gleichung vierten
Grades als schwerer auflösbar zu betrachten als eine Gleichung sechsten
Grades, aber leichter als eine Gleichung zwölften Grades.

Wir nehmen dann an: Jede leichter auflösbare Gleichung, also
jede Gleichung, deren Grad
\[ n = 2^{\varrho}\cdot \nu \quad \text{oder} \quad n = 2^{\mu}\cdot \overline{\nu} \]
ist, wo $\varrho<\mu$, und $\overline{\nu}<\nu$, besitze einen linearen Factor. Dann lässt sich
zeigen, dass auch $f=0$ vom Grade
\[ n = 2^{\mu}\cdot \nu \]
einen solchen besitzt. Setzen wir nämlich einstweilen voraus, $f=0$
besitze überhaupt einen reellen oder imaginären Factor, so können
wir unschwer nachweisen, dass derselbe gleich null gesetzt eine leichter
auflösbare Gleichung repräsentirt als $f(x)=0$.

\Art{159}{159}{159. Voraussetzung: f(x)=0 besitze einen reellen Factor}\textit{Voraussetzung: $f(x)=0$ besitze einen reellen Factor.} Gesetzt,
es sei bereits gezeigt, dass $f=0$ überhaupt einen Factor $\varphi(x)$ vom
Grade $n_1$ besitze mit reellen Coefficienten, dann ist:
\begin{align*}
f &= \varphi\GDeg{n_1}{x}\cdot\psi\GDeg{n_2}{x},\\
\tag*{wobei} n_1 &= 2^{\mu_1}\cdot\nu_1\\
n_2 &= 2^{\mu_2}\cdot\nu_2,\\
\tag*{also} n &= n_1+n_2 = 2^{\mu}\cdot\nu = 2^{\mu_1}\cdot\nu_1 + 2^{\mu_2}\cdot\nu_2,
\end{align*}
Ist hier $\mu_1\leqq \mu$, dann ist $\varphi$ leichter auflösbar als $f$, da im ungünstigsten Falle dann $\nu_1<\nu$ sein muss; es besitzt sonach $\varphi$ einen
linearen Factor und folglich auch $f$. Ist aber $\mu_1>\mu$, also etwa $\mu_1=\mu+\varrho$,
dann ist
\begin{align*}
n &= 2^{\mu}\cdot\nu = 2^{\mu+\varrho}\cdot\nu_1 + 2^{\mu_2}\cdot\nu_2,\\
\tag*{oder} 2^{\mu_2}\cdot\nu_2 &= 2^{\mu}(\nu-2^{\varrho}\cdot\nu_1).
\end{align*}
Nun ist $\nu-2^{\varrho}\cdot \nu_1$ jedenfalls ungerade, da $\nu$ ungerade ist und nach
Voraussetzung $\varrho$ nicht null sein kann, also ist:
\begin{align*}
\mu_2 &= \mu\\
\tag*{und} \nu_2 &= \nu-2^{\varrho}\cdot\nu_1\\
\tag*{oder} \nu_2 &< \nu,
\end{align*}
folglich ist in diesem Falle der Factor $\psi(x)$ eine Gleichung, die leichter
zu lösen ist als $f(x)$, und $f(x)=0$ hat somit einen linearen Factor,
da ihn nach Voraussetzung $\psi(x)$ besitzt.

\Folio{169}Wir haben somit das Resultat: Sobald $f(x)=0$ einen reellen
Factor $\varphi(x)$ besitzt, besitzt es auch einen linearen Factor.

\Art{160}{160}{160. Voraussetzung: f(x)=0 besitze einen imaginären Factor}\textit{Voraussetzung: $f(x)=0$ besitze einen imaginären Factor.}
Nehmen wir an, $f(x)=0$ habe den Factor
\[ \varphi(x) = p(x)+i\cdot q(x) = p+iq, \]
dann muss es nothwendig, da nur reelle Coefficienten in $f=0$ auftreten
sollen, auch den Factor
\[ \chi(x) = p(x)-iq(x) = p-iq \]
besitzen. Haben dann $\varphi(x)$ und $\chi(x)$ einen Theiler gemein, so kann
dies nur davon herrühren, dass $p(x)$ und $q(x)$ denselben als gemeinschaftlichen
Theiler haben, der in Folge dessen reell sein muss. Daraus
folgt aber, dass dann auch $f(x)$ diesen reellen Factor besitzt, und somit
auch einen linearen Factor.

Haben aber $\varphi(x)$ und $\chi(x)$ keinen gemeinsamen Theiler, so kann
man nach Nr.~\XR{128} $(n)$ zwei Functionen $A(x)$ und $B(x)$ so finden, dass
\weq{1}{A\GDeg{n_1-1}{x}\cdot\varphi\GDeg{n_1}{x} + B\GDeg{n_1-1}{x}\,\chi\GDeg{n_1}{x} = 1 = A\cdot(p+iq)+B\cdot(p-iq)}
ist. Ausserdem ist $f$ darstellbar in den Formen:
\weq{2}{\begin{cases} f = [p(x)+iq(x)]L(x) = [p+iq]\cdot L \\ f = [p(x)-iq(x)]M(x) = [p-iq]\cdot M. \end{cases}}
Multipliciren wir Gleichung (1) mit $f(x)$, so erhalten wir
\[ f(x) = A\cdot f\cdot(p+iq) + B\cdot f\cdot(p-iq) \]
oder wegen der Relationen (2)
\[ f(x) = A\cdot M\cdot(p^2+q^2) + B\cdot L\cdot(p^2+q^2) \]
\begin{align*}
\tag*{oder} f(x) &= (p^2+q^2)(A\cdot M + B\cdot L).
\end{align*}
Nun ist aber $p^2+q^2$ reell, und so lange der Grad von $p^2+q^2<n$,
also der von $\varphi<\tfrac{n}{2}$ ist, besitzt folglich $f$ auch in diesem Falle einen
reellen Factor. Wäre $\varphi(x)$ vom Grade $\varrho>\tfrac{n}{2}$ gewesen, so hätten wir
die eben gemachten Schlüsse in Bezug auf den andern Factor $\psi(x)$
ziehen können, so dass also nach Nr.~\XR{159} in jedem der beiden Fälle
$f(x)$ einen linearen Factor besitzt. Der Fall, wo der Grad von
$\varphi(x)=p(x)+iq(x)$ gleich $\tfrac{n}{2}$ ist, also $p^2+q^2$ den nämlichen Grad
in $x$ hat, wie $f(x)$ selbst, bedarf einer speciellen Untersuchung. Wir
sind also zu folgendem Resultate gelangt:
\begin{quote}
\Folio{170}\glqq Besitzt $f(x)=0$ überhaupt einen reellen Factor, oder einen
imaginären Factor vom Grade $n_1<\tfrac{n}{2}$, so besitzt $f(x)=0$
auch immer einen linearen Factor.\grqq{}
\end{quote}

Es bleibt also noch zu beweisen: 1) dass jede Gleichung $f(x)=0$
irgend einen Factor $\varphi(x)$ besitzen muss; 2) dass, wenn dieser Factor
von der Form $p(x)+iq(x)$ ist und vom Grade $\tfrac{n}{2}$, die Annahme, $p(x)$
und $q(x)$ hätten dann keinen gemeinschaftlichen Factor, entweder zu
einem Widerspruche führt, oder wenn nicht, dass dann ein reeller
Factor a priori vorhanden ist.

\Art{161}{161}{161. Beweis, dass jede Gleichung in Factoren gespalten werden kann}\textit{Beweis, dass jede Gleichung in Factoren gespalten werden kann.}
Um zu zeigen, dass jede Gleichung $f(x)=0$ einen Factor besitzen
muss, bilden wir die beiden Functionen:
\weq{I}{\begin{cases} \dfrac{f(x+u)+f(x-u)}{2} = F(x) \\[9pt] \dfrac{f(x+u)-f(x-u)}{2u} = \Phi(x). \end{cases}}
Die Resultante der beiden Functionen in Bezug auf $x$ sei $R_{F,\Phi}$. Multipliciren
wir die zweite Gleichung mit $u$ und addiren sie zur ersten,
so kommt:
\[ f(x+u) = F(x) + u\,\Phi(x) \]
und nach dem Satze
\[ R_{f,\varphi} = R_{f+\lambda\varphi,\varphi} \quad \text{(vgl. Nr.~\XR{145})} \]
stimmt die Resultante $R_{F,\Phi}$ der beiden Functionen (I) überein mit der
Resultante $R_{f(x+u),\Phi(u)} = P_{(u)}$ der beiden Functionen
\weq{II}{\begin{cases} f(x+u) \quad \text{und} \\ \dfrac{f(x+u)-f(x-u)}{2u} = \Phi(x). \end{cases}}
Diese Resultante $R_{f,\Phi} = P_{(u)}$ der beiden letzten Functionen kann,
gleich null gesetzt, als Gleichung für $u$ aufgefasst werden und es
fragt sich jetzt, ist sie als solche leichter lösbar als $f$ oder nicht.
Im ersten Falle hat alsdann nach Voraussetzung $P_{(u)}=0$ einen linearen
Factor, d.\,h. man kann einen Werth $u$ berechnen, so dass $R_{f,\varphi}$ verschwindet.
Trägt man diesen speciellen Werth von $u$, den wir mit
$v$ bezeichnen wollen, in die beiden Functionen (II) ein, so besitzen
dieselben einen gemeinschaftlichen Factor, da $R_{f,\varphi}$ verschwindet, folglich
besitzt $f(x+u)$ selbst einen Factor, also auch $f(x)$. Dies gilt
auch, wenn zufälliger Weise $v=0$ ist. Nun ist aber in der That
\Folio{171}$R_{f,\varphi} = P_{(u)} = 0$ eine leichter lösbare Gleichung als $f(x) = 0$. Denn
denken wir uns $f(x+u)$ nach $x$ und $u$ geordnet, so ist
\[ f(x+u) = x^n + p_1x^{n-1} + p_2x^{n-2} + \cdots p_n, \]
wo $p_1, p_2 \ldots p_n$ Functionen von $u$ vom bezw. $1^{\mathrm{ten}}$, $2^{\mathrm{ten}}, \ldots n^{\mathrm{ten}}$ Grade
sind. Ebenso wird $\Phi$, in welcher sich wegen der Subtraction
$f(x+u) - f(x-u)$ einmal die höchste Potenz von $x$ weghebt, und
anderntheils wegen des Divisors $u$ auch der Grad in $u$ um 1 sich
erniedrigt, von der Form sein:
\[ \Phi = x^{n-1} + q_1x^{n-2} + q_2x^{n-3} + \cdots q_{n-1}, \]
wo $q_1, q_2 \ldots q_{n-1}$ Functionen von $u$ bezw. $1^{\mathrm{ten}}$, $2^{\mathrm{ten}}, \ldots (n-1)^{\mathrm{ten}}$ Grades
sind. Die Resultante $R_{f,\varphi}$ in $u$ ist somit (vgl. Nr.~\XR{142}) vom Grade
\[ n(n-1). \]
Nun enthalten aber anderntheils die beiden Functionen (I) die Grösse $u$
nur in geraden Potenzen, wovon man sich unmittelbar überzeugt, wenn
man die einzelnen Binome $(x\pm u)^\varrho$ entwickelt und die Addition bezw.
Subtraction ausführt. Es kann also auch die Resultante derselben,
die mit der Resultante der beiden Functionen (II) übereinstimmt, nur
eine Function von $u^2$ sein, und folglich lässt sich durch die Substitution
$u^2 = w$ ihr Grad erniedrigen auf $\tfrac{n(n-1)}{2}$. Da nun $n = 2^\mu \cdot \nu$ ist,
so ist
\[ \frac{n(n-1)}{2} = 2^{\mu-1} \cdot \nu \cdot (2^\mu \cdot \nu - 1) \]
oder, weil der Factor $2^\mu \cdot \nu - 1$ ungerade ist, solange $\mu > 0$, was immer
vorausgesetzt werden kann,
\[ \frac{n(n-1)}{2} = 2^{\mu-1} \cdot \bar{\nu}. \]
Der Grad der Resultante besitzt also ein kleineres $\mu$ als der Grad
von $f$; folglich hat die Resultante eine Wurzel, die wir mit $v = \sqrt{w}$
bezeichnen können, da $P_{(u)}$ in $u$ quadratisch ist. Wird dieser Werth
$u = v$ in $f = f(x+u)$ und $\varphi = \tfrac{f(x+u) - f(x-u)}{2u}$ eingetragen, so
verschwindet $R_{f,\varphi}$, d.\,h. $f(x+v)$ und $\varphi$ haben einen gemeinschaftlichen
Theiler, und sonach auch $f(x)$ allein einen Factor. Ist $v$ reell, so
ist auch dieser Factor reell. Ist dagegen $v$ complex oder rein imaginär,
so wird der Factor von $f$ im Allgemeinen gleichfalls imaginär sein.

\Art{162}{162}{162. Der Ausnahmefall}\textit{Der Ausnahmefall.} Es bleibt also noch der Fall zu behandeln,
in welchem dieser Factor von $f(x)$ complex und vom Grade $\tfrac{n}{2}$
ist, nämlich
\[ \FolioM{172}\varphi(x) = p(x) + iq(x) \]
und $p(x)$ und $q(x)$ keinen gemeinschaftlichen Theiler haben.

Nehmen wir nämlich an, $\varphi(x)$ sei vom Grade $\tfrac{n}{2}$; der andere
\Example{10}conjugirt complexe Factor ist alsdann
\begin{gather*}
\psi(x) = p(x) - iq(x) \quad \text{und}\\
f(x) = \varphi(x) \cdot \psi(x) = p^2 + q^2 \tag{1}
\end{gather*}
sei die einzig mögliche Zerlegung von $f(x)$. Hat aber $f(x)$ den Factor
$\varphi(x)$, so besitzt $f(x+v)$ den Factor $\varphi(x+v)$ und $f(x+v)$ ist von
der Form:
\weq{2}{f(x+v) = \varphi(x+v) \cdot \psi(x+v).}
Ebenso ist aber auch
\weq{3}{f(x-v) = \varphi(x-v) \cdot \psi(x-v).}
Nun soll nach Voraussetzung $f(x+v)$ in keiner anderen Weise zerlegbar
sein, als in der unter (1) angedeuteten, und da überdies
\[ \Phi = \frac{f(x+v) - f(x-v)}{2v} \]
mit $f(x+v)$ einen gemeinschaftlichen Factor besitzt, so besitzt
diesen ausser
\begin{align*}
f(x+v) &= \varphi(x+v)\cdot\psi(x+v),\\
\tag*{auch} f(x-v) &= \varphi(x-v)\cdot\psi(x-v).
\end{align*}
Dies ist nur möglich, wenn entweder
\[
\begin{array}{@{}l@{\quad}l@{}}
1) & \varphi(x+v) = \varphi(x-v) \quad \text{oder}\\
2) & \psi(x+v) = \psi(x-v) \quad \text{oder}\\
3) & \varphi(x+v) = \psi(x-v) \quad \text{oder}\\
4) & \psi(x+v) = \varphi(x-v).
\end{array}
\]
Man kann zunächst zeigen, dass die beiden ersten Annahmen auf
Widersprüche führen.

Denn im ersten Falle müsste
\[ \varphi(x-v) - \varphi(x+v) \]
identisch null sein. Das ist nur möglich, wenn die Coefficienten der
Potenzen von $x$ einzeln verschwinden. Dieser Ausdruck ist aber vom
Grade $\tfrac{n}{2} - 1$ in $x$ und das Glied mit der Potenz $x^{\frac{n}{2}-1}$ rührt einzig
und allein von der Differenz $(x-v)^{\frac{n}{2}} - (x+v)^{\frac{n}{2}}$ her, hat also den
\Folio{173}Coefficienten $-n \cdot v$. Da $v$ nicht null ist, so ist diese Identität unmöglich.
Dieselbe Schlussweise lehrt, dass auch der zweite Fall nicht
eintreten kann.

Was die dritte Annahme betrifft
\[ \varphi(x+v) = \psi(x-v), \]
so setzen wir zunächst voraus, dass $v$ eine complexe Grösse sein
möge, dass also die Identität bestehe
\weq{I}{\varphi(x+\alpha+i\beta) = \psi(x-\alpha-i\beta)}
oder ausführlicher
\[ p(x+\alpha+i\beta) + iq(x+\alpha+i\beta) = p(x-\alpha-i\beta) - iq(x-\alpha-i\beta). \]
Vertauscht man hier $i$ mit $-i$, so erhält man
\[ p(x+\alpha-i\beta) - iq(x+\alpha-i\beta) = p(x-\alpha+i\beta) + iq(x-\alpha+i\beta) \]
oder
\weq{II}{\psi(x+\alpha-i\beta) = \varphi(x-\alpha+i\beta).}
Ersetzt man in (I) $x$ durch $x-2\alpha$, so erhält man:
\weq{III}{\varphi(x-\alpha+i\beta) = \psi(x-3\alpha-i\beta);}
also durch Comparation von (II) mit (III)
\[ \psi(x-i\beta+\alpha) = \psi(x-i\beta-3\alpha). \]
Da diese Identität für jeden Werth von $x$ bestehen soll, so müssen
die Coefficienten der Potenzen von $x$ einzeln verschwinden. Es muss
also insbesondere der Coefficient der höchsten in der Identität noch
auftretenden Potenz $x^{\frac{n}{2}-1} = 0$ sein. Derselbe rührt einzig und allein
von der Differenz her:
\[ \{x + (\alpha - i\beta)\}^{\frac{n}{2}} - \{x - (3\alpha + i\beta)\}^{\frac{n}{2}}, \]
ist also:
\[ \frac{n}{2}(\alpha - i\beta) + \frac{n}{2}(3\alpha + i\beta) = 2n\alpha. \]
Daraus folgt: $\alpha$ muss selbst verschwinden, d.\,h. $v$ kann keine complexe
Grösse sein. Ist aber $v$ rein imaginär, also
\[ v = i\beta, \]
so geht unsere Voraussetzung (3) über in
\[ \varphi(x+i\beta) = \psi(x-i\beta) \]
\begin{equation*}
\tag*{oder:} \FolioM{174}p(x+i\beta) + iq(x+i\beta) = p(x-i\beta) - iq(x-i\beta).
\end{equation*}
Hat also die linke Seite die Form
\[ A + iB, \]
so muss die rechte Seite, da sie durch Vertauschung von $i$ mit $-i$
aus der linken hervorgeht, dargestellt sein durch
\[ A - iB. \]
Da aber beide Ausdrücke einander gleich sein sollen, so muss
\[ B = 0 \]
sein. Dann hat aber $\varphi(x+i\beta)$ nur reelle Coefficienten, also $f(x+v)$
einen reellen Factor $A(x)$ und somit auch einen linearen. Dieselben
Resultate ergeben sich auf gleichem Wege bei Discussion der vierten
Annahme.

Wir kommen zum Schlusse: Ist der imaginäre Factor $\varphi = p(x) + iq(x)$ von $f$ vom Grade $\tfrac{n}{2}$, so besitzt, wenn $p(x)$ und $q(x)$ keinen
gemeinschaftlichen Theiler haben, $f(x+v)$ einen reellen Factor, also
auch einen linearen und demnach auch $f(x)$ einen linearen.

Es ist somit der Beweis geliefert, dass $f(x) = 0$ in jedem Falle
einen linearen Factor haben muss. Wir erhalten denselben, indem
wir die in Nr.~\XR{161} geschilderten Operationen so lange anwenden, bis
wir schliesslich auf eine Resultante kommen, für welche $\mu = 0$, die
also von ungeradem Grade ist.

\textit{Anmerkung.} Aus der Thatsache, dass jede Gleichung $n^{\mathrm{ten}}$ Grades
mindestens eine Wurzel hat, geht unmittelbar hervor, dass sie $n$
Wurzeln besitzt. Denn dividirt man die Gleichung mit dem einen
linearen Factor, so erhält man eine Function $(n-1)^{\mathrm{ten}}$ Grades als
Quotient, welche gleich null gesetzt, ebenso wie die ursprüngliche
Gleichung, eine Wurzel besitzen muss.

\SecMark{Zusammenhang der Resultante mit den Wurzeln der Gleichungen}\GSec{13}{Zusammenhang der Resultante mit den Wurzeln der Gleichungen.}

\Art{163}{163}{163. Berechnung der gemeinsamen Wurzeln zweier Gleichungen}\textit{Berechnung der gemeinsamen Wurzeln zweier Gleichungen.}
Sind
\[
\begin{aligned}
f(x) &= x^m + a_1x^{m-1} + a_2x^{m-2} + \cdots + a_m = 0\\
\varphi(x) &= x^n + b_1x^{n-1} + b_2x^{n-2} + \cdots + b_n = 0
\end{aligned}
\]
zwei Gleichungen vom $m^{\mathrm{ten}}$ und $n^{\mathrm{ten}}$ Grade, die beide für den gemeinschaftlichen
Werth $x = \alpha$ befriedigt werden, so kann man sich den
\Folio{175}Werth dieser \Example{32}gemeinschaftlichen Wurzel in folgender Weise verschaffen. Man bildet sich die $m+n-2$ Gleichungen:
\weq{I}{
\left\{
\begin{array}{@{\,}l@{\quad}l@{}}
\alpha^0 f(\alpha) = 0, & \alpha f(\alpha) = 0, \cdots \alpha^{n-2} f(\alpha) = 0\\
\alpha^0 \varphi(\alpha) = 0, & \alpha \varphi(\alpha) = 0, \cdots \alpha^{m-2} \varphi(\alpha) = 0.
\end{array}
\right.
}
Sie enthalten linear und homogen die $m+n-1$ Unbekannten
\[
\alpha^0, \quad \alpha^1, \quad \alpha^2 \ldots \alpha^{m+n-2}
\]
und man kann daher ihre Werthe nach Nr.~\XR{102} in eindeutiger Weise bestimmen.

Ist speciell $m=n$, so kann man statt des Gleichungssystemes (I) $n-1$ Gleichungen des Systemes
\weq{II}{
p_i = c_{i1}\alpha^{n-1} + c_{i2}\alpha^{n-2} + \cdots c_{in}\alpha^0 = 0
}
benutzen. Dieselben sind (vergl. Nr.~\XR{148}) die Coefficienten von $y^{n-i}$ in der Entwicklung der Function:
\[
\frac{1}{y-x}\{f(x)\varphi(y) - \varphi(x)f(y)\} = \sum_{i=1}^{i=n} p_i y^{n-i}
\]
und verschwinden offenbar für $x=\alpha$, wenn gleichzeitig sowohl $f(\alpha)$ als $\varphi(\alpha)$ verschwinden.

Das System (II) ist wieder linear und homogen in den $n$ Unbekannten
\[
\alpha^0, \quad \alpha^1, \quad \alpha^2 \ldots \alpha^{n-1}.
\]
Wenn die beiden Functionen $f$ und $\varphi$ mehr als einen linearen Factor gemeinschaftlich haben, so ist es natürlich nicht möglich, dieselben auf diesem Wege zu bestimmen, wie schon daraus erhellt, dass sowohl Gleichungssystem (I) als (II) Systeme von homogenen und linearen Gleichungen sind, die als solche nur eine einzige Lösung zulassen.

\Art{164}{164}{164. Die Differentialquotienten der Resultante}\textit{Die Differentialquotienten der Resultante.} Wir hatten in Nr.~\XR{131} als Ausdruck für die Resultante $R_{f,\varphi}$ erhalten:
\[
R_{f,\varphi} = \overline{A}\GDeg{n-1}{x}\,f\GDeg{m}{x} + \overline{B}\GDeg{m-1}{x}\,\varphi\GDeg{n}{x}.
\]
Differenziren wir diese Gleichung nach einem Coefficienten von $f$ oder $\varphi$, also etwa nach $a_\nu$, so erhalten wir:
\[
\frac{\partial R_{f,\varphi}}{\partial a_\nu} = \frac{\partial \overline{A}}{\partial a_\nu}\cdot f + \overline{A}\cdot x^{n-\nu} + \frac{\partial \overline{B}}{\partial a_\nu}\cdot \varphi.
\]
Ist nun $\alpha$ eine gemeinschaftliche Wurzel der beiden Gleichungen $f$ und $\varphi$, so geht daraus, wegen $f(\alpha)=0$, $\varphi(\alpha)=0$, die Relation hervor,
\weq{1}{
\frac{\partial R_{f,\varphi}}{\partial a_\nu} = \overline{A}\GDeg{n-1}{\alpha}\cdot \alpha^{n-\nu}.
}
\Folio{176}Da man ebenso erhält:
\weq{2}{
\frac{\partial R_{f,\varphi}}{\partial a_\mu} = \overline{A}\GDeg{n-1}{\alpha}\cdot \alpha^{n-\mu},
}
so ergiebt sich aus diesen beiden Relationen die Proportion
\[
\frac{\partial R_{f,\varphi}}{\partial a_\nu} : \frac{\partial R_{f,\varphi}}{\partial a_\mu} = \alpha^{n-\nu} : \alpha^{n-\mu}.
\]
Man erkennt also, dass die partiellen Differentialquotienten der Resultante nach den Coefficienten von $f$ oder $\varphi$ der Reihe nach proportional sind den verschiedenen Potenzen der gemeinschaftlichen Wurzel $\alpha$. Man kann aus dieser Eigenschaft unter anderm auch eine Reihe von partiellen Differentialgleichungen ableiten, welche charakteristische Gleichungen sind für die Resultante.

\Art{165}{165}{165. Zusammenhang zwischen den Coefficienten und Wurzeln einer Gleichung}\textit{Zusammenhang zwischen den Coefficienten und \Example{74}Wurzeln einer Gleichung.} Die Thatsache, dass jede Gleichung $n^{\mathrm{ten}}$ Grades $n$ Wurzeln $\alpha_1 \alpha_2 \ldots \alpha_n$ besitzt, sich also in ein Product von $n$ linearen Factoren zerfällen lässt, lehrt, dass die Coefficienten der Gleichung in einem innern Zusammenhange mit den Wurzeln derselben stehen. Man findet diese Beziehungen in der That direct, wenn man in den beiden Darstellungen der Gleichung $f$:
\[
\begin{aligned}
f &= (x-\alpha_1)(x-\alpha_2)\cdots(x-\varrho_n) = 0\\
f &= x^n + a_1 x^{n-1} + a_2 x^{n-2} \cdots + a_{n-1}x + a_n = 0
\end{aligned}
\]
die Coefficienten gleich hoher Potenzen von $x$ vergleicht.

Man erhält so in bekannter Weise die Grössen $a_i$ ausgedrückt in \Example{67}symmetrischen Functionen der Wurzeln
\[
\alpha_1 \quad \alpha_2 \quad \alpha_3 \ldots \alpha_n.
\]
Um diese symmetrischen Functionen zu ermitteln, kann man auch in folgender Weise vorgehen.

Man bildet die $n$ Gleichungen:
\[
f(\alpha_1) = 0, \quad f(\alpha_2) = 0, \quad f(\alpha_3) = 0 \ldots f(\alpha_n) = 0,
\]
die linear sind in den $n$ Coefficienten $a_1, a_2 \ldots a_n$, und also zu deren Berechnung gerade ausreichen, wenn alle Wurzeln verschieden sind.

Die Matrix dieses Systems von Gleichungen für $a_0, a_1 \ldots a_n$ ist dargestellt durch:
\weq{$A$}{
\begin{vmatrix}
\alpha_1{}^n, & \alpha_1{}^{n-1}, & \alpha_1{}^{n-2} & \ldots & 1\\
\alpha_2{}^n, & \alpha_2{}^{n-1}, & \alpha_2{}^{n-2} & \ldots & 1\\
\alpha_3{}^n, & \hdotsfor{3} & 1\\
\hdotsfor{5}\\
\alpha_n{}^n, & \alpha_n{}^{n-1}, & \alpha_n{}^{n-2} & \ldots & 1
\end{vmatrix}.
}
\Folio{177}Bezeichnen wir wie früher (vergl. Nr.~\XR{112}) die mit wechselndem Vorzeichen genommenen $n+1$ Determinanten derselben, welche durch Unterdrückung der bezw. $1^{\mathrm{ten}}$, $2^{\mathrm{ten}} \ldots (n+1)^{\mathrm{ten}}$ Colonne entstehen, mit
\[
p_0, \quad p_1, \quad p_2 \ldots p_x,
\]
so erhalten wir:
\[
a_n = \frac{p_n}{p_0}, \quad a_{n-1} = \frac{p_{n-1}}{p_0}, \quad a_{n-2} = \frac{p_{n-2}}{p_0}, \ldots a_1 = \frac{p_1}{p_0}.
\]
Nun ist die Determinante $p_0$ dargestellt durch:
\[
p_0 =
\begin{vmatrix}
\alpha_1{}^{n-1}, & \alpha_1{}^{n-2} & \ldots & 1\\
\alpha_2{}^{n-1}, & \alpha_2{}^{n-2} & \ldots & 1\\
\alpha_3{}^{n-1}, & \hdotsfor{2} & 1\\
\hdotsfor{4}\\
\alpha_n{}^{n-1}, & \alpha_n{}^{n-2} & \ldots & 1
\end{vmatrix}.
\]
Diese Determinante ist aber (vergl. Beispiel 2 und 3 in Nr.~\XR{40}) nichts anderes als das Differenzenproduct
\[
\begin{array}{@{}r@{}l@{}r@{}}
\Delta_\alpha = (\alpha_1-\alpha_2) & (\alpha_1-\alpha_3)\,\ldots\, & (\alpha_1-\alpha_n)\\
 & (\alpha_2-\alpha_3)\,\ldots\, & (\alpha_2-\alpha_n)\\
 & & (\alpha_{n-1}-\alpha_n)\rlap{,}
\end{array}
\]
und man erkennt ebenso aus dem angeführten Beispiele, dass alle Determinanten der Matrix ($A$) durch dieses Differenzenproduct theilbar sind, so dass wir also auf diese Weise die Coefficienten $a_i$ in der That ausgedrückt erhalten durch ganze symmetrische Functionen der Wurzeln.

\Art{166}{166}{166. Beispiel}\textit{Beispiel.} Es sei
\begin{gather*}
f(x) = x^4 + a_1 x^3 + a_2 x^2 + a_3 x + a_4 = 0\\
\tag*{und} \alpha_1, \quad \alpha_2, \quad \alpha_3, \quad \alpha_4
\end{gather*}
seien die Wurzeln dieser Gleichung. Es ist dann:
\[
\begin{aligned}
f(\alpha_1) &= \alpha_1{}^4 + a_1\alpha_1{}^3 + a_2\alpha_1{}^2 + a_3\alpha_1 + a_4 = 0\\
f(\alpha_2) &= \alpha_2{}^4 + a_1\alpha_2{}^3 + a_2\alpha_2{}^2 + a_3\alpha_2 + a_4 = 0\\
f(\alpha_3) &= \alpha_3{}^4 + a_1\alpha_3{}^3 + a_2\alpha_3{}^2 + a_3\alpha_3 + a_4 = 0\\
f(\alpha_4) &= \alpha_4{}^4 + a_1\alpha_4{}^3 + a_2\alpha_4{}^2 + a_3\alpha_4 + a_4 = 0.
\end{aligned}
\]

Die Matrix dieses Systems ist:
\weq{$A$}{
\begin{vmatrix}
\alpha_1{}^4 & \alpha_1{}^3 & \alpha_1{}^2 & \alpha_1 & 1\\
\alpha_2{}^4 & \alpha_2{}^3 & \alpha_2{}^2 & \alpha_2 & 1\\
\alpha_3{}^4 & \alpha_3{}^3 & \alpha_3{}^2 & \alpha_3 & 1\\
\alpha_4{}^4 & \alpha_4{}^3 & \alpha_4{}^2 & \alpha_4 & 1
\end{vmatrix}
}
\Folio{178}Die Determinante
\[
p_0 =
\begin{vmatrix}
\alpha_1{}^3 & \alpha_1{}^2 & \alpha_1 & 1\\
\alpha_2{}^3 & \alpha_2{}^2 & \alpha_2 & 1\\
\alpha_3{}^3 & \alpha_3{}^2 & \alpha_3 & 1\\
\alpha_4{}^3 & \alpha_4{}^2 & \alpha_4 & 1
\end{vmatrix}
= \Delta_\alpha
\]
hat den Werth:
\[
p_0 = (\alpha_1-\alpha_2)(\alpha_1-\alpha_3)(\alpha_1-\alpha_4)(\alpha_2-\alpha_3)(\alpha_2-\alpha_4)(\alpha_3-\alpha_4) = \Delta_\alpha.
\]
Ebenso findet man:
\[
\begin{aligned}
p_4 &= +\alpha_1\alpha_2\alpha_3\alpha_4 \cdot \Delta_\alpha \\
p_3 &= -(\alpha_1\alpha_2\alpha_3 + \alpha_1\alpha_2\alpha_4 + \alpha_1\alpha_3\alpha_4 + \alpha_2\alpha_3\alpha_4) \cdot \Delta_\alpha \\
p_2 &= +(\alpha_1\alpha_2 + \alpha_1\alpha_3 + \alpha_1\alpha_4 + \alpha_2\alpha_3 + \alpha_2\alpha_4 + \alpha_3\alpha_4) \cdot \Delta_\alpha \\
p_1 &= -(\alpha_1 + \alpha_2 + \alpha_3 + \alpha_4) \cdot \Delta_\alpha.
\end{aligned}
\]
Folglich erhalten wir als Relationen zwischen den Coefficienten und den Wurzeln von $f$:
\[
\left.
\begin{aligned}
a_1 &= -\sum_{1}^{4} \alpha_i \\
a_2 &= +\sum_{1}^{4} \alpha_i \alpha_k \\
a_3 &= -\sum_{1}^{4} \alpha_i \alpha_k \alpha_\varrho \\
a_4 &= +\alpha_1 \alpha_2 \alpha_3 \alpha_4
\end{aligned}
\right\}
\quad i < k < \varrho.
\]

\Art{167}{167}{167. Die Potenzsummen der Wurzeln}\textit{Die \Example{57}Potenzsummen der Wurzeln.} Von den weiteren verschiedenartigen Beziehungen, welche zwischen den Coefficienten $a_i$ und Wurzeln $\alpha_i$ einer Gleichung bestehen, mögen hier nur noch die Relationen zwischen den Coefficienten und den Summen
\[
s_\varrho = \alpha_1{}^\varrho + \alpha_2{}^\varrho + \alpha_3{}^\varrho + \cdots \alpha_n{}^\varrho
\]
der Potenzen aller Wurzeln einer Gleichung erwähnt sein. Bildet man nämlich die erste Ableitung von $f(x)$ einmal in der Form:
\[
f'(x) = nx^{n-1} + (n-1)a_1 x^{n-2} + (n-2)a_2 x^{n-3} + \cdots a_{n-1},
\]
dann aber auch in der Form
\[
f'(x) = \frac{f(x)}{x-\alpha_1} + \frac{f(x)}{x-\alpha_2} + \frac{f(x)}{x-\alpha_3} + \cdots \frac{f(x)}{x-\alpha_n}
\]
und vergleicht in den beiden Ausdrücken die Coefficienten gleich hoher Potenzen von $x$, so erhält man die unter dem Namen \glqq \Example{52}Newton'sche Identitäten\grqq{} bekannten Formeln:
\weq{I}{\FolioM{179}
\left\{\begin{array}{@{\,}l@{}}
s_1 + 1\cdot a_1 = 0\\
s_2 + a_1s_1 + 2\cdot a_2 = 0\\
s_3 + a_1s_2 + a_2s_3 + 3\cdot a_3 = 0\\
\hdotsfor{1}\\
s_{n-1} + a_1s_{n-2} + a_2s_{n-3} + \cdots (n-1)a_{n-1} = 0.
\end{array}\right.
}
Hiebei ist unter $s_1, s_2, s_3 \ldots s_{n-1}$ die Summe aller ersten, zweiten,
dritten, $\ldots$ $(n-1)^{\mathrm{ten}}$ Potenzen aller Wurzeln zu verstehen.

Zu diesen Formeln (I) erhält man noch eine zweite Reihe Formeln für die
höheren Potenzsummen auf folgende Weise. Man multiplicirt $f(x) = 0$ mit
$x^m$, so kommt:
\[
x^{n+m} + a_1 x^{n+m-1} + a_2 x^{n+m-2} + \cdots a_n x^m = 0.
\]
Da diese Gleichung immer noch für jede der $n$ Wurzeln $\alpha_i$
verschwindet, so erhält man hieraus:
\[
\alpha_i^{n+m} + a_1 \alpha_i^{n+m-1} + a_2 \alpha_i^{n+m-2} + \cdots a_n \alpha_i^m = 0.
\]
Setzt man $i = 1, 2, 3 \ldots n$ und addirt alle $n$ Relationen, so kommt:
\[
s_{n+m} + a_1 s_{n+m-1} + a_2 s_{n+m-2} + \cdots a_n s_m = 0.
\]
Für $m = 0, 1, 2 \ldots$ entstehen daraus, da $s_0 = n$, die Relationen:
\weq{II}{
\left\{\begin{array}{@{\,}l@{}l@{}l@{}r@{}}
s_n & {}+ a_1s_{n-1} & {}+ a_2s_{n-2} & {}+ \cdots n\,a_n = 0\\
s_{n+1} & {}+ a_1s_n & {}+ a_2s_{n-1} & {}+ \cdots a_ns_1 = 0\\
s_{n+2} & {}+ a_1s_{n+1} & {}+ a_2s_n & {}+ \cdots a_ns_2 = 0\\
\hdotsfor{4}\\
s_{n+m} & {}+ a_1s_{n+m-1} & \ \ldots & {}+ a_ns_m = 0.
\end{array}\right.
}
Von diesen Formeln (I) und (II) werden wir alsbald Gebrauch machen
Sie sind linear in $s$ und in $a$ und man kann daher nach den in \S\,8
gegebenen Methoden in einfacher Weise sowohl die Werthe von $s_\varrho$ in
Function der Coefficienten $a_i$ als auch die Werthe von $a_i$ in Function
der Potenzsummen $s_\varrho$ darstellen.

\Art{168}{168}{168. Die Resultante als Product der Wurzeldifferenzen}\textit{Die Resultante als Product der Wurzeldifferenzen.} Es seien
\[
f\GDeg{m}{x} = 0 \quad \text{und} \quad \varphi\GDeg{n}{x} = 0
\]
zwei Gleichungen $m^{\mathrm{ten}}$, bezw. $n^{\mathrm{ten}}$ Grades, deren
erste die Wurzeln
\[
\alpha_1, \quad \alpha_2, \quad \alpha_3 \ldots \alpha_m
\]
und deren zweite die Wurzeln
\[
\beta_1, \quad \beta_2, \quad \beta_3 \ldots \beta_n
\]
besitze. Wir können uns alsdann die Frage vorlegen, unter welcher
\Folio{180}Bedingung die beiden Gleichungen eine gemeinschaftliche Wurzel besitzen.
Nun ist nach dem Gauss'schen Satze die Gleichung $f(x) = 0$ darstellbar
in der Form
\weq{1}{
f(x) = (x - \alpha_1)(x - \alpha_2)(x - \alpha_3) \ldots (x - \alpha_m) = 0
}
und ebenso
\weq{2}{
\varphi(x) = (x - \beta_1)(x - \beta_2)(x - \beta_3) \ldots (x - \beta_n) = 0.
}
Substituiren wir in die erste Gleichung der Reihe nach die Wurzeln
$\beta_\varrho$ der zweiten, so erhalten wir die Substitutionsresultate
\[
\begin{gathered}
f(\beta_\varrho) = (\beta_\varrho - \alpha_1)(\beta_\varrho - \alpha_2)(\beta_\varrho - \alpha_3) \ldots (\beta_\varrho - \alpha_m),\\
\varrho = 1, 2, 3 \ldots n.
\end{gathered}
\]
Ist irgend eine Wurzel $\beta_\varrho$ gleich einer Wurzel $\alpha_k$, so
verschwindet $f(\beta_\varrho)$, und umgekehrt ist die nothwendige und
hinreichende Bedingung, dass eine Wurzel $\beta_\varrho$ gleich einer
Wurzel $\alpha_k$ sei, das Verschwinden des Productes:
\weq{3}{
f(\beta_1) \cdot f(\beta_2) \cdot f(\beta_3) \ldots f(\beta_n).
}
Ganz ebenso drückt
\weq{4}{
\varphi(\alpha_1) \cdot \varphi(\alpha_2) \cdot \varphi(\alpha_3) \ldots \varphi(\alpha_m) = 0
}
aus, dass $f$ und $\varphi$ eine gemeinschaftliche Wurzel besitzen.
Bezeichnen wir das letzte Poduct (4) mit
\[
U = \begin{array}[t]{@{}l@{}}
(\alpha_1 - \beta_1)(\alpha_1 - \beta_2)(\alpha_1 - \beta_3) \ldots (\alpha_1 - \beta_n)\,\times\\
(\alpha_2 - \beta_1)(\alpha_2 - \beta_2) \GDots (\alpha_2 - \beta_n)\,\times\\
\hdotsfor{1}\\
\llap{$\times\,$}(\alpha_m - \beta_1)(\alpha_m - \beta_2)(\alpha_m - \beta_3) \ldots (\alpha_m - \beta_n),
\end{array}
\]
welches sonach $m \cdot n$ lineare Factoren besitzt, so ist das
vorhergehende Product (3) nichts anderes als $(-1)^{m \cdot n} U$
(vergleiche auch Nr.~\XR{139}). Nun hatten wir aber bereits früher (vergl.
Nr.~\XR{131}) eine in den Coefficienten von $f$ und $\varphi$ rationale und
ganze Function $R_{f,\varphi}$ aufgestellt, deren Verschwinden gleichfalls
das Vorhandensein eines gemeinschaftlichen linearen Factors ankündigte.
Unsere Aufgabe ist daher, den Zusammenhang zwischen $U$ und $R_{f,\varphi}$
zu ermitteln. Es wird sich zeigen, dass direct die Beziehung besteht:
\[
U = R_{f,\varphi}.
\]
Wir geben im Folgenden drei Beweise für diese Behauptung.

\Art{169}{169}{169. Erster Beweis}\textit{Erster Beweis.} Derselbe stützt sich auf den in Nr.~\XR{154}
aufgestellten Lehrsatz:
\[
R_{f,\varphi \cdot \psi} = R_{f,\varphi} \cdot R_{f,\psi}.
\]
\Folio{181}Es ist nämlich, wegen $\varphi(x) = (x - \beta_1)(x - \beta_2) \ldots (x - \beta_n),$
\[
R_{f,\varphi} = R_{f,(x-\beta_1)(x-\kappa_2)\ldots(x-\beta_n)} = R_{f,x-\beta_1} \times R_{f,x-\beta_2} \times R_{f,x-\beta_3} \ldots \times R_{f,x-\beta_n}.
\]
Nun ist aber allgemein:
\[
R_{f,x-\beta} =
\begin{vmatrix}
1 & a_1 & a_2 & a_3 & \hdotsfor{2} & a_m\\
1 & -\beta & 0 & 0 & \hdotsfor{2} & 0\\
0 & 1 & -\beta & 0 & \hdotsfor{2} & 0\\
\hdotsfor{7}\\
0 & 0 & \hdotsfor{2} & 1 & -\beta & 0\\
0 & 0 & \hdotsfor{2} & 0 & 1 & -\beta
\end{vmatrix}.
\]
Denken wir uns die erste Colonne mit $\beta^m$, die zweite mit
$\beta^{m-1}$, die dritte mit $\beta^{m-2}$ u.\,s.\,w., die vorletzte mit
$\beta$ multiplicirt und zur letzten addirt, so erhalten wir
\[
R_{f,x-\beta} =
\begin{vmatrix}
1 & a_1 & a_2 & a_3 & \hdotsfor{2} & f(\beta)\\
1 & -\beta & 0 & 0 & \hdotsfor{2} & 0\\
0 & 1 & -\beta & 0 & \hdotsfor{2} & 0\\
\hdotsfor{7}\\
0 & 0 & \hdotsfor{2} & 1 & -\beta & 0\\
0 & 0 & \hdotsfor{2} & 0 & 1 & 0
\end{vmatrix}
= (-1)^m \cdot f(\beta).
\]
Folglich ist
\[
\begin{aligned}
R_{f,\varphi} &= (-1)^{m \cdot n} \cdot f(\beta_1) \cdot f(\beta_2) \cdot f(\beta_3) \ldots f(\beta_n) \\
&= \varphi(\alpha_1)\cdot\varphi(\alpha_2) \ldots \varphi(\alpha_m) = U.
\end{aligned}
\]

\Art{170}{170}{170. Zweiter Beweis}\textit{Zweiter Beweis.} Bildet man zunächst die Resultante von
$f(x)$ und $\varphi(x) - y$, so erhält man:
\[
R_{f(x),\varphi(x)-y} =
\begin{vmatrix}
1 & a_1 & a_2 & a_3 & \ldots & a_m & 0 & 0 & \ldots & 0\\
0 & 1 & a_1 & a_2 & \hdotsfor{2} & a_m & 0 & \ldots & 0\\
0 & 0 & 1 & a_1 & \hdotsfor{3} & a_m & \ldots & 0\\
\hdotsfor{10}\\
0 & 0 & \hdotsfor{7} & a_m\\
1 & b_1 & b_2 & \ldots & b_n-y & 0 & \hdotsfor{3} & 0\\
0 & 1 & b_1 & \hdotsfor{3} & b_n-y & \hdotsfor{2} & 0\\
\hdotsfor{10}\\
0 & 0 & \hdotsfor{6} & b_{n-1} & b_n-y
\end{vmatrix}
= F(y).
\]
Diese Resultante $F(y)$ ist in $y$ vom Grade $m$ und der Coefficient der
höchsten Potenz ist $(-1)^m$. Das constante Glied dieser Function $F(y)$
\Folio{182}erhält man aus dieser Determinante für $y = 0$. Es ist also gerade jene
Function, die wir mit $R_{f,\varphi}$ früher bezeichnet hatten.
Anderntheils ist aber nach den Beziehungen, die zwischen den
Coefficienten und Wurzeln einer Gleichung bestehen (vergl. Nr.~\XR{165} und
166), dieses constante Glied in $F(y)$ bis aufs Vorzeichen $(-1)^m$
gleich dem Producte aller Wurzeln von $F(y)$. Diese Wurzeln sind aber
nichts anderes als die Grössen
\[
\varphi(\alpha_1), \quad \varphi(\alpha_2) \ldots \varphi(\alpha_m);
\]
denn die beiden Functionen
\begin{gather*}
f(x) = (x - \alpha_1)(x - \alpha_2) \ldots (x - \alpha_m) = 0\\
\tag*{und} \varphi(x) - \varphi(\alpha_i) = 0
\end{gather*}
haben den gemeinschaftlichen Factor $x - \alpha_i$, und folglich wird
\[
R_{f(x),\varphi(x)-y}
\]
für $y = \varphi(\alpha_i)$ identisch Null. Daher ist
\begin{gather*}
\frac{p_m}{(-1)^m} = \frac{R_{f,\varphi}}{(-1)^m} = (-1)^m \cdot \varphi(\alpha_1) \varphi(\alpha_2) \ldots \varphi(\alpha_m)\\
\tag*{oder} R_{f,\varphi} = \varphi(\alpha_1) \varphi(\alpha_2) \varphi(\alpha_3) \ldots \varphi(\alpha_m) = U.
\end{gather*}

\Art{171}{171}{171. Dritter Beweis}\textit{Dritter Beweis.} Wir bilden uns einmal aus den Potenzen der
Wurzeln die Matrices:
\begin{gather*}
\begin{vmatrix}
\alpha_1{}^{m+n-1}, & \alpha_1{}^{m+n-2}, & \ldots & \alpha_1{}^2 & \alpha_1 & 1\\
\alpha_2{}^{m+n-1}, & \alpha_2{}^{m+n-2}, & \ldots & \alpha_2{}^2 & \alpha_2 & 1\\
\alpha_3{}^{m+n-1}, & \hdotsfor{4} & 1\\
\hdotsfor{6}\\
\alpha_m{}^{m+n-1}, & \alpha_m{}^{m+n-2}, & \ldots & \alpha_m{}^2 & \alpha_m & 1
\end{vmatrix}. \tag{I}\\
\begin{vmatrix}
\beta_1{}^{m+n-1}, & \beta_1{}^{m+n-2}, & \beta_1{}^{m+n-3} & \ldots & \beta_1{}^2 & \beta_1 & 1\\
\beta_2{}^{m+n-1}, & \beta_2{}^{m+n-2}, & \beta_2{}^{m+n-3} & \ldots & \beta_2{}^2 & \beta_1 & 1\\
\hdotsfor{7}\\
\beta_n{}^{m+n-1}, & \beta_n{}^{m+n-2}, & \beta_n{}^{m+n-3} & \ldots & \beta_n{}^2 & \beta_n & 1
\end{vmatrix} \tag{II}
\end{gather*}
und ebenso aus den Coefficienten von $f$ und $\varphi$ die Matrices
\begin{gather*}
\begin{vmatrix}
1 & a_1 & a_2 & a_3 & \ldots & a_m & 0 & 0 & \ldots & 0\\
0 & 1 & a_1 & a_2 & \hdotsfor{2} & a_m & 0 & \ldots & 0\\
0 & 0 & 1 & a_1 & \hdotsfor{3} & a_m & \ldots & 0\\
\hdotsfor{10}\\
0 & 0 & 0 & \hdotsfor{5} & a_{m-1} & a_m
\end{vmatrix}
\quad (n\text{ Zeilen}), \tag{III}\\
\FolioM{183}\begin{vmatrix}
1 & b_1 & b_2 & b_3 & \ldots & b_n & 0 & 0 & \ldots & 0\\
0 & 1 & b_1 & b_2 & \hdotsfor{2} & b_n & 0 & \ldots & 0\\
0 & 0 & 1 & b_1 & \hdotsfor{3} & b_n & \ldots & 0\\
\hdotsfor{10}\\
0 & 0 & 0 & \hdotsfor{5} & b_{n-1} & b_n
\end{vmatrix}
\quad (m\text{ Zeilen}). \tag{IV}
\end{gather*}
Die Matrices (I) und (III) sowohl als auch die Matrices (II) und (IV)
sind hiebei correspondirende Matrices; denn wenn wir (I) mit (III)
und (II) mit (IV) durch Multiplication von Zeile mit Zeile zu je einer
Matrix verbinden, so entstehen in beiden Fällen Matrices, deren Elemente durchwegs verschwinden.

Sind daher die Grössen $\varrho$ und $\sigma$ Proportionalitätsfactoren, so bestehen (vergl. Nr.~\XR{92}), wenn wir die Determinanten der Matrices
(I) und (II) mit $\Delta(\alpha)$, $\Delta(\beta)$, die der correspondirenden Matrices (III)
und (IV) mit $\Delta(a)$, $\Delta(b)$ bezeichnen, die Relationen
\[
\begin{aligned}
\Delta(\alpha) &= (-1)^\nu\cdot\varrho\cdot\Delta(a),\\
\Delta(\beta) &= (-1)^\mu\cdot\sigma\cdot\Delta(b).
\end{aligned}
\]
Dabei sind $\nu$ und $\mu$ die Summen der Doppelindices des Diagonalgliedes in $\Delta(\alpha)$ bezw. $\Delta(\beta)$.

\Art{172}{172}{172. Die Resultante Rf,φ als Product der Wurzeldifferenzen}Nehmen wir als Determinante $\Delta(a)$ die Determinante $\Delta_1(a)$
der $n$ ersten Colonnen in Matrix (III) heraus, so ist die correspondirende die Determinante
\[
(-1)^\nu\Delta_1(\alpha) =
\begin{vmatrix}
\alpha_1^{m-1}, & \alpha_1^{m-2}, & \ldots & \alpha_1{}^2 & \alpha_1 & 1\\
\alpha_2^{m-1}, & \alpha_2^{m-2}, & \ldots & \alpha_2{}^2 & \alpha_2 & 1\\
\hdotsfor{6}\\
\alpha_m^{m-1}, & \alpha_m^{m-2}, & \ldots & \alpha_m^2 & \alpha_m & 1
\end{vmatrix}
= \Delta_\alpha.
\]
Die Determinante $\Delta_1(a)$ hat aber den Werth 1; folglich erhalten wir
für den Proportionalitätsfactor $\varrho$ den Werth
\begin{gather*}
\Delta_1(\alpha) = \Delta_\alpha = (-1)^\nu\cdot\varrho\cdot\Delta_1(a) = \varrho,\\
\tag*{weil} \nu = 2\sum_{k=n}^{n+m} k,
\end{gather*}
also jedenfalls eine gerade Zahl ist. Ebenso ergiebt sich
\[
\sigma = \Delta_\beta.
\]
Setzt man nun einestheils die Matrices (I) und (II) zur Matrix einer
Determinante zusammen:
\[
\FolioM{184}\Delta =
\begin{vmatrix}
\alpha_1^{m+n-1}, & \alpha_1^{m+n-2}, & \alpha_1^{m+n-3}, & \ldots & \alpha_1^2 & \alpha_1 & 1\\
\alpha_2^{m+n-1}, & \alpha_2^{m+n-2}, & \alpha_2^{m+n-3}, & \ldots & \alpha_2^2 & \alpha_2 & 1\\
\hdotsfor{7}\\
\alpha_m^{m+n-1}, & \alpha_m^{m+n-2}, & \alpha_m^{m+n-3}, & \ldots & \alpha_m^2 & \alpha_m & 1\\
\beta_1^{m+n-1}, & \beta_1^{m+n-2}, & \beta_1^{m+n-3}, & \ldots & \beta_1^2 & \beta_1 & 1\\
\beta_2^{m+n-1}, & \beta_2^{m+n-2}, & \hdotsfor{5}\\
\hdotsfor{7}\\
\beta_n^{m+n-1}, & \beta_n^{m+n-2}, & \beta_n^{m+n-3}, & \ldots & \beta_n^2 & \beta_n & 1
\end{vmatrix}
\]
und ebenso die Matrices (III) und (IV) zur Matrix der Determinante
\[
D =
\begin{vmatrix}
1 & a_1 & a_2 & a_3 & \ldots & a_m & 0 & \ldots & 0\\
0 & 1 & a_1 & a_2 & \hdotsfor{2} & a_m & \ldots & 0\\
\hdotsfor{9}\\
0 & 0 & \hdotsfor{6} & a_m\\
1 & b_1 & b_2 & b_3 & \ldots & b_n & 0 & \hdotsfor{2}\\
0 & 1 & b_1 & \hdotsfor{2} & b_{n-1} & b_n & \ldots & 0\\
\hdotsfor{9}\\
0 & 0 & \hdotsfor{6} & b_n
\end{vmatrix},
\]
so besitzt die erste Determinante den Werth
\[
\Delta = \Delta_\alpha\cdot\Delta_\beta\cdot U,
\]
denn sie verschwindet 1) für $\alpha_i=\alpha_k$, 2) für $\beta_i=\beta_k$, 3) für $\alpha_i=\beta_k$.
Die zweite Determinante erkennt man aber unmittelbar als die Resultante $R_{f,\varphi}$. Entwickeln wir diese Resultante $R_{f,\varphi}$ nach den
Determinanten der ersten $n$ Zeilen gemäss dem Laplace'schen
Satze, so ist ihr Werth dargestellt in der Form
\[
R_{f,\varphi} = \sum(-1)^{\bar\nu}\cdot\Delta(a)\cdot\Delta(b),
\]
wo $\nu$ stets als Summe aller Doppelindices des Diagonalgliedes in
$\Delta(a)$ genommen werden kann.

Ersetzen wir hierin $\Delta(a)$ durch
\begin{gather*}
\frac{\Delta(\alpha)}{(-1)^\nu\cdot\Delta_\alpha}\\
\tag*{und $\Delta(b)$ durch} \frac{\Delta(\beta)}{(-1)^\mu\cdot\Delta_\beta},
\end{gather*}
\Folio{185}so erhalten wir
\[
R_{f,\varphi} = \sum\dfrac{(-1)^{\bar\nu}\cdot\Delta(\alpha)\cdot\Delta(\beta)}{(-1)^{\mu+\nu}\cdot\Delta_\alpha\cdot\Delta_\beta}
= \dfrac{1}{\Delta_\alpha\cdot\Delta_\beta}\cdot\sum(-1)^{\bar\nu}\Delta(\alpha)\Delta(\beta);
\]
denn $(-1)^{\mu+\nu}=+1$, da $\Delta(a)$ und $\Delta(b)$ correspondirende Determinanten und somit die Summe aller Doppelindices ihrer Diagonalglieder gleich der doppelten Summe aller ersten oder zweiten Indices derselben ist. Die Summe
\[
\sum(-1)^{\bar\nu}\Delta(\alpha)\Delta(\beta)
\]
ist aber nichts anderes, als die Laplace'sche Entwicklung der
Determinante $\Delta$; daher erhalten wir die Relation
\[
R_{f,\varphi} = \dfrac{1}{\Delta_\alpha\cdot\Delta_\beta}\cdot\Delta = U.
\]

\SecMark{Die Discriminante}\GSec{14}{Die \Example{20}Discriminante.}

\Art{173}{173}{173. Definition der Discriminante}\textit{Definition der Discriminante.} Denken wir uns einen Augenblick die Function $n^{\mathrm{ten}}$ Grades
\[
f(x) = x^n + a_1x^{n-1} + a_2x^{n-2} + \cdots a_{n-1}x + a_n
\]
homogen gemacht in den Variabeln $x_1$ und $x_2$, so können wir, wenn man
\[
\frac{1}{n}\frac{\partial f}{\partial x_1} = f_1 \quad\text{und}\quad \frac{1}{n}\frac{\partial f}{\partial x_2} = f_2
\]
setzt, gemäss dem Euler'schen Satze $f$ auch in der Form
schreiben:
\[
f = x_1f_1 + x_2f_2.
\]
Wir definiren nun als Discriminante der Function $f$ die Resultante
von $f$, $f_1$ und schreiben
\[
R_{f_1,f} = \Delta_f.
\]
Gemäss zweier Eigenschaften der Resultante (vgl. Nr.~\XR{146}) ist
\[
R_{f_1,f} = R_{f_1,\,x_1f_1+x_2f_2} = \varrho\cdot R_{f_1,f_2} = \Delta_f,
\]
d.\,h. die Discriminante ist auch die Resultante der beiden ersten Differentialquotienten nach $x_1$ und $x_2$ bis auf eine Constante $\varrho$, welche
hier $= 1$ ist.

Aus der Definition der Discriminante als Resultante folgt einmal,
dass sie eine homogene ganze Function der Coefficienten $a_0\,a_1\ldots a_m$
vom Grade $2(m-1)$ ist; denn $\Delta_f = R_{f_1,f_2}$; $f_1$ und $f_2$ sind aber beide
vom Grade $(m-1)$ in $x$ (vergl. Nr.~\XR{131}). Betrachtet man anderntheils
die Discriminante als Resultante von $f$ und $f_1$, so folgt als
\Folio{186}Gewicht dieser isobaren Function der Coefficienten das Product der
Grade beider Functionen $f$ und $f_1$, also die Zahl $m(m-1)$ (vergl.
Nr.~\XR{141}).

\Art{174}{174}{174. Berechnung der Discriminante}\textit{Berechnung der Discriminante.} Aus der Definition
\[
\Delta_f = R_{f_1,\,f} = (-1)^{n(n-1)}R_{f,f_1} = R_{f,f_1}
\]
erhält man unmittelbar den Werth der Discriminante ausgedrückt in
den Wurzeln der gleich Null gesetzten Function $f(x)$. Es ist nämlich
nach Nr.~\XR{168}, (4)
\[
R_{f,f_1} = f_1(\alpha_1)\cdot f_1(\alpha_2)\cdot f_1(\alpha_3)\ldots f_1(\alpha_n).
\]
Nun ist aber, wenn wir uns $f$ als Product seiner linearen Factoren
denken:
\[
f_1(x) = \frac{1}{n}\frac{\partial f}{\partial x_1}
= \frac{1}{n}\sum(x-\alpha_1)(x-\alpha_2)\ldots(x-\alpha_{k-1})(x-\alpha_{k+1})\ldots(x-\alpha_n),
\]
wobei sich die Summe über alle jene Producte erstreckt, die irgend
einen der $n$ linearen Factoren nicht enthalten. Trägt man nun aber
an Stelle von $x$ eine Wurzel $\alpha_k$ der Gleichung ein, so reducirt sich
diese Summe auf das eine Product, in welchem der lineare Factor
\[
(x - \alpha_k)
\]
von vornherein fehlte. Es ist daher
\[
f_1(\alpha_k) = \frac{1}{n}(\alpha_k-\alpha_1)(\alpha_k-\alpha_2)\ldots(\alpha_k-\alpha_{k-1})(\alpha_k-\alpha_{k+1})\ldots(\alpha_k-\alpha_n)
\]
und folglich:
\[
\begin{gathered}
R_{f,f_1} = \dfrac{1}{n^n}(\alpha_1-\alpha_2)(\alpha_1-\alpha_3)\ldots(\alpha_1-\alpha_n)\times(\alpha_2-\alpha_1)(\alpha_2-\alpha_3)\ldots(\alpha_2-\alpha_n)\times{}\\
{}\times(\alpha_3-\alpha_1)(\alpha_3-\alpha_2)(\alpha_3-\alpha_4)\ldots(\alpha_3-\alpha_n)\ldots(\alpha_n-\alpha_1)(\alpha_n-\alpha_2)\ldots(\alpha_n-\alpha_{n-1}).
\end{gathered}
\]
In diesem Producte tritt aber jede Differenz zweimal auf, einmal
positiv und einmal negativ, und da man aus $n$ Elementen $\tfrac{n(n-1)}{2}$
solche Differenzen bilden kann, so ist:
\weq{I}{\Delta_f = R_{f,f_1} = \dfrac{(-1)^{\frac{n(n-1)}{2}}}{n^n}\cdot\prod_{\substack{i=1\\k=2}}^{\substack{k=n\\i=n-1}}(\alpha_i-\alpha_k)^2\,,\quad i<k.}
Anderntheils erhält man den Werth der Discriminante in Function
der Coefficienten von $f$, wegen
\[
\Delta_f = R_{f_1,f_2},
\]
ausgedrückt durch die Determinante:
\weq{II}{\FolioM{187}
\setlength{\arraycolsep}{4pt}
R_{f_1,f_2} = \begin{vmatrix}
1, & \dfrac{n-1}{n}a_1, & \dfrac{n-2}{n}a_2 & \ldots & \dfrac{a_{n-1}}{n} & 0 & 0 & \ldots & 0\\[2ex]
0 & 1, & \dfrac{n-1}{n}a_1 & \hdotsfor{2} & \dfrac{a_{n-1}}{n}, & 0 & \ldots & 0\\[2ex]
\hdotsfor{9}\\[9pt]
0 & 0 & \hdotsfor{2} & 1, & \dfrac{n-1}{n}a_1, & \dfrac{n-2}{n}a_2 & \ldots & \dfrac{a_{n-1}}{n}\\[2ex]
\dfrac{a_1}{n} & \dfrac{2a_2}{n} & \dfrac{3a_3}{n} & \ldots & a_n & 0 & 0 & \ldots & 0\\[2ex]
0 & \dfrac{a_1}{n} & \dfrac{2a_2}{n} & \ldots & \dfrac{(n-1)}{n}a_{n-1}, & a_n & 0 & \ldots & 0\\[2ex]
\hdotsfor{9}\\[9pt]
0 & 0 & \hdotsfor{2} & \dfrac{a_1}{n} & \dfrac{2a_2}{n} & \ldots & \dfrac{(n-1)}{n}a_{n-1}, & a_n
\end{vmatrix}
}
Wir haben somit die Discriminante von $f$ in zwei verschiedenen Formen ausgedrückt und wollen im Folgenden noch zwei weitere Beweise geben für die Uebereinstimmung der Ausdrücke (II) und (I).

\Art{175}{175}{175. Zweiter Beweis}\textit{Zweiter Beweis.} Wir wissen (vgl. Nr.~\XR{40} Beispiel 2 und 3), dass das Differenzenproduct
\[
\begin{array}{@{}r@{\,}l@{}}
P = (\alpha_1 - \alpha_2)(\alpha_1 - \alpha_3)(\alpha_1 - \alpha_4)\ \ldots\ (\alpha_1 - \alpha_n) & \times\\
(\alpha_2 - \alpha_3)(\alpha_2 - \alpha_4)\ \ldots\ (\alpha_2 - \alpha_n) & \times\\
\hdotsfor{1} & \\
(\alpha_{n-2} - \alpha_{n-1})({}_{n-2} - \alpha_n) & \times\\
(\alpha_{n-1} - \alpha_n) &
\end{array}
\]
sich darstellen lässt durch die Determinante:
\[
P =
\begin{vmatrix}
1 & 1 & 1 & 1 & \ldots & 1\\
\alpha_1 & \alpha_2 & \alpha_3 & \alpha_4 & \ldots & \alpha_n\\
\alpha_1{}^2 & \alpha_2{}^2 & \alpha_3{}^2 & \alpha_4{}^2 & \ldots & \alpha_n{}^2\\
\alpha_1{}^3 & \alpha_2{}^3 & \hdotsfor{3} & \alpha_n{}^3\\
\hdotsfor{6}\\
\alpha_1{}^{n-1} & \alpha_2{}^{n-1} & \alpha_3{}^{n-1} & \alpha_4{}^{n-1} & \ldots & \alpha_n{}^{n-1}
\end{vmatrix}.
\]
Bezeichnen wir nun die Summe der $\nu^{\mathrm{ten}}$ Potenzen aller Wurzeln mit $s_\nu$, setzen also wie früher (Nr.~\XR{168})
\[
s_\nu = \alpha_1{}^\nu + \alpha_2{}^\nu + \alpha_3{}^\nu + \cdots + \alpha_n{}^\nu,
\]
so ist das Quadrat dieser Determinante, das wir durch Multiplication von Zeile mit Zeile bilden wollen, gegeben in der neuen Determinante:
\[
\FolioM{188}P^2 =
\begin{vmatrix}
s_0 & s_1 & s_2 & \ldots & s_{n-1}\\
s_1 & s_2 & s_3 & \ldots & s_n\\
s_2 & s_3 & s_4 & \ldots & s_{n+1}\\
\hdotsfor{5}\\
s_{n-1} & s_n & s_{n+1} & \ldots & s_{2n-2}
\end{vmatrix}.
\]
Wir wollen nun dieselbe so umformen, dass sie mit Hilfe der Newtonschen Formeln in die Determinante (II) Nr.~\XR{174}, bis auf einen Zahlenfactor übergeht.

\Art{176}{176}{176. Berechnung derselben}Stürzen wir nun zunächst die Matrix der $(n-1)$ ersten Zeilen der Determinante $P^2$. Da hiebei alle Elemente in ihren Colonnen bleiben, also in den zweiten Indices keine Derangements entstehen, so ändert sich hiebei das Vorzeichen um $(-1)^\nu$, hiebei ist $\nu$ gleich der Summe aller Derangements der $n-1$ ersten Indices dieser Matrix, also
\[
\nu = \sum_{k=1}^{k=n-2} k = \dfrac{(n-1)(n-2)}{2} .
\]
Multipliciren wir hierauf die letzte Zeile noch mit $(-1)$, so erhalten wir
\[
(-1)^{\frac{(n-1)(n-2)}{2}+1} \cdot P^2 =
\begin{vmatrix}
s_{n-2} & s_{n-1} & s_n & \ldots & s_{2n-3}\\
s_{n-3} & s_{n-2} & s_{n-1} & \ldots & s_{2n-4}\\
s_{n-4} & \hdotsfor{3} & s_{2n-5}\\
\hdotsfor{5}\\
s_0 & s_1 & s_2 & \ldots & s_{n-1}\\
-s_{n-1} & -s_n & -s_{n+1} & \ldots & -s_{2n-2}
\end{vmatrix}.
\]
Diese Determinante ist aber der eine der beiden Factoren, in welche die Determinante
\[
D =
\begin{vmatrix}
s_0 & s_1 & s_2 & \ldots & s_{n-2} & s_{n-1} & s_n & \ldots & s_{2n-3}\\
0 & s_0 & s_1 & \ldots & s_{n-3} & s_{n-2} & \hdotsfor{2} & s_{2n-4}\\
0 & 0 & s_0 & \ldots & s_{n-4} & \hdotsfor{3} & s_{2n-5}\\
\hdotsfor{9}\\
0 & 0 & \hdotsfor{2} & s_0 & s_1 & s_2 & \ldots & s_{n-1}\\
-s_1 & -s_2 & -s_3 & \ldots & -s_{n-1} & -s_n & -s_{n+1} & \ldots & -s_{2n-2}\\
s_0 & 0 & 0 & \ldots & 0 & 0 & 0 & \ldots & 0\\
0 & s_0 & 0 & \ldots & 0 & 0 & 0 & \ldots & 0\\
0 & 0 & s_0 & \ldots & 0 & 0 & 0 & \ldots & 0\\
\hdotsfor{9}\\
0 & 0 & 0 & \ldots\ s_0 & 0 & 0 & 0 & \ldots & 0
\end{vmatrix}
\]
gemäss dem Laplace'schen Satze zerfällt.
\Folio{189}Der andere Factor dieser Determinante ist
\[
s_0{}^{n-2} \cdot (-1)^\mu,
\]
wobei (vergleiche Nr.~\XR{55}) $\mu$ gleich ist der Gesammtsumme aller zweiten und ersten Indices der Determinante mit dem Diagonalglied $s_0{}^{n-2}$, also
\[
\begin{aligned}
\mu &= (1+2+\cdots n-2) + \{(n+1)+(n+2)+\cdots(2n-2)\}\\
&= (n-1)(n-2) + n(n-2).
\end{aligned}
\]
Diese Summe ist aber mit $n$ gerade oder ungerade; daher ist der zweite Factor wegen $s_0 = n$
\[
(-1)^n \cdot n^{n-2}
\]
und folglich:
\[
D = (-1)^n \cdot n^{n-2} \cdot (-1)^{\frac{(n-1)(n-2)}{2}+1} \cdot P^2 = (-1)^{\frac{n(n-1)}{2}} \cdot n^{n-2} \cdot P^2 .
\]

\Art{177}{177}{177. Berechnung derselben}Nun entsteht aber die Determinante $D$ aus der Determinante
\[
\Delta =
\begin{vmatrix}
s_0 & s_1 & s_2 & \ldots & s_{n-2} & s_{n-1} & s_n & \ldots & s_{2n-3}\\
0 & s_0 & s_1 & \ldots & s_{n-3} & s_{n-2} & s_{n-1} & \ldots & s_{2n-4}\\
0 & 0 & s_0 & \ldots & s_{n-4} & s_{n-3} & \hdotsfor{2} & s_{2n-5}\\
\hdotsfor{9}\\
0 & 0 & 0 & \ldots & s_0 & s_1 & s_2 & \ldots & s_{n-1}\\
-s_1 & -s_2 & -s_3 & \ldots & -s_{n-1} & -s_n & -s_{n+1} & \ldots & -s_{2n-2}\\
0 & -s_1 & -s_2 & \ldots & -s_{n-2} & -s_{n-1} & -s_n & \ldots & -s_{2n-3}\\
0 & 0 & -s_1 & \ldots & -s_{n-3} & \hdotsfor{3} & -s_{2n-4}\\
\hdotsfor{9}\\
0 & 0 & 0 & \ldots & -s_1 & -s_2 & -s_3 & \ldots & -s_n
\end{vmatrix},
\]
indem wir die erste Zeile zur $(n+1)^{\mathrm{ten}}$, die zweite zur $(n+2)^{\mathrm{ten}}$ u.\,s.\,w., endlich die $(n-1)^{\mathrm{te}}$ zur $2(n-1)^{\mathrm{ten}}$, d.\,i. zur letzten Zeile addiren. Es ist also auch
\[
\Delta = (-1)^{\frac{n(n-1)}{2}} \cdot n^{n-2} \cdot P^2 .
\]
Multipliciren wir aber die Determinante $\Delta$ mit der Determinante
\[
T =
\begin{vmatrix}
1 & 0 & 0 & \hdotsfor{5} & 0\\
a_1 & 1 & 0 & \hdotsfor{5} & 0\\
a_3 & a_1 & 1 & \hdotsfor{5} & 0\\
\hdotsfor{9}\\
a_n & a_{n-1} & a_{n-2} & \ldots & 1 & 0 & \hdotsfor{2} & 0\\
0 & a_n & a_{n-1} & \ldots & a_1 & 1 & 0 & \ldots & 0\\
0 & 0 & a_n & \ldots & a_2 & a_1 & 1 & \ldots & 0\\
\hdotsfor{9}\\
0 & 0 & 0 & \ldots & a_n & a_{n-1} & \hdotsfor{2} & 1
\end{vmatrix},
\]
\Folio{190}welche, da rechts der Diagonale nur verschwindende Elemente stehen, sich auf ihr Diagonalglied reducirt und also den Werth 1 besitzt, so erhalten wir:
\[
\begin{gathered}
\Delta \cdot T = (-1)^{\frac{n(n-1)}{2}} \cdot n^{n-2} \cdot P^2 =\\
\left|\begin{array}{@{\,}llll@{\,}}
s_0, & s_0a_1+s_1, & s_0a_2+s_1a_1+s_2,\cdots, & s_0a_{n-1}+s_1a_{n-2}+\cdots s_{n-2}a_1+s_{n-1}\cdots\\
0 & s_0, & s_0a_1+s_1,\GDots, & s_0a_{n-2}+s_1a_{n-3}+\cdots\cdots+s_{n-2},\cdots\\
0 & 0, & s_0,\GDots, & s_0a_{n-3}+s_1a_{n-4}+\cdots\cdots+s_{n-3},\cdots\\
\hdotsfor{4}\\
0, & 0, & 0,\GDots s_0, & s_0a_1+s_1,\quad s_0a_2+s_1a_1+s_2,\ \ldots\\
-s_1, & -(s_1a_1+s_2), & -(s_1a_2+s_2a_1+s_3),\cdots, & -(s_1a_{n-1}+s_2a_{n-2}+s_3a_{n-3}\cdots+s_n),\cdots\\
0 & -s_1, & -(s_1a_1+s_2),\GDots & -(s_1a_{n-2}+s_2a_{n-3}\cdots\cdots+s_{n-1})\cdots\\
0 & 0, & -s_1,\hfill -(s_1a_1+s_2), & \hdotsfor{1}\\
\hdotsfor{4}\\
0, & 0, & 0,\GDots -s_1, & -(s_1a_1+s_2),\cdots,\ -(s_1a_{n-1}+\cdots+s_n)
\end{array}\right|
\end{gathered}
\]
Tragen wir aber gemäss den Newton'schen Identitäten für die einzelnen Elemente ihre Werthe ein, so erhalten wir:
\[
\begin{gathered}
(-1)^{\frac{n(n-1)}{2}} \cdot n^{n-2} \cdot P^2 =\\
\left|\begin{array}{@{\,}lllllllll@{\,}}
n, & (n-1)a_1, & (n-2)a_2 & \ldots & a_{n-1}, & 0, & 0 & \ldots & 0\\
0 & n, & (n-1)a_1 & \ldots & 2a_{n-2}, & a_{n-1} & 0 & \ldots & 0\\
0 & 0, & n & \hdotsfor{3} & a_{n-1} & \ldots & 0\\
\hdotsfor{9}\\
0 & 0 & \hdotsfor{1} & \ldots\ n, & (n-1)a_1, & \hdotsfor{2} & a_{n-2} & a_{n-1}\\
a_1 & 2a_2, & 3a_3, & \ldots & na_n & 0, & 0 & \ldots & 0\\
0 & a_1 & 2a_1, & \ldots & (n-1)a_{n-1} & na_n & 0 & \ldots & 0\\
\hdotsfor{9}\\
0 & 0 & 0 & \ldots & a_1 & 2a_2, & 3a_3 & \ldots & na_n
\end{array}\right|\\
= n^{2n-2} \Delta_f,
\end{gathered}
\]
und folglich:
\[
R_{f_1,f_2} = \Delta_f = \dfrac{(-1)^{\frac{n(n-1)}{2}}}{n^n} \cdot \prod_{\substack{i=1 \\ k=2}}^{\substack{k=n \\ i=n-1}} (\alpha_i - \alpha_k)^2, \quad i<k.
\]

\Art{178}{178}{178. Ueber das Auftreten einer mehrfachen Wurzel von f in der ersten Abgeleiteten von f}\textit{Ueber das Auftreten einer mehrfachen Wurzel von $f$ in der \Example{27}ersten Abgeleiteten von $f$.} Aus dem Differenzenproducte erkennt man,
\Folio{191}dass, wenn $f$ eine \Example{22}Doppelwurzel besitzt, die Discriminante verschwinden
muss. Da aber die Discriminante Resultante ist von $f$ und $f_1$, so ergiebt
sich, dass auch $f_1$ den Doppelfactor von $f$ mindestens einmal
besitzen muss. Es frägt sich nun, wenn $f$ einen $\nu$-fachen linearen
Factor besitzt: in welchem Grade kommt derselbe der ersten Abgeleiteten $f_1$ zu.

Um dies zu untersuchen, schreiben wir die Function $f$ in der Form:
\[
f = (x-t)^\nu \cdot \varphi(x),
\]
wobei $(x-t)$ der $\nu$-fache Factor von $f$ ist, und $\varphi(x)=0$, die
Wurzel $x=t$ nicht mehr besitzt.

Es ist dann die erste Abgeleitete von $f$:
\[
\begin{aligned}
f' &= \nu (x-t)^{\nu-1} \varphi(x) + (x-t)^\nu \varphi'(x)\\
&= (x-t)^{\nu-1} \{\nu \varphi(x) + (x-t) \varphi'(x)\}.
\end{aligned}
\]
Da der Ausdruck $\nu \varphi(x) + (x-t)\varphi'(x)$ für $x=t$ nicht verschwindet,
weil nach Voraussetzung $\varphi(t) \gtrless 0$, so besitzt $f'$ den Factor $(x-t)$
nur $(\nu-1)$mal. Wenn also z.\,B. $(x-t)$ Doppelfactor von $f$ ist, so
ist er einfacher Factor von $f'$.

\textit{Anmerkung.} Es besteht sodann eine Relation
\[
Af + Bf_1 = 0,
\]
in welcher $A$ und $B$ keinen gemeinsamen Factor besitzen. $B$ enthält
sämmtliche vielfache Factoren:
\[
x - t_2, \qquad x - t_2 \ldots
\]
von $f$ jeden als einfachen Factor und der grösste gemeinsame Factor $\Phi$
von $f$ und $B$ ist das Product derselben.
\[
\Phi = (x-t_1)(x-t_2) \ldots
\]

\Art{179}{179}{179. Berechnung der Doppelwurzel einer Function f=0}\textit{Berechnung der Doppelwurzel einer Function $f=0$.} Wir
haben in Nr.~\XR{167} gezeigt, dass, wenn der Coefficient der höchsten
Potenz in $f=1$ ist, stets die Beziehung besteht:
\[
R_{f_1,f} = R_{f_1,f_2}.
\]

Besitzt also $f$ eine Doppelwurzel, so ist dieselbe der gemeinschaftliche Factor der beiden Differentialquotienten $f_1$ und $f_2$ von $f$.
Ist also $\alpha$ die Doppelwurzel, so wird der \gesperrt{Cayley}'sche Ausdruck
\[
\frac{1}{y-x} \{f_1(x)f_2(y) - f_1(y)f_2(x)\} = \sum_{i=1}^{i=n} p_i y^{n-i}
\]
für $x=\alpha$ identisch null, was nur dann möglich ist, wenn in der
Summe rechts die Coefficienten von $y$ einzeln verschwinden.

\Folio{192}Man hat also zur Berechnung der Doppelwurzel $x=\alpha$ die
$n$ Gleichungen
\[
\begin{array}{@{}l@{}}
p_1 = c_{11}\alpha^{n-1} + c_{12}\alpha^{n-2} \cdots + c_{1n} = 0\\
p_2 = c_{21}\alpha^{n-1} + c_{22}\alpha^{n-2} \cdots + c_{2n} = 0\\
\hdotsfor{1}\\
p_n = c_{n1}\alpha^{n-1} + c_{n2}\alpha^{n-2} \cdots + c_{nn} = 0,
\end{array}
\]
welche linear und homogen sind in den $n$ Grössen:
\[
\alpha^{n-1}, \alpha^{n-2}, \ldots \alpha^2, \alpha, 1.
\]
Es ist daher:
\[
\alpha^{n-1} : \alpha^{n-2} : \ldots \alpha : 1 = A_{i1} : A_{i2} \ldots A_{in},
\]
wenn die Grössen $A_{ik}$ die Minoren einer Zeile der Determinante der
$c_{ik}$, mit abwechselndem Vorzeichen genommen, sind. Auch hier ist
wieder die Berechnung eine eindeutige, und folglich kann nur eine
Doppelwurzel und keine höhere Potenz eines linearen Factors auf
diesem Wege ermittelt werden.

\Art{180}{180}{180. Die ersten partiellen Differentialquotienten der Discriminante}\textit{Die ersten partiellen Differentialquotienten der Discriminante.}
Die Discriminante $\Delta_f = R_{f,f_1}$ lässt sich (nach Nr.~\XR{131}) auch darstellen
in der Form:
\weq{I}{\Delta_f = R_{f,f_1} = A(x)f + B(x)f_1.}

Differentiiren wir diese Gleichung nach $a_\nu$, so kommt
\[
\frac{\partial \Delta_f}{\partial a_\nu} = \frac{\partial A}{\partial a_\nu} f(x) + x^{n-\nu} A(x) + \frac{\partial B}{\partial a_\nu} f_1 + \frac{(n-\nu)}{n} x^{n-\nu-1} \cdot B(x).
\]
Wenn demnach $x=\alpha$ wieder Doppelwurzel von $f$ ist, so erhält man
aus dieser Gleichung durch Substitution $x=\alpha$, da gemäss der Anmerkung in Nr.~\XR{178} auch $B(\alpha)=0$,
\[
\frac{\partial \Delta_f}{\partial a_\nu} = \alpha^{n-\nu} A(\alpha)
\]
und ebenso
\[
\frac{\partial \Delta_f}{\partial a_\mu} = \alpha^{n-\mu} A(\alpha),
\]
also
\[
\frac{\partial \Delta_f}{\partial a_\nu} : \frac{\partial \Delta_f}{\partial a_\mu} = \alpha^{n-\nu} : \alpha^{n-\mu}.
\]
Die partiellen Differentialquotienten von $\Delta_f$ nach den Coefficienten
$a_1$ bis $a_n$ sind also der ersten bis $n^{\mathrm{ten}}$ Potenz des Doppelfactors von $f$
proportional. Man kann die eben erhaltenen Resultate wieder benutzen, um charakteristische Differentialgleichungen für die Discriminante
aufzustellen. Diese charakteristischen Differentialgleichungen sowohl
für die Discriminante als auch für die Resultante wurden zuerst von
\gesperrt{Brioschi} aufgestellt (Crelle's Journal Bd. 53 und Annali di Matem.
Bd. 2, 1859), später von \gesperrt{Noether} (Faà di Bruno, in's Deutsche über\Folio{193}setzt von Walter, Teubner 1881) eingehender auf ihren inneren Zusammenhang untersucht.

\Art{181}{181}{181. Dritter Beweis für die Uebereinstimmung beider Darstellungen (I) und (II) der Discriminante in Nr. 174}\textit{Dritter Beweis für die Uebereinstimmung beider Darstellungen} (I) \textit{und} (II) \textit{der Discriminante in} Nr.~\XR{174}. Denken wir uns
die Resultante von $f(x)$ und $f(x+y)$ gebildet, etwa nach der Sylvester'schen Methode, so ist dieselbe vom Grade $n^2$ in $y$, da die Coefficienten $b_i$ von $f(x+y)$ sich auf $n$ Zeilen vertheilen, und jede Zeile
in immer anderer Colonne den Coefficienten $b_n$ enthält, der in $y$ vom
$n^{\mathrm{ten}}$ Grade ist.

Von den $n^2$ Wurzeln $y$ dieser Resultante sind in erster Linie $n$
gleich null; denn jedesmal wenn
\[
\alpha_i + y = \alpha_i, \qquad i = 1, 2 \ldots n,
\]
ist, dann verschwindet die Resultante $R_{f(x),f(x+y)}$. Die übrigen $n(n-1)$
Wurzeln sind nichts anderes als die einmal positiv und einmal negativ
genommenen Wurzeldifferenzen
\[
\alpha_k - \alpha_i;
\]
denn die Resultante $R_{f(x),f(x+y)}$ verschwindet auch, wenn
\[
\alpha_i + y = \alpha_k, \qquad i \gtrless k,
\]
also wenn
\begin{align*}
y &= \alpha_k - \alpha_i,\\
\tag*{oder} &= \alpha_i - \alpha_k
\end{align*}
ist. Nun geht aus den Eigenschaften der Resultante (vgl. Nr.~\XR{146})
hervor, dass
\[
R_{f(x),f(x+y)} = R_{f(x),\,\{f(x+y)-f(x)\}} = R_{f(x),\,\tfrac{y\{f(x+y)-f(x)\}}{y}}
\]
und dass ferner (vergl. Nr.~\XR{153}, \XR{154}, \XR{155})
\[
R_{f(x),\,y\,\tfrac{\{f(x+y)-f(x)\}}{y}} = R_{f(x),y} \cdot R_{f(x),\,\tfrac{f(x+y)-f(x)}{y}}.
\]
Weil aber $R_{f(x),y} = y^n$, so folgt endlich
\[
R_{f(x),f(x+y)} = y^n \cdot R_{f(x),\,\tfrac{f(x+y)-f(x)}{y}} = y^n \cdot F(y).
\]
Hiebei ist $F(y)$ noch vom Grade $n(n-1)$ in $y$ und besitzt die
Wurzeln $(\alpha_k - \alpha_i)$, wo $k \gtrless i$ sein kann.

Der Coefficient $c_0$ der höchsten Potenz von $y$ in dieser Function $F(y)$
ist 1. Denn da der Coefficient von $x^n$ in $f(x)$ selbst 1 ist, so besitzen
zunächst die Diagonalglieder der $n-1$ ersten Zeilen in der Resultante
\[
R_{f,\,\tfrac{f(x+y)-f(x)}{y}}
\]
den Werth 1. Und weil die Potenzen $y^{n-1}$, welche sich nur in den
\Folio{194}Diagonalgliedern der $n$ letzten Zeilen befinden können, als letzte
Glieder der binomischen Entwicklungen $(x+y)^n$ gleichfalls nur den
Coefficienten 1 besitzen, so ist in der That in $F(y)$ der Coefficient
$c_0 = 1$. Daher ist das letzte Glied $c_n$ in $F(y) = 0$, — und zwar
positiv genommen, da $F(y)$ von geradem Grade ist, — das Product
aller Wurzeln $(\alpha_k - \alpha_i)$. Dieses letzte Glied wird aber erhalten, wenn
man in
\[
F(y) = R_{f,\,\tfrac{f(x+y)-f(x)}{y}}
\]
$y=0$ setzt. Die rechte Seite dieser Gleichung geht dadurch über in
\[
R_{f,\,\tfrac{\partial f}{\partial x}} = R_{f,\,nf_1} = n^n R_{f,f_1},
\]
und weil nach Nr.~\XR{139}
\[
R_{f,f_1} = (-1)^{n(n-1)} R_{f,f_1} = R_{f_1,f},
\]
so erhalten wir schliesslich:
\begin{gather*}
n^n R_{f_1,f} = (-1)^{\frac{n(n-1)}{2}} \prod (\alpha_i - \alpha_k)^2, \qquad k>i,\\
\tag*{oder} \Delta_f = \frac{(-1)^{\frac{n(n-1)}{2}}}{n^n} \cdot \prod_{\substack{i=1\\k=2}}^{\substack{k=n\\i=n-1}} (\alpha_i - \alpha_k)^2, \qquad i<k.
\end{gather*}

\Art{182}{182}{182. Beispiel}\textit{Beispiel.} Die Discriminante der quadratischen Gleichung
\[
f(x) = x^2 + a_1 x + a_2 = 0
\]
ist:
\[
4\Delta_f = (-1)^{\frac{2\cdot 1}{2}} (\alpha_1-\alpha_2)^2 = -(\alpha_1-\alpha_2)^2 = \begin{vmatrix} 2 & a_1 \\ a_1 & 2a_2 \end{vmatrix} = 4a_2 - a_1{}^2.
\]
Sind also die Wurzeln $\alpha_1$ und $\alpha_2$ reell, so ist $\Delta_f$ negativ; sind sie
imaginär, so ist $\Delta_f$ positiv; ist $\alpha_1 = \alpha_2$, so ist
\[
\Delta_f = 0.
\]

Zur Berechnung der Doppelwurzel von $f$ hat man, da dieselbe einfache Wurzel der ersten Differentialquotienten ist, entweder die
Gleichung
\begin{gather*}
2x + a_1 = 0,\\
\tag*{oder} a_1 x + 2a_2 = 0.
\end{gather*}

\Art{183}{183}{183. Beispiel}\textit{Beispiel.} Die Discriminante der cubischen Gleichung
\[
f(x) = x^3 + px + q = 0
\]
ist:
\[
\FolioM{195}\begin{aligned}
27\Delta_f &= (-1)^{3\cdot\frac{2}{2}}(\alpha_1-\alpha_2)^2(\alpha_1-\alpha_3)^2(\alpha_2-\alpha_3)^2\\
&= -(\alpha_1-\alpha_2)^2(\alpha_1-\alpha_3)^2(\alpha_2-\alpha_3)^2
\end{aligned}
\]
oder (vergl. Nr.~\XR{174}, (II)):
\[
81\Delta_f = \begin{vmatrix} 3 & 0 & p & 0 \\ 0 & 3 & 0 & p \\ 0 & 2p & 3q & 0 \\ 0 & 0 & 2p & 3q \end{vmatrix} = 3(27q^2+4p^3),
\]
also:
\[
27\Delta_f = 27q^2+4p^3.
\]
Sind alle drei Wurzeln reell, so ist das Product
\[
(\alpha_1-\alpha_2)^2(\alpha_1-\alpha_3)^2(\alpha_2-\alpha_3)^2
\]
positiv, also die Discriminante $\Delta_f$ negativ.

Sind zwei Wurzeln imaginär, so ist das Product der quadrirten Wurzeldifferenzen negativ, daher $\Delta_f$ positiv. Besitzt $f(x)=0$ eine Doppelwurzel, so ist $\Delta_f=0$, und man kann dieselbe berechnen aus dem Differentialquotienten
\[
f_2 = 2px+3q=0.
\]
Nehmen wir die cubische Gleichung in ihrer allgemeinen Form:
\[
f = x^3+a_1x^2+a_2x+a_3=0,
\]
so ist immer noch
\[
\Delta_f = -\frac{1}{27}\{(\alpha_1-\alpha_2)(\alpha_1-\alpha_3)(\alpha_2-\alpha_3)\}^2.
\]
Den Ausdruck der Discriminante in den Coefficienten von $f$ finden wir aber am besten durch die \gesperrt{Cayley}'sche Determinante. Es ist nämlich:
\[
\begin{aligned}
\frac{1}{x-y}\cdot\{f_1(x)f_2(y)-f_2(x)f_1(y)\} &=\\
&= \begin{vmatrix} 3x^2+2a_1x+a_2, & a_1x^2+2a_2x+3a_3 \\ 3y^2+2a_1y+a_2, & a_1y^2+2a_2y+3a_3 \end{vmatrix}\cdot\frac{1}{x-y}\\
&= \begin{vmatrix} 3 & 2a_1 & a_2 \\ a_1 & 2a_2 & 3a_3 \end{vmatrix}\cdot\begin{vmatrix} x^2 & x & 1 \\ y^2 & y & 1 \end{vmatrix}\cdot\frac{1}{x-y}\\
&= \begin{vmatrix} 3 & 2a_1 \\ a_1 & 2a_2 \end{vmatrix}\cdot\begin{vmatrix} x^2 & x \\ y^2 & y \end{vmatrix}\cdot\frac{1}{x-y} + \begin{vmatrix} 3 & a_2 \\ a_1 & 3a_3 \end{vmatrix}\begin{vmatrix} x^2 & 1 \\ y^2 & 1 \end{vmatrix}\frac{1}{x-y}\\
&\quad + \begin{vmatrix} 2a_1 & a_2 \\ 2a_2 & 3a \end{vmatrix}\begin{vmatrix} x & 1 \\ y & 1 \end{vmatrix}\cdot\frac{1}{x-y} =\\
&= \begin{vmatrix} 3 & 2a_1 \\ a_1 & 2a_2 \end{vmatrix} xy + \begin{vmatrix} 3 & a_2 \\ a_1 & 3a_3 \end{vmatrix}(x+y) + \begin{vmatrix} 2a_1 & a_2 \\ 2a_2 & 3a_3 \end{vmatrix}.
\end{aligned}
\]
\Folio{196}Ordnet man hier die rechte Seite nach $y$, so erhält man:
\[
\left\{\begin{vmatrix} 3 & 2a_1 \\ a_1 & 2a_2 \end{vmatrix} x + \begin{vmatrix} 3 & a_2 \\ a_1 & 3a_3 \end{vmatrix}\right\} y
+ \left\{\begin{vmatrix} 3 & a_2 \\ a_1 & 3a_3 \end{vmatrix} x + \begin{vmatrix} 2a_1 & a_2 \\ 2a_2 & 3a_3 \end{vmatrix}\right\} = p_1y+p_2.
\]
Die Elimination von $x$ aus den beiden Gleichungen:
\[
p_1=0, \qquad p_2=0
\]
liefert die Discriminante:
\[
-81\cdot\Delta_f=
\begin{vmatrix}
\begin{vmatrix} 3 & 2a_1 \\ a_1 & 2a_2 \end{vmatrix}, & \begin{vmatrix} 3 & a_2 \\ a_1 & 3a_3 \end{vmatrix} \\
\begin{vmatrix} 3 & a_2 \\ a_1 & 3a_3 \end{vmatrix}, & \begin{vmatrix} 2a_1 & a_2 \\ 2a_2 & 3a_3 \end{vmatrix}
\end{vmatrix}
= 4(3a_2-a_1{}^2)(3a_3a_1-a_2{}^2)-(9a_3-a_1a_2)^2
\]
oder:
\[
-27\Delta_f = 18a_1a_2a_3 - 4a_1{}^3a_2 - 4a_2{}^3 + a_1{}^2a_2{}^2 - 27a_3{}^2.
\]
Das negative Vorzeichen links rührt davon her (vergl. Nr.~\XR{150}), dass die nach der Cayley'schen Methode berechnete Resultante $R'$ mit der durch die Sylvester'sche Methode gebildeten $R$ durch die Relation zusammenhängt
\[
(-1)^{\frac{n(n-1)}{2}} R'_{f_1,f_2} = R_{f_1,f_2}.
\]
Will man die Doppelwurzel von $f$ berechnen, so kann man sich hiezu (vergl. Nr.~\XR{179}) einer der beiden Gleichungen $p_1=0$, $p_2=0$ bedienen.

\SecMark{Simultanes System homogener linearer diophantischer Gleichungen}\GSec[(Anhang zu \S\,8.)]{15}{Simultanes System homogener linearer \Example{19}diophantischer Gleichungen.}

\Art{184}{184}{184. Aufsuchung ganzzahliger Lösungen überhaupt}\textit{Aufsuchung ganzzahliger Lösungen überhaupt.} Wir hatten in Nr.~\XR{109} die allgemeinste Lösung eines Systemes linearer Gleichungen besprochen, in denen die Zahl der Unbekannten die Zahl der Gleichungen um mehr als 1 übertrifft. In manchen Fällen, insbesondere in gewissen Hauptaufgaben der Invariantentheorie, interessirt uns nicht die allgemeinste Lösung, sondern jene Lösungen, die nur ganzzahlige
\Folio{197}Werthe der Unbekannten, ja selbst nur ganzzahlige positive enthalten. Wenn nun auch die im Folgenden entwickelte Methode für die Aufsuchung solcher Werthsysteme die Determinantentheorie nicht zu Hilfe nimmt, so scheint doch hier der geeignete Platz zu sein, jene Punkte dieser Aufgabe zu besprechen, von denen wir im zweiten und dritten Bande Gebrauch machen werden. Die Theorie, die wir hiebei für die Auflösung solcher diophantischer Gleichungen entwickeln, wird in der Praxis im allgemeinen Falle wohl kaum verfolgt werden; für die folgenden Beweise erweist sie sich aber als äusserst zweckentsprechend.

\textit{Auflösung einer einzigen diophantischen Gleichung.} Es sei gegeben die lineare Gleichung mit $n$ Unbekannten:
\weq{I}{a_1x_1 + a_2x_2 + a_3x_3 + \cdots a_nx_n = 0.}
Alle Coefficienten sind ganzzahlig und die Aufgabe ist, ganzzahlige Werthe der Unbekannten zu suchen, welche sie befriedigen. Zu dem Zwecke nehmen wir den numerisch kleinsten Coefficienten $a_i$ der Gleichung und dividiren mit ihm alle übrigen $a_k$. Ist dann $q_k$ der sich ergebende Quotient und $r_k$ der Rest, so ist
\[
a_k = q_ka_i + r_k.
\]
Trägt man diese Werthe von $a_k$ in (I), so erhält man:
\[
a_i\left(x_i + \sum_k q_kx_k\right) + r_1x_1 + r_2x_2 + r_3x_3 + \cdots r_nx_n = 0,
\]
oder, wenn wir setzen:
\[
x_i + \sum_k q_kx_k = \lambda_i,
\]
so folgt:
\weq{II}{a_i\lambda_i + r_1x_1 + r_2x_2 + \cdots r_nx_n = 0.}
Die Coefficienten dieser neuen Gleichung sind nun kleiner als die der ersten, und die Aufgabe ist somit auf eine leichtere reducirt. Dieses Verfahren wiederholt man so lange, bis irgend eine Unbekannte als kleinsten Coefficienten die Zahl 1 besitzt, bis man also die Gleichung erhält:
\weq{III}{\lambda_i = \varrho_1\lambda_1 + \varrho_3\lambda_2 + \varrho_3\lambda_3 + \cdots \varrho_{n-1}\lambda_{n-1},}
wo die Grössen $\varrho_i$ irgend welche ganze Zahlen und die $\lambda_i$ theils neu eingeführte, theils noch Unbekannte der ersten Gleichung sein werden. Durch Eliminationen erhält man sodann für jede Unbekannte einen Werth:
\weq{IV}{\FolioM{198}x_i = \xi_i\lambda_1 + \eta_i\lambda_2 + \cdots \pi_i\lambda_{n-1},}
wobei $\xi_i$, $\eta_i \ldots \pi_i$ ganze Zahlen sind, deren mindestens eine von null verschieden ist. Damit ist aber die allgemeinste Lösung der diophantischen Gleichung aufgestellt. Hiebei ist die Zahl der Parameter $\lambda$ in (IV) immer um 1 kleiner als die Zahl der Unbekannten.

\Art{185}{185}{185. Beispiel}\textit{Beispiel.}
\weq{1}{5x+8y+12z-43t=0.}
Da der kleinste Coefficient die Zahl 5 ist, so setzen wir
\weq{2}{x+2y+2z-9t=\lambda_1}
und erhalten:
\[
5\lambda_1 - 2y + 2z + 2t = 0.
\]
Substituirt man hierin
\weq{3}{2\lambda_1-y+z+t=\lambda_2,}
dann erhält man die Gleichung
\weq{4}{-2\lambda_2=\lambda_1.}
Trägt man diesen Werth von $\lambda_1$ in (3) ein, so kommt:
\weq{5}{t=y-z+5\lambda_2.}
Hiezu tritt:
\weq{6}{x=7y-12z+43\lambda_2}
durch Substitution des Werthes von $\lambda_1$ und $t$ aus (4) und (5) in (2). Diese beiden Gleichungen (5) und (6) stellen in Verbindung mit
\[
y=y, \qquad z=z
\]
die allgemeine Lösung der diophantischen Gleichung (1) dar. Für
\[
\begin{array}{@{}r@{\quad}r@{\quad}r@{}}
y=1, & z=0, & \lambda_2=0\\
z=1, & y=0, & \lambda_2=0\\
\lambda_2=1, & y=0, & z=0
\end{array}
\]
erhalten wir die Speciallösungen:
\[
\begin{array}{@{}r@{}r@{\quad}r@{\quad}r@{}}
t={} & 1, & -1, & 5\\
x={} & 7, & -12, & 43\\
q={} & 1\phantom{,} & 0\phantom{,} & 0\\
z={} & 0\phantom{,} & 1\phantom{,} & 0
\end{array}
\]
und man erkennt, dass die Coefficienten $\xi_i$, $\eta_i \ldots \pi_i$ in (IV) nichts anderes sind, als diese einfachen Lösungen der gegebenen Gleichung.

\NextFolio{199}\Art{186}{186}{186. Auflösung von mehreren simultanen diophantischen Gleichungen}\textit{Auflösung von mehreren simultanen diophantischen Gleichungen.} Die allgemeine Lösung Einer Gleichung ist also dargestellt durch
\[ x_i = \lambda_1 \xi_i + \lambda_2 \eta_i + \lambda_3 \zeta_i + \cdots \lambda_{n-1} \pi_i, \quad i = 1, 2 \ldots n, \]
in der alle Grössen rechts ganzzahlig sind. Hat man alsdann zwei diophantische Gleichungen mit $n$ Unbekannten aufzulösen, so kann man zunächst die erste Gleichung nach der vorhergehenden Methode (Nr.~\XR{184}) behandeln und die sich so ergebenden Werthe der $x_i$ in die zweite Gleichung eintragen. Da die Zahl der Parameter $\lambda_i$ um 1 kleiner ist als die Zahl der Unbekannten, so erhält man dadurch eine Gleichung in $\lambda_i$ mit $n - 1$ Unbekannten. Sie wird ebenso behandelt wie die erste Gleichung für $x_i$, und man wird ein Werthsystem
\[ \lambda_i = \mu_1 \alpha_i + \mu_2 \beta_i + \mu_3 \gamma_i \cdots + \mu_{n-2} \varphi_i \]
erhalten, dessen Substitution in die Lösungen für $x_i$ die allgemeine Lösung der beiden simultanen diophantischen Gleichungen ergiebt. Ganz in derselben Weise wiederholt man die Operationen bei Auflösung von drei, vier und mehr diophantischen Gleichungen und man erhält für $\varrho$ Gleichungen mit $n$ Unbekannten, $\varrho < n$:
\weq{V}{x_i = \xi_i \nu_1 + \eta_i \nu_2 + \zeta_i \nu_3 + \cdots \pi_i \nu_{n-\varrho}.}

\Art{187}{187}{187. Ganzzahlige positive Lösungen}\textit{Ganzzahlige positive Lösungen.} Zur Aufsuchung der ganzzahligen positiven Lösungen besitzen wir keine systematische Methode wie vorhin. Man erkennt von vornherein, dass die Gleichung
\[ a_x = a_1 x_1 + a_2 x_2 + a_3 x_3 + \cdots a_n x_n = 0 \]
überhaupt keine positive Lösung zulässt, sobald die Coefficienten $a_i$ selbst durchweg positiv sind, die identische Lösung $x_i = 0$ ausgenommen. Dasselbe gilt für ein System von diophantischen Gleichungen, sobald nur eine Combination existirt, welche lauter positive Coefficienten aufweist, da ja diese durch positive Lösungen nicht befriedigt werden kann. Man darf also annehmen, dass eine Anzahl Coefficienten negativ ist; wir bezeichnen sie mit $b_i$ und schreiben daher die Gleichung (I) in der Form
\weq{VI}{a_x = b_y.}
Von dieser Gleichung behaupten wir: erstens, sie hat immer positive Lösungen; zweitens, die Zahl der einfachen positiven Lösungen, die ihr zukommen, ist eine endliche. Dabei verstehen wir unter einfachen Lösungen diejenigen Lösungen $x_i$, welche sich nicht mehr aus anderen in der Form
\[ x_i = \xi_i + \eta_i \]
\Folio{200}zusammensetzen lassen. Solche Lösungen wie diese nennen wir zusammengesetzte.

\Art{188}{188}{188. Specielle ganzzahlige Lösungen}\textit{Specielle ganzzahlige Lösungen.} Was die erste Behauptung betrifft, so ist deren Richtigkeit leicht einzusehen. Wir setzen zunächst rechts wie links alle Unbekannten bis auf je eine gleich null und erhalten
\[ a_i x_i = b_k y_k. \]
Die Gleichung (VI) wird befriedigt für die positiven Werthe
\[ x_i = b_k, \quad y_k = a_i, \quad x_1 = x_2 = \cdots y_\varrho = y_\sigma = \cdots \text{u.\,s.\,w.} = 0. \]
Solche Lösungen giebt es $m \cdot n$ an der Zahl. Ausser diesen existiren noch sehr viele positive einfache Lösungen; aber die Gesammtzahl derselben muss eine endliche sein. Denn liegt eine Lösung vor $x_i = \xi_i$ und $y_k = \eta_k$, so dass gleichzeitig
\[
\begin{aligned}
\xi_i &> b_k\\
\eta_k &> a_i
\end{aligned}
\]
ist, dann ist diese Lösung keine einfache mehr, sondern eine zusammengesetzte. Die Gleichung (VI) wird nämlich auch befriedigt durch die Differenz dieser mit der vorerwähnten Lösung. Die Werthe $\xi_i, \eta_k \ldots$ u.\,s.\,w. der einfachen Lösungen haben also obere Grenzen, und können demnach nur in endlicher Zahl vorhanden sein. [Der Einwand, dass $\xi_i$ allein über alle Grenzen wachsen könne, während $\eta_k$ die Grenze $a_i$ nicht überschreite, ist a priori hinfällig, da ja die Gleichung (VI) bestehen muss.]

\Art{189}{189}{189. Allgemeine positive ganzzahlige Lösungen}\textit{Allgemeine positive ganzzahlige Lösungen.} Ist nun $N$ die Zahl aller einfachen positiven Lösungen, etwa
\[
\begin{array}{@{}r@{}lllll@{}}
x_1 = {} & \xi_1 & \eta_1 & \zeta_1 & \ldots & \pi_1\\
x_2 = {} & \xi_2 & \eta_2 & \zeta_2 & \ldots & \pi_2\\
\hdotsfor{6}\\
y_1 = {} & \alpha_1 & \beta_1 & \gamma_1 & \ldots & \psi_1\\
y_2 = {} & \alpha_2 & \beta_2 & \gamma_2 & \ldots & \psi_2,\\
\hdotsfor{6}
\end{array}
\]
so erhalten wir wie vorhin (Nr.~\XR{184}) die allgemeinste positive Lösung, wenn wir die Verticalreihen dieses Systems multipliciren mit
\[ \lambda_1, \quad \lambda_2, \quad \lambda_3 \ldots \lambda_N \]
und die Producte einer Zeile addiren, nämlich
\weq{VII}{\left\{\begin{array}{@{\,}l@{}} x_i = \xi_i \lambda_1 + \eta_i \lambda_2 + \cdots \pi_i \lambda_N\\ y_k = \alpha_k \lambda_1 + \beta_k \lambda_2 + \cdots \psi_k \lambda_N \end{array}\right..}
\Folio{201}Tritt nun zur ersten Gleichung (VI)
\[ a_x = b_y \]
noch eine simultane zweite
\[ c_x = d_y, \]
so tragen wir wie vorhin die Werthe von $x_i$ und $y_k$ aus (VII) in diese zweite Gleichung ein. Wir erhalten so eine neue Gleichung mit $N$ Unbekannten $\lambda_i$. Die Zahl ihrer einfachen positiven Lösungen ist wie vorhin nothwendig endlich, und ihre allgemeine positive Lösung von der Form
\[ \lambda_i = \mathfrak{a}_i \mu_1 + \mathfrak{b}_i \mu_2 + \mathfrak{c}_i \mu_3 + \mathfrak{d}_i \mu_4 + \cdots + \mathfrak{r}_i \mu_M. \]
Wir tragen diese Werthe in das System (VII) ein und erhalten so die allgemeine positive Lösung der beiden simultanen diophantischen Gleichungen. Aus ihr gehen die einfachen Lösungen hervor, wenn wir eine Grösse $\mu_i = 1$, alle übrigen null setzen.

In derselben Weise erkennt man, dass ein beliebiges System von diophantischen Gleichungen nur eine endliche Zahl positiver einfacher Lösungen besitzt.

\GOrnament

\clearpage\endgroup
\begingroup\renewcommand{\Here}{en}\renewcommand{\Other}{de}\renewcommand{\HereName}{English}\renewcommand{\OtherName}{German}
\bookmark[dest=\BookName en-title,level=0]{English AI translation}
\selectlanguage{english}\setcounter{footnote}{0}\setcounter{GorPart}{0}\FrontTitle{\vspace*{1.5\baselineskip}
{\large D\textsc{r}. PAUL GORDAN'S LECTURES}\\[1.1em]
{\scriptsize ON}\\[1.1em]
{\LARGE INVARIANT THEORY.}\\[1.5em]
\rule{3em}{0.4pt}\\[1.5em]
{\small EDITED}\\[0.9em]
{\scriptsize BY}\\[0.9em]
{\bfseries D{\footnotesize R}. GEORG KERSCHENSTEINER.}\\[1.5em]
\rule{3em}{0.4pt}\\[1.5em]
{\small FIRST VOLUME:}\\[0.7em]
\gesperrt{DETERMINANTS.}
\vfill
\vfill
\gesperrt{LEIPZIG,}\\[0.5em]
{\scriptsize\bfseries\gesperrt{PRINTED AND PUBLISHED BY B. G. TEUBNER.}}\\[0.5em]
1885.}
\FrontDedication{\vspace*{3\baselineskip}
TO\\[1.6em]
{\Large\gesperrt{CHARLES HERMITE}}\\[1.4em]
{\scriptsize THESE LECTURES ARE DEDICATED}\\[1.4em]
AS A TOKEN OF VENERATION\\[1.6em]
{\scriptsize BY}\\[1.4em]
{\bfseries\gesperrt{PAUL GORDAN.}}}
\FrontHeading{preface}{V}{Preface.}
A few years ago German mathematical literature was enriched by an adaptation of Faà di Bruno's ``Einleitung in die Theorie der \Example{6}binären Formen'', so that we now have three works—Salmon, Clebsch, and Faà di Bruno—that cover the modern theory of invariants and covariants. The present work follows Clebsch closely; indeed, it grew out of ideas that Gordan had already set down in Clebsch's book when it appeared. But what at that time was one question among others of equal rank has now become the main aim of this work; I mean the fundamental investigations into the finiteness of the \Example{28}system of forms and the closely connected questions about the relations between the individual forms. This has become the fundamental standpoint of these lectures: all the other questions of invariant theory are grouped around it, and from it they are to receive their light and significance here. It has proved very fruitful in every direction. But it has also set the limits within which the present work is to be a theory of invariants, that is, how far it is to give an exhaustive treatment of a discipline that already branches out in many directions.

Naturally, in holding unswervingly to this particular aim, Gordan used the \Example{65}symbolism founded by Aronhold in all his investigations, and so these lectures follow Clebsch's excellent work in form as well. But since the death of this master, invariant theory has become entirely independent. After it grew out of number theory it first attached itself to plane analytic geometry, but today its significance has grown considerably. It has become an end in itself, and may therefore now be seen as the discipline that gives expression to the purely formal laws of
\Folio{VI}algebra. This should be kept in mind when, in the present work, the laws of invariant theory are applied for the most part only to questions in the theory of algebraic equations, except where the theory of \Example{68}ternary forms now and then gives occasion for geometric interpretations, as in the third volume, or the theory of prime forms brings these laws into contact with the theory of differential equations. There was of course all the less room to touch on its connection with problems in the calculus of variations and certain problems in physics, since these lectures do not discuss any of the substantial services it has rendered to geometry either.

But within the limits just set out, the lectures will not only be an introduction to the theory of invariants but will also take the reader to the point this discipline has reached today through the outstanding work of \textbf{Hermite} and \textbf{Brioschi, Cayley, Sylvester} and \textbf{Salmon, Aronhold, Clebsch} and \textbf{Gordan}.

Of the questions that could not be dealt with here, however, the more important ones are taken up in Salmon's ``Vorlesungen über die Algebra der linearen Transformationen'', so that the two sets of lectures together give a complete picture of the stage invariant theory has now reached.

The \textit{first} part of this work, which deals with the theory of determinants, is meant to prepare the way for the other two parts. The symbolic methods make it unmistakably clear that a theory of determinants is needed first; and, on the other hand, it is precisely relations among determinants that often give rise to relations among forms.

The aim of the first part—to acquaint the reader with the tools that the theory of invariants presupposes—called for some limits on its subject matter; in return, calculation with matrices is treated much more fully than in other works on determinants. In its arrangement, this first part follows Baltzer's long-established work of the same name closely. Baltzer's work, however, goes further in many of its investigations, as its aim requires, for it sets itself more general problems.

Here the theoretical part deals only with determinants in general and develops their properties in full; special determinants, however, such as symmetric and
\Folio{VII}continued fraction determinants, are not discussed in detail. The theory closes with a study of corresponding matrices, which play a notable role in some of the very latest work on invariant theory.

The purpose of this part naturally set firm limits on the applications of the theory as well. Only the theory of linear equations and the properties of Jacobians and resultants are treated in detail, because of their outstanding importance for invariant theory. In general I had to forgo the references to sources I had originally planned; there is no longer any great need for them, either, since the sources for determinants are given in detail in the relevant works by \textbf{Baltzer} and \textbf{Günther}, and those for invariants in \textbf{Salmon}'s textbooks and in the German adaptation of \textbf{Faà di Bruno}.

I should like to close these introductory remarks by expressing my warmest thanks to Professor Gordan for asking me to publish his lectures. I have undertaken a free and independent adaptation of them, keeping my own self as much in check as possible, and I am content if I have managed to give clear expression to the ideas that govern his lectures, whether through the arrangements and developments themselves or through the many examples and applications I have woven into them as I felt the need.

\gesperrt{Nuremberg}, July 1885.

\noindent\hspace*{\fill}\textbf{Georg Kerschensteiner.}

\FrontHeading{contents}{VIII}{Contents.}
\InhKopf{Paragraph.}{Page}
\InhTheil{First Part.}{Theory of Determinants.}
\InhPar{1}{Permutation and Substitution.}
\Inh{1}{1}{Permutation}{1}
\Inh{2}{2}{Derangement}{1}
\Inh{3}{3}{Counting derangements by splitting}{2}
\Inh{4}{4}{The concept of substitution}{3}
\Inh{5}{5}{Kinds of substitution}{5}
\Inh{6}{6--9}{Constructing the different substitutions from one another}{7}
\Inh{10}{10--12}{Classification of the different substitutions}{11}
\InhPar{2}{The concept of a determinant.}
\Inh{13}{13}{Using substitutions to construct all the terms of a determinant}{15}
\Inh{14}{14}{Definition of the determinant}{17}
\Inh{15}{15}{Computing the value of a determinant from its matrix}{19}
\Inh{16}{16}{A method for establishing theorems about determinants}{21}
\Inh{17}{17}{Transposition}{21}
\Inh{18}{18}{Notations for a determinant}{23}
\Inh{19}{19--20}{Interchanging columns and rows}{24}
\Inh{21}{21--23}{Examples of interchanging columns and rows}{28}
\InhPar{3}{First-order subdeterminants.}
\Inh{24}{24}{Definition of the first-order subdeterminant $A_{ik}$}{31}
\Inh{25}{25--26}{Computing the subdeterminant $A_{ik}$}{32}
\Inh{27}{27}{Examples}{33}
\Inh{28}{28--29}{Expansion of the determinant by subdeterminants}{34}
\Inh{30}{30}{Examples}{35}
\Inh{31}{31--33}{Relations between the first-order minors $A_{ik}$}{36}
\Inh{34}{34}{Applications of these relations}{38}
\Inh{35}{35--36}{Adding determinants}{40}
\Inh{37}{37}{Examples}{40}
\Inh{38}{38}{Multiplying the determinant by a factor $\lambda$}{42}
\Inh{39}{39}{Combining the addition and multiplication laws}{42}
\Inh{40}{40}{Applications of the theorems of this section}{43}
\NextFolio{IX}\InhPar{4}{Partial determinants of higher order.}
\Inh{41}{41}{Definition of the second-order subdeterminant}{47}
\Inh{42}{42}{Relation of the second-order minor to the first-order minor}{48}
\Inh{43}{43}{Example}{49}
\Inh{44}{44--45}{Definition of the minor of order $p$}{50}
\Inh{46}{46--48}{Computing the minor of order $p$}{51}
\Inh{49}{49--51}{The corresponding determinant of the minor of order $p$}{53}
\Inh{52}{52}{Examples}{57}
\InhPar[(Laplace's theorem.)]{5}{Expansion of the determinant into a sum of products of corresponding determinants.}
\Inh{53}{53}{Expansion into a sum of products of minors of order $(n-2)$ and their corresponding subdeterminants}{59}
\Inh{54}{54}{Expansion into a sum of products of minors of order $(n-3)$ and their corresponding minors}{61}
\Inh{55}{55}{General case}{61}
\Inh{56}{56--58}{Using Laplace's theorem to form relations between minors}{62}
\Inh{59}{59--61}{Computing determinants by Laplace's theorem}{65}
\Inh{62}{62}{Expansion of the determinant by products of elements of an intersecting row and column}{67}
\Inh{63}{63--66}{Expansion of the determinant by products of elements of a pair of rows and a pair of columns that intersect}{68}
\Inh{67}{67}{Definition of bordering}{72}
\InhPar{6}{Multiplication of determinants.}
\Inh{68}{68--71}{First way of multiplying determinants}{73}
\Inh{72}{72}{Second way of multiplying}{77}
\Inh{73}{73}{Symmetric determinants}{77}
\Inh{74}{74}{Linear relations between minors of symmetric determinants}{78}
\Inh{75}{75--84}{Multiplying matrices that do not represent determinants}{79}
\InhPar{7}{Adjoint determinants and corresponding matrices.}
\Inh{85}{85}{Definition of the adjoint determinant}{88}
\Inh{86}{86}{Value of the adjoint determinant}{89}
\Inh{87}{87--88}{Value of a minor of the adjoint determinant}{89}
\Inh{89}{89}{Example}{93}
\Inh{90}{90}{Definition of corresponding matrices}{94}
\Inh{91}{91--94}{Theorem on corresponding matrices}{95}
\Inh{95}{95}{Example}{99}
\InhTheil{Second Part.}{Applications of determinant theory.}
\InhPar{8}{Systems of linear equations and their solution.}
\Inh{96}{96--97}{Solution of a system (I) of $n$ homogeneous linear equations in $n$ unknowns}{101}
\Inh{98}{98}{Definition of the resultant of homogeneous linear equations}{102}
\NextFolio{X}\Inh{99}{99--101}{Solution of system (I) when its resultant and all minors of order $(\mu-1)$ vanish}{103}
\Inh{102}{102}{Solution of $n-1$ homogeneous equations in $n$ unknowns}{106}
\Inh{103}{103}{Uniqueness of this solution}{107}
\Inh{104}{104}{Examples}{108}
\Inh{105}{105--110}{Solution of $\mu$ homogeneous equations in $n$ unknowns when $n>\mu+1$ (with a second proof of the theorem on corresponding matrices)}{109}
\Inh{111}{111}{Solution of a system of $n$ nonhomogeneous equations in $n$ unknowns}{117}
\Inh{112}{112}{Discussion of the solution}{118}
\Inh{113}{113}{Examples}{118}
\InhPar{9}{Jacobians.}
\Inh{114}{114}{Definition of the Jacobian}{120}
\Inh{115}{115}{The Jacobian is an alternating function}{121}
\Inh{116}{116}{Expression for a minor of the Jacobian}{121}
\Inh{117}{117--118}{Product theorem for Jacobians}{122}
\Inh{119b}{119}{The Jacobian as a product of partial derivatives}{125}
\Inh{120}{120}{Derivatives of the minors of the Jacobian}{127}
\Inh{121}{121--125}{Jacobian of a system of functions among which a relation holds}{128}
\InhPar{10}{The greatest common factor.}
\Inh{126}{126--127}{Euclid's procedure for two integers $a$ and $b$}{131}
\Inh{128}{128}{Greatest common divisor of $f\GDeg{m}{x}$ and $\varphi\GDeg{n}{x}$}{133}
\Inh{129}{129}{The problems to be solved in this section}{135}
\Inh{130}{130--131}{Definition and computation of the resultant $R_{f,\varphi}$ of $f$ and $\varphi$}{136}
\Inh{132}{132--136}{Computing a common factor of degree $(\varrho+1)$ of $f$ and $\varphi$}{139}
\Inh{137}{137}{Example}{143}
\InhPar{11}{Properties of the resultant $R_{f,\varphi}$ of two functions $f\GDeg{m}{x}$ and $\varphi\GDeg{n}{x}$.}
\Inh{138}{138}{How we shall find these properties}{145}
\Inh{139}{139}{Proof: $R_{f,\varphi}=(-1)^{n\cdot m}R_{\varphi,f}$}{146}
\Inh{140}{140}{Proof: $R_{f,\varphi}=R_{x^n\varphi(1/x),\,x^mf(1/x)}$}{146}
\Inh{141}{141}{Proof: $R_{f(\lambda x),\,\varphi(\lambda x)}=\lambda^{m\cdot n}R_{f,\varphi}$}{147}
\Inh{142}{142}{Points of intersection of two curves of orders $m$ and $n$}{148}
\Inh{143}{143--144}{The resultant as a Jacobian}{148}
\Inh{145}{145}{Proof: $R_{f+\varphi\cdot\psi,\,\varphi}=R_{f,\varphi}$ if $\psi$ has degree $q$ in $x$ and $q+n\leqq m$}{150}
\Inh{146}{146}{Example: $R_{f+\lambda\varphi,\,\varphi}=R_{f,\varphi}$}{149}
\Inh{147}{147}{Proof: $R_{f(x+u),\,\varphi(x+u)}=R_{f,\varphi}$}{152}
\Inh{148}{148--150}{Reduction of \gesperrt{Sylvester}'s form of $R_{f,\varphi}$ to \gesperrt{Bézout}'s form}{153}
\NextFolio{XI}\Inh{151}{151}{\gesperrt{Cayley}'s method for this reduction}{158}
\Inh{152}{152}{Example}{161}
\Inh{153}{153--154}{Proof: $R_{f,\varphi\cdot\psi}=R_{f,\varphi}\cdot R_{f,\psi}$ if $q+n\leqq m$}{162}
\Inh{155}{155}{Examples}{164}
\InhPar{12}{The fundamental theorem of algebra.}
\Inh{156}{156}{The transcendental part of the proof}{166}
\Inh{157}{157}{Plan for the algebraic part of the proof}{167}
\Inh{158}{158}{Classification of equations by how easily they can be solved}{167}
\Inh{159}{159--160}{Every equation has a \textbf{linear} factor if it has any factor at all}{168}
\Inh{161}{161--162}{Every equation must have a factor}{170}
\InhPar{13}{Relation between the resultant and the roots of equations.}
\Inh{163}{163--164}{Computing the common root of two equations}{174}
\Inh{165}{165--166}{Relation between the coefficients and roots of an equation}{176}
\Inh{167}{167}{Power sums of the roots}{178}
\Inh{168}{168--172}{The resultant $R_{f,\varphi}$ as a product of differences of roots}{179}
\InhPar{14}{The discriminant.}
\Inh{173}{173}{Definition of the discriminant}{185}
\Inh{174}{174--177}{Computing the discriminant}{186}
\Inh{178}{178}{On the occurrence of a multiple root of $f$ in the first derivative of $f$}{190}
\Inh{179}{179--180}{Computing the double root of an equation $f=0$}{191}
\Inh{181}{181}{Third proof that $R_{f_1,f}=R_{f_1,f_2}$}{193}
\Inh{182}{182--183}{Examples}{194}
\InhPar[(Appendix to \S\,8.)]{15}{Simultaneous system of homogeneous linear Diophantine equations.}
\Inh{184}{184}{Finding integer solutions of \gesperrt{one} equation}{196}
\Inh{185}{185}{Example}{198}
\Inh{186}{186}{Solving several simultaneous Diophantine equations}{198}
\Inh{187}{187--189}{\textbf{Positive} integer solutions}{199}
\InhEnd

\NextFolio{1}\GTheil{First Part.}{Theory of Determinants.}

\SecMark{Permutation and Substitution}\GSec{1}{Permutation and Substitution.}

\Art{1}{1}{1. Permutation}\textit{\Example{56}Permutation.} When we take a group of $n$ elements—we will denote them by $a, b, c \ldots h$—and make all possible interchanges of those elements, we get a series of new groups or \Example{9}complexions that differ only in the order of their elements and that, as we know, are called permutations. The number of these permutations is $N = n(n-1)\ldots 3\cdot 2\cdot 1 = n!$, as we can easily see by considering that every permutation of $n$ elements is formed by combining each of the $n$ elements with all the permutations of the remaining $(n-1)$ elements. We also see that of these $N$ permutations, $(n-1)!$ begin with $a$, and just as many begin with $b$, $c$, and so on. We will agree to put every permutation beginning with the same element in the same class, so that we have divided all the permutations into $n$ classes.

\Art{2}{2}{2. Derangement}\Example{15}\textit{Derangement.} Instead of denoting the elements of a permutation by $a, b, c \ldots h$, we prefer to introduce the expressions $a_1, a_2, a_3 \ldots a_n$, or, more simply still, to use the numbers $1, 2, 3 \ldots n$ attached to the letter $a$, which are called indices or suffixes. We then call a permutation \Example{37}well ordered if no higher index stands to the left of a lower one. If, on the other hand, a higher index stands to the left of a lower one in a permutation, we say that it contains an inversion or a derangement; the number of these derangements is the number of times a lower index occurs to the right of a higher one. For example, the permutations
\[
(pqrs),\qquad (1\ 2\ 3\ 4\ 5)
\]
are well ordered; by contrast, the permutation
\[
(7\ 4\ 1\ 2\ 3\ 6\ 5)\quad\text{contains derangements: }6+3+1=10,
\]
\Folio{2}namely 6 due to the index 7, 3 due to the position of 4, and 1 due to the position of the index 6. Likewise the permutation $(3\ 5\ 4\ 1\ 2)$ contains the derangements $3\ 1$, $3\ 2$, $5\ 4$, $5\ 1$, $5\ 2$, $4\ 1$, and $4\ 2$, making 7 in all.

\Art{3}{3}{3. Counting the derangements in a permutation by splitting it}\textit{Counting the derangements in a permutation by splitting it.} To determine the number of derangements in a permutation quickly, we can sometimes use the following method to advantage, especially if the permutation contains many elements.

We split the permutation at an arbitrary point into 2 parts:
\[
\left.
\begin{array}{l}
\text{let the first group contain, in order, the indices } i_1\,i_2\ldots i_\mu\\[2pt]
\text{let the second group contain, in order, the indices } k_1\,k_2\ldots k_\nu
\end{array}
\right\}\;\nu+\mu=n.
\]

The total number of derangements is then made up of the following:

1) those that come from the group of $i$'s alone,

2) those that come from the group of $k$'s alone,

3) those that the elements $i$ form with the $k$'s.

\noindent For the number of derangements of the third kind we can now give a simple formula; add to it the number of inversions of the first and second kinds, which are easier to find than those of the whole permutation because the groups in question contain fewer elements, and we have the total. The formula for this sum is given by the theorem:
\begin{quote} ``The number of derangements of the third kind is equal to the sum of all the indices in the group of $i$'s less the sum of the natural numbers from 1 to $\mu$, where $\mu$ is the number of elements in the first group.'' \end{quote}

\textit{Proof.} The number of these derangements of the third kind does not change if I first put the group of $i$'s and the group of $k$'s in order separately. Let the first group then be $(J_1\,J_2\ldots J_\mu)$ and the second $(K_1\,K_2\ldots K_\nu)$, so that the permutation is:
\[
(J_1\ J_2\ldots J_\mu\mid K_1\ K_2\ldots K_\nu)\qquad(\nu+\mu=n).
\]
This new permutation has no derangements among the $J_\varrho$ on the one hand or among the $K_\varrho$ on the other, but it still has all the derangements of the third kind. Their count breaks down into those due to $J_1$, those due to $J_2$, and so on up to those due to $J_\mu$. The first part is clearly equal to $J_1-1$, since $J_1$ forms inversions with \textit{all} smaller indices; the second part is equal to $J_2-2$, since $J_2$ forms inversions with all smaller indices except the preceding $J_1$;
\Folio{3}likewise the $\mu^{\mathrm{th}}$ and last part is equal to $J_\mu - \mu$. The total number is therefore:
\[
\begin{aligned}
Z&=J_1+J_2+J_3\cdots+J_\mu-(1+2+\cdots \mu)\\
&=i_1+i_2+i_3\cdots+i_\mu-\frac{\mu(\mu+1)}{2}.
\end{aligned}
\]

Examples: $\alpha$) Let the permutation
\[
(3\ 7\ 9\ 8\ 1\ 5\ 2\ 6\ 4)
\]
be given. We split it arbitrarily into two groups with a vertical bar:
\[
(3\ 7\ 9\ 8 \mid 1\ 5\ 2\ 6\ 4)=(i_1\ i_2\ i_3\ i_4\mid k_1\ k_2\ k_3\ k_4\ k_5),
\]
and make each of them well ordered:
\[
(3\ 7\ 8\ 9 \mid 1\ 2\ 4\ 5\ 6)=(J_1\ J_2\ J_3\ J_4\mid K_1\ K_2\ K_3\ K_4\ K_5).
\]

Now
\[
i_1+i_2+i_3+i_4=3+7+8+9=27,
\]
and
\[
\frac{\mu(\mu+1)}{2}=\frac{4\cdot5}{2}=10,
\]
so the number of inversions is $Z = 27-10=17$, as we also find by counting directly. Adding to this the one inversion in the group of $i$'s and the three in the group of $k$'s gives a total $= 21$.

$\beta$) Let the permutation
\[
(7\ 3\ 6\ 2\ 4\ 1\ 5)
\]
be given; we split it into two parts:
\[
(7\ 3\ 6 \mid 2\ 4\ 1\ 5).
\]
The sum is then $7+3+6=16$, and the number of elements $=3$. So the number of derangements of the third kind is:
\[
16-\frac{3\cdot4}{2}=10.
\]
In fact, if we put the groups in order, we get:
\[
(3\ 6\ 7 \mid 1\ 2\ 4\ 5),
\]
with 2 derangements due to 3, 4 due to 6, and $7-3=4$ due to 7, making 10 in all. Adding to this the 2 derangements among the $i$'s and the 2 among the $k$'s gives a total of 14.

\Art{4}{4}{4. The concept of substitution}\textit{The concept of substitution.} To pass from one permutation to another we use an operation called a \Example{64}\textit{substitution}. For example, to turn the permutation $(5\ 1\ 2\ 4\ 3)$ into $(4\ 5\ 1\ 3\ 2)$, we use an operation that we denote by
\[
S=\begin{pmatrix}5 & 1 & 2 & 4 & 3 \\ 4 & 5 & 1 & 3 & 2\end{pmatrix},
\]
\Folio{4}whose effect is to replace the element 5 by 4, the element 1 by 5, 2 by 1, 4 by 3, and 3 by 2. It is entirely independent of the permutation to which it is applied, and the same substitution $S$ that we denoted above by
\[
\begin{pmatrix}5 & 1 & 2 & 4 & 3 \\ 4 & 5 & 1 & 3 & 2\end{pmatrix}
\]
is expressed just as well by
\[
\begin{pmatrix}1 & 2 & 3 & 4 & 5 \\ 5 & 1 & 2 & 3 & 4\end{pmatrix}
\quad\text{or}\quad
\begin{pmatrix}3 & 2 & 1 & 4 & 5 \\ 2 & 1 & 5 & 3 & 4\end{pmatrix}
\quad\text{and so on.}
\]
From this we see that what the different expressions for one and the same substitution have in common is that the pairs of numbers written one \textit{under} the other stay unchanged.

Thus the notation
\[
S=
\begin{pmatrix}5 & 1 & 2 & 4 & 3 \\ 4 & 5 & 1 & 3 & 2\end{pmatrix}
=
\begin{pmatrix}1 & 2 & 3 & 4 & 5 \\ 5 & 1 & 2 & 3 & 4\end{pmatrix}
=
\begin{pmatrix}3 & 2 & 1 & 4 & 5 \\ 2 & 1 & 5 & 3 & 4\end{pmatrix}
\]
is to be understood as follows: whichever permutation we write down, above each number we always put the number fixed for it at the outset.

In particular, there are two ways to write substitutions: we can make either the upper or the lower permutation in the expression $S$ well ordered, as, for example, in
\[
\begin{pmatrix}1 & 2 & 3 & 4 & 5 \\ 5 & 1 & 2 & 3 & 4\end{pmatrix}
\quad\text{or}\quad
\begin{pmatrix}2 & 3 & 4 & 5 & 1 \\ 1 & 2 & 3 & 4 & 5\end{pmatrix}.
\]
If we count the special substitution
\[
\begin{pmatrix}1 & 2 & 3 & 4 & 5 \\ 1 & 2 & 3 & 4 & 5\end{pmatrix},
\]
which leaves everything unchanged, we see \textit{that with $n$ elements there are as many substitutions as permutations of $n$ elements}; for if we assign another permutation to any given permutation, we can take this assignment as an expression for a substitution. So to the $n$ classes of permutations mentioned above there correspond just as many classes of substitutions; but we will make little use of this division.

In the theory of determinants, the \Example{18}product of differences provides the most important principle for classifying substitutions:\footnote{Translator's note: In the line after the dots the print has $(a_{n-2}-a_n)$ twice; the first of the two should be $(a_{n-2}-a_{n-1})$.}
\[
\begin{array}{@{}r@{\;}l@{}}
(a_1-a_2)(a_1-a_3)(a_1-a_4)\cdots\cdots\cdots(a_1-a_n)&\times\\
(a_2-a_3)(a_2-a_4)\cdots\cdots\cdots(a_2-a_n)&\times\\
(a_3-a_4)\cdots\cdots\cdots(a_3-a_n)&\times\\
\makebox[12em]{$\GDots$} & \\
(a_{n-2}-a_n)(a_{n-2}-a_n)&\times\\
(a_{n-1}-a_n)&.
\end{array}
\]
\Folio{5}For since interchanging any two or more of its elements either leaves the product unchanged or changes only its sign, we can divide all substitutions into \textit{two \Example{39}principal classes}. The first class contains those substitutions that do not change it, the second those that do.

\Art{5}{5}{5. Kinds of substitution}\textit{Kinds of substitution.} Substitutions are either improper or proper. The former are so called because they depend on the particular permutation to which they are applied, while the proper ones, as we have already mentioned, do not. The improper substitutions include

$\alpha$) \textit{the \Example{23}simple interchange}, that is, the interchange of two elements standing next to each other in a particular permutation. Thus the permutation $(4\ 5\ 1\ 2\ 6\ 3)$ is changed into $(4\ 5\ 1\ 6\ 2\ 3)$ by the simple interchange $(2\ 6)$, which is to be understood as applying specifically to this permutation alone. Likewise the permutations $(7\ 3\ 2\ 5)$, $(6\ 1\ 4\ 9)$ are changed by the simple interchanges $(3\ 2)$, $(4\ 9)$ into the permutations $(7\ 2\ 3\ 5)$, $(6\ 1\ 9\ 4)$.

$\beta$) \textit{the \Example{14}simple cycle}, which can be either forward or backward. If we interchange \textit{$k$ adjacent} elements of a particular permutation so that the second takes the place of the first, the third the place of the second, and so on, and the first comes around into the last place, these interchanges form a forward cycle. If, on the other hand, the next-to-last element moves into the last place, the third-to-last into the next-to-last, and so on, and the last into the first place, we have a backward cycle. Thus, for example, the expressions
\[
\begin{pmatrix}2 & 4 & 3 & 5 \\ 4 & 3 & 5 & 2\end{pmatrix},\qquad
\begin{pmatrix}1 & 7 & 6 & 4 & 8 & 3 \\ 7 & 6 & 4 & 8 & 3 & 1\end{pmatrix}
\]
represent forward cycles and the expressions
\[
\begin{pmatrix}2 & 4 & 3 & 5 \\ 5 & 2 & 4 & 3\end{pmatrix},\qquad
\begin{pmatrix}1 & 7 & 6 & 4 & 8 & 3 \\ 3 & 1 & 7 & 6 & 4 & 8\end{pmatrix}
\]
backward cycles. They take, for example, the particular permutations $(1\ 2\ 4\ 3\ 5\ 6)$, $(9\ 2\ 0\ 5\ 1\ 7\ 6\ 4\ 8\ 3)$ in the first case into $(1\ 4\ 3\ 5\ 2\ 6)$, $(9\ 2\ 0\ 5\ 7\ 6\ 4\ 8\ 3\ 1)$, and in the second into $(1\ 5\ 2\ 4\ 3\ 6)$, $(9\ 2\ 0\ 5\ 3\ 1\ 7\ 6\ 4\ 8)$.

The best way to picture a \textit{simple} cycle is to imagine, say, the six elements $1\ 7\ 6\ 4\ 8\ 3$ arranged symmetrically on two concentric rings,
\Folio{6}as in the figure here. If we turn the inner ring (or, just as well, the outer one) $60^{\circ}$ to the left, the new position of the two rings characterizes a forward simple cycle; the same turn to the right gives a backward one.
\begin{center} \begin{tikzpicture} \draw[line width=0.9pt] (0,0) circle[radius=1.5] (0,0) circle[radius=1.14]; \foreach \w/\z in {90/1,30/3,-30/8,-90/4,-150/6,150/7}{\node[inner sep=0pt] at (\w:1.32) {\footnotesize\z}; \node[inner sep=0pt] at (\w:1.71) {\footnotesize\z};} \draw[densely dotted] (90:1.05)--(-90:1.05) (30:1.05)--(-150:1.05) (150:1.05)--(-30:1.05); \end{tikzpicture} \end{center}

Among the proper substitutions are:

$\alpha$) \textit{the ordinary general interchange} of any two elements of a permutation of $n$ elements (proper substitution in the narrower sense). Its expression is the one mentioned earlier. Such general interchanges are given, for example, by
\[
S_1=\begin{pmatrix}1 & 5 & 2 & 6 & 3 & 4 \\ 1 & 2 & 5 & 6 & 3 & 4\end{pmatrix},\qquad
S_2=\begin{pmatrix}3 & 4 & 6 & 7 & 5 & 1 & 2 \\ 3 & 1 & 6 & 7 & 5 & 4 & 2\end{pmatrix},
\]
and we can represent the same substitutions $S_1$ and $S_2$ by a whole series of other expressions, for example,
\[
S_1=\begin{pmatrix}4 & 5 & 6 & 3 & 2 & 1 \\ 4 & 2 & 6 & 3 & 5 & 1\end{pmatrix},\qquad
S_2=\begin{pmatrix}3 & 4 & 1 & 6 & 7 & 5 & 2 \\ 3 & 1 & 4 & 6 & 7 & 5 & 2\end{pmatrix},
\]
as we pointed out earlier.

$\beta$) \textit{The general cycle}, by which $k$ arbitrary elements of a permutation change places as they do in a simple cycle. If, for example, the permutation $(3\ 5\ 6\ 2\ 1\ 4)$ of 6 elements is given, then to get the expression for a general cycle we first write down a simple one, say
\[
\begin{pmatrix}2 & 4 & 1 & 3 \\ 4 & 1 & 3 & 2\end{pmatrix}.
\]
If we then apply these substitutions to the permutation above, we get the general cycle
\[
\begin{pmatrix}3 & 5 & 6 & 2 & 1 & 4 \\ 2 & 5 & 6 & 4 & 3 & 1\end{pmatrix}
=
\begin{pmatrix}6 & 3 & 4 & 5 & 1 & 2 \\ 6 & 2 & 1 & 5 & 3 & 4\end{pmatrix}
=\text{ and so on.}
\]

\textit{Remark} 1. The simple cycle and the simple interchange both take on the general character of proper substitutions as soon as we drop the restriction that they apply only to a particular permutation.

Thus by $(3\ 5)$ we will understand a simple interchange applied, say, to $(4\ 2\ 3\ 5\ 1)$; the general one, on the other hand, we represent by
\[
\begin{pmatrix}4 & 2 & 3 & 5 & 1 \\ 4 & 2 & 5 & 3 & 1\end{pmatrix}
=
\begin{pmatrix}3 & 4 & 1 & 5 & 2 \\ 5 & 4 & 1 & 3 & 2\end{pmatrix}
=\text{ and so on.}
\]
Likewise
\[
\begin{pmatrix}6 & 1 & 4 & 3 \\ 1 & 4 & 3 & 6\end{pmatrix}
\]
\Folio{7}denotes the simple cycle to be applied to the permutation $(5\ 2\ 6\ 1\ 4\ 3)$, while the general one is characterized by
\[
\begin{pmatrix}5 & 2 & 6 & 1 & 4 & 3 \\ 5 & 2 & 1 & 4 & 3 & 6\end{pmatrix}
=
\begin{pmatrix}1 & 6 & 4 & 5 & 2 & 3 \\ 4 & 1 & 3 & 5 & 2 & 6\end{pmatrix}
=
\begin{pmatrix}2 & 1 & 6 & 5 & 3 & 4 \\ 2 & 4 & 1 & 5 & 6 & 3\end{pmatrix}
=\text{ and so on.}
\]

\textit{Remark} 2. An \textit{arbitrary substitution} $S$, apart from the one $S=\begin{pmatrix}1 & 2 & 3 & \ldots & n \\ 1 & 2 & 3 & \ldots & n\end{pmatrix}$ that leaves everything unchanged, requires general ordinary interchanges, or else, as we will see in a moment, general cyclic interchanges.

\Art{6}{6}{6. Constructing improper substitutions from one another}\textit{Constructing improper substitutions from one another.} A simple cycle can be constructed from simple interchanges.

Example 1. Let the simple cycle
\[
\begin{pmatrix}2 & 5 & 3 & 1 \\ 5 & 3 & 1 & 2\end{pmatrix}
\]
be given. If we now let the element 2 move to the right one step at a time, then from $(2\ 5\ 3\ 1)$ the simple interchange $(2\ 5)$ first gives $(5\ 2\ 3\ 1)$; the next simple interchange $(2\ 3)$ leads to $(5\ 3\ 2\ 1)$, and finally the last one $(2\ 1)$ gives the desired result $(5\ 3\ 1\ 2)$. Thus a simple cycle of 4 elements can be replaced by 3 simple interchanges.

Example 2. Let the simple cycle be
\[
\begin{pmatrix}4 & 6 & 5 & 8 & 7 & 3 \\ 6 & 5 & 8 & 7 & 3 & 4\end{pmatrix}.
\]

Again we let the first element 4 of the permutation travel.
\[
\begin{array}{c@{\qquad}c}
\text{Simple interchange.} & \text{Permutation.}\\
(4\ 6)&6\ 4\ 5\ 8\ 7\ 3\\
(4\ 5)&6\ 5\ 4\ 8\ 7\ 3\\
(4\ 8)&6\ 5\ 8\ 4\ 7\ 3\\
(4\ 7)&6\ 5\ 8\ 7\ 4\ 3\\
(4\ 3)&6\ 5\ 8\ 7\ 3\ 4
\end{array}
\]
Thus 5 simple interchanges take the place of the simple cycle of 6 elements.

We can easily see, then, that the following theorem holds:
\begin{quote} ``If the difference between the position numbers of the first and last elements of a simple cycle is $\nu$, the cycle can be replaced by $\nu$ simple interchanges; there are then $\nu+1$ elements in the cycle.'' \end{quote}

\Art{7}{7}{7. A general interchange can be constructed from two simple cycles}\textit{A general interchange can be constructed from two simple cycles.} 1) Let the general interchange
\[
\FolioM{8}S=\begin{pmatrix}2 & 4 & 1 & 5 & 3 & 6 \\ 6 & 4 & 1 & 5 & 3 & 2\end{pmatrix}
\]
be given. Then the simple cycle (formed from all 6 elements)
\[
\begin{pmatrix}2 & 4 & 1 & 5 & 3 & 6 \\ 4 & 1 & 5 & 3 & 6 & 2\end{pmatrix}
\]
first gives the permutation $(4\ 1\ 5\ 3\ 6\ 2)$.

If we apply to this the simple cycle
\[
\begin{pmatrix}4 & 1 & 5 & 3 & 6 \\ 6 & 4 & 1 & 5 & 3\end{pmatrix},
\]
formed from five elements, it leads to the desired result $(6\ 4\ 1\ 5\ 3\ 2)$.

Example 2. The substitution
\[
S=\begin{pmatrix}5 & 7 & 8 & 2 & 4 & 1 & 3 & 6 \\ 5 & 4 & 8 & 2 & 7 & 1 & 3 & 6\end{pmatrix}
\]
can be broken down starting with the simple forward cycle of four elements
\[
\begin{pmatrix}7 & 8 & 2 & 4 \\ 8 & 2 & 4 & 7\end{pmatrix}.
\]
This first brings the element 7 in the permutation $(5\ 7\ 8\ 2\ 4\ 1\ 3\ 6)$ to the place specified by $S$, so that we get $(5\ 8\ 2\ 4\ 7\ 1\ 3\ 6)$. If we then apply the simple backward cycle of three elements $\begin{pmatrix}8 & 2 & 4 \\ 4 & 8 & 2\end{pmatrix}$, we get the desired result $(5\ 4\ 8\ 2\ 7\ 1\ 3\ 6)$. The remaining examples should be clear without further explanation.

3) General interchange: $S=\begin{pmatrix}3 & 0 & 2 & 7 & 1 & 5 & 6 & 4 \\ 3 & 0 & 2 & 5 & 1 & 7 & 6 & 4\end{pmatrix}.$

First cycle: $\begin{pmatrix}7 & 1 & 5 \\ 1 & 5 & 7\end{pmatrix}$; result: $(3\ 0\ 2\ 1\ 5\ 7\ 6\ 4)$.

Second cycle: $\begin{pmatrix}1 & 5 \\ 5 & 1\end{pmatrix}$; result: $(3\ 0\ 2\ 5\ 1\ 7\ 6\ 4)$.

4) General interchange: $S=\begin{pmatrix}5 & 3 & 7 & 8 & 9 & 1 & 2 & 4 & 6 \\ 5 & 4 & 7 & 8 & 9 & 1 & 2 & 3 & 6\end{pmatrix}.$

First cycle: $\begin{pmatrix}3 & 7 & 8 & 9 & 1 & 2 & 4 \\ 7 & 8 & 9 & 1 & 2 & 4 & 3\end{pmatrix}$; result: $(5\ 7\ 8\ 9\ 1\ 2\ 4\ 3\ 6)$.

Second cycle: $\begin{pmatrix}7 & 8 & 9 & 1 & 2 & 4 \\ 4 & 7 & 8 & 9 & 1 & 2\end{pmatrix}$; result: $(5\ 4\ 7\ 8\ 9\ 1\ 2\ 3\ 6)$.

\noindent From these four examples it is easy to draw the following rule: ``If the difference between the position numbers of the two elements to be interchanged is equal to $\nu$, then $\nu+1$ elements take part in the first cycle and
\Folio{9}$\nu$ elements in the second. Hence, by the preceding theorem, the first cycle consists of $\nu$ simple interchanges and the second of $\nu-1$. So if we break the general interchange down into simple ones \textit{in this way}, their total is $2\nu-1$, an odd number.'' Note that this number $2\nu-1$ depends solely on the approach taken above. Any other procedure, whether systematic or arbitrary, for reducing the general interchange to simple ones will in general give a different number.

\Art{8}{8}{8. Constructing the general cycle from the general interchange}\textit{Constructing the general cycle from the general interchange.} We find the simple cycle that goes with the general cycle, break it down into its simple interchanges, and then form the corresponding general interchanges. These give us exactly the general cycle.

Example 1. Let the general cycle
\[
S=\begin{pmatrix}4 & 3 & 5 & 1 & 6 & 2 \\ 1 & 2 & 5 & 3 & 6 & 4\end{pmatrix}
\]
be given. The corresponding simple cycle is $\begin{pmatrix}4 & 1 & 3 & 2 \\ 1 & 3 & 2 & 4\end{pmatrix}$, which can itself be broken down into the simple interchanges $(4\ 1)$, $(4\ 3)$, $(4\ 2)$.

We form the corresponding general interchanges in order and so get, corresponding to $(4\ 1)$,\footnote{Translator's note: The upper line of $S_2$ ends in 3 in the print; it should end in 2, as on p.~13.}
\[
\begin{aligned}
S_1 &= \begin{pmatrix}\mathbf{4} & 3 & 5 & \mathbf{1} & 6 & 2 \\ \mathbf{1} & 3 & 5 & \mathbf{4} & 6 & 2\end{pmatrix}\text{, from this, corresponding to } (4\ 3)\\
S_2 &= \begin{pmatrix}1 & \mathbf{3} & 5 & \mathbf{4} & 6 & 3 \\ 1 & \mathbf{4} & 5 & \mathbf{3} & 6 & 2\end{pmatrix}\text{, from this, corresponding to } (4\ 2)\\
S_3 &= \begin{pmatrix}1 & \mathbf{4} & 5 & 3 & 6 & \mathbf{2} \\ 1 & \mathbf{2} & 5 & 3 & 6 & \mathbf{4}\end{pmatrix},
\end{aligned}
\]
which gives the desired result.

Example 2. The general cycle
\[
S=\begin{pmatrix}3 & 5 & 7 & 9 & 8 & 2 & 6 & 4 & 1 \\ 7 & 5 & 8 & 9 & 6 & 2 & 1 & 4 & 3\end{pmatrix}
\]
is to be broken down into general interchanges. From $S$ we find the simple cycle
\[
\begin{pmatrix}3 & 7 & 8 & 6 & 1 \\ 7 & 8 & 6 & 1 & 3\end{pmatrix}.
\]
To it correspond the simple interchanges:
\[
(3\ 7),\quad(3\ 8),\quad(3\ 6),\quad(3\ 1).
\]
So $S$ breaks down into the four general interchanges
\begin{gather*}
S_1=\begin{pmatrix}3 & 5 & 7 & 9 & 8 & 2 & 6 & 4 & 1 \\ 7 & 5 & 3 & 9 & 8 & 2 & 6 & 4 & 1\end{pmatrix},\quad
S_2=\begin{pmatrix}7 & 5 & 3 & 9 & 8 & 2 & 6 & 4 & 1 \\ 7 & 5 & 8 & 9 & 3 & 2 & 6 & 4 & 1\end{pmatrix},\\
\FolioM{10}S_3=\begin{pmatrix}7 & 5 & 8 & 9 & 3 & 2 & 6 & 4 & 1 \\ 7 & 5 & 8 & 9 & 6 & 2 & 3 & 4 & 1\end{pmatrix},\quad
S_4=\begin{pmatrix}7 & 5 & 8 & 9 & 6 & 2 & 3 & 4 & 1 \\ 7 & 5 & 8 & 9 & 6 & 2 & 1 & 4 & 3\end{pmatrix}.
\end{gather*}
We see from these examples that the general cycle can be broken down into general \Example{73}interchanges in exactly the same way that the simple cycle can be broken down into simple interchanges. Hence, if $\nu+1$ elements take part in the general cycle, we can break it down into $\nu$ general interchanges. (In Example 1 there were 4 elements in the cycle and 3 general interchanges; in Example 2 there were 5 elements in the cycle, giving 4 general interchanges.)

\Art{9}{9}{9. Constructing an arbitrary substitution from general cycles}\textit{Constructing an arbitrary substitution from general cycles.} Suppose, for example, that the given substitution is
\[
S=\begin{pmatrix}9 & 0 & 8 & 4 & 3 & 5 & 2 & 1 & 7 & 6 \\ 1 & 6 & 5 & 0 & 9 & 2 & 8 & 3 & 4 & 7\end{pmatrix}.
\]
We can think of it as arising by first replacing 9 by 1, 1 by 3, and 3 by 9 again, that is, by first subjecting the upper permutation to the general cycle:
\[
S_1=\begin{pmatrix}\mathbf{9} & 0 & 8 & 4 & \mathbf{3} & 5 & 2 & \mathbf{1} & 7 & 6 \\ \mathbf{1} & 0 & 8 & 4 & \mathbf{9} & 5 & 2 & \mathbf{3} & 7 & 6\end{pmatrix}.
\]
In the result of this substitution, that is, in the lower permutation in this expression for $S_1$, the index 6 then took the place of 0, the index 7 the place of 6, the index 4 the place of 7, and finally the index zero the place of 4 again; that is, it underwent the change effected by the general cycle:
\[
S_2=\begin{pmatrix}1 & \mathbf{0} & 8 & \mathbf{4} & 9 & 5 & 2 & 3 & \mathbf{7} & \mathbf{6} \\ 1 & \mathbf{6} & 8 & \mathbf{0} & 9 & 5 & 2 & 3 & \mathbf{4} & \mathbf{7}\end{pmatrix}.
\]
Finally, from the lower permutation of the substitution $S_2$ we get to the desired lower permutation in the expression for $S$ by replacing 8 by 5, 5 by 2, and 2 by 8 again, that is, by applying to it the general cycle:
\[
S_3=\begin{pmatrix}1 & 6 & \mathbf{8} & 0 & 9 & \mathbf{5} & \mathbf{2} & 3 & 4 & 7 \\ 1 & 6 & \mathbf{5} & 0 & 9 & \mathbf{2} & \mathbf{8} & 3 & 4 & 7\end{pmatrix}.
\]
We thus see that the general substitution $S$ can be replaced by the three general cycles $S_1$, $S_2$, $S_3$.

We cannot say in advance how many cycles may take the place of a general substitution; but we can find out quickly if we proceed by the method shown three times in the preceding example, starting, say, from the first digit on the left. Each time we get back to the starting digit in this way, the first cycle is closed, and we can then begin to find
\Folio{11}the second cycle with the next index not already in the first.

There may of course be just one cycle in all, that is, the general substitution is itself a single cycle, as in the example:
\weq{2}{S=\begin{pmatrix}5 & 9 & 8 & 2 & 3 & 4 & 1 & 7 & 6 \\ 9 & 2 & 5 & 1 & 4 & 6 & 3 & 8 & 7\end{pmatrix};}
or $S$ may contain cycles with a single element, as does, for example, the substitution
\weq{3}{S=\begin{pmatrix}5 & 1 & 8 & 2 & 3 & 4 & 7 & 6 \\ 2 & 1 & 5 & 4 & 3 & 6 & 8 & 7\end{pmatrix}.}

It breaks down into the cycle $\begin{pmatrix}5 & 2 & 4 & 6 & 7 & 8 \\ 2 & 4 & 6 & 7 & 8 & 5\end{pmatrix}$ with six elements and the two one-element cycles $(1)$, $(3)$.

Once we have found in the way described the number $\nu$ of cycles that can represent a general substitution, we get the number of general interchanges as follows. Let the number of elements of the first cycle be $\alpha_1$, that of the second $\alpha_2 \ldots$, and so on, with $\alpha_\nu$ the number for the $\nu^{\mathrm{th}}$ cycle. Then, since the cycles together must exhaust all the elements, $\Sigma\alpha_\varrho = \alpha_1 + \alpha_2 + \cdots \alpha_\nu = n$. Now, by no.~\XR{8}, the general cycle of $\alpha_\varrho$ elements consists of $\alpha_\varrho - 1$ interchanges, so the total number of general interchanges that can replace the general substitution is
\[
\Sigma\alpha_\varrho-(1+1+\cdots\,\nu\text{ times})=n-\nu.
\]
Again, this number depends solely on the method used here to find it.

\Art{10}{10}{10. Determining the principal class}\textit{Determining the principal class} (see no. 4) \textit{to which a substitution belongs.} This problem might best be dealt with directly on the product of differences, by carrying out each interchange on it in turn. But perhaps it is easier to solve by considering some features of the substitutions we have just discussed. For we see the following:

$\alpha$) Since the simple interchange refers to a single particular permutation, even though it is given arbitrarily, we can assume for simplicity that this arbitrarily given permutation is the \textit{well-ordered} one. On this assumption, a simple interchange of two neighboring indices $\alpha_\varrho$ and $\alpha_{\varrho+1}$, which of course can now differ only by 1, when applied to the product of differences of the indices, can change the sign of only the single difference $(\alpha_\varrho - \alpha_{\varrho+1})$. For in all the other differences the distance of the
\Folio{12}indices from the index $\alpha_\varrho$ or $\alpha_{\varrho+1}$, as the case may be, is at least two units, so changing the minuend or subtrahend by 1 cannot produce a change of sign.\footnote{Translator's note: The distance can also be one, as between 1 and 2 when 2 and 3 are interchanged. It then grows to two, and the sign is still the same.} Thus the whole product changes sign with this one factor $(\alpha_\varrho - \alpha_{\varrho+1})$, that is: ``The simple interchange belongs to the second principal class.'' So we have settled the classification of the other substitutions as well.

$\beta$) By (6), the simple cycle of $\nu+1$ elements belongs to the first or second principal class depending on whether $\nu$ ($=$ the number of its simple interchanges) is even or odd.

$\gamma$) The general interchange always belongs to the second principal class, since by no.~\XR{7} it consists of $2\nu-1$ simple interchanges, an odd number.

$\delta$) The general cycle behaves like the simple one, since the general interchanges that can replace it belong, just as the simple interchanges do, to the second principal class.

$\varepsilon$) Finally, the arbitrary substitution consists of $n-\nu$ general interchanges, where $n$ is the number of elements and $\nu$ the number of general cycles that replace the substitution. The substitution belongs to the first or second principal class depending on whether this difference is even or odd.

\Art{11}{11}{11. Classification of the different substitutions}We apply these criteria to the examples we have already treated.

$\alpha$) In the permutation $(5\ 3\ 4\ 2\ 1)$ the simple interchange $(2\ 1)$ changes the sign of the product of differences
\[
\begin{aligned}
(1-2)(1-3)(1-4)(1-5) &= P \\
(2-3)(2-4)(2-5) & \\
(3-4)(3-5) & \\
(4-5) &,
\end{aligned}
\]
for in it only the first factor changes sign; the others go over into one another. We get
\[
\begin{aligned}
(2-1)(2-3)(2-4)(2-5) &= -P. \\
(1-3)(1-4)(1-5) & \\
(3-4)(3-5) & \\
(4-5). &
\end{aligned}
\]

$\beta$) The first simple cycle in no.~\XR{6},
\[
\begin{pmatrix}2 & 5 & 3 & 1 \\ 5 & 3 & 1 & 2\end{pmatrix},
\]
was made up of three simple interchanges $(2\ 5)$, $(2\ 3)$, $(2\ 1)$,
\Folio{13}so it belongs to the second class, whereas, for example, the simple cycle\footnote{Translator's note: The first number in the lower line should be 5. In a cycle the lower line is the upper one moved on by one place.}
\[
\begin{pmatrix}2 & 5 & 3 & 1 & 4 \\ 2 & 3 & 1 & 4 & 2\end{pmatrix},
\]
since it consists of the four simple interchanges $(2\ 5)$, $(2\ 3)$, $(2\ 1)$, $(2\ 4)$, is to be counted in the first principal class.

$\gamma$) The general interchange
\[
S=\begin{pmatrix}2 & 4 & 1 & 5 & 3 & 6 \\ 6 & 4 & 1 & 5 & 3 & 2\end{pmatrix}\quad \text{no.~\XR{7}, example 1,}
\]
was replaced by the two simple cycles
\[
S_1=\begin{pmatrix}2 & 4 & 1 & 5 & 3 & 6 \\ 4 & 1 & 5 & 3 & 6 & 2\end{pmatrix}
\quad\text{and}\quad
S_2=\begin{pmatrix}4 & 1 & 5 & 3 & 6 \\ 6 & 4 & 1 & 5 & 3\end{pmatrix}.
\]
The first consists of five simple interchanges and the second of four. With their sum $= 9$, $S$ belongs to the second class of substitutions; the claim is easy to check directly on the product of differences.

$\delta$) The substitution of no.~\XR{7}, Example 2,
\[
S=\begin{pmatrix}5 & 7 & 8 & 2 & 4 & 1 & 3 & 6 \\ 5 & 4 & 8 & 2 & 7 & 1 & 3 & 6\end{pmatrix},
\]
broke down into the cycles
\[
S_1=\begin{pmatrix}7 & 8 & 2 & 4 \\ 8 & 2 & 4 & 7\end{pmatrix},\qquad
S_2=\begin{pmatrix}8 & 2 & 4 \\ 4 & 8 & 2\end{pmatrix},
\]
the first of which consists of the three simple interchanges $(7\ 8)$, $(7\ 2)$, $(7\ 4)$, and the second of the two interchanges $(8\ 2)$, $(8\ 4)$.\footnote{Translator's note: The order must be \ensuremath{(8\ 4)}, \ensuremath{(8\ 2)} to give \ensuremath{S_2}. In the order printed the two interchanges turn 8, 2, 4 into 2, 4, 8.} This gives a sum $= 5$, once again an odd number.

$\varepsilon$) The general cycle
\[
S=\begin{pmatrix}4 & 3 & 5 & 1 & 6 & 2 \\ 1 & 2 & 5 & 3 & 6 & 4\end{pmatrix}
\]
in no.~\XR{8} was broken down into the three general interchanges
\[
S_1=\begin{pmatrix}4 & 3 & 5 & 1 & 6 & 2 \\ 1 & 3 & 5 & 4 & 6 & 2\end{pmatrix},\quad
S_2=\begin{pmatrix}1 & 3 & 5 & 4 & 6 & 2 \\ 1 & 4 & 5 & 3 & 6 & 2\end{pmatrix},\quad
S_3=\begin{pmatrix}1 & 4 & 5 & 3 & 6 & 2 \\ 1 & 2 & 5 & 3 & 6 & 4\end{pmatrix}.
\]

For $S_1$ the difference between the position numbers of the elements to be interchanged is $\nu_1 = 3$, so the corresponding number of simple interchanges is $2\nu_1 - 1 = 5$. For $S_2$, furthermore, we have $\nu_2 = 2$, and the number of simple interchanges is $2\nu_2 - 1 = 3$; finally, for $S_3$ we have $\nu_3 = 4$, and the number of simple interchanges is $2\nu_3 - 1 = 7$. So the sum of all the interchanges is $5 + 3 + 7 = 15$.

Hence $S$ belongs to the second principal class.

If we analyze the second example in the same section in the same way, we find
\[
2\nu_1-1=3,\quad 2\nu_2-1=3,\quad 2\nu_3-1=3,\quad 2\nu_4-1=3.
\]
\Folio{14}The sum of these four odd numbers is even, that is, this substitution belongs to the first principal class.

$\zeta$) Finally, consider the arbitrary substitution\footnote{Translator's note: The seventh number in the lower line should be 8, as in no.~\XR{9}.}
\[
S=\begin{pmatrix}9 & 0 & 8 & 4 & 3 & 5 & 2 & 1 & 7 & 6 \\ 1 & 6 & 5 & 0 & 9 & 2 & 0 & 3 & 4 & 7\end{pmatrix}
\]
in no.~\XR{9}. We broke it down into the three general cycles\footnote{Translator's note: The fifth number in the lower line of $S_2$ is 8 in the print; it should be 9, as in the upper line of $S_3$.}
\begin{gather*}
S_1=\begin{pmatrix}9 & 0 & 8 & 4 & 3 & 5 & 2 & 1 & 7 & 6 \\ 1 & 0 & 8 & 4 & 9 & 5 & 2 & 3 & 7 & 6\end{pmatrix},\\
S_2=\begin{pmatrix}1 & 0 & 8 & 4 & 9 & 5 & 2 & 3 & 7 & 6 \\ 1 & 6 & 8 & 0 & 8 & 5 & 2 & 3 & 4 & 7\end{pmatrix},\\
S_3=\begin{pmatrix}1 & 6 & 8 & 0 & 9 & 5 & 2 & 3 & 4 & 7 \\ 1 & 6 & 5 & 0 & 9 & 2 & 8 & 3 & 4 & 7\end{pmatrix},
\end{gather*}
whose simple cycles are
\begin{gather*}
\begin{pmatrix}9 & 3 & 1 \\ 1 & 9 & 3\end{pmatrix},\\
\begin{pmatrix}0 & 4 & 7 & 6 \\ 6 & 0 & 4 & 7\end{pmatrix},\\
\begin{pmatrix}8 & 5 & 2 \\ 5 & 2 & 8\end{pmatrix}.
\end{gather*}
So the first cycle has two general interchanges, the second three, and the third two again. This gives a total $= 7$, and since every general interchange can be broken down only into an odd number of simple ones, this substitution is of the second class.

$\eta$) The substitution
\[
S=\begin{pmatrix}5 & 6 & 7 & 3 & 4 & 2 \\ 3 & 4 & 6 & 2 & 7 & 5\end{pmatrix},
\]
on the other hand, splits into two general cycles, to which the three\footnote{Translator's note: ``Three'' stands in the print; two cycles are given.} simple cycles
\[
\begin{pmatrix}5 & 3 & 2 \\ 3 & 2 & 5\end{pmatrix}
\quad\text{and}\quad
\begin{pmatrix}6 & 4 & 7 \\ 4 & 7 & 6\end{pmatrix}
\]
correspond, and belongs to the first principal class, because each of the two general cycles involves three elements, so that together they can be replaced by $2 + 2 = 4$, that is, an even number of general interchanges.

\Art{12}{12}{12. Classifying a substitution by counting derangements}\textit{Classifying a substitution by counting derangements.} Another way to determine the class of a substitution $S$ is to count the derangements in the two permutations of $S$. For we have the theorem:
\begin{quote} ``If a substitution belongs to the first class, the difference between the numbers of derangements in the upper and lower permutations is an even number; if it belongs to the second class, the difference is an odd number.'' \end{quote}

\Folio{15}We can easily show that this assertion agrees with our previous criteria. For each simple interchange in the upper permutation increases or decreases the number of derangements by one unit and one unit only. Now if the substitution can be replaced by $p$ simple interchanges, then, as we apply these $p$ operations in succession, the number of derangements is increased or decreased by one unit at every step. The algebraic sum of these changes is therefore even or odd according as $p$ is even or odd; and that proves the assertion.

To characterize the class to which a substitution belongs, we introduce the quantity $\varepsilon_S$, which we will call the \Example{49}\textit{modulus} of the substitution. We define it so that if $S$ belongs to the first class, it has the value $\varepsilon_S = +1$, and otherwise the value $\varepsilon_S = -1$.

We will illustrate the method just mentioned for determining the class with the next-to-last example in no.~\XR{11}.

The given substitution is:
\[
S = \begin{pmatrix} 9 & 0 & 8 & 4 & 3 & 5 & 2 & 1 & 7 & 6 \\ 1 & 6 & 5 & 0 & 9 & 2 & 8 & 3 & 4 & 7 \end{pmatrix}.
\]
We first find the number of derangements in the upper permutation by splitting it as described in (3).

If we make the split
\[
(9\ 0\ 8\ 4\ 3 \mid 5\ 2\ 1\ 7\ 6),
\]
then: (1.) the number of derangements before the vertical bar is $4 + 2 + 1 = 7$; (2.) after it, the number is $2 + 1 + 1 = 4$; (3.) the number that the first group forms with the second is $9 + 0 + 8 + 4 + 3 - \tfrac{5 \cdot 6}{2} = 8$, making a total $= 19$.\footnote{Translator's note: The figures 8, 19 and 12 of this paragraph are those of the print; $24-15$ is 9. Moreover the indices run here from 0 to 9, so that the sum to be subtracted is $0+1+2+3+4=10$ and not 15. The third count is therefore $24-10=14$ and the total $7+4+14=25$.} In the same way we find the number of derangements in the lower permutation $= 12$.\footnote{Translator's note: The lower permutation has 18 derangements: the entries 1, 6, 5, 9 and 8 contribute 1, 5, 4, 5 and 3, the others none. The difference $25-18$ is still 7.} The difference between the two numbers is $7$, in agreement with the number of general interchanges found there. The substitution therefore belongs to the second class and so has the modulus $\varepsilon_S = -1$.

\SecMark{The concept of a determinant}\GSec{2}{The concept of a determinant.}

\Art{13}{13}{13. Using substitutions to construct all the terms of a determinant}\textit{Using substitutions to construct all the terms of a determinant.} Let the $n^2$ elements
\[
a_{11}, a_{12}, \ldots a_{1n}; \ a_{21}, a_{22}, \ldots a_{2n}; \ \ldots a_{i1}, a_{i2} \ldots a_{ik} \ldots a_{in}; \ \ldots a_{n1}, a_{n2} \ldots a_{nn}
\]
be given. We will thus distinguish them from one another by \textit{two} appended suffixes, called \textit{\Example{21}double indices}. To every substitution formed from the
\Folio{16}$n$ single indices $1, 2, 3, \ldots n$, we can assign a product $G$ formed from $n$ elements $a_{ik}$, as the following examples will show.

$\alpha$) Let $n = 6$; the 36 elements are then:
\[
a_{11}, a_{12} \ldots a_{16}; \ a_{21}, a_{22} \ldots a_{26}; \ \ldots a_{i1}, a_{i2} \ldots a_{i6}; \ \ldots a_{61}, a_{62} \ldots a_{66}.
\]
Let the substitution
\[
S = \begin{pmatrix} 5 & 6 & 2 & 1 & 3 & 4 \\ 3 & 6 & 2 & 4 & 1 & 5 \end{pmatrix}
\]
also be given, with modulus
\[
\varepsilon_S = -1,
\]
since the difference in derangements is $9 - 8 = 1$. To the substitution $S$ we assign the product
\[
G = -a_{53} a_{66} a_{22} a_{14} a_{31} a_{45}.
\]
Since the double indices of the chosen elements $a_{ik}$ are just the pairs of numbers standing one under the other in the substitution $S$, it is clear that in this way one and the same product $G$ is assigned to all $N$ expressions for one and the same substitution. Thus it depends solely on the substitution and not on the particular permutation to which it may have been applied.

$\beta$) $n = 5$,
\[
S = \begin{pmatrix} 4 & 1 & 2 & 5 & 3 \\ 1 & 2 & 5 & 3 & 4 \end{pmatrix}, \ \text{therefore} \ \varepsilon_S = +1;
\]
hence $G = +a_{41} a_{12} a_{25} a_{53} a_{34}$.

$\gamma$) $n = 7$,
\[
S = \begin{pmatrix} 0 & 1 & 3 & 6 & 5 & 4 & 2 \\ 1 & 0 & 6 & 4 & 2 & 3 & 5 \end{pmatrix}, \ \text{therefore} \ \varepsilon_S = -1;
\]
hence $G = -a_{01} a_{10} a_{36} a_{64} a_{52} a_{43} a_{25}$.\footnote{Translator's note: Each row of the substitution has seven derangements. The modulus should be plus one, and the product should begin with a plus sign, since the difference between the two counts is even.}

So to the two principal classes of substitutions $S$ there also correspond two principal classes of products $G$, those of the first with a positive sign, those of the second with a negative sign. To solve the problem of forming all the products $G$, we can first find all the substitutions $S$. Among other possibilities, we can choose the well-ordered permutation as the upper one—this gives a first way of setting out the substitutions—or use it as the lower one, which gives a second way.

Once we have found the modulus $\varepsilon_S$ of each substitution, we finally assign to each the product of the elements $a_{ik}$ whose double indices are exactly the pairs of numbers standing one under the other in $S$.

In the following examples we will calculate the products $G$ for $n = 2$, $n = 3$, $n = 4$, setting out the substitutions in the first way.
\[
\FolioM{17}\alpha)\quad n = 2.
\qquad
\left\{
\begin{aligned}
&\text{Substitutions:}\quad \begin{pmatrix}1 & 2\\ 1 & 2\end{pmatrix}, \quad \begin{pmatrix}1 & 2\\ 2 & 1\end{pmatrix}.\\[4pt]
&\text{Modulus } \varepsilon_S\text{:} \qquad\quad {}+1, \qquad -1.\\[4pt]
&\textit{Product } G\textit{:} \qquad {}+a_{11}a_{22}, \qquad -a_{12}a_{21}.
\end{aligned}
\right.
\]

$\beta)$ \quad $n = 3.$
\[
\begin{aligned}
&\textit{Substitutions:}\quad \begin{pmatrix}1&2&3\\1&2&3\end{pmatrix} \begin{pmatrix}1&2&3\\1&3&2\end{pmatrix} \begin{pmatrix}1&2&3\\2&1&3\end{pmatrix} \begin{pmatrix}1&2&3\\2&3&1\end{pmatrix} \begin{pmatrix}1&2&3\\3&1&2\end{pmatrix} \begin{pmatrix}1&2&3\\3&2&1\end{pmatrix}.\\
&\textit{Modulus } \varepsilon_S\textit{:}\qquad {}+1 \qquad -1 \qquad -1 \qquad {}+1 \qquad {}+1 \qquad -1.\\
&\textit{Products } G\textit{:}\quad {}+a_{11}a_{22}a_{33}, \quad -a_{11}a_{23}a_{32}, \quad -a_{12}a_{21}a_{33}, \quad {}+a_{12}a_{23}a_{31},\\
&\hphantom{\textit{Products } G\textit{:}}\quad {}+a_{13}a_{21}a_{32}, \quad -a_{13}a_{22}a_{31}.
\end{aligned}
\]

\Needspace*{31\baselineskip}$\gamma)$ \quad $n = 4.$
\begin{center}
\begin{tabular}{c|c|l||c|c|l}
Subst. & Modulus & Product $G_i$ & Subst. & Modulus & Product $G_i$ \\
\hline
$\begin{pmatrix}1&2&3&4\\1&2&3&4\end{pmatrix}$ & $+1$ & $+a_{11}a_{22}a_{33}a_{44}$ & $\begin{pmatrix}1&2&3&4\\3&1&2&4\end{pmatrix}$ & $+1$ & $+a_{13}a_{21}a_{32}a_{44}$ \\[8pt]
$\begin{pmatrix}1&2&3&4\\1&2&4&3\end{pmatrix}$ & $-1$ & $-a_{11}a_{22}a_{34}a_{43}$ & $\begin{pmatrix}1&2&3&4\\3&1&4&2\end{pmatrix}$ & $-1$ & $-a_{13}a_{21}a_{34}a_{42}$ \\[8pt]
$\begin{pmatrix}1&2&3&4\\1&3&2&4\end{pmatrix}$ & $-1$ & $-a_{11}a_{23}a_{32}a_{44}$ & $\begin{pmatrix}1&2&3&4\\3&2&1&4\end{pmatrix}$ & $-1$ & $-a_{13}a_{22}a_{31}a_{44}$ \\[8pt]
$\begin{pmatrix}1&2&3&4\\1&3&4&2\end{pmatrix}$ & $+1$ & $+a_{11}a_{23}a_{34}a_{42}$ & $\begin{pmatrix}1&2&3&4\\3&2&4&1\end{pmatrix}$ & $+1$ & $+a_{13}a_{22}a_{34}a_{41}$ \\[8pt]
$\begin{pmatrix}1&2&3&4\\1&4&2&3\end{pmatrix}$ & $+1$ & $+a_{11}a_{24}a_{32}a_{43}$ & $\begin{pmatrix}1&2&3&4\\3&4&1&2\end{pmatrix}$ & $+1$ & $+a_{13}a_{24}a_{31}a_{42}$ \\[8pt]
$\begin{pmatrix}1&2&3&4\\1&4&3&2\end{pmatrix}$ & $-1$ & $-a_{11}a_{24}a_{33}a_{42}$ & $\begin{pmatrix}1&2&3&4\\3&4&2&1\end{pmatrix}$ & $-1$ & $-a_{13}a_{24}a_{32}a_{41}$ \\[8pt]
\hline
$\begin{pmatrix}1&2&3&4\\2&1&3&4\end{pmatrix}$ & $-1$ & $-a_{12}a_{21}a_{33}a_{44}$ & $\begin{pmatrix}1&2&3&4\\4&1&2&3\end{pmatrix}$ & $-1$ & $-a_{14}a_{21}a_{32}a_{43}$ \\[8pt]
$\begin{pmatrix}1&2&3&4\\2&1&4&3\end{pmatrix}$ & $+1$ & $+a_{12}a_{21}a_{34}a_{43}$ & $\begin{pmatrix}1&2&3&4\\4&1&3&2\end{pmatrix}$ & $+1$ & $+a_{14}a_{21}a_{33}a_{42}$ \\[8pt]
$\begin{pmatrix}1&2&3&4\\2&3&1&4\end{pmatrix}$ & $+1$ & $+a_{12}a_{23}a_{31}a_{44}$ & $\begin{pmatrix}1&2&3&4\\4&2&1&3\end{pmatrix}$ & $+1$ & $+a_{14}a_{22}a_{31}a_{43}$ \\[8pt]
$\begin{pmatrix}1&2&3&4\\2&3&4&1\end{pmatrix}$ & $-1$ & $-a_{12}a_{23}a_{34}a_{41}$ & $\begin{pmatrix}1&2&3&4\\4&2&3&1\end{pmatrix}$ & $-1$ & $-a_{14}a_{22}a_{33}a_{41}$ \\[8pt]
$\begin{pmatrix}1&2&3&4\\2&4&1&3\end{pmatrix}$ & $-1$ & $-a_{12}a_{24}a_{31}a_{43}$ & $\begin{pmatrix}1&2&3&4\\4&3&1&2\end{pmatrix}$ & $-1$ & $-a_{14}a_{23}a_{31}a_{42}$ \\[8pt]
$\begin{pmatrix}1&2&3&4\\2&4&3&1\end{pmatrix}$ & $+1$ & $+a_{12}a_{24}a_{33}a_{41}$ & $\begin{pmatrix}1&2&3&4\\4&3&2&1\end{pmatrix}$ & $+1$ & $+a_{14}a_{23}a_{32}a_{41}$ \\[8pt]
\end{tabular}
\end{center}

\Art{14}{14}{14. Definition of the determinant}\textit{Definition of the determinant.} The sum of all the products $G$ that can be formed in this way by the substitutions of $n$ indices is called the \Example{16}determinant of the system of $n^2$
\Folio{18}elements $a_{ik}$. A determinant of this kind, which we will denote by $\Delta$, is thus represented by the expression
\weq{1}{\Delta = \sum_{i=1}^{i=N} G_i,}
where the $G_i$ are found by first forming all possible substitutions of the $n$ indices, finding the modulus of each, and then assigning to each substitution the corresponding $G$.

But instead of expressing a determinant by the sum given in (1), we usually choose the following notation:
\weq{2}{\Delta = \begin{vmatrix} a_{11} & a_{12} & a_{13} & \ldots & a_{1n} \\ a_{21} & a_{22} & \hdotsfor{2} & a_{2n} \\ a_{31} & \hdotsfor{4} \\ \hdotsfor{5} \\ \hdotsfor{5} \\ a_{n1} & a_{n2} & \hdotsfor{2} & a_{nn} \end{vmatrix}.}
Thus the determinant of the \Example{35}terms worked out in Example 4\footnote{Translator's note: This is Example \ensuremath{\gamma}) of no.~\XR{13}, with four indices.} of the preceding paragraph is given by
\weq{3}{\Delta = \begin{vmatrix} a_{11} & a_{12} & a_{13} & a_{14} \\ a_{21} & a_{22} & a_{23} & a_{24} \\ a_{31} & a_{32} & a_{33} & a_{34} \\ a_{41} & a_{42} & a_{43} & a_{44} \end{vmatrix} = \Sigma G_i.}
The expression on the right is only a scheme, a form in which to arrange the elements, and as such we call it not a determinant but a \Example{48}\textit{matrix}. Its actual value, then, is represented by the expression
\weq{1}{\Delta = \Sigma G_i.}
Such a scheme need not always have as many horizontal \Example{75}rows of elements as it has vertical ones (\Example{8}columns). Thus we can also form the matrix
\[
\begin{vmatrix} a_{11} & a_{12} & \hdotsfor{2} & a_{1n} \\ a_{21} & a_{22} & \hdotsfor{2} & a_{2n} \\ \hdotsfor{5} \\ a_{m2} & a_{m1} & \hdotsfor{2} & a_{mn} \end{vmatrix},
\]
where $m \lessgtr n$; in it the elements are arranged in $n$ columns but $m$ rows.\footnote{Translator's note: The last row should begin with $a_{m1}$ followed by $a_{m2}$, since the second index gives the column number.} In this case, however, the matrix does not represent a numerical value, whereas if the number of rows agrees with the number of columns, it has such a value, which can be represented by the sum (1). The products $G_i$ are called terms,
\Folio{19}and their factors $a_{ik}$ \Example{24}elements of the determinant. The first index of such an element shows which row it belongs to, the second which vertical line, or column. We say that the determinant is $n$-\Example{53}rowed or of the $n^{\mathrm{th}}$ order when it has $n^2$ elements.

\Art{15}{15}{15. Computing the value of a determinant from its matrix}\textit{Computing the value of a determinant from its matrix.} If a matrix of $n$ rows and $n$ columns is given, the question is how to determine its value, and thus the corresponding determinant; that is, how to find the individual terms $G_i$ of such a sum:
\weq{1}{\Delta = \Sigma G_i.}
Now it is easy to see—compare, for example, the 24 terms in Example $\gamma$), no.~\XR{13}—that because all the first indices of the $n$ elements of a term differ from one another, and because no two of the second indices in a term agree either, each row and each column can be represented in a term by only a single element. Thus we have the rule: Each term contains one and only one element of each row and each column. So we get all the $G_i$ if we form all the products that follow this rule. But we have already seen in no.~\XR{13} how to arrive at these products systematically, and using the method developed in Examples $\alpha$), $\beta$), $\gamma$), we can write down the sum of all the terms of a determinant directly in schematic form. Thus:\footnote{Translator's note: In the sums for orders 2, 3 and 4 that follow, the summand should be just $G_i$, without the sign $\pm$. The products already have their signs by the definition in no.~\XR{13}.}
\GTag{$\alpha$)}{\Delta_2 = \begin{vmatrix} a_{11} & a_{12} \\ a_{21} & a_{22} \end{vmatrix} = \sum_{i=1}^{i=2!} \pm G_i = a_{11}a_{22} - a_{12}a_{21},}
if we derive the terms from substitutions in which the well-ordered permutation is on top; or
\[
= a_{11}a_{22} - a_{21}a_{12},
\]
if the well-ordered permutation is at the bottom of the corresponding substitutions.
\begin{gather*}
\Delta_3 = \begin{vmatrix} a_{11} & a_{12} & a_{13} \\ a_{21} & a_{22} & a_{23} \\ a_{31} & a_{32} & a_{33} \end{vmatrix} \tag*{$\beta$)}\\
\begin{aligned}
&= \sum_{i=1}^{i=3!} \pm G_i = {}+a_{11}a_{22}a_{33} - a_{11}a_{23}a_{32} - a_{12}a_{21}a_{33}\\
&\hphantom{= \sum_{i=1}^{i=3!} \pm G_i =} {}+a_{12}a_{23}a_{31} + a_{13}a_{21}a_{32} - a_{13}a_{22}a_{31},
\end{aligned}
\end{gather*}
or
\[
\begin{aligned}
&= {}+a_{11}a_{22}a_{33} - a_{11}a_{32}a_{23} - a_{21}a_{12}a_{33}\\
&\hphantom{=} {}+a_{21}a_{32}a_{13} + a_{31}a_{12}a_{23} - a_{31}a_{22}a_{13},
\end{aligned}
\]
\Folio{20}where again in the first sum we used substitutions with the ordered permutation on top, and in the second sum those with the well-ordered permutation at the bottom.
\GTag{$\gamma$)}{\Delta_4 = \begin{vmatrix} a_{11} & a_{12} & a_{13} & a_{14} \\ a_{21} & a_{22} & a_{23} & a_{24} \\ a_{31} & a_{32} & a_{33} & a_{34} \\ a_{41} & a_{42} & a_{43} & a_{44} \end{vmatrix} = \sum_{i=1}^{i=4!=24} \pm G_i.}
The terms of this sum, found in the first way, have already been given in Example $\gamma$), no.~\XR{13}.

We will also give them here in the form supplied by the second way. We get:
\[
\begin{aligned}
\Delta_4 = \Sigma \pm G_i &= a_{11}a_{22}a_{33}a_{44} - a_{21}a_{12}a_{33}a_{44} + a_{31}a_{12}a_{23}a_{44} - a_{41}a_{12}a_{23}a_{34}\\
&- a_{11}a_{22}a_{43}a_{34} + a_{21}a_{12}a_{43}a_{34} - a_{31}a_{12}a_{43}a_{24} + a_{41}a_{12}a_{33}a_{24}\\
&- a_{11}a_{32}a_{23}a_{44} + a_{21}a_{32}a_{13}a_{44} - a_{31}a_{22}a_{13}a_{44} + a_{41}a_{22}a_{13}a_{34}\\
&+ a_{11}a_{32}a_{43}a_{24} - a_{21}a_{32}a_{43}a_{14} + a_{31}a_{22}a_{34}a_{14} - a_{41}a_{22}a_{33}a_{14}\\
&+ a_{11}a_{42}a_{23}a_{34} - a_{21}a_{24}a_{31}a_{43} + a_{31}a_{42}a_{13}a_{24} - a_{41}a_{32}a_{13}a_{24}\\
&- a_{11}a_{42}a_{33}a_{24} + a_{21}a_{24}a_{33}a_{41} - a_{31}a_{42}a_{23}a_{14} + a_{41}a_{32}a_{23}a_{14}.
\end{aligned}
\]
\footnote{Translator's note: In the six-line expansion, the third term of line 4 should be $+a_{31}a_{22}a_{43}a_{14}$, the second term of line 5 should be $-a_{21}a_{42}a_{13}a_{34}$, and the second term of line 6 should be $+a_{21}a_{42}a_{33}a_{14}$. The respective upper permutations are 3241, 2413, and 2431, and the ordered lower permutation supplies the second indices 1, 2, 3, and 4.} The terms belonging to the same permutation class are always written one under the other.

With the help of these formulas $\alpha$), $\beta$), $\gamma$) we can now easily find the value of a 2-, 3-, or 4-rowed determinant.

\textit{Examples:}

1.\quad $\Delta = \begin{vmatrix} 3 & 5 \\ 6 & 12 \end{vmatrix} = 3\cdot 12 - 6\cdot 5 = 6.$

2.\quad $\Delta = \begin{vmatrix} 4 & 1 \\ 0 & 2 \end{vmatrix} = 4\cdot 2 - 1\cdot 0 = 8.$

3.\quad $\Delta = \begin{vmatrix} 0 & 3 \\ 6 & 1 \end{vmatrix} = 0 - 18 = -18.$

4.\quad $\begin{aligned}[t]
\Delta = \begin{vmatrix} 2 & 4 & 1 \\ 5 & 1 & -3 \\ 4 & 6 & 7 \end{vmatrix} &= 2\cdot 1\cdot 7 - (-2\cdot 3\cdot 6) - 5\cdot 4\cdot 7\\
&+ 5\cdot 6\cdot 1 + (4\cdot 4\cdot{-3}) - 4\cdot 1\cdot 1 = 14\\
&+ 36 - 140 + 30 - 48 - 4 = -112.
\end{aligned}$

5.\quad $\Delta = \begin{vmatrix} 1 & 0 & -2 \\ 0 & 3 & 5 \\ 2 & 4 & 4 \end{vmatrix} = 1\cdot 3\cdot 4 - 1\cdot 4\cdot 5 + 2\cdot 3\cdot 2 = {}+4.$

6.\quad $\displaystyle \Delta = \begin{vmatrix} 3 & 1 & 1 & 2 \\ 1 & 5 & 0 & 3 \\ 2 & -2 & 1 & 6 \\ 0 & 4 & -5 & 3 \end{vmatrix}$
\[
\FolioM{21}\begin{array}{@{}c@{\;}r@{\quad}c@{\;}r@{\quad}c@{\;}r@{\quad}c@{\;}r@{}}
=&3\cdot 5\cdot 1\cdot 3 &-&1\cdot 1\cdot 1\cdot 3 &+&2\cdot 1\cdot 0\cdot 3 &-&0\cdot 1\cdot 0\cdot 6\\
-&3\cdot 5\cdot{-5}\cdot 6 &+&1\cdot 1\cdot{-5}\cdot 6 &-&2\cdot 1\cdot{-5}\cdot 3 &+&0\cdot 1\cdot 1\cdot 3\\
-&3\cdot{-2}\cdot 0\cdot 3 &+&1\cdot{-2}\cdot 1\cdot 3 &-&2\cdot 5\cdot 1\cdot 3 &+&0\cdot 5\cdot 1\cdot 6\\
+&3\cdot{-2}\cdot{-5}\cdot 3 &-&1\cdot{-2}\cdot{-5}\cdot 2 &+&2\cdot 5\cdot{-5}\cdot 2 &-&0\cdot 5\cdot 1\cdot 2\\
+&3\cdot 4\cdot 0\cdot 6 &-&1\cdot 4\cdot 1\cdot 6 &+&2\cdot 4\cdot 1\cdot 3 &-&0\cdot{-2}\cdot 1\cdot 3\\
-&3\cdot 4\cdot 1\cdot 3 &+&1\cdot 4\cdot 1\cdot 2 &-&2\cdot 4\cdot 0\cdot 2 &+&0\cdot{-2}\cdot 0\cdot 2\\
=&\multicolumn{7}{@{}l@{}}{45 + 450 + 90 - 36 - 3 - 30 - 6 - 20 - 24 + 8}\\
&\multicolumn{7}{@{}l@{}}{{}+ 30 - 30 - 100 + 24 = 647 - 249 = 398.}
\end{array}
\]

7.\quad $\displaystyle \Delta = \begin{vmatrix} 1 & 2 & 3 & 4\\ 0 & 1 & 2 & 3\\ 0 & 5 & 1 & 2\\ 0 & 0 & 2 & 1 \end{vmatrix}
\begin{aligned}[t]&= 1\cdot 1\cdot 1\cdot 1 - 1\cdot 1\cdot 2\cdot 2 - 1\cdot 5\cdot 2\cdot 1\\ &{}+ 1\cdot 5\cdot 2\cdot 3 = 1 - 4 - 10 + 30 = 17.\end{aligned}$

\Art{16}{16}{16. A method for establishing theorems about determinants}\textit{A method for establishing theorems about determinants.} In general, however, finding the value of a determinant in this way is still rather laborious. Numerous theorems about determinants will shorten the way considerably. But to arrive at these theorems about determinants, we will always compare two matrices with the same number of elements:
\[
\Delta = \begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1n}\\
a_{21} & a_{22} & \hdotsfor{2} & a_{2n}\\
a_{31} & \hdotsfor{4}\\
\hdotsfor{5}\\
a_{n1} & a_{n2} & \hdotsfor{2} & a_{nn}
\end{vmatrix}
\quad\text{and}\quad
D = \begin{vmatrix}
b_{11} & b_{12} & b_{13} & \ldots & b_{1n}\\
b_{21} & b_{22} & \hdotsfor{2} & b_{2n}\\
b_{31} & \hdotsfor{4}\\
\hdotsfor{5}\\
b_{n1} & b_{n2} & \hdotsfor{2} & b_{nn}
\end{vmatrix}.
\]
Relations between the individual elements $a_{ik}$ and $b_{ik}$ will then give rise to a relation between the determinants $\Delta$ and $D$ themselves as well.

\Art{17}{17}{17. Transposition}\textit{Transposition.} Let us stipulate that the elements in $D$ and $\Delta$ are linked by the condition $a_{ik}=b_{ki}$, so that, for example, for $n=3$ the 9 relations\footnote{Translator's note: The last equality of the first line should be $a_{23}=b_{32}$, by interchanging the two indices under the stated rule. The equality $a_{32}=b_{23}$ already occurs in its proper place in the second line.}
\[
\begin{aligned}
&a_{11}=b_{11}, \quad a_{12}=b_{21}, \quad a_{13}=b_{31}; \quad a_{21}=b_{12}, \quad a_{22}=b_{22}, \quad a_{32}=b_{23};\\
&a_{31}=b_{13}, \quad a_{32}=b_{23}, \quad a_{33}=b_{33}
\end{aligned}
\]
hold. We can then ask: What is the relation between the values $\Delta$ and $D$?

To see what it is, I first form all the terms $G_i$ of $\Delta$ by starting with the substitutions having the well-ordered permutation on top; so for $n=3$ we have the substitutions:
\[
\begin{pmatrix}1&2&3\\1&2&3\end{pmatrix}, \quad
\begin{pmatrix}1&2&3\\1&3&2\end{pmatrix}, \quad
\begin{pmatrix}1&2&3\\2&1&3\end{pmatrix}, \quad
\begin{pmatrix}1&2&3\\2&3&1\end{pmatrix}, \quad
\begin{pmatrix}1&2&3\\3&1&2\end{pmatrix}, \quad
\begin{pmatrix}1&2&3\\3&2&1\end{pmatrix},
\]
\Folio{22}and hence the terms $G_i$:
\[
\begin{gathered}
{}+a_{11}a_{22}a_{33}, \quad -a_{11}a_{23}a_{32}, \quad -a_{12}a_{21}a_{33}, \quad +a_{12}a_{23}a_{31},\\
{}+a_{13}a_{21}a_{32}, \quad -a_{13}a_{22}a_{31}.
\end{gathered}
\]
Next I set out the terms $\overline{G_i}$ of $\Delta$\footnote{Translator's note: Read \ensuremath{D} for \ensuremath{\Delta}. These terms are formed from the \ensuremath{b_{ik}}, the elements of \ensuremath{D}.} using the substitutions that have the well-ordered permutations at the bottom; that is, the substitutions:
\[
\begin{pmatrix}1&2&3\\1&2&3\end{pmatrix}, \quad
\begin{pmatrix}1&3&2\\1&2&3\end{pmatrix}, \quad
\begin{pmatrix}2&1&3\\1&2&3\end{pmatrix}, \quad
\begin{pmatrix}2&3&1\\1&2&3\end{pmatrix}, \quad
\begin{pmatrix}3&1&2\\1&2&3\end{pmatrix}, \quad
\begin{pmatrix}3&2&1\\1&2&3\end{pmatrix},
\]
and hence the terms $\overline{G_i}$:
\[
\begin{gathered}
{}+b_{11}b_{22}b_{33}, \quad -b_{11}b_{32}b_{23}, \quad -b_{21}b_{12}b_{33}, \quad +b_{21}b_{32}b_{13},\\
{}+b_{31}b_{12}b_{23}, \quad -b_{31}b_{22}b_{13}.
\end{gathered}
\]
But if we substitute the values of the $b_{ki}=a_{ik}$ in this series of terms $\overline{G_i}$, it agrees exactly with the series of terms $G_i$ in the modulus and in the double indices of the elements, and so necessarily
\weq{1}{\sum_1^6 G_i = \sum_1^6 \overline{G_i}.}
This method gives exactly the same agreement between the two series of $G_i$ and $\overline{G_i}$ in the general case as well, in the order of these terms, their moduli, and the double indices of their elements; that is,
\weq{2}{\sum_1^N G_i = \sum_1^N \overline{G_i}.}
But if we now also enter in the matrix of the determinant $D$ the values of $b_{ik}$ furnished by the $n^2$ relations, we get:
\[
D = \begin{vmatrix}
a_{11} & a_{21} & a_{31} & a_{41} & \ldots & a_{n1}\\
a_{12} & a_{22} & a_{32} & \hdotsfor{2} & a_{n2}\\
a_{13} & a_{23} & \hdotsfor{4}\\
\hdotsfor{6}\\
a_{1n} & a_{2n} & \hdotsfor{3} & a_{nn}
\end{vmatrix}.
\]
Comparing this matrix with the matrix of the determinant
\[
\Delta = \begin{vmatrix}
a_{11} & a_{12} & a_{13} & a_{14} & \ldots & a_{1n}\\
a_{21} & a_{22} & a_{23} & \hdotsfor{2} & a_{2n}\\
a_{31} & a_{32} & \hdotsfor{4}\\
\hdotsfor{6}\\
a_{n1} & a_{n2} & \hdotsfor{3} & a_{nn}
\end{vmatrix},
\]
we see that only the
\Folio{23}elements $a_{11}a_{22}\ldots a_{nn}$ lying on the diagonal of this scheme have kept their old places, while all the others have the places in $D$ that we get from their old positions by flipping the matrix of $\Delta$ over its first diagonal $a_{11}a_{22}\ldots a_{nn}$. So columns have become rows and rows have become columns, and such an interchange of the elements of a matrix is called \Example{69}\textit{transposition} of the matrix. Thus, together with equation (1)\footnote{Translator's note: The general theorem uses equation (2); equation (1) is the particular case with six terms.}, we have the theorem:
\begin{quote} \textit{``The value of a determinant does not change if we transpose its matrix.''} \end{quote}

\textit{Examples:}

1.\quad $\displaystyle \Delta = \begin{vmatrix}3 & 5\\6 & 12\end{vmatrix} = \begin{vmatrix}3 & 6\\5 & 12\end{vmatrix} = 3\cdot 12 - 5\cdot 6 = 6.$

2. If we transpose the 4th determinant among the examples for no.~\XR{15}, we find
\[
\Delta = \begin{vmatrix} 2 & 5 & 4\\ 4 & 1 & 6\\ 1 & -3 & 7 \end{vmatrix} = -112.
\]

3.\quad $\displaystyle \Delta = \begin{vmatrix} a & b & c & d\\ 0 & e & f & g\\ p & q & r & s\\ 0 & u & v & w \end{vmatrix}
\begin{aligned}[t]
&= aerw - aevs - aqfw + aqvg\\
&{}+ aufs - aurg + pbfw - pbvg\\
&{}- pecw + pevd + pucg - pufd.
\end{aligned}$

\noindent But in just the same way we get\footnote{Translator's note: In the following matrix the entry in row 3, column 2 should be \ensuremath{f}, not \ensuremath{b}. It comes from row 2, column 3 of the preceding matrix, and the displayed expansion uses \ensuremath{f}.}
\[
\Delta = \begin{vmatrix} a & 0 & p & 0\\ b & e & q & u\\ c & b & r & v\\ d & g & s & w \end{vmatrix}
\begin{aligned}[t]
&= aerw - aesv - afqw + afsu\\
&{}+ agqv - agur + bfpw - bpvg\\
&{}- cepw + cgpu + depv - dfpu.
\end{aligned}
\]

\Art{18}{18}{18. Other convenient notations for a determinant}\textit{Other convenient notations for a determinant.} The elements of the \textit{first diagonal} $a_{11}, a_{22}, a_{33}\ldots a_{nn}$, as we have already mentioned, keep their places under transposition. They form a distinguished term in the sum $\Sigma G_i$, which, from the position of its elements in the matrix, is called the \textit{\Example{17}diagonal term} or also the \textit{principal term}, and from which all the other terms can be derived by permuting all the first indices or all the second indices. So we also write a determinant in the form
\[
\Delta = \Sigma \pm a_{11}a_{22}a_{33}\cdots a_{nn}.
\]
We often use another notation as well, which likewise singles out the diagonal term and is used especially when the elements of a matrix
\Folio{24}are distinguished not by double indices but by single ones, with a different letter taking the place of a second index.

Thus, going by their diagonals, we denote the determinants
\[
\Delta_1 = \begin{vmatrix} a_1 & a_2\\ b_1 & b_2 \end{vmatrix}
\]
by $\Delta = (a_1 b_2)$, and
\[
\Delta_2 = \begin{vmatrix} a_1 & a_2 & a_3\\ b_1 & b_2 & b_3\\ c_1 & c_2 & c_3 \end{vmatrix}
\]
by $\Delta = (a_1 b_2 c_3)$.\footnote{Translator's note: Read \ensuremath{\Delta_1 = (a_1 b_2)} and \ensuremath{\Delta_2 = (a_1 b_2 c_3)}.}

If there can be no misunderstanding, we may even leave out the single indices and write, for example, instead of
\[
\Delta = \begin{vmatrix} a_1 & a_2\\ b_1 & b_2 \end{vmatrix} = a_1 b_2 - b_1 a_2,
\]
simply
\[
\Delta = (ab).
\]

\Art{19}{19}{19. Interchanging two rows}\textit{Interchanging two rows.} Let the two determinants $\Delta$ and $D$ again be given. Let the $n^2$ relations
\begin{gather*}
1)\ \begin{cases} a_{1i} = b_{2i},\\ a_{2i} = b_{1i}, \end{cases}\\
2)\quad a_{ik} = b_{ik}, \ i>2
\end{gather*}
hold between their elements; that is, for $n=3$, for example, we are to have
\begin{gather*}
1)\quad a_{11} = b_{21}, \quad a_{12} = b_{22}, \quad a_{13} = b_{23},\\
2)\quad a_{21} = b_{11}, \quad a_{22} = b_{12}, \quad a_{23} = b_{13},\\
3)\quad a_{31} = b_{31}, \quad a_{32} = b_{32}, \quad a_{33} = b_{33}.
\end{gather*}

Once again we form both the terms $G_i$ and the terms $\overline{G_i}$, taking for the $G_i$ the substitutions whose upper permutation is the well-ordered one, and for the $\overline{G_i}$ the substitutions whose upper permutation comes from the well-ordered one by the simple interchange (1 2). Thus in our example for $n=3$ the series of substitutions for the terms $G_i$ is:
\[
\begin{pmatrix}1&2&3\\1&2&3\end{pmatrix}, \quad
\begin{pmatrix}1&2&3\\1&3&2\end{pmatrix}, \quad
\begin{pmatrix}1&2&3\\2&1&3\end{pmatrix}, \quad
\begin{pmatrix}1&2&3\\2&3&1\end{pmatrix}, \quad
\begin{pmatrix}1&2&3\\3&1&2\end{pmatrix}, \quad
\begin{pmatrix}1&2&3\\3&2&1\end{pmatrix},
\]
and for the terms $\overline{G_i}$:
\[
\begin{pmatrix}2&1&3\\1&2&3\end{pmatrix}, \quad
\begin{pmatrix}2&1&3\\1&3&2\end{pmatrix}, \quad
\begin{pmatrix}2&1&3\\2&1&3\end{pmatrix}, \quad
\begin{pmatrix}2&1&3\\2&3&1\end{pmatrix}, \quad
\begin{pmatrix}2&1&3\\3&1&2\end{pmatrix}, \quad
\begin{pmatrix}2&1&3\\3&2&1\end{pmatrix}.
\]
\Folio{25}If we now find the modulus of each substitution and then form the corresponding terms $G_i$ and $\overline{G}_i$, we see that only the first two factors $a_{ik}$ and $b_{ik}$ of the respective terms differ in their double indices in any pair of terms $G_i$ and $\overline{G}_i$ that have the same permutation of second indices. And because the initial substitutions already have different moduli and all those that follow are formed by the same number of simple interchanges, the signs of each pair of such terms must be opposite. Thus in our example the terms are\footnote{Translator's note: In the first list the fourth, fifth, and sixth terms should be \ensuremath{+a_{12}a_{23}a_{31}}, \ensuremath{+a_{13}a_{21}a_{32}}, and \ensuremath{-a_{13}a_{22}a_{31}}, respectively. In the second list the fifth and sixth terms should be \ensuremath{-b_{23}b_{11}b_{32}} and \ensuremath{+b_{23}b_{12}b_{31}}. The factors are read column by column from the substitutions on p.~24; the signs follow from the parities of their two permutations.}
\[
\begin{aligned}
G_i &= + a_{11} a_{22} a_{33}, - a_{11} a_{23} a_{32}, - a_{12} a_{21} a_{33}, + a_{12} a_{21} a_{31}, \\
&\quad - a_{13} a_{21} a_{32}, + a_{13} a_{22} a_{31}, \\
\overline{G}_i &= - b_{21} b_{12} b_{33}, + b_{21} b_{13} b_{32}, + b_{22} b_{11} b_{33}, - b_{22} b_{13} b_{31}, \\
&\quad + b_{23} b_{11} b_{32}, - b_{33} b_{12} b_{31}.
\end{aligned}
\]
But if we enter the values of the $b_{ik}$ in the series of $\overline{G}_i$ according to the conditions, then the first two factors of each term $\overline{G}_i$ also acquire exactly the same double indices as the corresponding terms $G_i$, and only the opposite signs remain. After this substitution, then, we have the general relation
\[
G_i = - \overline{G}_i,
\]
and hence also
\[
\sum G_i = - \sum \overline{G}_i,
\]
or
\[
\Delta = - D.
\]
Now if we replace the elements $b_{ik}$ in the matrix $D$ as well by their corresponding elements $a_{ik}$, we get a new matrix that differs from the matrix for $\Delta$ only in that the first row and the second have been interchanged. Thus in our example, while
\[
\Delta = \begin{vmatrix} a_{11} & a_{12} & a_{13} \\ a_{21} & a_{22} & a_{23} \\ a_{31} & a_{32} & a_{33} \end{vmatrix},
\]
we have
\[
D = \begin{vmatrix} a_{21} & a_{22} & a_{23} \\ a_{11} & a_{12} & a_{13} \\ a_{31} & a_{32} & a_{33} \end{vmatrix}.
\]
So we see: ``If we interchange the first and second rows in a matrix, the determinant changes its sign.'' But we can show in the same way that interchanging any two rows or, by the first theorem (16)\footnote{Translator's note: The reference is to the transposition theorem in no.~\XR{17}, whose conclusion is on p.~23. Transposition turns an interchange of columns into an interchange of rows.}, any two columns, must have the same effect. Hence the theorem:
\begin{quote} \Folio{26}\textit{``If we interchange any two rows or any two columns in a matrix, the value of the corresponding determinant changes only in sign.''} \end{quote}

Example 1:
\[
\Delta = \begin{vmatrix} p & q & r \\ x & y & z \\ a & b & c \end{vmatrix} = pyc - pbz - xqc + xbr + aqz - ayr,
\]
whereas:\footnote{Translator's note: In the expansion of \ensuremath{D}, read \ensuremath{ayr} for \ensuremath{ayz}. The product containing \ensuremath{a} from the second row and \ensuremath{y} from the third takes \ensuremath{r} from the first row.}
\[
D = \begin{vmatrix} p & q & r \\ a & b & c \\ x & y & z \end{vmatrix} = pbz - pyc - aqz + ayz + xqc - xbr = - \Delta.
\]

Example 2:
\[
\Delta = \begin{vmatrix} A & 0 & 0 & D \\ 0 & F & G & 0 \\ 0 & H & J & C \\ M & 0 & B & L \end{vmatrix} = AFJL - AFBC - AHGL - MFJD + MHGD.
\]
On the other hand:
\[
D = \begin{vmatrix} A & 0 & 0 & D \\ 0 & G & F & 0 \\ 0 & J & H & C \\ M & B & 0 & L \end{vmatrix} = AGHL - AFJL + AFBC + MFJD - MHGD = - \Delta.
\]

\textit{Corollary: ``If the matrix has \Example{59}two identical columns or rows, the value of the corresponding determinant is zero.''} For if we interchange the two identical rows or columns, the determinant must change its sign. But the matrix of $\Delta$ does not change; so we have $\Delta = + D$, but after the interchange we also have $\Delta = - D$; hence $2 \Delta = 0$, or $\Delta = 0$.

\Art{20}{20}{20. Repeated interchanges of two rows or columns}\textit{Repeated interchanges of two rows or columns.} Suppose we have made a series of interchanges in a matrix $\Delta$, sometimes of rows with rows and sometimes of columns with columns, without keeping count of the interchanges. Even so, from the diagonal term of the last matrix $D$ we can tell at once whether or not the sign of the original determinant has changed. We have just shown that after a simple interchange of rows with rows or columns with columns, the two determinants must still agree term by term, that is, no terms can arise after the interchange whose makeup from the elements $a_{ik}$
\Folio{27}differs from what it was before the interchange. All that has changed is the sign of the terms, and perhaps their order in the series of terms. The same thing happens again with each interchange, and so we see that the terms of the last determinant we get cannot be made up any differently from those of the first. With a suitable arrangement the two determinants must agree term by term—apart from the sign. And so if any two corresponding terms have opposite signs, \textit{all} corresponding terms do. In particular, the diagonal term $\overline{G}_1$ of the matrix $D$ will correspond to a term $G_i$ of the matrix $\Delta$. But while $\overline{G}_1$, as the diagonal term in $D$, has the sign $+$, $G_i$ in $\Delta$ will in general have the modulus $\varepsilon_S$, which we still have to determine. If this modulus is $\varepsilon_S = + 1$, then $D = + \Delta$; on the other hand, $D = - \Delta$ if $\varepsilon_S = - 1$.

But to find the substitution belonging to the term $G_i$ in $\Delta$ that corresponds to the principal term $\overline{G}_1$ in $D$, and with it the corresponding modulus, we need only replace the elements $b$ in $\overline{G}_1$ with the $a_{ik}$ that correspond to them according to their original positions. From the double indices of the term that results we get the substitution, and from that the modulus.

Example. Let
\[
\Delta = \begin{vmatrix} \alpha & \beta & \gamma & \delta \\ \varepsilon & \mu & \nu & \vartheta \\ \lambda & \varrho & \varkappa & \iota \\ \varphi & \psi & \chi & \tau \end{vmatrix}
\]
be given. Suppose that by a series of interchanges we have arrived at
\[
D = \begin{vmatrix} \vartheta & \varepsilon & \nu & \mu \\ \delta & \alpha & \gamma & \beta \\ \tau & \varphi & \chi & \psi \\ \iota & \lambda & \varkappa & \varrho \end{vmatrix}.
\]
The diagonal term in $D$ is:
\[
\overline{G}_1 = + \vartheta \alpha \chi \varrho.
\]
In the original determinant it is represented by:
\[
G_i = \varepsilon_S \cdot a_{24} a_{11} a_{43} a_{32}.
\]
The corresponding substitution is:
\[
S = \begin{pmatrix} 2 & 1 & 4 & 3 \\ 4 & 1 & 3 & 2 \end{pmatrix}.
\]
\Folio{28}It splits into the three-element cycle belonging to the simple cycle $\begin{pmatrix} 2 & 4 & 3 \\ 4 & 3 & 2 \end{pmatrix}$ and the one-element cycle $(1)$. The number of general interchanges is therefore $n - \nu = 4 - 2 = 2$, that is, $\varepsilon_S = + 1$, and so $D = \Delta$.

\Art{21}{21}{21. Application: An arbitrary element aik is to be moved to the place of a11 by interchanges}\textit{Application: An arbitrary element $a_{ik}$ is to be moved to the place of $a_{11}$ by interchanges.} We are faced with the problem of making a series of interchanges especially when we wish to bring certain elements to particular places in the matrix, say to the places marked out by the diagonal, without—as far as possible—disturbing the relative positions and arrangement of the other elements. For this purpose we use \Example{13}cyclic interchange.

If, to begin with, we have only one element $a_{ik}$ to move to the first place on the diagonal, previously occupied by $a_{11}$, then we interchange the $i^{\mathrm{th}}$ row cyclically with the first row, and likewise the $k^{\mathrm{th}}$ column with the first column. The element $a_{ik}$ has indeed become the first element on the diagonal, while all the rows and columns—except the first of each—and in particular the elements of the diagonal apart from $a_{ik}$ are still well ordered. The substitution corresponding to the diagonal term is therefore\footnote{Translator's note: After the leading \ensuremath{i} in the upper row, the increasing list must omit \ensuremath{i}; after the leading \ensuremath{k} in the lower row, it must omit \ensuremath{k}. The operation moves each index to the front of its row without duplicating it.}
\[
S = \begin{pmatrix} i & 1 & 2 & 3 & \ldots & h \\ k & 1 & 2 & 3 & \ldots & h \end{pmatrix},
\]
whose first permutation has $i - 1$ derangements and whose second has $k - 1$. Their difference is $i - k$, so the modulus is $\varepsilon_S = (-1)^{i-k}$, or better, since $i - k$ is even or odd together with $i + k = \nu$,
\[
\varepsilon_S = (-1)^{i+k} = (-1)^{\nu},
\]
so that
\[
\nu = i + k.
\]
Hence:
\begin{gather*}
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1h} \\
a_{21} & a_{22} & a_{23} & \ldots & a_{2h} \\
a_{31} & a_{32} & & & \\
\vdots & & & & \\
a_{h1} & a_{h2} & & \ldots & a_{hh}
\end{vmatrix}
= (-1)^{\nu}
\begin{vmatrix}
a_{ik} & a_{i1} & a_{i2} & a_{i3} & \ldots & a_{i,k-1} & a_{i,k+1} & \ldots & a_{ih} \\
a_{1k} & a_{11} & a_{12} & a_{13} & \ldots & a_{1,k-1} & a_{1,k+1} & \ldots & a_{1h} \\
a_{2k} & a_{21} & a_{22} & a_{23} & \ldots & a_{2,k-1} & a_{2,k+1} & \ldots & a_{2h} \\
\vdots & \vdots & \vdots & \vdots & & \vdots & \vdots & & \vdots \\
a_{i-1,k} & a_{i-1,1} & \vdots & \vdots & & \vdots & \vdots & & \vdots \\
a_{i+1,k} & a_{i+1,1} & \vdots & \vdots & & \vdots & \vdots & & \vdots \\
\vdots & \vdots & \vdots & \vdots & & \vdots & \vdots & & \vdots \\
a_{hk} & a_{h1} & a_{h2} & \vdots & & a_{h,k-1} & a_{h,k+1} & & a_{hh}
\end{vmatrix}\\
= (-1)^{i+k} (a_{11} a_{22} \ldots a_{i-1,i-1} a_{i+1,i} a_{i+2,i+1} \ldots a_{k,k-1} a_{k+1,k+1} \ldots a_{hh}),
\end{gather*}
if $i < k$,\footnote{Translator's note: Insert \ensuremath{a_{ik}} at the start of the parenthesis, before \ensuremath{a_{11}}. The notation of no.~\XR{18} lists the whole diagonal, whose first entry in the rearranged matrix is \ensuremath{a_{ik}}.} or
\[
= (-1)^{i+k} (a_{11} a_{22} \ldots a_{i-1,i-1} a_{i,i+1} a_{i+1,i+2} \ldots a_{k-1,k} a_{k+1,k+1} \ldots a_{hh}),
\]
if $k < i$.\footnote{Translator's note: The parenthesis should begin with \ensuremath{a_{ik}}, followed in order by \ensuremath{a_{jj}} for \ensuremath{1\le j<k}, \ensuremath{a_{j,j+1}} for \ensuremath{k\le j<i}, and \ensuremath{a_{jj}} for \ensuremath{i<j\le h}. After the first entry, the diagonal pairs the remaining row indices, with \ensuremath{i} omitted, with the remaining column indices, with \ensuremath{k} omitted, in increasing order.}

\NextFolio{29}\Art{22}{22}{22. If we now want to bring two elements aik and ars onto the diagonal,}\textit{If we now want to bring two elements $a_{ik}$ and $a_{rs}$ onto the diagonal,} placing $a_{ik}$ in the place of $a_{11}$ and $a_{rs}$ in the place of $a_{22}$, it is necessary that $i \gtrless r$ and $k \gtrless s$, that is, that the two elements belong neither to the same row nor to the same column. If this is the case, we must first interchange cyclically the $i^{\mathrm{th}}$ row with the first row and the $k^{\mathrm{th}}$ column with the first column, then the $r^{\mathrm{th}}$ row with the $2^{\mathrm{nd}}$ row and the $s^{\mathrm{th}}$ column with the $2^{\mathrm{nd}}$ column. The elements of the rest of the matrix keep their relative positions as nearly unchanged as possible; in particular, in the diagonal term, where $a_{ik}$ now holds the first place and $a_{rs}$ the second, the remaining elements from $a_{11}$ to $a_{hh}$ are well ordered. The substitution corresponding to it is therefore\footnote{Translator's note: As in no.~\XR{21}, the increasing list must omit in the upper row the leading \ensuremath{i} and \ensuremath{r}, and in the lower row the leading \ensuremath{k} and \ensuremath{s}.}
\[
S = \begin{pmatrix}
i & r & 1 & 2 & \ldots & h \\
k & s & 1 & 2 & \ldots & h
\end{pmatrix}.
\]

The derangements of the first permutation are made up (by no.~\XR{3}) \begin{enumerate} \item[1)] of those due to the permutation $(ir)$, \item[2)] of those that $i$ and $r$ form with $1\,2\,\dots\,h$, namely $i - 1 + r - 2$. \end{enumerate} In exactly the same way the derangements of the lower permutation consist \begin{enumerate} \item[1)] of those due to the permutation $(ks)$, \item[2)] of those that $k$ and $s$ form with $1\,2\,\dots\,h$, namely $k - 1 + s - 2$. \end{enumerate} Their difference, then, if we use $(ir)$ and $(ks)$ to denote the corresponding number of derangements, 0 or 1, is:
\[
(ir) - (ks) + i + r - k - s.
\]
The modulus of the substitution is therefore represented by a power of $(-1)$ with this number as its exponent. But since this number is even or odd together with
\[
(ir) + (ks) + i + r + k + s = \nu,
\]
we can give the modulus in the form $(-1)^{\nu}$, where by $\nu$ we will always mean this sum. Thus:
\begin{gather*}
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1h} \\
a_{21} & a_{22} & a_{23} & \ldots & a_{2h} \\
a_{31} & a_{32} & a_{33} & \ldots & a_{3h} \\
\vdots & & & & \vdots \\
a_{h1} & a_{h2} & a_{h3} & \ldots & a_{hh}
\end{vmatrix}
=\\
\FolioM{30}= (-1)^{\nu}
\left|
\begin{array}{@{}*{12}{c}@{}}
a_{ik} & a_{is} & a_{i1} & a_{i2} & \ldots & a_{i,k-1} & a_{i,k+1} & \ldots & a_{i,s-1} & a_{i,s+1} & \ldots & a_{ih} \\
a_{rk} & a_{rs} & a_{r1} & a_{r2} & \ldots & a_{r,k-1} & a_{r,k+1} & \ldots & a_{r,s-1} & a_{r,s+1} & \ldots & a_{rh} \\
a_{1k} & a_{1s} & a_{11} & a_{12} & \ldots & a_{1,k-1} & a_{1,k+1} & \ldots & a_{1,s-1} & a_{1,s+1} & \ldots & a_{1h} \\
a_{2k} & a_{2s} & a_{21} & a_{22} & \ldots & a_{2,k-1} & \hdotsfor{5} & a_{2h} \\
\hdotsfor{12} \\
a_{i-1,k} & a_{i-1,s} & a_{i-1,1} & a_{i-1,2} & \hdotsfor{8} \\
a_{i+1,k} & a_{i+1,s} & a_{i+1,1} & \hdotsfor{9} \\
\vdots & \vdots & & & & & & & & & & \\
a_{r-1,k} & a_{r-1,s} & \hdotsfor{10} \\
a_{r+1,k} & a_{r+1,s} & \hdotsfor{10} \\
\vdots & \vdots & \vdots & \vdots & & & & & & & & \\
a_{hk} & a_{hs} & a_{h1} & a_{h2} & \ldots & a_{h,k-1} & a_{h,k+1} & \ldots & a_{h,s-1} & a_{h,s+1} & \ldots & a_{hh}
\end{array}
\right|, \tag{$A$}
\end{gather*}
where $\nu = (ir) + (ks) + i + r + k + s.$

\Art{23}{23}{23. We now see how the numerical value of ν follows in the same way when we bring three elements aik, ars, alm to the places of a11, a22, a33, in that order, by cyclic interchange}\textit{We now see how the numerical value of $\nu$ follows in the same way when we bring three elements $a_{ik}$, $a_{rs}$, $a_{lm}$ to the places of $a_{11}$, $a_{22}$, $a_{33}$, in that order, by cyclic interchange.} Let us again denote the number of derangements due to the three first indices by $(irl)$ and the number due to the second indices by $(ksm)$, a number that can obviously take only the values $0, 1, 2, 3$. Then the modulus of the substitution belonging to the new diagonal term is represented by a power $(-1)^{\nu}$, where
\[
\nu = (irl) + (ksm) + (i + r + l + k + s + m).
\]
From this we can draw the following theorem: ``If we bring $p$ elements, no two of which may belong to the same column or row, in order by cyclic interchange to the first, second, and so on up to the $p^{\mathrm{th}}$ position on the diagonal of a matrix, then the exponent $\nu$ of the substitution modulus $\varepsilon_S = (-1)^{\nu}$ belonging to the diagonal term is made up of: \begin{enumerate} \item[1)] the number of derangements formed by the first indices of the first $p$ factors $a_{\varrho\sigma}$, \item[2)] the number formed by their second indices, \item[3)] the sum of all their indices.'' \end{enumerate}

\textit{Example.} Let the determinant
\[
\Delta = \begin{vmatrix}
\varepsilon & \iota & \varphi & \omega & \sigma \\
\iota & \varphi & \omega & \sigma & \omega \\
\varphi & \omega & \sigma & \omega & \varphi \\
\omega & \sigma & \omega & \varphi & \iota \\
\sigma & \omega & \varphi & \iota & \varepsilon
\end{vmatrix}
\]
be given.
\Folio{31}We set ourselves the problem of bringing the five elements $\sigma$ of the second diagonal into the \Example{38}principal diagonal by cyclic interchange, so that each element $\sigma$ stays in its row; in succession we get
\begin{gather*}
\Delta = (-1)^{\nu_1}
\begin{vmatrix}
\sigma & \varepsilon & \iota & \varphi & \omega \\
\omega & \iota & \varphi & \omega & \sigma \\
\varphi & \varphi & \omega & \sigma & \omega \\
\iota & \omega & \sigma & \omega & \varphi \\
\varepsilon & \sigma & \omega & \varphi & \iota
\end{vmatrix}
=
(-1)^{\nu_2}
\begin{vmatrix}
\sigma & \omega & \varepsilon & \iota & \varphi \\
\omega & \sigma & \iota & \varphi & \omega \\
\varphi & \omega & \varphi & \omega & \sigma \\
\iota & \varphi & \omega & \sigma & \omega \\
\varepsilon & \iota & \sigma & \omega & \varphi
\end{vmatrix}\\
= (-1)^{\nu_3}
\begin{vmatrix}
\sigma & \omega & \varphi & \varepsilon & \iota \\
\omega & \sigma & \omega & \iota & \varphi \\
\varphi & \omega & \sigma & \varphi & \omega \\
\iota & \varphi & \omega & \omega & \sigma \\
\varepsilon & \iota & \varphi & \sigma & \omega
\end{vmatrix}
=
(-1)^{\nu_4}
\begin{vmatrix}
\sigma & \omega & \varphi & \iota & \varepsilon \\
\omega & \sigma & \omega & \varphi & \iota \\
\varphi & \omega & \sigma & \omega & \varphi \\
\iota & \varphi & \omega & \sigma & \omega \\
\varepsilon & \iota & \varphi & \omega & \sigma
\end{vmatrix}.
\end{gather*}
Since the elements $\sigma$ originally occupied the places
\[
a_{51}, a_{42}, a_{33}, a_{24}, a_{15},
\]
we accordingly have
\begin{gather*}
\nu_4 = (5\,4\,3\,2\,1) + (1\,2\,3\,4\,5) + 2\sum_1^5 i\\
= 10 + 0 + 2\cdot\frac{5(5+1)}{2} = 40,
\end{gather*}
and hence
\[
(-1)^{\nu_4} = +1.
\]

\SecMark{First-order subdeterminants}\GSec{3}{First-order subdeterminants.}

\Art{24}{24}{24. Definition of a subdeterminant}\textit{Definition of a subdeterminant.} From the $N$ terms of the determinant $\Delta$ we can pick out, in particular, those that have the factor $a_{ik}$. Let them be $G_{i_1}, G_{i_2}, \dots G_{i_\varrho}$, where $i_1, i_2, \dots i_\varrho$ are certain numbers in the sequence $1, 2, 3 \dots$ up to $N = n!$. If we denote the product of the other elements in $G_{i_\varrho}$ by $H_{i_\varrho}$, then
\begin{gather*}
G_{i_1} = a_{ik} \cdot H_{i_1},\\
G_{i_2} = a_{ik} \cdot H_{i_2},\\
\dots\dots\dots\\
G_{i_\varrho} = a_{ik} \cdot H_{i_\varrho}.
\end{gather*}
Taking the sum of all these terms gives
\[
G_{i_1} + G_{i_2} + \dots G_{i_\varrho} = a_{ik} H_{i_1} + a_{ik} H_{i_2} +
\dots a_{ik} H_{i_\varrho},
\]
or
\[
\sum G_{i_\varrho} = a_{ik} \sum H_{i_\varrho}.
\]
\Folio{32}If we denote $\sum H_{i_\varrho}$ by $A_{ik}$\GNote{We have $\dfrac{\partial \Delta}{\partial a_{ik}} = A_{ik}$.}, we get
\[
\sum G_{i_\varrho} = a_{ik} \cdot A_{ik}.
\]
The quantity $A_{ik}$ is called the \textit{s\Example{71}ubdeterminant (minor)} of the element $a_{ik}$.

\Art{25}{25}{25. Computing A11}\textit{Computing $A_{11}$.} We will first work out how to compute the subdeterminant $A_{ik}$ in the special case $i = k = 1$, that is, we will find $A_{11}$. To each term that has the factor $a_{11}$ there must be assigned a substitution in which the two indices 1 always stand one above the other, that is, they form a single pair. The remaining indices, none of which is now 1, give, through their permutations, just those substitutions whose first pair is $\binom{1}{1}$: we pair each permutation in turn with the well-ordered $(2\,3\,\dots\,h)$ to form a substitution. Now the permutations of the $n-1$ elements $(2\,3\,\dots\,h)$ correspond to the $(n-1)!$ substitutions that give rise to the terms $H_{i_\varrho}$. The sum of all these $H_{i_\varrho}$ is thus itself a determinant:
\[
\Delta' = \sum_{i_\varrho = 1}^{i_\varrho = (n-1)!} H_{i_\varrho},
\]
and its matrix is
\[
\Delta' =
\begin{vmatrix}
a_{22} & a_{23} & a_{24} & \ldots & a_{2h} \\
a_{32} & a_{33} & a_{34} & \ldots & a_{3h} \\
a_{42} & a_{43} & a_{44} & \ldots & a_{4h} \\
\vdots & \vdots & \hdotsfor{3}\\
a_{h2} & a_{h3} & a_{h4} & \ldots & a_{hh}
\end{vmatrix}.
\]
Now if we compare this matrix $\Delta'$ with the matrix of the given determinant $\Delta$, we see that $\Delta'$ comes from $\Delta$ by deleting the first row and the first column. In other words: \textit{The subdeterminant $A_{11}$ of the element $a_{11}$ is formed by deleting the row and column that intersect at $a_{11}$.}

\Art{26}{26}{26. Computing Aik}\textit{Computing $A_{ik}$.} We can now easily reduce the general problem of finding $A_{ik}$ to this one. To do so, I use two cycles to move the element $a_{ik}$ into the place of $a_{11}$. The resulting matrix has a determinant of value
\[
D = (-1)^{\nu}\Delta, \quad \text{where } \nu = i + k,
\]
\Folio{33}and we saw in no.~\XR{21} that after such a series of interchanges the terms of $D$, taken in the proper order, have the same values as those of $\Delta$, except that they are also multiplied by $(-1)^\nu$. In particular, the terms with the factor $a_{ik}$ in $\Delta$ correspond to the terms with the factor $b_{11}$ in $D$; their sum
\[
G_{i_1}+G_{i_2}+\cdots G_{i_\varrho}=a_{ik}\sum H_{i_\varrho}=a_{ik}\cdot A_{ik}
\]
is equal, apart from a factor $(-1)^\nu$, to the corresponding sum
\[
\overline{G}_{i_1}+\overline{G}_{i_2}+\cdots \overline{G}_{i_\varrho}=b_{11}\sum \overline{H}_{i_\varrho}=b_{11}\cdot B_{11},
\]
if the $B_{ik}$ denote the subdeterminants of the $b_{ik}$. But the matrix of $B_{11}$ comes from the matrix of $D$ when we delete the first row and the first column, and we get the very same matrix from $\Delta$ by deleting the row and column that intersect at $a_{ik}$. Hence the theorem: ``If we leave out the $i^{\mathrm{th}}$ row and the $k^{\mathrm{th}}$ column of the matrix of $\Delta$, we get a new matrix $\Delta'$. Multiply the value of the corresponding determinant by $(-1)^\nu$, where $\nu=i+k$, and we have the subdeterminant $A_{ik}$ belonging to the element $a_{ik}$.''

\Art{27}{27}{27. Examples}Example: 1) Let the given determinant be
\[
\begin{vmatrix} p & q & r \\ u & v & w \\ x & y & z \end{vmatrix};
\]
then the subdeterminant
\begin{gather*}
\text{of } q=(-1)^{1+2}\begin{vmatrix} u & w \\ x & z \end{vmatrix}=-(uz-wx),\\
\text{of } v=(-1)^{2+2}\begin{vmatrix} p & r \\ x & z \end{vmatrix}=+(pz-rx),\\
\text{of } y=(-1)^{3+2}\begin{vmatrix} p & r \\ u & w \end{vmatrix}=-(pw-ur).
\end{gather*}
Indeed, if we compute the determinant by the scheme given in no.~\XR{13} or \XR{15}, we see that $uz$, $wx$ are the only products that occur multiplied by $q$, and likewise $pz$ and $rx$ are the only ones multiplied by $v$, and so on.

2) In the determinant
\[
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & a_{14} \\
a_{21} & a_{22} & a_{23} & a_{24} \\
a_{31} & a_{32} & a_{33} & a_{34} \\
a_{41} & a_{42} & a_{43} & a_{44}
\end{vmatrix}
\]
\Folio{34}the subdeterminant belonging to $a_{32}$ is represented by the matrix
\begin{gather*}
(-1)^{3+2}\begin{vmatrix} a_{11} & a_{13} & a_{14} \\ a_{21} & a_{23} & a_{24} \\ a_{41} & a_{43} & a_{44} \end{vmatrix}\\
=(-1)^5\{a_{11}a_{23}a_{44}-a_{11}a_{43}a_{24}-a_{21}a_{13}a_{44}+a_{21}a_{43}a_{14}+a_{41}a_{13}a_{24}-a_{41}a_{23}a_{14}\}.
\end{gather*}
Indeed, if we form the substitutions belonging to these terms,
\[
\begin{pmatrix} 1 & 2 & 4 \\ 1 & 3 & 4 \end{pmatrix}
\begin{pmatrix} 1 & 4 & 2 \\ 1 & 3 & 4 \end{pmatrix}
\begin{pmatrix} 2 & 1 & 4 \\ 1 & 3 & 4 \end{pmatrix}
\begin{pmatrix} 2 & 4 & 1 \\ 1 & 3 & 4 \end{pmatrix}
\begin{pmatrix} 4 & 1 & 2 \\ 1 & 3 & 4 \end{pmatrix}
\begin{pmatrix} 4 & 2 & 1 \\ 1 & 3 & 4 \end{pmatrix},
\]
we see that \textit{all} permutations of the three indices $1\,2\,4$ are paired with the well-ordered $(1\,3\,4)$, just as we required above.

\Art{28}{28}{28. Computing the value of a determinant by the subdeterminants belonging to the elements of the first row}\textit{Computing the value of a determinant by the subdeterminants belonging to the elements of the first row.} By what we found in no.~\XR{15}, each term of the determinant always has one and only one element of the first row among its factors. If we therefore sort all $N$ terms into classes, picking out first all the terms with the factor $a_{11}$, then all those with the factor $a_{12}$, and so on, and finally those with the factor $a_{1n}$, we have accounted for every term. Now, by no.~\XR{24}, all the terms with the factor $a_{11}$ together make up the subdeterminant $A_{11}$, all those with the factor $a_{12}$ make up the subdeterminant $A_{12}$, and so on, and finally all those with the factor $a_{1n}$ make up the subdeterminant $A_{1n}$;\footnote{Translator's note: More exactly, these terms add up to \ensuremath{a_{11}A_{11},\ a_{12}A_{12},\ \ldots\ a_{1n}A_{1n}}, as formula (1) shows.} hence the value of the determinant $\Delta$ is given by the sum\footnote{Translator's note: The second coefficient is printed with a Greek letter, $\alpha_{12}$; it should be $a_{12}$.}
\weq{1}{\Delta = a_{11}A_{11}+\alpha_{12}A_{12}+a_{13}A_{13}+\cdots+a_{1n}A_{1n}.}
The subdeterminants $A_{1i}$ that appear here are taken from the matrix with $n$ columns and $(n-1)$ rows:
\weq{$A$}{
\begin{vmatrix}
a_{21} & a_{22} & a_{23} & \ldots & a_{2,n} \\
a_{31} & a_{32} & a_{33} & \ldots & a_{3,n} \\
a_{41} & & & & \\
\vdots & & & & \\
a_{n1} & a_{n2} & a_{n3} & \ldots & a_{nn}
\end{vmatrix}.
}
We get the matrix of the subdeterminant $A_{11}$ from this matrix by leaving out the first column. Similarly, $A_{12}$ is represented by the matrix left after deleting the second column, multiplied by $(-1)^\nu$, where $\nu=1+2=3$, and so on. Finally, the subdeterminant $A_{1n}$ is represented by the matrix that does not contain the last column, multiplied by $(-1)^\nu$, where $\nu=1+n$. We
\Folio{35}see here, by giving the number $n$ all values from 1 to $n$,\footnote{Translator's note: The number that takes these values is the number \ensuremath{i} of the column in \ensuremath{\nu=1+i}; \ensuremath{n} itself is fixed.} that the factor $(-1)^\nu$ is alternately positive and negative, that is, the terms of the sum (1) have the signs plus and minus in alternation.

\Art{29}{29}{29. Expansion of a determinant by the subdeterminants of the elements of any row or column}\textit{\Example{26}Expansion of a determinant by the subdeterminants of the elements of any row or column.} Just as we have expanded the value of the determinant $\Delta$ here by the subdeterminants of the first row, we can also compute it by the subdeterminants of any row or column, since by the preceding theorems we can always make that row or column the first.

So, quite generally, we have the two formulas for the value of the determinant $\Delta$:
\weq{$B$}{
\left\{
\begin{array}{l}
\Delta = a_{i1}A_{i1}+a_{i2}A_{i2}+a_{i3}A_{i3}\cdots a_{in}A_{in}, \\
\Delta = a_{1i}A_{1i}+a_{2i}A_{2i}+a_{3i}A_{3i}\cdots a_{ni}A_{ni}.
\end{array}
\right.
}

\Art{30}{30}{30. Examples}\textit{Examples.} 1) Let us use this method to compute once more the four-rowed determinant in Example 6 of no.~\XR{15}, using the subdeterminants belonging to the elements of the first row. We get:
\begin{gather*}
\Delta=\begin{vmatrix} 3 & 1 & 1 & 2 \\ 1 & 5 & 0 & 3 \\ 2 & -2 & 1 & 6 \\ 0 & 4 & -5 & 3 \end{vmatrix}
=3\begin{vmatrix} 5 & 0 & 3 \\ -2 & 1 & 6 \\ 4 & -5 & 3 \end{vmatrix}
-1\begin{vmatrix} 1 & 0 & 3 \\ 2 & 1 & 6 \\ 0 & -5 & 3 \end{vmatrix}
+1\begin{vmatrix} 1 & 5 & 3 \\ 2 & -2 & 6 \\ 0 & 4 & 3 \end{vmatrix}
-2\begin{vmatrix} 1 & 5 & 0 \\ 2 & -2 & 1 \\ 0 & 4 & -5 \end{vmatrix}\\
=3\{15+150+30-12\}-\{3+30-30\}+\{-6-24-30+24\}\\
-2\{10-4+50\}=549-3-36-112=398,
\end{gather*}
which agrees with the earlier result.

2) If, conversely, we collect the individual terms of the four-rowed determinant worked out in no.~\XR{17}, Example 3, grouping them by the elements of the first column, we get:
\[
a[erw-evs-qfw+qvg+ufs-ury]
+p[bfw-bvg-ecw+evd+ucg-ufd].
\]
The two factors in brackets in this sum are plainly just the expansions of the two three-rowed determinants (cf. the scheme in no.~\XR{15}, $\beta$)\footnote{Translator's note: In the first bracket above, $ury$ should read $urg$; in the second determinant below, the last element of the second row should be $g$, not $y$. This row is retained in both subdeterminants, and its last element gives the terms \ensuremath{-bvg} and \ensuremath{+ucg} in the coefficient of \ensuremath{p} above.}
\[
A_{11}=\begin{vmatrix} e & f & g \\ q & r & s \\ u & v & w \end{vmatrix}
\quad \text{and} \quad
A_{31}=\begin{vmatrix} b & c & d \\ e & f & y \\ u & v & w \end{vmatrix}.
\]

\Folio{36}\textit{Example} 3. If all but one of the elements in a row or column are zero, the best way to compute the determinant is to expand first by that row or column, since the sum $(B)$ then reduces to a single term.

Let
\[
\Delta=\begin{vmatrix} 3 & 2 & 5 & 1 \\ 0 & 0 & 4 & 0 \\ 4 & 6 & 2 & 3 \\ 1 & 2 & 1 & 0 \end{vmatrix}.
\]
We expand by the second row, so we have:
\[
\Delta=(-1)^\nu 4\begin{vmatrix} 3 & 2 & 1 \\ 4 & 6 & 3 \\ 1 & 2 & 0 \end{vmatrix}, \quad \nu=2+3=5.
\]

\textit{Example} 4. If all the elements on one side of the diagonal of a matrix are zero, the value of the determinant reduces to the diagonal term, for we have:
\[
\Delta=\begin{vmatrix}
a & b & c & d & e \\
0 & f & g & h & i \\
0 & 0 & k & l & m \\
0 & 0 & 0 & n & 0 \\
0 & 0 & 0 & 0 & p
\end{vmatrix}
=a\begin{vmatrix} f & g & h & i \\ 0 & k & l & m \\ 0 & 0 & n & 0 \\ 0 & 0 & 0 & p \end{vmatrix}
=af\begin{vmatrix} k & l & m \\ 0 & n & 0 \\ 0 & 0 & p \end{vmatrix}
=afk\begin{vmatrix} n & 0 \\ 0 & p \end{vmatrix}
=afknp.
\]

\textit{Example} 5. Conversely, we can treat any determinant as a subdeterminant belonging to the element $a_{11}=1$, with the elements $a_{i1}=0$ when $i>1$, and with the elements $a_{1i}$ arbitrary when $i>1$; clearly, then,\footnote{Translator's note: In the larger determinant the second row should read \ensuremath{0,p,q,r}, not \ensuremath{0,p,r,q}. Expansion by the first column must leave the smaller determinant with its first row in the original order.}
\[
\Delta=\begin{vmatrix} p & q & r \\ u & v & w \\ x & y & z \end{vmatrix}
=\begin{vmatrix}
1 & \varkappa & \lambda & \mu \\
0 & p & r & q \\ 0 & u & v & w \\
0 & x & y & z
\end{vmatrix}.
\]

\Art{31}{31}{31. Relations between the subdeterminants of the elements of the first row}\textit{Relations between the subdeterminants of the elements of the first row.} As before, let $D$ denote a determinant with $n^2$ elements $b_{ik}$, but now let us stipulate that the elements of $D$ and the elements $a_{ik}$ of the determinant $\Delta$ satisfy the relations:
\[
\alpha)\ b_{1i}=a_{2i}, \qquad \beta)\ b_{ki}=a_{ki},\ k>1.
\]
Then, since the matrix of $D$ has two equal rows—namely, the first and second—the value of the determinant $D$ is zero.
\Folio{37}(no.~\XR{19}, corollary.) If we therefore expand the determinant $D$ by the subdeterminants of the first row, we get the relation:
\weq{1}{b_{11}B_{11}+b_{12}B_{12}+\cdots+b_{1n}B_{1n}=0.}
Now by condition ($\alpha$),
\[
b_{11}=a_{21},\ b_{12}=a_{22},\cdots b_{1n}=a_{2n}.
\]
Likewise, by condition ($\beta$), the subdeterminants $B_{1i}$ are taken from the same matrix
\weq{$A$}{
\begin{vmatrix}
b_{21} & b_{22} & b_{23} & \ldots & b_{2n} \\
b_{31} & b_{32} & b_{33} & \ldots & b_{3n} \\
\hdotsfor{5} \\
b_{n1} & b_{n2} & b_{n3} & \ldots & b_{nn}
\end{vmatrix}
=
\begin{vmatrix}
a_{21} & a_{22} & a_{23} & \ldots & a_{2n} \\
a_{31} & a_{32} & a_{33} & \ldots & a_{3n} \\
\hdotsfor{5} \\
a_{n1} & a_{n2} & a_{n3} & \ldots & a_{nn}
\end{vmatrix}
}
as the subdeterminant $A_{1i}$, that is, we also have
\[
B_{11}=A_{11},\ B_{12}=A_{12}\cdots B_{1n}=A_{1n}.
\]
Substituting these values of $b_{1i}$ and $B_{1i}$ in relation (1), we get:
\weq{2}{a_{21}A_{11}+a_{22}A_{12}+a_{23}A_{13}+\cdots a_{2n}A_{1n}=0.}
This equation is an identity, since no relations are assumed between the elements $a_{ik}$ of the determinant $\Delta$; it says:
\begin{quote} ``If we multiply the $n$ determinants of the matrix $(A)$ in no.~\XR{28} in order by the elements of the first row of that matrix and add the products, this sum is identically zero.'' \end{quote}

\Art{32}{32}{32. Generalizing relation}\textit{Generalizing relation} (2) of no.~\XR{31}. Now every row of a determinant with $n^2$ arbitrary elements is on the same footing, and from this alone we can conclude that the elements $a_{2i}$ in (2) can be replaced by the elements of any subsequent row without making our theorem any less valid. This follows more rigorously if, in place of the condition $\alpha$) $b_{1i}=a_{2i}$, we introduce the condition
\[
b_{1i}=a_{\varrho i}.
\]
The matrix $(A)$, and with it the subdeterminants $A_{1i}$, still remain the same; the only change is that the elements $a_{\varrho i}$, $\varrho=3,4,5\cdots n$, take the place of the elements $a_{2i}$ in (2). We thus have a first extension of the theorem:
\begin{quote} ``If we multiply the determinants of the matrix $(A)$ in order by the elements of any row of that matrix, the sum of all these products is identically zero.'' \end{quote}

\Folio{38}Until now we have always singled out the determinants of the matrix $(A)$, that is, the subdeterminants of the first row of the determinant $\Delta$. But since we can make any row or column the first row without changing the absolute value of $\Delta$, we are entitled to state the theorem in full generality:
\begin{quote} ``If we multiply the elements of one row by the corresponding subdeterminants of another row, or those of one column by the corresponding subdeterminants of another column, the sum of all these products is identically zero.'' \end{quote}
If at the same time we take into account the result in no.~\XR{28}, we get the following system of relations:
\weq{$C$}{
\begin{cases}
a_{i1}A_{k1}+a_{i2}A_{k2}+\cdots+a_{in}A_{kn}=\Delta, & \text{if } i=k,\\
a_{i1}A_{k1}+a_{i2}A_{k2}+\cdots+a_{in}A_{kn}=0, & \text{if } i\gtrless k,\\
a_{1i}A_{1k}+a_{2i}A_{2k}+\cdots+a_{ni}A_{nk}=\Delta, & \text{if } i=k,\\
a_{1i}A_{1k}+a_{2i}A_{2k}+\cdots+a_{ni}A_{nk}=0, & \text{if } i\gtrless k.
\end{cases}
}

\Art{33}{33}{33. Example}\textit{Example.} Let the given determinant be
\[
\Delta=
\begin{vmatrix}
a_{11} & a_{12} & a_{13} \\
a_{21} & a_{22} & a_{23} \\
a_{31} & a_{32} & a_{33}
\end{vmatrix};
\]
the matrix belonging to the last column is
\[
\begin{vmatrix}
a_{11} & a_{12} \\
a_{21} & a_{22} \\
a_{31} & a_{32}
\end{vmatrix};
\]
it contains the subdeterminants
\[
A_{33}=\begin{vmatrix} a_{11} & a_{12} \\ a_{21} & a_{22} \end{vmatrix},\quad
A_{23}=-\begin{vmatrix} a_{11} & a_{12} \\ a_{31} & a_{32} \end{vmatrix},\quad
A_{13}=\begin{vmatrix} a_{21} & a_{22} \\ a_{31} & a_{32} \end{vmatrix}.
\]
If we multiply them by the elements of the first column, we get:
\[
\begin{aligned}
a_{11}A_{13}+a_{21}A_{23}+a_{31}A_{33} &= a_{11}(a_{21}a_{32}-a_{31}a_{22})-a_{21}(a_{11}a_{32}-a_{12}a_{31})\\
&\quad{}+a_{31}(a_{11}a_{22}-a_{21}a_{12}).
\end{aligned}
\]
But the right-hand side of this equation \Example{72}vanishes identically.

\Art{34}{34}{34. Applications of the identities in (C)}\textit{Applications of the identities in $(C)$.} From the second, more specific form of the general theorem we have just found, we get the following $(n-1)$ relations for the $n$ determinants $A_{1k}$ contained in the matrix $(A)$. For if we include
\Folio{39}the sign and denote these $n$ quantities in order by $p_1p_2\ldots p_n$, we have the relations:
\weq{$D$}{
\begin{cases}
a_{21}p_1+a_{22}p_2+\cdots+a_{2n}p_n=0,\\
a_{31}p_1+a_{32}p_2+\cdots+a_{3n}p_n=0,\\
a_{41}p_1+a_{42}p_2+\cdots+a_{4n}p_n=0,\\
\cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\ \cdot\\
a_{n1}p_1+a_{n2}p_2+\cdots+a_{nn}p_n=0.
\end{cases}
}
We will use these relations to derive two more identities that will be important later.

1) Let the given matrix be
\[
\begin{vmatrix}
a_1 & b_1 & c_1 \\
a_2 & b_2 & c_2
\end{vmatrix};
\]
if we write the minors denoted by $p_1p_2p_3$ in the form $(bc)$, $(ca)$, $(ab)$—cf. no.~\XR{18}—the relations $(D)$ become:
\[
\begin{gathered}
a_1(bc)+b_1(ca)+c_1(ab)=0,\\
a_2(bc)+b_2(ca)+c_2(ab)=0.
\end{gathered}
\]
If we multiply the first equation by $x_1$, the second by $x_2$, and add, and then introduce the symbols $a_x$, $b_x$, $c_x$ for $a_1x_1+a_2x_2$, $b_1x_1+b_2x_2$, $c_1x_1+c_2x_2$, in that order, we get the identity
\weq{I}{a_x(bc)+b_x(ca)+c_x(ab)=0.}

2) In the same way the matrix
\[
\begin{vmatrix}
a_1 & b_1 & c_1 & d_1 \\
a_2 & b_2 & c_2 & d_2 \\
a_3 & b_3 & c_3 & d_3
\end{vmatrix},
\]
if we again denote the subdeterminants $p_1p_2p_3p_4$ by $(bcd)$, $-(cda)$, $(dab)$, $-(abc)$, gives the three relations:
\[
\begin{gathered}
a_1(bcd)-b_1(cda)+c_1(dab)-d_1(abc)=0,\\
a_2(bcd)-b_2(cda)+c_2(dab)-d_2(abc)=0,\\
a_3(bcd)-b_3(cda)+c_3(dab)-d_3(abc)=0.
\end{gathered}
\]
If here too we multiply the three equations in order by $x_1x_2x_3$ and set $a_1x_1+a_2x_2+a_3x_3=a_x$, $b_1x_1+b_2x_2+b_3x_3=b_x$, $c_1x_1+c_2x_2+c_3x_3=c_x$, $d_1x_1+d_2x_2+d_3x_3=d_x$ after adding the three equations, we arrive at the identity:
\weq{II}{a_x(bcd)-b_x(cda)+c_x(dab)-d_x(abc)=0.}

\NextFolio{40}\Art{35}{35}{35. Adding two determinants}\textit{Adding two determinants.} If we complete the matrix $(A)$ in three different ways to make the matrix of a determinant

1) by adding to the $(n-1)$ rows the row $a_{11}\,a_{12}\ldots a_{1n}$,

2) by adding the row $b_{11}\,b_{12}\ldots b_{1n}$, and finally

3) by adding the row $a_{11}+b_{11},\,a_{12}+b_{12}\ldots a_{1n}+b_{1n}$,

\noindent we get the matrices of three different determinants $\Delta_0$, $\Delta_1$, $\Delta_2$. Their values, by 29 $(B)$, are
\[
\left.
\begin{aligned}
\Delta_0 &= a_{11}p_1+a_{12}p_2+\cdots a_{1n}p_n\\
\Delta_1 &= b_{11}p_1+b_{12}p_2+\cdots b_{1n}p_n\\
\Delta_2 &= (a_{11}+b_{11})p_1+(a_{12}+b_{12})p_2+\cdots (a_{1n}+b_{1n})p_n
\end{aligned}
\right\}
\quad (E).
\]
We see that the value of the third determinant is equal to the sum of the values of the other two. Hence the theorem:
\begin{quote} ``The sum of two determinants whose matrices have equal elements in $(n-1)$ rows but different elements in the $n^{\mathrm{th}}$ row is represented by a single determinant. Its matrix has the $(n-1)$ common rows, and its $n^{\mathrm{th}}$ row contains the sum of each pair of corresponding elements from the two rows that are not in common.'' \end{quote}

\Art{36}{36}{36. Adding m determinants with (n-1) rows in common}\textit{Adding $m$ determinants with $(n-1)$ rows in common.} We could just as well have completed the matrix $(A)$ in $m$ ways to make the matrices of $m$ different determinants. The sum of all these determinants is then represented by a new determinant in which each element of one row is the sum of $m$ corresponding elements of the individual determinants, while the remaining rows contain only the elements common to all of them. The way we derived the theorem also shows at once that it can be reversed: that is, if a determinant has a row whose elements are algebraic sums, the determinant can always be split into a sum of determinants.

\Art{37}{37}{37. Examples}\textit{Examples.} 1) Let the given matrix\footnote{Translator's note: The last element of the second row is printed $d_3$; it should be $d_2$, as on the next page.} be
\[
\begin{vmatrix}
a_1 & b_1 & c_1 & d_1 \\
a_2 & b_2 & c_2 & d_3 \\
a_3 & b_3 & c_3 & d_3
\end{vmatrix}.
\]
If we complete it 1) by adding the first row
\[
\alpha_1\ \beta_1\ \gamma_1\ \delta_1
\]
to make the determinant $\Delta_1$, 2) by adding the first row
\[
-\alpha_2,\ -\beta_2,\ -\gamma_2,\ -\delta_2
\]
\Folio{41}to make the determinant $\Delta_2$, and 3) finally by adding the row
\[
+\alpha_3, - \beta_3, +\gamma_3, -\delta_3
\]
to make the determinant $\Delta_3$, then\footnote{Translator's note: In the following display the sum should read \ensuremath{\Delta=\Delta_1+\Delta_2+\Delta_3}, and the third entry of the first row should be \ensuremath{\gamma_1-\gamma_2+\gamma_3}. By no.~\XR{36} one adds the three determinants just formed by adding the corresponding entries of their first rows.}
\[
\Delta = \Delta_1+\Delta_2+\Delta_2 =
\begin{vmatrix}
\alpha_1-\alpha_2+\alpha_3, & \beta_1-\beta_2-\beta_3, & \gamma_1-\gamma_1+\gamma_3, & \delta_1-\delta_2-\delta_3\\
a_1 & b_1 & c_1 & d_1\\
a_2 & b_2 & c_2 & d_2\\
a_3 & b_3 & c_3 & d_3
\end{vmatrix}.
\]

2) The determinant:
\[
\Delta = \begin{vmatrix} a+\lambda, & b, & c\\ p & q & r\\ u & v & w\end{vmatrix}
= \begin{vmatrix} a & b & c\\ p & q & r\\ u & v & w\end{vmatrix}
+ \begin{vmatrix} \lambda & 0 & 0\\ p & q & r\\ u & v & w\end{vmatrix}.
\]

3) The determinant:
\[
\Delta = \begin{vmatrix} a_{11}+\lambda, & a_{12}, & a_{13}\\ a_{21}, & a_{22}+\lambda, & a_{23}\\ a_{31} & a_{32} & a_{33}+\lambda\end{vmatrix}
= \begin{vmatrix} a_{11} & a_{12} & a_{13}\\ a_{21} & a_{22}+\lambda & a_{23}\\ a_{31} & a_{32} & a_{33}+\lambda\end{vmatrix}
+ \begin{vmatrix} \lambda & a_{12} & a_{13}\\ 0 & a_{22}+\lambda & a_{23}\\ 0 & a_{32} & a_{33}+\lambda\end{vmatrix}
= \Delta_1+\Delta_2.
\]
Each of these determinants $\Delta_1$ and $\Delta_2$ can be split again:
\[
\Delta_1 = \begin{vmatrix} a_{11} & a_{12} & a_{13}\\ a_{21} & a_{22} & a_{23}\\ a_{31} & a_{32} & a_{33}+\lambda\end{vmatrix}
+ \begin{vmatrix} a_{11} & 0 & a_{13}\\ a_{21} & \lambda & a_{23}\\ a_{31} & 0 & a_{33}+\lambda\end{vmatrix}
= \Delta_1'+\Delta_1'',
\]
and
\[
\Delta_2 = \begin{vmatrix} \lambda & a_{12} & a_{13}\\ 0 & a_{22} & a_{23}\\ 0 & a_{32} & a_{33}+\lambda\end{vmatrix}
+ \begin{vmatrix} \lambda & 0 & a_{13}\\ 0 & \lambda & a_{23}\\ 0 & 0 & a_{33}+\lambda\end{vmatrix}
= \Delta_2'+\Delta_2''.
\]
Finally, if we split each of these four determinants, we get $\Delta$ represented by the sum:
\[
\begin{aligned}
\Delta ={}& \begin{vmatrix} a_{11} & a_{12} & a_{13}\\ a_{21} & a_{22} & a_{23}\\ a_{31} & a_{32} & a_{33}\end{vmatrix}
+ \begin{vmatrix} a_{11} & a_{12} & 0\\ a_{21} & a_{22} & 0\\ a_{31} & a_{32} & \lambda\end{vmatrix}
+ \begin{vmatrix} a_{11} & 0 & a_{13}\\ a_{21} & \lambda & a_{23}\\ a_{31} & 0 & a_{33}\end{vmatrix}
+ \begin{vmatrix} a_{11} & 0 & 0\\ a_{21} & \lambda & 0\\ a_{31} & 0 & \lambda\end{vmatrix}\\
&+ \begin{vmatrix} \lambda & a_{12} & a_{13}\\ 0 & a_{22} & a_{23}\\ 0 & a_{32} & a_{33}\end{vmatrix}
+ \begin{vmatrix} \lambda & a_{12} & 0\\ 0 & a_{22} & 0\\ 0 & a_{32} & \lambda\end{vmatrix}
+ \begin{vmatrix} \lambda & 0 & a_{13}\\ 0 & \lambda & a_{23}\\ 0 & 0 & a_{33}\end{vmatrix}
+ \begin{vmatrix} \lambda & 0 & 0\\ 0 & \lambda & 0\\ 0 & 0 & \lambda\end{vmatrix}.
\end{aligned}
\]

\NextFolio{42}\Art{38}{38}{38. Multiplying a determinant by an arbitrary quantity λ}\textit{Multiplying a determinant by an arbitrary quantity $\lambda$.} Starting again from the matrix $(A)$, we complete it to make the matrix of a determinant $\Delta_1$ by adding the elements $\lambda a_{11}$, $\lambda a_{12}$, $\lambda a_{13} \ldots \lambda a_{1n}$ as the first row. Then by no.~\XR{28}, (1), we have
\begin{gather*}
\Delta_1 = \lambda a_{11}\,p_1 + \lambda a_{12}\,p_2 + \lambda a_{13}\,p_3 + \cdots \lambda a_{1n}\,p_n\\
= \lambda(a_{11}\,p_1 + a_{12}\,p_2 + \cdots + a_{1n}\,p_n) = \lambda \cdot \Delta.
\end{gather*}
On the other hand, $\Delta_1$ is represented by the matrix:
\[
\Delta_1 = \begin{vmatrix}
\lambda a_{11}, & \lambda a_{12}, & \lambda a_{13} & \ldots & \lambda a_{1n}\\
a_{21} & a_{22} & a_{23} & \ldots & a_{2n}\\
a_{31} & \hdotsfor{3} & a_{3n}\\
\hdotsfor{5}\\
a_{n1} & a_{n2} & a_{n3} & \ldots & a_{nn}
\end{vmatrix} = \lambda \cdot \Delta.
\]
We see from this that if all the elements of the first row have a common factor $\lambda$, the determinant itself is a product with $\lambda$ as one of its factors. Clearly the same is true if $\lambda$ is a factor of all the elements of \textit{any} row or column. We can likewise see the converse theorem:
\begin{quote} ``To multiply a determinant by a factor $\lambda$, multiply all the elements of one row or column by that factor.'' \end{quote}

\Art{39}{39}{39. Combining the addition and multiplication theorems}\textit{Combining the addition and multiplication theorems.} In no.~\XR{35} we found the equations $(E)$:
\begin{gather*}
\Delta_0 = a_{11}\,p_1 + a_{12}\,p_2 + \cdots a_{1n}\,p_n,\\
\Delta_1 = b_{11}\,p_1 + b_{12}\,p_2 + \cdots b_{1n}\,p_n,\\
\Delta_2 = \Delta_0 + \Delta_1.
\end{gather*}
If we now require the elements $b_{ii}$ to satisfy the conditions\footnote{Translator's note: The elements named here should be \ensuremath{b_{1i}}, not \ensuremath{b_{ii}}. The conditions \ensuremath{\alpha)} are on the entries of the first row, not on diagonal entries.}
\GTag{$\alpha$)}{b_{11} = \lambda a_{21}, \quad b_{12} = \lambda a_{22}, \quad b_{13} = \lambda a_{23} \cdots b_{1n} = \lambda a_{2n},}
then by the first relation in no.~\XR{34}, $(D)$, we have
\[
\Delta_1 = \lambda(a_{21}\,p_1 + a_{22}\,p_2 + \cdots a_{2n}\,p_n) = 0,
\]
and hence
\[
\Delta_2 = \Delta_0;
\]
that is:
\begin{quote} ``If we add the elements of the second row, thought of as multiplied by the arbitrary quantity $\lambda$, to the corresponding elements of the first row, the value of the determinant does not change.'' \end{quote}

\Folio{43}Here too we see the generalization at once. We replace the conditions $\alpha$) by the more general ones
\GTag{$\beta$)}{b_{11} = \lambda a_{\varrho 1}, \quad b_{12} = \lambda a_{\varrho 2} \cdots b_{1n} = \lambda a_{\varrho n},}
and recall that rows and columns are interchangeable. The theorem is then evident:
\begin{quote} ``The value of a determinant remains unchanged if we add the elements of one row, thought of as multiplied by the same factor, to the corresponding elements of another row, or do the same with columns.'' \end{quote}

We need only mention that this process can be repeated as often as we like without affecting the value of the determinant.

\Art{40}{40}{40. Applications}\textit{Applications.} \textit{Example} 1. The determinant
\begin{gather*}
\begin{vmatrix} x^2+y^2 & x & y & 1\\ a_3 & -a_2 & -a_1 & 1\\ b_3 & -b_2 & -b_1 & 1\\ c_3 & -c_2 & -c_1 & 1\end{vmatrix}
= \begin{vmatrix} 0 & x & y & 1\\ a_3+a_2 x+a_1 y & -a_2 & -a_1 & 1\\ b_3+b_2 x+b_1 y & -b_2 & -b_1 & 1\\ c_3+c_2 x+c_1 y & -c_2 & -c_1 & 1\end{vmatrix}\\
= \begin{vmatrix} 0 & x & y & 1\\ a_3+a_2 x+a_1 y & -(x+a_2) & -(y+a_1) & 0\\ b_3+b_2 x+b_1 y & -(x+b_2) & -(y+b_1) & 0\\ c_3+c_2 x+c_1 y & -(x+c_2) & -(y+c_1) & 0\end{vmatrix}\\
= -\begin{vmatrix} a_3+a_2 x+a_1 y & x+a_2 & y+a_1\\ b_3+b_2 x+b_1 y & x+b_2 & y+b_1\\ c_3+c_2 x+c_1 y & x+c_2 & y+c_1\end{vmatrix}.
\end{gather*}
Here the second determinant was formed from the first by subtracting the second column, thought of as multiplied by $x$, and the third column, thought of as multiplied by $y$, from the first column. The third came from it by adding the first row multiplied by $-1$ to each of the other three. The last determinant comes from expanding the one just found by the elements of the last column.

\textit{Example} 2.
\begin{gather*}
\Delta = \begin{vmatrix} 1 & 1 & 1\\ \alpha & \beta & \gamma\\ \alpha^2 & \beta^2 & \gamma^2\end{vmatrix}
= \begin{vmatrix} 1 & 0 & 0\\ \alpha & \beta-\alpha & \gamma-\alpha\\ \alpha^2 & \beta^2-\alpha^2 & \gamma^2-\alpha^2\end{vmatrix}
=\\
\FolioM{44}= (\beta-\alpha)(\gamma-\alpha) \begin{vmatrix} 1 & 0 & 0\\ \alpha & 1 & 1\\ \alpha^2 & \beta+\alpha & \gamma+\alpha\end{vmatrix}\\
= (\beta-\alpha)(\gamma-\alpha) \begin{vmatrix} 1 & 0 & 0\\ \alpha & 1 & 0\\ \alpha^2 & \beta+\alpha & \gamma-\beta\end{vmatrix}\\
= (\beta-\alpha)(\gamma-\alpha)(\gamma-\beta) \begin{vmatrix} 1 & 0 & 0\\ \alpha & 1 & 0\\ \alpha^2 & \beta+\alpha & 1\end{vmatrix} = (\beta-\alpha)(\gamma-\alpha)(\gamma-\beta).
\end{gather*}
In exactly the same way we get, in succession:

\textit{Example} 3.\footnote{Translator's note: In the last two
determinants on printed p.~44, the entry in row 4, column 2 should be
\ensuremath{\dfrac{\alpha_2^3-\alpha_1^3}{\alpha_2-\alpha_1}};
in the last determinant on that page, the entry in row 5, column 2
should be \ensuremath{\dfrac{\alpha_2^4-\alpha_1^4}{\alpha_2-\alpha_1}}.
These quotients result from subtracting column 1 from column 2 and
dividing by \ensuremath{\alpha_2-\alpha_1}; the later operations leave
column 2 unchanged.}
\begin{gather*}
\Delta = \begin{vmatrix} 1 & 1 & 1 & 1 & 1\\ \alpha_1 & \alpha_2 & \alpha_3 & \alpha_4 & \alpha_5\\ \alpha_1^2 & \alpha_2^2 & \alpha_3^2 & \alpha_4^2 & \alpha_5^2\\ \alpha_1^3 & \alpha_2^3 & \alpha_3^3 & \alpha_4^3 & \alpha_5^3\\ \alpha_1^4 & \alpha_2^4 & \alpha_3^4 & \alpha_4^4 & \alpha_5^4\end{vmatrix}
= \begin{vmatrix}
1 & 0 & 0 & 0 & 0\\
\alpha_1, & \alpha_2-\alpha_1, & \alpha_3-\alpha_1, & \alpha_4-\alpha_1, & \alpha_5-\alpha_1\\
\alpha_1^2, & \alpha_2^2-\alpha_1^2, & \alpha_3^2-\alpha_1^2, & \alpha_4^2-\alpha_1^2, & \alpha_5^2-\alpha_1^2\\
\alpha_1^3, & \alpha_2^3-\alpha_1^3, & \alpha_3^3-\alpha_1^3, & \alpha_4^3-\alpha_1^3, & \alpha_5^3-\alpha_1^3\\
\alpha_1^4, & \alpha_2^4-\alpha_1^4, & \alpha_3^4-\alpha_1^4, & \alpha_4^4-\alpha_1^4, & \alpha_5^4-\alpha_1^4
\end{vmatrix}\\
= (\alpha_2-\alpha_1)(\alpha_3-\alpha_1)(\alpha_4-\alpha_1)(\alpha_5-\alpha_1) \times\\
\times \begin{vmatrix}
1 & 0 & 0 & 0 & 0\\
\alpha_1 & 1 & 1 & 1 & 1\\
\alpha_1^2, & \alpha_1+\alpha_2, & \alpha_1+\alpha_3, & \alpha_1+\alpha_4, & \alpha_1+\alpha_5\\
\alpha_1^3, & \alpha_1^2+\alpha_1\alpha_2+\alpha_2^2, & \alpha_1^2+\alpha_1\alpha_3+\alpha_3^2, & \cdots, & \ldots\\
\alpha_1^4, & \alpha_1^3+\alpha_1^2\alpha_2+\alpha_1\alpha_2^2+\alpha_2^3, & \alpha_1^3+\alpha_1^2\alpha_3+\alpha_1\alpha_3^2+\alpha_3^3, & \cdots, & \ldots
\end{vmatrix}\\
= (\alpha_2-\alpha_1)(\alpha_3-\alpha_1)(\alpha_4-\alpha_1)(\alpha_5-\alpha_1) \times\\
\times \begin{vmatrix}
1 & 0 & 0 & 0 & 0\\
\alpha_1 & 1 & 0 & 0 & 0\\
\alpha_1^2, & \alpha_1+\alpha_2, & \alpha_3-\alpha_2, & \alpha_4-\alpha_2, & \alpha_5-\alpha_2\\[9pt]
\alpha_1^3, & \dfrac{\alpha_2^2-\alpha_1^2}{\alpha_2-\alpha_1}, & (\alpha_3-\alpha_2)\displaystyle\sum_{1}^{3}\alpha_i, & \alpha_4^2-\alpha_2^2+\alpha_1(\alpha_4-\alpha_2), & \ldots\\[12pt]
\alpha_1^4, & \dfrac{\alpha_2^4-\alpha_1^4}{\alpha_2-\alpha_1}, & \cdots, & \cdots, & \ldots
\end{vmatrix}\\
= (\alpha_2-\alpha_1)(\alpha_3-\alpha_1)(\alpha_4-\alpha_1)(\alpha_5-\alpha_1)(\alpha_3-\alpha_2)(\alpha_4-\alpha_2)(\alpha_5-\alpha_2) \times\\
\times \begin{vmatrix}
1 & 0 & 0 & 0 & 0\\
\alpha_1 & 1 & 0 & 0 & 0\\
\alpha_1^2, & \alpha_1+\alpha_2, & 1 & 1 & 1\\[9pt]
\alpha_1^3, & \dfrac{\alpha_2^2-\alpha_1^2}{\alpha_2-\alpha_1}, & \displaystyle\sum_{1}^{3}\alpha_i, & \alpha_1+\alpha_2+\alpha_4, & \alpha_1+\alpha_2+\alpha_5\\[12pt]
\alpha_1^4, & \dfrac{\alpha_2^3-\alpha_1^3}{\alpha_2-\alpha_1}, & \cdots, & \cdots, & \ldots
\end{vmatrix}\\
\FolioM{45}\begin{aligned}
={}& (\alpha_2-\alpha_1)(\alpha_3-\alpha_1)(\alpha_4-\alpha_1)(\alpha_5-\alpha_1)(\alpha_3-\alpha_2)(\alpha_4-\alpha_2)(\alpha_5-\alpha_2) \times\\
&{}\times
\left|
\begin{array}{lllll}
1 & 0 & 0 & 0 & 0 \\
\alpha_1 & 1 & 0 & 0 & 0 \\
\alpha_1^2, & \alpha_1+\alpha_2, & 1 & 0 & 0 \\[9pt]
\alpha_1^3, & \dfrac{\alpha_2^2-\alpha_1^2}{\alpha_2-\alpha_1}, & \displaystyle\sum_1^3\alpha_i, & \alpha_4-\alpha_3, & \alpha_5-\alpha_3 \\[12pt]
\alpha_1^4, & \dfrac{\alpha_2^4-\alpha_1^4}{\alpha_2-\alpha_1}, & \cdots, & (\alpha_4-\alpha_3)\displaystyle\sum_1^4\alpha_i, & (\alpha_5-\alpha_3)\left(\displaystyle\sum_1^5\alpha_i-\alpha_4\right)
\end{array}
\right|
\end{aligned}\\
= \prod_1^{\substack{5\\(i>k)}} \frac{(\alpha_i-\alpha_k)}{\alpha_5-\alpha_4} \times
\left|
\begin{array}{lllll}
1 & 0 & 0 & 0 & 0 \\
\alpha_1 & 1 & 0 & 0 & 0 \\
\alpha_1^2, & \alpha_1+\alpha_2, & 1 & 0 & 0 \\[9pt]
\alpha_1^3, & \dfrac{\alpha_2^2-\alpha_1^2}{\alpha_2-\alpha_1}, & \displaystyle\sum_1^3\alpha_i, & 1, & 1 \\[12pt]
\alpha_1^4, & \dfrac{\alpha_2^4-\alpha_1^4}{\alpha_2-\alpha_1}, & \cdots, & \displaystyle\sum_1^4\alpha_i, & \displaystyle\sum_1^5\alpha_i-\alpha_4
\end{array}
\right|\\
= \prod_1^{\substack{5\\(i>k)}} (\alpha_i-\alpha_k) \times
\left|
\begin{array}{lllll}
1 & 0 & 0 & 0 & 0 \\
\alpha_1 & 1 & 0 & 0 & 0 \\
\alpha_1^2, & \alpha_1+\alpha_2, & 1 & 0 & 0 \\[9pt]
\alpha_1^3, & \dfrac{\alpha_2^2-\alpha_1^2}{\alpha_2-\alpha_1}, & \displaystyle\sum_1^3\alpha_i, & 1, & 0 \\[12pt]
\alpha_1^4, & \dfrac{\alpha_2^4-\alpha_1^4}{\alpha_2-\alpha_1}, & \cdots, & \displaystyle\sum_1^4\alpha_i, & 1
\end{array}
\right|.
\end{gather*}

But the determinant in the last expression\footnote{Translator's note: In all three determinants on printed p.~45, row 4, column 2 should read \ensuremath{\dfrac{\alpha_2^3-\alpha_1^3}{\alpha_2-\alpha_1}}. The operations on the later columns do not change this quotient. In the middle equality the prefactor should read \ensuremath{\dfrac{\prod_{1\le k<i\le 5}(\alpha_i-\alpha_k)}{\alpha_5-\alpha_4}}, with the denominator taken only once: the difference for the pair \ensuremath{(i,k)=(5,4)} has not yet been taken out at that step.} has the value 1 (cf. no.~\XR{30}, Example 4), so we have
\[
\begin{aligned}
\Delta ={}& (\alpha_2-\alpha_1)(\alpha_3-\alpha_1)(\alpha_4-\alpha_1)(\alpha_5-\alpha_1)(\alpha_3-\alpha_2)(\alpha_4-\alpha_2)\\
& (\alpha_5-\alpha_2)(\alpha_4-\alpha_3)(\alpha_5-\alpha_3)(\alpha_5-\alpha_4).
\end{aligned}
\]

\textit{Remark.} Determinants like (2) and (3), incidentally, can be computed more quickly as follows. Think of $\alpha_1$ through $\alpha_5$ as variables, and ask under what condition $\Delta=0$. This happens whenever two columns in $\Delta$ become equal, that is, when $\alpha_2=\alpha_1$, $\alpha_3=\alpha_1$ $\cdot$ $\cdot$ and so on; in other words, $\alpha_2-\alpha_1$, $\alpha_3-\alpha_1$, and so on must be factors of $\Delta$. In this way we get at once
\[
\FolioM{46}\Delta = \varrho \prod_1^5 (\alpha_i-\alpha_k), \quad i>k.
\]
It remains to find $\varrho$. In our case $\varrho$ can only be a constant, and in fact it is equal to $+1$, as we see by comparing the diagonal term of $\Delta$ with the product of all the minuends in $\Pi$.

\textit{Example} 4. The theorems of this section, especially the last, are a great help in computing determinants, particularly when the elements are large numbers. We will show this in the following example.

We are to compute:
\[
\Delta =
\begin{vmatrix}
18 & 36 & 58 & 50 \\
26 & 39 & 80 & 78 \\
17 & 39 & 55 & 45 \\
9 & 16 & 27 & 23
\end{vmatrix}.
\]

If we subtract twice the last row from the first, three times that row from the second, and twice that row from the third, we get:
\[
\Delta =
\left|
\begin{array}{rrrr}
0 & 4 & 4 & 4 \\
-1 & -9 & -1 & 9 \\
-1 & 7 & 1 & -1 \\
9 & 16 & 27 & 23
\end{array}
\right|.
\]
If we subtract four times the first row from the last, then add the third row to the second, and finally subtract the last column from the second and third columns, we get in succession:
\begin{gather*}
\Delta =
\left|
\begin{array}{rrrr}
0 & 4 & 4 & 4 \\
-1 & -9 & -1 & 9 \\
-1 & 7 & 1 & -1 \\
9 & 0 & 11 & 7
\end{array}
\right|
=
\left|
\begin{array}{rrrr}
0 & 4 & 4 & 4 \\
-2 & -2 & 0 & 8 \\
-1 & 7 & 1 & -1 \\
9 & 0 & 11 & 7
\end{array}
\right|\\
=
\left|
\begin{array}{rrrr}
0 & 0 & 0 & 4 \\
-2 & -10 & -8 & 8 \\
-1 & 8 & 2 & -1 \\
9 & -7 & 4 & 7
\end{array}
\right|
= +4
\left|
\begin{array}{rrr}
2 & 10 & 8 \\
-1 & 8 & 2 \\
9 & -7 & 4
\end{array}
\right|.
\end{gather*}
If, in the last determinant, we divide first the last column and then the first row by the factor 2, then add the first row to the second and subtract nine times the first row from the third, we get at last:
\begin{gather*}
\FolioM{47}\Delta = 16
\left|
\begin{array}{rrr}
1 & 5 & 2 \\
-1 & 8 & 1 \\
9 & -7 & 2
\end{array}
\right|
= 16
\left|
\begin{array}{rrr}
1 & 5 & 2 \\
0 & 13 & 3 \\
0 & -52 & -16
\end{array}
\right|
= -16
\left|
\begin{array}{rr}
13 & 3 \\
52 & 16
\end{array}
\right|\\
= -64
\left|
\begin{array}{rr}
13 & 3 \\
13 & 4
\end{array}
\right|
= -64\cdot 13
\left|
\begin{array}{rr}
1 & 3 \\
1 & 4
\end{array}
\right|
= -64\cdot 13(4-3) = -64\cdot 13 = -832.
\end{gather*}

\textit{Example} 5. Compute the determinant:
\[
\Delta =
\begin{vmatrix}
0 & \varrho & \sigma & \tau \\
\varrho & 0 & \tau & \sigma \\
\sigma & \tau & 0 & \varrho \\
\tau & \sigma & \varrho & 0
\end{vmatrix}.
\]
If we add the second, third, and fourth rows to the first, we get:
\[
\Delta =
\begin{vmatrix}
\varrho+\sigma+\tau & \varrho+\sigma+\tau & \varrho+\sigma+\tau & \varrho+\sigma+\tau \\
\varrho & 0 & \tau & \sigma \\
\sigma & \tau & 0 & \varrho \\
\tau & \sigma & \varrho & 0
\end{vmatrix}
= (\varrho+\sigma+\tau)
\begin{vmatrix}
1 & 1 & 1 & 1 \\
\varrho & 0 & \tau & \sigma \\
\sigma & \tau & 0 & \varrho \\
\tau & \sigma & \varrho & 0
\end{vmatrix}.
\]
If we next subtract the second column from the first, the third from the second, and the fourth from the third, we get:\footnote{Translator's note: In the following display the prefactor of the three-rowed determinant should be \ensuremath{-(\varrho+\sigma+\tau)}. The sole nonzero entry in the first row is in column 4, and its cofactor has sign \ensuremath{(-1)^{1+4}=-1}. This minus sign must also precede the products on the right in the remaining equalities of the example.}
\[
\Delta = (\varrho+\sigma+\tau)
\begin{vmatrix}
0 & 0 & 0 & 1 \\
\varrho & -\tau & \tau-\sigma & \sigma \\
\sigma-\tau & \tau & -\varrho & \varrho \\
\tau-\sigma & \sigma-\varrho & \varrho & 0
\end{vmatrix}
= (\varrho+\sigma+\tau)
\begin{vmatrix}
\varrho & -\tau & \tau-\sigma \\
\sigma-\tau & \tau & -\varrho \\
\tau-\sigma & \sigma-\varrho & \varrho
\end{vmatrix}.
\]
Adding the third row here to the second then gives:
\begin{gather*}
\Delta = (\varrho+\sigma+\tau)
\begin{vmatrix}
\varrho & -\tau & \tau-\sigma \\
0 & \tau+\sigma-\varrho & 0 \\
\tau-\sigma & \sigma-\varrho & \varrho
\end{vmatrix}
= (\varrho+\sigma+\tau)(\tau+\sigma-\varrho)
\begin{vmatrix}
\varrho & \tau-\sigma \\
\tau-\sigma & \varrho
\end{vmatrix}\\
= (\varrho+\sigma+\tau)(\tau+\sigma-\varrho)(\varrho+\tau-\sigma)(\varrho-\tau+\sigma).
\end{gather*}

\SecMark{Partial determinants of higher order}\GSec{4}{Partial determinants of higher order.}

\Art{41}{41}{41. Definition of a second-order subdeterminant of a determinant Δ}\textit{Definition of a second-order subdeterminant of a determinant $\Delta$.} Let us recall once more that no term $G_\varrho$ of a determinant can have as factors two elements $a_{ik}$ and $a_{rs}$ for which $i=r$, or $k=s$, since each term has one and only one element from each row and each column. Now let us pick out from all the $N$ terms $G_\varrho$ those that have
\Folio{48}the product $a_{ik}\cdot a_{rs}$ ($i\gtrless r$, $k\gtrless s$) as a factor, and denote them in order by
\weq{1}{G_{k_1},\ \ G_{k_2},\ \ G_{k_3},\ \cdots G_{k_\sigma}.}
Let $K_{k_\varrho}$ denote the product of all the remaining factors of one of these selected terms, \textit{including the modulus} $\varepsilon_S$, so that the following relations hold:
\weq{2}{G_{k_1}=a_{ik}a_{rs}\cdot K_{k_1},\quad G_{k_2}=a_{ik}a_{rs}K_{k_2},\cdots \text{etc.},\quad G_{k_\sigma}=a_{ik}a_{rs}K_{k_\sigma}.}
The sum of all these terms is therefore given by
\weq{3}{\sum_{\varrho=1}^{\varrho=\sigma} G_{k_\varrho} = a_{ik}\,a_{rs}\sum_{\varrho=1}^{\varrho=\sigma} K_{k_\varrho},}
or, if we put
\weq{4}{\sum_{\varrho=1}^{\varrho=\sigma} K_{k_\varrho} = A_{\GInd{ir}{ks}},}
we get
\weq{5}{\sum_{\varrho=1}^{\varrho=\sigma} G_{k_\varrho} = a_{ik}\,a_{rs}\cdot A_{\GInd{ir}{ks}}.}
We now call $A_{\GInd{ir}{ks}}$ the \textit{\Example{54}second-order partial determinant} of $\Delta$ belonging to the product $a_{ik}a_{rs}$, or a second-order minor.

\Art{42}{42}{42. Relation of the second-order minor Air/ks to the first-order minor Aik}\textit{Relation of the second-order minor $A_{\GInd{ir}{ks}}$} to the \textit{first-order minor $A_{ik}$.} Since the terms $G_{k_\varrho}$ selected above contain the factor $a_{ik}$, they must all occur among the terms $G_{i_\varrho}$ we picked out earlier (no.~\XR{24}), which had the form:
\weq{6}{G_{i_\varrho} = a_{ik}\cdot H_{i_\varrho}.}
Every term $G_{i_\varrho}$ whose factor $H_{i_\varrho}$ contains the element $a_{rs}$ is also a term $G_{k_\varrho}$. If we therefore denote every such factor $H_{i_\varrho}$ in which $a_{rs}$ occurs by $H_{k_\varrho}$, then it in turn has the form
\weq{7}{H_{k_\varrho} = a_{rs}\cdot K_{k_\varrho},}
if we take $K_{k_\varrho}$ to mean all the other elements in $H_{k_\varrho}$ together, as we already stipulated in no.~\XR{41}.

So by equation (4) in no.~\XR{41} we also have, for the sum of all these factors $H_{k_\varrho}$, the relation
\[
\sum_{\varrho=1}^{\varrho=\sigma} H_{k_\varrho} = \sum_{\varrho=1}^{\varrho=\sigma} a_{rs} K_{k_\varrho} = a_{rs}\sum_{\varrho=1}^{\varrho=\sigma} K_{k_\varrho} = a_{rs}\,A_{\GInd{ir}{ks}}.
\]
\Folio{49}On the other hand, the sum of all the quantities $H_{i_\varrho}$ from which the quantities $H_{k_\varrho}$ are chosen is precisely the determinant $A_{ik}$, namely the minor belonging to the element $a_{ik}$ in the determinant $\Delta$. In just the same way, the sum of all the quantities $K_{k_\varrho}$ is the determinant $A_{\GInd{ir}{ks}}$, namely the minor belonging to the element $a_{rs}$ in the determinant $A_{ik}$. We thus see: \textit{The second-order partial determinant $A_{\GInd{ir}{ks}}$ of $\Delta$ is a first-order minor of $A_{ik}$}, or, more generally: \textit{Subdeterminants of subdeterminants are themselves minors of the original determinant.}

We may add here that the minor $A_{\GInd{ir}{ks}}$ can not only be written as the subdeterminant belonging to the element $a_{rs}$ in the determinant $A_{ik}$; it can be shown in exactly the same way that $A_{\GInd{ir}{ks}}$ is also the subdeterminant belonging to $a_{ik}$ in the subdeterminant $A_{rs}$\GNote{It is therefore clear that $A_{\GInd{ir}{ks}} = \dfrac{\partial A_{ik}}{\partial a_{rs}} = \dfrac{\partial A_{rs}}{\partial a_{ik}} = \dfrac{\partial^2 \Delta}{\partial a_{ik}\,\partial a_{rs}}$.}.

\Art{43}{43}{43. Example}\textit{Example.} If we pick out from the determinant
\[
\Delta = \begin{vmatrix} p & q & r & s\\ a & b & c & d\\ t & u & v & w\\ k & x & y & z \end{vmatrix}
\]
the terms $G_{i_\varrho}$ that contain the element $r$, then by no.~\XR{26} the sum of all these terms is given by
\[
\sum G_{i_\varrho} = r \cdot A_{13} = (-1)^{1+3} r \begin{vmatrix} a & b & d\\ t & u & w\\ k & x & z \end{vmatrix}
= r[auz - axw - tbz + txd + kbw - kud].
\]
If we now select from these all the terms $G_{k_\varrho}$ that also contain the element $d$, we get
\[
\sum G_{k_\varrho} = r[txd - kud] = rd[xt - ku] = rd \begin{vmatrix} x & u\\ k & t \end{vmatrix} = rd\, A_{\GInd{12}{34}}.
\]
We arrive at this sum in exactly the same way if we first pick out from $\Delta$ all the terms $\overline{G}_{i_\varrho}$ with the factor $d$. We then have:
\[
\FolioM{50}\sum \overline{G}_{i_\varrho} = d \cdot A_{24} = (-1)^{2+4} d \cdot \begin{vmatrix} p & q & r\\ t & u & v\\ k & x & y \end{vmatrix}
= d[puy - pxv - tqy + txr + kqv - kur].
\]
Picking out the terms with the factor $r$ in the last expression gives:
\[
\sum G_{k_\varrho} = \sum \overline{G}_{k_\varrho} = d[txr - kur] = dr(tx - ku) = dr \begin{vmatrix} x & u\\ k & t \end{vmatrix}.
\]

\Art{44}{44}{44. Definition of a third-order minor}\textit{Definition of a third-order minor.} There is no longer any difficulty in extending the preceding argument. If we select from the $N$ terms $G_\varrho$ those that have the factor
\[
a_{ik}\, a_{rs}\, a_{lm},
\]
where again $i, r, l$ must be distinct from one another, and so must $k, s, m$, the remaining factors of all these terms themselves once again form a determinant, which we likewise denote, including its sign, by $A_{\GInd{irl}{ksm}}$. We call it a third-order partial determinant or minor, and the sum of all these terms with the factor $a_{ik} \cdot a_{rs} \cdot a_{lm}$ is given by
\[
a_{ik} . a_{rs} . a_{lm} . A_{\GInd{irl}{ksm}}.
\]
We can arrive at this minor in several ways; we can take it as the \textit{first-order minor} belonging to the element $a_{lm}$ in the partial determinant $A_{\GInd{ir}{ks}}$, or to the element $a_{rs}$ in the minor $A_{\GInd{il}{km}}$, or to the element $a_{ik}$ in the subdeterminant $A_{\GInd{rl}{sm}}$. But we can also view it as a \textit{second-order minor} of $A_{ik}$, of $A_{rs}$, or of $A_{lm}$. So again we see the theorem confirmed: subdeterminants of subdeterminants are themselves minors of the original determinant.

\Art{45}{45}{45. Definition of a minor of order p}\textit{Definition of a minor of order $p$.} If in this way we select, quite generally, from the $N$ terms $G_\varrho$ those that have $p$ elements in common as factors, say the elements
\[
a_{i_1k_1}\ a_{i_2k_2}\ a_{i_3k_3} \ldots a_{i_pk_p},
\]
the associated partial determinant of order $p$ includes all the elements that make up the factors not common to the selected terms. This partial determinant of order $p$ of $\Delta$, which we denote, \textit{including the sign}, by
\[
A_{\GInd{i_1 i_2 \ldots i_p}{ k_1 k_2 \ldots k_p}},
\]
\Folio{51}is a partial determinant of order $(p-1)$ of $A_{i_1k_1}$, of order $(p-2)$ of $A_{\GInd{i_1 i_2}{k_1 k_2}}$, and so on; in short, it is a minor of each preceding subdeterminant, that is, of each minor of lower order.

\Art{46}{46}{46. Computing the second-order partial determinant A12/12}\textit{Computing the second-order partial determinant $A_{\GInd{12}{12}}$.} The second-order minor $A_{\GInd{12}{12}}$, that is, the minor belonging to the product $a_{11}a_{22}$, can, by the reasoning in no.~\XR{42}, be viewed as the first-order subdeterminant of the element $a_{22}$ in the first-order minor $A_{11}$, whose matrix is formed by deleting the first row and column in $\Delta$. We must therefore get $A_{\GInd{12}{12}}$ from $A_{11}$ in exactly the same way as we get $A_{11}$ from $\Delta$; that is, since the subdeterminant $A_{11}$ is represented by
\[
A_{11} = \begin{vmatrix} a_{22} & a_{23} & a_{24} & \ldots & a_{2n}\\ a_{32} & a_{33} & a_{34} & \ldots & a_{3n}\\ a_{42} & \hdotsfor{4}\\ \hdotsfor{5}\\ a_{n2} & a_{n3} & a_{n4} & & a_{nn} \end{vmatrix},
\]
we get the matrix of $A_{\GInd{12}{12}}$ from it by deleting the first row and column, that is, both the row and the column that intersect at the element $a_{22}$. The matrix is therefore
\[
A_{\GInd{12}{12}} = \begin{vmatrix} a_{33} & a_{34} & a_{35} & \ldots & a_{3n}\\ a_{43} & a_{44} & a_{45} & \ldots & a_{4n}\\ a_{53} & \hdotsfor{4}\\ \hdotsfor{5}\\ a_{n3} & a_{n4} & a_{n5} & \ldots & a_{nn} \end{vmatrix},
\]
a matrix we can plainly also get from $\Delta$ by leaving out the rows and columns at whose intersections the elements $a_{11}$, $a_{12}$ lie.\footnote{Translator's note: Read \ensuremath{a_{22}} for \ensuremath{a_{12}}. The first two rows and the first two columns are omitted.}

\Art{47}{47}{47. Computing the minor Air/ks}\textit{Computing the minor $A_{\GInd{ir}{ks}}$.} Now, to compute the second-order minor $A_{\GInd{ir}{ks}}$ in the general case, we first use cyclic interchange to move the elements $a_{ik}$ and $a_{rs}$ in the determinant $\Delta$ into the places of $a_{11}$ and $a_{22}$, in that order. Imagine next writing the resulting determinant $D$ in the elements $b_{ik}$, so that
\[
\FolioM{52}D = \begin{vmatrix} b_{11} & b_{12} & b_{13} & \ldots & b_{1n}\\ b_{21} & b_{22} & \hdotsfor{2} & b_{2n}\\ b_{31} & \hdotsfor{4}\\ \hdotsfor{5}\\ b_{n1} & \hdotsfor{3} & b_{nn} \end{vmatrix},
\]
with
\weq{I}{
\begin{cases}
b_{11} = a_{ik},\quad b_{12} = a_{is},\quad b_{13} = a_{i1}\ldots\\
b_{21} = a_{rk},\quad b_{22} = a_{rs},\quad b_{23} = a_{r1}\ldots\\
b_{31} = a_{1k},\ldots\ \text{and so on}.
\end{cases}
}
As we saw earlier (no.~\XR{20}), the two determinants $D$ and $\Delta$ still agree term by term, apart, in general, from the sign. By no.~\XR{22}, the sign has changed by the factor $(-1)^\nu$, where
\[
\nu = (ir) + (ks) + i + k + r + s,
\]
since substituting the values of $b_{ik}$ from (I) turns $D$ into $\Delta$ apart from this factor $(-1)^\nu$.

Now while the sum of the terms that have $b_{11}\,b_{22}$ as a factor in $D$ is given by
\weq{1}{\sum \overline{G} = b_{11}\ b_{22} \cdot B_{\GInd{12}{12}},}
the same terms, taken from the determinant $\Delta$, have the factors $a_{ik}\ a_{rs}$, and their sum is
\weq{2}{\sum G = a_{ik}\ a_{rs}\ A_{\GInd{ir}{ks}}.}
On the other hand,
\[
\sum G = (-1)^\nu \sum \overline{G},
\]
which gives the relation
\[
a_{ik}\ a_{rs}\ A_{\GInd{ir}{ks}} = (-1)^\nu\ b_{11}\ b_{22}\ B_{\GInd{12}{12}},
\]
or, since $a_{ik} = b_{11}$ and $a_{rs} = b_{22}$, we finally get:
\weq{3}{A_{\GInd{ir}{ks}} = (-1)^\nu\ B_{\GInd{12}{12}}, \quad \nu = (ir) + (ks) + i + k + r + s.}
As we saw above, the matrix of the minor $B_{\GInd{12}{12}}$ is formed by deleting the first and second rows and columns; but these are precisely the rows and columns that intersect at $a_{ik}$ and $a_{rs}$. Hence the theorem:
\begin{quote} \Folio{53}``To find the second-order subdeterminant $A_{\GInd{ir}{ks}}$ belonging to the product $a_{ik}\,a_{rs}$ in the determinant $\Delta$, delete the $i^{\mathrm{th}}$ and $r^{\mathrm{th}}$ rows and the $k^{\mathrm{th}}$ and $s^{\mathrm{th}}$ columns in $\Delta$ and multiply the determinant of the resulting matrix by $(-1)^\nu$, where $\nu=(ir)+(ks)+i+k+r+s$.'' \end{quote}

\Art{48}{48}{48. Computing the minor of order p}\textit{Computing the minor of order $p$.} In exactly the same way we can show that the matrix of the minor of order $p$ of $\Delta$ belonging to the product
\[
a_{i_1 k_1}\, a_{i_2 k_2}\, a_{i_3 k_3} \dots a_{i_p k_p}
\]
is formed by deleting the $p$ rows and columns that intersect at these elements. The determinant whose matrix is made up of the remaining columns and rows gives the minor of order $p$ once we multiply it by $(-1)^\nu$, where by no.~\XR{23}
\[
\nu = (i_1\,i_2\,i_3 \cdots i_p) + (k_1\,k_2 \cdots k_p) + \sum_1^p i_\varrho + \sum_1^p k_\varrho.
\]

\textit{Example.} The fourth-order minor belonging to the product $a_{62}\,a_{53}\,a_{14}\,a_{31}$ in
\[
\Delta = \begin{vmatrix}
a_{11} & a_{12} & a_{13} & a_{14} & a_{15} & a_{16} \\
a_{21} & a_{22} & a_{23} & a_{24} & a_{25} & a_{26} \\
a_{31} & a_{32} & a_{33} & a_{34} & a_{35} & a_{36} \\
a_{41} & a_{42} & a_{43} & a_{44} & a_{45} & a_{46} \\
a_{51} & a_{52} & a_{53} & a_{54} & a_{55} & a_{56} \\
a_{61} & a_{62} & a_{63} & a_{64} & a_{65} & a_{66}
\end{vmatrix}
\]
is given by
\[
A_{\GInd{6513}{2341}} = (-1)^\nu \begin{vmatrix} a_{25} & a_{26} \\ a_{45} & a_{46} \end{vmatrix},
\]
where
\[
\begin{aligned}
\nu &= (6513)+(2341)+(6+5+1+3)+(2+3+4+1) \\
    &= 5+3+15+10 = 33,
\end{aligned}
\]
so that
\[
A_{\GInd{6513}{2341}} = -\left(a_{25}\,a_{46} - a_{45}\,a_{26}\right).
\]

\Art{49}{49}{49. The corresponding determinant of the second-order minor}\textit{The corresponding determinant of the second-order minor.} We found the matrix of the minor $A_{\GInd{ir}{ks}}$ by deleting the pair of columns and the pair of rows that intersect at the elements $a_{ik}$ and $a_{rs}$. But the same rows and columns also intersect at two other elements, namely $a_{is}$ and $a_{rk}$. The
\Folio{54}product of these two therefore has a minor $A_{\GInd{ir}{sk}}$ that has the same matrix. But while the subdeterminant $A_{\GInd{ir}{ks}}$ contains the factor $(-1)^\nu$, where
\[
\nu = (ir)+(ks)+i+r+k+s,
\]
the minor $A_{\GInd{ir}{sk}}$ is multiplied by $(-1)^{\bar\nu}$, where
\[
\bar\nu = (ir)+(sk)+i+r+s+k.
\]
The two quantities $\nu$ and $\bar\nu$ necessarily differ by one unit and only one, that is, we have the relation
\[
\bar\nu = \nu \pm 1,
\]
or
\[
(-1)^{\bar\nu} = -(-1)^\nu.
\]
It follows that the two minors found in this way differ only in sign, that is,
\[
A_{\GInd{ir}{ks}} = -A_{\GInd{ir}{sk}}.
\]
All the terms of the determinant $\Delta$ that have as factors terms of these two minors represented by the same matrix are therefore given by the expression\footnote{Translator's note: In the second row of the large determinant read $a_{22}$ for $a_{32}$, and in the row that begins with $a_{i+1,1}$ read $a_{i+1,2}$ for the second $a_{i+1,1}$. Suppressing rows and columns does not change the indices of the entries that remain.}:
\weq{$A$}{
\begin{aligned}
& a_{ik}\,a_{rs}\,A_{\GInd{ir}{ks}} + a_{is}\,a_{rk}\,A_{\GInd{ir}{sk}}
= \left(a_{ik}\,a_{rs} - a_{is}\,a_{rk}\right) A_{\GInd{ir}{ks}} \\
&= (-1)^\nu \begin{vmatrix} a_{ik} & a_{is} \\ a_{rk} & a_{rs} \end{vmatrix} \cdot
\begin{vmatrix}
a_{11} & a_{12} & \ldots & a_{1,k-1} & a_{1,k+1} & \ldots & a_{1,s-1} & a_{1,s+1} & \ldots & a_{1n} \\
a_{21} & a_{32} & \ldots & a_{2,k-1} & a_{2,k+1} & \ldots & a_{2,s-1} & a_{2,s+1} & \ldots & a_{2n} \\
a_{31} & \hdotsfor{9} \\
\hdotsfor{10} \\
a_{i-1,1} & a_{i-1,2} & \hdotsfor{7} & a_{i-1,n} \\
a_{i+1,1} & a_{i+1,1} & \hdotsfor{7} & a_{i+1,n} \\
\hdotsfor{10} \\
a_{r-1,1} & a_{r-1,2} & \hdotsfor{7} & a_{r-1,n} \\
a_{r+1,1} & a_{r+1,2} & \hdotsfor{7} & a_{r+1,n} \\
\hdotsfor{10} \\
a_{n1} & a_{n2} & a_{n3} & \hdotsfor{6} & a_{nn}
\end{vmatrix}.
\end{aligned}
}
If here $i<r$, $k<s$—an assumption we can always make and which, as we see, I have also made tacitly in the second matrix of relation $(A)$—then in both matrices the rows and columns are well ordered: in the first by assumption, in the second a priori, since it comes from the well\Folio{55}ordered matrix of $\Delta$ simply by deleting two rows and columns. In this case $\nu$ reduces to the sum of the indices alone, that is,
\[
\nu = i+r+k+s,
\]
and we now call the determinant
\[
(-1)^\nu \begin{vmatrix} a_{ik} & a_{is} \\ a_{rk} & a_{rs} \end{vmatrix}
\]
the \textit{\Example{11}corresponding determinant} for the determinant represented by the matrix of $A_{\GInd{ir}{ks}}$.

\Art{50}{50}{50. The corresponding determinant of the third-order minor}\textit{The corresponding determinant of the third-order minor.} We found the matrix of the third-order minor $A_{\GInd{irl}{ksm}}$ from the matrix of $\Delta$ by deleting the three rows and three columns that intersect at the elements $a_{ik}\, a_{rs}\,a_{lm}$. But we arrive at exactly the same matrix if we find the minors belonging to any of the products that result from $a_{ik}\cdot a_{rs}\cdot a_{lm}$ by interchanging the first indices or, just as well, the second indices, that is, to the five further products:
\[
a_{ik}\,a_{ls}\,a_{rm}\,,\quad a_{rk}\,a_{is}\,a_{lm}\,,\quad a_{rk}\,a_{ls}\,a_{im}\,,\quad
a_{lk}\,a_{is}\,a_{rm}\,,\quad a_{lk}\,a_{rs}\,a_{im};
\]
for they contain no indices other than the $i,\,r,\,l,\,k,\,s,\,m$ already occurring in $a_{ik}\,a_{rs}\,a_{lm}$, so that in forming the matrix of each minor we always delete the same rows and columns from $\Delta$. The matrix of $A_{\GInd{irl}{ksm}}$ is thus also the matrix of the minors that arise from $A_{\GInd{irl}{ksm}}$ by permuting, say, the first indices, namely:
\[
A_{\GInd{ilr}{ksm}}\,,\quad A_{\GInd{ril}{ksm}}\,,\quad A_{\GInd{rli}{ksm}}\,,\quad
A_{\GInd{lir}{ksm}}\,,\quad A_{\GInd{lri}{ksm}}.
\]
Now while the minor $A_{\GInd{irl}{ksm}}$ has the factor $(-1)^\nu$, where
\[
\nu = (irl)+(ksm)+(i+r+l)+(k+s+m),
\]
the sign of the other minors must vary precisely because of the permutation of the indices $(irl)$; that is, the relations
\[
A_{\GInd{irl}{ksm}} = -A_{\GInd{ilr}{ksm}} = -A_{\GInd{ril}{ksm}} =
+A_{\GInd{rli}{ksm}} = +A_{\GInd{lir}{ksm}} = -A_{\GInd{lri}{ksm}}
\]
must hold. The sum of all the terms that have a term of any one of these six minors as a factor is therefore given by the expression\footnote{Translator's note: In the first row of the large determinant below read $a_{12}$ for $a_{22}$: this is the entry in row 1 and column 2.}:
\begin{gather*}
\FolioM{56}\begin{aligned}
A_{\GInd{irl}{ksm}} \cdot \bigl( & a_{ik}\,a_{rs}\,a_{lm} - a_{ik}\,a_{ls}\,a_{rm} - a_{rk}\,a_{is}\,a_{lm} + a_{rk}\,a_{ls}\,a_{im}\\
& + a_{lk}\,a_{is}\,a_{rm} - a_{lk}\,a_{rs}\,a_{im} \bigr)
\end{aligned}\\
\setlength{\arraycolsep}{3pt}
= (-1)^\nu \begin{vmatrix} a_{ik} & a_{is} & a_{im} \\ a_{rk} & a_{rs} & a_{rm} \\ a_{lk} & a_{ls} & a_{lm} \end{vmatrix} \cdot
\setlength{\arraycolsep}{1.7pt}
\begin{vmatrix}
a_{11} & a_{22} & \ldots & a_{1,k-1} & a_{1,k+1} & \ldots & a_{1,s-1} & a_{1,s+1} & \ldots & a_{1,m-1} & a_{1,m+1} & \ldots & a_{1n} \\
\hdotsfor{13} \\
a_{i-1,1} & a_{i-1,2} & \hdotsfor{10} & a_{i-1,n} \\
a_{i+1,1} & a_{i+1,2} & \hdotsfor{10} & a_{i+1,n} \\
\hdotsfor{13} \\
a_{r-1,1} & a_{r-1,2} & \hdotsfor{10} & a_{r-1,n} \\
a_{r+1,1} & a_{r+1,2} & \hdotsfor{10} & a_{r+1,n} \\
\hdotsfor{13} \\
a_{l-1,1} & a_{l-1,2} & \hdotsfor{10} & a_{l-1,n} \\
a_{l+1,1} & a_{l+1,2} & \hdotsfor{10} & a_{l+1,n} \\
\hdotsfor{13} \\
a_{n1} & a_{n2} & \hdotsfor{4} & a_{n,s-1} & a_{n,s+1} & \hdotsfor{4} & a_{nn}
\end{vmatrix}.
\end{gather*}
If here again $i<r<l$, and $k<s<m$, the exponent $\nu$ reduces here too to the sum of the indices, so that
\[
\nu = i+r+l+k+s+m,
\]
and the determinant
\[
(-1)^\nu \begin{vmatrix} a_{ik} & a_{is} & a_{im} \\ a_{rk} & a_{rs} & a_{rm} \\
a_{lk} & a_{ls} & a_{lm} \end{vmatrix}
\]
is then called the \textit{corresponding determinant} for the determinant represented by the matrix of $A_{\GInd{irl}{ksm}}$.

\Art{51}{51}{51. The corresponding determinant of the minor of order p}\textit{The corresponding determinant of the minor of order $p$.} The two preceding special cases of corresponding determinants show that their matrix is formed precisely by the elements at which the rows and columns deleted in forming the associated second- or third-order minor intersect. We can therefore extend the definition of a corresponding determinant as follows. If we pick out any $\varrho$ rows and $\varrho$ columns from the matrix of a determinant $\Delta$, we get two smaller determinants: 1) the one whose matrix consists of all the elements at which the $\varrho$ columns and $\varrho$ rows intersect; 2) the one made up of the elements left in $\Delta$. The first has $\varrho$ rows and $\varrho$ columns, the second $\sigma$ rows and $\sigma$ columns, so
\Folio{57}that $\varrho + \sigma = n$. If we form the product of the two determinants by multiplying the sum of the terms of one by the sum of the terms of the other, it gives, apart from the sign, all the terms of the original determinant that have terms from both the first and the second determinants as factors. If the rows and columns in the two determinants are well ordered, and we multiply one of the determinants by the appropriate power $(-1)^{\nu}$ so that their product gives the terms in question of the original determinant \textit{including their signs}, then we call the two determinants with $\varrho^2$ and $\sigma^2$ elements \textit{corresponding determinants}. For the exponent $\nu$ we may take the sum of all the indices of the diagonal elements of either determinant.

If we characterize the determinant $\Delta^{(\sigma)}$, whose matrix consists of the elements $a_{ik}$ left after deleting the $\varrho$ columns and rows, by the elements on its diagonal, thus setting
\[
\Delta^{(\sigma)} = + (a_{i_1 k_1}\, a_{i_2 k_2} \cdots a_{i_\sigma k_\sigma}),
\]
then the corresponding determinant $\Delta^{(\varrho)}$, including its sign, is given by
\[
A_{\GInd{i_1 i_2 \cdots i_\sigma }{ k_1 k_2 \cdots k_\sigma}},
\]
so that
\begin{gather*}
\Delta^{(\varrho)} = A_{\GInd{i_1 i_2 \cdots i_\sigma }{ k_1 k_2 \cdots k_\sigma}} = (-1)^{\nu} (a_{i'_1 k'_1}\, a_{i'_2 k'_2} \cdots a_{i'_\varrho k'_\varrho}),\\
\nu = \sum_1^\sigma i_\mu + \sum_1^\sigma k_\mu,
\end{gather*}
and
\[
\varrho + \sigma = n.
\]

\Art{52}{52}{52. Example}\textit{Example} 1. Let the given determinant be
\[
\Delta = \begin{vmatrix} a_{11} & a_{12} & a_{13} & x_1 \\ a_{21} & a_{22} & a_{23} & x_2 \\ a_{31} & a_{32} & a_{33} & x_3 \\ x_1 & x_2 & x_3 & 0 \end{vmatrix}.
\]
If we expand the determinant into the sum of its 24 terms, terms with $x_1^2$, $x_2^2$, $x_3^2$ will appear. If all we want to know are the coefficients of $x_1^2$, $x_2^2$, $x_3^2$, the method given in no.~\XR{49} gives them to us more quickly. By that method the terms with $x_1^2$ are contained in
\[
\FolioM{58}(-1)^{\nu_1} b_{14}\, b_{41} \cdot B_{\GInd{14 }{ 41}} = (-1)^{\nu_1} x_1^2 \begin{vmatrix} a_{22} & a_{23} \\ a_{32} & a_{33} \end{vmatrix},
\]
where
\[
\nu_1 = (14) + (41) + 1 + 4 + 4 + 1 = 11;
\]
so the coefficient of $x_1^2$
\[
= - (a_{22} a_{33} - a_{32} a_{23}).
\]
The terms containing $x_2^2$ and $x_3^2$ are given by
\begin{gather*}
(-1)^{\nu_2} b_{24}\, b_{42} \cdot B_{\GInd{24 }{ 42}} = (-1)^{\nu_2} x_2^2 \begin{vmatrix} a_{11} & a_{13} \\ a_{31} & a_{33} \end{vmatrix},\\
\nu_2 = (24) + (42) + 2 + 4 + 4 + 2 = 13,\\
(-1)^{\nu_3} b_{34}\, b_{43} \cdot B_{\GInd{34 }{ 43}} = (-1)^{\nu_3} x_3^2 \begin{vmatrix} a_{11} & a_{12} \\ a_{21} & a_{22} \end{vmatrix},\\
\nu_3 = (34) + (43) + 3 + 4 + 4 + 3 = 15.
\end{gather*}
Hence the coefficient of $x_2^2$ is
\[
- (a_{11} a_{33} - a_{31} a_{13}),
\]
and the coefficient of $x_3^2$ is
\[
- (a_{11} a_{22} - a_{21} a_{12}).
\]

\textit{Example} 2. Let the given determinant be:
\[
\Delta = \begin{vmatrix}
a_1 & a_2 & a_3 & +\lambda^3 & 0 \\
b_1 & b_2 & b_3 & -3\lambda^2 & +\lambda^3 \\
c_1 & c_2 & c_3 & +3\lambda & -3\lambda^2 \\
d_1 & d_2 & d_3 & -1 & +3\lambda \\
e_1 & e_2 & e_3 & 0 & -1
\end{vmatrix}.
\]
We find the corresponding determinants for the second-order minors
\GTag{1)}{
\Delta_1^{(2)} = \begin{vmatrix} b_1 & b_2 & b_3 \\ c_1 & c_2 & c_3 \\ d_1 & d_2 & d_3 \end{vmatrix} = + (bcd)
}
and
\[
\Delta_2^{(2)} = \begin{vmatrix} c_1 & c_2 & c_3 \\ d_1 & d_2 & d_3 \\ e_1 & e_2 & e_3 \end{vmatrix} = + (cde).
\]
The corresponding determinant for $\Delta_1^{(2)}$ is
\begin{gather*}
A_{\GInd{234 }{ 123}} = \Delta_1^{(3)} = (-1)^{\nu_1} \begin{vmatrix} \lambda^3 & 0 \\ 0 & -1 \end{vmatrix},\\
= + \lambda^3,
\end{gather*}
with
\[
\nu_1 = 2 + 3 + 4 + 1 + 2 + 3 = 15,
\]
\Folio{59}or, again,
\[
\nu_1 = 1 + 5 + 4 + 5 = 15.
\]
The corresponding determinant for $\Delta_2^{(2)}$ is
\begin{gather*}
A_{\GInd{345 }{ 123}} = \Delta_2^{(3)} = (-1)^{\nu_2} \begin{vmatrix} \lambda^3 & 0 \\ -3\lambda^2 & +\lambda^3 \end{vmatrix},\\
= \lambda^6,
\end{gather*}
with
\[
\nu_2 = 3 + 4 + 5 + 1 + 2 + 3 = 18,
\]
or, again,
\[
\nu_2 = 1 + 2 + 4 + 5 = 12.
\]

\SecMark{Expansion of the determinant into a sum of products of corresponding determinants}\GSec{5}{Expansion of the determinant into a sum of products of corresponding determinants.}

\Art{53}{53}{53. Sum of products of minors of order (n-2) and their corresponding determinants Air / ks}\textit{Sum of products of minors of order $(n-2)$ and their corresponding determinants $A_{\GInd{ir }{ ks}}$.} In nos.~\XR{28} and \XR{29} we already gave expansions of the determinant by first-order minors and found, as one of them:
\weq{1}{
\Delta = a_{11} A_{11} + a_{12} A_{12} + \cdots a_{1n} A_{1n}.
}
Now the quantities $A_{1,k}$ are themselves determinants, and we can expand them, just like the determinant $\Delta$, by their first minors, that is, by the second minors of the original determinant. We then have:
\weq{2}{
\left\{\begin{aligned}
A_{11} &= a_{22} A_{\GInd{12}{12}} + a_{23} A_{\GInd{12}{13}} + \cdots\cdots a_{2n} A_{\GInd{12}{1n}} \\
A_{12} &= a_{21} A_{\GInd{12}{21}} + a_{23} A_{\GInd{12}{23}} + \cdots\cdots a_{2n} A_{\GInd{12}{2n}} \\
A_{13} &= a_{21} A_{\GInd{12}{31}} + a_{22} A_{\GInd{12}{32}} + a_{24} A_{\GInd{12}{34}} \cdots a_{2n} A_{\GInd{12}{3n}} \\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots \\
A_{1k} &= a_{21} A_{\GInd{12}{k1}} + \cdots a_{2,k-1} A_{\GInd{12}{k,k-1}} + a_{2,k+1} A_{\GInd{12}{k,k+1}} + \cdots a_{2n} A_{\GInd{12}{kn}} \ \text{etc.}
\end{aligned}\right.
}
Substituting the expansions we have found for the minors $A_{1k}$ in equation (1), we get:
\weq{3}{
\begin{aligned}
\Delta = a_{11} a_{22} A_{\GInd{12}{12}} &+ a_{11} a_{23} A_{\GInd{12}{13}} + \cdots + a_{11} a_{2n} A_{\GInd{12}{1n}} \\
{}+ a_{12} a_{21} A_{\GInd{12}{21}} &+ a_{12} a_{23} A_{\GInd{12}{23}} + \cdots \\
\cdots + a_{1k} a_{21} A_{\GInd{12}{k1}} \cdots\cdots &+ a_{1n} a_{2n-1} A_{\GInd{12}{n,n-1}}.
\end{aligned}
}
\Folio{60}If we ask which elements enter as factors of the second-order minors in this expansion, we see that they are distinguished by having 1 and 2 as their first indices, while their second indices include all the pairs from the $n$ numbers $1\,2\cdots$ through $n$, each represented twice, once as the combination $(ik)$ and once as the combination $(ki)$. If we therefore group the terms $a_{2k}$ in pairs in the sum
\weq{4}{
\Delta = \sum_{\substack{i=1\\k=1}}^{\substack{i=n\\k=n}} a_{1i}\, a_{2k}\, A_{\GInd{12}{ik}},
}
where
\[
i \gtrless k,
\]
choosing pairs in which one term has the elements $a_{1i}\, a_{2k}$ and the other the elements $a_{1k}\, a_{2i}$ as factors, then, since
\[
A_{\GInd{12}{ik}} = - A_{\GInd{12}{ki}} \quad \text{(cf. no.~\XR{49})},
\]
we can write equation (4) as:\footnote{Translator's note: The terms being paired are the full summands in (4), of which \ensuremath{a_{2k}} is only a factor. The restriction to \ensuremath{k>i} applies only after pairing, in (5).}
\weq{5}{
\Delta = \sum (a_{1i} a_{2k} - a_{1k} a_{2i}) A_{\GInd{12}{ik}} = \sum_{\substack{i=1\\k=2}}^{\substack{k=n\\i=n-1}} \begin{vmatrix} a_{1i} & a_{2i} \\ a_{1k} & a_{2k} \end{vmatrix} \cdot A_{\GInd{12}{ik}}, \quad k > i.
}
But this representation of the determinant $\Delta$ is nothing other than an expansion of it as a sum of products of two minors each. The first set of minors comes from the matrix
\weq{$A$}{
\begin{vmatrix} a_{11} & a_{12} & \ldots & a_{1n} \\ a_{21} & a_{22} & \ldots & a_{2n} \end{vmatrix};
}
the second consists of the determinants corresponding to these, whose value, \textit{including} the sign $(-1)^{\nu}$, is given by $A_{\GInd{12}{ik}}$, so that
\[
A_{\GInd{12}{ik}} = (-1)^{\nu} (a_{3\varrho_1}\, a_{4\varrho_2} \cdots a_{n\varrho_{n-2}}),
\]
where
\[
\varrho_1 < \varrho_2 \cdots < \varrho_{n-2},
\]
with the indices distinct from $i$ and $k$, and
\[
\nu = 1 + 2 + i + k \ \text{holds}.
\]
The sum of all the products of such pairs of corresponding determinants gives $\Delta$.

\NextFolio{61}\Art{54}{54}{54. Expansion into a sum of products of minors of order (n-3) and their corresponding determinants}\textit{Expansion into a sum of products of minors of order $(n-3)$ and their corresponding determinants.} In just the same way, we can expand $\Delta$ into a sum of products in which one factor is a determinant of the three-row matrix
\[
\begin{vmatrix}
a_{11} & a_{12} & \ldots & a_{1n} \\
a_{21} & a_{22} & \ldots & a_{2n} \\
a_{31} & a_{32} & \ldots & a_{3n}
\end{vmatrix}
\]
and the other is the corresponding determinant\footnote{Translator's note: The ordering condition should end at \ensuremath{\varrho_{n-3}}, not \ensuremath{\varrho_3}, since deleting three columns leaves \ensuremath{n-3} column indices.}
\[
A_{\GInd{1\ 2\ 3}{ i\ k\ r}} = (-1)^{\nu}\left(a_{4\varrho_1}\, a_{5\varrho_2}\cdots a_{n\varrho_{n-3}}\right), \quad \varrho_1 < \varrho_2 \cdots < \varrho_3,
\]
with the indices distinct from $i$, $k$, $r$,
\begin{equation*}
\tag*{and with} \nu = 1+2+3+i+k+r.
\end{equation*}
To do this we replace the second-order minors in equation (3) with their expansions by third-order minors:
\[
A_{\GInd{1\ 2}{ i\ k}} = a_{31}A_{\GInd{1\ 2\ 3}{ i\ k\ 1}} + a_{32}A_{\GInd{1\ 2\ 3}{ i\ k\ 2}} + \cdots.
\]
The only triples of elements that then occur in the sum as factors of the third-order minors are those that have 1) 1, 2, 3 as their first indices and 2) some triple of the numbers $(1\,2\cdots n)$ as their second indices. Each such combination of three occurs six times, according to the number of permutations that three indices can form. If we again group the terms of the expansion of $\Delta$ in sixes that belong together, then, using the results in no.~\XR{50}, we get:\footnote{Translator's note: The first sum below should run over \ensuremath{1\le i<k<r\le n}. Once the six terms have been grouped, a permutation of the three indices multiplies both factors by the same sign. Summing the grouped expression over ordered triples would therefore count each product six times.}
\begin{gather*}
\Delta = \sum_{\substack{i=1\\ k=1\\ r=1}}^{\substack{i=n\\ k=n\\ r=n}} \bigl(a_{1i}a_{2k}a_{3r} - a_{1i}a_{2r}a_{3k} - a_{1k}a_{2i}a_{3r} + a_{1k}a_{2r}a_{3i}
+ a_{1r}a_{2i}a_{3k} - a_{1r}a_{2k}a_{3i}\bigr)A_{\GInd{1\ 2\ 3}{ i\ k\ r}}\\
= \sum \begin{vmatrix}
a_{1i} & a_{2i} & a_{3i} \\
a_{1k} & a_{2k} & a_{3k} \\
a_{1r} & a_{2r} & a_{3r}
\end{vmatrix} \cdot A_{\GInd{1\ 2\ 3}{ i\ k\ r}},
\end{gather*}
as claimed above.

\Art{55}{55}{55. General case}\textit{General case.} Thus any determinant $\Delta$ can be expanded into a sum of products whose factors are subdeterminants of any degree. Take a matrix of
\Folio{62}$p$ rows—or, if you like, of $p$ columns—and form from it the $\binom{n}{p}$ determinants of degree $p$:
\[
\Delta^{(p)} = \left(a_{i_1k_1}\, a_{i_2k_2}\, a_{i_3k_3}\cdots a_{i_pk_p}\right);
\]
for each of these find the corresponding determinant of degree $(n-p)$:
\[
\Delta^{(n-p)} = A_{\GInd{i_1\,i_2\cdots i_p}{ k_1\,k_2\cdots k_p}} = (-1)^{\nu}\left(a_{i_{p+1},\,k_{p+1}},\, a_{i_{p+2},\,k_{p+2}}\cdots a_{i_n,\,k_n}\right),
\]
where
\[
\nu = \sum_1^p i_\varrho + \sum_1^p k_\varrho.
\]
The sum of all the products of pairs of corresponding determinants gives the original determinant $\Delta$. So we have:
\[
\Delta = \sum \left(a_{i_1k_1}\, a_{i_2k_2}\cdots a_{i_pk_p}\right) \cdot A_{\GInd{i_1\,i_2\cdots i_p}{ k_1\,k_2\cdots k_p}}.
\]
Laplace was the first to give this expansion of $\Delta$ in products of its minors. (Recherches sur le calcul intégral et sur le système du monde, 1772, p. 304.)

\Art{56}{56}{56. Using Laplace's theorem to form relations between subdeterminants}\textit{Using Laplace's theorem to form relations between subdeterminants.} In no. 32 we set up relations that hold between the elements of a row or column and subdeterminants of order $1$, or, as we can now also put it, between minors of order $(n-1)$ and their corresponding determinants. The method we used there was to add to the matrix $(A)$ in no.~\XR{28}, or to one like it, a row that already occurred in the matrix, and to expand the resulting determinant by the elements of that row. Laplace's theorem now lets us form relations between minors of any degree in the same way. Take any matrix $(B)$ with $p$ rows and $n$ columns and extend it to a matrix with $n$ rows and $n$ columns by adding $n-p$ rows, at least one of which already occurs in the matrix $(B)$ itself. The determinant represented by this new matrix vanishes because of the equal rows. If we therefore expand it into a sum of products whose factors are, say, the $\binom{n}{n-p}$ determinants of the added matrix and their corresponding determinants, we get a relation between
\Folio{63}minors of orders $p$ and $n-p$ of any determinant $\Delta$ whose matrix contains the matrix $(B)$ just mentioned.

\Art{57}{57}{57. Example}\textit{Example} 1. Let the given five-rowed determinant be:
\[
\Delta = \begin{vmatrix}
\alpha_1 & \beta_1 & \gamma_1 & \delta_1 & \varepsilon_1 \\
\alpha_2 & \beta_2 & \gamma_2 & \delta_2 & \varepsilon_2 \\
\alpha_3 & \beta_3 & \gamma_3 & \delta_3 & \varepsilon_3 \\
\alpha_4 & \beta_4 & \gamma_4 & \delta_4 & \varepsilon_4 \\
\alpha_5 & \beta_5 & \gamma_5 & \delta_5 & \varepsilon_5
\end{vmatrix} .
\]
We get a relation between its second- and third-order minors if, for example, we extend the matrix of the second, third, and fourth rows with the matrix of the first and second rows to make a new matrix
\[
\Delta' = \begin{vmatrix}
\alpha_1 & \beta_1 & \gamma_1 & \delta_1 & \varepsilon_1 \\
\alpha_2 & \beta_2 & \gamma_2 & \delta_2 & \varepsilon_2 \\
\alpha_2 & \beta_2 & \gamma_2 & \delta_2 & \varepsilon_2 \\
\alpha_3 & \beta_3 & \gamma_3 & \delta_3 & \varepsilon_3 \\
\alpha_4 & \beta_4 & \gamma_4 & \delta_4 & \varepsilon_4
\end{vmatrix};
\]
the determinant $\Delta'$ it represents is zero because the second and third rows are equal. We can now once again compare it with the determinant
\[
D = \left(b_{11}\ b_{22}\ b_{33}\ b_{44}\ b_{55}\right),
\]
expand the latter by the determinants of the first two rows, that is, by the determinants of the matrix
\weq{$C$}{
\begin{vmatrix}
b_{11} & b_{12} & b_{13} & b_{14} & b_{15} \\
b_{21} & b_{22} & b_{23} & b_{24} & b_{25}
\end{vmatrix},
}
and then replace the elements $b_{ik}$ in the expansion with the corresponding elements in $\Delta'$. If we denote the ten determinants of the matrix $(C)$ by
\[
(b_1b_2)_{12},\ (b_1b_2)_{13},\ (b_1b_2)_{14},\ (b_1b_2)_{15},\ (b_1b_2)_{23},\ (b_1b_2)_{24}\cdots (b_1b_2)_{45},
\]
the expansion is given by
\[
D = \sum_{\substack{i=1\\ k=2}}^{\substack{k=5\\ i=4}} (b_1b_2)_{ik}\cdot B_{\GInd{1\ 2}{ i\ k}};
\]
here
\[
B_{\GInd{1\ 2}{ i\ k}} = (-1)^{\nu_{ik}}\left(b_{3\varrho_1}\, b_{4\varrho_2}\, b_{5\varrho_3}\right),
\]
\Folio{64}where
\[
\begin{aligned}
&1)\quad \nu_{ik} = 1+2+i+k = 3+i+k,\\
&2)\quad \varrho_1,\ \varrho_2,\ \varrho_3 \gtrless i \text{ or } k,\\
&3)\quad \varrho_1 < \varrho_2 < \varrho_3.
\end{aligned}
\]
So we get:
\[
\begin{aligned}
D = {}& (-1)^{3+3}(b_1b_2)_{12}(b_{33}b_{44}b_{55}) + (-1)^{3+4}(b_1b_2)_{13}(b_{32}b_{44}b_{55}) \\
& + (-1)^{3+5}(b_1b_2)_{14}(b_{32}b_{43}b_{55}) + (-1)^{3+6}(b_1b_2)_{15}(b_{32}b_{43}b_{54}) \\
& + (-1)^{3+5}(b_1b_2)_{23}(b_{31}b_{44}b_{55}) + (-1)^{3+6}(b_1b_2)_{24}(b_{31}b_{43}b_{55}) \\
& + (-1)^{3+7}(b_1b_2)_{25}(b_{31}b_{43}b_{54}) + (-1)^{3+7}(b_1b_2)_{34}(b_{31}b_{42}b_{55}) \\
& + (-1)^{3+8}(b_1b_2)_{35}(b_{31}b_{42}b_{54}) + (-1)^{3+9}(b_1b_2)_{45}(b_{31}b_{42}b_{53}) .
\end{aligned}
\]
If we replace the values of $b_{ik}$ here with the corresponding elements in $\Delta'$, we get:
\[
\begin{aligned}
0 = {}& (\alpha_1\beta_2)(\gamma_2\delta_3\varepsilon_4) - (\alpha_1\gamma_2)(\beta_2\delta_3\varepsilon_4) + (\alpha_1\delta_2)(\beta_2\gamma_3\varepsilon_4) - (\alpha_1\varepsilon_2)(\beta_2\gamma_3\delta_4) \\
& + (\beta_1\gamma_2)(\alpha_2\delta_3\varepsilon_4) - (\beta_1\delta_2)(\alpha_2\gamma_3\varepsilon_4) + (\beta_1\varepsilon_2)(\alpha_2\gamma_3\delta_4) \\
& + (\gamma_1\delta_2)(\alpha_2\beta_3\varepsilon_4) - (\gamma_1\varepsilon_2)(\alpha_2\beta_3\delta_4) \\
& + (\delta_1\varepsilon_2)(\alpha_2\beta_3\gamma_4) .
\end{aligned}
\]

\Art{58}{58}{58. Example}\textit{Example} 2. Expanding the four-rowed determinant
\[
D = \begin{vmatrix}
b_{11} & b_{12} & b_{13} & b_{14} \\
b_{21} & b_{22} & b_{23} & b_{24} \\
b_{31} & b_{32} & b_{33} & b_{34} \\
b_{41} & b_{42} & b_{43} & b_{44}
\end{vmatrix}
\]
by two-rowed subdeterminants gives:
\[
\begin{aligned}
D = {}& \sum (b_1b_2)_{ik}B_{\GInd{1\,2}{ i\,k}} \\
= {}& (-1)^{3+3}(b_1b_2)_{12}(b_3b_4)_{34} + (-1)^{3+4}(b_1b_2)_{13}(b_3b_4)_{24} \\
& + (-1)^{3+5}(b_1b_2)_{14}(b_3b_4)_{23} + (-1)^{3+5}(b_1b_2)_{23}(b_3b_4)_{14} \\
& + (-1)^{3+6}(b_1b_2)_{24}(b_3b_4)_{13} + (-1)^{3+7}(b_1b_2)_{34}(b_3b_4)_{12} .
\end{aligned}
\]
If we now put
\[
b_{1i} = b_{3i} = a_i, \quad b_{2i} = b_{4i} = b_i,
\]
then $D$ has two pairs of equal rows and becomes
\begin{gather*}
\Delta = \begin{vmatrix}
a_1 & a_2 & a_3 & a_4 \\
b_1 & b_2 & b_3 & b_4 \\
a_1 & a_2 & a_3 & a_4 \\
b_1 & b_2 & b_3 & b_4
\end{vmatrix}
\begin{aligned}
&= (ab)_{12}(ab)_{34} - (ab)_{13}(ab)_{24} + (ab)_{14}(ab)_{23}\\
&\quad + (ab)_{23}(ab)_{14} - (ab)_{24}(ab)_{13} + (ab)_{34}(ab)_{12}
\end{aligned}\\
= 2\left\{(ab)_{12}(ab)_{34} - (ab)_{13}(ab)_{24} + (ab)_{14}(ab)_{23}\right\} = 0 .
\end{gather*}
\Folio{65}If, for brevity, we now denote $(-1)^\nu (ab)_{ik}$ by $p_{ik}$, the matrix $\Delta$ gives the relation:
\[
p_{12}p_{34} + p_{13}p_{42} + p_{14}p_{23} = 0.
\]
It is formed from its first term $p_{12}p_{34}$ by cyclically interchanging the 3 indices 2, 3, 4.

\Art{59}{59}{59. Computing the value of a determinant by Laplace's expansion}\textit{Computing the value of a determinant by Laplace's expansion.} \textit{Example} 1. Using this expansion of $\Delta$, let us first compute once more the value of the determinant (6) in no.~\XR{15}:
\[
\begin{aligned}
\Delta &= \begin{vmatrix} 3 & 1 & 1 & 2 \\ 1 & 5 & 0 & 3 \\ 2 & -2 & 1 & 6 \\ 0 & 4 & -5 & 3 \end{vmatrix}
= \begin{vmatrix} 3 & 1 \\ 1 & 5 \end{vmatrix} \cdot \begin{vmatrix} 1 & 6 \\ -5 & 3 \end{vmatrix}
- \begin{vmatrix} 3 & 1 \\ 1 & 0 \end{vmatrix} \cdot \begin{vmatrix} -2 & 6 \\ 4 & 3 \end{vmatrix}\\
&\quad + \begin{vmatrix} 3 & 2 \\ 1 & 3 \end{vmatrix} \cdot \begin{vmatrix} -2 & 1 \\ 4 & -5 \end{vmatrix}
+ \begin{vmatrix} 1 & 1 \\ 5 & 0 \end{vmatrix} \cdot \begin{vmatrix} 2 & 6 \\ 0 & 3 \end{vmatrix}
- \begin{vmatrix} 1 & 2 \\ 5 & 3 \end{vmatrix} \cdot \begin{vmatrix} 2 & 1 \\ 0 & -5 \end{vmatrix}
+ \begin{vmatrix} 1 & 2 \\ 0 & 3 \end{vmatrix} \cdot \begin{vmatrix} 2 & -2 \\ 0 & 4 \end{vmatrix}\\
&= (15-1)(3+30) - (0-1)(-6-24) + (9-2)(10-4)\\
&\quad + (0-5)(6-0) - (3-10)(-10-0) + (3-0)(8-0)\\
&= 14\cdot 33 - 30 + 42 - 30 - 70 + 24 = 398.
\end{aligned}
\]

\Art{60}{60}{60. Example}\textit{Example} 2. Laplace's method offers real advantages in computing the value of a determinant when the matrix of the determinant contains a fairly large number of elements that are zero. Chief among such cases is the one in which the elements at the intersections of $p$ columns and $q$ rows vanish. By interchanging rows with rows and columns with columns, we can then arrange the elements in the matrix of the given determinant so that all the vanishing elements themselves form a single contiguous matrix with $p$ columns and $q$ rows. Let us first assume $q = n - p$; the given determinant is then:\footnote{Translator's note: The first row should read \ensuremath{a_{11},\ldots,a_{1p},a_{1,p+1},\ldots,a_{1n}}, with only one occurrence of \ensuremath{a_{1p}}, since the left-hand block has exactly \ensuremath{p} columns.}
\[
\Delta = \begin{vmatrix}
a_{11} & \ldots & a_{1p} & a_{1p} & a_{1,p+1} & \ldots & a_{1n} \\
\hdotsfor{7} \\
a_{p1} & \ldots & a_{pp} & a_{p,p+1} & \hdotsfor{2} & a_{pn} \\
0 & \ldots & 0 & a_{p+1,p+1} & \hdotsfor{2} & a_{p+1,n} \\
0 & \ldots & 0 & \hdotsfor{4} \\
0 & \ldots & 0 & a_{n,p+1} & \hdotsfor{2} & a_{nn}
\end{vmatrix}.
\]
\Folio{66}If we expand it by Laplace's method, forming the determinants from the matrix
\weq{$A$}{
\begin{vmatrix}
a_{11} & a_{12} & \ldots & a_{1p}\\
a_{21} & \hdotsfor{2} & a_{2p}\\
\hdotsfor{4}\\
a_{p1} & \hdotsfor{2} & a_{pp}\\
0 & 0 & \ldots & 0\\
0 & \hdotsfor{2} & 0\\
\hdotsfor{4}\\
0 & \hdotsfor{2} & 0
\end{vmatrix},
}
multiplying each by the corresponding determinant, and taking the sum over all the products, we see that this sum reduces to the single product
\[
\begin{vmatrix}
a_{11} & \ldots & a_{1p}\\
a_{21} & \ldots & a_{2p}\\
\hdotsfor{3}\\
a_{p1} & \ldots & a_{pp}
\end{vmatrix}
\cdot
\begin{vmatrix}
a_{p+1,p+1} & \ldots & a_{p+1,n}\\
a_{p+2,p+1} & \ldots & a_{p+2,n}\\
\hdotsfor{3}\\
a_{n,p+1} & \ldots & a_{nn}
\end{vmatrix}
= \Delta^{(p)} \cdot \Delta^{(n-p)},
\]
since all the determinants of the matrix $(A)$ except the one that occurs in this product vanish.

\Art{61}{61}{61. Example}\textit{Example} 3. Suppose next that $q = n - p + 1$. The matrix $(A)$ no longer contains $p$ columns and $p$ rows of nonvanishing elements as before, but now contains one more row than it has columns.\footnote{Translator's note: The assumption should be \ensuremath{q=n-p-1}. One more row outside the zero block than there are columns means \ensuremath{n-q=p+1}. The printed value would leave only \ensuremath{p-1} such rows, and every minor formed from the \ensuremath{p} columns would vanish.} We can then form from it
\[
\binom{p+1}{p} = p+1
\]
nonvanishing determinants and find the corresponding determinants; the sum of the $(p+1)$ products then gives the determinant $\Delta$.

For example, let
\[
\Delta = \begin{vmatrix}
a_1 & b_1 & c_1 & d_1 & e_1 \\
a_2 & b_2 & c_2 & d_2 & e_2 \\
a_3 & b_3 & c_3 & d_3 & e_3 \\
0 & 0 & c_4 & d_4 & e_4 \\
0 & 0 & c_5 & d_5 & e_5
\end{vmatrix};
\]
\Folio{67}expanding by the determinants of the matrix of the first two columns then gives:
\[
\begin{aligned}
\Delta &= \begin{vmatrix} a_1 & b_1 \\ a_2 & b_2 \end{vmatrix} \cdot
\begin{vmatrix} c_3 & d_3 & e_3 \\ c_4 & d_4 & e_4 \\ c_5 & d_5 & e_5 \end{vmatrix}
+ (-1)^{\nu_1} \begin{vmatrix} a_1 & b_1 \\ a_3 & b_3 \end{vmatrix} \cdot
\begin{vmatrix} c_2 & d_2 & e_2 \\ c_4 & d_4 & e_4 \\ c_5 & d_5 & e_5 \end{vmatrix}\\
&\quad + (-1)^{\nu_2} \begin{vmatrix} a_2 & b_2 \\ a_3 & b_3 \end{vmatrix} \cdot
\begin{vmatrix} c_1 & d_1 & e_1 \\ c_4 & d_4 & e_4 \\ c_5 & d_5 & e_5 \end{vmatrix},
\end{aligned}
\]
where
\begin{gather*}
\nu_1 = 1 + 2 + 1 + 3 = 7,\\
\nu_2 = 1 + 2 + 2 + 3 = 8,
\end{gather*}
so that
\[
\Delta = (ab)_{12}(cde)_{345} - (ab)_{13}(cde)_{245} + (ab)_{23}(cde)_{145}.
\]

\Art{62}{62}{62. Expansion of a determinant by products of elements of an intersecting row and column}\textit{Expansion of a determinant by products of elements of an intersecting row and column.} In some problems it is desirable to expand a determinant by the elements of a row and a column at the same time. For simplicity, we will suppose that these elements form the first row and column, which therefore intersect at the element $a_{11}$. To arrive at the expansion formula, we start again from the equation in no.~\XR{28}:
\weq{1}{\Delta = a_{11}A_{11} + a_{12}A_{12} + \cdots a_{1n}A_{1n}.}
Of the minors $A_{1i}$ that occur here, we leave the first, $A_{11}$, as it stands, but expand the others by the subdeterminants of the elements in the first \textit{column} (whereas in no.~\XR{53} (2) we arranged them by the subdeterminants of the elements in the first \textit{row}).

So we get:
\weq{2}{
\left\{
\begin{aligned}
A_{12} &= a_{21}A_{\GInd{12}{21}} + a_{31}A_{\GInd{13}{21}} + a_{41}A_{\GInd{14}{21}} + \cdots a_{n1}A_{\GInd{1n}{21}}\\
A_{13} &= a_{21}A_{\GInd{12}{31}} + a_{31}A_{\GInd{13}{31}} + a_{41}A_{\GInd{14}{31}} + \cdots a_{n1}A_{\GInd{1n}{31}}\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
A_{1k} &= a_{21}A_{\GInd{12}{k1}} + a_{31}A_{\GInd{13}{k1}} + \cdots + a_{k1}A_{\GInd{1k}{k1}} + \cdots + a_{n1}A_{\GInd{1n}{k1}}\\
&\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
A_{1n} &= a_{21}A_{\GInd{12}{n1}} + a_{31}A_{\GInd{13}{n1}} + a_{41}A_{\GInd{14}{n1}} \cdots + a_{n1}A_{\GInd{1n}{n1}}.
\end{aligned}
\right.
}
\Folio{68}Substituting these values in $\Delta$ gives:\footnote{Translator's note: In (3), \ensuremath{a_{21}a_{1,k-1}A_{\GInd{12}{k1}}} should read \ensuremath{a_{21}a_{1k}A_{\GInd{12}{k1}}}. In (1) the expansion of \ensuremath{A_{1k}} from (2) is multiplied by \ensuremath{a_{1k}}.}
\weq{3}{
\begin{aligned}
\Delta &= a_{11}A_{11} + a_{21}a_{12}A_{\GInd{12}{21}} + a_{31}a_{12}A_{\GInd{13}{21}} + \cdots + a_{n1}a_{12}A_{\GInd{1n}{21}}\\
&\quad + a_{21}a_{13}A_{\GInd{12}{31}} + a_{31}a_{13}A_{\GInd{13}{31}} + \cdots\\
&\quad \cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\cdots\\
&\quad + a_{21}a_{1,k-1}A_{\GInd{12}{k1}} + \cdots + a_{n1}a_{1n}A_{\GInd{1n}{n1}}.
\end{aligned}
}
We see that throughout this sum the factors multiplying the minors $A_{\GInd{1i}{k1}}$ are products of elements belonging to the first row and the first column, and that each such product $a_{i1}a_{1k}$ occurs only once, since each of the $(n-1)$ elements of the first row is multiplied by each of the $(n-1)$ elements of the first column—$a_{11}$ is of course excluded. So, gathering the $(n-1)^2$ terms of the expansion above, we can write equation (3) as:
\weq{4}{\Delta = a_{11}A_{11} + \sum a_{i1}a_{1k}A_{\GInd{1i}{k1}},}
or, since
\[
A_{\GInd{1i}{k1}} = -A_{\GInd{1i}{1k}}\quad \text{(see no.~\XR{49})},
\]
the expansion we sought is finally given by
\weq{5}{\Delta = a_{11}A_{11} - \sum a_{i1}a_{1k}A_{\GInd{1i}{1k}},}
with
\[
k\ \text{and}\ i > 1.
\]
Recall that\footnote{Translator's note: Both here and in the rule below, read \ensuremath{A_{\GInd{1i}{1k}}}, as in (5). The minor of \ensuremath{a_{ik}} in \ensuremath{A_{11}} omits row \ensuremath{i} and column \ensuremath{k} in addition to the first row and column already omitted.} $A_{\GInd{1k}{1i}}$ is the first-order minor of the element $a_{ik}$ in the determinant $A_{11}$. This gives us the rule:
\begin{quote} ``To expand a determinant by the products of the elements of an intersecting row and column, form the determinant $A_{11}$ and its $(n-1)^2$ first minors $A_{\GInd{1k}{1i}}$. Multiply each by the corresponding product $a_{i1}a_{1k}$, add all the products, and subtract the sum from $a_{11}A_{11}$''. \end{quote}

\Art{63}{63}{63. Expansion of a determinant by products of elements of a pair of rows and a pair of columns that intersect}\textit{Expansion of a determinant by products of elements of a pair of rows and a pair of columns that intersect.} Sometimes the question also comes up of how to expand a determinant so that it is arranged in products whose first two factors are two-rowed determinants taken from the matrix of the first two rows and the matrix of the first two columns. By
\Folio{69}decomposing a determinant by Laplace's method, we can answer this question too.

By Laplace's method we can first expand the determinant by the two-rowed determinants of the matrix
\[
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1n}\\
a_{21} & a_{22} & a_{23} & \ldots & a_{2n}
\end{vmatrix}.
\]
If at the outset we set aside the products
\[
\begin{vmatrix} a_{11} & a_{12}\\ a_{21} & a_{22}\end{vmatrix}\cdot A_{\GInd{12}{12}},\quad
\sum\begin{vmatrix} a_{11} & a_{1i}\\ a_{21} & a_{2i}\end{vmatrix}\cdot A_{\GInd{12}{1i}},\quad
\sum\begin{vmatrix} a_{12} & a_{1i}\\ a_{22} & a_{2i}\end{vmatrix}\cdot A_{\GInd{12}{2i}}
\]
from this sum, the rest are simply products of determinants of the matrix
\weq{$B$}{
\begin{vmatrix} a_{13} & a_{14} & \ldots & a_{1n}\\ a_{23} & a_{24} & \ldots & a_{2n}\end{vmatrix}
}
with their corresponding determinants
\[
A_{\GInd{12}{ik}} = (-1)^{\nu}\,(a_{3\varrho_1} a_{4\varrho_2} a_{5\varrho_3} \cdots a_{n\varrho_{n-2}}),
\]
where
\[
\begin{aligned}
&\text{1)}\quad \nu = 1+2+i+k,\\
&\text{2)}\quad k>i>2,\\
&\text{3)}\quad \varrho_1<\varrho_2<\varrho_3\cdots<\varrho_{n-2},
\end{aligned}
\]
and all the $\varrho_n$ are distinct from $k$ and $i$.\footnote{Translator's note: Read \ensuremath{\varrho_1,\ldots,\varrho_{n-2}} for \ensuremath{\varrho_n} in this exclusion. The indices in the displayed minor are precisely the column indices left after columns \ensuremath{i} and \ensuremath{k} have been struck out.}

Thus our first result is:
\weq{1}{
\begin{aligned}
\Delta = {}& \begin{vmatrix} a_{11} & a_{12}\\ a_{21} & a_{22}\end{vmatrix}\cdot A_{\GInd{12}{12}}
+ \sum_{i=3}^{i=n}\begin{vmatrix} a_{11} & a_{1i}\\ a_{21} & a_{2i}\end{vmatrix}\cdot A_{\GInd{12}{1i}}\\
&+ \sum_{i=3}^{i=n}\begin{vmatrix} a_{12} & a_{1i}\\ a_{22} & a_{2i}\end{vmatrix}\cdot A_{\GInd{12}{2i}}
+ \sum_{\substack{i=3\\k=4}}^{\substack{k=n\\i=n-1}}\begin{vmatrix} a_{1i} & a_{1k}\\ a_{2i} & a_{2k}\end{vmatrix}\cdot A_{\GInd{12}{ik}},\quad k>i>2.
\end{aligned}
}
Each of the second-order minors in the last part of this expansion can in turn be expanded into a sum of products. One factor is a determinant of the matrix
\weq{$C$}{
\begin{vmatrix}
a_{31} & a_{32}\\
a_{41} & a_{42}\\
a_{51} & a_{52}\\
\hdotsfor{2}\\
a_{n1} & a_{n2}
\end{vmatrix},
}
and the other is the corresponding
\Folio{70}determinant, a fourth-order minor of $\Delta$. These fourth-order minors are thus taken from the determinant\footnote{Translator's note: In the second row read \ensuremath{a_{44}} for \ensuremath{\alpha_{44}}.}
\[
A_{\GInd{12}{12}} = \begin{vmatrix}
a_{33} & a_{34} & \ldots & a_{3n}\\
a_{43} & \alpha_{44} & \ldots & a_{4n}\\
a_{53} & a_{54} & \ldots & a_{5n}\\
\hdotsfor{4}\\
a_{n3} & a_{n4} & \ldots & a_{nn}
\end{vmatrix};
\]
they are all the second-order subdeterminants of $A_{\GInd{12}{12}}$. If we now substitute these expansions of the minors $A_{\GInd{12}{ik}}$ in the fourth term of equation (1), we get:
\[
\begin{aligned}
\Delta = {}& \begin{vmatrix} a_{11} & a_{12}\\ a_{21} & a_{22}\end{vmatrix}\cdot A_{\GInd{12}{12}}
+ \sum_{i=3}^{i=n}\begin{vmatrix} a_{11} & a_{1i}\\ a_{21} & a_{2i}\end{vmatrix}\cdot A_{\GInd{12}{1i}}
+ \sum_{i=3}^{i=n}\begin{vmatrix} a_{12} & a_{1i}\\ a_{22} & a_{2i}\end{vmatrix}\cdot A_{\GInd{12}{2i}}\\
&+ \sum \begin{vmatrix} a_{1i} & a_{1k}\\ a_{2i} & a_{2k}\end{vmatrix}\cdot \begin{vmatrix} a_{\varrho1} & a_{\varrho2}\\ a_{\sigma1} & a_{\sigma2}\end{vmatrix}\cdot A_{\GInd{12\varrho\sigma}{ik12}},
\end{aligned}
\]
where
\[
\begin{aligned}
&\sigma>\varrho,\\
&k>i
\end{aligned}
\]
and $i\varrho$ on the one hand take all values from 3 to $n-1$, while $k\sigma$ on the other take all values from 4 to $n$.

The last term contains the expansion we are looking for. We form it by taking all the determinants of the matrix $(B)$ and then all those of the matrix $(C)$; there are thus
\[
\binom{n-2}{2} = \frac{(n-2)(n-3)}{2}
\]
in each set. Multiply every determinant in one system by every determinant in the other and include in the product, as a third factor, the fourth-order subdeterminant of $\Delta$ whose matrix is formed by deleting from the minor $A_{\GInd{12}{12}}$ the two rows and columns from which the two preceding factors were taken. The sum of all the products gives the desired result.

\Art{64}{64}{64. Special cases}\textit{Special cases.} Of course, in general we will not use the methods set out in 62 and 63 to compute a determinant, but will prefer the more convenient ones already given. These expansions are most interesting when the elements at the intersections of the rows and columns we are expanding by vanish; that is, in the
\Folio{71}first case when $a_{11}=0$, and in the second when $a_{11}=a_{12}=a_{21}=a_{22}=0$. These cases do in fact come up in some problems in analytic geometry. If $a_{11}=0$, the expansion in no.~\XR{62} (5) reduces to
\[
\Delta = -\sum a_{1i}\,a_{k1}\cdot A_{\GInd{1k}{1i}};
\]
and in the second case, if $a_{11}=a_{12}=a_{21}=a_{22}=0$, we have
\[
\Delta = \sum \begin{vmatrix} a_{1i} & a_{1k}\\ a_{2i} & a_{2k}\end{vmatrix}\cdot \begin{vmatrix} a_{\varrho1} & a_{\varrho2}\\ a_{\sigma1} & a_{\sigma2}\end{vmatrix}\cdot A_{\GInd{12\varrho\sigma}{ik12}},
\]
since the two-rowed determinants in the preceding terms all have a column of vanishing elements.

\Art{65}{65}{65. Example}\textit{Example} 1. We will expand the determinant
\[
\Delta = \begin{vmatrix}
a_{11} & a_{12} & a_{13} & x_1\\
a_{21} & a_{22} & a_{23} & x_2\\
a_{31} & a_{32} & a_{33} & x_3\\
x_1 & x_2 & x_3 & 0
\end{vmatrix},
\]
already used as an example in no.~\XR{52}, directly by the variables $x_1\,x_2\,x_3$, that is, by the elements of the last row and column at the same time. The expansion formula is given by
\[
\Delta = a_{44}\,A_{44} - \sum a_{i4}\,a_{4k}\,A_{\GInd{4i}{4k}},
\]
or, since here $a_{44}=0$, by
\[
\Delta = -\sum a_{i4}\,a_{4k}\,A_{\GInd{4i}{4k}},\quad i \text{ and } k<4.
\]
So if we split the sum into two parts according to $x_i^2$ and $x_i x_k$, we get\footnote{Translator's note: In the first sum, the limits should be \ensuremath{i=1} below and \ensuremath{i=3} above. Its three terms are those with equal indices in the preceding sum.}
\[
\Delta = -\sum_{i=3}^{i=1} a_{i4}\,a_{4i}\,A_{\GInd{4i}{4i}} - \sum_{i\gtrless k}^{\substack{i=1\,2\,3\\k=1\,2\,3}} a_{i4}\,a_{4k}\,A_{\GInd{4i}{4k}}.
\]
Here we have:\footnote{Translator's note: In \ensuremath{A_{\GInd{41}{43}}}, read \ensuremath{(-1)^{\nu_5}} for \ensuremath{(1-)^{\nu_5}}. The sign is obtained from the parity of the exponent, as for the other minors; here the exponent is 14.}
\[
\begin{gathered}
A_{\GInd{41}{41}} = (-1)^{\nu_1}(a_{22}a_{33}),\quad \nu_1=(41)+(41)+2(4+1)=12,\\
A_{\GInd{42}{42}} = (-1)^{\nu_2}(a_{11}a_{33}),\quad \nu_2=(42)+(42)+2(4+2)=14,\\
A_{\GInd{43}{43}} = (-1)^{\nu_3}(a_{11}a_{22}),\quad \nu_3=(43)+(43)+2(4+3)=16,\\
\begin{aligned}
A_{\GInd{41}{42}} &= (-1)^{\nu_4}(a_{21}a_{33}-a_{31}a_{23}), & \ \nu_4&=13, & \quad A_{\GInd{42}{43}} &= (-1)^{\nu_7}(a_{11}a_{32}-a_{31}a_{12}), & \ \nu_7&=15,\\
A_{\GInd{41}{43}} &= (1-)^{\nu_5}(a_{21}a_{32}-a_{31}a_{22}), & \nu_5&=14, & A_{\GInd{43}{41}} &= (-1)^{\nu_8}(a_{12}a_{23}-a_{13}a_{22}), & \nu_8&=14,\\
A_{\GInd{42}{41}} &= (-1)^{\nu_6}(a_{12}a_{33}-a_{13}a_{32}), & \nu_6&=13, & A_{\GInd{43}{42}} &= (-1)^{\nu_9}(a_{11}a_{23}-a_{13}a_{21}), & \nu_9&=15,
\end{aligned}
\end{gathered}
\]
so
\[
\FolioM{72}\begin{aligned}
\Delta ={}& -\{x_1^{2}(a_{22}a_{33}-a_{23}a_{32})+x_2^{2}(a_{11}a_{33}-a_{31}a_{13})+x_3^{2}(a_{11}a_{22}-a_{21}a_{12})\}\\
&+\{x_1x_2(a_{21}a_{33}-a_{31}a_{23}+a_{12}a_{33}-a_{32}a_{13})-x_1x_3(a_{21}a_{32}-a_{31}a_{22}\\
&\quad +a_{12}a_{23}-a_{22}a_{13})+x_2x_3(a_{11}a_{32}-a_{31}a_{12}+a_{11}a_{23}-a_{21}a_{13})\}.
\end{aligned}
\]

\Art{66}{66}{66. Example}\textit{Example} 2. For the determinant
\[
\Delta = \begin{vmatrix}
a_1 & a_2 & a_3 & x_1 & y_1\\
b_1 & b_2 & b_3 & x_2 & y_2\\
c_1 & c_2 & c_3 & x_3 & y_3\\
x_1 & x_2 & x_3 & 0 & 0\\
y_1 & y_2 & y_3 & 0 & 0
\end{vmatrix},
\]
the expansion
\[
\Delta = \sum \begin{vmatrix} a_{4i} & a_{4k}\\ a_{5i} & a_{5k}\end{vmatrix}\cdot \begin{vmatrix} a_{\varrho4} & a_{\varrho5}\\ a_{\sigma4} & a_{\sigma5}\end{vmatrix}\cdot A_{\GInd{45\varrho\sigma}{ik45}},\quad \left\{\begin{array}{l}\varrho<\sigma<4\\ i<k<4\end{array}\right.
\]
gives the following value:\footnote{Translator's note: In the first braced group, read \ensuremath{y_1} for \ensuremath{y_2} beside \ensuremath{x_1} both in the factor before the braces and in the determinant multiplying \ensuremath{b_3}. These two determinants use pairs 1 and 2, and pairs 1 and 3, respectively, of the bordering entries; in both, the first pair is \ensuremath{(x_1,y_1)}.}
\begin{gather*}
\begin{aligned}
\Delta = {}& (-1)^{\nu_1}\begin{vmatrix} x_1 & y_1\\ x_2 & y_2\end{vmatrix}^2 c_3
+ (-1)^{\nu_2}\begin{vmatrix} x_1 & y_1\\ x_3 & y_3\end{vmatrix}^2 b_2
+ (-1)^{\nu_3}\begin{vmatrix} x_2 & y_2\\ x_3 & y_3\end{vmatrix}^2 a_1\\
&+ \begin{vmatrix} x_1 & y_2\\ x_2 & y_2\end{vmatrix}\left\{(-1)^{\nu_4}\begin{vmatrix} x_1 & y_2\\ x_3 & y_3\end{vmatrix} b_3 + (-1)^{\nu_5}\begin{vmatrix} x_2 & y_2\\ x_3 & y_3\end{vmatrix} a_3\right\}\\
&+ \begin{vmatrix} x_1 & y_1\\ x_3 & y_3\end{vmatrix}\left\{(-1)^{\nu_6}\begin{vmatrix} x_1 & y_1\\ x_2 & y_2\end{vmatrix} c_2 + (-1)^{\nu_7}\begin{vmatrix} x_2 & y_2\\ x_3 & y_3\end{vmatrix} a_2\right\}\\
&+ \begin{vmatrix} x_2 & y_2\\ x_3 & y_3\end{vmatrix}\left\{(-1)^{\nu_8}\begin{vmatrix} x_1 & y_1\\ x_2 & y_2\end{vmatrix} c_1 + (-1)^{\nu_9}\begin{vmatrix} x_1 & y_1\\ x_3 & y_3\end{vmatrix} b_1\right\};
\end{aligned}\\
\begin{aligned}
\nu_1&=(4512)+(1245)+24=4+0+24=28,\quad \nu_2=30,\quad \nu_3=32\\
\nu_4&=(4513)+(1245)+25=4+0+25=29,\quad \nu_5=30\\
\nu_6&=(4512)+(1345)+25=4+0+25=29,\quad \nu_7=31\\
\nu_8&=(4512)+(2345)+26=4+0+26=30,\quad \nu_9=31,\\
\Delta &= c_3(x_1y_2)^2 + b_2(x_1y_3)^2 + a_1(x_2y_3)^2 - (b_3+c_2)(x_1y_2)(x_1y_3)\\
&\quad + (a_3+c_1)(x_1y_2)(x_2y_3) - (a_2+b_1)(x_2y_3)(x_1y_3).
\end{aligned}
\end{gather*}

\Art{67}{67}{67. Definition of bordering a determinant}\textit{Definition of bordering a determinant.} The determinants set up in Examples 1 and 2 are called \Example{33}\textit{bordered} determinants. Bordering consists in extending a matrix of $n^2$ elements by adding a row and a column of $n$ elements and putting zero at the intersection of the two. The added row and column need not contain the same elements, as they do in the two examples. As in Example (2), a determinant can be bordered more than once; we then speak of a double or triple border of the determinant, in which
\Folio{73}all the elements at the intersections of the border rows and columns are zero. The determinant in Example 1 thus comes from bordering the determinant
\[
D = \begin{vmatrix} a_{11} & a_{12} & a_{13} \\ a_{21} & a_{22} & a_{23} \\ a_{31} & a_{32} & a_{33} \end{vmatrix}
\]
with $x_1\ x_2\ x_3$. In just the same way, the determinant in Example 2 comes from bordering the same determinant $D$ with $x_1\ x_2\ x_3$, $y_1\ y_2\ y_3$.

\SecMark{Multiplication of determinants}\GSec{6}{M\Example{50}ultiplication of determinants.}

\Art{68}{68}{68. Outline of the argument}\textit{Outline of the argument.} In no.~\XR{60} we already considered a case in which an $n$-rowed determinant $\Delta$ broke up into a single product of two determinants, one with $p^2$ elements and the other with $(n-p)^2$. The condition was that all the elements at the intersections of $p$ columns and $(n-p)$ rows had to vanish. It is easy to see that, conversely, the product of two determinants of the $r^{\mathrm{th}}$ and $s^{\mathrm{th}}$ degrees can always be represented by a single determinant of the $(r+s)^{\mathrm{th}}$ degree. We can do this, for example, by appending $s$ rows of zero elements after the $r^{\mathrm{th}}$ row of the first determinant's matrix, adding $r$ rows of arbitrarily chosen elements before the first row of the second determinant's matrix, and joining the two resulting matrices, both with $r+s$ rows and with $r$ and $s$ columns respectively, into a single matrix with $r+s$ columns and $r+s$ rows. Here we may have $r \gtreqqless s$; if in particular $r=1$, so that $\Delta = a_{11}$, we have the case already mentioned in no.~\XR{30}, Example 5: we extend the matrix of the determinant with the $s^2$ elements by a column of $s$ zero elements and a row of $s$ arbitrary elements. The single element $a_{11}$ of the first determinant $\Delta$ goes where the column and row meet. If $r=s=n$, the portions added to the two matrices are themselves determinant matrices, one with $n^2$ zero elements and the other with $n^2$ arbitrary elements.

This way of multiplying determinants has one drawback, however: the product is a determinant of higher degree than either of the two factors, and the question arises whether we can bring it down to a lower degree. In fact, it turns out that it is quite generally possible to
\Folio{74}reduce the determinant of the product to the degree of the higher of the two factors. To prove this, we first assume $r=s=n$, that is, that the two determinants are of the same degree. We are always free to do this, since, as Example 5 in no.~\XR{30} shows, we can extend the matrix of any determinant to the matrix of a determinant of arbitrarily high degree without changing its value.

\Art{69}{69}{69. Setting up the matrix of the product determinant}\textit{Setting up the matrix of the product determinant.} Let the following, then, be given:
\[
\Delta = \begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1n} \\
a_{21} & a_{22} & \hdotsfor{2} & a_{2n} \\
a_{31} & \hdotsfor{4} \\
\hdotsfor{5} \\
a_{n1} & a_{n2} & a_{n3} & \ldots & a_{nn}
\end{vmatrix},
\quad
D = \begin{vmatrix}
b_{11} & b_{12} & b_{13} & \ldots & b_{1n} \\
b_{21} & b_{22} & \hdotsfor{2} & b_{2n} \\
b_{31} & \hdotsfor{4} \\
\hdotsfor{5} \\
b_{n1} & b_{n2} & \hdotsfor{2} & b_{nn}
\end{vmatrix}.
\]

We first transpose the determinant $\Delta$ and extend the matrix of $\Delta$ by appending, after its last row, $n$ rows containing $n^2$ zero elements in all. Next we choose the determinant of the $n^2$ arbitrary elements by which the matrix of $D$ is to be extended so that all its diagonal terms are $-1$ and all its other elements are zero. We join the two resulting matrices, each with $2n$ rows and $n$ columns, into a single one:
\[
J = \begin{vmatrix}
a_{11} & a_{21} & a_{31} & a_{41} & \ldots & a_{n1} & -1 & 0 & 0 & 0 & \ldots & 0 \\
a_{12} & a_{22} & a_{32} & \hdotsfor{2} & a_{n2} & 0 & -1 & 0 & \hdotsfor{2} & 0 \\
a_{13} & a_{23} & \hdotsfor{4} & 0 & 0 & -1 & \hdotsfor{2} & 0 \\
\vdots & \hdotsfor{5} & \vdots & & & & & \\
a_{1n} & a_{2n} & \hdotsfor{3} & a_{nn} & 0 & 0 & 0 & \hdotsfor{2} & -1 \\
0 & 0 & 0 & 0 & \ldots & 0 & b_{11} & b_{12} & b_{13} & \hdotsfor{2} & b_{1n} \\
0 & 0 & 0 & \hdotsfor{2} & 0 & b_{21} & b_{22} & b_{23} & \hdotsfor{2} & b_{2n} \\
0 & 0 & \hdotsfor{3} & 0 & b_{31} & b_{32} & \hdotsfor{3} & b_{3n} \\
\vdots & & & & & & \vdots & & & & & \\
0 & 0 & 0 & \hdotsfor{2} & 0 & b_{n1} & b_{n2} & \hdotsfor{3} & b_{nn}
\end{vmatrix}.
\]
By \Example{45}Laplace's theorem, the determinant $J$ is therefore equal to the product $\Delta \cdot D$.

\Art{70}{70}{70. Reducing the product determinant J}\textit{Reducing the product determinant $J$.} To reduce it now to an $n$-rowed determinant, we add: \begin{enumerate} \item[1)] the first, second, third, $\dots$ $n^{\mathrm{th}}$ rows of $J$, multiplied in order by $b_{11}, b_{12}, b_{13} \dots b_{1n}$, to the $(n+1)^{\mathrm{th}}$ row, \item[2)] the first, second, third, $\dots$ $n^{\mathrm{th}}$ rows, multiplied in order by $b_{21}, b_{22}, b_{23} \dots b_{2n}$, to the $(n+2)^{\mathrm{th}}$ row, \item[3)]\Folio{75} the first, second, third, $\dots$ $n^{\mathrm{th}}$ rows, multiplied in order by $b_{31}, b_{32}, b_{33} \dots b_{3n}$, to the $(n+3)^{\mathrm{th}}$ row, and so on, \item[] finally: the $n^{\mathrm{th}}$ row, multiplied in order by $b_{n,1}, b_{n,2} \dots b_{nn}$, to the $2n^{\mathrm{th}}$ row.\footnote{Translator's note: The listed coefficients are to multiply the first through the \ensuremath{n}th rows, respectively, not just the \ensuremath{n}th row. In the right block of the last row, the multiple of row \ensuremath{j} cancels the entry \ensuremath{b_{nj}} in column \ensuremath{n+j}.} \end{enumerate} This gives us the matrix $J=$\footnote{Translator's note: In the entry that begins with \ensuremath{a_{11}b_{31}} read \ensuremath{a_{12}b_{32}} for \ensuremath{a_{12}b_{31}}.}
\[
\setlength{\arraycolsep}{2pt}
\begin{vmatrix}
a_{11}, & a_{21}, & \ldots, & a_{n,1}, & -1 & 0 & \ldots & 0 \\
a_{12}, & a_{22}, & \ldots, & a_{n,2}, & 0 & -1 & \ldots & 0 \\
a_{13}, & a_{23}, & \ldots, & a_{n,3}, & 0 & 0 & \ldots & 0 \\
\vdots & \vdots & & \vdots & \vdots & \vdots & & \\
a_{1n}, & a_{2n}, & \ldots, & a_{n,n}, & 0 & 0 & \ldots & -1 \\
a_{11}b_{11}+a_{12}b_{12}\cdots a_{1n}b_{1n}, & a_{21}b_{11}+a_{22}b_{12}\cdots a_{2n}b_{1n}, & \ldots, & a_{n1}b_{11}+a_{n2}b_{12}\cdots a_{nn}b_{1n}, & 0 & 0 & \ldots & 0 \\
a_{11}b_{21}+a_{12}b_{22}\cdots a_{1n}b_{2n}, & a_{21}b_{21}+a_{22}b_{22}\cdots a_{2n}b_{2n}, & \ldots, & a_{n1}b_{21}+a_{n2}b_{22}\cdots a_{nn}b_{2n}, & 0 & 0 & \ldots & 0 \\
a_{11}b_{31}+a_{12}b_{31}\cdots a_{1n}b_{3n}, & a_{21}b_{31}+a_{22}b_{32}\cdots a_{2n}b_{3n}, & \ldots, & a_{n1}b_{31}+a_{n2}b_{32}\cdots a_{nn}b_{3n}, & 0 & 0 & \ldots & 0 \\
a_{11}b_{41}+a_{12}b_{42}\cdots a_{1n}b_{4n}, & \hdotsfor{6} & 0 \\
\hdotsfor{8} \\
\hdotsfor{8} \\
a_{11}b_{n1}+a_{12}b_{n2}\cdots a_{1n}b_{nn}, & a_{21}b_{n1}+a_{22}b_{n2}\cdots a_{2n}b_{nn}, & \ldots, & a_{n1}b_{n1}+a_{n2}b_{n2}\cdots a_{nn}b_{nn}, & 0 & 0 & \ldots & 0
\end{vmatrix}.
\]
But if we use Laplace's theorem to expand this determinant by the determinants of the last $n$ columns, we see that the sum of products again reduces to a single product:\footnote{Translator's note: In the first row of the second determinant the last entry should begin with \ensuremath{a_{n1}b_{11}}, not \ensuremath{a_{n1}b_{n1}}, as in the matrix above.}
\[
\setlength{\arraycolsep}{3pt}
\begin{gathered}
J = (-1)^\nu
\begin{vmatrix}
-1 & 0 & 0 & \ldots & 0 \\
0 & -1 & 0 & \ldots & 0 \\
0 & 0 & -1 & \ldots & 0 \\
\hdotsfor{5} \\
0 & 0 & 0 & \ldots & -1
\end{vmatrix}
\cdot\\
\begin{vmatrix}
a_{11}b_{11}+a_{12}b_{12}+\cdots+a_{1n}b_{1n}, & a_{21}b_{11}+a_{22}b_{12}\cdots+a_{2n}b_{1n}, & \ldots & a_{n1}b_{n1}+\cdots a_{nn}b_{1n} \\
a_{11}b_{21}+a_{12}b_{22}\cdots a_{1n}b_{2n}, & \hdotsfor{3} \\
a_{11}b_{31}+a_{12}b_{32}\ldots\ldots, & a_{21}b_{31}\ldots\ldots, & \hdotsfor{2} \\
\hdotsfor{4} \\
\hdotsfor{4} \\
a_{11}b_{n1}+a_{12}b_{n2}\cdots a_{1n}b_{nn}, & a_{21}b_{n1}+\cdots a_{2n}b_{nn}, & \ldots & a_{n1}b_{n1}\cdots+a_{nn}b_{nn}
\end{vmatrix}.
\end{gathered}
\]
The first determinant, as we showed in Example 4 of no.~\XR{30}, reduces to the diagonal term $(-1)^n$; the exponent $\nu$, on the other hand, has the value
\[
\begin{aligned}
\nu &= (1+2+3\dots+n)+[(n+1)+(n+2)+\dots+2n] \\
&= n(n+1)+n^2 = 2n^2+n.
\end{aligned}
\]
\Folio{76}Thus
\[
(-1)^{\nu}
\begin{vmatrix}
-1 & 0 & 0 & \ldots & 0 \\
0 & -1 & 0 & \ldots & 0 \\
0 & 0 & -1 & \ldots & 0 \\
\hdotsfor{5} \\
0 & 0 & \hdotsfor{2} & -1
\end{vmatrix}
= (-1)^{2n^2+n} \cdot (-1)^n = (-1)^{2(n^2+n)} = +1.
\]
Hence the product of the two determinants is
\[
J = \Delta \cdot D =
\begin{vmatrix}
a_{11}b_{11}+a_{12}b_{12}+\dots a_{1n}b_{1n}, & a_{21}b_{11}\dots+a_{2n}b_{1n}, & \dots, & a_{n1}b_{11}+\dots+a_{nn}b_{1n} \\
a_{11}b_{21}+a_{12}b_{22}+\dots a_{1n}b_{2n}, & a_{21}b_{21}\dots+a_{2n}b_{2n}, & \dots, & a_{n1}b_{21}+\dots a_{nn}b_{2n} \\
a_{11}b_{31}+a_{12}b_{32}+\dots a_{1n}b_{3n}, & \hdotsfor{3} \\
\hdotsfor{4} \\
a_{11}b_{n1}+a_{12}b_{n2}+\dots a_{1n}b_{nn}, & a_{21}b_{n1}\dots+a_{2n}b_{nn}, & \dots, & a_{n1}b_{n1}+\dots a_{nn}b_{nn}
\end{vmatrix}.
\]

\Art{71}{71}{71. Example}\textit{Example} 1. Let the two determinants be
\[
\Delta = \begin{vmatrix} a_1 & b_1 & c_1 \\ a_2 & b_2 & c_2 \\ a_3 & b_3 & c_3 \end{vmatrix}, \quad
D = \begin{vmatrix} \alpha_1 & \beta_1 & \gamma_1 \\ \alpha_2 & \beta_2 & \gamma_2 \\ \alpha_3 & \beta_3 & \gamma_3 \end{vmatrix};
\]
then the product of the two determinants is
\[
J = \Delta \cdot D =
\begin{vmatrix}
a_1\alpha_1+b_1\beta_1+c_1\gamma_1, & a_2\alpha_1+b_2\beta_1+c_2\gamma_1, & a_3\alpha_1+b_3\beta_1+c_3\gamma_1 \\
a_1\alpha_2+b_1\beta_2+c_1\gamma_2, & a_2\alpha_2+b_2\beta_2+c_2\gamma_2, & a_3\alpha_2+b_3\beta_2+c_3\gamma_2 \\
a_1\alpha_3+b_1\beta_3+c_1\gamma_3, & a_2\alpha_3+b_2\beta_3+c_2\gamma_3, & a_3\alpha_3+b_3\beta_3+c_3\gamma_3
\end{vmatrix}.
\]

\textit{Example} 2. Let the two determinants be
\[
\Delta = \begin{vmatrix} x_1 & x_2 & x_3 & x_4 \\ y_1 & y_2 & y_3 & y_4 \\ z_1 & z_2 & z_3 & z_4 \\ u_1 & u_2 & u_3 & u_4 \end{vmatrix}
\quad \text{and} \quad
D = \begin{vmatrix} r_1 & r_2 \\ s_1 & s_2 \end{vmatrix}.
\]
To form the product, we first extend the matrix of $D$, so that
\[
D = D' = \begin{vmatrix} r_1 & r_2 & 0 & 0 \\ s_1 & s_2 & 0 & 0 \\ 0 & 0 & 1 & 0 \\ 0 & 0 & 0 & 1 \end{vmatrix};
\]
we then get
\[
J = D \cdot \Delta =
\begin{vmatrix}
x_1 r_1 + x_2 r_2, & y_1 r_1 + y_2 r_2, & z_1 r_1 + z_2 r_2, & u_1 r_1 + u_2 r_2 \\
x_1 s_1 + x_2 s_2, & y_1 s_1 + y_2 s_2, & z_1 s_1 + z_2 s_2, & u_1 s_1 + u_2 s_2 \\
x_3, & y_3, & z_3, & u_3 \\
x_4, & y_4, & z_4, & u_4
\end{vmatrix}.
\]

\NextFolio{77}\Art{72}{72}{72. Second way of forming the product determinant}\textit{Second way of forming the product determinant.} In these two examples, following the model of the reduced determinant $J$, we formed the determinant of the product in a first way: we multiplied the elements of the first \textit{row} of $\Delta$, in order, by the corresponding elements in each of the $n$ \textit{rows} of $D$. This gave the $n$ elements of the first \textit{column} of the product $J$. The $n$ elements of the second column of $J$ came from multiplying the elements of the second row of $\Delta$ by the corresponding elements of all $n$ rows of $D$, and so on, until finally the elements of the $k^{\mathrm{th}}$ column came from multiplying the elements in the $k^{\mathrm{th}}$ row of $\Delta$ by the corresponding elements of all $n$ rows of $D$. But we could also have found the determinant $J$ in a \textit{second} way by multiplying the elements of the first column of $\Delta$ by the corresponding elements of each column of $D$. This gives the elements of the first \textit{row} of $J$; its second row then comes from multiplying the elements of the second column of $\Delta$ by the corresponding elements of each column of $D$, and so on.

We see at once why this works from the rule that transposition does not change either of the two determinants $D$ and $\Delta$. And since transposition puts the elements of a given column in a row, the second method is nothing but the first applied to the transposed determinants.

\Art{73}{73}{73. Remark}\textit{Remark} 1. \textit{Symmetric determinants.} If we form the square of a fourth-degree determinant in the same way, say by multiplying columns by columns, we get
\[
\Delta^2 =
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & a_{14}\\
a_{21} & a_{22} & a_{23} & a_{24}\\
a_{31} & a_{32} & a_{33} & a_{34}\\
a_{41} & a_{42} & a_{43} & a_{44}
\end{vmatrix}^{2}
=
\begin{vmatrix}
\sum a_{i1}^{2}, & \sum a_{i1}a_{i2}, & \sum a_{i1}a_{i3}, & \sum a_{i1}a_{i4}\\[3pt]
\sum a_{i2}a_{i1}, & \sum a_{i2}^{2}, & \sum a_{i2}a_{i3}, & \sum a_{i2}a_{i4}\\[3pt]
\sum a_{i3}a_{i1}, & \sum a_{i3}a_{i2}, & \sum a_{i3}^{2}, & \sum a_{i3}a_{i4}\\[3pt]
\sum a_{i4}a_{i1}, & \sum a_{i4}a_{i2}, & \sum a_{i4}a_{i3}, & \sum a_{i4}^{2}
\end{vmatrix}.
\]
The resulting matrix has the property that any two elements symmetrically placed about the principal diagonal are equal.
\Folio{78}Thus any determinant in whose matrix
\[
b_{ik} = b_{ki}
\]
is called a \Example{66}symmetric determinant, and the example teaches us: ``\textit{The square of a determinant is a symmetric determinant.}'' If $b_{ik} = -b_{ki}$, and hence $b_{ii}=0$, we call the determinant \Example{62}skew-symmetric or hemisymmetric. There are many theorems about these and similar special cases of determinants, chiefly about how to evaluate them; cf. Salmon: Vorlesungen über die Algebra der linearen Transformationen, fifth lecture; Mansion, Elemente der Determinantentheorie, pp. 10, 23, 26, 31, 34, 38; Günther, Determinanten, Chapter III. Here we will mention just one property of symmetric determinants that is not discussed in the works just cited.

\Art{74}{74}{74. Remark}\textit{Remark} 2. \textit{Linear relations between the minors of symmetric determinants.} In no.~\XR{56} we saw how we can always construct arbitrary relations between the minors of a determinant, and we showed this in three examples as well. Thus the relation found in Example 2\footnote{Translator's note: In the first product read \ensuremath{(ab)_{12}(ab)_{34}}. Expanding the determinant in which the two rows are repeated, by its first two rows, gives twice the corrected left-hand side and vanishes. The relation involves six minors, not four.},
\[
(ab)_{12}(ab)_{14} - (ab)_{13}(ab)_{24} + (ab)_{14}(ab)_{23} = 0,
\]
is a relation between the four second-order minors formed from the two rows of a determinant:
\[
\Delta =
\begin{vmatrix}
a_1 & a_2 & a_3 & a_4\\
b_1 & b_2 & b_3 & b_4\\
u & v & w & m\\
x & y & z & n
\end{vmatrix}.
\]
But whereas the relations to which the minors of arbitrary determinants give rise are always of higher than the first degree in the subdeterminants, for \textit{symmetric} determinants there are also \textit{linear} relations between minors, as is easy to see (cf. Kronecker, Monatsber. der Berl. Akad. 1882). We will show this in just one simple case. Let the symmetric determinant be
\[
\Delta =
\begin{vmatrix}
x & a & b & c\\
a & y & o & l\\
b & o & z & m\\
c & l & m & u
\end{vmatrix};
\]
\Folio{79}if we pick out any second-order minor of it that contains no diagonal term, say
\[
\begin{vmatrix} b & c\\ o & l\end{vmatrix},
\]
then there are two other minors, arising in two ways, each of which contains one and only one pair of elements of that minor, namely
\[
\begin{vmatrix} a & b\\ l & m\end{vmatrix} \text{ and } \begin{vmatrix} o & a\\ m & c\end{vmatrix}.
\]
The sum of all three determinants gives one of the relations mentioned, namely
\[
\begin{vmatrix} b & c\\ o & l\end{vmatrix} + \begin{vmatrix} a & b\\ l & m\end{vmatrix} + \begin{vmatrix} o & a\\ m & c\end{vmatrix} = 0.
\]

\Art{75}{75}{75. Multiplying matrices that do not represent determinants; line of argument}\textit{Multiplying matrices that do not represent determinants; line of argument.} If, in the way the product theorem (no.~\XR{71}, first method) prescribes for two matrices with $n^2$ elements each, we form a new matrix from the two matrices
\[
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1n}\\
a_{21} & a_{22} & \hdotsfor{2} & a_{2n}\\
a_{31} & \hdotsfor{3} & a_{3n}\\
\hdotsfor{5}\\
a_{\nu 1} & a_{\nu 2} & \hdotsfor{2} & a_{\nu n}
\end{vmatrix}
\text{ and }
\begin{vmatrix}
b_{11} & b_{12} & b_{13} & \ldots & b_{1n}\\
b_{21} & b_{22} & \hdotsfor{2} & b_{2n}\\
b_{31} & \hdotsfor{4}\\
\hdotsfor{5}\\
b_{\nu 1} & \hdotsfor{3} & b_{\nu n}
\end{vmatrix},\ \nu \gtrless n,
\]
we distinguish two cases: the determinant of $\nu^2$ elements that it represents is either identically zero or different from zero. We will first discuss the case in which it does \textit{not} vanish. For this purpose we first form a determinant $R$ of $(n+\nu)^2$ elements from the two matrices as in no.~\XR{68}, after transposing the first, and reduce it by the method of no.~\XR{70}. Next we expand the unreduced determinant $R$ by Laplace's method, which gives its value as a sum of products of pairs of corresponding determinants of the two given matrices. Since in general none of these determinants of the $\nu^{\mathrm{th}}$ degree vanishes, the value of $R$ is indeed different from zero. This always assumes, however, that $\nu < n$ and that the elements of the reduced product determinant $R$, as we shall see, are formed by multiplying \textit{rows by rows} of the two matrices.

\NextFolio{80}\Art{76}{76}{76. Setting up the product determinant R}\textit{Setting up the product determinant $R$.} We assume, then, that $\nu < n$; we first transpose the first matrix to get
\[
\begin{vmatrix}
a_{11} & a_{21} & \ldots & a_{\nu 1}\\
a_{12} & a_{22} & \hdotsfor{2}\\
a_{13} & \hdotsfor{3}\\
a_{14} & \hdotsfor{3}\\
\hdotsfor{4}\\
\hdotsfor{4}\\
a_{1n} & a_{2n} & \ldots & a_{\nu n}
\end{vmatrix},
\]
then extend it by $\nu$ rows of $\nu$ zero elements each. We extend the second matrix, the one with elements $b_{ik}$, by $n$ rows of $n$ arbitrary elements each, but again choose them so that the diagonal elements have the value $-1$ and all the others are zero. From the two resulting matrices we now form the determinant
\[
R =
\begin{vmatrix}
a_{11} & a_{21} & a_{31} & \ldots & a_{\nu 1} & -1 & 0 & 0 & 0 & \ldots & 0\\
a_{12} & a_{22} & \hdotsfor{2} & a_{\nu 2} & 0 & -1 & 0 & \hdotsfor{2} & 0\\
a_{13} & \hdotsfor{3} & a_{\nu 3} & 0 & 0 & -1 & \hdotsfor{2} & 0\\
\hdotsfor{11}\\
a_{1n} & a_{2n} & a_{3n} & \ldots & a_{\nu n} & 0 & 0 & 0 & \hdotsfor{2} & -1\\
0 & 0 & 0 & \ldots & 0 & b_{11} & b_{12} & b_{13} & \hdotsfor{2} & b_{1n}\\
0 & 0 & \hdotsfor{2} & 0 & b_{21} & b_{22} & b_{23} & \hdotsfor{2} & b_{2n}\\
0 & \hdotsfor{3} & 0 & b_{31} & b_{32} & \hdotsfor{3} & b_{3n}\\
\hdotsfor{11}\\
\hdotsfor{11}\\
0 & 0 & 0 & \ldots & 0 & b_{\nu 1} & b_{\nu 2} & \hdotsfor{3} & b_{\nu n}
\end{vmatrix}.
\]

\Art{77}{77}{77. Reducing the determinant R}\textit{Reducing the determinant $R$.} Just as we reduced the matrix of the determinant $J$ before, we can now reduce the matrix of the determinant $R$ to fewer rows and columns. To do so, we again take the first, second, $\ldots$ $n^{\mathrm{th}}$ rows, with multipliers $b_{11}, b_{12} \ldots b_{1n}$ in that order, and add them all to the $n+1^{\mathrm{th}}$ row. In the same way we take the same first $n$ rows with multipliers $b_{21}, b_{22} \ldots b_{2n}$ in order and add them to the $n+2^{\mathrm{th}}$ row, and so on, until finally we add the rows from the first to the $n^{\mathrm{th}}$, multiplied by $b_{\nu 1}, b_{\nu 2} \ldots b_{\nu n}$, to the $n+\nu^{\mathrm{th}}$ row.

These operations then give the determinant:
\[
\FolioM{81}\setlength{\arraycolsep}{1pt}
\begin{aligned}
&R=\\
&\begin{vmatrix}
a_{11}, & a_{21}, & \ldots, & a_{\nu 1}, & -1 & 0 & 0 & \ldots & 0\\
a_{12}, & a_{22}, & \ldots, & a_{\nu 2}, & 0 & -1 & 0 & \ldots & 0\\
a_{13}, & a_{23}, & \ldots, & a_{\nu 3}, & 0 & 0 & -1 & \hdotsfor{2}\\
\vdots & \vdots & & \vdots & \hdotsfor{5}\\
a_{1,n}, & a_{2,n}, & \ldots, & a_{\nu n}, & 0 & 0 & 0 & \ldots & (-1)\\
a_{11}b_{11}+a_{12}b_{12}+\cdots a_{1n}b_{1n}, & a_{21}b_{11}+a_{22}b_{12}\cdots+a_{2n}b_{1n}, & \ldots, & a_{\nu 1}b_{11}+\cdots a_{\nu n}b_{1n}, & 0 & 0 & 0 & \ldots & 0\\
a_{11}b_{21}+a_{12}b_{22}+\cdots a_{1n}b_{2n}, & a_{21}b_{21}+a_{22}b_{22}\cdots a_{2n}b_{2n}, & \ldots, & a_{\nu 1}b_{21}+\cdots a_{\nu n}b_{2n}, & 0 & 0 & 0 & \ldots & 0\\
a_{11}b_{31}+a_{12}b_{32}\cdots a_{1n}b_{3n}, & a_{21}b_{31}+\cdots+a_{2n}b_{3n}, & \ldots, & a_{\nu 1}b_{31}+\cdots a_{\nu n}b_{3n}, & 0 & 0 & \hdotsfor{3}\\
a_{11}b_{41}\cdots+a_{1n}b_{4n}, & \hdotsfor{3} & 0 & \hdotsfor{3} & 0\\
\hdotsfor{9}\\
a_{11}b_{\nu 1}+a_{12}b_{\nu 2}\cdots a_{1n}b_{\nu n}, & a_{21}b_{\nu n}+\cdots a_{2n}b_{\nu n}, & \ldots, & a_{\nu 1}b_{\nu n}+\cdots a_{\nu n}b_{\nu n}, & 0 & 0 & 0 & \ldots & 0
\end{vmatrix}.
\end{aligned}
\]
If we expand this determinant\footnote{Translator's note: In the last row, the second and last entries of the left block should begin with \ensuremath{a_{21}b_{\nu 1}} and \ensuremath{a_{\nu 1}b_{\nu 1}}, not with \ensuremath{a_{21}b_{\nu n}} and \ensuremath{a_{\nu 1}b_{\nu n}}. Each is the sum of the products of corresponding elements of two rows.} by the last $n$ columns, then by Laplace's theorem it again breaks up into the product of two determinants, giving\footnote{Translator's note: In the fourth row of the second determinant, the first entry should end with \ensuremath{a_{1n}b_{4n}}, not \ensuremath{a_{1n}b_{1n}}, since the multipliers in this row come from the fourth row of the second matrix.}
\begin{gather*}
R=(-1)^{\bar\nu}\cdot
\begin{vmatrix}
-1 & 0 & 0 & \ldots & 0\\
0 & -1 & 0 & \ldots & 0\\
0 & 0 & -1 & \ldots & 0\\
\hdotsfor{4} & \\
\hdotsfor{4} & 0\\
0 & 0 & 0 & \ldots & -1
\end{vmatrix}\\
\cdot
\begin{vmatrix}
a_{11}b_{11}\cdots+a_{1n}b_{1n}, & a_{21}b_{11}+\cdots+a_{2n}b_{1n}, & \ldots, & a_{\nu 1}b_{11}+\cdots a_{\nu n}b_{1n}\\
a_{11}b_{21}\cdots+a_{1n}b_{2n}, & a_{21}b_{21}+\cdots+a_{2n}b_{2n}, & \ldots, & a_{\nu 1}b_{21}+\cdots a_{\nu n}b_{2n}\\
a_{11}b_{31}\cdots+a_{1n}b_{3n}, & a_{21}b_{31}+\cdots+a_{2n}b_{3n}, & \ldots, & a_{\nu 1}b_{31}+\cdots a_{\nu n}b_{3n}\\
a_{11}b_{41}\cdots+a_{1n}b_{1n}, & \hdotsfor{3}\\
\hdotsfor{4}\\
a_{11}b_{\nu 1}\cdots a_{1n}b_{\nu n}, & a_{21}b_{\nu 1}\cdots a_{2n}b_{\nu n}, & \ldots, & a_{\nu 1}b_{\nu 1}\cdots a_{\nu n}b_{\nu n}
\end{vmatrix}.
\end{gather*}
The value of the determinant with diagonal terms $(-1)$ is $(-1)^n$; on the other hand, the exponent $\bar\nu$ is the sum of all the first indices plus the sum of all the second indices of the diagonal term of this determinant, that is (cf. no.~\XR{55})\footnote{Translator's note: The second bracket is a sum of column indices and should read \ensuremath{[(\nu+1)+(\nu+2)+\cdots+(\nu+n)]}. This is the sum evaluated on the next line.},
\[
\begin{aligned}
\bar\nu&=[1+2+3\cdots+n]+[(\nu+1)(\nu+2)+\cdots(\nu+n)]\\
&=\frac{n(n+1)}{2}+n\cdot\nu+\frac{n(n+1)}{2}=n(n+1)+n\nu.
\end{aligned}
\]
Now $n(n+1)$ is certainly even, so we can write
\[
(-1)^{\bar\nu}=(-1)^{n(n+1)+n\nu}=(-1)^{n\cdot\nu}.
\]
\Folio{82}Thus
\[
(-1)^{\bar\nu}\cdot
\begin{vmatrix}
(-1) & 0 & 0 & \ldots & 0\\
0 & (-1) & 0 & \ldots & 0\\
0 & 0 & (-1) & \ldots & 0\\
\hdotsfor{5}\\
0 & 0 & 0 & \ldots & (-1)
\end{vmatrix}
=(-1)^{n\cdot\nu}\cdot(-1)^n=(-1)^{n(\nu+1)}.
\]
We get, then, $R=$
\[
\setlength{\arraycolsep}{2pt}
(-1)^{n(\nu+1)}
\begin{vmatrix}
a_{11}b_{11}+a_{12}b_{12}\cdots+a_{1n}b_{1n}, & a_{21}b_{11}+\cdots+a_{2n}b_{1n}, & \ldots, & a_{\nu 1}b_{11}+\cdots a_{\nu n}b_{1n}\\
a_{11}b_{21}+a_{12}b_{22}\cdots+a_{1n}b_{2n}, & a_{21}b_{21}+\cdots+a_{2n}b_{2n}, & \ldots, & a_{\nu 1}b_{21}+\cdots a_{\nu n}b_{2n}\\
a_{11}b_{31}+a_{12}b_{32}\cdots a_{1n}b_{3n}, & \hdotsfor{3}\\
a_{11}b_{41}+a_{12}b_{42}\cdots+a_{1n}b_{4n}, & \hdotsfor{3}\\
\hdotsfor{4}\\
a_{11}b_{\nu 1}+a_{12}b_{\nu 2}\cdots+a_{1n}b_{\nu n}, & a_{21}b_{\nu 1}+\cdots a_{2n}b_{\nu n}, & \ldots, & a_{\nu 1}b_{\nu 1}+\cdots a_{\nu n}b_{\nu n}
\end{vmatrix}.
\]

\Art{78}{78}{78. Expanding the determinant R by Laplace's method}\textit{Expanding the determinant $R$ by Laplace's method.} But we can also apply Laplace's method directly to express the determinant $R$ in a second way, without first reducing it to a lower degree. If we expand it by the determinants of the first $\nu$ columns, we get a sum of products of pairs of determinants, one taken from the matrix of the first $\nu$ columns and the other from the matrix of the last $n$ columns. The number of these products is the number of nonvanishing determinants that the matrix of the first $\nu$ columns supplies, and so is $\binom{n}{\nu}$. If we denote the determinants of the two matrices by $\Delta_\varrho^{(\nu)}$ and $D_\varrho^{(n)}$, respectively, we get
\weq{$A$}{
R=\sum_{\varrho=1}^{\varrho=\binom{n}{\nu}}(-1)^\varrho\cdot\Delta_\varrho^{(\nu)}\cdot D_\varrho^{(n)},
}
where the factor $(-1)^\varrho$ belongs to the corresponding determinant $D_\varrho^{(n)}$ in each case. If $\Delta_\varrho^{(\nu)}$ contains the rows
\[
i_1,\ i_2,\ i_3\cdots i_\nu,
\]
so that the matrix of this determinant taken from the first $\nu$ columns is given by\footnote{Translator's note: The last entry of the second row in (B) should be \ensuremath{a_{\nu i_2}}, not \ensuremath{a_{\nu i_3}}, and the first entry of the third row \ensuremath{a_{1i_3}}, not \ensuremath{a_{1i_2}}, since these rows are taken from the rows \ensuremath{i_2} and \ensuremath{i_3} of the transposed matrix.}
\weq{$B$}{
\Delta_\varrho^{(\nu)}=
\begin{vmatrix}
a_{1i_1} & a_{2i_1} & a_{3i_1} & \ldots & a_{\nu i_1}\\
a_{1i_2} & a_{2i_2} & a_{3i_2} & \ldots & a_{\nu i_3}\\
a_{1i_2} & a_{2i_3} & a_{3i_3} & \ldots & a_{\nu i_3}\\
\hdotsfor{5}\\
a_{1i_\nu} & a_{2i_\nu} & a_{3i_\nu} & \ldots & a_{\nu i_\nu}
\end{vmatrix},
}
\Folio{83}then the exponent in the factor $(-1)^\varrho$ is
\weq{$C$}{
\begin{aligned}
\varrho&=(1+2\cdots\nu)+(i_1+i_2\cdots+i_\nu)\\
&=\frac{\nu(\nu+1)}{2}+\sum_{\varrho=1}^{\varrho=\nu}i_\varrho
\end{aligned}
}
(cf. no.~\XR{55})\footnote{Translator's note: In (A), \ensuremath{\varrho} enumerates the summands; in (C) the same letter denotes the sign exponent. To distinguish them, the factor in (A) should read \ensuremath{(-1)^{s_\varrho}}, with (C) giving \ensuremath{s_\varrho=\nu(\nu+1)/2+\sum_{j=1}^{\nu}i_j} for the row set of that summand. Laplace's sign depends on the sums of the row and column indices, not on the ordinal number of the summand.}.

\Art{79}{79}{79. Computing Dϱ\^{}(n)}\textit{Computing $D_\varrho^{(n)}$.} The determinants $D_\varrho^{(n)}$ all have the property that their first $(n-\nu)$ rows,
\[
i_{\nu+1},\ i_{\nu+2}\cdots i_n,
\]
contain only zero elements apart from the element $(-1)$ that occurs once in each row; in row $i_\varrho$ it stands in the column that has the index $\nu+i_\varrho$ in the original determinant. Now imagine interchanging the columns in such a determinant $D_\varrho^{(n)}$ so that the columns containing the element $(-1)$ form the first $(n-\nu)$ columns, while keeping the column indices well ordered as far as possible. The matrix of such a determinant is then\footnote{Translator's note: In the first row of the lower block, the later occurrence of \ensuremath{b_{1i_2}} should be \ensuremath{b_{1i_3}}; in the second row of that block, the first occurrence of \ensuremath{b_{2i_{\nu+3}}} should be \ensuremath{b_{2i_{\nu+2}}}. The columns in the two groups retain their respective index orders. As an equality for the determinant before the interchange, the display also requires the sign of the column permutation. That sign is included in the corresponding determinant in (D).}
\[
\setlength{\arraycolsep}{3pt}
D_\varrho^{(n)}=
\begin{vmatrix}
-1 & 0 & 0 & \ldots & 0 & 0 & 0 & 0 & \ldots & 0\\
0 & -1 & 0 & \ldots & 0 & 0 & 0 & 0 & \ldots & 0\\
0 & 0 & -1 & \ldots & 0 & 0 & 0 & 0 & \ldots & 0\\
\vdots & \vdots & \vdots & & & & & & &\\
0 & 0 & 0 & \ldots & -1 & 0 & 0 & 0 & \ldots & 0\\
b_{1i_{\nu+1}} & b_{1i_{\nu+2}} & b_{1i_{\nu+3}} & \ldots & b_{1i_n} & b_{1i_1} & b_{1i_2} & b_{1i_2} & \ldots & b_{1i_\nu}\\
b_{2i_{\nu+1}} & b_{2i_{\nu+3}} & b_{2i_{\nu+3}} & \ldots & b_{2i_n} & b_{2i_1} & b_{2i_2} & \hdotsfor{2} & b_{2i_\nu}\\
\vdots & \vdots & & & & & & & &\\
b_{\nu i_{\nu+1}} & b_{\nu i_{\nu+2}} & b_{\nu i_{\nu+3}} & \ldots & b_{\nu i_n} & b_{\nu i_1} & b_{\nu i_2} & \hdotsfor{2} & b_{\nu i_\nu}
\end{vmatrix}.
\]
On expansion by Laplace's method it in turn breaks up into a product of two determinants, namely
\weq{$D$}{
D_\varrho^{(n)}=
\begin{vmatrix}
-1 & 0 & 0 & \ldots & 0\\
0 & -1 & 0 & \ldots & 0\\
0 & 0 & -1 & \ldots & 0\\
\hdotsfor{5}\\
0 & 0 & 0 & \ldots & -1
\end{vmatrix}
\cdot B_{\GInd{1\ 2\ 3\ \ldots\ n-\nu}{i_{\nu+1},\ i_{\nu+2}\ \cdots\ i_n}},
}
\Folio{84}where the matrix of the corresponding determinant is\footnote{Translator's note: The first entry of the second row should be \ensuremath{b_{2i_1}}, not a second \ensuremath{b_{2i_2}}, since the retained columns begin with \ensuremath{i_1,i_2} in that order.}
\[
B_{\GInd{1\ 2\ 3\ \ldots\ n-\nu}{i_{\nu+1},\ i_{\nu+2}\ \cdots\ i_n}}
=(-1)^{\bar\nu}
\begin{vmatrix}
b_{1i_1} & b_{1i_2} & \ldots & b_{1i_\nu}\\
b_{2i_2} & b_{2i_2} & \ldots & b_{2i_\nu}\\
\hdotsfor{4}\\
b_{\nu i_1} & b_{\nu i_2} & \ldots & b_{\nu i_\nu}
\end{vmatrix}.
\]
The determinant in equation $(D)$ whose diagonal is filled with the $(n-\nu)$ elements $(-1)$ has the value
\[
\begin{vmatrix}
-1 & 0 & 0 & 0 & \ldots & 0\\
0 & -1 & 0 & \hdotsfor{2} & 0\\
0 & 0 & -1 & \hdotsfor{2} & 0\\
\hdotsfor{6}\\
0 & 0 & 0 & 0 & \ldots & -1
\end{vmatrix}
=(-1)^{n-\nu}.
\]
All that remains is to find the exponent $\bar\nu$ in the factor $(-1)^{\bar\nu}$. By no.~\XR{48} \S~4, it is given by
\[
\begin{aligned}
\bar\nu&=(1\ \ 2\ \ 3\cdots\ (n-\nu))+(i_{\nu+1}\ \ i_{\nu+2}\ \ \cdots\ i_n)\\
&\quad+[1+2+3\cdots+(n-\nu)]+[i_{\nu+1}+i_{\nu+2}+\cdots i_n).
\end{aligned}
\]
The first two terms of this sum\footnote{Translator's note: The last index sum on the preceding line should end with a square bracket, as it does in the next display: \ensuremath{[i_{\nu+1}+i_{\nu+2}+\cdots+i_n]}.} have the value zero, since their indices are well ordered; thus
\[
\begin{aligned}
\bar\nu&=[1+2+3\cdots+(n-\nu)]+[i_{\nu+1}+i_{\nu+2}\cdots+i_n]\\
&=\frac{(n-\nu)(n-\nu+1)}{2}+\sum_{\varrho=1}^{\varrho=n-\nu}i_{\nu+\varrho}.
\end{aligned}
\]
Hence the determinant $D_\varrho^{(n)}$ is given by
\[
D_\varrho^{(n)}=(-1)^k
\begin{vmatrix}
b_{1i_1} & b_{1i_2} & \ldots & b_{1i_\nu}\\
b_{2i_1} & b_{2i_2} & \ldots & b_{2i_\nu}\\
\hdotsfor{4}\\
b_{\nu i_1} & b_{\nu i_2} & \ldots & b_{\nu i_\nu}
\end{vmatrix},
\]
where
\weq{$E$}{
k=(n-\nu)+\frac{(n-\nu)(n-\nu+1)}{2}+\sum_{\varrho=1}^{\varrho=n-\nu}i_{\nu+\varrho}.
}

\Art{80}{80}{80. Substituting the values of Dϱ\^{}(n) and Δϱ\^{}(ν) in the Laplace expansion of R}\textit{Substituting the values of $D_\varrho^{(n)}$ and $\Delta_\varrho^{(\nu)}$ in the Laplace expansion of $R$.} If we now substitute these values of $D_\varrho^{(n)}$ and $D_\varrho^{(\nu)}$ in equation $(A)$, we get\footnote{Translator's note: For \ensuremath{D_\varrho^{(\nu)}} read \ensuremath{\Delta_\varrho^{(\nu)}}, as in the title of this article. In the second determinant the first entry of the second row should again read \ensuremath{b_{2i_1}}. This is the entry in the first retained column of the determinant for \ensuremath{D_\varrho^{(n)}} just obtained.}
\[
R=\sum(-1)^\varrho\cdot(-1)^k
\begin{vmatrix}
a_{1i_1} & a_{2i_1} & \ldots & a_{\nu i_1}\\
a_{1i_2} & a_{2i_2} & \ldots & a_{\nu i_2}\\
\vdots & \hdotsfor{3}\\
a_{1i_\nu} & a_{2i_\nu} & \ldots & a_{\nu i_\nu}
\end{vmatrix}
\cdot
\begin{vmatrix}
b_{1i_1} & b_{1i_2} & \ldots & b_{1i_\nu}\\
b_{2i_2} & b_{2i_2} & \ldots & b_{2i_\nu}\\
\hdotsfor{4}\\
b_{\nu i_1} & b_{\nu i_2} & \ldots & b_{\nu i_\nu}
\end{vmatrix}.
\]

\Folio{85}All that remains is to simplify the exponent of $(-1)^{\varrho+k}$. From the relations $(C)$ and $(E)$ we have\footnote{Translator's note: In the second sum the index should be \ensuremath{i_{\nu+\varrho}}, not \ensuremath{i_{r+\varrho}}. This sum is taken from (E) and runs over the remaining row indices.}
\[
\varrho+k=\frac{\nu(\nu+1)}{2}+\sum_{\varrho=1}^{\varrho=\nu}i_\varrho+\sum_{\varrho=1}^{\varrho=n-\nu}i_{r+\varrho}+\frac{(n-\nu)(n-\nu+1)}{2}+n-\nu.
\]
Since the second and third terms on the right together are nothing other than the sum of all the indices from 1 to $n$, we get\footnote{Translator's note: The second line should read \ensuremath{\tfrac12(\nu^2+\nu+n^2+n+n^2-2\nu n+\nu^2+n-\nu)+n-\nu}. The three fractions on the first line have common denominator 2, and the last numerator contributes the linear term \ensuremath{n-\nu}.}
\[
\begin{aligned}
\varrho+k&=\frac{\nu(\nu+1)}{2}+\frac{n(n+1)}{2}+\frac{(n-\nu)(n-\nu+1)}{2}+n-\nu\\
&=(\nu^2+\nu+n^2+n+n^2-2\nu n+\nu^2+n-\tfrac{1}{2})+n-\nu\\
&=(\nu^2+n^2+n-n\cdot\nu)+n-\nu\\
&=(\nu^2-\nu+n^2+n)+n(1-\nu).
\end{aligned}
\]
The first term of this sum, $(\nu^2-\nu+n^2+n)$, is certainly even, so it can be left out; the second term, $n(1-\nu)$, is even or odd just as $n(1+\nu)$ is. We can therefore replace $\varrho+k$ by $n(1+\nu)$, so that our final result is
\[
R=(-1)^{n(\nu+1)}\sum
\begin{vmatrix}
a_{1i_1} & a_{2i_1} & \ldots & a_{\nu i_1}\\
a_{1i_2} & a_{2i_2} & \ldots & a_{\nu i_2}\\
\hdotsfor{4}\\
a_{1i_\nu} & a_{2i_\nu} & \ldots & a_{\nu i_\nu}
\end{vmatrix}
\cdot
\begin{vmatrix}
b_{1i_1} & b_{1i_2} & \ldots & b_{1i_\nu}\\
b_{2i_1} & b_{2i_2} & \ldots & b_{2i_\nu}\\
\hdotsfor{4}\\
b_{\nu i_1} & b_{\nu i_2} & \ldots & b_{\nu i_\nu}
\end{vmatrix},
\]
or, if we also transpose the matrix with elements $a_{k i_\varrho}$,\footnote{Translator's note: In the second determinant of \ensuremath{(F)} the first entry of the second row should be \ensuremath{b_{2i_1}}, not \ensuremath{a_{2i_1}}, as in the formula above.}
\weq{$F$}{
R=(-1)^{n(\nu+1)}\sum
\begin{vmatrix}
a_{1i_1} & a_{1i_2} & \ldots & a_{1i_\nu}\\
a_{2i_1} & a_{2i_2} & \ldots & a_{2i_\nu}\\
\hdotsfor{4}\\
a_{\nu i_1} & a_{\nu i_2} & \ldots & a_{\nu i_\nu}
\end{vmatrix}
\cdot
\begin{vmatrix}
b_{1i_1} & b_{1i_2} & \ldots & b_{1i_\nu}\\
a_{2i_1} & b_{2i_2} & \ldots & b_{2i_\nu}\\
\hdotsfor{4}\\
b_{\nu i_1} & b_{\nu i_2} & \ldots & b_{\nu i_\nu}
\end{vmatrix}.
}

\Art{81}{81}{81. Summary of the results of the preceding investigations}\textit{Summary of the results of the preceding investigations.} We have thus found two expansions of different forms for the determinant $R$, both of which bear a certain relation to the two matrices
\[
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1n}\\
a_{21} & a_{22} & a_{23} & \ldots & a_{2n}\\
\hdotsfor{5}\\
a_{\nu 1} & a_{\nu 2} & a_{\nu 3} & \ldots & a_{\nu n}
\end{vmatrix}
\quad\text{and}\quad
\begin{vmatrix}
b_{11} & b_{12} & b_{13} & \ldots & b_{1n}\\
b_{21} & b_{22} & b_{23} & \ldots & b_{2n}\\
\hdotsfor{5}\\
b_{\nu 1} & b_{\nu 2} & b_{\nu 3} & \ldots & b_{\nu n}
\end{vmatrix},
\]
where $n>\nu$. If we combine the two matrices, on the one hand, in the way prescribed by the rule for the
\Folio{86}multiplication of determinants, we get the first expression for $R$ (no.~\XR{77}). On the other hand, if we multiply each determinant of the first matrix by the corresponding one of the other matrix, that is, the one formed from columns with the same indices, and add the $\binom{n}{\nu}$ products so formed, we get the second expression for $R$ (no.~\XR{80}, $F$). The factor $(-1)^{n(\nu+1)}$ occurs in both expansions, so that on dividing by this factor we get the relation\footnote{Translator's note: In the first determinant of the sum, the second entry of the first row should be \ensuremath{a_{1i_2}}, not \ensuremath{a_{2i_2}}. As in (F), the row comes from the first row of the first matrix, with columns taken in the indicated order.}
\begin{gather*}
\begin{vmatrix}
a_{11}b_{11}+a_{12}b_{12}+\cdots a_{1n}b_{1n}, & a_{21}b_{11}+\cdots a_{2n}b_{1n}, & \cdots, & a_{\nu 1}b_{11}+\cdots a_{\nu n}b_{1n}\\
a_{11}b_{21}+a_{12}b_{22}+\cdots a_{1n}b_{2n}, & a_{21}b_{21}+\cdots a_{2n}b_{2n}, & \cdots, & a_{\nu 1}b_{21}+\cdots a_{\nu n}b_{2n}\\
a_{11}b_{31}\GDots, & a_{21}b_{31}+\GDots, & \cdots, & a_{\nu 1}b_{31}\GDots\\
\hdotsfor{4}\\
a_{11}b_{\nu 1}+a_{12}b_{\nu 2}+\cdots a_{1n}b_{\nu n}, & a_{21}b_{\nu 1}\cdots a_{2n}b_{\nu n}, & \cdots, & a_{\nu 1}b_{\nu 1}+\cdots a_{\nu n}b_{\nu n}
\end{vmatrix}\\
=\sum
\begin{vmatrix}
a_{1i_1} & a_{2i_2} & \ldots & a_{1i_\nu}\\
a_{2i_1} & a_{2i_2} & \ldots & a_{2i_\nu}\\
\hdotsfor{4}\\
a_{\nu i_1} & a_{\nu i_2} & \ldots & a_{\nu i_\nu}
\end{vmatrix}
\cdot
\begin{vmatrix}
b_{1i_1} & b_{1i_2} & \ldots & b_{1i_\nu}\\
b_{2i_1} & b_{2i_2} & \ldots & b_{2i_\nu}\\
\hdotsfor{4}\\
b_{\nu i_1} & b_{\nu i_2} & \ldots & b_{\nu i_\nu}
\end{vmatrix}\\
=
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1n}\\
a_{21} & a_{22} & a_{23} & \ldots & a_{2n}\\
\hdotsfor{5}\\
a_{\nu 1} & a_{\nu 2} & \hdotsfor{2} & a_{\nu n}
\end{vmatrix}
\cdot
\begin{vmatrix}
b_{11} & b_{12} & b_{13} & \ldots & b_{1n}\\
b_{21} & b_{22} & b_{23} & \ldots & b_{2n}\\
\hdotsfor{5}\\
b_{\nu 1} & b_{\nu 2} & b_{\nu 3} & \ldots & b_{\nu n}
\end{vmatrix}.
\end{gather*}
Here the last product, that is, the product of the two matrices, is of course only symbolic: it stands for the immediately preceding sum of products of pairs of corresponding determinants of the $\nu^{\mathrm{th}}$ degree from the two matrices. So as long as $n>\nu$, the product of the two matrices, formed by multiplying rows by rows, gives a determinant $R$ which in general does not vanish.

\Art{82}{82}{82. Discussion of the case in which the number of rows in both matrices exceeds the number of columns}\textit{Discussion of the case in which the number of rows in both matrices exceeds the number of columns.} But if $n<\nu$, that is, the number of rows is greater than the number of columns, then the process of multiplication denoted symbolically by
\weq{$G$}{
\begin{vmatrix}
a_{11} & a_{12} & \ldots & a_{1n}\\
a_{21} & a_{22} & \ldots & a_{2n}\\
\hdotsfor{4}\\
\hdotsfor{4}\\
a_{\nu 1} & a_{\nu 2} & \ldots & a_{\nu n}
\end{vmatrix}
\cdot
\begin{vmatrix}
b_{11} & b_{12} & \ldots & b_{1n}\\
b_{21} & b_{22} & \ldots & b_{2n}\\
\hdotsfor{4}\\
\hdotsfor{4}\\
b_{\nu 1} & b_{\nu 2} & \ldots & b_{\nu n}
\end{vmatrix}
}
\Folio{87}leads (if we again form the elements of the product determinant by multiplying rows by rows) to a determinant
\[
R=
\begin{vmatrix}
a_{11}b_{11}\cdots+a_{1n}b_{1n}, & a_{21}b_{11}\cdots+a_{2n}b_{1n}, & \cdots, & a_{\nu 1}b_{11}\cdots+a_{\nu n}b_{1n}\\
a_{11}b_{21}\cdots+a_{1n}b_{2n}, & a_{21}b_{21}\cdots+a_{2n}b_{2n}, & \cdots, & a_{\nu 1}b_{21}\cdots+a_{\nu n}b_{2n}\\
a_{11}b_{31}\cdots+a_{1n}b_{3n}, & \hdotsfor{3}\\
\hdotsfor{4}\\
a_{11}b_{\nu 1}\cdots+a_{1n}b_{\nu n}, & a_{21}b_{\nu 1}\cdots+a_{2n}b_{\nu n}, & \cdots, & a_{\nu 1}b_{\nu 1}\cdots+a_{\nu n}b_{\nu n}
\end{vmatrix},
\]
which, however, vanishes identically. For we would get precisely the same determinant if we first extended each of the two matrices in $(G)$ by the requisite number of columns whose elements are all zero, to make them matrices that represent determinants, and then multiplied the two determinants in the way indicated. But since the factors here have the value zero, their product vanishes too; that is, the determinant $R$ vanishes identically when $\nu>n$.

Putting our results together, then, we arrive at the theorem:
\begin{quote} ``The determinant $R$ is equal to the product of two $n$-rowed determinants when $\nu=n$; it breaks up into the sum of $\binom{n}{\nu}$ products of pairs of corresponding $\nu$-rowed determinants when $n>\nu$; finally, it vanishes identically when $n<\nu$.'' \end{quote}

\Art{83}{83}{83. Example}\textit{Example} 1.\footnote{Translator's note: In the first product of the last line, the left determinant should have \ensuremath{a_1,a_2} as its second row, not \ensuremath{b_1,b_2}. It is the minor of the first matrix formed from columns 1 and 2.}
\begin{gather*}
\begin{vmatrix}
x_1 & x_2 & x_3\\
a_1 & a_2 & a_3
\end{vmatrix}
\cdot
\begin{vmatrix}
y_1 & y_2 & y_3\\
b_1 & b_2 & b_3
\end{vmatrix}\\
=
\begin{vmatrix}
x_1y_1+x_2y_2+x_3y_3, & a_1y_1+a_2y_2+a_3y_3\\
x_1b_1+x_2b_2+x_3b_3, & a_1b_1+a_2b_2+a_3b_3
\end{vmatrix}\\
=
\begin{vmatrix}x_1 & x_2\\ b_1 & b_2\end{vmatrix}\cdot\begin{vmatrix}y_1 & y_2\\ b_1 & b_2\end{vmatrix}
+\begin{vmatrix}x_1 & x_3\\ a_1 & a_3\end{vmatrix}\cdot\begin{vmatrix}y_1 & y_3\\ b_1 & b_3\end{vmatrix}
+\begin{vmatrix}x_2 & x_3\\ a_2 & a_3\end{vmatrix}\cdot\begin{vmatrix}y_2 & y_3\\ b_2 & b_3\end{vmatrix}.
\end{gather*}

\textit{Example} 2.\footnote{Translator's note: The entries of the first column of the product determinant should be \ensuremath{u_1a_j+v_1b_j} for \ensuremath{j=1,2,3}. Each is formed by multiplying the row \ensuremath{(u_1,v_1)} by the row \ensuremath{(a_j,b_j)} and adding the two products.}
\begin{gather*}
\begin{vmatrix}u_1 & v_1\\ u_2 & v_2\\ u_3 & v_3\end{vmatrix}
\cdot
\begin{vmatrix}a_1 & b_1\\ a_2 & b_2\\ a_3 & b_3\end{vmatrix}
=
\begin{vmatrix}
v_1a_1+v_1b_1, & u_2a_1+v_2b_1, & u_3a_1+v_3b_1\\ v_1a_2+v_1b_2, & u_2a_2+v_2b_2, & u_3a_2+v_3b_2\\
v_1a_3+v_1b_3, & u_2a_3+v_2b_3, & u_3a_3+v_3b_3
\end{vmatrix}\\
=
\begin{vmatrix}u_1 & v_1 & 0\\ u_2 & v_2 & 0\\ u_3 & v_3 & 0\end{vmatrix}
\cdot
\begin{vmatrix}a_1 & b_1 & 0\\ a_2 & b_2 & 0\\ a_3 & b_3 & 0\end{vmatrix}
=0.
\end{gather*}

\Art{84}{84}{84. Example}\textit{Example} 3. We will make one more use of the representation of a determinant as a sum of products, as in Example 1,
\Folio{88}to derive a formula of analytic geometry. As is well known, the three direction cosines of a line in space satisfy the relation
\[
1=\cos^2\alpha+\cos^2\beta+\cos^2\gamma,
\]
and the angle this line makes with a second line with direction cosines $\cos\alpha_1$, $\cos\beta_1$, $\cos\gamma_1$ is given by
\[
\cos v=\cos\alpha\cos\alpha_1+\cos\beta\cos\beta_1+\cos\gamma\cos\gamma_1.
\]
In view of these two relations we can also write the determinant\footnote{Translator's note: To represent \ensuremath{\sin^2 v}, the determinant should have 1 on the diagonal and \ensuremath{\cos v} off the diagonal. In the order printed it has the value \ensuremath{\cos^2 v-1=-\sin^2 v}.}
\[
\begin{vmatrix}\cos v & 1\\ 1 & \cos v\end{vmatrix}=\sin^2 v
\]
as\footnote{Translator's note: In the upper right entry, \ensuremath{\cos\gamma+\cos\gamma_1} should be \ensuremath{\cos\gamma\cos\gamma_1}. The scalar product is symmetric and both off-diagonal entries represent the preceding expression for \ensuremath{\cos v}.}
\[
\begin{vmatrix}
\cos^2\alpha+\cos^2\beta+\cos^2\gamma, & \cos\alpha\cos\alpha_1+\cos\beta\cos\beta_1+\cos\gamma+\cos\gamma_1\\
\cos\alpha\cos\alpha_1+\cos\beta\cos\beta_1+\cos\gamma\cos\gamma_1, & \cos^2\alpha_1+\cos^2\beta_1+\cos^2\gamma_1
\end{vmatrix}. \]
But by Example 1 this breaks up into the three products of two determinants each, so we get
\[
\sin^2v=
\begin{vmatrix}\cos\alpha & \cos\beta\\ \cos\alpha_1 & \cos\beta_1\end{vmatrix}^2
+\begin{vmatrix}\cos\beta & \cos\gamma\\ \cos\beta_1 & \cos\gamma_1\end{vmatrix}^2
+\begin{vmatrix}\cos\gamma & \cos\alpha\\ \cos\gamma_1 & \cos\alpha_1\end{vmatrix}^2.
\]

\SecMark{Adjoint determinants and corresponding matrices}\GSec{7}{Adjoint determinants and corresponding matrices.}

\Art{85}{85}{85. Definition of the adjoint determinant}\textit{Definition of the adjoint determinant.} A determinant with $n^2$ elements $a_{ik}$ also has $n^2$ subdeterminants $A_{ik}$, from which, just as from the elements $a_{ik}$ themselves, we can put together the matrix of a determinant. If the matrix of the original determinant is
\[
\Delta=
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1n}\\
a_{21} & a_{22} & \hdotsfor{2} & a_{2n}\\
a_{31} & \hdotsfor{4}\\
\hdotsfor{5}\\
a_{n1} & a_{n2} & \hdotsfor{2} & a_{nn}
\end{vmatrix},
\]
the one formed from the corresponding subdeterminants is
\[
D=
\begin{vmatrix}
A_{11} & A_{12} & A_{13} & \ldots & A_{1n}\\
A_{21} & A_{22} & \hdotsfor{2} & A_{2n}\\
A_{31} & \hdotsfor{4}\\
\hdotsfor{5}\\
A_{n1} & A_{n2} & \hdotsfor{2} & A_{nn}
\end{vmatrix}.
\]
We call $D$ the \Example{2}\textit{adjoint} determinant of $\Delta$. When we examine this adjoint determinant, two questions at once come
\Folio{89}to mind: 1) What is the value of the determinant itself? 2) What are the values of the subdeterminants of the first order and of the other orders?

\Art{86}{86}{86. Computing the value of the adjoint determinant}\textit{Computing the value of the adjoint determinant.} To answer the first question we form the product of the two determinants $D$ and $\Delta$. We get\footnote{Translator's note: Multiplication of rows by rows gives \ensuremath{\sum_{k=1}^{n}a_{ik}A_{jk}} in position \ensuremath{(i,j)}. Thus the last term of the second entry in the last row should be \ensuremath{a_{nn}A_{2n}}, and the last diagonal entry should read \ensuremath{a_{n1}A_{n1}+\cdots+a_{nn}A_{nn}}.}
\begin{gather*}
\setlength{\arraycolsep}{2pt}
\begin{vmatrix}
a_{11}A_{11}+a_{12}A_{12}+\cdots a_{1n}A_{1n}, & a_{11}A_{21}+a_{12}A_{22}+\cdots+a_{1n}A_{2n}, & \ldots, & a_{11}A_{n1}\cdots+a_{1n}A_{nn} \\
a_{21}A_{11}+a_{22}A_{12}\cdots+a_{2n}A_{1n}, & a_{21}A_{21}+a_{22}A_{22}\cdots+a_{2n}A_{2n}, & \ldots, & a_{21}A_{n1}\cdots+a_{2n}A_{nn} \\
a_{31}A_{11}+\cdots+a_{3n}A_{1n}, & \hdotsfor{3} \\
\hdotsfor{4} \\
a_{n1}A_{11}\cdots+a_{nn}A_{1n}, & a_{n1}A_{21}+a_{n2}A_{22}\cdots+a_{nn}A_{1n}, & \ldots, & a_{n1}A_{n1}+a_{nn}A_{nn}
\end{vmatrix}\\
= D\cdot\Delta.
\end{gather*}
In this determinant, by the relations $(C)$ in no.~\XR{32}, all the elements off the diagonal vanish, while the $n$ elements on it have the value $\Delta$. It therefore reduces to its diagonal term, giving the relation
\weq{1}{D\cdot\Delta=\Delta^n,}
or
\[
D=\Delta^{n-1}.
\]

\Art{87}{87}{87. Computing a minor of arbitrary order of the adjoint determinant}\textit{Computing a minor of arbitrary order of the adjoint determinant.} The second question can also be settled with the help of the product theorem for determinants. For this we need only begin by extending the matrix of the $(n-\varrho)^{\mathrm{th}}$-order subdeterminant to a matrix with $n^2$ elements, and Laplace's theorem gives us a simple way to do that.

Suppose first that the given subdeterminant of $D$ is represented by
\[
D^{(n-\varrho)}=
\begin{vmatrix}
A_{11} & A_{12} & A_{13} & \ldots & A_{1\varrho} \\
A_{21} & A_{22} & \hdotsfor{2} & A_{2\varrho} \\
A_{31} & \hdotsfor{4} \\
\hdotsfor{5} \\
A_{\varrho 1} & A_{\varrho 2} & \hdotsfor{2} & A_{\varrho\varrho}
\end{vmatrix}.
\]
We extend this matrix by first appending $(n-\varrho)$ more elements of value $1$ along the diagonal. We fill the remaining places below the $\varrho^{\mathrm{th}}$ row with the element $0$, while in the places to the right of the $\varrho^{\mathrm{th}}$ column we put the elements $A_{ik}$ that already occupy those places in the original determinant $D$. The matrix of $D^{(n-\varrho)}$ then becomes:
\weq{2}{\FolioM{90}D^{(n-\varrho)}=
\begin{vmatrix}
A_{11} & A_{12} & \ldots & A_{1\varrho} & A_{1,\varrho+1} & \multicolumn{2}{c}{\ldots} & A_{1n} \\
A_{21} & A_{22} & \ldots & A_{2\varrho} & A_{2,\varrho+1} & \multicolumn{2}{c}{\ldots} & A_{2n} \\
\vdots & \vdots & & \vdots & \vdots & & & \vdots \\
A_{\varrho 1} & A_{\varrho 2} & \ldots & A_{\varrho\varrho} & A_{\varrho,\varrho+1} & \multicolumn{2}{c}{\ldots} & A_{\varrho n} \\
0 & 0 & \ldots & 0 & 1 & 0 & \ldots & 0 \\
0 & 0 & \ldots & 0 & 0 & 1 & \ldots & 0 \\
\hdotsfor{8} \\
0 & 0 & \ldots & 0 & 0 & 0 & \ldots & 1
\end{vmatrix}.}
Once again we multiply the resulting determinant by the determinant $\Delta$.

The product is represented by\footnote{Translator's note: In the fifth row of the product read \ensuremath{a_{\varrho,\varrho+2}} for \ensuremath{a_{\varrho,\varrho-2}}, as in the other rows.}
\begin{gather*}
\setlength{\arraycolsep}{3pt}
\Delta\cdot D^{(n-\varrho)}=
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1n} \\
a_{21} & a_{22} & a_{23} & \ldots & a_{2n} \\
a_{31} & \hdotsfor{3} & a_{3n} \\
\hdotsfor{5} \\
a_{\varrho 1} & a_{\varrho 2} & a_{\varrho 3} & \ldots & a_{\varrho n} \\
a_{\varrho+1,1} & \hdotsfor{3} & a_{\varrho+1,n} \\
\hdotsfor{5} \\
a_{n1} & a_{n2} & \hdotsfor{2} & a_{nn}
\end{vmatrix}
\cdot
\begin{vmatrix}
A_{11} & A_{12} & \ldots & A_{1\varrho} & A_{1,\varrho+1} & \multicolumn{2}{c}{\ldots} & A_{1n} \\
A_{21} & A_{22} & \ldots & A_{2\varrho} & A_{2,\varrho+1} & \multicolumn{2}{c}{\ldots} & A_{2n} \\
A_{31} & \hdotsfor{7} \\
\hdotsfor{8} \\
A_{\varrho 1} & A_{\varrho 2} & \ldots & A_{\varrho\varrho} & A_{\varrho,\varrho+1} & \multicolumn{2}{c}{\ldots} & A_{\varrho n} \\
0 & 0 & \ldots & 0 & 1 & 0 & \ldots & 0 \\
0 & 0 & \ldots & 0 & 0 & 1 & \ldots & 0 \\
0 & 0 & \ldots & 0 & 0 & 0 & \ldots & 1
\end{vmatrix}\\
\setlength{\arraycolsep}{2pt}
=
\begin{vmatrix}
a_{11}A_{11}\cdots+a_{1n}A_{1n}, & \ldots, & a_{11}A_{\varrho1}\cdots+a_{1n}A_{\varrho n}, & a_{1,\varrho+1}, & a_{1,\varrho+2}, & \ldots, & a_{1n} \\
a_{21}A_{11}\cdots+a_{2n}A_{1n}, & \ldots, & a_{21}A_{\varrho1}\cdots+a_{2n}A_{\varrho n}, & a_{2,\varrho+1}, & a_{2,\varrho+2}, & \ldots, & a_{2n} \\
a_{31}A_{11} & \hdotsfor{2} & a_{3,\varrho+1}, & \cdots, & \ldots, & a_{3n} \\
\hdotsfor{7} \\
a_{\varrho1}A_{11}\cdots+a_{\varrho n}A_{1n}, & \ldots, & a_{\varrho1}A_{\varrho,1}\cdots+a_{\varrho n}A_{\varrho n}, & a_{\varrho,\varrho+1}, & a_{\varrho,\varrho-2}, & \ldots, & a_{\varrho n} \\
a_{\varrho+1,1}A_{11} & \hdotsfor{2} & a_{\varrho+1,\varrho+1} & \hdotsfor{2} & a_{\varrho+1,n} \\
\hdotsfor{7} \\
a_{n1}A_{11}\cdots+a_{nn}A_{1n}, & \ldots, & a_{n1}A_{\varrho1}\cdots+a_{nn}A_{\varrho n}, & a_{n,\varrho+1}, & a_{n,\varrho+2}, & \ldots, & a_{nn}
\end{vmatrix}\\
=
\begin{vmatrix}
\Delta & 0 & 0 & \ldots & 0, & a_{1,\varrho+1}, & a_{1,\varrho+2}, & \ldots, & a_{1n} \\
0 & \Delta & 0 & \ldots & 0, & a_{2,\varrho+1}, & a_{2,\varrho+2}, & \ldots, & a_{2n} \\
0 & 0 & \Delta & \ldots & 0, & a_{3,\varrho+1}, & \hdotsfor{3} \\
\hdotsfor{9} \\
0 & 0 & 0 & \ldots & \Delta, & a_{\varrho,\varrho+1}, & \hdotsfor{2} & a_{\varrho n} \\
0 & 0 & 0 & \ldots & 0, & a_{\varrho+1,\varrho+1}, & \hdotsfor{2} & a_{\varrho+1,n} \\
\hdotsfor{4} & 0 & \hdotsfor{4} \\
& & & & \vdots & & & & \\
0 & 0 & 0 & \ldots & 0, & a_{n,\varrho+1}, & \hdotsfor{2} & a_{nn}
\end{vmatrix}.
\end{gather*}
\Folio{91}By Laplace's theorem the last determinant reduces to the product $\Delta^\varrho\cdot A_{\GInd{12\ldots\varrho}{12\ldots\varrho}}$, so that we get
\weq{3}{
\begin{aligned}
\Delta\cdot D^{(n-\varrho)}&=\Delta\cdot
\begin{vmatrix}
A_{11} & A_{12} & \ldots & A_{1\varrho} \\
A_{21} & A_{22} & \ldots & A_{2\varrho} \\
\hdotsfor{4} \\
\hdotsfor{4} \\
A_{\varrho 1} & A_{\varrho 2} & \ldots & A_{\varrho\varrho}
\end{vmatrix}\\
&=\Delta^\varrho\cdot
\begin{vmatrix}
a_{\varrho+1,\varrho+1}, & a_{\varrho+1,\varrho+2}, & \ldots, & a_{\varrho+1,n} \\
a_{\varrho+2,\varrho+1}, & a_{\varrho+2,\varrho+2}, & \ldots, & a_{\varrho+2,n} \\
\hdotsfor{4} \\
a_{n,\varrho+1}, & a_{n,\varrho+2}, & \ldots, & a_{nn}
\end{vmatrix},
\end{aligned}}
or, on dividing by $\Delta$,
\weq{4}{D^{(n-\varrho)}=A_{\GInd{12\ldots\varrho}{12\ldots\varrho}}\cdot\Delta^{\varrho-1}.}
Now the determinant $A_{\GInd{12\ldots\varrho}{12\ldots\varrho}}$ is formed from $\Delta$ by deleting the rows and columns that intersect at the elements of the matrix
\[
\begin{vmatrix}
a_{11} & a_{12} & \ldots & a_{1\varrho} \\
a_{21} & a_{22} & \ldots & a_{2\varrho} \\
\hdotsfor{4} \\
a_{\varrho 1} & a_{\varrho 2} & \ldots & a_{\varrho\varrho}
\end{vmatrix},
\]
that is, at precisely those elements of $\Delta$ whose first-order minors make up the elements of the minor $D^{(n-\varrho)}$.

\Art{88}{88}{88. Discussion of the general case}\textit{Discussion of the general case.} Relation (4) applies at first to the special $(n-\varrho)^{\mathrm{th}}$-order minor whose elements occupy the first $\varrho^2$ places in $D$. If the minor is chosen arbitrarily, say
\[
D^{(n-\varrho)}=
\begin{vmatrix}
A_{i_1k_1}, & A_{i_1k_2} & \ldots & A_{i_1k_\varrho} \\
A_{i_2k_1}, & A_{i_2k_2} & \ldots & A_{i_2k_\varrho} \\
A_{i_3k_1} & \hdotsfor{3} \\
\hdotsfor{4} \\
A_{i_\varrho k_1}, & A_{i_\varrho k_2} & \ldots & A_{i_\varrho k_\varrho}
\end{vmatrix},
\]
we can compute its value in much the same way. We again extend the matrix of this minor, in the way described in no.~\XR{87},
\Folio{92}to a matrix with $n^2$ elements, first adjoining the $(n-\varrho)$ columns that were deleted to leave the columns of the minor, of course keeping them as well ordered as possible and arranging their elements in rows corresponding to those of the minor. We then increase the number of rows in the resulting matrix just as in the special case. The determinant $D^{(n-\varrho)}$, including its sign, is then represented by the matrix
\[
\setlength{\arraycolsep}{3pt}
D^{(n-\varrho)}=
\begin{vmatrix}
A_{i_1k_1} & A_{i_1k_2} & A_{i_1k_3} & \ldots & A_{i_1k_\varrho} & A_{i_1k_{\varrho+1}} & A_{i_1k_{\varrho+2}} & \ldots & A_{i_1k_n} \\
A_{i_2k_1} & A_{i_2k_2} & \hdotsfor{2} & A_{i_2k_\varrho} & A_{i_2k_{\varrho+1}} & \hdotsfor{2} & A_{i_2k_n} \\
A_{i_3k_1} & \hdotsfor{8} \\
\hdotsfor{9} \\
A_{i_\varrho k_1} & A_{i_\varrho k_2} & \hdotsfor{2} & A_{i_\varrho k_\varrho} & A_{i_\varrho k_{\varrho+1}} & A_{i_\varrho k_{\varrho+2}} & \ldots & A_{i_\varrho k_n} \\
0 & 0 & \hdotsfor{2} & 0 & 1 & 0 & \ldots & 0 \\
0 & 0 & \hdotsfor{2} & 0 & 0 & 1 & \ldots & 0 \\
\hdotsfor{9} \\
0 & 0 & \hdotsfor{2} & 0 & 0 & 0 & \ldots & 1
\end{vmatrix}.
\]
If now, in the determinant $\Delta$ as well, we use cyclic interchange to bring the elements $a_{i_\mu k_\mu}$ corresponding to the elements $A_{i_\mu k_\mu}$ of the minor $D^{(n-\varrho)}$ into the first $\varrho^2$ places\footnote{Translator's note: Read \ensuremath{A_{i_\alpha k_\beta}} and \ensuremath{a_{i_\alpha k_\beta}}, with \ensuremath{\alpha} and \ensuremath{\beta} each running independently from \ensuremath{1} to \ensuremath{\varrho}. The repeated index as printed selects only the diagonal of the block.}, then by the developments in no.~\XR{48} the resulting matrix has the value
\[
\begin{vmatrix}
a_{i_1k_1} & a_{i_1k_2} & \ldots & a_{i_1k_\varrho} & a_{i_1k_{\varrho+1}} & \ldots & a_{i_1k_n} \\
a_{i_2k_1} & a_{i_2k_2} & \ldots & a_{i_2k_\varrho} & a_{i_2k_{\varrho+1}} & \ldots & a_{i_2k_n} \\
a_{i_3k_1} & \hdotsfor{6} \\
\hdotsfor{7} \\
a_{i_nk_1} & a_{i_nk_2} & \ldots & a_{i_nk_\varrho} & a_{i_nk_{\varrho+1}} & \ldots & a_{i_nk_n}
\end{vmatrix}
=(-1)^\nu\cdot\Delta,
\]
where
\[
\nu=(i_1\ i_2\ i_3\ \ldots\ i_\varrho)+(k_1\ k_2\ \ldots\ k_\varrho)+\sum_{\sigma=1}^{\sigma=\varrho}i_\sigma+\sum_{\sigma=1}^{\sigma=\varrho}k_\sigma.
\]
If we now form the product of the two determinants $D^{(n-\varrho)}$ and $(-1)^\nu\Delta$, using their matrices as rearranged, then multiplication of the elements by rows gives
\[
\FolioM{93}(-1)^{\nu}\cdot \Delta \cdot D^{(n-\varrho)} =
\setlength{\arraycolsep}{4pt}
\begin{vmatrix}
\Delta & 0 & 0 & \ldots & 0 & a_{i_1 k_{\varrho+1}} & a_{i_1 k_{\varrho+2}} & \ldots & a_{i_1 k_n} \\
0 & \Delta & 0 & \ldots & 0 & a_{i_2 k_{\varrho+1}} & a_{i_2 k_{\varrho+2}} & \ldots & a_{i_2 k_n} \\
0 & 0 & \Delta & \ldots & 0 & a_{i_3 k_{\varrho+1}} & \hdotsfor{3} \\
\hdotsfor{9} \\
0 & 0 & 0 & \ldots & \Delta & a_{i_\varrho k_{\varrho+1}} & a_{i_\varrho k_{\varrho+2}} & \ldots & a_{i_\varrho k_n} \\
0 & 0 & 0 & \ldots & 0 & a_{i_{\varrho+1} k_{\varrho+1}} & a_{i_{\varrho+1} k_{\varrho+2}} & \ldots & a_{i_{\varrho+1} k_n} \\
0 & \hdotsfor{3} & 0 & a_{i_{\varrho+2} k_{\varrho+1}} & \hdotsfor{3} \\
\hdotsfor{9} \\
0 & 0 & 0 & \ldots & 0 & a_{i_n k_{\varrho+1}} & a_{i_n k_{\varrho+2}} & \ldots & a_{i_n k_n}
\end{vmatrix}.
\]
By Laplace's theorem this determinant again splits into the product of two others, so that we get
\weq{$A$}{
(-1)^{\nu}\cdot \Delta \cdot D^{(n-\varrho)} = \Delta^{\varrho}\cdot
\begin{vmatrix}
a_{i_{\varrho+1} k_{\varrho+1}} & a_{i_{\varrho+1} k_{\varrho+2}} & \ldots & a_{i_{\varrho+1} k_n} \\
a_{i_{\varrho+2} k_{\varrho+1}} & a_{i_{\varrho+2} k_{\varrho+2}} & \ldots & a_{i_{\varrho+2} k_n} \\
a_{i_{\varrho+3} k_{\varrho+1}} & \hdotsfor{3} \\
\hdotsfor{4} \\
a_{i_n k_{\varrho+1}} & a_{i_n k_{\varrho+2}} & \ldots & a_{i_n k_n}
\end{vmatrix}.
}
Now the matrix on the right, multiplied by $(-1)^{\nu}$, represents precisely the minor $A_{\GInd{i_1 i_2 \ldots i_\varrho}{k_1 k_2 \ldots k_\varrho}}$, that is, the corresponding determinant of the subdeterminant of $\Delta$ whose elements correspond to the elements of the minor $D^{(n-\varrho)}$. So if we multiply equation $(A)$ by $(-1)^{\nu}$ and divide it by $\Delta$, we get
\[
D^{(n-\varrho)} = \Delta^{\varrho-1}\cdot A_{\GInd{i_1 i_2 \ldots i_\varrho}{k_1 k_2 \ldots k_\varrho}}.
\]
We can therefore state the theorem:
\begin{quote} ``A minor of the $\varrho^{\mathrm{th}}$ degree of the adjoint determinant $D$ of $\Delta$ is equal to the product of the $(\varrho-1)^{\mathrm{th}}$ power of $\Delta$ and the corresponding determinant of the minor of $\Delta$ whose elements $a_{ik}$ correspond to the elements $A_{ik}$ of the minor of $D$.'' \end{quote}

\Art{89}{89}{89. Example}\textit{Example.} Let
\[
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{15} \\
a_{21} & a_{22} & \hdotsfor{2} & a_{25} \\
a_{31} & \hdotsfor{4} \\
\hdotsfor{5} \\
a_{51} & \hdotsfor{3} & a_{55}
\end{vmatrix}
\quad\text{and}\quad
\begin{vmatrix}
A_{11} & A_{12} & \ldots & A_{15} \\
A_{21} & \hdotsfor{2} & A_{25} \\
\hdotsfor{4} \\
\hdotsfor{4} \\
A_{51} & A_{52} & \ldots & A_{55}
\end{vmatrix}
\]
\Folio{94}be the determinant $\Delta$ and its adjoint $D$; the value of the minor
\[
D^{(3)} =
\begin{vmatrix}
A_{31} & A_{32} \\
A_{41} & A_{42}
\end{vmatrix}
\]
is then found from the product
\begin{align*}
(-1)^{\nu}\, \Delta \cdot D^{(3)} &=
\begin{vmatrix}
a_{31} & a_{32} & a_{33} & a_{34} & a_{35} \\
a_{41} & a_{42} & a_{43} & a_{44} & a_{45} \\
a_{11} & a_{12} & a_{13} & a_{14} & a_{15} \\
a_{21} & a_{22} & a_{23} & a_{24} & a_{25} \\
a_{51} & a_{52} & a_{53} & a_{54} & a_{55}
\end{vmatrix}
\cdot
\begin{vmatrix}
A_{31} & A_{32} & A_{33} & A_{34} & A_{35} \\
A_{41} & A_{42} & A_{43} & A_{44} & A_{45} \\
0 & 0 & 1 & 0 & 0 \\
0 & 0 & 0 & 1 & 0 \\
0 & 0 & 0 & 0 & 1
\end{vmatrix} \\
&=
\begin{vmatrix}
\Delta & 0 & a_{33} & a_{34} & a_{35} \\
0 & \Delta & a_{43} & a_{44} & a_{45} \\
0 & 0 & a_{13} & a_{14} & a_{15} \\
0 & 0 & a_{23} & a_{24} & a_{25} \\
0 & 0 & a_{53} & a_{54} & a_{55}
\end{vmatrix}
=
\Delta^2
\begin{vmatrix}
a_{13} & a_{14} & a_{15} \\
a_{23} & a_{24} & a_{25} \\
a_{53} & a_{54} & a_{55}
\end{vmatrix}.
\end{align*}
\[
\nu = (34) + (12) + (3+4) + (1+2) = 10.
\]
Hence $D^{(3)} = \Delta \cdot A_{\GInd{34}{12}}$, or
\[
\begin{vmatrix}
A_{31} & A_{32} \\
A_{41} & A_{42}
\end{vmatrix}
=
\begin{vmatrix}
a_{11} & a_{12} & \ldots & a_{15} \\
a_{21} & a_{22} & \ldots & a_{25} \\
a_{31} & \hdotsfor{3} \\
\hdotsfor{4} \\
a_{51} & \hdotsfor{2} & a_{55}
\end{vmatrix}
\cdot
\begin{vmatrix}
a_{13} & a_{14} & a_{15} \\
a_{23} & a_{24} & a_{25} \\
a_{53} & a_{54} & a_{55}
\end{vmatrix}.
\]

\Art{90}{90}{90. Definition of corresponding matrices}\textit{Definition of \Example{12}corresponding matrices.} Before we turn to the applications of the theory of determinants, we will prove one more theorem, which relates the determinants of two matrices whose elements satisfy certain relations. Suppose the two matrices, one with $n$ columns and $\mu$ rows and the other with $n$ columns and $\nu$ rows, are represented by\footnote{Translator's note: The last element of the first matrix should be \ensuremath{a_{\mu n}}, not \ensuremath{a_{\mu\nu}}, since the matrix has \ensuremath{n} columns.}
\[
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1n} \\
a_{21} & a_{22} & \hdotsfor{2} & a_{2n} \\
\hdotsfor{5} \\
a_{\mu 1} & a_{\mu 2} & \hdotsfor{2} & a_{\mu\nu}
\end{vmatrix}
\quad\text{and}\quad
\begin{vmatrix}
b_{11} & b_{12} & b_{13} & \ldots & b_{1n} \\
b_{21} & b_{22} & \hdotsfor{2} & b_{2n} \\
\hdotsfor{5} \\
b_{\nu 1} & b_{\nu 2} & \hdotsfor{2} & b_{\nu n}
\end{vmatrix},
\]
where we assume $\mu + \nu = n$. We can then form a new matrix from them by the method for multiplying determinant matrices, by multiplying the elements of each row of the first by the
\Folio{95}corresponding elements of each row of the second. This new matrix contains, in $\mu$ columns and $\nu$ rows, $\mu\cdot\nu$ elements of the form
\begin{gather*}
a_{\varrho 1}\, b_{\sigma 1} + a_{\varrho 2}\, b_{\sigma 2} + a_{\varrho 3}\, b_{\sigma 3} + \cdots + a_{\varrho n}\, b_{\sigma n}, \tag{1}\\
\varrho = 1, 2, \cdots \mu; \quad \sigma = 1, 2, \cdots \nu.
\end{gather*}

From now on we stipulate that the elements $a_{ik}$, $b_{ik}$ have values such that each sum of the form shown in (1) has the value zero. This makes $\mu\cdot\nu$ the number of relations that are to hold between the elements $a_{ik}$ and $b_{ik}$. Now we can join the two given matrices into a single matrix which, since $\mu+\nu=n$, represents a determinant $\Delta$. To each of its subdeterminants of order $\mu=n-\nu$ containing only elements $a_{ik}$ there corresponds a subdeterminant of the $\nu^{\mathrm{th}}$ order containing only elements $b_{ik}$. Accordingly, we will call a determinant of the first matrix and a determinant of the second matrix corresponding (complementary) if the determinant of the elements $b_{ik}$ is formed from columns with indices not used in forming the first determinant, of the elements $a_{ik}$. We also call the two matrices themselves \textit{corresponding} if the following $\mu\cdot\nu$ relations hold between their elements:
\[
a_{\varrho 1}\, b_{\sigma 1} + a_{\varrho 2}\, b_{\sigma 2} + \cdots a_{\varrho n}\, b_{\sigma n} = 0.
\]

\Art{91}{91}{91. Theorem on corresponding matrices}\textit{Theorem on corresponding matrices.} The theorem just mentioned reads:
\begin{quote} ``The corresponding determinants of two corresponding matrices are proportional to one another.'' \end{quote}

We give a first proof of the theorem now; a second proof will present itself later (cf. no.~\XR{106}).

We complete the matrix of the elements $a_{ik}$ by appending $\nu$ rows of arbitrary elements $a_{ik}$ to make the matrix of a determinant $\Delta$. In the same way we extend the second matrix by $\mu$ rows of arbitrary elements $b_{ik}$ to make the matrix of the determinant $D$, so we get
\[
\Delta =
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1n} \\
a_{21} & a_{22} & \hdotsfor{2} & a_{2n} \\
\hdotsfor{5} \\
a_{\mu 1} & a_{\mu 2} & \hdotsfor{2} & a_{\mu n} \\
a_{\mu+1,1} & a_{\mu+1,2} & \hdotsfor{2} & a_{\mu+1,n} \\
\vdots & \hdotsfor{4} \\
a_{n1} & \hdotsfor{3} & a_{nn}
\end{vmatrix}
\quad\text{and } D=
\begin{vmatrix}
b_{11} & b_{12} & b_{13} & \ldots & b_{1n} \\
b_{21} & b_{22} & \hdotsfor{2} & b_{2n} \\
\hdotsfor{5} \\
b_{\nu 1} & b_{\nu 2} & \hdotsfor{2} & b_{\nu n} \\
b_{\nu+1,1} & b_{\nu+1,2} & \hdotsfor{2} & b_{\nu+1,n} \\
\vdots & \hdotsfor{4} \\
b_{n1} & \hdotsfor{3} & b_{nn}
\end{vmatrix}.
\]
\Folio{96}The product of the two determinants—we will form it by multiplying rows by rows—contains elements of the form
\[
c_{\varrho\sigma} = a_{\varrho 1}\, b_{\sigma 1} + a_{\varrho 2}\, b_{\sigma 2} \ldots + a_{\varrho n}\, b_{\sigma n}.
\]
These are zero whenever both $\varrho\leqq\mu$ and $\sigma\leqq\nu$; the matrix of the product thus contains, as one part, the matrix already mentioned at the outset, with its $\mu\nu$ elements that vanish. It is represented by\footnote{Translator's note: In this product array and the two block determinants in no.~\XR{92}, interchange the two subscripts of each \ensuremath{c}, reading, for instance, \ensuremath{c_{\mu+1,1}} for \ensuremath{c_{1,\mu+1}}. The displayed rows are indexed by the rows of the second matrix, whereas the first subscript of \ensuremath{c} indexes a row of the first. With the subscripts interchanged, the zero block has the displayed dimensions.}
\[
\Delta\cdot D =
\begin{vmatrix}
0 & 0 & 0 & \ldots & 0, & c_{1,\mu+1}, & c_{1,\mu+2} & \ldots & c_{1n} \\
0 & 0 & \hdotsfor{2} & 0, & c_{2,\mu+1}, & c_{2,\mu+2} & \ldots & c_{2n} \\
0 & \hdotsfor{4} & c_{3,\mu+1} & \hdotsfor{3} \\
\hdotsfor{9} \\
0 & 0 & 0 & \ldots & 0, & c_{\nu,\mu+1} & \hdotsfor{2} & c_{\nu n} \\
c_{\nu+1,1} & c_{\nu+1,2} & \hdotsfor{2} & c_{\nu+1,\mu}, & c_{\nu+1,\mu+1} & \hdotsfor{2} & c_{\nu+1,n} \\
c_{\nu+2,1} & c_{\nu+2,2} & \hdotsfor{6} & c_{\nu+2,n} \\
c_{\nu+3,1} & \hdotsfor{8} \\
\hdotsfor{9} \\
c_{n1} & c_{n2} & \hdotsfor{2} & c_{n\mu}, & c_{n,\mu+1} & \hdotsfor{2} & c_{nn}
\end{vmatrix}.
\]

\Art{92}{92}{92. Theorem on corresponding matrices}Hence, by Laplace's theorem, it breaks up into the product of the two determinants
\[
B =
\begin{vmatrix}
c_{1,\mu+1}, & c_{1,\mu+2} & \ldots & c_{1n} \\
c_{2,\mu+1}, & c_{2,\mu+2} & \ldots & c_{2n} \\
c_{3,\mu+1} & \hdotsfor{3} \\
\hdotsfor{4} \\
c_{\nu,\mu+1}, & c_{\nu,\mu+2} & \ldots & c_{\nu n}
\end{vmatrix}
\]
and
\[
A =
\begin{vmatrix}
c_{\nu+1,1}, & c_{\nu+1,2} & \ldots & c_{\nu+1,\mu} \\
c_{\nu,+2,1}, & c_{\nu+2,2} & \ldots & c_{\nu+2,\mu} \\
c_{\nu+3,1}, & c_{\nu+3,2} & \ldots & c_{\nu+3,\mu} \\
\hdotsfor{4} \\
c_{n1}, & c_{n2} & \ldots & c_{n\mu}
\end{vmatrix}.
\]
The determinant $A$ has $\mu^2$ elements\footnote{Translator's note: The second range should read \ensuremath{\nu+\sigma=\nu+1,\ldots,n}. It enumerates the appended rows of the second matrix, beginning with row \ensuremath{\nu+1}.}
\[
c_{\varrho\sigma} = a_{\varrho 1}\, b_{\nu+\sigma,1} + a_{\varrho 2}\, b_{\nu+\sigma,2} \cdots + a_{\varrho n}\, b_{\nu+\sigma,n}
\begin{cases}
\varrho = 1 \text{ to } \mu \\
\nu + \sigma = \nu \text{ to } n.
\end{cases}
\]
The determinant $B$ contains $\nu^2$ elements\footnote{Translator's note: The first range should read \ensuremath{\mu+\varrho=\mu+1,\ldots,n}. It enumerates the appended rows of the first matrix, beginning with row \ensuremath{\mu+1}.}
\[
c_{\varrho\sigma} = a_{\mu+\varrho,1}\, b_{\sigma 1} + a_{\mu+\varrho,2}\, b_{\sigma 2} \ldots + a_{\mu+\varrho,n}\, b_{\sigma n}
\begin{cases}
\mu + \varrho = \mu \text{ to } n \\
\sigma = 1 \text{ to } \nu.
\end{cases}
\]
\Folio{97}Thus for the product $D \cdot \Delta$ we get the value
\weq{2}{\Delta \cdot D = (-1)^{\bar\nu} A \cdot B.}
By no.~\XR{52} the exponent $\bar\nu$ is determined by the relation
\[
\bar\nu = \sum_{\varrho=1}^{\varrho=\nu}(\mu+\varrho) + \sum_{1}^{\nu}\varrho = \nu\cdot\mu + \nu(\nu+1),
\]
or also by
\[
\bar\nu = \sum_{1}^{\mu}\varrho + \sum_{\varrho=1}^{\varrho=\mu}(\nu+\varrho) = \mu(\mu+1) + \nu\mu.
\]
Since both $\nu(\nu+1)$ and $\mu(\mu+1)$ are even numbers, we can set the exponent $\bar\nu = \mu\cdot\nu$. Relation (2) thus becomes
\weq{3}{\Delta \cdot D = (-1)^{\mu\cdot\nu} A \cdot B,}
or
\weq{4}{\frac{\Delta}{B} = (-1)^{\mu\cdot\nu}\,\frac{A}{D}.}

\Art{93}{93}{93. Theorem on corresponding matrices}Now the left side of this equation contains none of the arbitrary elements $b_{\nu+\sigma,i}$ added later, either in the numerator or in the denominator. So if we set this fraction equal to $\lambda$, then $\lambda$ is independent of those elements; equation (4), however, becomes
\weq{5}{\lambda = (-1)^{\mu\cdot\nu}\cdot\frac{A}{D}\,,\ \text{or}\ (-1)^{\mu\cdot\nu} A = \lambda\cdot D,}
where $A$ and $D$ are now functions of the arbitrary elements $b_{\nu+\sigma,i}$, which we are free to choose to suit our purpose. If we choose the elements $b_{\nu+1,i_1}\ b_{\nu+2,i_2}\cdots b_{\nu+\mu,i_\mu}$ equal to 1 and all the rest equal to zero, then on deleting the rows and columns that contain the element 1, the determinant
\[
D =
\begin{vmatrix}
b_{11} & b_{12} & b_{13} & \ldots & b_{1n} \\
b_{21} & b_{22} & \hdotsfor{2} & b_{2n} \\
b_{31} & \hdotsfor{4} \\
\hdotsfor{5} \\
b_{n1} & b_{n2} & b_{n3} & \ldots & b_{nn}
\end{vmatrix}
\]
reduces to a determinant of $\nu^2$ elements of the second corresponding matrix, namely
\[
D' = B_{\GInd{\nu+1,\,\nu+2,\,\ldots\,\nu+\mu}{i_1\ i_2\ \ldots\ i_\mu}} = (-1)^{\nu_1}
\begin{vmatrix}
b_{1i_{\mu+1}}, & b_{1i_{\mu+2}} & \ldots & b_{1i_{\mu+\nu}} \\
b_{2i_{\mu+1}}, & b_{2i_{\mu+2}} & \ldots & b_{2i_{\mu+\nu}} \\
\hdotsfor{4} \\
b_{\nu i_{\mu+1}}, & b_{\nu i_{\mu+2}} & \ldots & b_{\nu i_{\mu+\nu}}
\end{vmatrix},
\]
where:
\[
\FolioM{98}\nu_1 = (\nu+1,\ \nu+2,\ \ldots \nu+\mu) + (i_1\ i_2 \ldots i_\mu) + \sum_{\sigma=1}^{\sigma=\mu}(\nu+\sigma) + \sum_{\sigma=1}^{\sigma=\mu} i_\sigma,
\]
or, since the indices $\nu+1,\ \nu+2,\ \ldots \nu+\mu$ are a priori well ordered, and the indices $i_1 i_2 \ldots i_\mu$ can always be assumed to be well ordered,
\[
\nu_1 = \sum_{\sigma=1}^{\sigma=\mu}(\nu+\sigma) + \sum_{\sigma=1}^{\sigma=\mu} i_\sigma = \mu\cdot\nu + \frac{\mu(\mu+1)}{2} + \sum_{\sigma=1}^{\sigma=\mu} i_\sigma = \mu\nu + k,
\]
where
\[
k = \frac{\mu(\mu+1)}{2} + \sum_{1}^{\mu} i_\sigma\ \text{.}
\]

\Art{94}{94}{94. Theorem on corresponding matrices}On the other hand, the determinant $A$ is represented by the matrix\footnote{Translator's note: The first term in row 3, column 2 should be \ensuremath{a_{31}b_{\nu+2,1}}, not \ensuremath{a_{32}b_{\nu+2,1}}. The factors in a row product must have the same column index, here 1.}
\[
\setlength{\arraycolsep}{2pt}
A =
\begin{vmatrix}
a_{11}b_{\nu+1,1}+\cdots a_{1n}b_{\nu+1,n}, & a_{11}b_{\nu+2,1}+\cdots a_{1n}b_{\nu+2,n}, & \ldots, & a_{11}b_{n1}+\cdots a_{1n}b_{nn} \\
a_{21}b_{\nu+1,1}+\cdots a_{2n}b_{\nu+1,n}, & a_{21}b_{\nu+2,1}+\cdots a_{2n}b_{\nu+2,n}, & \ldots, & a_{21}b_{n1}+\cdots a_{2n}b_{nn} \\
a_{31}b_{\nu+1,1}+\cdots a_{3n}b_{\nu+1,n}, & a_{32}b_{\nu+2,1}+\cdots a_{3n}b_{\nu+2,n}, & \ldots, & a_{31}b_{n1}+\cdots a_{3n}b_{nn} \\
\hdotsfor{4} \\
a_{\mu 1}b_{\nu+1,1}\cdots a_{\mu n}b_{\nu+1,n}, & a_{\mu 1}b_{\nu+2,1}\cdots a_{\mu n}b_{\nu+2,n}, & \ldots, & a_{\mu 1}b_{n1}+\cdots a_{\mu n}b_{nn}
\end{vmatrix}.
\]
If in it we set all the elements $b_{\nu+\sigma,\varrho}$ except those mentioned above equal to zero, it reduces to
\[
\setlength{\arraycolsep}{3pt}
A' =
\begin{vmatrix}
a_{1i_1}\cdot b_{\nu+1,i_1}, & a_{1i_2}\cdot b_{\nu+2,i_2}, & a_{1i_3}\cdot b_{\nu+3,i_3} & \ldots & a_{1i_\mu}\cdot b_{\nu+\mu,i_\mu} \\
a_{2i_1}\cdot b_{\nu+1,i_1}, & a_{2i_2}\cdot b_{\nu+2,i_2}, & \hdotsfor{2} & a_{2i_\mu}\cdot b_{\nu+\mu,i_\mu} \\
a_{3i_1}\cdot b_{\nu+1,i_1}, & a_{3i_2}\cdot b_{\nu+2,i_2} & \hdotsfor{2} & a_{3i_\mu}\cdot b_{\nu+\mu,i_\mu} \\
\hdotsfor{5} \\
a_{\mu i_1}\cdot b_{\nu+1,i_1}, & a_{\mu i_2}\cdot b_{\nu+2,i_2} & \hdotsfor{2} & a_{\mu i_\mu}\cdot b_{\nu+\mu,i_\mu}
\end{vmatrix};
\]
and since the factors $b$ that still occur in it are all equal to 1, we finally get
\[
A' =
\begin{vmatrix}
a_{1i_1}, & a_{1i_2}, & a_{1i_3} & \ldots & a_{1i_\mu} \\
a_{2i_1}, & a_{2i_2} & \hdotsfor{2} & a_{2i_\mu} \\
\hdotsfor{5} \\
a_{\mu i_1}, & a_{\mu i_2} & \hdotsfor{2} & a_{\mu i_\mu}
\end{vmatrix},
\]
that is, $A$ reduces to a determinant of the first corresponding matrix, namely the one whose columns have precisely those indices that are not
\Folio{99}used in forming the determinant from the second matrix. So if we substitute the values of $D$ and $A$ just computed into equation (5), we get
\weq{6}{
\begin{aligned}
&(-1)^{\mu\nu}
\begin{vmatrix}
a_{1i_1} & a_{1i_2} & a_{1i_3} & \ldots & a_{1i_\mu} \\
a_{2i_1} & a_{2i_2} & a_{2i_3} & \ldots & a_{2i_\mu} \\
a_{3i_1} & \hdotsfor{4} \\
\vdots & \hdotsfor{4} \\
a_{\mu i_1} & a_{\mu i_2} & \hdotsfor{2} & a_{\mu i_\mu}
\end{vmatrix}\\
&\quad = (-1)^{\mu\nu + k}\cdot\lambda
\begin{vmatrix}
b_{1 i_{\mu+1}} & b_{1 i_{\mu+2}} & b_{1 i_{\mu+3}} & \ldots & b_{1 i_{\mu+\nu}} \\
b_{2 i_{\mu+1}} & b_{2 i_{\mu+2}} & \hdotsfor{2} & b_{2 i_{\mu+\nu}} \\
b_{3 i_{\mu+1}} & \hdotsfor{4} \\
\vdots & \hdotsfor{4} \\
b_{\nu i_{\mu+1}} & b_{\nu i_{\mu+2}} & \hdotsfor{2} & b_{\nu i_{\mu+\nu}}
\end{vmatrix},
\end{aligned}}
or, on dividing by the factor $(-1)^{\mu\nu}$,
\weq{7}{(a_{1i_1}\ a_{2i_2} \cdots a_{\mu i_\mu}) = (-1)^k\cdot\lambda\cdot(b_{1i_{\mu+1}}\ b_{2i_{\mu+2}} \cdots b_{\nu i_{\mu+\nu}}),}
where
\[
k = \frac{\mu(\mu+1)}{2} + \sum_{1}^{\mu} i_\sigma,
\]
that is, the sum of all the double indices of the diagonal term in $(a_{1i_1}\ a_{2i_2}\ \ldots a_{\mu i_\mu})$. This proves the theorem; the \Example{58}factor of proportionality $\lambda$ is of course left undetermined.

\Art{95}{95}{95. Example}\textit{Example.} Let the two matrices, for which $\mu = \nu = 2$, be
\[
\begin{vmatrix}
x_1 & x_2 & x_3 & x_4 \\
y_1 & y_2 & y_3 & y_4
\end{vmatrix}
\ \text{and}\
\begin{vmatrix}
u_1 & u_2 & u_3 & u_4 \\
v_1 & v_2 & v_3 & v_4
\end{vmatrix}.
\]
The four relations
\[
u_x = 0\,,\quad u_y = 0\,,\quad v_x = 0\,,\quad v_y = 0
\]
are to hold between their elements, where we set
\[
u_x = u_1 x_1 + u_2 x_2 + u_3 x_3 + u_4 x_4,
\]
and
\[
u_y,\ v_x\ \text{and}\ v_y
\]
are symbols for analogous expressions.

Then by the preceding theorem we have
\[
\begin{vmatrix}
x_1 & x_2 \\
y_1 & y_2
\end{vmatrix}
= +\lambda
\begin{vmatrix}
u_3 & u_4 \\
v_3 & v_4
\end{vmatrix},\quad
\begin{vmatrix}
x_1 & x_3 \\
y_1 & y_3
\end{vmatrix}
= -\lambda
\begin{vmatrix}
u_2 & u_4 \\
v_2 & v_4
\end{vmatrix},\ \text{and so on},
\]
\Folio{100}or, if for brevity we set
\[
p_{ik} = (x_i y_k - y_i x_k)
\]
and
\[
q_{ik} = (u_i v_k - v_i u_k),
\]
the six relations
\[
\begin{array}{llll}
1) & p_{12} = \lambda q_{34}, & p_{13} = \lambda q_{42}, & p_{14} = \lambda q_{23}, \\
2) & p_{23} = \lambda q_{14}, & p_{42} = \lambda q_{13}, & p_{34} = \lambda q_{12}
\end{array}
\]
hold. We can regard the quantities $p_{ik}$ and $q_{ik}$ as coordinates of the straight line that arises as the intersection of the two planes
\[
u_x = 0\,,\quad v_x = 0,
\]
and so we see the theorem: The \Example{63}ray coordinates $p_{ik}$ are proportional to the \Example{4}axis coordinates $q_{ik}$.

\NextFolio{101}\GTheil{Part Two.}{Applications of the theory of determinants.}

\SecMark{Systems of linear equations and their solution}\GSec{8}{Systems of linear equations and their solution.}

\Art{96}{96}{96. Solution of a system of n homogeneous linear equations in n unknowns}\textit{Solution of a system of $n$ \Example{40}homogeneous linear equations in $n$ unknowns.} It was the problem of solving a linear system of equations in several unknowns that first led Leibniz and Cramer to the calculus of determinants. For if we consider the following system of homogeneous linear equations\footnote{Translator's note: In the first equation read \ensuremath{a_{12}x_2} for \ensuremath{a_{12}x_3}.}
\weq{I}{\left\{\begin{array}{l}
a_{11}x_1+a_{12}x_3+a_{13}x_3\cdots+a_{1n}x_n=0\\
a_{21}x_1+a_{22}x_2+a_{23}x_3\cdots+a_{2n}x_n=0\\
a_{31}x_1+a_{32}x_2+a_{33}x_3\cdots+a_{3n}x_n=0\\
\hdotsfor{1}\\
a_{n1}x_1+a_{n2}x_2+a_{n3}x_3\cdots+a_{nn}x_n=0,
\end{array}\right.}
we see that it contains just $n^2$ arbitrary quantities $a_{ik}$, which we can put together into the matrix of a determinant. We will call it the determinant $\Delta$ of the simultaneous system (I). If we now ask what values of the unknowns $x_1x_2\cdots x_n$ satisfy this system, we see at once that the solution
\[
x_1=x_2=x_3= \text{and so on} =x_n=0
\]
does indeed satisfy the system of equations (I). We call this a \Example{41}trivial solution, and since it is of no further interest, we will leave it aside in what follows.

\Art{97}{97}{97. Finding other solutions}\textit{Finding other solutions.} We now set ourselves the problem of finding other solutions of system (I), and we can proceed by any elementary means from the usual methods of elimination. The best way is to follow Bézout's method and multiply the equations of system (I) by factors $\lambda_1\lambda_2\cdots\lambda_n$
\Folio{102}chosen so that when we add the resulting products, the coefficients of all the unknowns vanish except the coefficient of $x_\mu$. The factors we want are precisely the subdeterminants
\[
A_{1\mu},\quad A_{2\mu},\quad A_{3\mu}\cdots A_{n\mu}
\]
of the elements of the $\mu^{\mathrm{th}}$ column in the determinant
\[
\Delta=
\begin{vmatrix}
a_{11} & a_{12} & \ldots & a_{1\mu} & \ldots & a_{1n}\\
a_{21} & a_{22} & \ldots & a_{2\mu} & \ldots & a_{2n}\\
a_{31} & \hdotsfor{4} & a_{3n}\\
\hdotsfor{6}\\
a_{n1} & a_{n2} & \ldots & a_{n\mu} & \ldots & a_{nn}
\end{vmatrix}.
\]
So if we multiply the equations of system (I) in order by those subdeterminants and add, we get
\[
\begin{aligned}
&x_1(a_{11}A_{1\mu}+a_{21}A_{2\mu}\cdots a_{n1}A_{n\mu})+x_2(a_{12}A_{1\mu}+a_{22}A_{2\mu}+\cdots a_{n2}A_{n\mu})\\
&\qquad+\cdots+x_\mu(a_{1\mu}A_{1\mu}+a_{2\mu}A_{2\mu}+\cdots a_{n\mu}A_{n\mu})+\cdots\\
&\qquad+x_n(a_{1n}A_{1\mu}+a_{2n}A_{2\mu}+\cdots a_{nn}A_{n\mu})=0.
\end{aligned}
\]
By the relations $(C)$ in no.~\XR{32} this equation reduces to
\weq{II}{x_\mu\cdot\Delta = x_\mu(a_{1\mu}A_{1\mu}+a_{2\mu}A_{2\mu}+\cdots a_{n\mu}A_{n\mu})=0.}
If the determinant $\Delta$ here is different from zero, the equation holds only for $x_\mu=0$; that is, if $\Delta \gtrless 0$, the equations of system (I) have no solution other than the trivial one. If, on the other hand, the determinant $\Delta$ vanishes, a set of values of the unknowns can satisfy system (I), and the problem is to find it under this condition.

\Art{98}{98}{98. Resultant of system}\textit{\Example{61}Resultant of system} (I). We call the determinant $\Delta$ the resultant of the system of linear equations, and what we have just said gives us a first property of it: it must vanish whenever the equations (I) have a common solution. Conversely, we will see at once a second property as well: when it vanishes, a common solution really does exist.

\textit{Remark.} These two properties, however, do not uniquely define the resultant. For on the one hand we see from equation (II) that if $x_\mu \gtrless 0$, that is, if a solution exists, not only $\Delta$ but also $\Delta\cdot\varphi$ vanishes, where $\varphi$ is an arbitrary \Example{31}integral function of the coefficients $a_{ik}$. So we cannot
\Folio{103}say: The integral function of the coefficients that vanishes when a common solution of system (I) exists is the resultant of the system. On the other hand, we cannot, to be sure, assert that a solution exists when $\Delta\cdot\varphi=0$, so long as $\varphi$ is a function of the coefficients $a_{ik}$ that differs from $\Delta$ itself. But if
\[
\varphi=c, \quad \text{or} \quad \varphi=c\cdot\Delta^{\varrho},
\]
that is, if it is a nonzero constant or a power of $\Delta$ multiplied by such a constant, then the equations (I) also have a common solution when
\[
c\cdot\Delta^{\varrho}=0.
\]
In other words: The two properties, even taken together, define not just $\Delta$, but $c\cdot\Delta$ or $c\cdot\Delta^{\varrho}$. Now $c\cdot\Delta^{\varrho}$ is the resultant of every system of equations that comes from (I) when we transform the coefficients of this system linearly in any way. A resultant defined like this is therefore not a definite linear function of the coefficients of these particular equations.

\Art{99}{99}{99. The common solutions of system (I) when the resultant vanishes}\textit{The common solutions of system} (I) \textit{when the resultant vanishes.} In what follows we assume that
\[
\Delta=
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1n}\\
a_{21} & a_{22} & \hdotsfor{2} & a_{2n}\\
a_{31} & \hdotsfor{4}\\
\hdotsfor{5}\\
a_{n1} & \hdotsfor{3} & a_{nn}
\end{vmatrix}=0,
\]
and, for the sake of generality, that all minors of this determinant from the first through the $(\mu-1)^{\mathrm{th}}$ order vanish as well. At least one of the $\mu^{\mathrm{th}}$-order minors, on the other hand, is to be different from zero.

Suppose this nonvanishing $\mu^{\mathrm{th}}$-order minor is, say,\footnote{Translator's note: The comma after \ensuremath{a_{n,\mu+1}} in \ensuremath{D^{(\mu+1)}} is extraneous. The entry is \ensuremath{a_{n,\mu+1}} alone, as is seen by taking the last \ensuremath{n-\mu} rows and columns of the coefficient matrix.}
\[
D^{(\mu+1)}=
\begin{vmatrix}
a_{\mu+1,\mu+1} & a_{\mu+1,\mu+2} & \ldots & a_{\mu+1,n}\\
a_{\mu+2,\mu+1} & a_{\mu+2,\mu+2} & \ldots & a_{\mu+2,n}\\
\hdotsfor{4}\\
a_{n,\mu+1}, & a_{n,\mu+2} & \ldots & a_{nn}
\end{vmatrix}.
\]
We first consider the system of the last $(n-\mu+1)$ equations of system (I) in no.~\XR{96}:
\weq{III}{\FolioM{104}\left\{\begin{array}{l}
a_{\mu1}x_1+a_{\mu2}x_2+\cdots a_{\mu,\mu}x_\mu+a_{\mu,\mu+1}x_{\mu+1}\cdots\cdots+a_{\mu n}x_n=0\\
a_{\mu+1,1}x_1+a_{\mu+1,2}x_2+\cdots a_{\mu+1,\mu}x_\mu+a_{\mu+1,\mu+1}x_{\mu+1}\cdots+a_{\mu+1,n}x_n=0\\
a_{\mu+2,1}x_1+a_{\mu+2,2}x_2+\cdots a_{\mu+2,\mu}x_\mu+a_{\mu+2,\mu+1}x_{\mu+1}\cdots+a_{\mu+2,n}x_n=0\\
\hdotsfor{1}\\
a_{n1}x_1+a_{n2}x_2+\cdots a_{n\mu}x_\mu+a_{n\mu+1}x_{\mu+1}\cdots+a_{nn}x_n=0
\end{array}\right.}
The matrix of the coefficients of this system is represented by
\weq{$A$}{
\begin{vmatrix}
a_{\mu1} & a_{\mu2} & a_{\mu3} & \ldots & a_{\mu\mu} & a_{\mu\mu+1} & \ldots & a_{\mu n}\\
a_{\mu+1,1} & a_{\mu+1,2} & \hdotsfor{2} & a_{\mu+1,\mu} & a_{\mu+1,\mu+1} & \ldots & a_{\mu+1,n}\\
a_{\mu+2,1} & \hdotsfor{3} & a_{\mu+2,\mu} & a_{\mu+2,\mu+1} & \ldots & a_{\mu+2,n}\\
\hdotsfor{8}\\
a_{n1} & a_{n2} & a_{n3} & \ldots & a_{n\mu} & a_{n,\mu+1} & \ldots & a_{nn}
\end{vmatrix},
}
and by assumption all the determinants of this matrix are identically zero, including in particular the determinant
\[
D^{(\mu)}=
\begin{vmatrix}
a_{\mu\mu} & a_{\mu,\mu+1} & \ldots & a_{\mu n}\\
a_{\mu+1,\mu} & a_{\mu+1,\mu+1} & \ldots & a_{\mu+1,n}\\
a_{\mu+2,\mu} & a_{\mu+2,\mu+1} & \ldots & a_{\mu+2,n}\\
\hdotsfor{4}\\
a_{n\mu} & a_{n,\mu+1} & \ldots & a_{nn}
\end{vmatrix}=0.
\]
Of its subdeterminants, the one belonging to the element $a_{\mu\mu}$,
\[
A_{\mu\mu}=D^{(\mu+1)},
\]
is, as assumed above, different from zero, while all the others, including those corresponding to the elements of the first column,
\[
A_{\mu+1,\mu},\quad A_{\mu+2,\mu},\quad A_{\mu+3,\mu}\cdots A_{n\mu},
\]
can have any values, not excluding zero.

\Art{100}{100}{100. First consequence of these assumptions: at least one equation is a consequence of the others}\textit{First consequence of these assumptions: at least one equation is a consequence of the others.} If we now multiply the equations of system (III) in order by the subdeterminants of the first column of $D^{(\mu)}$,
\[
A_{\mu\mu},\quad A_{\mu+1,\mu},\quad A_{\mu+2,\mu}\cdots A_{n\mu},
\]
and add them, we get the equation\footnote{Translator's note: In (IV), the coefficients shown with \ensuremath{x_1} and \ensuremath{x_2} belong to \ensuremath{x_\mu} and \ensuremath{x_{\mu+1}}, respectively. Multiplication and addition in the full system (III) give \ensuremath{\sum_{j=1}^{n} x_j\sum_{i=\mu}^{n}a_{ij}A_{i\mu}=0}. The coefficient of \ensuremath{x_\mu} is \ensuremath{D^{(\mu)}}. For \ensuremath{j<\mu}, the coefficient is another maximal minor of (A), zero by hypothesis; for \ensuremath{j>\mu}, the determinant has a repeated column.}
\weq{IV}{
\begin{aligned}
&(a_{\mu\mu}A_{\mu\mu}+a_{\mu+1,\mu}A_{\mu+1,\mu}\cdots+a_{n\mu}A_{n\mu})x_1\\
&\qquad+(a_{\mu,\mu+1}A_{\mu\mu}\cdots+a_{n,\mu+1}A_{n\mu})x_2+\cdots\\
&\qquad+(a_{\mu n}A_{\mu\mu}+a_{\mu+1,n}A_{\mu+1,\mu}\cdots+a_{nn}A_{n\mu})x_n=0.
\end{aligned}
}
\Folio{105}In it the coefficient of $x_1$ is zero by assumption, and all the other coefficients vanish identically by the relations ($C$) in no.~\XR{32}. Equation (IV) is thus an identity. If for a moment we denote the equations of system (III) by
\[
f_\mu, \quad f_{\mu+1} \cdots f_n,
\]
we can also write it in the form\footnote{Translator's note: In (V) the factor \ensuremath{f_{\mu+1}} is missing after \ensuremath{A_{\mu+1,\mu}}; the second term should read \ensuremath{A_{\mu+1,\mu}f_{\mu+1}}.}
\weq{V}{A_{\mu\mu} f_\mu + A_{\mu+1,\mu} + \cdots A_{n\mu} f_n = 0.}
But from this identity we conclude that one of the equations $f_{\mu+i}$ must be a consequence of all the others, in this case precisely the first equation of system (II)\footnote{Translator's note: Read (III) for (II). The equation \ensuremath{f_\mu=0} is the first of system (III).},
\[
f_\mu = a_{\mu 1} x_1 + a_{\mu 2} x_2 \cdots + a_{\mu n} x_n = 0,
\]
since it occurs multiplied by a factor that we have assumed to be different from zero.

\Art{101}{101}{101. Second consequence: μ equations are a consequence of the other n - μ}\textit{Second consequence: $\mu$ equations are a consequence of the other $n - \mu$.} If in system (III) we replace the equation $f_\mu$ by any of the preceding equations $f_i$, the matrix of this system is represented by
\weq{$B$}{
\begin{vmatrix}
a_{i1} & a_{i2} & a_{i3} & \ldots & a_{i\mu} & a_{i,\mu+1} & \ldots & a_{in} \\
a_{\mu+1,1} & a_{\mu+1,2} & \hdotsfor{2} & a_{\mu+1,\mu} & a_{\mu+1,\mu+1} & \ldots & a_{\mu+1,n} \\
a_{\mu+2,1} & \hdotsfor{3} & a_{\mu+2,\mu} & \hdotsfor{2} & a_{\mu+2,n} \\
\hdotsfor{8} \\
a_{n1} & \hdotsfor{3} & a_{n\mu} & a_{n,\mu+1} & \ldots & a_{nn}
\end{vmatrix}.
}
Its determinants are still zero by assumption, while its subdeterminants do not all vanish. In particular, the minor
\[
A_{\mu\mu}
\]
is still different from zero, and so, just as before, we conclude that $f_i$ too must be a consequence of the last $n - \mu$ equations.

We are therefore entitled to state the theorem quite generally:
\begin{quote} ``If, in a system of homogeneous linear equations, the determinant of the system itself and all its subdeterminants up to and including the $(\mu - 1)^{\mathrm{th}}$ order are equal to zero, but not all those of the next higher order, then $\mu$ equations are a consequence of the other $n - \mu$ equations, suitably chosen.'' \end{quote}

But from these $n - \mu$ equations we can compute the values of
\Folio{106}$n - \mu$ variables $x_i$ as functions of the remaining $\mu$ variables, as we shall see in a moment.

\Art{102}{102}{102. Solution of a system of equations in which the number μ of equations is smaller than the number n of unknowns. First case}\textit{Solution of a system of equations in which the number $\mu$ of equations is smaller than the number $n$ of unknowns. First case.} Now that we turn to finding sets of values $x_\mu$ that satisfy these $n - \mu$ equations in $\mu$ unknowns\footnote{Translator's note: In no.~\XR{101}, \ensuremath{\mu} counts the equations discarded and the variables left free, and \ensuremath{n-\mu} counts the equations retained. With the convention of the present heading and first case, the problem is to find values of \ensuremath{x_1,\ldots,x_n} satisfying \ensuremath{\mu} equations in \ensuremath{n} unknowns. Both occurrences of \ensuremath{n-\mu} as the number of equations in this paragraph should then read \ensuremath{\mu}.}, we may begin by assuming that not all the determinants of the matrix of this system of $n - \mu$ equations vanish. For if they did, then by what we have just said at least \emph{one} of the equations would be a consequence of the others, and the number of independent equations would simply be reduced still further.

\textit{We begin with the first case $\mu = n - 1$.} We can then write the system of $n - 1$ equations in $n$ unknowns in the form
\weq{VI}{
\left\{\begin{array}{l}
a_{21} x_1 + a_{22} x_2 + a_{23} x_3 + \cdots a_{2n} x_n = 0 \\
a_{31} x_1 + a_{32} x_2 + a_{33} x_3 + \cdots a_{3n} x_n = 0 \\
a_{41} x_1 \GDots a_{4n} x_n = 0 \\
\hdotsfor{1} \\
a_{n1} x_1 + a_{n2} x_2 + a_{n3} x_3 + \cdots a_{nn} x_n = 0.
\end{array}\right.
}
If we now compare this system of equations with the system of identities set out in no.~\XR{34},
\weq{$D$}{
\left\{\begin{array}{l}
a_{21} p_1 + a_{22} p_2 + a_{23} p_3 \cdots a_{2n} p_n = 0 \\
a_{31} p_1 + a_{32} p_2 \GDots a_{3n} p_n = 0 \\
a_{41} p_1 \GDots = 0 \\
\hdotsfor{1} \\
a_{n1} p_1 + a_{n2} p_2 + a_{n3} p_3 \cdots a_{nn} p_n = 0,
\end{array}\right.
}
where the quantities $p_1 p_2 \ldots p_n$ are nothing other than the determinants, taken with alternating signs, of the matrix
\weq{$A$}{
\begin{vmatrix}
a_{21} & a_{22} & a_{23} & \ldots & a_{2n} \\
a_{31} & a_{32} & a_{33} & \ldots & a_{3n} \\
a_{41} & a_{42} & \hdotsfor{2} & a_{4n} \\
\hdotsfor{5} \\
a_{n1} & a_{n2} & a_{n3} & \ldots & a_{nn}
\end{vmatrix},
}
we see that the system of equations (VI) is satisfied by
\[
x_i = \frac{1}{\varrho} \cdot p_i,
\]
\Folio{107}where $\tfrac{1}{\varrho}$ is an arbitrary factor and
\[ p_i = (-1)^{i-1}(a_{21}a_{32}\ldots a_{i,i-1}a_{i+1,i+1}\ldots a_{nn}). \]

\Art{103}{103}{103. Uniqueness of the solution we have found}\textit{Uniqueness of the solution we have found.} That this is the only solution that system (VI) admits can be shown by computing it directly. If we denote the first-order subdeterminants of the determinant
\[
p_n = (-1)^{n-1}
\begin{vmatrix}
a_{21} & a_{22} & a_{23} & \ldots & a_{2,n-1} \\
a_{31} & a_{32} & a_{33} & \ldots & a_{3,n-1} \\
a_{41} & \hdotsfor{4} \\
\hdotsfor{5} \\
a_{n1} & a_{n2} & \hdotsfor{2} & a_{n,n-1}
\end{vmatrix}
\]
by $A_{ik}$, where $i>1$ and $k<n$, then we can first multiply the equations (VI) in order by the minors of its first column and add. Since the coefficients of the unknowns $x_2$ to $x_{n-1}$ vanish, and since on the one hand
\[ (a_{21}A_{21}+a_{31}A_{31}\cdots a_{n1}A_{n1}) = (-1)^{n-1}p_n \]
and on the other
\[ (a_{2\,n}A_{21}+a_{3\,n}A_{31}\cdots+a_{n\,n}A_{n1}) = (-1)^{n-2}p_1, \]
this gives the equation
\GTag{1)}{p_n x_1 - p_1 x_n = 0.}
In exactly the same way, multiplying by the minors of the second, third, $\ldots(n-1)^{\mathrm{th}}$ columns of $p_n$ and then adding gives in order the equations
\begin{gather*}
p_n x_2 - p_2 x_n = 0, \tag*{2)}\\
p_n x_3 - p_3 x_n = 0, \tag*{3)}\\
.\quad .\quad .\quad .\quad .\quad .\quad .\\
p_n x_{n-1} - p_{n-1} x_n = 0. \tag{$n$}
\end{gather*}
From these ($n$) equations\footnote{Translator's note: There are \ensuremath{n-1} equations, one for each of the first \ensuremath{n-1} columns, and the final label should be \ensuremath{(n-1)}. For the inference that follows, one may first relabel the unknowns and their columns to make \ensuremath{p_n\ne0}, since at least one signed minor is nonzero. The displayed relations then give the ratios to \ensuremath{x_n}, which cannot be zero in a nontrivial solution.} we conclude first that $x_n$ is proportional to $p_n$, so that we have
\[ \varrho x_n = p_n. \]
If we substitute this value in the equations just found, we get in order (with the appropriate signs already included in the symbol $p_i$)
\[ \varrho x_1 = p_1, \quad \varrho x_2 = p_2, \quad \varrho x_3 = p_3 \cdots \text{and so on}, \]
that is, exactly the values of the unknowns given above. But from
\Folio{108}this result, found by direct calculation, we see that the solution we have found is the only possible one. We can therefore state the theorem:
\begin{quote} ``A system of $(n-1)$ homogeneous linear equations in $n$ unknowns, if the determinants of its matrix do not all vanish, admits as its only set of solutions the values of $x$ given by the continued proportion
\[ x_1:x_2:x_3\cdots:x_n = A_{11}:A_{12}:A_{13}\cdots:A_{1n}, \]
where $A_{1i}$ are the determinants of the matrix of the system taken with alternating signs.'' \end{quote}

\Art{104}{104}{104. Applications. Example}\textit{Applications. Example} 1. Let the two equations be
\begin{gather*}
u_1x_1+u_2x_2+u_3x_3=0, \tag*{1)}\\
v_1x_1+v_2x_2+v_3x_3=0. \tag*{2)}
\end{gather*}
Then by the theorem just proved the set of solutions is given by
\[
\begin{aligned}
x_1:x_2:x_3 &= (u_2v_3-v_2u_3):-(u_1v_3-v_1u_3):(u_1v_2-u_2v_1)\\
&= (u_2v_3):(u_3v_1):(u_1v_2),
\end{aligned}
\]
as can be checked at once by the usual methods of \Example{25}elimination. If we interpret equations 1) and 2) geometrically, they represent two straight lines, and the problem is to find their point of intersection. We get the solution: the coordinates of the point of intersection are proportional to the determinants of the line coordinates of the two lines, or (cf. also the theorem on corresponding matrices and the example in no.~\XR{95}) the determinants of the matrix
\[
\begin{vmatrix} u_1 & u_2 & u_3 \\ v_1 & v_2 & v_3 \end{vmatrix}
\]
are proportional to the corresponding determinants of the matrix
\[ \begin{vmatrix} x_1, & x_2, & x_3 \end{vmatrix}. \]

\textit{Example} 2. Suppose further that the three equations
\begin{gather*}
u_1x_1+u_2x_2+u_3x_3+u_4x_4=0, \tag*{1)}\\
v_1x_1+v_2x_2+v_3x_3+v_4x_4=0, \tag*{2)}\\
w_1x_1+w_2x_2+w_3x_3+w_4x_4=0. \tag*{3)}
\end{gather*}
are given. The common set of solutions is represented by the determinants of the matrix
\[
\FolioM{109}\begin{vmatrix}
u_1 & u_2 & u_3 & u_4 \\
v_1 & v_2 & v_3 & v_4 \\
w_1 & w_2 & w_3 & w_4
\end{vmatrix},
\]
which we denote by
\begin{gather*}
A_{11}=(u_2v_3w_4), \quad A_{12}=-(u_1v_3w_4), \quad A_{13}=(u_1v_2w_4),\\
A_{14}=-(u_1v_2w_3);
\end{gather*}
hence the coordinates of the point of intersection of the three planes 1), 2), 3) are represented by
\[ x_1:x_2:x_3:x_4:=A_{11}:A_{12}:A_{13}:A_{14}, \]
which verifies the theorem on corresponding matrices once more.

\Art{105}{105}{105. Second case. The number μ of equations is more than 1 less than the number n of unknowns}\textit{Second case. The number $\mu$ of equations is more than 1 less than the number $n$ of unknowns.} If we go on now to the general case, in which
\[ n > \mu + 1, \]
two questions immediately confront us, namely: 1) How do we find solutions at all? 2) What is the most general solution of a system of homogeneous equations of this kind? We answer the first question first, and assume that the system of equations has the form\footnote{Translator's note: In the second equation read \ensuremath{a_{21}x_1} for \ensuremath{a_{21}x_2}. In the last, \ensuremath{a_{\mu3}x_3} is a single term; the sign between its factors is a misprint.}
\begin{gather*}
\left\{\begin{array}{l}
a_{11}x_1+a_{12}x_2+a_{13}x_3+\cdots a_{1n}x_n=0 \\
a_{21}x_2+a_{22}x_2+a_{23}x_3+\cdots a_{2n}x_n=0 \\
a_{31}x_1+a_{32}x_2 \GDots a_{3n}x_n=0 \\
\hdotsfor{1} \\
a_{\mu1}x_1+a_{\mu2}x_2+a_{\mu3}+x_3+\cdots a_{\mu n}x_n=0,
\end{array}\right. \tag{I}\\
\mu+1<n, \ \text{or}\\
n-\mu=\nu>1.
\end{gather*}
We can find a number of solutions by setting some of the variables equal to zero from the outset, say enough of them to leave $\mu+1$ unknowns in the $\mu$ equations. If we then solve those equations by the method given in nos.~\XR{102} and \XR{103}, we get, together with the variables whose values are zero, a first set of values that satisfies equations (I). If we now set a different set of $n-(\mu+1)$ unknowns equal to zero, we get in the same way a second set of values, which in general differs from the first. In this way
\Folio{110}we can find a whole series of sets of values, and we assume that we have already found $\nu$ independent solutions, to be represented in order by the $\nu$ rows of the following matrix:
\weq{1}{
\begin{vmatrix}
b_{11} & b_{12} & b_{13} & b_{14} & \ldots & b_{1n} \\
b_{21} & b_{22} & b_{23} & b_{24} & \ldots & b_{2n} \\
b_{31} & \hdotsfor{4} & b_{3n} \\
\hdotsfor{6} \\
b_{\nu1} & b_{\nu2} & b_{\nu3} & \hdotsfor{2} & b_{\nu n}
\end{vmatrix}.
}
If we substitute these $\nu$ sets of values in (I) one after another, we get $\mu\cdot\nu$ identities of the form
\weq{II}{
c_{ik}=a_{i1}b_{k1}+a_{i2}b_{k2}+a_{i3}b_{k3}\cdots+a_{in}b_{kn}=0,
}
where $i$ can take values from 1 to $\mu$, and $k$ from 1 to $\nu$. By virtue of equations (II), the elements of matrix (2) are related to those of the matrix of system (I),
\weq{2}{
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & a_{14} & \ldots & a_{1n} \\
a_{21} & a_{22} & a_{23} & a_{24} & \ldots & a_{2n} \\
a_{31} & \hdotsfor{4} & a_{3n} \\
\hdotsfor{6} \\
a_{\mu1} & a_{\mu2} & a_{\mu3} & a_{\mu4} & \ldots & a_{\mu n}
\end{vmatrix},
}
in such a way that the two matrices (1) and (2) appear as corresponding matrices.\footnote{Translator's note: The first reference to matrix (2) in this sentence should be to matrix (1). Equations (II) pair the entries of the solution matrix (1) with those of the coefficient matrix of system (I), which is matrix (2).} (Cf. no.~\XR{94}.)

\Art{106}{106}{106. Second proof of the theorem on corresponding matrices}\textit{Second proof of the theorem on corresponding matrices.} If in system (I) of no.~\XR{105} we now set
\[ x_\mu = lx_\mu, \quad x_{\mu+1}=lx_{\mu+1}, \quad x_{\mu+2}=lx_{\mu+2}\cdots x_n=lx_n, \]
where $l$ has the value 1, we get
\[
\begin{array}{@{}l@{}l@{}}
a_{11}x_1+a_{12}x_2+\cdots a_{1,\mu-1}x_{\mu-1} & {}+l(a_{1\mu}x_\mu+a_{1,\mu+1}x_{\mu+1}+\cdots a_{1n}x_n)=0 \\
a_{21}x_1+a_{22}x_2+\cdots a_{2,\mu-1}x_{\mu-1} & {}+l(a_{2\mu}x_\mu+\GDots a_{2n}x_n)=0 \\
a_{31}x_1+a_{32}x_2+\GDots & {}+l(a_{3\mu}x_\mu+\GDots a_{3n}x_n)=0 \\
\hdotsfor{2} \\
a_{\mu1}x_1+a_{\mu2}x_2+\GDots & {}+l(a_{\mu\mu}x_\mu+\GDots a_{\mu n}x_n)=0.
\end{array}
\]
These equations, $\mu$ in number, are homogeneous in the $\mu$ variables
\[ x_1x_2x_3\cdots x_{\mu-1},\ l; \]
\Folio{111}if they are to have a common solution, their resultant must therefore vanish, that is, we must have
\weq{III}{
\begin{vmatrix}
a_{11} & a_{12} & \ldots & a_{1,\mu-1}, & a_{1\mu}x_\mu + a_{1,\mu+1}x_{\mu+1}+\cdots a_{1n}x_n \\
a_{21} & a_{22} & \ldots & a_{2,\mu-1}, & a_{2\mu}x_\mu + a_{2,\mu+1}x_{\mu+1}+\cdots a_{2n}a_n \\
a_{31} & a_{32} & \ldots & a_{3,\mu-1}, & \hdotsfor{1} \\
\hdotsfor{5} \\
a_{\mu 1} & a_{\mu 2} & \ldots & a_{\mu,\mu-1}, & a_{\mu\mu}x_\mu + a_{\mu,\mu+1}x_{\mu+1}+\cdots a_{\mu n}x_n
\end{vmatrix}=0.
}
Since the last column of this resultant\footnote{Translator's note: In the second row of (III) the last term should be \ensuremath{a_{2n}x_n}, not \ensuremath{a_{2n}a_n}.} is a sum of $n-\mu+1$ terms, we can split it up by the addition rule for determinants (cf. nos.~\XR{35} and \XR{36}) into the sum
\[
\sum_{k=0}^{k=n-\mu}
\begin{vmatrix}
a_{11} & a_{12} & \ldots & a_{1,\mu-1} & a_{1,\mu+k}\cdot x_{\mu+k} \\
a_{21} & a_{22} & \ldots & a_{2,\mu-1} & a_{2,\mu+k}\cdot x_{\mu+k} \\
a_{31} & a_{32} & \hdotsfor{3} \\
\hdotsfor{5} \\
a_{\mu 1} & a_{\mu 2} & \ldots & a_{\mu,\mu-1} & a_{\mu,\mu+k}\cdot x_{\mu+k}
\end{vmatrix}=0.
\]
But since the last column of each determinant in this sum is multiplied by $x_{\mu+k}$, on introducing the notation
\[
A_{\mu+k}=
\begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1,\mu-1}, & a_{1,\mu+k} \\
a_{21} & a_{22} & \hdotsfor{2} & a_{2,\mu-1}, & a_{2,\mu+k} \\
a_{31} & a_{32} & \hdotsfor{4} \\
\hdotsfor{6} \\
a_{\mu 1} & a_{\mu 2} & \hdotsfor{2} & a_{\mu,\mu-1}, & a_{\mu,\mu+k}
\end{vmatrix}
\]
we can also write this expansion of the resultant in the form
\weq{$\mathrm{III_a}$}{
\sum_{k=0}^{k=n-\mu} A_{\mu+k}x_{\mu+k} = A_\mu x_\mu + A_{\mu+1}x_{\mu+1} + A_{\mu+2}x_{\mu+2} + \cdots + A_n x_n = 0.
}
Like system (I), equation ($\mathrm{III_a}$) must hold for the $\nu$ sets of values represented by the rows of matrix (1). Thus from ($\mathrm{III_a}$) we get the $\nu$ relations
\[
\begin{array}{l}
A_\mu b_{1\mu} + A_{\mu+1} b_{1\mu+1} + \cdots A_n b_{1n} = 0 \\
A_\mu b_{2\mu} + A_{\mu+1} b_{2\mu+1} + \cdots A_n b_{2n} = 0 \\
A_\mu b_{3\mu} + A_{\mu+1} b_{3\mu+1} + \cdots A_n b_{3n} = 0 \\
\hdotsfor{1} \\
A_\mu b_{\nu\mu} + A_{\mu+1} b_{\nu\mu+1} + \cdots A_n b_{\nu n} = 0.
\end{array}
\]
\Folio{112}If we treat the $\nu+1$ quantities
\[
A_\mu,\quad A_{\mu+1},\ \cdots A_n
\]
in these relations as unknowns and eliminate them, we get, by no.~\XR{103},
\weq{$A$}{
\begin{aligned}
\varrho A_\mu &= B_\mu \\
\varrho A_{\mu+1} &= B_{\mu+1} \\
\varrho A_{\mu+2} &= B_{\mu+2} \\
.\ .\ .\ &\ .\ .\ . \\
\varrho A_n &= B_n.
\end{aligned}
}
Here the quantities $B_{\mu+k}$, with their signs, are determinants of matrix (1). More precisely, $B_{\mu+k}$ is formed by deleting the first $n-1$ columns and also the $n+k^{\mathrm{th}}$ column of that matrix, whereas the quantity $A_{\mu+k}$ is formed from matrix (2) using precisely the columns deleted here.\footnote{Translator's note: The columns suppressed in matrix (1) should be the first \ensuremath{\mu-1} and, in addition, column \ensuremath{\mu+k}. These are the columns used in \ensuremath{A_{\mu+k}}; the \ensuremath{\nu} columns left over form \ensuremath{B_{\mu+k}}, up to sign.} Thus the columns of corresponding quantities $A$ and $B$ form precisely a permutation of the numbers
\[
1,\ 2,\ 3\ \cdots n;
\]
their sign corresponds to the number of derangements of this permutation, as we see from the relations ($A$), in which the determinants $A_{\mu+i}$ are always taken with a plus sign, but the determinants $B_{\mu+i}$ are to be taken in order with alternating signs. The determinants
\[
A_{\mu+k}\quad \text{and}\quad B_{\mu+k}
\]
are therefore corresponding determinants according to our definition in no.~\XR{90}.

If instead of the $\nu+1$ unknowns
\[
x_\mu,\ x_{\mu+1}\ \cdots x_n
\]
we had multiplied other unknowns of system (I) by the factor $l$ and eliminated the rest in the way indicated, we would in just the same way have arrived at a second series of relations ($A$). We thus see that all corresponding determinants of the two corresponding matrices are proportional to one another, as we proved before.

\Art{107}{107}{107. Most general solution of system (I) of homogeneous linear equations}\textit{Most general solution of system} (I) \textit{of homogeneous linear equations.} Suppose now that the most general solution of system (I) in no.~\XR{105} has been found, and that the set of values of the $n$ variables is represented by the values
\[
b_1,\ b_2,\ b_3\ \cdots b_n.
\]
If we substitute these values in equations (II) of no.~\XR{105}, the equations must be satisfied. So the matrix
\weq{3}{\FolioM{113}
\begin{vmatrix}
b_{11} & b_{12} & b_{13} & \ldots & b_{1n} \\
b_{21} & b_{22} & b_{23} & \ldots & b_{2n} \\
b_{31} & \hdotsfor{3} & b_{3n} \\
\hdotsfor{5} \\
b_1 & b_2 & b_3 & \ldots & b_n
\end{vmatrix},
}
which is formed from matrix (1) by replacing its last row with the elements
\[
b_1\ b_2\ \cdots b_n,
\]
is also a corresponding matrix to matrix (2), and its determinants are proportional to the corresponding determinants of matrix (2). Hence they are also proportional to the matching determinants of matrix (1), that is, the ones formed from the same columns.

\Art{108}{108}{108. Solution of μ homogeneous equations in n unknowns when n>μ+1 (with a second proof of the theorem on corresponding matrices)}So if we extend this matrix (1) by appending the row\footnote{Translator's note: The third entry of the appended row should be \ensuremath{b_3}, not a second \ensuremath{b_2}; this is the solution row displayed in (3) and again at the bottom of (4).}
\[
b_1\ b_2\ b_2\ \cdots b_n
\]
to form the matrix
\weq{4}{
\begin{vmatrix}
b_{11} & b_{12} & b_{13} & \ldots & b_{1n} \\
b_{21} & b_{22} & b_{23} & \ldots & b_{2n} \\
b_{31} & \hdotsfor{3} & b_{3n} \\
\hdotsfor{5} \\
b_{\nu 1} & b_{\nu 2} & b_{\nu 3} & \ldots & b_{\nu n} \\
b_1 & b_2 & b_3 & \ldots & b_n
\end{vmatrix}
}
and take any determinant from this matrix, say
\[
D=
\begin{vmatrix}
b_{11} & b_{12} & \ldots & b_{1,\nu+1} \\
b_{21} & b_{22} & \ldots & b_{2,\nu+1} \\
\hdotsfor{4} \\
b_{\nu 1} & b_{\nu 2} & \ldots & b_{\nu,\nu+1} \\
b_1 & b_2 & \ldots & b_{\nu+1}
\end{vmatrix},
\]
then in this determinant the minors of the $\nu^{\mathrm{th}}$ row are proportional to the corresponding minors of the $\nu+1^{\mathrm{th}}$ row.

We have the proportion
\[
B_{\nu 1}:B_{\nu 2}:B_{\nu 3}\ \cdots B_{\nu,\nu+1} = B_{\nu+1,1}:B_{\nu+1,2}:B_{\nu+1,3}\ \cdots B_{\nu+1,\nu+1}.
\]
Consequently
\[
B_{\nu+1,i}B_{\nu k} - B_{\nu+1,k}B_{\nu i} = 0.
\]
But by the theorems on adjoint determinants and their minors (cf. no.~\XR{88}),
\[
\FolioM{114}\begin{vmatrix} B_{\nu i} & B_{\nu k} \\ B_{\nu+1,i} & B_{\nu+1,k} \end{vmatrix}
= D\cdot B_{\GInd{\nu,\nu+1}{ i\ \ k}} = 0,\quad
\begin{cases} i=1\cdots n-1 \\ k=2\cdots n \end{cases},
\]
where
\[
B_{\GInd{\nu,\nu+1}{ i\ \ k}}
\]
can be any determinant formed from the first $\nu-1$ rows of $D$.\footnote{Translator's note: The column ranges in the displayed identity should be \ensuremath{i=1,\ldots,\nu} and \ensuremath{k=2,\ldots,\nu+1}, with \ensuremath{i<k}. The two columns are chosen from the \ensuremath{\nu+1} columns of the fixed determinant \ensuremath{D}, not from all \ensuremath{n} columns of matrix (4).} Even if we now assume
\[
B_{\GInd{\nu,\nu+1}{ i\ \ k}} = 0,
\]
it still follows that $D=0$, since a determinant must vanish when all its second-order minors vanish: after all, it could have been expanded by them. And just as we found that $D=0$, we can conclude that every determinant of matrix (4) must vanish. It follows that there are always values $\lambda_i$ such that
\[
\begin{array}{@{}l@{}}
b_1 = \lambda_1 b_{11} + \lambda_2 b_{21} + \lambda_3 b_{31} \GDots \lambda_\nu b_{\nu 1} \\
b_2 = \lambda_1 b_{12} + \lambda_2 b_{22} + \GDots \lambda_\nu b_{\nu 2} \\
b_3 = \lambda_1 b_{13} + \lambda_2 b_{23} + \GDots \lambda_\nu b_{\nu 3} \\
\hdotsfor{1} \\
b_n = \lambda_1 b_{1n} + \lambda_2 b_{2n} + \lambda_3 b_{3n} + \cdots \lambda_\nu b_{\nu n}.
\end{array}
\]
For if we substitute these values for $b_i$ in any of the determinants $D$, that determinant is zero by the theorems in nos.~\XR{35} to \XR{39}.

We have thus arrived at the theorem: ``If the rows of matrix (2) are $\nu$ arbitrary \Example{46}linearly independent solutions, then the most general solution of the system of equations (I) is a linear function of them.''\footnote{Translator's note: The reference should be to matrix (1) of no.~\XR{105}, whose rows are the chosen independent solutions. Matrix (2) is the coefficient matrix.}

\Art{109}{109}{109. Example}\textit{Example.} Let there be two equations in four unknowns, so that
\[
n=4,\quad \mu=2,\quad \nu=2,
\]
say the system\footnote{Translator's note: The last term of the first equation should be \ensuremath{u_4x_4}.}
\weq{I}{
\begin{aligned}
u_1 x_1 + u_2 x_2 + u_3 x_3 + u_3 x_4 &= 0 \\
v_1 x_1 + v_2 x_2 + v_3 x_3 + v_4 x_4 &= 0.
\end{aligned}
}
We assume that they are satisfied first by the set of particular values
\[
x_1\ x_2\ x_3\ x_4,
\]
and then also by the set of values
\[
y_1\ y_2\ y_3\ y_4.
\]
\Folio{115}Thus while the matrix of the coefficients of the given system of equations is represented by
\weq{1}{\begin{vmatrix} u_1 & u_2 & u_3 & u_4 \\ v_1 & v_2 & v_3 & v_4 \end{vmatrix},}
the matrix of the two particular sets of values for which equations (I) are to hold is given by
\weq{2}{\begin{vmatrix} x_1 & x_2 & x_3 & x_4 \\ y_1 & y_2 & y_3 & y_4 \end{vmatrix},}
so that besides relations (I) we also have the relations
\weq{II}{\begin{aligned} u_1y_1+u_2y_2+u_3y_3+u_4y_4&=0\\ v_1y_1+v_2y_2+v_3y_3+v_4y_4&=0. \end{aligned}}
If in system (I) we set
\[ x_2=lx_2,\quad x_3=lx_3,\quad x_4=lx_4,\quad \text{where } l=1, \]
we get
\[ \begin{aligned} u_1x_1+l(u_2x_2+u_3x_3+u_4x_4)&=0\\ v_1x_1+l(v_2x_2+v_3x_3+v_4x_4)&=0. \end{aligned} \]
The resultant of these equations must vanish if there are values $x_1$ and $l$ for which the equations hold; that is, we must have
\weq{III}{\begin{vmatrix} u_1 & u_2x_2+u_3x_3+u_4x_4 \\ v_1 & v_2x_2+v_3x_3+v_4x_4 \end{vmatrix} = 0.}
If we denote the determinants of matrix (1) by $q_{ik}$, so that
\[ q_{ik} = u_iv_k - v_iu_k, \]
and likewise set the determinants of matrix (2) to be
\[ p_{ik} = x_iy_k - y_ix_k, \]
then equation (III), arranged by the unknowns, gives
\weq{$\mathrm{III^a}$}{x_2q_{12}+x_3q_{13}+x_4q_{14}=0;}
and we also get
\[ y_1q_{11}+y_3q_{13}+y_4q_{14}=0 \]
if we do to system (II) just what we did to (I).\footnote{Translator's note: The first term should be \ensuremath{y_2q_{12}}, not \ensuremath{y_1q_{11}}. Replacing the first solution by the second in (IIIa) replaces each \ensuremath{x_i} by \ensuremath{y_i} and leaves the determinants unchanged.} If we solve these equations for the determinants $q_{ik}$, we get
\[ \begin{aligned} \varrho\cdot q_{12} &= p_{34}\\ \varrho\cdot q_{13} &= p_{42}\\ \varrho\cdot q_{14} &= p_{23}. \end{aligned} \]
\Folio{116}But it follows in just the same way, if for instance we set $x_1=lx_1,\ x_3=lx_3,\ x_4=lx_4$ and likewise set the unknowns $y_1=ly_1$ and so on, that\footnote{Translator's note: The last relation should read \ensuremath{\varrho\cdot q_{34}=p_{12}}. The complementary columns to 3 and 4 are 1 and 2, and the permutation \ensuremath{(3,4,1,2)} is even.}
\[ \varrho\cdot q_{23}=p_{14},\quad \varrho\cdot q_{42}=p_{13},\quad \varrho\cdot q_{34}=p_{14}. \]
This establishes, to begin with, the proportionality of the corresponding determinants of the two matrices (1) and (2), as we already saw in no.~\XR{95}.

\Art{110}{110}{110. Solution of μ homogeneous equations in n unknowns when n>μ+1 (with a second proof of the theorem on corresponding matrices)}Now let us find the most general solution of the two equations (I); let it be given by
\[ z_1\ z_2\ z_3\ z_4. \]

We form the matrix\footnote{Translator's note: The third element of the first row should be \ensuremath{x_3}.}
\weq{3}{\begin{vmatrix} x_1 & x_2 & x_2 & x_4 \\ z_1 & z_2 & z_3 & z_4 \end{vmatrix},}
whose determinants we may represent by
\[ \bar p_{ik} = x_iz_k - z_ix_k. \]
Then the equations
\[ \begin{aligned}
&\sigma\cdot q_{12}=\bar p_{34},\quad \sigma\cdot q_{13}=\bar p_{42},\quad \sigma\cdot q_{14}=\bar p_{23}\\
&\sigma\cdot q_{23}=\bar p_{14},\quad \sigma\cdot q_{42}=\bar p_{13},\quad \sigma\cdot q_{34}=\bar p_{14}
\end{aligned} \]
hold too\footnote{Translator's note: The last relation should read \ensuremath{\sigma\cdot q_{34}=\bar p_{12}}. As in no.~\XR{109}, the complementary columns to 3 and 4 are 1 and 2 in that order.}, and consequently, if we set $\tfrac{\sigma}{\varrho}=\tau$, we have
\[ \tau\cdot p_{ik} = \bar p_{ik}. \]
If we now consider the matrix
\weq{4}{\begin{vmatrix} x_1 & x_2 & x_3 & x_4 \\ y_1 & y_2 & y_3 & y_4 \\ z_1 & z_2 & z_3 & z_4 \end{vmatrix}}
and in it, in turn, the determinant
\[ D = \begin{vmatrix} x_1 & x_2 & x_3 \\ y_1 & y_2 & y_3 \\ z_1 & z_2 & z_3 \end{vmatrix}, \]
then
\[ \tau\cdot p_{12}=\bar p_{12},\quad \tau\cdot p_{13}=\bar p_{13},\quad \tau\cdot p_{23}=\bar p_{23}, \]
or
\[ \tau\cdot \begin{vmatrix} x_1&x_2\\ y_1&y_2\end{vmatrix} = \begin{vmatrix} x_1&x_2\\ z_1&z_2\end{vmatrix},\quad
\tau\cdot \begin{vmatrix} x_1&x_3\\ y_1&y_3\end{vmatrix} = \begin{vmatrix} x_1&x_3\\ z_1&z_3\end{vmatrix},\quad
\tau\cdot \begin{vmatrix} x_2&x_3\\ y_2&y_3\end{vmatrix} = \begin{vmatrix} x_2&x_3\\ z_2&z_3\end{vmatrix}, \]
and consequently
\[ x_1D=0,\quad x_2D=0,\quad x_3D=0, \]
that is, $D=0$. The same follows for the three other determinants
\Folio{117}of matrix (4). Consequently there are values $\lambda$ and $\mu$ such that the most general solution of the system of equations (I) is represented by
\weq{$B$}{\begin{aligned} z_1&=\lambda x_1+\mu y_1,\quad z_2=\lambda x_2+\mu y_2\\ z_3&=\lambda x_3+\mu y_3,\quad z_4=\lambda x_4+\mu y_4. \end{aligned}}
If we regard equations (I) as the equations of two planes, and if $(x_i)$ and $(y_i)$ are two points that lie in both at once, then every other point common to the two planes lies on the line joining the two points, a straight line that is indeed represented by the four equations ($B$).

\Art{111}{111}{111. Solution of a system of nonhomogeneous linear equations}\textit{Solution of a system of nonhomogeneous linear equations.} The problem of solving a system of equations that are not homogeneous can be reduced to that of solving a system of homogeneous equations. We therefore deal only with the case of immediate interest, namely, solving $n$ nonhomogeneous equations in $n$ unknowns. Let them be
\[ \begin{array}{@{}l@{}}
a_{11}y_1+a_{12}y_2+a_{13}y_3+\cdots a_{1n}y_n+a_{1,n+1}=0\\
a_{21}y_1+a_{22}y_2+a_{23}y_3+\cdots a_{2n}y_n+a_{2,n+1}=0\\
a_{31}y_1+a_{32}y_2+a_{33}y_3+\cdots a_{3n}y_n+a_{3,n+1}=0\\
\hdotsfor{1}\\
a_{n1}y_1+a_{n2}y_2+a_{n3}y_3+\cdots a_{nn}y_n+a_{n,n+1}=0.
\end{array} \]
We can make them homogeneous in either of two ways: by setting
\[ y_k = \frac{x_k}{x_{n+1}} \]
and multiplying each equation by $x_{n+1}$, or by treating the coefficient 1 of the \Example{1}constant terms as the $n+1^{\mathrm{th}}$ unknown $x_{n+1}$.

Either way we get $n$ homogeneous equations in $n+1$ unknowns. Since the matrix of the given system of equations is represented by\footnote{Translator's note: The third entry in the last column should be \ensuremath{a_{3,n+1}}, the constant term of the third equation. The last entry, printed without the comma, is \ensuremath{a_{n,n+1}}, the constant term of the last equation.}
\[ \begin{vmatrix}
a_{11} & a_{12} & a_{13} & \ldots & a_{1n} & a_{1,n+1}\\
a_{21} & a_{22} & a_{23} & \ldots & a_{2n} & a_{2,n+1}\\
a_{31} & \hdotsfor{4} & a_{3,n-1}\\
\hdotsfor{6}\\
a_{n1} & a_{n2} & a_{n3} & \hdotsfor{2} & a_{nn+1}
\end{vmatrix},\]
by the developments in no.~\XR{103} we find, as the only set of values that satisfies the equations,
\[ p_{n+1}x_1=p_1x_{n+1},\quad p_{n+1}x_2=p_2x_{n+1},\quad \cdots p_{n+1}x_n=p_nx_{n+1}, \]
\Folio{118}or, since\footnote{Translator's note: The right-hand side of this ratio should be \ensuremath{y_k}, as in the substitution on p.~117 and in the indexed solution immediately below.}
\begin{gather*}
\frac{x_k}{x_{n+1}} = y,\\
y_1=\frac{p_1}{p_{n+1}},\quad y_2=\frac{p_2}{p_{n+1}},\quad \cdots y_n=\frac{p_n}{p_{n+1}},
\end{gather*}
where the quantities $p_i$ are the determinants of the matrix taken with alternating signs, formed by deleting the $i^{\mathrm{th}}$ column of that matrix.

\Art{112}{112}{112. Discussion of the solution}\textit{Discussion of the solution.} If the determinant $p_{n+1}\gtrless 0$, then the unknowns $y_1\,y_2\,\ldots\,y_n$ have finite and definite values for which the equations can hold simultaneously. But if $p_{n+1}=0$ and the other determinants do not all vanish, then all the solutions take the form
\[ 0\cdot y_i = p_i; \]
since there is no finite value of $y_i$ that can satisfy this relation, the equations must be inconsistent. Finally, if $p_{n+1}$ vanishes and for the remaining quantities we also have $p_i=0$, then the values of the unknowns appear in the indeterminate form
\[ 0\cdot y = 0. \]
Now we saw in no.~\XR{100} that in this case, when all the determinants of the matrix vanish, at least one equation is a consequence of the other $n-1$.

There are then infinitely many sets of values $y_i$ that satisfy all $n$ equations but are already determined by the other $n-1$ equations.

\Art{113}{113}{113. Example}\textit{Example} 1. In the equations
\[ \begin{aligned} 3x+7y-26&=0\\ 2x-y-6&=0, \end{aligned} \]
whose matrix is represented by
\[ \begin{vmatrix} 3 & 7 & -26 \\ 2 & -1 & -6 \end{vmatrix}, \]
the determinant is
\[
\begin{aligned}
p_1 &= \phantom{-}\begin{vmatrix} 7 & -26\\ -1 & -6 \end{vmatrix} = -68\\
p_2 &= -\begin{vmatrix} 3 & -26\\ 2 & -6 \end{vmatrix} = -34\\
p_3 &= \phantom{-}\begin{vmatrix} 3 & 7\\ 2 & -1 \end{vmatrix} = -17,
\end{aligned}
\]
so that
\[ x=\frac{p_1}{p_3}=4;\quad y=\frac{p_2}{p_3}=+2. \]

\Folio{119}2. The three equations
\[
\begin{aligned}
4z-3y-2x-7&=0\\
7x-4y-1&=0\\
4z-9x-1&=0
\end{aligned}
\]
have as their matrix
\[
\begin{vmatrix}
4 & -3 & -2 & -7\\
0 & -4 & +7 & -1\\
4 & 0 & -9 & -1
\end{vmatrix}.
\]
Its determinants have the values
\[
\begin{aligned}
p_1&=\begin{vmatrix} -3 & -2 & -7\\ -4 & 7 & -1\\ 0 & -9 & -1 \end{vmatrix}, &
p_2&=-\begin{vmatrix} 4 & -2 & -7\\ 0 & 7 & -1\\ 4 & -9 & -1 \end{vmatrix},\\
p_3&=\begin{vmatrix} 4 & -3 & -7\\ 0 & -4 & -1\\ 4 & 0 & -1 \end{vmatrix}, &
p_4&=-\begin{vmatrix} 4 & -3 & -2\\ 0 & -4 & -7\\ 4 & 0 & -9 \end{vmatrix},
\end{aligned}
\]
hence\footnote{Translator's note: In the determinant for \ensuremath{p_4}, the entry in the second row and third column should be \ensuremath{+7}, the coefficient of \ensuremath{x} in the second equation. With this entry the signed determinant is \ensuremath{-28}, as stated below.}
\[
p_1=-196,\quad p_2=-140,\quad p_3=-84,\quad p_4=-28.
\]
Therefore
\[
z=7,\quad y=5,\quad x=3.
\]

3. In the following two equations
\[
\begin{aligned}
6x-15y-7&=0\\
-14x+35y+3&=0,
\end{aligned}
\]
whose matrix is
\[
\begin{vmatrix}
6 & -15 & -7\\
-14 & 35 & 3
\end{vmatrix},
\]
$p_3=0$, while $p_1=200$ and $p_2=-80$;\footnote{Translator's note: The value of \ensuremath{p_2} should be \ensuremath{80}. On deleting the second column, the remaining determinant is \ensuremath{-80}; the alternating sign for the second column gives \ensuremath{p_2=80}, in agreement with the equation for \ensuremath{y} that follows.} the unknowns thus appear in the form $0\cdot x=200$, $0\cdot y=80$, so the two equations are inconsistent. In fact, if we divide the first equation by 3 and the second by $-7$, we get
\[
\begin{aligned}
2x-5y&=\frac{7}{3}\\
2x-5y&=\frac{3}{7},
\end{aligned}
\]
from which we see that the two equations contradict each other.

4. In the system of equations
\[
\begin{aligned}
3x_3-4x_1-2&=0\\
4x_2+5x_3-1&=0\\
20x_1+12x_2-7&=0,
\end{aligned}
\]
on the other hand,
\Folio{120}whose matrix is
\[
\begin{vmatrix}
-4 & 0 & 3 & -2\\
0 & 4 & 5 & -1\\
20 & 12 & 0 & -7
\end{vmatrix},
\]
we have
\[
p_4=-\begin{vmatrix} 20 & 12 & 0\\ 0 & 4 & 5\\ -4 & 0 & 3 \end{vmatrix}=0,
\]
and likewise\footnote{Translator's note: The constant term of the third equation on p.~119 and the corresponding last entry of this matrix should both be \ensuremath{+7}, not \ensuremath{-7}. Minus five times the first left-hand side plus three times the second is \ensuremath{20x_1+12x_2+7}. With the printed sign the three minors asserted to vanish here are nonzero.}
\[
p_1=p_2=p_3=0.
\]
So one of the three equations is a consequence of the other two, say the third a consequence of the first two. Hence we already find the set of values that satisfies all three equations by solving the first two, first making the equations homogeneous with $x_4$ and then following the example already given in no.~\XR{109}.

\SecMark{Jacobians}\GSec{9}{\Example{29}Jacobians.}

\Art{114}{114}{114. Definition of the Jacobian}\textit{Definition of the Jacobian.} A second series of applications of the theory of determinants opens up when we study the properties of certain determinants that Jacobi had already introduced and investigated in a paper ``de determinantibus functionalibus''. Because of their great importance in all branches of algebra, they have remained the subject of numerous investigations right up to the present. In what follows we shall discuss the most important results of these investigations. In particular, though, we shall look more closely at certain similarities between these determinants and fractions.

Let there be given $n$ functions
\[
y_1\;y_2\cdots y_n,
\]
each depending on $n$ variables
\[
x_1\;x_2\cdots x_n;
\]
for example,
\[
y_1=f_1(x_1x_2\ldots x_n),\quad y_2=f_2(x_1x_2\ldots x_n),\quad\cdots,\quad y_n=f_n(x_1x_2\ldots x_n).
\]
We then call the quantities $x_i$ the \Example{70}independent variables, in contrast to the dependent quantities $y_i$.

From all the $n^2$ first \Example{55}partial derivatives of these functions $y_i$ with respect to the $n$ independent variables $x_i$ we can form a determinant
\[
\FolioM{121}R=\begin{vmatrix}
\dfrac{\partial y_1}{\partial x_1} & \dfrac{\partial y_1}{\partial x_2} & \dfrac{\partial y_1}{\partial x_3} & \cdots & \dfrac{\partial y_1}{\partial x_n}\\[2ex]
\dfrac{\partial y_2}{\partial x_1} & \dfrac{\partial y_2}{\partial x_2} & \dfrac{\partial y_2}{\partial x_3} & \cdots & \dfrac{\partial y_2}{\partial x_n}\\[9pt]
\hdotsfor{5}\\[9pt]
\dfrac{\partial y_n}{\partial x_1} & \dfrac{\partial y_n}{\partial x_2} & \dfrac{\partial y_n}{\partial x_3} & \cdots & \dfrac{\partial y_n}{\partial x_n}
\end{vmatrix},
\]
and following Jacobi we call this determinant the Jacobian of the system of functions. In what follows we shall use a shorter notation for it, setting
\[
R=\begin{pmatrix} y_1 & y_2 & y_3 & \cdots & y_n\\ x_1 & x_2 & x_3 & \cdots & x_n \end{pmatrix},
\]
where the lower row always contains the variables with respect to which each quantity in the upper row is to be partially differentiated. Later on we shall often call the upper row the numerator and the lower row the denominator of $R$.

\Art{115}{115}{115. The Jacobian is an alternating function}\textit{The Jacobian is an \Example{3}alternating function.} The definition of the Jacobian shows at once, first, that it changes sign as soon as we interchange $y_i$ and $y_k$, and second, that it also changes sign when we interchange two variables $x_i$ and $x_k$. For all that happens is that two rows or two columns change places. In our abbreviated notation, then, we have, for example,
\[
\begin{pmatrix} y_1 & y_2 & y_3 & y_4\\ x_1 & x_2 & x_3 & x_4 \end{pmatrix}
=-\begin{pmatrix} y_2 & y_1 & y_3 & y_4\\ x_1 & x_2 & x_3 & x_4 \end{pmatrix}
=-\begin{pmatrix} y_1 & y_2 & y_3 & y_4\\ x_1 & x_4 & x_3 & x_2 \end{pmatrix}.
\]

\Art{116}{116}{116. Expression for the minors of the Jacobian}\textit{Expression for the minors of the Jacobian.} We know (cf. nos.~\XR{21} and \XR{26}) that the minor of the element $a_{ik}$ of a determinant is given by
\[
A_{ik}=(-1)^{i+k}(a_{11}a_{22}\ldots a_{i-1,i-1}a_{i+1,i}a_{i+2,i+1}\ldots a_{k,k-1}a_{k+1,k+1}\ldots a_{nn}).
\]
Hence the minor of the element
\[
\frac{\partial y_i}{\partial x_k}
\]
is represented here symbolically by
\weq{1}{A_{ik}=(-1)^{i+k}\begin{pmatrix} y_1 & y_2 & \cdots & y_{i-1}, & y_{i+1} & \cdots & y_n\\ x_1 & x_2 & \cdots & x_{k-1}, & x_{k+1} & \cdots & x_n \end{pmatrix},}
which leaves out, first, all the partial derivatives with respect to $x_k$ and,
\Folio{122}second, those of $y_i$ with respect to $x_1x_2\ldots x_n$. We can, however, also write this minor in the following form\footnote{Translator's note: The prefactor \ensuremath{(-1)^{i+k}} in (2) should be omitted. Expanding the Jacobian along the replaced row already gives the signed minor (1). In the matrix of partial derivatives, the entry 1 is the \ensuremath{k}-th entry of row \ensuremath{i}, not of column \ensuremath{i}.}:
\weq{2}{A_{ik}=(-1)^{i+k}\begin{pmatrix} y_1 & y_2 & \cdots & y_{i-1} & x_k & y_{i+1} & \cdots & y_n\\ x_1 & x_2 & \cdots & x_{k-1} & x_k & x_{k+1} & \cdots & x_n \end{pmatrix}.}
For this Jacobian also contains the partial derivatives of $x_k$ taken with respect to $x_1,x_2\ldots x_n$, but they all vanish except for
\[
\frac{\partial x_k}{\partial x_k}=1.
\]
Thus every element in its $i^{\mathrm{th}}$ column is zero except for the $k^{\mathrm{th}}$ element, which has the value 1, so the determinant displayed in (2) reduces to $A_{ik}$.

In just the same way we can denote a second-order minor of $R$, for example, by\footnote{Translator's note: The prefactor \ensuremath{(-1)^{\nu}} should likewise be omitted here. Expansion along the two replaced rows already gives that sign multiplying the complementary determinant.}
\[
A_{\GInd{ir}{ks}}=(-1)^{\nu}\begin{pmatrix} y_1 & y_2 & \cdots & y_{i-1} & x_k & y_{i+1} & \cdots & y_{r-1} & x_s & y_{r+1} & \cdots & y_n\\ x_1 & x_2 & \cdots & x_{k-1} & x_k & x_{k+1} & \cdots & x_{s-1} & x_s & x_{s+1} & \cdots & x_n \end{pmatrix},
\]
where
\[
\nu=i+k+r+s;
\]
and we can do the same for the $\varrho^{\mathrm{th}}$-order minor of $R$. Given the way we write a Jacobian, we can therefore say:
\begin{quote} ``If in the symbol
\[
R=\begin{pmatrix} y_1 & y_2 & \cdots & y_n\\ x_1 & x_2 & \cdots & x_n \end{pmatrix}
\]
we omit two quantities standing directly one above the other, what remains represents a first-order minor of $R$, and further: If two quantities standing directly one above the other in a Jacobian are equal, we can leave them out as well.'' \end{quote}

\Art{117}{117}{117. Product theorem for Jacobians}\textit{Product theorem for Jacobians.} Now suppose we are also given $n$ quantities $z_i$, each of which in turn depends on all the quantities $y_i$, say:
\[
z_1=\varphi_1(y_1y_2\ldots y_n),\quad z_2=\varphi_2(y_1y_2\ldots y_n),\quad\cdots\quad z_n=\varphi_n(y_1y_2\ldots y_n).
\]
These $n$ functions $z_i$ have a Jacobian
\[
R'=\begin{vmatrix}
\dfrac{\partial z_1}{\partial y_1} & \dfrac{\partial z_1}{\partial y_2} & \dfrac{\partial z_1}{\partial y_3} & \cdots & \dfrac{\partial z_1}{\partial y_n}\\[2ex]
\dfrac{\partial z_2}{\partial y_1} & \dfrac{\partial z_2}{\partial y_2} & \dfrac{\partial z_2}{\partial y_3} & \cdots & \dfrac{\partial z_2}{\partial y_n}\\[9pt]
\hdotsfor{5}\\[9pt]
\dfrac{\partial z_n}{\partial y_1} & \dfrac{\partial z_n}{\partial y_2} & \dfrac{\partial z_n}{\partial y_3} & \cdots & \dfrac{\partial z_n}{\partial y_n}
\end{vmatrix}
=\begin{pmatrix} z_1 & z_2 & z_3 & \cdots & z_n\\ y_1 & y_2 & y_3 & \cdots & y_n \end{pmatrix}.
\]

\Folio{123}But if in these functions $z_i = \varphi_i(y)$ we now substitute the values of $y_k = f_k(x)$, we can also form a second Jacobian of the functions $z_i$,
\[
R'' = \begin{vmatrix}
\dfrac{\partial z_1}{\partial x_1} & \dfrac{\partial z_1}{\partial x_2} & \dfrac{\partial z_1}{\partial x_3} & \cdots & \dfrac{\partial z_1}{\partial x_n} \\[2ex]
\dfrac{\partial z_2}{\partial x_1} & \dfrac{\partial z_2}{\partial x_2} & \hdotsfor{2} & \dfrac{\partial z_2}{\partial x_n} \\[9pt]
\hdotsfor{5} \\[9pt]
\dfrac{\partial z_n}{\partial x_1} & \dfrac{\partial z_n}{\partial x_2} & \hdotsfor{2} & \dfrac{\partial z_n}{\partial x_n}
\end{vmatrix}
=
\begin{pmatrix} z_1 & z_2 & z_3 & \ldots & z_n \\ x_1 & x_2 & x_3 & \ldots & x_n \end{pmatrix},
\]
and it is easy to show the following: The Jacobian of the system of quantities $z_i$, considered as functions of $x$, is equal to the product of the Jacobians belonging to the systems
\[
y_i = f_i(x)
\]
and
\[
z_i = \varphi_i(y);
\]
or, in symbols,
\weq{1}{
\begin{pmatrix} y_1 & y_2 & y_3 & \ldots & y_n \\ x_1 & x_2 & x_3 & \ldots & x_n \end{pmatrix}
\begin{pmatrix} z_1 & z_2 & \ldots & z_n \\ y_1 & y_2 & \ldots & y_n \end{pmatrix}
=
\begin{pmatrix} z_1 & z_2 & z_3 & \ldots & z_n \\ x_1 & x_2 & x_3 & \ldots & x_n \end{pmatrix}.
}
Indeed, if we form the product of the two determinants $R$ and $R'$ (after first transposing the determinant $R$),\footnote{Translator's note: In the first entry of the second row of the expanded determinant, the last summand should contain \ensuremath{\partial z_2/\partial y_n}, not \ensuremath{\partial z_2/\partial y^n}. It is the term for the last intermediate variable, as in (2) on the following page. In the last row the second product of the first entry should contain \ensuremath{\partial y_2/\partial x_1}, not \ensuremath{\partial y_n/\partial x_1}, and the first product of the last entry \ensuremath{\partial y_1/\partial x_n}, not \ensuremath{\partial y_1/\partial x_1}.} we get
\begin{gather*}
\begin{vmatrix}
\dfrac{\partial z_1}{\partial y_1} & \dfrac{\partial z_1}{\partial y_2} & \cdots & \dfrac{\partial z_1}{\partial y_n} \\[2ex]
\dfrac{\partial z_2}{\partial y_1} & \dfrac{\partial z_2}{\partial y_2} & \cdots & \dfrac{\partial z_2}{\partial y_n} \\[9pt]
\hdotsfor{4} \\[9pt]
\dfrac{\partial z_n}{\partial y_1} & \hdotsfor{2} & \dfrac{\partial z_n}{\partial y_n}
\end{vmatrix}
\cdot
\begin{vmatrix}
\dfrac{\partial y_1}{\partial x_1} & \dfrac{\partial y_2}{\partial x_1} & \dfrac{\partial y_3}{\partial x_1} & \cdots & \dfrac{\partial y_n}{\partial x_1} \\[2ex]
\dfrac{\partial y_1}{\partial x_2} & \dfrac{\partial y_2}{\partial x_2} & \hdotsfor{2} & \dfrac{\partial y_n}{\partial x_2} \\[9pt]
\hdotsfor{5} \\[9pt]
\dfrac{\partial y_1}{\partial x_n} & \dfrac{\partial y_2}{\partial x_n} & \hdotsfor{2} & \dfrac{\partial y_n}{\partial x_n}
\end{vmatrix}\\
=
\left|
\begin{array}{lll}
\dfrac{\partial z_1}{\partial y_1}\dfrac{\partial y_1}{\partial x_1}+\dfrac{\partial z_1}{\partial y_2}\dfrac{\partial y_2}{\partial x_1}+\dfrac{\partial z_1}{\partial y_3}\dfrac{\partial y_3}{\partial x_1}+\cdots\dfrac{\partial z_1}{\partial y_n}\dfrac{\partial y_n}{\partial x_1}, & \cdots, & \dfrac{\partial z_1}{\partial y_1}\dfrac{\partial y_1}{\partial x_n}+\dfrac{\partial z_1}{\partial y_2}\dfrac{\partial y_2}{\partial x_n}+\cdots\dfrac{\partial z_1}{\partial y_n}\dfrac{\partial y_n}{\partial x_n} \\[2ex]
\dfrac{\partial z_2}{\partial y_1}\dfrac{\partial y_1}{\partial x_1}+\dfrac{\partial z_2}{\partial y_2}\dfrac{\partial y_2}{\partial x_1}+\cdots+\dfrac{\partial z_2}{\partial y^n}\dfrac{\partial y_n}{\partial x_1}, & \cdots, & \dfrac{\partial z_2}{\partial y_1}\dfrac{\partial y_1}{\partial x_n}+\cdots\cdots\dfrac{\partial z_2}{\partial y_n}\dfrac{\partial y_n}{\partial x_n} \\[2ex]
\hdotsfor{3} \\[9pt]
\dfrac{\partial z_n}{\partial y_1}\dfrac{\partial y_1}{\partial x_1}+\dfrac{\partial z_n}{\partial y_2}\dfrac{\partial y_n}{\partial x_1}+\cdots+\dfrac{\partial z_n}{\partial y_n}\dfrac{\partial y_n}{\partial x_1}, & \cdots, & \dfrac{\partial z_n}{\partial y_1}\dfrac{\partial y_1}{\partial x_1}+\dfrac{\partial z_n}{\partial y_2}\dfrac{\partial y_2}{\partial x_n}+\cdots\dfrac{\partial z_n}{\partial y_n}\dfrac{\partial y_n}{\partial x_n}
\end{array}
\right|.
\end{gather*}
But the elements of the determinant on the right are nothing other than the partial derivatives of the function $z_i$ when we
\Folio{124}think of the variables $y_i$ in them as replaced by their functions $f_1(x)$;\footnote{Translator's note: Read \ensuremath{f_i(x)} for \ensuremath{f_1(x)}. Each intermediate variable is replaced by its own defining function, as specified on p.~123.} for by the rules of differential calculus,
\weq{2}{
\dfrac{\partial z_k}{\partial x_i} = \dfrac{\partial z_k}{\partial y_1}\cdot\dfrac{\partial y_1}{\partial x_i} + \dfrac{\partial z_k}{\partial y_2}\cdot\dfrac{\partial y_2}{\partial x_i} + \dfrac{\partial z_k}{\partial y_3}\cdot\dfrac{\partial y_3}{\partial x_i} + \cdots \dfrac{\partial z_k}{\partial y_n}\cdot\dfrac{\partial y_n}{\partial x_i}.
}
This proves the theorem we set out to prove.

\Art{118}{118}{118. Special case zi = xi}\textit{Special case $z_i = x_i$.} If the functions $z_i$ are nothing other than the inverse functions of $y_i = f_i(x_1\, x_2\, x_3 \ldots x_n)$, so that $z_i = \varphi(y_1\, y_2 \ldots y_n)$ agrees with $x_i$,\footnote{Translator's note: The function symbol should be \ensuremath{\varphi_i}, as in no.~\XR{117}: the inverse is being written component by component.} then
\[
\dfrac{\partial z_k}{\partial x_k} = \dfrac{\partial x_k}{\partial x_k} = 1, \quad \text{and} \quad \dfrac{\partial z_i}{\partial x_k} = \dfrac{\partial x_i}{\partial x_k} = 0 \quad (i \gtrless k),
\]
and hence for the Jacobian we have
\[
\begin{pmatrix} z_1 & z_2 & z_3 & \ldots & z_n \\ x_1 & x_2 & x_3 & \ldots & x_n \end{pmatrix}
=
\begin{pmatrix} x_1 & x_2 & x_3 & \ldots & x_n \\ x_1 & x_2 & x_3 & \ldots & x_n \end{pmatrix}
= 1.
\]
Relation (1) in no.~\XR{117} then becomes
\[
\begin{pmatrix} y_1 & y_2 & y_3 & \ldots & y_n \\ x_1 & x_2 & x_3 & \ldots & x_n \end{pmatrix}
\begin{pmatrix} x_1 & x_2 & x_3 & \ldots & x_n \\ y_1 & y_2 & y_3 & \ldots & y_n \end{pmatrix}
= 1.
\]

\Art{119}{119}{119. Computing the derivatives ∂ xi/∂ yk}\textit{Computing the derivatives $\dfrac{\partial x_i}{\partial y_k}$.} The second factor in the last equation contains the derivatives $\dfrac{\partial x_i}{\partial y_k}$, whose values we can find in two different ways. One way is to think of the variables $y$ in the inverse function $x_i = \varphi_i(y)$ as replaced by their functions of the $x_k$, and to differentiate this inverse function with respect to $x_k$. We then get the $n^2$ relations
\weq{1}{
\dfrac{\partial x_i}{\partial x_k} = \dfrac{\partial x_i}{\partial y_1}\cdot\dfrac{\partial y_1}{\partial x_k} + \dfrac{\partial x_i}{\partial y_2}\cdot\dfrac{\partial y_2}{\partial x_k} + \cdots \dfrac{\partial x_i}{\partial y_n}\cdot\dfrac{\partial y_n}{\partial x_k} = 1 \text{ or } 0,
}
according as $i = k$ or $i$ differs from $k$. From these we can pick out $n$ equations and use them to calculate the values of the $n$ unknowns $\dfrac{\partial x_i}{\partial y_k}$. But we get there faster as follows. We can express $\dfrac{\partial x_i}{\partial y_k}$ by the Jacobian
\[
\dfrac{\partial x_i}{\partial y_k} = \begin{pmatrix} y_1 & y_2 & \ldots & y_{k-1} & x_i & y_{k+1} & \ldots & y_n \\ y_1 & y_2 & \ldots & y_{k-1} & y_k & y_{k+1} & \ldots & y_n \end{pmatrix},
\]
in keeping with our earlier remarks in no.~\XR{116}. If we now multiply it by the Jacobian
\[
\FolioM{125}R = \begin{pmatrix} y_1 & y_2 & y_3 & \ldots & y_n \\ x_1 & x_2 & x_3 & \ldots & x_n \end{pmatrix},
\]
then by our theorem on the product of two Jacobians, no.~\XR{117} (1), we get
\weq{2}{
\begin{aligned}
&\begin{pmatrix} y_1 & y_2 & y_3 & \ldots & y_n \\ x_1 & x_2 & x_3 & \ldots & x_n \end{pmatrix}
\begin{pmatrix} y_1 & y_2 & \ldots & y_{k-1} & x_i & y_{k+1} & \ldots & y_n \\ y_1 & y_2 & \ldots & y_{k-1} & y_k & y_{k+1} & \ldots & y_n \end{pmatrix}\\[1ex]
&\qquad\qquad=
\begin{pmatrix} y_1 & y_2 & \ldots & y_{k-1} & x_i & y_{k+1} & \ldots & y_n \\ x_1 & x_2 & \ldots & x_{k-1} & x_k & x_{k+1} & \ldots & x_n \end{pmatrix}.
\end{aligned}
}
But the determinant on the right is nothing other than the minor of the element $\dfrac{\partial y_k}{\partial x_i}$ in the determinant $R$ [cf. no.~\XR{116} (2)]. Thus for the partial derivative we have\footnote{Translator's note: The final member of (3) should be \ensuremath{A_{ki}}, not \ensuremath{A_{ik}}. The differentiated entry of \ensuremath{R} lies in row \ensuremath{k}, column \ensuremath{i}; the quotient immediately below has the indices in the correct order.}
\weq{3}{
R \cdot \dfrac{\partial x_i}{\partial y_k} = \dfrac{\partial R}{\partial\!\left(\dfrac{\partial y_k}{\partial x_i}\right)} = A_{ik},
}
or
\[
\dfrac{\partial x_i}{\partial y_k} = \dfrac{A_{ki}}{R}.
\]

\Art{119b}{119}{119. The Jacobian as a product of partial derivatives}\textit{The Jacobian as a product of partial derivatives.}\footnote{Translator's note: The number 119 stands twice in the print, here and on p.~124, in the text as in the table of contents.} If $n$ variables $y$ are given, each depending on $n$ variables $x$, we are free to regard any $n$ of these $2n$ quantities as functions of the rest. For simplicity, let us first take three functions $y_i$ depending on three quantities $x_i$, say
\weq{1}{
y_1 = f_1(x_1\, x_2\, x_3), \quad y_2 = f_2(x_1\, x_2\, x_3), \quad y_3 = f_3(x_1\, x_2\, x_3).
}
We can choose to regard $y_1$ as depending on $x_1\, x_2\, x_3$; on the other hand we can take $y_2$ as a function of $y_1\, x_2\, x_3$, and $y_3$ as a function of $y_1\, y_2$ and $x_3$, say, in the form
\weq{2}{
y_1 = f(x_1\, x_2\, x_3), \quad y_2 = \varphi(y_1\, x_2\, x_3), \quad y_3 = \psi(y_1\, y_2\, x_3).
}
Now if we form the Jacobian of the given system (1), it is
\[
R = \begin{pmatrix} y_1 & y_2 & y_3 \\ x_1 & x_2 & x_3 \end{pmatrix}.
\]
If, on the other hand, we form the partial derivatives of $y_1$ with respect to $x_1$, $y_2$ with respect to $x_2$, and $y_3$ with respect to $x_3$, taking as our starting point the dependence expressed by system (2), then by our convention about the abbreviated notation (cf. no.~\XR{116}) we can represent them by
\weq{I}{\FolioM{126}
\dfrac{\partial y_1}{\partial x_1} = \begin{pmatrix} y_1 & x_2 & x_3 \\ x_1 & x_2 & x_3 \end{pmatrix}, \quad
\dfrac{\partial y_2}{\partial x_2} = \begin{pmatrix} y_1 & y_2 & x_3 \\ y_1 & x_2 & x_3 \end{pmatrix}, \quad
\dfrac{\partial y_3}{\partial x_3} = \begin{pmatrix} y_1 & y_2 & y_3 \\ x_1 & x_2 & x_3 \end{pmatrix}.
}
Under this convention, the variables in the numerator, considered as functions of the quantities in the denominator, are always differentiated with respect to those in the denominator, and any two equal quantities standing directly one above the other can be dropped.\footnote{Translator's note: In (I), the lower row of the third Jacobian should read \ensuremath{y_1, y_2, x_3} instead of \ensuremath{x_1, x_2, x_3}. In system (2), \ensuremath{y_1} and \ensuremath{y_2} are held fixed when \ensuremath{y_3} is differentiated with respect to \ensuremath{x_3}; the first factor of (a) has the corresponding lower row.} But now [by no.~\XR{117} (1)]
\weq{$a$}{
\begin{pmatrix} y_1 & y_2 & y_3 \\ y_1 & y_2 & x_3 \end{pmatrix} \begin{pmatrix} y_1 & y_2 & x_3 \\ y_1 & x_2 & x_3 \end{pmatrix} = \begin{pmatrix} y_1 & y_2 & y_3 \\ y_1 & x_2 & x_3 \end{pmatrix} = D,
}
and likewise
\weq{$b$}{
\begin{pmatrix} y_1 & y_2 & y_3 \\ y_1 & x_2 & x_3 \end{pmatrix} \begin{pmatrix} y_1 & x_2 & x_3 \\ x_1 & x_2 & x_3 \end{pmatrix} = \begin{pmatrix} y_1 & y_2 & y_3 \\ x_1 & x_2 & x_3 \end{pmatrix} = R.
}
So if we substitute the value of $D$ in relation ($b$), we get
\weq{3}{
\begin{pmatrix} y_1 & y_2 & y_3 \\ x_1 & x_2 & x_3 \end{pmatrix}
=
\begin{pmatrix} y_1 & y_2 & y_3 \\ y_1 & y_2 & x_3 \end{pmatrix}
\begin{pmatrix} y_1 & y_2 & x_3 \\ y_1 & x_2 & x_3 \end{pmatrix}
\begin{pmatrix} y_1 & x_2 & x_3 \\ x_1 & x_2 & x_3 \end{pmatrix},
}
or
\weq{II}{R = \dfrac{\partial y_1}{\partial x_1} \cdot \dfrac{\partial y_2}{\partial x_2} \cdot \dfrac{\partial y_3}{\partial x_3},}
where each of the three derivatives on the right is to be taken in a different sense, namely, the sense fixed by thinking of the functions as given by
\[
y_1 = f(x_1\, x_2\, x_3), \quad y_2 = \varphi(y_1\, x_2\, x_3), \quad y_3 = \psi(y_1\, y_2\, x_3).
\]

Relation (II) is used in transforming triple integrals. To introduce three new variables $x_i$ in place of the variables $y_i$ in the triple integral
\[
\int F(y_1\, y_2\, y_3)\,dy_1\,dy_2\,dy_3,
\]
with the new and old variables related by (1), suppose, for example, that we plan to integrate first with respect to $y_3$. We can then begin by thinking of $y_3$ as the function $\psi(y_1\, y_2\, x_3)$. In this case we may replace the differential $dy_3$ by $\dfrac{\partial \psi}{\partial x_3}\,dx_3$. In the new triple integral we can begin the integration with $y_2$; if, then, we think of $y_2$ as the function $\varphi(y_1\, x_2\, x_3)$, we may replace $dy_2$ by $\dfrac{\partial \varphi}{\partial x_2}\,dx_2$. Finally we can also replace $dy_1$ by $\dfrac{\partial f_1}{\partial x_1}\,dx_1$, and in the end we get:
\[
\begin{aligned}
\int F(y_1\, y_2\, y_3)\,dy_1\,dy_2\,dy_3 &= \int F(f_1(x_1\, x_2\, x_3)\cdots)\dfrac{\partial f_1}{\partial x_1}\cdot\dfrac{\partial \varphi}{\partial x_2}\cdot\dfrac{\partial \psi}{\partial x_3}\,dx_1\,dx_2\,dx_3\\
&= \int \Phi(x_1\, x_2\, x_3)\cdot R \cdot dx_1\,dx_2\,dx_3.
\end{aligned}
\]
\Folio{127}In general, when $y_1 y_2 \ldots y_n$ are functions of the quantities $x_1 x_2 \ldots x_n$, the relation given in (3) is represented by\footnote{Translator's note: Any omitted factors belong between the factor that replaces \ensuremath{x_{n-2}} by \ensuremath{y_{n-2}} and the last factor. In the lower row of the last factor the second ellipsis should read \ensuremath{x_{n-1}}, matching the upper row in that position. In this product each intermediate denominator must agree with the next numerator.}
\begin{gather*}
R = \begin{pmatrix} y_1 & y_2 & y_3 & \cdots & y_n \\ x_1 & x_2 & x_3 & \cdots & x_n \end{pmatrix}
= \begin{pmatrix} y_1 & y_2 & \cdots & y_n \\ y_1 & y_2 & \cdots & x_n \end{pmatrix}
\begin{pmatrix} y_1 & y_2 & \cdots & y_{n-1} & x_n \\ y_1 & y_2 & \cdots & x_{n-1} & x_n \end{pmatrix} \cdots \\
\cdots \begin{pmatrix} y_1 & y_2 & \cdots & y_{n-2} & x_{n-1} & x_n \\ y_1 & y_2 & \cdots & x_{n-2} & x_{n-1} & x_n \end{pmatrix}
\begin{pmatrix} y_1 & x_2 & x_3 & \cdots & x_{n-1} & x_n \\ x_1 & x_2 & x_3 & \hdotsfor{2} & x_n \end{pmatrix}.
\end{gather*}

\Art{120}{120}{120. Derivatives of the minors of the Jacobian}\textit{Derivatives of the minors of the Jacobian.} If we denote the first-order minors of $R$ by $A_{11} A_{12} \ldots A_{nn}$, then the minors of the elements in the $k^{\mathrm{th}}$ row are given by\footnote{Translator's note: The alternating sign marks before the derivatives should be omitted. In the signed convention of no.~\XR{116} (1), each \ensuremath{A_{ki}} is the derivative of \ensuremath{R} with respect to the entry in row \ensuremath{k}, column \ensuremath{i}. The cancellation in the theorem below uses these signed minors.}
\[
A_{k1} = \pm \dfrac{\partial R}{\partial\,\dfrac{\partial y_k}{\partial x_1}}, \quad
A_{k2} = \mp \dfrac{\partial R}{\partial\,\dfrac{\partial y_k}{\partial x_2}}, \quad \ldots, \quad
A_{kn} = \pm \dfrac{\partial R}{\partial\,\dfrac{\partial y_k}{\partial x_n}}.
\]
If we now form for each such minor $A_{ki}$ the derivative corresponding to the index $i$ with respect to $x_i$, $\dfrac{\partial A_{ki}}{\partial x_i}$, we have the following theorem:

``The sum of the partial derivatives
\[
\frac{\partial A_{ki}}{\partial x_i}, \quad i = 1, 2 \ldots n
\]
is identically zero.'' The proof follows by a simple calculation\GNote{In the theory of invariants this theorem would seem self-evident. For since the Jacobian is represented there symbolically by
\[
R = (abc \ldots q)\, a_x^{n-1} b_x^{m-1} \cdots q_x^{s-1},
\]
the sum of the corresponding derivatives of all the minors of a row would give only the expression
\[
\sum \left[ (abc \ldots a)\, a_x^{n-2} b_x^{n-1} \cdots \right],
\]
and the bracket factors show at once that this vanishes. If, for example, $R = (abc)\, a_x^6 b_x^6 c_x^6$, then the sum of the derivatives of all the minors of the elements in the second row is (leaving numerical factors aside throughout)
\[
\begin{aligned}
&- \frac{\partial(a_2 c_3)\, a_x^6 c_x^6}{\partial x_1} + \frac{\partial(a_1 c_3)\, a_x^6 c_x^6}{\partial x_2} - \frac{\partial(a_1 c_2)\, a_x^6 c_x^6}{\partial x_3}\\
&\qquad= -(a_1 a_2 c_3)\, a_x^5 c_x^6 - (c_1 a_2 c_3)\, a_x^6 c_x^5.
\end{aligned}
\]
But on the right each term is zero, since the determinants $(a_1 a_2 c_3)$, $(c_1 a_2 c_3)$ contain equal rows.}.\footnote{Translator's note: In the symbolic sum in the preceding footnote, read \ensuremath{b_x^{m-1}} for \ensuremath{b_x^{n-1}}. The term displayed comes from differentiating the power of \ensuremath{a_x}, which leaves the exponent of \ensuremath{b_x} unchanged.} The minor $A_{ik}$ is a determinant with $(n-1)$ columns and $(n-1)$ rows, and each of its elements $\dfrac{\partial y_l}{\partial x_m}$ will in
\Folio{128}general still contain $x_i$.\footnote{Translator's note: The minor just named should be \ensuremath{A_{ki}} rather than \ensuremath{A_{ik}}. The proof concerns the minors from the fixed row \ensuremath{k}, as the next derivative shows.} We therefore differentiate the determinant $A_{ki}$ with respect to each of its elements and multiply each time by the derivative of that element with respect to $x_i$. The result is given by
\[
\frac{\partial A_{ki}}{\partial x_i} = \sum_{l,m} \frac{\partial A_{ki}}{\partial\left(\dfrac{\partial y_l}{\partial x_m}\right)} \cdot \frac{\partial^2 y_l}{\partial x_i \partial x_m} = \sum_{l,m} A_{\GInd{k\,l}{ i\,m}} \cdot \frac{\partial^2 y_l}{\partial x_i \partial x_m}.
\]
If we now give the index $i$ all values from 1 to $n$ and add the resulting relations, we arrive at the equation
\[
\sum_{i=1}^{i=n} \frac{\partial A_{ki}}{\partial x_i} = \sum_{i,l,m} A_{\GInd{k\,l}{ i\,m}} \frac{\partial^2 y_l}{\partial x_i \partial x_m}.
\]
But, as we know, the terms in the sum on the right are equal and opposite in pairs; for $A_{\GInd{k\,l}{ i\,m}} = -A_{\GInd{k\,l}{ m\,i}}$ (cf. no.~\XR{49}). The right-hand side therefore vanishes, and so does the left-hand side of this equation.

\Art{121}{121}{121. The Jacobian of a system of functions y among which a relation holds vanishes}\textit{The Jacobian of a system of functions $y$ among which a relation holds vanishes.} If $n$ functions $y_i$ of $n$ independent variables $x_i$ are given, we can set ourselves the problem of eliminating $(n-1)$ of the quantities $x_i$ in turn, say $x_1$ through $x_{n-1}$, that is, of expressing one of the functions, say $y_1$, in terms of the remaining $y_2 y_3 \ldots y_n$ and the variable $x_n$. In this process of elimination it may happen that the $n^{\mathrm{th}}$ variable $x_n$ drops out as well, that is, that $y_1$ can be expressed as a function of the other quantities $y_2 y_3 \ldots y_n$ alone, say in the form
\weq{1}{y_1 = F(y_i).}
In that case a relation holds between the functions $y$, which we shall write as
\weq{2}{\Theta(y) = y_1 - F(y_2 y_3 \cdots y_n) = 0.}
We can then prove the theorem: ``If a relation $\Theta(y) = 0$ holds between the $n$ functions $y$, their Jacobian $R$ vanishes identically.'' Let us mention in passing that the relation $\Theta(y) = 0$, as a function of the quantities $y$, is by no means an identity, as is already clear from the way we arrived at it.

\Art{122}{122}{122. Proof of the theorem}\textit{Proof of the theorem.} To prove the theorem, then, let us imagine the variables $y_i$ replaced by their functions $f_i(x)$;
\Folio{129}the resulting relation in $x_i$ is then identically zero, and so are all its partial derivatives
\[
\frac{\partial \Theta}{\partial x_1} = 0, \quad \frac{\partial \Theta}{\partial x_2} = 0, \quad \cdots \frac{\partial \Theta}{\partial x_n} = 0.
\]
Since the quantities $x_i$ occur only in the functions $y_i$, these derivatives give rise to the $n$ relations:
\[
\begin{array}{@{}l@{}}
\dfrac{\partial \Theta}{\partial y_1} \cdot \dfrac{\partial y_1}{\partial x_1} + \dfrac{\partial \Theta}{\partial y_2} \cdot \dfrac{\partial y_2}{\partial x_1} + \cdots \dfrac{\partial \Theta}{\partial y_n} \cdot \dfrac{\partial y_n}{\partial x_1} = 0 \\[2ex]
\dfrac{\partial \Theta}{\partial y_1} \cdot \dfrac{\partial y_1}{\partial x_2} + \dfrac{\partial \Theta}{\partial y_2} \cdot \dfrac{\partial y_2}{\partial x_2} + \cdots \dfrac{\partial \Theta}{\partial y_n} \cdot \dfrac{\partial y_n}{\partial x_2} = 0 \\[9pt]
\hdotsfor{1} \\[9pt]
\dfrac{\partial \Theta}{\partial y_1} \cdot \dfrac{\partial y_1}{\partial x_n} + \dfrac{\partial \Theta}{\partial y_2} \cdot \dfrac{\partial y_2}{\partial x_n} + \cdots \dfrac{\partial \Theta}{\partial y_n} \cdot \dfrac{\partial y_n}{\partial x_n} = 0.
\end{array}
\]
We can regard these as $n$ homogeneous equations in the $n$ unknowns $\dfrac{\partial \Theta}{\partial y_k}$; the set of values that satisfies these equations is then given (by no.~\XR{97}) by
\[
R \cdot \frac{\partial \Theta}{\partial y_k} = 0.
\]
But the quantities $\dfrac{\partial \Theta}{\partial y_k}$ cannot all vanish—after all, for example, $\dfrac{\partial \Theta}{\partial y_1} = 1$ by relation (1)\footnote{Translator's note: The reference should be to (2), which defines \ensuremath{\Theta} as \ensuremath{y_1} minus a function independent of \ensuremath{y_1} and therefore gives \ensuremath{\partial\Theta/\partial y_1=1}.}—so the other factor must vanish; that is, in this case $R = 0$.

\Art{123}{123}{123. Converse}\textit{Converse.} Now if from the outset the Jacobian $R$ vanishes identically, it is always possible, by proceeding suitably, to eliminate all the quantities $x$ from the functions $y_i$; that is, in this case there is a relation $\Theta(y) = 0$.

To prove the theorem, we assume that it has already been shown to hold for $(n-1)$ functions of $(n-1)$ variables and need only show that it then also holds for $n$ functions of $n$ variables. For it is evident for one function $y$ of one variable $x$, since $\dfrac{\partial f}{\partial x} = 0$ gives $y = c$.

We distinguish two cases here, assuming first that with $R = 0$ not all the first-order minors vanish as well, so that, for example,
\[
\FolioM{130}A_{nn} = \begin{pmatrix} y_1 & y_2 & \cdots & y_{n-1} \\ x_1 & x_2 & \cdots & x_{n-1} \end{pmatrix} \gtrless 0.
\]
If we then use the product theorem established in no.~\XR{117}, since we can also write $A_{nn}$ as
\[
A_{nn} = \begin{pmatrix} y_1 & y_2 & \cdots & y_{n-1} & x_n \\ x_1 & x_2 & \cdots & x_{n-1} & x_n \end{pmatrix},
\]
the Jacobian $R$ is given by
\[
\begin{pmatrix} y_1 & y_2 & y_3 & \cdots & y_n \\ x_1 & x_2 & x_3 & \cdots & x_n \end{pmatrix}
= \begin{pmatrix} y_1 & y_2 & \cdots & y_{n-1} & x_n \\ x_1 & x_2 & \cdots & x_{n-1} & x_n \end{pmatrix}
\begin{pmatrix} y_1 & y_2 & y_3 & \cdots & y_{n-1} & y_n \\ y_1 & y_2 & \hdotsfor{2} & y_{n-1} & x_n \end{pmatrix}.
\]
Now the left-hand side is zero by hypothesis, but the first factor on the right is nonzero by hypothesis. The second factor must therefore vanish. But that factor is nothing other than the derivative of $y_n$ with respect to $x_n$, where, in keeping with the meaning of our notation, $y_n$ is to be taken as a function of
\[
y_1 y_2 \ldots y_{n-1} x_n.
\]
But if this derivative is to be
\[
\frac{\partial y_n}{\partial x_n} = 0,
\]
then $y_n$ can no longer depend on $x_n$; that is, $y_n$ is a function of the remaining quantities
\[
y_1 y_2 \ldots y_{n-1}
\]
alone, and so there must be a relation among the quantities $y_i$.

\Art{124}{124}{124. Second case}\textit{Second case.} Now suppose that, along with $R = 0$, all its first-order minors vanish as well, one of them being given by
\[
\begin{pmatrix} y_1 & y_2 & \cdots & y_{k-1} & y_{k+1} & \cdots & y_n \\ x_1 & x_2 & \hdotsfor{4} & x_{n-1} \end{pmatrix} = 0.
\]
But this expression is nothing other than a Jacobian of the $(n-1)$ functions $y_i$, which here are taken to depend on only $(n-1)$ of the variables $x_i$. Since by hypothesis our theorem holds in this case, there is a relation among the $n-1$ functions
\[
y_1 y_2 \ldots y_{k-1} y_{k+1} \ldots y_n,
\]
which of course may also contain the quantity $x_n$. We get $n$ such relations, depending on which quantity $y$
\Folio{131}we omit in the first row of the symbolic expression. They cannot all be identically the same, since each leaves out a different quantity $y$. At least two of the relations must therefore be of different kinds; let them be
\[ F_1 = 0 \quad \text{and} \quad F_2 = 0. \]
But if we eliminate the quantity $x_n$ from these two, we get a single relation $\Theta(y) = 0$, as claimed.

\Art{125}{125}{125. Example}\textit{Example.} If $n$ linear functions $y_i$ in $n$ unknowns are given,
\[ a_{i1} x_1 + a_{i2} x_2 + a_{i3} x_3 + \cdots a_{in} x_n = y_i, \]
then by no.~\XR{111}\footnote{Translator's note: With the linear functions written as above and the cofactors indexed by their entries, the two sums in this example should use \ensuremath{A_{1i},A_{2i},\ldots,A_{ni}}. Cramer's rule replaces the column of coefficients of \ensuremath{x_i}, namely \ensuremath{a_{1i},a_{2i},\ldots,a_{ni}}.}
\[ p_{n+1} x_i = p_i = y_1 A_{i1} + y_2 A_{i2} + \cdots y_n A_{in}. \]
Now $p_{n+1}$ is nothing other than the Jacobian of the given functions $y_i$; if it vanishes, the linear relation
\[ y_1 A_{i1} + y_2 A_{i2} + \cdots y_n A_{in} = 0 \]
holds among the given functions, and we know that in this case one of these functions $y_i$ is a consequence of the others.

\SecMark{The greatest common factor}\GSec{10}{The \Example{36}greatest common factor.}

\Art{126}{126}{126. Euclid's procedure for two integers a and b}\textit{Euclid's procedure for two integers $a$ and $b$.} Given two numbers $a$ and $b$, $a > b$, we can set ourselves the problem of finding their greatest common factor. Euclid's procedure for solving this problem consists simply in reducing it to easier problems. We divide $b$ into $a$ in the usual way and get, on the one hand, a quotient $q$ and, on the other, a \Example{60}remainder $b_1$, so that the relation
\[ a = bq + b_1 \]
holds. From this we see that every common factor—including the greatest—contained in $a$ and $b$ must also be contained in $b_1$, that is, we can also find it by looking for the greatest common factor of the two smaller numbers $b$ and $b_1$. If we proceed in the same way here and go on until we finally reach a remainder $b_\varrho$ beyond which none occurs, so that $b_{\varrho+1} = 0$, we get $\varrho$ division equations
\weq{I}{\FolioM{132}
\left\{\begin{array}{l}
a = bq + b_1 \\
b = b_1 q_1 + b_2 \\
b_1 = b_2 q_2 + b_3 \\
b_2 = b_3 q_3 + b_4 \\
\hdotsfor{1} \\
b_{\varrho-2} = b_{\varrho-1} q_{\varrho-1} + b_\varrho.
\end{array}\right.
}
In these equations the remainders $b_1 b_2 \ldots b_\varrho$ keep decreasing, and the last remainder $b_\varrho$ is the common factor of all those that precede it, and hence, in particular, of $a$ and $b$ as well. This procedure has also been called the continued fraction procedure.

\Art{127}{127}{127. Expressing the remainders b1 … bϱ as linear functions of a and b}\textit{Expressing the remainders $b_1 \ldots b_\varrho$ as linear functions of $a$ and $b$.} Algorithm (I), however, shows us that the quantities $b_1 b_2 b_3 \ldots b_\varrho$ can be expressed in the form:
\weq{II}{ b_\mu = A_\mu a + B_\mu b. }
The proof is a simple calculation. We have:\footnote{Translator's note: In formulas 3) and 4) one closing parenthesis is missing in the print; the inner expression is \ensuremath{(b-q_1(a-bq))} in both.}
\GTag{1)}{b_1 = a - bq = A_1 a + B_1 b,}
where
\begin{gather*}
A_1 = 1, \quad B_1 = -q;\\
b_2 = b - q_1(a - bq) = A_2 a + B_2 b, \tag*{2)}
\end{gather*}
where
\begin{gather*}
A_2 = -q_1, \quad B_2 = +(1 + qq_1);\\
b_3 = (a - bq) - q_2[(b - q_1(a - bq)] = A_3 a + B_3 b, \tag*{3)}
\end{gather*}
where
\begin{gather*}
A_3 = +(1 + q_1q_2), \quad B_3 = -(q + q_2 + qq_1q_2);\\
b_4 = [b - q_1(a - bq)] - q_3[(a - bq) - q_2(b - q_1(a - bq)] = A_4 a + B_4 b, \tag*{4)}
\end{gather*}
where
\[
\begin{aligned}
A_4 &= -(q_1 + q_3 + q_1q_2q_3),\\
B_4 &= +(1 + qq_1 + qq_3 + q_2q_3 + qq_1q_2q_3) \text{ and so on.}
\end{aligned}
\]
In general, then:
\[ b_\mu = A_\mu a + B_\mu b, \]
where the recurrence formulas for $A_\mu$ and $B_\mu$ are:
\[
\begin{aligned}
A_\mu &= A_{\mu-2} - q_{\mu-1} A_{\mu-1}\\
B_\mu &= B_{\mu-2} - q_{\mu-1} B_{\mu-1}.
\end{aligned}
\]
\Folio{133}From relation (II) we infer directly that every common factor of $a$ and $b$ is also a factor of the remainder $b_\mu$. If we imagine dividing relation (II) by that factor, so that $a$ and $b$ are relatively prime to one another, we can easily prove it directly with the help of two simple theorems about \Example{44}continued fractions. For if $\frac{\beta_\mu}{\alpha_\mu}$ are the \Example{51}convergents of the fraction $\frac{b}{a}$, then by familiar theorems:
\begin{gather*}
\frac{b}{a} = \frac{\beta_\mu b_{\mu-1} + \beta_{\mu-1} b_\mu}{\alpha_\mu b_{\mu-1} + \alpha_{\mu-1} b_\mu}; \tag{1}\\
\alpha_\mu \beta_{\mu-1} - \alpha_{\mu-1} \beta_\mu = (-1)^\mu. \tag{2}
\end{gather*}
If we subtract $\frac{\beta_\mu}{\alpha_\mu}$ from both sides of equation (1), a little rearrangement using relation (2) gives
\weq{III}{ (-1)^\mu \cdot b_\mu = -\beta_\mu a + \alpha_\mu b, }
a relation that agrees directly with (II), and from which we see that the coefficients $A_\mu$ and $B_\mu$ are nothing other than the numerator and denominator (in absolute value) of the $\mu^{\mathrm{th}}$ convergent of $\frac{b}{a}$.

\Art{128}{128}{128. Greatest common divisor of two functions f(x) and φ(x)}\textit{Greatest common divisor of two functions $f\GDeg{m}{x}$ and $\varphi\GDeg{n}{x}$.} To find the greatest common divisor of two functions $f\GDeg{m}{x}$ and $\varphi\GDeg{n}{x}$, we can proceed in exactly the same way as we did to find the divisor of two numbers. Let
\[
\left.\begin{aligned}
f\GDeg{m}{x} &= a_0 x^m + a_1 x^{m-1} + a_2 x^{m-2} + \cdots a_m \\
\varphi\GDeg{n}{x} &= b_0 x^n + b_1 x^{n-1} + b_2 x^{n-2} + \cdots b_n
\end{aligned}\right\} \quad m > n,
\]
where the index above the variable, here as in what follows, is always to indicate the degree in $x$ of the function in question, and $a_m$ and $b_n$ are nonzero. If we divide $f(x)$ by $\varphi(x)$, then divide $\varphi$ by the resulting remainder $f_1$, then $f_1$ by the next remainder $f_2$, and so on, we again get a series of division equations as before. But we shall call these quantities remainders only once the coefficient of the highest power of $x$ in them is the number 1, and we shall also regard all the coefficients $a_i$ and $b_i$ as variables for now; in that case
\Folio{134}each successive remainder is always one degree lower than the one before it.

Our division equations will therefore be:
\[
\begin{array}{@{}l@{}}
f\GDeg{m}{x} = q\GDeg{m-n}{x}\, \varphi\GDeg{n}{x} + c_1 f_1\GDeg{n-1}{x}\\[1ex]
\varphi\GDeg{n}{x} = q_1\GDeg{1}{x}\, f_1\GDeg{n-1}{x} + c_2 f_2\GDeg{n-2}{x}\\[1ex]
f_1\GDeg{n-1}{x} = q_2\GDeg{1}{x}\, f_2\GDeg{n-2}{x} + c_3 f_3\GDeg{n-3}{x}\\[1ex]
f_2\GDeg{n-2}{x} = q_3\GDeg{1}{x}\, f_3\GDeg{n-3}{x} + c_4 f_4\GDeg{n-4}{x}\\
\hdotsfor{1}\\[1ex]
f_{n-3}\GDeg{3}{x} = q_{n-2}\GDeg{1}{x}\, f_{n-2}\GDeg{2}{x} + c_{n-1} f_{n-1}\GDeg{1}{x}\\[1ex]
f_{n-2}\GDeg{2}{x} = q_{n-1}\GDeg{1}{x}\, f_{n-1}\GDeg{1}{x} + c_n f_n\GDeg{0}{x},
\end{array}
\]
where
\[ f_n\GDeg{0}{x} = 1, \]
and the constants $c_1 c_2 \ldots c_n$ arise from taking the coefficient of the highest power of each remainder to be 1. Now from these division equations we again want to express the remainders $f_1$ through $f_n$ in the form
\weq{I}{ f_\mu\GDeg{n-\mu}{x} = A_\mu\GDeg{\mu-1}{x}\, f\GDeg{m}{x} + B_\mu\GDeg{m-n+\mu-1}{x}\, \varphi\GDeg{n}{x}. }
We have:
\weq{1}{ f_1\GDeg{n-1}{x} = \frac{1}{c_1}\left\{ f\GDeg{m}{x} - q\GDeg{m-n}{x}\varphi\GDeg{n}{x} \right\} = A_1\GDeg{0}{x}\,f\GDeg{m}{x} + B_1\GDeg{m-n}{x}\,\varphi\GDeg{n}{x}, }
where\footnote{Translator's note: In the following formula the degree index above \ensuremath{B_1} should be \ensuremath{m-n}, not \ensuremath{n-m}. Multiplication by \ensuremath{-1/c_1} does not change the degree of the quotient \ensuremath{q(x)}.}
\begin{gather*}
A_1\GDeg{0}{x} = +\frac{1}{c_1}, \quad B_1\GDeg{n-m}{x} = -\frac{q\GDeg{m-n}{x}}{c_1};\\
\begin{aligned}
f_2\GDeg{n-2}{x} &= \frac{1}{c_2}\left\{ \varphi\GDeg{n}{x} - q_1\GDeg{1}{x}\left[ A_1\GDeg{0}{x}f\GDeg{m}{x} + B_1\GDeg{m-n}{x}\varphi\GDeg{n}{x} \right] \right\}\\
&= A_2\GDeg{1}{x}\,f\GDeg{m}{x} + B_2\GDeg{m-n+1}{x}\,\varphi\GDeg{n}{x},
\end{aligned} \tag{2}
\end{gather*}
where
\begin{gather*}
A_2\GDeg{1}{x} = -\frac{1}{c_1c_2}\cdot q_1\GDeg{1}{x}, \quad B_2\GDeg{m-n+1}{x} = +\frac{1}{c_1c_2}\left( c_1 + q\GDeg{m-n}{x}q_1\GDeg{1}{x} \right);\\
\begin{aligned}
f_3\GDeg{n-3}{x} &= \frac{1}{c_3}\left\{ f_1\GDeg{n-1}{x} - q_2\GDeg{1}{x}\left[ A_2\GDeg{1}{x}f\GDeg{m}{x} + B_2\GDeg{m-n+1}{x}\varphi\GDeg{n}{x} \right] \right\}\\
&= \frac{1}{c_3}\Bigl\{ A_1\GDeg{0}{x}f\GDeg{m}{x} + B_1\GDeg{m-n}{x}\varphi(x) - q_2\GDeg{1}{x}A_2\GDeg{1}{x}f\GDeg{m}{x}\\
&\qquad\quad - q_2\GDeg{1}{x}B_2\GDeg{m-n+1}{x}\varphi\GDeg{n}{x} \Bigr\} = A_3\GDeg{2}{x}f\GDeg{m}{x} + B_3\GDeg{m-n+2}{x}\varphi\GDeg{n}{x},
\end{aligned} \tag{3}
\end{gather*}
\Folio{135}where\footnote{Translator's note: In the formula for \ensuremath{B_3} below, its degree index should be \ensuremath{m-n+2}, since \ensuremath{q_2B_2} has that degree and \ensuremath{B_1} has lower degree. The index above \ensuremath{q} in the last term should be \ensuremath{m-n}, the degree of the initial quotient.}
\[
\begin{aligned}
A_3\GDeg{2}{x} &= \frac{1}{c_3}\left[ A_1\GDeg{0}{x} - q_2\GDeg{1}{x}A_2\GDeg{1}{x} \right] = +\frac{1}{c_1c_2c_3}\left[ c_2 + q_1\GDeg{1}{x}q_2\GDeg{1}{x} \right],\\
B_3\GDeg{2}{x} &= \frac{1}{c_3}\left[ B_1\GDeg{m-n}{x} - q_2\GDeg{1}{x}B_2\GDeg{m-n+1}{x} \right]\\
&= -\frac{1}{c_1c_2c_3}\left[ c_2q\GDeg{m-n}{x} + c_1q_2\GDeg{1}{x} + q\GDeg{n-m}{x}q_1\GDeg{1}{x}q_2\GDeg{1}{x} \right] \text{ and so on.}
\end{aligned}
\]
We see from this that the quantities $A_\mu(x)$ and $B_\mu(x)$ can again be given by recurrence formulas:
\[
\begin{aligned}
A_\mu\GDeg{\mu-1}{x} &= \frac{1}{c_\mu}\left\{ A_{\mu-2}\GDeg{\mu-3}{x} - q_{\mu-1}\GDeg{1}{x}A_{\mu-1}\GDeg{\mu-2}{x} \right\}\\
B_\mu\GDeg{m-n+\mu-1}{x} &= \frac{1}{c_\mu}\left\{ B_{\mu-2}\GDeg{m-n+\mu-3}{x} - q_{\mu-1}\GDeg{1}{x}B_{\mu-1}\GDeg{m-n+\mu-2}{x} \right\}.
\end{aligned}
\]
In particular, for the last remainder we get the expression
\weq{$n$}{f_n\GDeg{0}{x} = 1 = A_n\GDeg{n-1}{x}f\GDeg{m}{x} + B_n\GDeg{m-1}{x}\varphi\GDeg{n}{x}.}

\Art{129}{129}{129. The problems to be solved here}\textit{The problems to be solved here.} The right-hand side of equations (1) through ($n$), like the left, is always an integral function of the $x$; but considered as a function of the coefficients, it is in general a fractional function of them, as long as $a_i$ and $b_i$ are variables. If in the expression for $f_\mu\GDeg{n-\mu}{x}$ we denote the common denominator of the entire right-hand side by $D_{n-\mu}$, we can also write equation (I) in no.~\XR{128} as
\weq{II}{D_{n-\mu}f_\mu\GDeg{n-\mu}{x} = \overline{A}_\mu\GDeg{\mu-1}{x}f\GDeg{m}{x} + \overline{B}_\mu\GDeg{m-n+\mu-1}{x}\varphi\GDeg{n}{x},}
where $\overline{A}_\mu$ and $\overline{B}_\mu$ are now functions of the quantities $a$ and $b$ other than the earlier $A_\mu$ and $B_\mu$. But in this relation (II), not only $D_{n-\mu}f\GDeg{n-\mu}{x}$\footnote{Translator's note: The polynomial in this product should be \ensuremath{f_\mu\GDeg{n-\mu}{x}}. The denominator in (II) multiplies the remainder \ensuremath{f_\mu}, not the original function \ensuremath{f}.} but also $\overline{A}_\mu$, $\overline{B}_\mu$, $f(x)$, and $\varphi(x)$ are integral functions of the coefficients as well as of the variable. The denominator $D_{n-\mu}$ can vanish; in that case there is no remainder at all of degree $n-\mu$ in $x$;
\Folio{136}instead, after the remainder of degree $n-\mu+1$ comes a remainder of degree $n-\mu-1$, or of still lower degree, as we shall see in more detail shortly. If, on the other hand, the denominator satisfies $D_{n-\mu} \gtrless 0$, we can set ourselves the problem of finding the corresponding remainder $f_\mu$, or rather the product $D_\mu \cdot f_\mu$.\footnote{Translator's note: The product should read \ensuremath{D_{n-\mu}\cdot f_\mu}, since (II) of no.~\XR{129} pairs this denominator with the remainder of degree \ensuremath{n-\mu}.}

It may also happen that all the denominators, counting from the last, $D_0$, through the $\nu^{\mathrm{th}}$, $D_{n-\nu+1}$, vanish, but that $D_{n-\nu}$ does not; then, by what we have just said, all the remainders
\[
f_n, f_{n-1}\cdots f_{n-\nu+1}
\]
vanish as well. The first nonvanishing remainder is $f_{n-\nu}$, of degree $\nu$ in $x$, and it is necessarily the greatest common factor of $f\GDeg{m}{x}$ and $\varphi\GDeg{n}{x}$. From this we see that $\nu$ conditions are necessary\footnote{Translator's note: Counting from \ensuremath{D_0}, the \ensuremath{\nu}th vanishing denominator is \ensuremath{D_{\nu-1}}, not \ensuremath{D_{n-\nu+1}}; the next, nonvanishing one is \ensuremath{D_\nu}, not \ensuremath{D_{n-\nu}}. Indeed, the denominator paired with \ensuremath{f_{n-\nu}} is \ensuremath{D_{n-(n-\nu)}=D_\nu}. The displayed list of vanishing conditions should therefore end with \ensuremath{D_{\nu-1}=0}.},
\[
D_0 = 0, \quad D_1 = 0, \quad D_2 = 0 \cdots, \quad D_{n-\nu+1} = 0,
\]
for $f$ and $\varphi$ to have a common factor of degree $\nu$ in $x$, and this common factor is the last remainder that does not vanish.

We therefore have two problems to solve here: first, to state the conditions for a common factor of degree $\nu$ to exist; and second, to find the factor itself.

\Art{130}{130}{130. Computing D0}\textit{Computing $D_0$.} To get at the solution of the first problem, we begin by calculating
\[
D_0 = D_0f_n\GDeg{0}{x},
\]
using the identity
\weq{I}{1 = A_n\GDeg{n-1}{x}f\GDeg{m}{x} + B_n\GDeg{m-1}{x}\varphi\GDeg{n}{x}.}
Here we follow throughout the development in Noether's paper on the subject, published in Faà di Bruno's Einleitung zur Invariantentheorie, p. 58 (German translation by Walter. Teubner 1881). The functions $A_n$ and $B_n$, which we can write as functions of degrees $n-1$ and $m-1$, respectively, in the form
\[
\begin{aligned}
A_n &= p_0 x^{n-1} + p_1 x^{n-2} + \cdots + p_{n-1}\\
B_n &= q_0 x^{m-1} + q_1 x^{m-2} + \cdots + q_{n-1},
\end{aligned}
\]
are found by comparing coefficients in identity (I).\footnote{Translator's note: The last coefficient in the display for \ensuremath{B_n} should be \ensuremath{q_{m-1}}. The polynomial has degree \ensuremath{m-1}; with the coefficients indexed consecutively from \ensuremath{q_0}, the constant term is \ensuremath{q_{m-1}}, as the following list of unknowns also shows.} From it we get, for the $m+n$ unknowns
\[
p_0, p_1, \cdots p_{n-1}, \quad q_0, q_1 \cdots q_{m-1},
\]
the $m+n$ linear equations:
\weq{II}{\FolioM{137}
\left\{
\begin{array}{l}
0 = a_0 p_0 \GDots + b_0 q_0\\
0 = a_1 p_0 + a_0 p_1 \GDots + b_1 q_0 + b_0 q_1\\
0 = a_2 p_0 + a_1 p_1 + a_0 p_2 \GDots + b_2 q_0 + b_1 q_1 + b_2 q_2\\
\hdotsfor{1}\\
0 = a_n p_0 + a_{n-1} p_1 + \GDots\\
\hfill \cdots + b_n q_0 + b_{n-1} q_1 + b_{n-2} q_2\cdots + b_{n-m+1} q_{m-1}\\
0 = a_{n+1} p_0 + a_n p_1 + \GDots\\
\hfill {}+ b_n q_1 + b_{n-1} q_2 \cdots + b_{n-m+2} q_{m-1}\\
\hdotsfor{1}\\
0 = a_m p_0 + a_{m-1} p_1 + \cdots + a_{m-n+2} p_{n-2} + a_{m-n+1} p_{n-1}\\
\hfill {}+ b_n q_{m-n} + b_{n-1} q_{m-n+1}\cdots\\
0 = \hfill a_m p_1 + \cdots + a_{m-n+3} p_{n-2} + a_{m-n+2} p_{n-1}\\
\hfill {}+ b_n q_{m-n+1} + b_{n-1} q_{m-n+2}\cdots\\
\hdotsfor{1}\\
0 = \hfill a_m p_{n-2} + a_{m-1} p_{n-1}\\
\hfill {}+ b_n q_{m-2} + b_{n-1} q_{m-1}\\
1 = \hfill a_m p_{n-1}\\
\hfill {}+ b_n q_{m-1}.
\end{array}
\right.
}
If we solve these equations\footnote{Translator's note: In the third equation of (II), \ensuremath{b_2q_2} should read \ensuremath{b_0q_2}. In the coefficient of \ensuremath{x^{m+n-3}} in \ensuremath{B_n\varphi}, the subscripts of each \ensuremath{b_iq_j} must add to 2.} for $p_i$ and $q_i$, the values of $p_i$ and $q_i$ all have the denominator:
\[
D_0 = \begin{vmatrix}
a_0 & 0 & 0 & \ldots & b_0 & 0 & 0 & 0 & \ldots & 0\\
a_1 & a_0 & 0 & \ldots & b_1 & b_0 & 0 & 0 & \ldots & 0\\
a_2 & a_1 & a_0 & \ldots & b_2 & b_1 & b_0 & 0 & \ldots & 0\\
\hdotsfor{10}\\
\hdotsfor{4} & b_n & b_{n-1} & b_{n-2} & \hdotsfor{3}\\
\hdotsfor{4} & 0 & b_n & b_{n-1} & \hdotsfor{3}\\
a_m & a_{m-1} & a_{m-2} & \ldots & 0 & 0 & b_n & \hdotsfor{3}\\
0 & a_m & a_{m-1} & \ldots & 0 & 0 & 0 & \hdotsfor{3}\\
0 & 0 & a_m & \ldots & 0 & 0 & 0 & \hdotsfor{3}\\
\hdotsfor{9} & b_{n-1}\\
\hdotsfor{10}\\
0 & 0 & 0 & \ldots & a_m & 0 & 0 & \hdotsfor{2} & b_n
\end{vmatrix}.
\]
\Folio{138}Transposing this determinant gives\footnote{Translator's note: The unsubscripted \ensuremath{b} in the third displayed \ensuremath{b}-row should read \ensuremath{b_n}. This row shifts the preceding row one place to the right, leaving the last coefficient of \ensuremath{\varphi} unchanged.}
\[
D_0 = \begin{vmatrix}
a_0 & a_1 & a_2 & \ldots & a_m & 0 & 0 & \hdotsfor{2} & 0\\
0 & a_0 & a_1 & \hdotsfor{2} & a_m & 0 & \hdotsfor{2} & 0\\
0 & 0 & a_0 & \hdotsfor{6} & 0\\
\hdotsfor{10}\\
0 & \hdotsfor{3} & a_0 & a_1 & a_2 & a_3 & \ldots & a_m\\
b_0 & b_1 & b_2 & \hdotsfor{2} & b_n & 0 & 0 & \ldots & 0\\
0 & b_0 & b_1 & \hdotsfor{3} & b_n & 0 & \ldots & 0\\
0 & 0 & b_0 & \hdotsfor{4} & b & \ldots & 0\\
\hdotsfor{10}\\
0 & 0 & \hdotsfor{4} & b_0 & b_1 & \ldots & b_n
\end{vmatrix} = R_{f,\varphi}.
\]

\Art{131}{131}{131. Definition of the resultant of f(x) and φ(x)}\textit{Definition of the resultant of $f(x)$ and $\varphi(x)$.} In general this denominator cannot vanish if identity (I) in no.~\XR{130} holds, for otherwise the equations (II) in no.~\XR{130}, which follow from that identity, could not all hold at once (cf. no.~\XR{112}). We call this determinant $D_0$ ``the resultant'' of the two functions $f(x)$ and $\varphi(x)$ and denote it as such by $R_{f,\varphi}$. It is an integral function of the coefficients and is plainly homogeneous both in $a_i$ and in $b_i$, of degree $n$ in $a_i$ and of degree $m$ in $b_i$, as we can see by counting the rows of $D_0$ that contain elements $a_i$ and those that contain elements $b_i$.

If in identity (I) we replace all the coefficients $p$ and $q$ of $A_n$ and $B_n$ by the values that follow from the system (II) of linear equations in no.~\XR{130}, and multiply the identity by the denominator of all these coefficients, we get its other form:
\[
D_0 = \overline{A}_n\GDeg{n-1}{x}f\GDeg{m}{x} + \overline{B}_n\GDeg{m-1}{x}\varphi(x) = R_{f,\varphi}.
\]
We can also derive this identity directly from the determinant $R_{f,\varphi}$ itself if we think of multiplying its first column by $x^{n-m-1}$, its second by $x^{n-m-2}$, and so on, and adding them to the last column.\footnote{Translator's note: The first two multipliers should be \ensuremath{x^{m+n-1}} and \ensuremath{x^{m+n-2}}. In the determinant of size \ensuremath{m+n}, column \ensuremath{j} contributes with weight \ensuremath{x^{m+n-j}}; in particular, the new last entry of the first row is \ensuremath{x^{n-1}f(x)}.} We then get:\footnote{Translator's note: The second row in each block should begin \ensuremath{0,a_0,a_1,\ldots} and \ensuremath{0,b_0,b_1,\ldots}, respectively. Adding multiples of columns to the last column does not change any of these initial entries.}
\[
R_{f,\varphi} = \begin{vmatrix}
a_0 & a_1 & a_2 & \hdotsfor{2} & x^{n-1}\cdot f(x)\\
0 & a_1 & a_2 & \hdotsfor{2} & x^{n-2}\cdot f(x)\\
\hdotsfor{6}\\
0 & 0 & \hdotsfor{2} & a_{m-1}, & f(x)\\
b_0 & b_1 & b_2 & \hdotsfor{2} & x^{m-1}\,\varphi(x)\\
0 & b_1 & b_2 & \hdotsfor{2} & x^{m-2}\,\varphi(x)\\
\hdotsfor{6}\\
\hdotsfor{4} & b_{n-1}, & \varphi(x)
\end{vmatrix}.
\]
\Folio{139}If we expand this determinant by the last column, we get precisely\footnote{Translator's note: The degree marker on the second function should give \ensuremath{\varphi\GDeg{n}{x}}, not \ensuremath{\varphi\GDeg{m}{x}}. The function \ensuremath{\varphi} has degree \ensuremath{n}, as in the equivalent identity immediately below.}
\[
\begin{aligned}
R_{f,\varphi} = f\GDeg{m}{x}&\left\{\bar p_0 x^{n-1}+\bar p_1 x^{n-2}\cdots \bar p_{n-1}\right\}\\
&\qquad{}+ \varphi\GDeg{m}{x}\left\{\bar q_0 x^{m-1}+\bar q_1 x^{m-2}+\cdots \bar q_{m-1}\right\},
\end{aligned}
\]
or
\[
R_{f,\varphi} = \bar A_n\GDeg{n-1}{x}\,f\GDeg{m}{x} + \bar B_n\GDeg{m-1}{x}\cdot \varphi\GDeg{n}{x}.
\]
If the coefficients $a_i$ and $b_i$ are such that $D_0$ vanishes identically, this identity becomes
\[
0 = \bar A_n\GDeg{n-1}{x}\,f\GDeg{m}{x} + \bar B_n\GDeg{m-1}{x}\,\varphi\GDeg{n}{x}.
\]
The functions $f$ and $\varphi$ then have a common linear factor $f_{n-1}$, provided that—as we shall look into more closely in a moment—$D_1$ does not vanish.

\Art{132}{132}{132. Computing D1}\textit{Computing $D_1$.} Our next problem is to calculate the denominator $D_1$. For this we again use identity (I) in no.~\XR{128}, substituting $n-1$ for $\mu$; this gives
\weq{II}{f_{n-1}\GDeg{1}{x} = A_{n-1}\GDeg{n-2}{x}\,f\GDeg{m}{x} + B_{n-1}\GDeg{m-2}{x}\,\varphi\GDeg{n}{x} = x + r.}
We can take the functions $A_{n-1}$, $B_{n-1}$ in the form:
\[
\begin{aligned}
A_{n-1} &= p_0 x^{n-2} + p_1 x^{n-3}\cdots + p_{n-2}\\
B_{n-1} &= q_0 x^{m-2} + q_1 x^{m-3}\cdots + q_{m-2}.
\end{aligned}
\]
If we first compare the coefficients of $x^{m+n-2}$, $x^{m+n-3}\ldots$ down to $x^2$ on both sides, we get, for the $m+n-2$ unknowns
\[
p_0\ p_1\ p_2 \cdots p_{n-2},\ q_0,\ q_1 \cdots q_{m-2},
\]
$(m+n-3)$ homogeneous linear equations\footnote{Translator's note: In the second equation, \ensuremath{b_1q_1} should be \ensuremath{b_0q_1}, since \ensuremath{q_1x^{m-3}} multiplies the leading term of \ensuremath{\varphi} in the coefficient of \ensuremath{x^{m+n-3}}. In the rows beginning with \ensuremath{a_mp_0} and \ensuremath{a_mp_1}, the sums of the \ensuremath{q}-terms run through \ensuremath{b_2q_{m-2}} and \ensuremath{b_3q_{m-2}}, respectively. In the last equation, the three \ensuremath{q}-subscripts should be \ensuremath{m-4}, \ensuremath{m-3}, and \ensuremath{m-2}. These are the subscripts obtained by taking the indicated coefficients of \ensuremath{B_{n-1}\varphi} in (II).}:
\weq{I}{
\left\{\begin{array}{l}
a_0p_0 \hfill {}+ b_0q_0 = 0\\
a_1p_0 + a_0p_1 \hfill {}+ b_1q_0 + b_1q_1 = 0\\
a_2p_0 + a_1p_1 + a_0p_2 \hfill {}+ b_2q_0 + b_1q_1 + b_0q_2 = 0\\
\hdotsfor{1}\\
a_mp_0 + a_{m-1}p_1 + \cdots + a_{m-n+2}p_{n-2} + \GDots + b_{m-n+2}q_{n-2} = 0\\
a_mp_1 + \cdots + a_{m-n+3}p_{n-2} + \GDots + b_{m-n+3}q_{n-2} = 0\\
\hdotsfor{1}\\
a_mp_{n-4} + a_{m-1}p_{n-3} + a_{m-2}p_{n-2} + b_nq_{n-4} + b_{n-1}q_{n-3} + b_{n-2}q_{n-2} = 0.
\end{array}\right.
}
\Folio{140}To these we add the equation we get by comparing the coefficient of the first power of $x$ in identity (II), that is,\footnote{Translator's note: The last term in (2) should be \ensuremath{b_{n-1}q_{m-2}}: the coefficient of \ensuremath{x} in \ensuremath{\varphi} multiplies the constant term \ensuremath{q_{m-2}} of \ensuremath{B_{n-1}}.}
\weq{2}{1 = a_m\,p_{n-3} + a_{m-1}\,p_{n-2} + b_n\,q_{m-3} + b_{n-1}\,q_{n-2}.}
The two systems together give $(m+n-2)$ equations in $m+n-2$ unknowns $p_i$ and $q_i$; the unknowns therefore come out as fractions with the common denominator
\[
D_1 = \begin{vmatrix}
a_0 & a_1 & a_2 & \ldots & a_m & 0 & \hdotsfor{2} & 0\\
0 & a_0 & a_1 & \hdotsfor{2} & a_m & \hdotsfor{2} & 0\\
0 & 0 & a_0 & \hdotsfor{5} & 0\\
 & \hdotsfor{7} & a_m\\
0 & \hdotsfor{3} & a_0 & a_1 & a_2 & & a_{m-1}\\
b_0 & b_1 & b_2 & \ldots & b_n & 0 & 0 & \ldots & 0\\
0 & b_0 & b_1 & \hdotsfor{2} & b_n & 0 & \ldots & 0\\
0 & 0 & b_0 & \hdotsfor{3} & b_n & \ldots & 0\\
 & \hdotsfor{7} & \\
 & \hdotsfor{7} & b_n\\
0 & \hdotsfor{3} & b_0 & b_1\ b_2 & b_3 & \ldots & b_{n-1}
\end{vmatrix}.
\]
This is nothing other than a second-order subdeterminant of $D_0$; we get it from $D_0$ by dropping its last two columns as well as the last row of elements $a$ and the last row of elements $b$. The unknowns $p_i$ and $q_i$, if we denote the minors of the last column in $D_1$ by
\[
D_{10}\ D_{11} \ldots D_{1,n-2}\ \Delta_{10}\ \Delta_{11} \ldots \Delta_{1,m-2},
\]
are then given by
\[
p_i = \frac{D_{1i}}{D_1},\quad q_i = \frac{\Delta_{1i}}{D_1}.
\]
If we substitute these values into the equation that comes from comparing the coefficient of $x^0$ in identity (II), namely, into\footnote{Translator's note: In (3), \ensuremath{b_nq_{n-2}} should be \ensuremath{b_nq_{m-2}}, the product of the constant terms of \ensuremath{\varphi} and \ensuremath{B_{n-1}}.}
\weq{3}{r = a_m\,p_{n-2} + b_n\,q_{n-2},}
we also get the value of this quantity $r$, which shows that it can be determined in only one way. So the remainder $x + r = f_{n-1}\GDeg{1}{x}$ is uniquely determined.

\Folio{141}The determinant $D_1$ is the quantity whose vanishing expresses that there is no remainder of degree one in $x$. For if we substitute the values of $p_i$ and $q_i$ into the identity
\[
f_{n-1}\GDeg{1}{x} = x + r = A_{n-1}\GDeg{n-2}{x}\,f\GDeg{m}{x} + B_{n-1}\GDeg{m-2}{x}\,\varphi\GDeg{n}{x}
\]
and multiply by the common denominator $D_1$, we get\footnote{Translator's note: The multiplier of \ensuremath{\varphi\GDeg{n}{x}} should be \ensuremath{\bar B_{n-1}\GDeg{m-2}{x}}. Clearing the denominator replaces the coefficients of both multipliers by their numerators.}
\[
D_1 \cdot f_{n-1}\GDeg{1}{x} = \bar A_{n-1}\GDeg{n-2}{x}\,f\GDeg{m}{x} + B_{n-1}\GDeg{m-2}{x}\,\varphi\GDeg{n}{x},
\]
from which the assertion follows directly.

\Art{133}{133}{133. Computing fn-1(x)}\textit{Computing $f_{n-1}\GDeg{1}{x}$.} So if $D_0$ and $D_1$ vanish at the same time, the two functions $f(x)$ and $\varphi(x)$ have a common factor of degree two. If only $D_0$ vanishes, then, as already mentioned in no.~\XR{130},\footnote{Translator's note: Read no.~\XR{131}; it is said at the end of that article.} there is a common factor of degree one. To find it, we collect the expression on the right of identity (II) in no.~\XR{132} into two terms, one with the factor $x^1$ and the other with the factor $x^0$, thus writing this identity (II) in the form
\[
f_{(n-1)}\GDeg{1}{x} = M \cdot x^1 + N \cdot x^0,
\]
and now eliminate the quantities $p_i$ and $q_i$ from $M$ and $N$ by means of the relations
\[
p_i = \frac{D_{1i}}{D_1},\quad q_i = \frac{\Delta_{1i}}{D_1}.
\]

\Art{134}{134}{134. Computing D2}\textit{Computing $D_2$.} We start again from the identity
\weq{III}{f_{n-2}\GDeg{2}{x} = A_{n-2}\GDeg{n-3}{x}\,f\GDeg{m}{x} + B_{n-2}\GDeg{m-3}{x}\,\varphi\GDeg{n}{x} = x^2 + rx + s}
and first compare in it the coefficients of $x^{m+n-1}$, $x^{m+n-2}\ldots$ down to $x^3$,\footnote{Translator's note: The first two powers in this comparison should be \ensuremath{x^{m+n-3}} and \ensuremath{x^{m+n-4}}. Each product in (III) has degree at most \ensuremath{m+n-3}; counting from that power down through \ensuremath{x^3} gives the stated number of equations.} which gives us $(m+n-5)$ homogeneous linear equations in the $m+n-4$ unknowns
\[
p_0\ p_1\ p_2 \cdots p_{n-3},\ q_0\ q_1\ q_2 \cdots q_{m-3},
\]
namely, the equations\footnote{Translator's note: In the last equation of (1), it is the coefficient of \ensuremath{x^3} in (III) that must be set equal to zero. Its two contributions are \ensuremath{a_mp_{n-6}+a_{m-1}p_{n-5}+a_{m-2}p_{n-4}+a_{m-3}p_{n-3}} and \ensuremath{b_nq_{m-6}+b_{n-1}q_{m-5}+b_{n-2}q_{m-4}+b_{n-3}q_{m-3}}. Terms with subscripts outside their ranges are omitted.}
\weq{1}{
\left\{\begin{array}{@{}l@{}l@{}}
0 = a_0p_0 & {}+ b_0q_0\\
0 = a_1p_0 + p_1a_0 & {}+ b_1q_0 + b_0q_1\\
0 = a_2p_0 + a_1p_1 + a_0p_2 & {}+ b_2q_0 + b_1q_1 + b_0q_2\\
\hdotsfor{2}\\
0 = a_mp_{n-5} + a_{m-1}p_{n-4} + a_{m-2}p_{n-3} & {}+ b_nq_{n-5} + b_{n-1}q_{n-4} + b_{n-2}q_{n-3}.
\end{array}\right.
}
To these we next add the equation that comes from comparing the coefficients of $x^2$, namely\footnote{Translator's note: The right-hand side of (2) should be \ensuremath{a_mp_{n-5}+a_{m-1}p_{n-4}+a_{m-2}p_{n-3}} plus \ensuremath{b_nq_{m-5}+b_{n-1}q_{m-4}+b_{n-2}q_{m-3}}. These are the terms of the coefficient of \ensuremath{x^2} in (III), omitting terms with subscripts outside their ranges.},
\weq{2}{1 = a_m\,p_{n-4} + a_{m-1}\,p_{n-3} + b_n\,q_{n-4} + b_{n-1}\,q_{n-3}.}
\Folio{142}The two systems together give the number of equations needed to calculate the quantities $p_i$ and $q_i$. The common denominator of all the values $p_i$ and $q_i$ is the determinant of system (1)\footnote{Translator's note: This should read ``of the combined system (1), (2).'' System (1) alone has one fewer equation than unknowns; (2) supplies the last column of the displayed, transposed coefficient matrix.}, namely,
\[
D_2 = \begin{vmatrix}
a_0 & a_1 & a_2 & \ldots & a_m & 0 & 0\ \ldots & 0\\
 & a_0 & a_1 & \hdotsfor{2} & a_m & \hdotsfor{2}\\
\hdotsfor{8}\\
 & & & & a_0 & a_1 & \ldots & a_{m-2}\\
b_0 & b_1 & b_2 & \ldots & b_n & 0 & \ldots & 0\\
 & b_0 & b_1 & \hdotsfor{2} & b_n & \hdotsfor{2}\\
\hdotsfor{8}\\
 & & & & b_0 & b_1 & \ldots & b_{n-2}
\end{vmatrix},
\]
a fourth-order minor of $D_0$, which we get by dropping, on the one hand, the last four columns and, on the other, the last pair of rows with elements $a$ and the last pair with elements $b$.

\Art{135}{135}{135. Computing fn-2(x)}\textit{Computing $f_{n-2}\GDeg{2}{x}$.} If we substitute the values of $p_i$ and $q_i$ calculated as functions of $a_i$ and $b_i$ into the equations we get by comparing the second, first, and zeroth powers of $x$ in identity (III), this uniquely determines the coefficients $r$ and $s$, and thus the whole remainder $f_{n-2}\GDeg{2}{x}$. We get the same result by collecting the right-hand side of identity (III) in no.~\XR{134} into three terms, of the form
\[
f_{n-2}\GDeg{2}{x} = Ax^2 + Bx + C,
\]
and eliminating the quantities $p_i$ and $q_i$ from the coefficients $A$, $B$, and $C$. The right-hand side then has the denominator $D_2$ throughout, so that after multiplying by it we get the equation
\[
D_2 \cdot f_{n-2}\GDeg{2}{x} = \bar A x^2 + \bar B x + \bar C,
\]
from which we see that when $D_2 = 0$ no remainder of degree two in $x$ occurs either.

So if the remainders $D_0$, $D_1$, and $D_2$ vanish\footnote{Translator's note: ``Remainders'' here should read ``determinants.'' The quantities denoted by \ensuremath{D_0}, \ensuremath{D_1}, and \ensuremath{D_2} are the determinants whose vanishing is tested, not the polynomial remainders.} but $D_3$ is nonzero, then $f(x)$ and $\varphi(x)$ have a factor of degree three in $x$ in common.

\Art{136}{136}{136. Generalization}\textit{Generalization.} From the developments so far it is easy to see how to proceed now to find the remainder of degree $\varrho$ in $x$. In the identity
\[
f_{n-\varrho}\GDeg{\varrho}{x} = A_{n-\varrho}\GDeg{n-\varrho-1}{x}\,f\GDeg{m}{x} + B_{n-\varrho}\GDeg{m-\varrho-1}{x}\,\varphi\GDeg{n}{x}
\]
\Folio{143}we compare the coefficients of the $(m+n-\varrho-1)^{\mathrm{th}}$ through the $\varrho^{\mathrm{th}}$ power of $x$;\footnote{Translator's note: The first comparison should stop at the power with exponent \ensuremath{\varrho+1}, not \ensuremath{\varrho}. The coefficient of the power with exponent \ensuremath{\varrho} supplies the separate normalization equation mentioned next.} that gives a first system of equations. To it we add the equation that comes from comparing the $\varrho^{\mathrm{th}}$ power of $x$ itself, making $m+n-2\varrho$ equations in $m+n-2\varrho$ unknowns, which we can thus calculate from them. Their common denominator is $D_\varrho$, and the remainder of degree $\varrho$ comes from the identity when we substitute the values of $p_i$ and $q_i$ into it. If all the determinants $D_0, D_1 \ldots D_\varrho$ vanish but $D_{\varrho+1}$ does not, there is no remainder of degree lower than the $(\varrho+1)^{\mathrm{th}}$, and the two functions $f$ and $\varphi$ have a common factor of the $(\varrho+1)^{\mathrm{th}}$ degree in $x$. In particular, as we have seen, $D_0 = 0$ is the necessary and sufficient condition for the two functions to have any linear factor in common.

\Art{137}{137}{137. Example}\textit{Example.} Let there be given
\[
\begin{aligned}
f_x &= a_0x^4+a_1x^3+a_2x^2+a_3x+a_4,\\
\varphi_x &= b_0x^3+b_1x^2+b_2x\hphantom{{}^2}+b_3.
\end{aligned}
\]

We first determine $D_0$ from the identity:
\[
\begin{array}{l}
1 = (p_0x^2+p_1x+p_2)(a_0x^4+a_1x^3+a_2x^2+a_3x+a_4) \\
\hphantom{1} + (q_0x^3+q_1x^2+q_2x+q_3)(b_0x^3+b_1x^2+b_2x+b_3).
\end{array}
\]
Comparing coefficients gives:
\weq{1}{
\left.\begin{array}{@{}l@{}l@{}l@{}l@{}l@{}l@{}l@{}}
0 = a_0p_0 & & & {}+ b_0q_0\\
0 = a_1p_0 & {}+ a_0p_1 & & {}+ b_1q_0 & {}+ b_0q_1\\
0 = a_2p_0 & {}+ a_1p_1 & {}+ a_0p_2 & {}+ b_2q_0 & {}+ b_1q_1 & {}+ b_0q_2\\
0 = a_3p_0 & {}+ a_2p_1 & {}+ a_1p_2 & {}+ b_3q_0 & {}+ b_2q_1 & {}+ b_1q_2 & {}+ b_0q_3\\
0 = a_4p_0 & {}+ a_3p_1 & {}+ a_2p_2 & {}+ & {}+ b_3q_1 & {}+ b_2q_2 & {}+ b_1q_3\\
0 = & {}+ a_4p_1 & {}+ a_3p_2 & {}+ & & {}+ b_3q_2 & {}+ b_2q_3\\
1 = & & {}+ a_4p_2 & {}+ & & & {}+ b_3q_3
\end{array}\right\}.}

When we transpose the determinant of the system, we get:
\[
D_0 =
\begin{vmatrix}
a_0 & a_1 & a_2 & a_3 & a_4 & 0 & 0 \\
0 & a_0 & a_1 & a_2 & a_3 & a_4 & 0 \\
0 & 0 & a_0 & a_1 & a_2 & a_3 & a_4 \\
b_0 & b_1 & b_2 & b_3 & 0 & 0 & 0 \\
0 & b_0 & b_1 & b_2 & b_3 & 0 & 0 \\
0 & 0 & b_0 & b_1 & b_2 & b_3 & 0 \\
0 & 0 & 0 & b_0 & b_1 & b_2 & b_3
\end{vmatrix}.
\]
\Folio{144}Its vanishing expresses that $f$ and $\varphi$ have a common linear factor.

If we next find $D_1$ from the identity\footnote{Translator's note: The constant terms printed as \ensuremath{a^4} and \ensuremath{b_4} should read \ensuremath{a_4} and \ensuremath{b_3}, respectively, as in the two polynomials given at the start of the example.}
\[
\begin{array}{l}
x+r = (p_0x+p_1)(a_0x^4+a_1x^3+a_2x^2+a_3x+a^4) \\
\hphantom{x+r} + (q_0x^2+q_1x+q_2)(b_0x^3+b_1x^2+b_2x+b_4) \end{array}
\]
by first comparing the coefficients of the powers $x^5, x^4, x^3, x^2, x$, we get:
\weq{1}{
\left.\begin{array}{@{}l@{}l@{}l@{}l@{}l@{}}
0 = a_0p_0 & & {}+ b_0q_0 & {}+\\
0 = a_1p_0 & {}+ a_0p_1 & {}+ b_1q_0 & {}+ b_0q_1\\
0 = a_2p_0 & {}+ a_1p_1 & {}+ b_2q_0 & {}+ b_1q_1 & {}+ b_0q_2\\
0 = a_3p_0 & {}+ a_2p_1 & {}+ b_3q_0 & {}+ b_2q_1 & {}+ b_1q_2\\
1 = a_4p_0 & {}+ a_3p_1 & & {}+ b_3q_1 & {}+ b_2q_2
\end{array}\right\}.}
The determinant of the system is\footnote{Translator's note: The entry \ensuremath{b_4} in row 3, column 5 of \ensuremath{D_1} should be \ensuremath{0}. The cubic has no such coefficient; the corresponding entry of \ensuremath{D_0} is zero, and \ensuremath{q_0} does not occur in the last equation of the system.}:
\[
D_1 =
\begin{vmatrix}
a_0 & a_1 & a_2 & a_3 & a_4 \\
0 & a_0 & a_1 & a_2 & a_3 \\
b_0 & b_1 & b_2 & b_3 & b_4 \\
0 & b_0 & b_1 & b_2 & b_3 \\
0 & 0 & b_0 & b_1 & b_2
\end{vmatrix}.
\]
So it does indeed come from $D_0$ by dropping the last two columns as well as the last row of elements $a$ and the last row of elements $b$.

In the same way we finally get $D_2$ from the identity\footnote{Translator's note: The multiplier \ensuremath{p_0x} should be \ensuremath{p_0}. The multiplier of the quartic in (III) has degree at most zero in this example, and a constant multiplier gives the system displayed below.}
\[
\begin{array}{l}
x^2+rx+s = p_0x\cdot(a_0x^4+a_1x^3+a_2x^2+a_3x+a_4) \\
\hphantom{x^2+rx+s} + (q_0x+q_1)(b_0x^3+b_1x^2+b_2x+b_3)
\end{array}
\]
by solving the system of equations
\weq{1}{
\left\{\begin{array}{@{}l@{}}
0 = a_0p_0+b_0q_0\\
0 = a_1p_0+b_1q_0+b_0q_1\\
1 = a_2p_0+b_2q_0+b_1q_1
\end{array}\right.}
for $p_i$ and $q_i$. The denominator of all the values $p_i$ and $q_i$ is
\[
D_2 =
\begin{vmatrix}
a_0 & a_1 & a_2 \\
b_0 & b_1 & b_2 \\
0 & b_0 & b_1
\end{vmatrix},
\]
a fourth-order minor of the determinant $D_0$. The values of $p_i$ and $q_i$ are:
\[
\FolioM{145}D_2p_0 =
\begin{vmatrix}
0 & b_0 & 0 \\
0 & b_1 & 0 \\
1 & b_2 & b_1
\end{vmatrix}, \quad
D_2q_0 =
\begin{vmatrix}
a_0 & 0 & 0 \\
a_1 & 0 & b_0 \\
a_2 & 1 & b_1
\end{vmatrix}, \quad
D_2q_1 =
\begin{vmatrix}
a_0 & b_0 & 0 \\
a_1 & b_1 & 0 \\
a_2 & b_2 & 0
\end{vmatrix}.
\]
If we substitute these values\footnote{Translator's note: In the determinant for \ensuremath{D_2p_0}, the entry in row 2, column 3 should be \ensuremath{b_0}; the column for \ensuremath{q_1} is unchanged there. In the determinant for \ensuremath{D_2q_1}, the entry in row 3, column 3 should be \ensuremath{1}, since the replacement column is the right-hand side of the system, with entries \ensuremath{0,0,1}.} in the equations
\[
\begin{aligned}
r &= a_3p_0+b_3q_0+b_2q_1\\
s &= a_4p_0+b_3q_1,
\end{aligned}
\]
we get the coefficients of the quadratic remainder expressed in terms of the coefficients of the given functions $f$ and $\varphi$.

\SecMark{Properties of the resultant Rf,φ}\GSec{11}{Properties of the resultant $R_{f,\varphi}$.}

\Art{138}{138}{138. How we shall find these properties}\textit{How we shall find these properties.} From the developments of the preceding section we have the resultant of two functions
\[
\left.
\begin{array}{l}
f\GDeg{m}{x} = a_0x^m+a_1x^{m-1}\ldots+a_m \\
\varphi\GDeg{n}{x} = b_0x^n\hphantom{{}^{'}}+b_1x^{n-1}\ldots+b_n
\end{array}
\right\} \quad m>n
\]
in the form of a determinant of order $m+n$, namely:
\[
R_{f,\varphi} =
\begin{vmatrix}
a_0 & a_1 & a_2 & \ldots & a_m & 0 & \ldots & 0 \\
0 & a_0 & a_1 & \hdotsfor{2} & a_m & \ldots & 0 \\
\hdotsfor{8} \\
0 & \hdotsfor{3} & a_0 & a_1 & \ldots & a_m \\
b_0 & b_1 & b_2 & \ldots & b_n & 0 & \ldots & 0 \\
0 & b_0 & b_1 & \hdotsfor{2} & b_n & \ldots & 0 \\
\hdotsfor{8} \\
0 & \hdotsfor{3} & b_0 & b_1 & \ldots & b_n
\end{vmatrix}.
\]
It is precisely this fact that lets us derive many of its properties simply by transforming the determinant suitably without changing its value. If we then look at the transformed determinant as the resultant of other functions with the corresponding coefficients, we can read off the properties directly. These transformations are of two kinds: first, mere interchanges of rows or columns, and second, adding rows or columns, thought of as multiplied by certain quantities, to other rows or columns.

\NextFolio{146}\Art{139}{139}{139. Interchanging the last m rows with the first n}\textit{Interchanging the last $m$ rows with the first $n$.} If we move the rows with indices $n+1, n+2, \cdots n+m$ to the first positions in the determinant $R_{f,\varphi}$ and append the first $m$ rows\footnote{Translator's note: ``The first \ensuremath{m} rows'' should read ``the first \ensuremath{n} rows.'' The rows moved to the front are the last \ensuremath{m}, leaving the original first \ensuremath{n} to be appended.} to what is now the last row, we get
\[
\begin{vmatrix}
b_0 & b_1 & b_2 & \ldots & b_n & 0 & \ldots & 0 \\
0 & b_0 & b_1 & \hdotsfor{2} & b_n & \ldots & 0 \\
\hdotsfor{8} \\
0 & \hdotsfor{3} & b_0 & b_1 & \ldots & b_n \\
a_0 & a_1 & a_2 & \ldots & a_m & 0 & \ldots & 0 \\
0 & a_0 & a_1 & \hdotsfor{2} & a_m & \ldots & 0 \\
\hdotsfor{8} \\
0 & \hdotsfor{3} & a_0 & a_1 & \ldots & a_m
\end{vmatrix}.
\]
The first indices in the diagonal term give the permutation
\[
(n+1, n+2 \ldots n+m, 1\,2\,3 \ldots n).
\]
Each of the first $m$ numbers forms derangements with the $n$ that follow, so there are $n\cdot m$ of them in all. We therefore have the relation
\[
R_{f,\varphi} = (-1)^{n\cdot m} R_{\varphi,f}.
\]

\Art{140}{140}{140. Transposition of the resultant}\textit{Transposition of the resultant.} If we transpose the resultant twice, first by folding it over along the second diagonal, and then by folding the resulting new matrix over along its first diagonal, we get a matrix in which the elements occur in exactly the reverse order, namely,
\[
R =
\begin{vmatrix}
b_n & b_{n-1} & b_{n-2} & \ldots & b_0 & 0 & \ldots & 0 \\
0 & b_n & b_{n-1} & \hdotsfor{2} & b_0 & \ldots & 0 \\
\hdotsfor{8} \\
0 & \hdotsfor{3} & b_n & b_{n-1} & \ldots & b_0 \\
a_m & a_{m-1} & \hdotsfor{2} & a_0 & \hdotsfor{2} & 0 \\
0 & a_m & \hdotsfor{3} & a_0 & \hdotsfor{2} \\
\hdotsfor{8} \\
0 & \hdotsfor{3} & a_m & \hdotsfor{2} & a_0
\end{vmatrix}.
\]
Since transposition does not change the sign of a determinant, we have
\weq{I}{R = R_{f,\varphi}.}
But this determinant is nothing other than the resultant of the equations
\[
\FolioM{147}\begin{aligned}
b_n x^n + b_{n-1}x^{n-1} + \cdots + b_0 &= x^n \cdot \varphi\left(\frac{1}{x}\right)\\
a_m x^m + a_{m-1}x^{m-1} + \cdots + a_0 &= x^m \cdot f\left(\frac{1}{x}\right).
\end{aligned}
\]
Relation (I) therefore gives the theorem:
\[ R_{f,\varphi} = R_{x^n\varphi\left(\frac{1}{x}\right),\ x^mf\left(\frac{1}{x}\right)} . \]

\Art{141}{141}{141. The resultant of f(λ x) and φ(λ x)}\textit{The resultant of $f(\lambda x)$ and $\varphi(\lambda x)$.} If in the functions $f(x)$ and $\varphi(x)$ we replace the variable $x$ by $\lambda \cdot x$, we get
\weq{I}{
\begin{cases}
f(\lambda x) = a_0\lambda^m x^m + a_1\lambda^{m-1}x^{m-1} + \cdots \lambda^0 a_m \\
\varphi(\lambda x) = b_0\lambda^n x^n + b_1\lambda^{n-1}x^{n-1} + \cdots \lambda^0 b_n.
\end{cases}
}

We get the same result if, in $f(x)$ and $\varphi(x)$, we replace $a_0$ by $\lambda^m a_0$, $a_1$ by $\lambda^{m-1}a_1 \ldots$ and so on, $b_0$ by $\lambda^n b_0$, $b_1$ by $\lambda^{n-1} b_1$ and so on. So the resultant of the functions $f(\lambda x)$ and $\varphi(\lambda x)$ follows from the resultant of $f(x)$ and $\varphi(x)$ by substituting these values for $a_i$ and $b_i$, that is,\footnote{Translator's note: In the second row, \ensuremath{\lambda^{m-1}a_2} should be \ensuremath{\lambda^{m-1}a_1}: this row is the first row shifted one place to the right. The last entry \ensuremath{\lambda_0 b_n} should be \ensuremath{\lambda^0 b_n}, since the constant term of \ensuremath{\varphi} is unchanged.}
\[
R_{f(\lambda x),\ \varphi(\lambda x)} =
\begin{vmatrix}
\lambda^m a_0 & \lambda^{m-1}a_1 & \lambda^{m-2}a_2 & \hdotsfor{3} & 0 \\
0 & \lambda^m a_0 & \lambda^{m-1}a_2 & \hdotsfor{3} & 0 \\
\hdotsfor{7} \\
0 & 0 & \ldots & \lambda^m a_0 & \hdotsfor{2} & \lambda^0 a_m \\
\lambda^n b_0 & \lambda^{n-1}b_1 & \ldots & \lambda^0 b_n & 0 & \ldots & 0 \\
0 & \lambda^n b_0 & \lambda^{n-1}b_1 & \hdotsfor{3} & 0 \\
\hdotsfor{7} \\
0 & \hdotsfor{2} & \lambda^n b_0 & \hdotsfor{2} & \lambda_0 b_n
\end{vmatrix}.
\]

But we get exactly the same resultant by multiplying in $R_{f,\varphi}$ the first column by $\lambda^{m+n-1}$, the second by $\lambda^{m+n-2}$, and the last by $\lambda^0$, giving a factor of $\lambda^{\frac{(m+n)(m+n-1)}{2}}$ in all, and then dividing the first row by $\lambda^{n-1}$, the second by $\lambda^{n-2}\ldots$, the $n^{\mathrm{th}}$ by $\lambda^0$, the $(n+1)^{\mathrm{st}}$ by $\lambda^{m-1}\ldots$, and the $(n+m)^{\mathrm{th}}$ by $\lambda^0$, giving a divisor of $\lambda^{\frac{n(n-1)}{2}+\frac{m(m-1)}{2}}$ in all. The factor that $R_{f,\varphi}$ ends up with is thus $\lambda^{m\cdot n}$, so we arrive at the result:
\[ R_{f(\lambda x),\ \varphi(\lambda x)} = \lambda^{m\cdot n} R_{f,\varphi}. \]
From this we see, first, that every term of the resultant $R_{f,\varphi}$ must be such that it acquires the factor $\lambda^{m\cdot n}$ when we substitute $a_0\lambda^m$, $a_1\lambda^{m-1}\ldots$,
\Folio{148}$a_m\lambda^0$, $b_0\lambda^n$, $b_1\lambda^{n-1}\ldots$, $b_n\lambda^0$ for $a_0a_1\ldots a_m$, $b_0b_1\ldots b_n$. By symmetry the same holds when we substitute $a_0\lambda^0$, $a_1\lambda^1\ldots a_m\lambda^m$, $b_0\lambda^0$, $b_1\lambda^1\ldots b_n\lambda^n$ for $a_0a_1\ldots a_m$, $b_0b_1\ldots b_n$. Accordingly, every term of the resultant has the property that the sum of all the indices of the coefficients $a_i$ and $b_i$ occurring in it—each index $i$ counted as many times as the corresponding exponent of $a_i$ or $b_i$ indicates—is a constant number, namely, equal to $m\cdot n$. We call this number $m\cdot n$ the \Example{34}weight of the resultant, and say that the resultant is an \Example{43}isobaric function of the coefficients of $f(x)$ and $\varphi(x)$.

\Art{142}{142}{142. Points of intersection of two curves of the mth and nth orders}\textit{Points of intersection of two curves of the $m^{\mathrm{th}}$ and $n^{\mathrm{th}}$ orders.} We can use the property of the resultant of being an isobaric function to find, in a simple way, how many points of intersection two algebraic curves have. For if, corresponding to the factors $\lambda^0$, $\lambda^1$, $\lambda^2\ldots$ and so on, we think of the quantities $a_0$ and $b_0$ as functions of degree zero in $\xi$ and $\eta$, the quantities $a_1$ and $b_1$ as homogeneous functions of degree one, and in general the quantities $a_\varrho$ and $b_\varrho$ as homogeneous functions of the $\varrho^{\mathrm{th}}$ degree in $\xi$ and $\eta$, then every term of the resultant is a homogeneous function of the $m\cdot n^{\mathrm{th}}$ degree in these two variables, as its weight $m\cdot n$ shows.

Now if $f\GDeg{m}{xy} = 0$ and $\varphi\GDeg{n}{xy} = 0$ are two equations which, when written in homogeneous form and arranged in powers of $x_1$, take the form\footnote{Translator's note: In the second equation, \ensuremath{b_2x_2^{n-2}} should be \ensuremath{b_2x_1^{n-2}}. The displayed powers are powers of \ensuremath{x_1}; the dependence on \ensuremath{x_2} and \ensuremath{x_3} is in the coefficients.}
\[
\begin{aligned}
f\GDeg{m}{x_1x_2x_3} &= a_0x_1^m + a_1x_1^{m-1} + a_2x_1^{m-2}\ldots + a_m = 0\\
\varphi\GDeg{n}{x_1x_2x_3} &= b_0x_1^n + b_1x_1^{n-1} + b_2x_2^{n-2}\ldots + b_n = 0,
\end{aligned}
\]
then the coefficients $a_0$, $b_0$; $a_1$, $b_1$; $a_2$, $b_2$ and so on are just such homogeneous functions of $x_2$ and $x_3$, of the $0^{\mathrm{th}}$, $1^{\mathrm{st}}$, $2^{\mathrm{nd}}$ degree, and so on, in that order. Thus if we form the resultant $R_{f,\varphi}$ with respect to $x_1$, we get a homogeneous integral function of $x_2$ and $x_3$, which, by what came before, is of degree $m\cdot n$. If, then, we interpret $f$ and $\varphi$ geometrically as equations of curves, we have the theorem: Two curves, one of the $m^{\mathrm{th}}$ order and the other of the $n^{\mathrm{th}}$ order, have $m\cdot n$ points of intersection in common\GNote{This theorem was derived here by rational means. We do not yet have a comparable rational method for showing that three surfaces of the $m^{\mathrm{th}}$, $p^{\mathrm{th}}$, and $q^{\mathrm{th}}$ degrees intersect in $mpq$ points.}.

\Art{143}{143}{143. The resultant as a Jacobian}\textit{The resultant as a Jacobian.} A further series of properties of the resultant comes to light if we look at it in a way first introduced by Sylvester
\Folio{149}for this purpose. If we form in turn from the functions $f(x)$ and $\varphi(x)$ the functions
\[
\begin{array}{@{}l@{}}
x^0\cdot f,\quad x^1\cdot f,\quad x^2\cdot f,\quad x^3\cdot f \ldots x^{n-1}\cdot f\\[0.5ex]
x^0\cdot \varphi,\quad x^1\cdot \varphi,\quad x^2\cdot \varphi,\quad x^3\cdot \varphi \ldots x^{m-1}\cdot \varphi,
\end{array}
\]
we can imagine replacing the powers $x^k$ in them by $\xi_k$, which gives us $m+n$ linear functions of the $m+n$ quantities
\[ \xi_0,\ \xi_1,\ \xi_2 \ldots \xi_k \ldots \xi_{n+m-1}. \]
The partial derivatives with respect to these $m+n$ quantities are precisely the coefficients of the functions $f$ and $\varphi$, and so
\[
R_{f,\varphi} =
\begin{vmatrix}
\dfrac{\partial(x^{n-1}f)}{\partial\xi_{n+m-1}}, & \dfrac{\partial(x^{n-1}f)}{\partial\xi_{n+m-2}}, & \dfrac{\partial(x^{n-1}f)}{\partial\xi_{n+m-3}} & \ldots & \dfrac{\partial(x^{n-1}f)}{\partial\xi_0} \\[2.5ex]
\dfrac{\partial(x^{n-2}f)}{\partial\xi_{n+m-1}}, & \dfrac{\partial(x^{n-2}f)}{\partial\xi_{n+m-2}} & \hdotsfor{2} & \dfrac{\partial(x^{n-2}f)}{\partial\xi_0} \\[2ex]
\hdotsfor{5} \\[9pt]
\dfrac{\partial(x^{m-1}\varphi)}{\partial\xi_{n+m-1}}, & \dfrac{\partial(x^{m-1}\varphi)}{\partial\xi_{n+m-2}}, & \dfrac{\partial(x^{m-1}\varphi)}{\partial\xi_{n+m-3}} & \ldots & \dfrac{\partial(x^{m-1}\varphi)}{\partial\xi_0} \\[2.5ex]
\dfrac{\partial(x^{m-2}\varphi)}{\partial\xi_{n+m-1}} & \hdotsfor{4} \\[2ex]
\hdotsfor{5} \\[9pt]
\dfrac{\partial(x^0\varphi)}{\partial\xi_{n+m-1}}, & \dfrac{\partial(x^0\varphi)}{\partial\xi_{n+m-2}}, & \dfrac{\partial(x^0\varphi)}{\partial\xi_{n+m-3}} & \ldots & \dfrac{\partial(x^0\varphi)}{\partial\xi_0}
\end{vmatrix}.
\]
In this sense, then, we can also write more briefly:
\[
R_{f,\varphi} =
\left(
\begin{array}{@{}lllllll@{}}
x^{n-1}f, & x^{n-2}f & \ldots & x^0f, & x^{m-1}\varphi, & x^{m-2}\varphi & \ldots\ x^0\varphi \\
x^{n+m-1}, & x^{n+m-2} & \ldots & x^n, & x^{n-1} & \multicolumn{2}{l}{\ldots\ldots\ x^0}
\end{array}
\right).
\]
Here, then, in the upper row of this expression, which we earlier called the numerator, we understand each power of $x$ to be replaced by $\xi$ with the corresponding index, and the quantities in the lower row, which we called the denominator at the time, are those quantities $\xi_{n+m-1}$, $\xi_{n+m-2}\ldots \xi_0$ on which all the functions in the numerator are to be taken as depending linearly. In what follows we shall also consider Jacobians whose denominator itself contains linear functions of the $\xi_k$, so that the quantities in the numerator are then to be understood as linear not only in $\xi_k$ but also in these linear functions of the $\xi_k$. (Cf. also the example in no.~\XR{149}.)

\Art{144}{144}{144. Method for what follows}\textit{Method for what follows.} The chief tool in all the investigations that follow will be the product theorem for Jacobians, already established in
\Folio{150}no.~\XR{117}, where it was written as
\[
\begin{pmatrix} y_1 & y_2 & y_3 & \ldots & y_n\\ x_1 & x_2 & x_3 & \ldots & x_n \end{pmatrix}
\begin{pmatrix} z_1 & z_2 & z_3 & \ldots & z_n\\ y_1 & y_2 & y_3 & \ldots & y_n \end{pmatrix}
= \begin{pmatrix} z_1 & z_2 & z_3 & \ldots & z_n\\ x_1 & x_2 & x_3 & \ldots & x_n \end{pmatrix}.
\]
We shall always choose the determinants we multiply by so that they have the value 1. We do this by choosing the functions and their independent variables so that the partial derivatives that go on the diagonal have the value 1, while either all those to the right of it or all those to the left in the matrix vanish. Sometimes division takes the place of multiplication; that is, instead of multiplying by the Jacobian
\weq{1}{\begin{pmatrix} z_1 & z_2 & z_3 & \ldots & z_n\\ y_1 & y_2 & y_3 & \ldots & y_n \end{pmatrix},}
we take as our multiplier its form turned upside down, so to speak,
\weq{2}{\begin{pmatrix} y_1 & y_2 & y_3 & \ldots & y_n\\ z_1 & z_2 & z_3 & \ldots & z_n \end{pmatrix},}
a determinant that necessarily also has the value 1 if the original had it, as follows directly from the theorem (cf. no.~\XR{118})
\[
\begin{pmatrix} y_1 & y_2 & y_3 & \ldots & y_n\\ x_1 & x_2 & x_3 & \ldots & x_n \end{pmatrix}
\begin{pmatrix} x_1 & x_2 & x_3 & \ldots & x_n\\ y_1 & y_2 & y_3 & \ldots & y_n \end{pmatrix}
= 1.
\]

\Art{145}{145}{145. Computing Rf+φψ,φ}\textit{Computing $R_{f+\varphi\psi,\varphi}$.} Let $\psi$ be any function\footnote{Translator's note: The polynomial should read \ensuremath{\psi=c_0x^q+c_1x^{q-1}+\cdots+c_q}. Its stated degree is \ensuremath{q}, and in the example with \ensuremath{q=1} the two coefficients multiply \ensuremath{x} and 1, respectively.} of $x$
\[ \psi = c_0x^{q-1} + c_1x^{q-2}\ldots c_q, \]
where $q \leqq m-n$. If we form the products
\[ \varphi\cdot\psi\cdot x^{n-1},\quad \varphi\cdot\psi\cdot x^{n-2}\ldots \varphi\cdot\psi\cdot x^0 \]
and replace the powers $x^k$ in them by $\xi_k$, then the Jacobian
\[
A = \left(\begin{array}{@{}lllllll@{}}
x^{n-1}(f+\varphi\cdot\psi), & x^{n-2}(f+\varphi\cdot\psi) & \ldots & x^0(f+\varphi\cdot\psi), & x^{m-1}\varphi, & x^{m-2}\varphi & \ldots\ x^0\varphi\\
x^{n-1}f, & x^{n-2}f, & \ldots & x^0f, & x^{m-1}\varphi, & x^{m-2}\varphi & \ldots\ x^0\varphi
\end{array}\right)
\]
is a determinant with value 1. For each quantity in the numerator is a linear function of all the quantities in the denominator, and is such that partial differentiation with respect to them gives 1 for the diagonal elements and zero for the elements to their left, as a simple example may make clear. I take $m=3$, $q=1$, $n=2$. Then the first function in the
\Folio{151}numerator, once we imagine the quantities $\xi_k$ substituted, is given by\footnote{Translator's note: In \ensuremath{z_1}, read \ensuremath{a_1\xi_3} for \ensuremath{\alpha_1\xi_3}. This term comes from \ensuremath{a_1x^2} in the cubic after multiplication by \ensuremath{x}.}
\[
\begin{aligned}
z_1 = (a_0\xi_4 + \alpha_1\xi_3 + a_2\xi_2 + a_3\xi_1) + c_0(b_0\xi_4 + b_1\xi_3 + b_2\xi_2)\\
{} + c_1(b_0\xi_3 + b_1\xi_2 + b_2\xi_1).
\end{aligned}
\]
The variables in the denominator are:\footnote{Translator's note: Read \ensuremath{\eta_3=b_0\xi_4+b_1\xi_3+b_2\xi_2} and \ensuremath{\eta_5=b_0\xi_2+b_1\xi_1+b_2\xi_0}. These are obtained by replacing the powers in \ensuremath{x^2\varphi} and \ensuremath{\varphi}, respectively.}
\[
\begin{aligned}
\eta_1 &= a_0\xi_4 + a_1\xi_3 + a_2\xi_2 + a_3\xi_1,\quad \eta_2 = a_0\xi_3 + a_1\xi_2 + a_2\xi_1 + a_3\xi_0,\\
\eta_3 &= b_0\xi_4 + b_1\xi_2 + b_2\xi_1,\quad \eta_4 = b_0\xi_3 + b_1\xi_2 + b_2\xi_1,\quad \eta_5 = b_0\xi_0 + b_1\xi_1 + b_2\xi_0.
\end{aligned}
\]
Differentiating with respect to these quantities gives, as the elements of the first row in order,
\[
1,\ 0,\ c_0,\ c_1,\ 0,
\]
and so on. So the determinant $A$ is indeed a determinant with the property mentioned in no.~\XR{144}: it has the value 1.

If we now calculate the product
\[
A \cdot R_{f,\varphi} = 1 \cdot R_{f,\varphi},
\]
the product theorem gives
\[
R_{f,\varphi} = \left(\begin{array}{@{}llll@{}}
x^{n-1}(f+\varphi\cdot\psi), & x^{n-2}(f+\varphi\cdot\psi)\ldots & x^0(f+\varphi\cdot\psi), & x^{m-1}\varphi\ldots\varphi\\
x^{m+n-1}, & x^{m+n-2} & \hdotsfor{1} & x^2,\ x^1,\ x^0
\end{array}\right),
\]
or
\weq{I}{R_{f,\varphi} = R_{f+\varphi\cdot\psi,\varphi};}
that is: ``The resultant of $f$ and $\varphi$ is also equal to the resultant of $f+\varphi\cdot\psi$ and $\varphi$, if $\psi$ is an arbitrary function of degree $q\leqq m-n$.''

\textit{Remark.} In making the restriction $q\leqq m-n$, we are assuming, as we have mentioned several times, that $m>n$. It would be worthwhile to investigate the case where $m<n$ as well, that is, to take up the question in general: How are the resultants $R_{f+\varphi\cdot\psi,\varphi}$ and $R_{f,\varphi}$ related when we make no assumptions at all about the degree of the functions in question?

\Art{146}{146}{146. Example}\textit{Example.} A particularly common case in which we use this theorem is when the function $\psi$ is a constant $\lambda$. We then have:
\[
R_{f,\varphi} = R_{f+\lambda\varphi,\varphi}.
\]
In this case the theorem is also easy to see by splitting up the determinant $R_{f+\lambda\varphi,\varphi}$. If, for example,
\[
\begin{aligned}
f &= a_0x^2 + a_1x + a_2\\
\varphi &= b_0x^2 + b_1x + b_2,
\end{aligned}
\]
then
\[
R_{f+\lambda\varphi,\varphi} = \begin{vmatrix}
a_0+\lambda b_0, & a_1+\lambda b_1, & a_2+\lambda b_2, & 0\\
0 & a_0+\lambda b_0, & a_1+\lambda b_1, & a_2+\lambda b_2\\
b_0 & b_1 & b_2 & 0\\
0 & b_0 & b_1 & b_2
\end{vmatrix}.
\]
\Folio{152}If we split this determinant into a sum of determinants as in no.~\XR{37}, we readily see that all except
\[
R_{f,\varphi} = \begin{vmatrix}
a_0 & a_1 & a_2 & 0\\
0 & a_0 & a_1 & a_2\\
b_0 & b_1 & b_2 & 0\\
0 & b_0 & b_1 & b_2
\end{vmatrix}
\]
vanish identically, so that we have the relation
\[
R_{f+\lambda\varphi,\varphi} = R_{f,\varphi}.
\]

\Art{147}{147}{147. The resultant of}\textit{The resultant of} $f(x+u)$ and $\varphi(x+u)$. If in the functions $f$ and $\varphi$ we replace the variable $x$ by $x+u$, we get
\[
\begin{aligned}
f(x+u) &= a_0(x+u)^m + a_1(x+u)^{m-1}\cdots + a^m\\
\varphi(x+u) &= b_0(x+u)^n + b_1(x+u)^{n-1}\cdots + b_n.
\end{aligned}
\]
To find the resultant of the functions transformed in this way,\footnote{Translator's note: The last term of the displayed expansion of \ensuremath{f(x+u)} should be \ensuremath{a_m}, the coefficient of \ensuremath{x^0} in \ensuremath{f(x)}.} we first form the following three Jacobians:
\begin{gather*}
\left(\begin{array}{@{}llll@{}}
(x+u)^{m+n-1}, & (x+u)^{m+n-2}, & \ldots & (x+u)^0\\
x^{m+n-1}, & x^{m+n-2}, & \ldots & x^0
\end{array}\right)\\
\left(\begin{array}{@{}lllllll@{}}
(x+u)^{n-1}f, & (x+u)^{n-2}f, & \ldots(x+u)^0f, & x^{m-1}\varphi, & x^{m-2}\varphi & \ldots & x^0\varphi\\
x^{n-1}f, & x^{n-2}f, & \ldots\ x^0f, & x^{m-1}\varphi, & x^{m-2}\varphi & \ldots & x^0\varphi
\end{array}\right)\\
\left(\begin{array}{@{}llllll@{}}
(x+u)^{n-1}f, & (x+u)^{n-2}f, & \ldots(x+u)^0f, & (x+u)^{m-1}\varphi, & (x+u)^{m-2}\varphi & \ldots(x+u)^0\varphi\\
(x+u)^{n-1}f, & (x+u)^{n-2}f, & \ldots\ldots, & x^{m-1}\varphi, & x^{m-2}\varphi & \ldots x^0\varphi
\end{array}\right)
\end{gather*}
and denote the first by $A$, the second by $B$, and the third by $C$. If we again replace the $x^k$ in all the quantities that occur in them by $\xi_k$ and imagine differentiating with respect to the quantities in the denominator, we see that all three determinants have 1 for their diagonal elements and only vanishing elements to the left. For example, the elements of the first determinant, row by row, are
\[
\begin{array}{@{}lllll@{}}
1 & \binom{m+n-1}{1}u, & \binom{m+n-1}{2}u^2 & \ldots & u^{m+n-1}\\[4pt]
0 & 1 & \binom{m+n-2}{1}u & \ldots & u^{m+n-2}\\[4pt]
0 & 0 & 1 & \ldots & u^{m+n-3}
\end{array}
\]
and so on. Likewise the first rows of the second determinant are
\[
\begin{array}{@{}lllll@{}}
1 & \binom{n-1}{1}u, & \binom{n-1}{2}u^2 & \ldots & u^{n-1}\ 0\ 0\ldots 0\\[4pt]
0 & 1 & \binom{n-2}{1}u & \ldots & u^{n-2}\ 0\ 0\ldots\\[4pt]
0 & 0 & 1 & \ldots & u^{n-3}\ 0\ 0\ldots
\end{array}
\]
and so on. If we multiply the
\Folio{153}resultant $R_{f,\varphi}$ by the last two determinants and divide the product by the first, we get
\[
\begin{gathered}
R_{f,\varphi}\cdot B\cdot C : A = R_{f,\varphi}\\
= \left(\begin{array}{@{}lllll@{}}
(x+u)^{n-1}f, & (x+u)^{n-2}f & \ldots(x+u)^0f, & (x+u)^{m-1}\varphi & \ldots(x+u)^0\varphi\\
(x+u)^{n+m-1}, & (x+u)^{n+m-2} & \hdotsfor{2} & (x+u)^0
\end{array}\right).
\end{gathered}
\]
But the expression on the right is nothing other than the resultant of the two functions $f(x+u)$, $\varphi(x+u)$; hence the result:
\weq{1}{R_{f,\varphi} = R_{f(x+u),\,\varphi(x+u)}.}
This relation, together with the two we found earlier,
\weq{2}{R_{f,\varphi} = \frac{1}{\lambda^{mn}}\cdot R_{f(\lambda x),\,\varphi(\lambda x)}}
and
\weq{3}{R_{f,\varphi} = R_{x^n f\left(\frac{1}{x}\right),\; x^m\varphi\left(\frac{1}{x}\right)},}
defines the resultant as an \Example{42}invariant of the two forms $f$ and $\varphi$.\footnote{Translator's note: In (3), the right-hand side should be \ensuremath{R_{x^n\varphi(1/x),\,x^mf(1/x)}}, as in no.~\XR{140}. The powers must match the degrees of the polynomials they multiply. Reversing all the rows and all the columns of the original Sylvester matrix preserves its determinant and places the reciprocal of \ensuremath{\varphi} first.}

An invariant $J$, as we shall consider more closely later, is a homogeneous function of the coefficients of $f(x)$ and $\varphi(x)$ which, under a linear transformation, differs at most by a power of the determinant of the transformation $\Delta = \alpha_1\beta_2 - \beta_1\alpha_2$ from the function formed in exactly the same way as $J$ itself, but from the coefficients of the linearly transformed functions $f(\alpha_1\xi+\alpha_2\eta)$ and $\varphi(\beta_1\xi+\beta_2\eta)$.\footnote{Translator's note: The two displayed linear expressions are the two arguments of a common substitution, not separate arguments for the two forms. If \ensuremath{F} and \ensuremath{\Phi} denote the homogenizations, the transformed forms should read \ensuremath{F(L,M)} and \ensuremath{\Phi(L,M)}, with \ensuremath{L=\alpha_1\xi+\alpha_2\eta} and \ensuremath{M=\beta_1\xi+\beta_2\eta}. It is this pair of linear expressions that has the stated transformation determinant.} But any linear transformation can be composed of the three substitutions
\[
x = \xi + u,\quad x = \frac{1}{\xi},\quad x = \lambda\xi.
\]

\Art{148}{148}{148. Reduction of the (m+n)-rowed determinant Rf,φ}\textit{Reduction of the $(m+n)$-rowed determinant $R_{f,\varphi}$.} If we consider the resultant
\[
A = \left(\begin{array}{@{}lllllll@{}}
x^{n-1}, & x^{n-2} & \ldots x^0, & x^{m-1}\varphi, & x^{m-2}\varphi & \ldots & x^0\varphi\\
x^{m+n-1}, & x^{m+n-2} & \hdotsfor{3} & x^1, & x^0
\end{array}\right)
\]
and carry out on it the interchange of rows performed in no.~\XR{139}, we get
\[
A = (-1)^{m\cdot n}\left(\begin{array}{@{}lllllll@{}}
x^{m-1}\varphi, & x^{m-2}\varphi & \ldots x^0\varphi, & x^{n-1}, & x^{n-2} & \ldots & x^0\\
x^{m+n-1}, & x^{m+n-2} & \hdotsfor{3} & x^1, & x^0
\end{array}\right).
\]
The expression on the right is a determinant—still assuming that $x^k$ has been replaced by $\xi_k$—whose first $m$ diagonal elements have the value $b_0$ and whose last $n$ diagonal elements have the value 1. All the elements to the left of the diagonal are zero; it thus reduces to
\[
A = (-1)^{m\cdot n}\,b_0^m.
\]
\Folio{154}If, then, we divide the resultant $R_{f,\varphi}$ by $A$, we get
\[
\begin{gathered}
R_{f,\varphi}\cdot\frac{1}{(-1)^{m\cdot n}b_0^m}\\
= \left(\begin{array}{@{}lllll@{}}
x^{m+n-1}, & x^{m+n-2} & \hdotsfor{2} & x^0\\
x^{n-1}, & x^{n-2}\ldots & x^{m-1}\varphi & \ldots & x^0\varphi
\end{array}\right)
\left(\begin{array}{@{}lllll@{}}
x^{n-1}f, & x^{n-2}f & \ldots f, & x^{m-1}\varphi & \ldots\varphi\\
x^{m+n-1}, & x^{m+n-2} & \hdotsfor{2} & x^0
\end{array}\right)\\
R_{f,\varphi} = (-1)^{mn}\cdot b_0^m\left(\begin{array}{@{}lllll@{}}
x^{n-1}f, & x^{n-2}f & \ldots x^0f, & x^{m-1}\varphi & \ldots x^0\varphi\\
x^{n-1}, & x^{n-2} & \ldots x^0, & x^{m-1}\varphi & \ldots x^0\varphi
\end{array}\right),
\end{gathered}
\]
or finally (cf. no.~\XR{116}), after dropping equal quantities standing directly one above the other:
\weq{I}{R_{f,\varphi} = (-1)^{m\cdot n}\,b_0^m\left(\begin{array}{@{}llll@{}}
x^{n-1}f, & x^{n-2}f, & x^{n-3}f\ldots & x^0f\\
x^{n-1}, & x^{n-2} & \hdotsfor{1} & x^0
\end{array}\right).}

Here the functions in the numerator must still be treated as functions both of the quantities that remain and of the ones we dropped, so that the expression on the right, contrary to what might seem at first sight, is by no means independent of the coefficients $b$ of $\varphi$. The resultant, as a determinant of order $m+n$, has thus been reduced to one of order $n$.

\Art{149}{149}{149. Example}\textit{Example.} I shall illustrate the result we have just found with an example, by using it to write down the resultant of a cubic and a quadratic form. Let
\[
\begin{aligned}
f(x) &= a_0x^3 + a_1x^2 + a_2x + a^3\\
\varphi(x) &= b_0x^2 + b_1x + b_2.
\end{aligned}
\]
Then the resultant of the two functions is given by\footnote{Translator's note: The constant term of the cubic should be \ensuremath{a_3}, not \ensuremath{a^3}, as the subscripts of its other coefficients and the formulas for \ensuremath{y_1} and \ensuremath{y_2} below show.}
\[
R_{f,\varphi} = (-1)^6\cdot b_0{}^3\left(\begin{array}{@{}lllll@{}}
x^1f, & x^0f, & x^2\varphi, & x^1\varphi, & x^0\varphi\\
x^1, & x^0, & x^2\varphi, & x^1\varphi, & x^0\varphi
\end{array}\right)
= b_0{}^3\left(\begin{array}{@{}ll@{}}
x^1f, & x^0f\\
x^1, & x^0
\end{array}\right).
\]
If, then, we denote the functions in the numerator by $y_1\ y_2\ y_3\ y_4\ y_5$ and introduce $\xi_k$ in Sylvester's sense, we get
\[
\begin{aligned}
y_1 &= a_0\xi_4 + a_1\xi_3 + a_2\xi_2 + a_3\xi_1\\
y_2 &= a_0\xi_3 + a_1\xi_2 + a_2\xi_1 + a_3\xi_0\\
y_3 &= b_0\xi_4 + b_1\xi_3 + b_2\xi_2\\
y_4 &= b_0\xi_3 + b_1\xi_2 + b_2\xi_1\\
y_5 &= b_0\xi_2 + b_1\xi_1 + b_2\xi_0.
\end{aligned}
\]
I now eliminate the quantities $\xi_1\ \xi_3\ \xi_2$\footnote{Translator's note: The list should read \ensuremath{\xi_4,\xi_3,\xi_2}. These are eliminated by the leading terms of \ensuremath{y_3,y_4,y_5}, respectively; \ensuremath{\xi_1} and \ensuremath{\xi_0} remain.} from $y_1$ and $y_2$ with the help of the linear functions $y_3\ y_4\ y_5$ as follows. We have
\weq{1}{y_1 : y_3 = (a_0\xi_4 + a_1\xi_3\ldots) : (b_0\xi_4 + b_1\xi_3 + b_2\xi_2) = \frac{a_0}{b_0} + f_1,}
\Folio{155}where $f_1$ denotes the remainder
\[ f_1 = \frac{1}{b_0}(b_0a_1)\xi_3 + \frac{1}{b_0}(b_0a_2)\xi_2 + a_3\xi_1, \]
which still depends on $\xi_3$ and $\xi_2$. From this remainder we eliminate $\xi_3$ by dividing by $y_4$. We get
\weq{2}{f_1 : y_4 = \frac{(b_0a_1)}{b_0{}^2} + f_2,}
where $f_2$ is the remainder:
\[ f_2 = \frac{b_0(b_0a_2) - b_1(b_0a_1)}{b_0{}^2}\,\xi_2 + \frac{b_0{}^2a_3 - b_2(b_0a_1)}{b_0{}^2}\,\xi_1. \]
Finally, if we eliminate $\xi_2$ from this as well by dividing by $y_5$, we get:\footnote{Translator's note: In (3), the term \ensuremath{-b_0b_1(b_0b_2)} should read \ensuremath{-b_0b_1(b_0a_2)}. In eliminating \ensuremath{\xi_2}, one subtracts \ensuremath{\{b_0(b_0a_2)-b_1(b_0a_1)\}y_5/b_0^3}; the term in question comes from the \ensuremath{b_1\xi_1} term of \ensuremath{y_5}.}
\weq{3}{\begin{aligned}
f_2:y_5 &= \frac{b_0(b_0a_2)-b_1(b_0a_1)}{b_0{}^3} + \frac{1}{b_0{}^3}\{b_0{}^3a_3-b_0b_2(b_0a_1)-b_0b_1(b_0b_2)+b_1{}^2(b_0a_1)\}\xi_1\\
&\quad -\frac{1}{b_0{}^3}\{b_2b_0(b_0a_2)-b_2b_1(b_0a_1)\}\xi_0.
\end{aligned}}
If we substitute these remainders in (2) and (1) in succession, we get:
\weq{4}{\begin{aligned}
y_1 &= \frac{a_0}{b_0}y_3 + \frac{(b_0a_1)}{b_0{}^2}y_4 + \frac{b_0(b_0a_2)-b_1(b_0a_1)}{b_0{}^3}y_5\\
&\quad +\frac{1}{b_0{}^3}\Big\{[b_0{}^3a_3-b_0b_2(b_0a_1)-b_0b_1(b_0a_2)+b_1{}^2(b_0a_1)]\xi_1-[b_2b_0(b_0a_2)-b_2b_1(b_0a_1)]\xi_0\Big\}.
\end{aligned}}
This expresses the first quantity $xf$ of the numerator as a linear function of the quantities $\xi_k$ and of other quantities $y_i$ which are themselves again linear in $\xi_k$. Likewise we get, for the second function $x^0\cdot f$,
\weq{5}{y_2 = \frac{a_0}{b_0}y_4+\frac{(b_0a_1)}{b_0{}^2}y_5+\frac{1}{b_0{}^2}\Big\{[b_0(b_0a_2)-b_1(b_0a_1)]\xi_1+[a_3b_0{}^2-b_2(b_0a_1)]\xi_0\Big\}.}
The resultant of the two functions is therefore:\footnote{Translator's note: The upper right entry of the displayed determinant should be \ensuremath{-[b_2b_0(b_0a_2)-b_2b_1(b_0a_1)]}. This is the coefficient of \ensuremath{\xi_0} in (4) after the first row's factor \ensuremath{1/b_0^3} has been taken out.}
\[
\begin{aligned}
R_{f,\varphi} &= b_0{}^3 \begin{pmatrix} y_1 & y_2 \\ x^1 & x^0 \end{pmatrix}\\
&= \frac{b_0{}^3}{b_0{}^3b_0{}^2}\begin{vmatrix}
b_0{}^3a_3-b_0b_2(b_0a_1)-(b_0a_2)b_0b_1+b_1{}^2(b_0a_1), & b_2b_0(b_0a_2)-b_2b_1(b_0a_1)\\[4pt]
b_0(b_0a_2)-b_1(b_0a_1), & a_3b_0{}^2-b_2(b_0a_1)
\end{vmatrix}.
\end{aligned}
\]
If in equations (4) and (5) we replace $y_3$, $y_4$, $y_5$ by $x^2\varphi$, $x\varphi$, $\varphi$, and then replace $\xi_k$ again by $x^k$, we get:\footnote{Translator's note: In (7), the coefficient of \ensuremath{\varphi} inside the braces has constant term \ensuremath{(b_0a_1)/b_0^2}, not \ensuremath{(b_0a_1)/b_0}. The substitution for \ensuremath{y_5} does not change its coefficient in (5).}
\begin{gather*}
\begin{aligned}
x^1\cdot f &= \left\{\frac{a_0}{b_0}x^2+\frac{(b_0a_1)}{b_0{}^2}x+\frac{b_0(b_0a_2)-b_1(b_0a_1)}{b_0{}^3}\right\}\cdot\varphi+g_1(x)\\
&= p_1(x)\cdot\varphi + g_1(x),
\end{aligned} \tag{6}\\
x^0\cdot f = \left\{\frac{a_0}{b_0}x+\frac{(b_0a_1)}{b_0}\right\}\varphi+g_2(x) = p_2(x)\cdot\varphi+g_2(x). \tag{7}
\end{gather*}
Here $g_1(x)$ and $g_2(x)$ are functions of degree one in $x$ and, as we can see from (6) and (7), they are precisely the remainders from dividing $x^1\cdot f$ and $x^0\cdot f$, in that order, by $\varphi$.

\Folio{156}If I pass, then, from this particular example to the general case, which of course can be handled in exactly the same way, we see what is meant by the quantities that make up the numerator of the resultant (I) in no.~\XR{148}. They are nothing other than the $n$ remainders of the $(n-1)^{\mathrm{th}}$ degree that we get by dividing\footnote{Translator's note: An ellipsis is missing before \ensuremath{x^0f}. The list comprises every \ensuremath{x^kf} from \ensuremath{k=n-1} down to \ensuremath{k=0}, as in no.~\XR{148} (I).}
\[ x^{n-1}f,\ x^{n-2}f,\ x^{n-3}f,\ x^0f \]
by the function $\varphi$, and apart from a numerical factor\footnote{Translator's note: By (I) in no.~\XR{148} the factor is \ensuremath{(-1)^{mn}b_0^m}. It does not depend on \ensuremath{x}, but it contains the leading coefficient of \ensuremath{\varphi}.} the resultant of two functions $f$ and $\varphi$ equals the Jacobian of these $n$ remainders when they are thought of as linear functions of $\xi_k$.

\Art{150}{150}{150. Reduction of the determinant Rf,φ when the two functions f and φ have the same degree}\textit{Reduction of the determinant $R_{f,\varphi}$ when the two functions $f$ and $\varphi$ have the same degree.} We have arrived at a result that Bézout had already reached for the case where $f$ and $\varphi$ are of the same degree in $x$. For if
\[
\begin{aligned}
f &= a_0x^n + a_1x^{n-1} + a_2x^{n-2} + \ldots + a_n\\
\varphi &= b_0x^n + b_1x^{n-1} + b_2x^{n-2} + \ldots + b_n,
\end{aligned}
\]
then, following Bézout, we get the resultant
\[ R_{f,\varphi} = \left(\begin{array}{@{}lllllll@{}}
x^{n-1}f, & x^{n-2}f & \ldots x^0f, & x^{n-1}\varphi, & x^{n-2}\varphi & \ldots & x^0\varphi\\
x^{2n-1}, & x^{2n-2} & \ldots x^n, & x^{n-1} & \hdotsfor{2} & x^0
\end{array}\right) \]
as follows. First we multiply the determinant $R_{f,\varphi}$ by the Jacobian
\[ \left(\begin{array}{@{}llllll@{}}
A_{n-1}\varphi-B_{n-1}f, & A_{n-2}\varphi-B_{n-2}f, & \ldots, & A_0\varphi-B_0f, & x^{n-1}\varphi, & \ldots\varphi\\
x^{n-1}f, & x^{n-2}f, & \ldots, & x^0f, & x^{n-1}\varphi, & \ldots\varphi
\end{array}\right) = B, \]
where\footnote{Translator's note: The leading terms of \ensuremath{A_{n-2}} and \ensuremath{B_{n-1}} should be \ensuremath{a_0x^{n-2}} and \ensuremath{b_0x^{n-1}}. Like the other polynomials of the list, they begin with the leading coefficients of \ensuremath{f} and \ensuremath{\varphi}.}
\[
\begin{array}{@{}l@{\quad}l@{}}
A_{n-1} = a_0x^{n-1}\cdots+a_{n-1}, & B_{n-1}=b^0x^{n-1}\cdots+b_{n-1}\\
A_{n-2} = a^0x^{n-2}\cdots+a_{n-2}, & B_{n-2}=b_0x^{n-2}\cdots+b_{n-2}\\
\hdotsfor{2}\\
A_0 = a_0, & B_0=b_0.
\end{array}
\]
To find the value of the latter, we turn the matrix of the first $n$ rows in this determinant upside down, and the matrix of the last rows too, and then do the same with the first $n$ columns and the last $n$ columns. This turns $B$ into:
\[ \left(\begin{array}{@{}llllll@{}}
A_0\varphi-B_0f, & A_1\varphi-B_1f, & \cdots, & A_{n-1}\varphi-B_{n-1}f, & x^0\varphi, & \cdots x^{n-1}\varphi\\
x^0f, & x^1f, & \cdots, & x^{n-1}f, & x^0\varphi, & \cdots x^{n-1}\varphi
\end{array}\right) = B'. \]
This interchange of rows and columns does not change the sign, as we can easily see from the diagonal term of the determinant $B'$; so
\[ B = B'. \]

\Folio{157}If we now carry out the differentiation with respect to the quantities in the denominator, we get\footnote{Translator's note: In the last of the upper \ensuremath{n} rows, the entry \ensuremath{b_0} on the diagonal should be \ensuremath{-b_0}: the left block comes from \ensuremath{-B_jf} and has \ensuremath{-b_0} all along its diagonal.}
\[
\setlength{\arraycolsep}{4pt}
B' = \begin{vmatrix}
-b_0 & 0 & \hdotsfor{2} & 0 & a_0 & 0 & \hdotsfor{2} & 0\\
-b_1 & -b_0 & 0 & \ldots & 0 & a_1 & a_0 & 0 & & \\
-b_2 & -b_1 & -b_0 & 0\ \ldots & 0 & a_2 & a_1 & a_0 & 0\ \ldots & 0\\
\hdotsfor{4} & 0 & \hdotsfor{4} & 0\\
-b_{n-1} & -b_{n-2} & \hdotsfor{2} & b_0 & a_{n-1} & \hdotsfor{2} & a_1 & a_0\\
0 & 0 & \hdotsfor{2} & 0 & 1 & 0 & \hdotsfor{2} & 0\\
0 & \hdotsfor{3} & 0 & 0 & 1 & \hdotsfor{3}\\
\hdotsfor{10}\\
0 & \hdotsfor{3} & 0 & 0 & 0 & \hdotsfor{2} & 1
\end{vmatrix}.
\]
Since, apart from the diagonal elements, which are all 1, this determinant has only vanishing elements in its last $n$ rows, by Laplace's theorem it splits into\footnote{Translator's note: In the last row of the first factor, read \ensuremath{-b_{n-2}} for \ensuremath{-b^{n-2}} and \ensuremath{-b_0} for the final \ensuremath{b_0}. The factor is the upper left block above, with diagonal entries all \ensuremath{-b_0}.}
\[
B' = \begin{vmatrix}
-b_0 & 0 & 0 & \ldots & 0\\
-b_1 & -b_0 & 0 & \ldots & 0\\
-b_2 & -b_1 & -b_0 & \ldots & 0\\
\hdotsfor{5}\\
-b_{n-1} & -b^{n-2} & \hdotsfor{2} & b_0
\end{vmatrix}
\cdot
\begin{vmatrix}
1 & 0 & 0 & \ldots & 0\\
0 & 1 & 0 & \ldots & 0\\
0 & 0 & 1 & \ldots & 0\\
\hdotsfor{5}\\
0 & 0 & 0 & \ldots & 1
\end{vmatrix}
= (-1)^n\cdot b_0{}^n.
\]
If we now form the product $B\cdot R_{f,\varphi}$, we get
\[
\begin{gathered}
(-1)^nb_0{}^n\cdot R_{f,\varphi}\\
= \left(\begin{array}{@{}llll@{}}
(a_0x^{n-1}\cdots+a_{n-1})\varphi-(b_0x^{n-1}\cdots+b_{n-1})f\cdots, & a_0\varphi-b_0f, & x^{n-1}\varphi, & \cdots, x^0\varphi\\
x^{2n-1}, \hfill x^{2n-2}\cdots, & x^n, & x^{n-1}, & \ldots, x^0
\end{array}\right).
\end{gathered}
\]
To reduce this determinant, we divide it by the determinant
\[ A = \left(\begin{array}{@{}lllllll@{}}
x^{n-1}, & x^{n-2} & \ldots x^0, & x^{n-1}\varphi, & x^{n-2}\varphi & \ldots & x^0\varphi\\
x^{2n-1}, & x^{2n-2} & \hdotsfor{1} & x^{n-1} & \hdotsfor{2} & x^0
\end{array}\right), \]
which likewise has the value\footnote{Translator's note: The first expression for \ensuremath{A} should be \ensuremath{(-1)^{n^2}b_0^n}. In no.~\XR{148} the power of \ensuremath{b_0} is \ensuremath{m}, and here \ensuremath{m=n}.}
\[ A = (-1)^{n^2}b_0 = (-1)^nb_0{}^n. \]

We get
\[
\begin{gathered}
\left((-1)^nb_0{}^n\cdot R_{f,\varphi}\right) : (-1)^nb_0{}^n\\
= \left(\begin{array}{@{}llll@{}}
(a_0x^{n-1}\cdots+a_{n-1})\varphi-(b_0x^{n-1}+\cdots b_{n-1})f\cdots, & a_0\varphi-b_0f, & x^{n-1}\varphi, & \ldots x^0\varphi\\
x^{n-1}, \hfill x^{n-2},\ \ldots\ldots & x^0, & x^{n-1}\varphi, & \ldots x^0\varphi
\end{array}\right),
\end{gathered}
\]
\Folio{158}or, if we drop the equal quantities standing directly one above the other and turn the matrix of the first $n$ rows that remain upside down:\footnote{Translator's note: The second numerator entry should be \ensuremath{(a_0x+a_1)\varphi-(b_0x+b_1)f}, and the first denominator entry should be \ensuremath{x^0}, as the two lists in the preceding display show. The displayed orders reverse both lists, hence both rows and columns of the Jacobian. The two signs cancel: omit the factor \ensuremath{(-1)^{n(n-1)/2}} here and before the determinant in (I).}
\[
\begin{gathered}
R_{f,\varphi} = (-1)^{\frac{n(n-1)}{2}}\\
\left(\begin{array}{@{}llll@{}}
a_0\varphi-b_0f, & (a_0x+a_1)\varphi-(b_0x+b_1f) & \cdots, & (a_0x^{n-1}\cdots+a_{n-1})\varphi-(b_0x^{n-1}+\cdots+b_{n-1})f\\
x_0, & x^1, \hfill x^2 & \cdots, & x^{n-1}
\end{array}\right).
\end{gathered}
\]
Carrying out the differentiations gives
\weq{I}{\begin{gathered}
R_{f,\varphi} = (-1)^{\frac{n(n-1)}{2}}\cdot\\
\left|\begin{array}{@{\,}lllll@{\,}}
(a_0b_n), & (a_0b_{n-1}), & (a_0b_{n-2}) & \ldots, & (a_0b_1)\\
(a_1b_n), & (a_1b_{n-1})+(a_0b_n), & (a_1b_{n-2})+(a_0b_{n-1}) & \ldots, & (a_0b_2)\\
(a_2b_n), & (a_2b_{n-1})+(a_1b_n), & (a_2b_{n-2})+(a_1b_{n-1})+(a_0b_n) & \ldots, & (a_0b_3)\\
(a_3b_n) & \hdotsfor{4}\\
\hdotsfor{5}\\
\hdotsfor{5}\\
(a_{n-1}b_n), & (a_{n-2}b_n), & (a_{n-3}b_n) & \ldots, & (a_0b_n)
\end{array}\right|.
\end{gathered}}
The rule by which the elements of the determinant are formed is already apparent from this. Thus for $n=5$,
\[
\setlength{\arraycolsep}{3.5pt}
\begin{gathered}
R_{f,\varphi} =\\
\left|\begin{array}{@{\,}lllll@{\,}}
(a_0b_5), & (a_0b_4), & (a_0b_3), & (a_0b_2), & (a_0b_1)\\
(a_1b_5), & (a_1b_4)+(a_0b_5), & (a_1b_3)+(a_0b_4), & (a_1b_2)+(a_0b_3), & (a_0b_2)\\
(a_2b_5), & (a_2b_4)+(a_1b_5), & (a_2b_3)+(a_1b_4)+(a_0b_5), & (a_1b_3)+(a_0b_4), & (a_0b_3)\\
(a_3b_5), & (a_3b_4)+(a_2b_5), & (a_2b_4)+(a_1b_5), & (a_1b_4)+(a_0b_5), & (a_0b_4)\\
(a_4b_5), & (a_3b_5), & (a_2b_5), & (a_1b_5), & (a_0b_5)
\end{array}\right|.
\end{gathered}
\]
We call this determinant \Example{5}Bézout's determinant. It is symmetric about the second diagonal; for its elements satisfy
\[ a_{n-i,k} = a_{n-k,i}. \]
For all actual calculations using determinants, this is the most important way to express the resultant, and so we shall now calculate it in a second way.

\Art{151}{151}{151. Cayley's method for computing Bézout's determinant}\textit{\Example{7}Cayley's method for computing Bézout's determinant.} If in the determinant $R_{f,\varphi}$ in no.~\XR{150} (I) we interchange the last column with the first, the next to last with the second, and so on, the elements of the second diagonal move onto the first, and the determinant is now symmetric according to the rule
\[ a_{ik} = a_{ki}. \]
\Folio{159}The sign of the determinant does not change in the process (cf. Example 3 in no.~\XR{23}).\footnote{Translator's note: Reversing the order of \ensuremath{n} columns multiplies a determinant by \ensuremath{(-1)^{n(n-1)/2}}; in the example of no.~\XR{23} \ensuremath{n=5}, and the factor is 1. The factor that is superfluous in (I) of no.~\XR{150} belongs here: \ensuremath{R_{f,\varphi}} equals \ensuremath{(-1)^{n(n-1)/2}} times the determinant of the \ensuremath{c_{ik}}.} If we now denote the $n^2$ elements of this last determinant, in order, by\footnote{Translator's note: The second entry of the last row should be \ensuremath{c_{n-1,1}}, not \ensuremath{c_{n-2,0}}. The row index is \ensuremath{n-1} throughout that row, and the column indices begin with 0 and 1.}
\[
\begin{matrix}
c_{00} & c_{01} & c_{02} & \ldots & c_{0\,n-1}\\
c_{10} & c_{11} & c_{12} & \ldots & c_{1\,n-1}\\
c_{20} & c_{21} & c_{22} & \ldots & c_{2\,n-1}\\
\hdotsfor{5}\\
c_{n-1,0} & c_{n-2,0} & \hdotsfor{2} & c_{n-1,\,n-1},
\end{matrix}
\]
setting aside for the moment the symmetry, which has not yet been proved rigorously, we can calculate these elements by following Cayley's method. Cayley noticed that the numerator in $R_{f,\varphi}$ has the following property. If we form the determinant\footnote{Translator's note: In the last parenthesis of the first row of the second display, \ensuremath{x_{n-1}} should be \ensuremath{x^{n-1}}. This power is the constant term in \ensuremath{y} of the quotient \ensuremath{(y^n-x^n)/(y-x)}.}
\[
\begin{aligned}
\frac{1}{y-x}
\begin{vmatrix} f(x), & \varphi(x) \\ f(y), & \varphi(y) \end{vmatrix}
&= \begin{vmatrix} f(x), & \varphi(x) \\[9pt]
\dfrac{f(y)-f(x)}{y-x}, & \dfrac{\varphi(y)-\varphi(x)}{y-x} \end{vmatrix}\\
&= \begin{vmatrix}
f(x), & a_0 y^{n-1} + (a_0 x + a_1) y^{n-2} \cdots + (a_0 x_{n-1} + \cdots a_{n-1}) y^0 \\
\varphi(x), & b_0 y^{n-1} + (b_0 x + b_1) y^{n-2} \cdots + (b_0 x^{n-1} + \cdots b_{n-1}) y^0
\end{vmatrix}
\end{aligned}
\]
and arrange its expansion in powers of $y$, the coefficients of this expansion, as we can see, are precisely the quantities in the numerator of the determinant $R_{f,\varphi}$. We can therefore write:\footnote{Translator's note: With the signs of the coefficients used in (II)--(IV) and no.~\XR{152}, the divisor of the numerator here should be \ensuremath{x-y}, not \ensuremath{y-x}; equivalently, one must take the negative of the Cayley quotient displayed above. The term from \ensuremath{d_{01}} gives the coefficient \ensuremath{+d_{01}} on division by \ensuremath{x-y}. In the expanded sum the second parenthesis should multiply \ensuremath{y^{n-2}}, not \ensuremath{x^{n-2}}. In (I) the literal abbreviation of the grouping by powers of \ensuremath{y} has \ensuremath{x^{n-\sigma-1}y^{n-\varrho-1}} with \ensuremath{c_{\varrho\sigma}}; the exchanged order gives the same polynomial by symmetry.}
\begin{gather*}
\begin{aligned}
&\frac{1}{y-x}\left\{f(x)\varphi(y) - \varphi(x)f(y)\right\}\\
&= (c_{00}x^{n-1}+c_{01}x^{n-2}+\cdots+c_{0,n-1})y^{n-1}+(c_{10}x^{n-1}+c_{11}x^{n-2}+\cdots c_{1,n-1})x^{n-2}\\
&\quad + \cdots + (c_{n-1,0}x^{n-1} + c_{n-1,1}x^{n-2} + \cdots + c_{n-1,n-1}x^0)y^0
\end{aligned}\\
= \sum_{\varrho=0,\,\sigma=0}^{\varrho=n-1,\,\sigma=n-1} c_{\varrho\sigma}\, x^{n-\varrho-1}\, y^{n-\sigma-1}. \tag{I}
\end{gather*}
But we can expand the determinant $f(x)\varphi(y) - f(y)\varphi(x)$ in another way as well, which gives us relations for the coefficients $c_{ik}$. Namely, we have (cf. no.~\XR{82})
\[
\begin{aligned}
f(x)\varphi(y) - \varphi(x)f(y) &=
\begin{vmatrix} a_0 & a_1 & a_2 & \ldots & a_n \\ b_0 & b_1 & b_2 & \ldots & b_n \end{vmatrix}
\cdot
\begin{vmatrix} x^n & x^{n-1} & x^{n-2} & \ldots & x^0 \\ y^n & y^{n-1} & y^{n-2} & \ldots & y^0 \end{vmatrix}\\
&= \sum d_{ik}(x^{n-i}y^{n-k} - x^{n-k}y^{n-i}) = \sum d_{ik}\, x^{n-k}y^{n-k}(x^{k-i}-y^{k-i}),
\end{aligned}
\]
where
\[
d_{ik} = a_i b_k - b_i a_k \quad \text{and} \quad k > i.
\]
\Folio{160}Dividing this relation by $(x-y)$ gives
\[
\begin{aligned}
\frac{f(x)\varphi(y)-f(y)\varphi(x)}{x-y} &= \sum_{\lambda=k-i-1}^{\lambda=0} d_{ik} \cdot x^{n-k}y^{n-k} \cdot x^{k-i-\lambda-1} \cdot y^{\lambda}\\
&= \sum_{\lambda=k-i-1}^{\lambda=0} d_{ik} \cdot x^{n-i-\lambda-1} \cdot y^{n-k+\lambda},
\end{aligned}
\]
where $\Sigma$ now denotes a triple sum: over $i$, over $k$, and over $\lambda$.

If in this sum we put
\begin{align*}
n-i-\lambda-1 &= n-1-\varrho\\
\tag*{and} n-k+\lambda &= n-1-\sigma,\\
\tag*{hence} i &= \varrho-\lambda\\
\tag*{and} k &= \sigma+\lambda+1,
\end{align*}
then
\weq{II}{
\frac{1}{x-y} \cdot \left\{f(x)\varphi(y) - \varphi(x)f(y)\right\} = \sum d_{\varrho-\lambda,\,\sigma+\lambda+1}\, x^{n-1-\varrho}\, y^{n-1-\sigma}.
}
Comparing this expansion (II) with expansion (I), we get the relation\footnote{Translator's note: The lower limit in (III) should be \ensuremath{\max(0,\varrho-\sigma)} and the upper limit should be \ensuremath{\min(\varrho,n-1-\sigma)}. Substituting the expressions for \ensuremath{i} and \ensuremath{k} into \ensuremath{0\le\lambda\le k-i-1} and \ensuremath{0\le i<k\le n} gives these bounds; no negative values of \ensuremath{\lambda} are required.}
\weq{III}{
c_{\varrho\sigma} = \sum_{\lambda=0}^{\lambda=\varrho-\sigma} d_{\varrho-\lambda,\,\sigma+\lambda+1}.
}
Here $\lambda$ can range over positive or negative values, according as $\varrho \gtrless \sigma$; we need only bear in mind that, by their definition,
\[
d_{\varrho\varrho} = 0\,, \quad \text{and} \quad d_{\varrho\sigma} = -d_{\sigma\varrho}.
\]
From relation (III) it also follows that
\[
c_{\varrho\sigma} = c_{\sigma\varrho},
\]
that is, that Bézout's determinant is indeed symmetric. For according to this formula we have:\footnote{Translator's note: The two series in (IV) should each read \ensuremath{\sum_{j=0}^{\min(r,n-1-s)}d_{r-j,s+1+j}}, where \ensuremath{r=\min(\varrho,\sigma)} and \ensuremath{s=\max(\varrho,\sigma)}. This is the corrected sum (III) with its lower limit shifted to zero. The printed stopping points can omit terms; for instance, the table in no.~\XR{152} gives \ensuremath{c_{11}=d_{12}+d_{03}}.}
\weq{IV}{
\left.
\begin{aligned}
c_{\varrho\sigma} &= d_{\varrho,\sigma+1} + d_{\varrho-1,\sigma+2} + \cdots d_{\sigma,\varrho+1} \\
c_{\sigma\varrho} &= d_{\sigma,\varrho+1} + d_{\sigma-1,\varrho+2} + \cdots d_{\varrho,\sigma+1}
\end{aligned}
\right\}.
}
But the difference between the two relations is zero.

\textit{Remark.} An important property of the resultant follows at once from its Bézout form. If $f$ and $\varphi$ are two functions of the $m^{\mathrm{th}}$ degree and $F$ and $\Phi$ are any two linear combinations of them, say:
\begin{align*}
F &= \varkappa f + \lambda\varphi\\
\Phi &= \mu f + \nu\varphi,\\
\tag*{then:} R_{F,\Phi} &= \Delta^m\cdot R_{f,\varphi},\\
\tag*{where} \Delta &= \begin{vmatrix} \varkappa, & \lambda \\ \mu, & \nu \end{vmatrix}.
\end{align*}
\Folio{161}For $R_{F,\Phi}$ comes directly from $R_{f,\varphi}$ if in the determinant we replace the element
\[
d_{ik} = a_i b_k - b_i a_k
\]
by
\[
D_{ik} = A_i B_k - B_i A_k.
\]
But we have:
\[
\begin{aligned}
D_{ik} &= \begin{vmatrix} \varkappa a_i + \lambda b_i, & \mu a_i + \nu b_i \\ \varkappa a_k + \lambda b_k, & \mu a_k + \nu b_k \end{vmatrix}
= \begin{vmatrix} \varkappa & \lambda \\ \mu & \nu \end{vmatrix} \cdot \begin{vmatrix} a_i & b_i \\ a_k & b_k \end{vmatrix}\\
&= \Delta \cdot d_{ik}.
\end{aligned}
\]
So every element of the $m$-rowed determinant $R_{F,\Phi}$ contains the factor $\Delta$, and consequently $R_{F,\Phi}$ itself contains the factor $\Delta^m$.

\Art{152}{152}{152. Example}\textit{Example.} Using the first formula (IV) in no.~\XR{151}, we find the elements of Bézout's determinant for two functions of degree six\footnote{Translator's note: The second numerator entry should contain \ensuremath{(b_0x+b_1)f} in place of \ensuremath{(b_0x-b_1)f}. The divided difference on p.~159 gives \ensuremath{b_0x+b_1}; this sign also makes the terms of degree six in the entry cancel.}
\[
\setlength{\arraycolsep}{3pt}
\begin{gathered}
(-1)^{15}\left(\begin{array}{@{}lll@{}}
a_0\varphi-b_0f, & (a_0x+a_1)\varphi-(b_0x-b_1)f, & \cdots\ (a_0x^5+a_1x^4\cdots+a_5)\varphi-(b_0x^5+b_1x^4\cdots+b_5)f\\
x^5, & x^4, \hfill x^3, & x^2, \hfill x, \hfill x^0
\end{array}\right)\\
= -(c_{00}\ c_{11}\ c_{22}\ c_{33}\ c_{44}\ c_{55}).
\end{gathered}
\]
Because of the symmetry of the determinant, we need only calculate those elements $c_{\varrho\sigma}$ for which $\varrho \geqq \sigma$. If we bear in mind that\footnote{Translator's note: The last bound in this display should be \ensuremath{i,k\leqq 6}, not \ensuremath{i,k\leqq\sigma}. The coefficient indices run from 0 to 6; even \ensuremath{c_{00}=d_{01}} uses an index greater than its column index.}
\[
d_{ii} = 0\,, \quad d_{-i,k} = 0\,, \quad d_{ik} = -d_{ki} \quad \text{and} \quad i,k \leqq \sigma,
\]
we get from the formula\footnote{Translator's note: For \ensuremath{\varrho\geqq\sigma} the reduced sum here should be \ensuremath{\sum_{j=0}^{\min(\sigma,5-\varrho)} d_{\sigma-j,\varrho+1+j}}. In the printed series the terms before \ensuremath{d_{\sigma,\varrho+1}} cancel in pairs by antisymmetry, but that term is only the first of the terms that must be retained.}
\[
c_{\varrho\sigma} = d_{\varrho,\sigma+1} + d_{\varrho-1,\sigma+2} + d_{\varrho-2,\sigma+3} + d_{\varrho-3,\sigma+4} \cdots + d_{\sigma,\varrho+1}
\]
the following:
\[
\begin{array}{@{}llll@{}}
c_{00} = d_{01} & & & c_{33} = d_{34}+d_{25}+d_{16}\\
c_{10} = d_{02}, & c_{11} = d_{12}+d_{03}, & & c_{43} = d_{35}+d_{26}\\
c_{20} = d_{03}, & c_{21} = d_{13}+d_{04}, & c_{22} = d_{23}+d_{14}+d_{05}, & c_{53} = d_{36}\\
c_{30} = d_{04}, & c_{31} = d_{14}+d_{05}, & c_{32} = d_{24}+d_{15}+d_{06}, & c_{44} = d_{45}+d_{36}\\
c_{40} = d_{05}, & c_{41} = d_{15}+d_{06}, & c_{42} = d_{25}+d_{16}, & c_{54} = d_{46}\\
c_{50} = d_{06}, & c_{51} = d_{16}, & c_{52} = d_{26}, & c_{55} = d_{56}.
\end{array}
\]

The resultant is therefore:
\[
R_{f,\varphi} = -
\begin{vmatrix}
d_{01} & d_{02} & d_{03} & d_{04} & d_{05} & d_{06} \\
d_{02} & d_{12}+d_{03} & d_{13}+d_{04} & d_{14}+d_{05} & d_{15}+d_{06} & d_{16} \\
d_{03} & d_{13}+d_{04} & d_{23}+d_{14}+d_{05} & d_{24}+d_{15}+d_{06} & d_{25}+d_{16} & d_{26} \\
d_{04} & d_{14}+d_{05} & d_{24}+d_{15}+d_{06} & d_{34}+d_{25}+d_{16} & d_{35}+d_{26} & d_{36} \\
d_{05} & d_{15}+d_{06} & d_{25}+d_{16} & d_{35}+d_{26} & d_{45}+d_{36} & d_{46} \\
d_{06} & d_{16} & d_{26} & d_{36} & d_{46} & d_{56}
\end{vmatrix}.
\]

\NextFolio{162}\Art{153}{153}{153. The resultant of a function f and the product of two functions}\textit{The resultant of a function $f$ and the product of two functions} $\varphi$ and $\psi$. Let
\[
\begin{aligned}
f &= a_0 x^m + a_1 x^{m-1} + \cdots + a_m\\
\varphi &= b_0 x^p + b_1 x^{p-1} + \cdots + b_p\\
\psi &= c_0 x^q + c_1 x^{q-1} + \cdots + c_q,
\end{aligned}
\]
where the sum $p+q$ of the degrees of $\varphi$ and $\psi$ is not to exceed the degree $m$ of $f$. The resultant of $f$ and $\varphi \cdot \psi$ is then given by\footnote{Translator's note: The second entry of the numerator should be \ensuremath{x^{p+q-2}f}; the factor \ensuremath{f} has dropped out in the print.}
\[
R_{f,\varphi\cdot\psi} =
\left(\begin{array}{@{}llllllll@{}}
x^{p+q-1}f, & x^{p+q-2} & \ldots, & x^0f, & x^{m-1}\varphi\cdot\psi, & x^{m-2}\varphi\cdot\psi & \ldots, & x^0\cdot\varphi\psi\\
x^{m+p+q-1}, & x^{m+p+q-2} & \ldots, & x^m, & x^{m-1}, & x^{m-2} & \ldots, & x^0
\end{array}\right).
\]
This resultant has the property of splitting into two factors, namely, the resultants $R_{f,\varphi}$ and $R_{f,\psi}$. To show this, we shall first transform $R_{f,\varphi\cdot\psi}$ so that Laplace's theorem gives the factorization; all that remains then is to show that the factors we found do in fact agree with $R_{f,\varphi}$ and $R_{f,\psi}$.

Once we have made a suitable interchange of rows in $R_{f,\varphi\psi}$, we carry out the transformations by multiplying by $A =$
\[
\setlength{\arraycolsep}{2.5pt}
\left(\begin{array}{@{}lllllllll@{}}
x^{p-1}f\cdot\psi, & x^{p-2}f\cdot\psi, & ..x^0\cdot f\psi, & x^{m-1}\varphi\cdot\psi, & x^{m-2}\varphi\cdot\psi & ..x^0\varphi\cdot\psi, & x^{q-1}f, & x^{q-2}f, & ..x^0f\\
x^{p+q-1}f, & x^{p+q-2}f, & ..x^q\cdot f, & x^{m-1}\varphi\cdot\psi, & x^{m-2}\varphi\cdot\psi & ..x^0\varphi\cdot\psi, & x^{q-1}f, & x^{q-2}f, & ..x^0f
\end{array}\right)
\]
and dividing by\footnote{Translator's note: In the denominator of \ensuremath{B}, the last power in the first group should be \ensuremath{x^q}, not \ensuremath{x^m}. The corresponding numerator entry is \ensuremath{x^0\psi}, of degree \ensuremath{q}, and the next denominator power is \ensuremath{x^{q-1}}.}
\[
B = \left(\begin{array}{@{}llllll@{}}
x^{m+p-1}\psi, & x^{m+p-2}\psi & \ldots x^0\psi, & x^{q-1}, & x^{q-2}, & \ldots x^0\\
x^{m+p+q-1}, & x^{m+p+q-2}, & \ldots x^m, & x^{q-1}, & x^{q-2}, & \ldots x^0
\end{array}\right).
\]
It is easy to see that the determinant $A$ has the value $c_0{}^p$ and the determinant $B$ the value $c_0{}^{m+p}$.

If we now interchange the rows in $R_{f,\varphi\psi}$ so that the last $m$ rows come immediately after the first $p$ rows, while the $q$ rows that lay between them come last, then by no.~\XR{139} $R_{f,\varphi\psi}$ changes by the factor $(-1)^{mq}$; but the order of the quantities in the numerator of $R_{f,\varphi\psi}$ then agrees with the order of the quantities in the denominator of $A$, so multiplying by $A$ gives
\[
\begin{gathered}
c_0{}^p\cdot R_{f,\varphi\cdot\psi} =\\
(-1)^{mq}\left(\begin{array}{@{}lllllllll@{}}
x^{p-1}f\psi, & x^{p-2}f\psi, & .., & x^0f\psi, & x^{m-1}\varphi\psi, & .., & x^0\varphi\psi, & x^{q-1}f, & ..x^0f\\
x^{m+p+q-1}, & x^{m+p+q-2}, & .., & \hdotsfor{5} & \hfill x^0
\end{array}\right).
\end{gathered}
\]
\Folio{163}If we divide this determinant by $B = c_0{}^{m+p}$, we get:
\[
\setlength{\arraycolsep}{3pt}
\frac{c_0{}^p\cdot R_{f,\varphi\cdot\psi}}{c_0{}^{m+p}} =
(-1)^{mq}\left(\begin{array}{@{}lllllll@{}}
x^{p-1}f\cdot\psi, & x^{p-2}f\cdot\psi, & \ldots x^0\cdot f\psi, & x^{m-1}\varphi\cdot\psi & \ldots x^0\cdot\varphi\psi, & x^{q-1}f & ..x^0f\\
x^{m+p-1}\psi, & x^{m+p-2}\psi, & \ldots x^m\psi, & x^{m-1}\psi & \ldots x^0\cdot\psi, & x^{q-1} & \ldots x^0
\end{array}\right).
\]

\Art{154}{154}{154. Computing and factoring Rf,φ·ψ}\textit{Computing and factoring $R_{f,\varphi\cdot\psi}$.} If we differentiate here with respect to the quantities in the denominator, we get the following result:
\weq{I}{\setlength{\arraycolsep}{2.5pt}\begin{gathered}
R_{f,\varphi\cdot\psi} = (-1)^{m\cdot q}\cdot c_0{}^m\times\\
\begin{vmatrix}
a_0 & a_1 & a_2 & \hdotsfor{2} & a_m & 0 & 0 & \hdotsfor{2} & 0 & 0 & 0..0\\
0 & a_0 & a_1 & \hdotsfor{2} & a_{m-1} & a_m & 0 & \hdotsfor{2} & 0 & 0 & 0..0\\
0 & 0 & a_0 & \hdotsfor{2} & a_{m-2} & a_{m-1} & a_m & \hdotsfor{2} & 0 & 0 & 0..0\\
\hdotsfor{13}\\
0 & 0 & 0.. & a_0 & a_1 & \hdotsfor{3} & a_{m-2} & a_{m-1} & a_m & 0 & 0...\\
b_0 & b_1 & b_2.. & b_p & 0 & 0 & 0 & 0 & \hdotsfor{2} & 0 & 0 & 0...\\
0 & b_0 & b_1.. & b_{p-1} & b_p & 0 & 0 & 0 & \hdotsfor{2} & 0 & 0 & 0...\\
0 & 0 & b_0 & \ldots & b_{p-1} & b_p & 0 & 0 & \hdotsfor{2} & 0 & 0 & 0..0\\
\hdotsfor{13}\\
0 & 0 & \hdotsfor{4} & b_0 & \ldots & b_{p-2} & b_{p-1} & b_p & 0 & 0..0\\
0 & 0 & 0 & \ldots & e_{11} & e_{12} & e_{13} & \hdotsfor{3} & e_{1m} & e_{1,m+1} & ..e_{1,m+q}\\
0 & 0 & 0 & \ldots & 0 & e_{22} & e_{23} & \hdotsfor{3} & e_{2m} & e_{2,m+1} & ..e_{2,m+q}\\
0 & 0 & \hdotsfor{2} & 0 & 0 & e_{33} & \hdotsfor{3} & e_{3m} & e_{3,m+1} & ..e_{3,m+q}\\
\hdotsfor{13}\\
0 & 0 & 0 & \hdotsfor{5} & e_{qq} & e_{q,q+1} & \hdotsfor{2} & e_{q,m+q}
\end{vmatrix}.
\end{gathered}}
The elements $e_{ik}$ of the last $q$ rows of this determinant are the derivatives of the quantities $x^{q-1}\cdot f,\ x^{q-2}\cdot f\ldots x^0\cdot f$ with respect to $x^{m-1}\cdot\psi,\ x^{m-2}\cdot\psi\ldots x^0\cdot\psi,\ x^{q-1},\ x^{q-2}\ldots x^0$, and we find them by expressing the functions $x^\nu\cdot f$, as in no.~\XR{149}, in the form
\[
x^\nu\cdot f = \psi\cdot g_\nu(x) + h_\nu(x),
\]
where $g_\nu(x)$ is of degree $m+\nu-q$ and $h_\nu(x)$ of degree $q-1$. In particular, the $q^2$ elements cut out by the last $q$ columns are the derivatives of the $q$ remainders $h_\nu(x)$ with respect to $x^{q-1},\ x^{q-2}\ldots x^0$.

If we therefore use Laplace's theorem to split the determinant we found into its two factors, the first, as we can see at once, is the resultant
\weq{II}{\FolioM{164}
R_{f,\varphi} = \begin{vmatrix}
a_0 & a_1 & a_2 & \ldots & a_m & 0 & 0 & \ldots & 0\\
0 & a_0 & a_1 & \hdotsfor{2} & a_m & 0 & \ldots & 0\\
0 & 0 & a_0 & \hdotsfor{2} & a_{m-1} & a_m & \ldots & 0\\
\hdotsfor{9}\\
0 & 0 & 0 & \ldots & a_0 & a_1 & a_2 & \ldots & a_m\\
b_0 & b_1 & b_2 & \ldots & b_p & 0 & 0 & \hdotsfor{2}\\
0 & b_0 & b_1 & \ldots & b_{p-1} & b_p & 0 & \hdotsfor{2}\\
0 & 0 & b_0 & \ldots & b_{p-2} & b_{p-1} & b_p & \hdotsfor{2}\\
\hdotsfor{9}\\
0 & 0 & 0 & \hdotsfor{3} & b_0 & b_1\ \ldots & b_p
\end{vmatrix}.
}
But the second factor—cf. no.~\XR{149}—is the Jacobian of the $q$ remainders of degree $q-1$ that we get by dividing $x^{q-1}\cdot f,\ x^{q-2}\cdot f\ldots,\ x^0\cdot f$ by $\psi$, and is thus nothing other than the resultant of $f$ and $\psi$ apart from a numerical factor. For by no.~\XR{148}
\weq{III}{
R_{f,\psi} = (-1)^{mq}\cdot c_0{}^m\cdot
\left(\begin{array}{@{}lll@{}}
x^{q-1}\cdot f, & x^{q-2}\cdot f\ldots & x^0f\\
x^{q-1}, & x^{q-2} \GDots & x^0
\end{array}\right).
}
The Jacobian on the right is precisely the second factor of determinant (I), so if we substitute in (I) the values of the factors from (II) and (III), we get:
\[
R_{f,\varphi\cdot\psi} = (-1)^{mq}\cdot c_0{}^m\cdot R_{f,\varphi}\cdot R_{f,\psi}\cdot \frac{1}{(-1)^{mq}c_0{}^m},
\]
or:
\[
R_{f,\varphi\cdot\psi} = R_{f,\varphi}\cdot R_{f,\psi}.
\]

\Art{155}{155}{155. Example}\textit{Example} 1. I take the resultant of the function\footnote{Translator's note: The term in \ensuremath{x} should be \ensuremath{a_2x}, not \ensuremath{a_1x}, as in \ensuremath{y_2/\psi} on the following page.}
\[
f = a_0x^3 + a_1x^2 + a_1x + a_3
\]
and the product $\varphi\cdot\psi$, where
\[
\begin{aligned}
\varphi &= b_0x^2+b_1x+b_2\\
\psi &= c_0x+c_1.
\end{aligned}
\]
It is given first by
\[
R_{f,\varphi\cdot\psi} =
\left(\begin{array}{@{}llllll@{}}
x^2f, & xf, & f, & x^2\varphi\psi, & x\varphi\psi, & \varphi\psi\\
x^5, & x^4, & x^3, & x^2, & x^1, & x^0
\end{array}\right),
\]
or, after the appropriate transformations, by
\[
R_{f,\varphi\cdot\psi} = (-1)^3\cdot c_0{}^3
\left(\begin{array}{@{}llllll@{}}
xf\psi, & f\psi, & x^2\varphi\psi, & x\varphi\psi, & x^0\varphi\psi, & f\\
x^4\psi, & x^3\psi, & x^2\psi, & x^1\psi, & x^0\psi, & x^0
\end{array}\right).
\]
We denote the quantities in the numerator by $y_1,\ y_2\ldots y_6$, and write them in the form:
\[
\FolioM{165}\begin{aligned}
y_1 &= \psi\,(x^4a_0+x^3a_1+x^2a_2+xa_3)\\
y_2 &= \psi\,(x^3a_0+x^2a_1+xa_2+a_3)\\
y_3 &= \psi\,(x^4b_0+x^3b_1+x^2b_2)\\
y_4 &= \psi\,(x^3b_0+x^2b_1+xb_2)\\
y_5 &= \psi\,(x^2b_0+xb_1+b_2)\\
y_6 &= \psi\left(x^2\frac{a_0}{c_0}+x\frac{(a_1c_0)}{c_0{}^2}+\frac{c_0{}^2a_2-(c_0a_1)c_1}{c_0{}^3}\right)+\frac{a^3c_0{}^3-a_2c_0{}^2c_1+c_1{}^2c_0a_1-c_1{}^3a_0}{c_0{}^3}\\
&= \psi\,(x^2e_{11}+xe_{12}+e_{13})+e_{14}.
\end{aligned}
\]
The partial derivatives of these six quantities\footnote{Translator's note: In \ensuremath{y_6} read \ensuremath{a_3} for \ensuremath{a^3}. The symbols in parentheses are those of no.~\XR{149}: \ensuremath{(a_1c_0)=a_1c_0-a_0c_1} and \ensuremath{(c_0a_1)=c_0a_1-c_1a_0}.} with respect to $x^4\psi,\ x^3\psi,\ x^2\varphi,\ x^1\psi,\ x^0\psi,\ x^0$ therefore give the determinant:\footnote{Translator's note: The third quantity should be \ensuremath{x^2\psi}, not \ensuremath{x^2\varphi}, as the denominator of the preceding transformed determinant shows.}
\[
\Delta =
\begin{vmatrix}
a_0 & a_1 & a_2 & a_3 & 0 & 0 \\
0 & a_0 & a_1 & a_2 & a_3 & 0 \\
b_0 & b_1 & b_2 & 0 & 0 & 0 \\
0 & b_0 & b_1 & b_2 & 0 & 0 \\
0 & 0 & b_0 & b_1 & b_2 & 0 \\
0 & 0 & e_{11} & e_{12} & e_{13} & e_{14}
\end{vmatrix},
\]
or
\[
\Delta = e_{14}\cdot
\begin{vmatrix}
a_0 & a_1 & a_2 & a_3 & 0 \\
0 & a_0 & a_1 & a_2 & a_3 \\
b_0 & b_1 & b_2 & 0 & 0 \\
0 & b_0 & b_1 & b_2 & 0 \\
0 & 0 & b_0 & b_1 & b_2
\end{vmatrix}.
\]
But the first factor $e_{14}$ is nothing other than $\dfrac{(-1)^3\cdot R_{f,\psi}}{c_0{}^3}$; for\footnote{Translator's note: The third term of the expansion of \ensuremath{R_{f,\psi}} should be \ensuremath{+c_0{}^2a_2c_1}, not \ensuremath{+c_0{}^2a_2c_0}. The cofactor of \ensuremath{a_2} is \ensuremath{c_0{}^2c_1}.}
\[
R_{f,\psi} =
\begin{vmatrix}
a_0 & a_1 & a_2 & a_3 \\
c_0 & c_1 & 0 & 0 \\
0 & c_0 & c_1 & 0 \\
0 & 0 & c_0 & c_1
\end{vmatrix}
= a_0c_1{}^3 - c_0c_1{}^2a_1 + c_0{}^2a_2c_0 - c_0{}^3a_3.
\]
So we do indeed get:
\[
R_{f,\varphi\cdot\psi} =
\begin{vmatrix}
a_0 & a_1 & a_2 & a_3 & 0 \\
0 & a_0 & a_1 & a_2 & a_3 \\
b_0 & b_1 & b_2 & 0 & 0 \\
0 & b_0 & b_1 & b_2 & 0 \\
0 & 0 & b_0 & b_1 & b_2
\end{vmatrix}
\cdot
\begin{vmatrix}
a_0 & a_1 & a_2 & a_3 \\
c_0 & c_1 & 0 & 0 \\
0 & c_0 & c_1 & 0 \\
0 & 0 & c_0 & c_1
\end{vmatrix}
= R_{f,\varphi}\cdot R_{f,\psi}.
\]

\Folio{166}\textit{Example} 2. If \textit{in particular} $\varphi$ is a constant\footnote{Translator's note: The constant factor here should be \ensuremath{\psi}, not \ensuremath{\varphi}. The formula on the next line is obtained by putting \ensuremath{\psi=\lambda} in the product rule of no.~\XR{154} and leaving \ensuremath{\varphi} arbitrary.}, say equal to $\lambda$, we get:
\[
R_{f,\lambda\varphi} = R_{f,\varphi}\cdot R_{f,\lambda}.
\]
But the resultant of a function of the $m^{\mathrm{th}}$ degree and a constant $\lambda$ is given by
\[
R_{f,\lambda} =
\begin{vmatrix}
\lambda & 0 & 0 & \hdotsfor{2} & 0\\
0 & \lambda & 0 & \hdotsfor{2} & 0\\
0 & 0 & \lambda & \hdotsfor{2} & 0\\
\hdotsfor{6}\\
\hdotsfor{6}\\
0 & 0 & \hdotsfor{2} & 0 & \lambda
\end{vmatrix}
= \lambda^m.
\]
For by the definition of the resultant in nos.~\XR{130} and \XR{131}, it is a determinant that contains the constants of one function in as many rows as the degree of the other function indicates; in our case, then, it must contain the coefficients of $f$ in zero rows and those of $\lambda$ in $m$ rows. Accordingly,
\[
R_{f,\lambda\varphi} = \lambda^m\cdot R_{f,\varphi}.
\]

\SecMark{The fundamental theorem of algebra}\GSec{12}{The \Example{30}fundamental theorem of algebra.}

\Art{156}{156}{156. The transcendental part of the proof}\textit{The transcendental part of the proof.} As is well known, Gauss proved the theorem:\footnote{Translator's note: The last term of the equation should be \ensuremath{a_n}, not \ensuremath{a^n}.} ``If
\[
f(x) = x^n + a_1x^{n-1} + a_2x^{n-2} + \cdots + a^n = 0
\]
is an equation of the $n^{\mathrm{th}}$ degree with real coefficients throughout, then there is always a real or imaginary value $x=\xi_1$ for which the equation vanishes identically.''

Here we follow Gauss's third proof of this theorem, which Gordan has reduced essentially to elimination, and thus to operations on determinants. (Cf. M. A., vol. X, 252.) As we know, the proof cannot be given by purely algebraic considerations alone. But we can carry on the proof within algebra from the moment we have convinced ourselves that every equation of odd degree has, in any case, a value of $x$ for which it holds. And to see this, we need only substitute for $x$ in $f$ a value $\xi_1 > \Sigma a_g$, where $\Sigma a_g$ is to be the sum of all the coefficients taken in absolute value;
\Folio{167}then the first term $(\Sigma a_g)^n$ of the equation exceeds all the others in absolute value. Thus, according as we put in $x=+\Sigma a_g$ or $x=-\Sigma a_g$, the result of the substitution will be positive or negative.\footnote{Translator's note: The argument first chooses \ensuremath{\xi_1>\Sigma a_g} but then uses \ensuremath{\Sigma a_g} itself. With the chosen test point the leading term at the positive endpoint is \ensuremath{\xi_1^n}, and the endpoints should be \ensuremath{+\xi_1} and \ensuremath{-\xi_1} throughout. Taking \ensuremath{\xi_1>\max(1,\Sigma a_g)} gives strict dominance over the sum of the remaining terms. The printed endpoints themselves also work if the leading coefficient 1 is included in the sum.} So there must be a value between $+\Sigma a_g$ and $-\Sigma a_g$ that makes $f(x)$ vanish, and we can find it by drawing these bounds closer and closer together. It is in this, then—in giving the two bounds and in being able to narrow them—that the transcendental character of the proof lies.

From this point on, however, we can leave the transcendental domain and, on the assumption that every equation of \textit{odd} degree with real coefficients has a \Example{47}linear factor, show by purely algebraic means:
\begin{quote} ``Every equation has a linear factor.'' \end{quote}

\Art{157}{157}{157. Plan for the algebraic part of the proof}\textit{Plan for the algebraic part of the proof.} Our problem is to specify the operations by which we get to the linear factor. That will also prove that it exists. To do this we use a certain recursive procedure, ordering the equations by how hard they are to solve. If we then assume that every equation that is easier to solve has a linear factor, we can show that every equation that is harder to solve must have one too. To that end we will prove that every equation $f(x)=0$ can always be split into two factors, at least one of which, when set equal to zero, is easier to solve than the equation $f(x)=0$ itself, except in a single case, which we will treat separately.

\Art{158}{158}{158. Classification of equations by how easily they can be solved}\textit{Classification of equations by how easily they can be solved.} We can write every integer $n$ in the form
\[ n = 2^{\mu}\cdot \nu, \]
where $\nu$ is an odd number and $\mu$ can take all values from 0 to $\infty$. For $\mu=0$ we get all the odd numbers. By no.~\XR{156}, all equations whose degree is
\[ n = 2^{0}\cdot \nu \]
are to be counted as easier to solve than all the rest, and the smaller the odd number $\nu$, the easier they are to solve.

Next come all equations of degree
\[ n = 2^{1}\cdot \nu, \]
then those of degree
\[ n = 2^{2}\cdot \nu\, , \quad \text{etc.}, \]
\Folio{168}and finally, in general, the equations of degree
\[ n = 2^{\mu}\cdot \nu. \]
In this sense, then, an equation of the fourth degree, for example, is counted as harder to solve than one of the sixth degree, but easier than one of the twelfth.

We then assume that every equation that is easier to solve, that is, every equation whose degree is\footnote{Translator's note: In the first alternative the degree should be written \ensuremath{2^{\varrho}\cdot\nu'}, with \ensuremath{\nu'} an arbitrary positive odd integer, not necessarily the odd part of the degree under consideration. For example, the comparison just made puts degree six before degree four despite their different odd parts.}
\[ n = 2^{\varrho}\cdot \nu \quad \text{or} \quad n = 2^{\mu}\cdot \overline{\nu}, \]
where $\varrho<\mu$, and $\overline{\nu}<\nu$, has a linear factor. Then we can show that $f=0$, of degree
\[ n = 2^{\mu}\cdot \nu, \]
has one too. For if we suppose for the moment that $f=0$ has any real or imaginary factor at all, we can easily show that this factor, set equal to zero, represents an equation that is easier to solve than $f(x)=0$.

\Art{159}{159}{159. Assumption: f(x)=0 has a real factor}\textit{Assumption: $f(x)=0$ has a real factor.} Suppose it has already been shown that $f=0$ has a factor $\varphi(x)$ of degree $n_1$ with real coefficients. Then
\begin{align*}
f &= \varphi\GDeg{n_1}{x}\cdot\psi\GDeg{n_2}{x},\\
\tag*{where} n_1 &= 2^{\mu_1}\cdot\nu_1\\
n_2 &= 2^{\mu_2}\cdot\nu_2,\\
\tag*{hence} n &= n_1+n_2 = 2^{\mu}\cdot\nu = 2^{\mu_1}\cdot\nu_1 + 2^{\mu_2}\cdot\nu_2.
\end{align*}
If $\mu_1\leqq \mu$, then $\varphi$ is easier to solve than $f$, since in the least favorable case we must then have $\nu_1<\nu$; so $\varphi$ has a linear factor, and consequently $f$ does too. But if $\mu_1>\mu$, say $\mu_1=\mu+\varrho$, then
\begin{align*}
n &= 2^{\mu}\cdot\nu = 2^{\mu+\varrho}\cdot\nu_1 + 2^{\mu_2}\cdot\nu_2,\\
\tag*{or} 2^{\mu_2}\cdot\nu_2 &= 2^{\mu}(\nu-2^{\varrho}\cdot\nu_1).
\end{align*}
Now $\nu-2^{\varrho}\cdot \nu_1$ is certainly odd, since $\nu$ is odd and by assumption $\varrho$ cannot be zero. Thus
\begin{align*}
\mu_2 &= \mu\\
\tag*{and} \nu_2 &= \nu-2^{\varrho}\cdot\nu_1\\
\tag*{or} \nu_2 &< \nu,
\end{align*}
and so in this case the factor $\psi(x)$ is an equation easier to solve than $f(x)$, and $f(x)=0$ therefore has a linear factor, since by assumption $\psi(x)$ has one.

\Folio{169}So we have the following result: As soon as $f(x)=0$ has a real factor $\varphi(x)$, it has a linear factor as well.

\Art{160}{160}{160. Assumption: f(x)=0 has an imaginary factor}\textit{Assumption: $f(x)=0$ has an imaginary factor.} Suppose $f(x)=0$ has the factor
\[ \varphi(x) = p(x)+i\cdot q(x) = p+iq. \]
Then, since only real coefficients are to occur in $f=0$, it must also have the factor
\[ \chi(x) = p(x)-iq(x) = p-iq. \]
If $\varphi(x)$ and $\chi(x)$ have a divisor in common, this can only come from $p(x)$ and $q(x)$ having that same divisor in common, which must consequently be real. But then it follows that $f(x)$ too has this real factor, and thus a linear factor as well.

But if $\varphi(x)$ and $\chi(x)$ have no common divisor, then by no.~\XR{128} $(n)$ we can find two functions $A(x)$ and $B(x)$ such that
\weq{1}{A\GDeg{n_1-1}{x}\cdot\varphi\GDeg{n_1}{x} + B\GDeg{n_1-1}{x}\,\chi\GDeg{n_1}{x} = 1 = A\cdot(p+iq)+B\cdot(p-iq).}
Besides, $f$ can be written in the forms
\weq{2}{\begin{cases} f = [p(x)+iq(x)]L(x) = [p+iq]\cdot L \\ f = [p(x)-iq(x)]M(x) = [p-iq]\cdot M. \end{cases}}
Multiplying equation (1) by $f(x)$ gives
\[ f(x) = A\cdot f\cdot(p+iq) + B\cdot f\cdot(p-iq), \]
or, by relations (2),
\[ f(x) = A\cdot M\cdot(p^2+q^2) + B\cdot L\cdot(p^2+q^2) \]

\begin{align*}
\tag*{or} f(x) &= (p^2+q^2)(A\cdot M + B\cdot L).
\end{align*}
Now $p^2+q^2$ is real, and as long as the degree of $p^2+q^2<n$, and hence that of $\varphi<\tfrac{n}{2}$, it follows that $f$ has a real factor in this case too. Had $\varphi(x)$ been of degree $\varrho>\tfrac{n}{2}$, we could have drawn the same conclusions about the other factor $\psi(x)$, so that by no.~\XR{159}, $f(x)$ has a linear factor in either case. The case in which the degree of $\varphi(x)=p(x)+iq(x)$ equals $\tfrac{n}{2}$, so that $p^2+q^2$ has the same degree in $x$ as $f(x)$ itself, needs to be examined separately. We have thus arrived at the following result:
\begin{quote} \Folio{170}``If $f(x)=0$ has any real factor at all, or an imaginary factor of degree $n_1<\tfrac{n}{2}$, then $f(x)=0$ always has a linear factor as well.'' \end{quote}

It remains, then, to prove: 1) that every equation $f(x)=0$ must have some factor $\varphi(x)$; 2) that if this factor is of the form $p(x)+iq(x)$ and of degree $\tfrac{n}{2}$, then either the assumption that $p(x)$ and $q(x)$ have no common factor leads to a contradiction, or, if it does not, a real factor is present a priori.

\Art{161}{161}{161. Proof that every equation can be split into factors}\textit{Proof that every equation can be split into factors.} To show that every equation $f(x)=0$ must have a factor, we form the two functions:
\weq{I}{\begin{cases} \dfrac{f(x+u)+f(x-u)}{2} = F(x) \\[9pt] \dfrac{f(x+u)-f(x-u)}{2u} = \Phi(x). \end{cases}}
Let $R_{F,\Phi}$ be the resultant of the two functions with respect to $x$. Multiplying the second equation by $u$ and adding it to the first gives
\[ f(x+u) = F(x) + u\,\Phi(x), \]
and by the theorem
\[ R_{f,\varphi} = R_{f+\lambda\varphi,\varphi} \quad \text{(cf. no.~\XR{145})}, \]
the resultant $R_{F,\Phi}$ of the two functions (I) agrees with the resultant $R_{f(x+u),\Phi(u)} = P_{(u)}$ of the two functions\footnote{Translator's note: The second index should be \ensuremath{\Phi(x)}: the resultant is formed with respect to \ensuremath{x}.}
\weq{II}{\begin{cases} f(x+u) \quad \text{and} \\ \dfrac{f(x+u)-f(x-u)}{2u} = \Phi(x). \end{cases}}
We can set this resultant $R_{f,\Phi} = P_{(u)}$ of the last two functions equal to zero and take it as an equation for $u$, and the question now is whether or not, as such, it is easier to solve than $f$. In the first case, by assumption $P_{(u)}=0$ then has a linear factor; that is, we can compute a value of $u$ for which $R_{f,\varphi}$ vanishes.\footnote{Translator's note: Here and in what follows \ensuremath{R_{f,\varphi}} stands for the resultant \ensuremath{R_{f,\Phi}} of the two functions (II).} If we put this particular value of $u$, which we will call $v$, into the two functions (II), they have a common factor, since $R_{f,\varphi}$ vanishes. Consequently $f(x+u)$ itself has a factor, and so does $f(x)$. This holds even if it happens that $v=0$. Now in fact
\Folio{171}$R_{f,\varphi} = P_{(u)} = 0$ is an equation easier to solve than $f(x) = 0$. For if we arrange $f(x+u)$ in powers of $x$ and $u$, we have
\[ f(x+u) = x^n + p_1x^{n-1} + p_2x^{n-2} + \cdots p_n, \]
where $p_1, p_2 \ldots p_n$ are functions of $u$ of the $1^{\mathrm{st}}$, $2^{\mathrm{nd}}$, $\ldots n^{\mathrm{th}}$ degrees, in that order. Likewise $\Phi$, in which the subtraction $f(x+u) - f(x-u)$ cancels the highest power of $x$ and the divisor $u$ also lowers the degree in $u$ by 1, will be of the form\footnote{Translator's note: The leading term should read \ensuremath{nx^{n-1}}, not \ensuremath{x^{n-1}}: the leading difference contributes \ensuremath{2nux^{n-1}} before division by \ensuremath{2u}. The degrees stated for the \ensuremath{q_j} are upper bounds. The centered difference quotient contains only even powers of \ensuremath{u}, so for odd \ensuremath{j} the degree is at most \ensuremath{j-1}.}
\[ \Phi = x^{n-1} + q_1x^{n-2} + q_2x^{n-3} + \cdots q_{n-1}, \]
where $q_1, q_2 \ldots q_{n-1}$ are functions of $u$ of the $1^{\mathrm{st}}$, $2^{\mathrm{nd}}$, $\ldots (n-1)^{\mathrm{th}}$ degrees, in that order. The resultant $R_{f,\varphi}$ in $u$ is thus (cf. no.~\XR{142}) of degree
\[ n(n-1). \]
Now on the other hand the two functions (I) contain the quantity $u$ only in even powers, as we see at once if we expand the individual binomials $(x\pm u)^\varrho$ and carry out the addition and subtraction. So their resultant, which agrees with that of the two functions (II), can only be a function of $u^2$, and consequently the substitution $u^2 = w$ reduces its degree to $\tfrac{n(n-1)}{2}$. Since $n = 2^\mu \cdot \nu$, we have
\[ \frac{n(n-1)}{2} = 2^{\mu-1} \cdot \nu \cdot (2^\mu \cdot \nu - 1), \]
or, since the factor $2^\mu \cdot \nu - 1$ is odd as long as $\mu > 0$, which we may always assume,
\[ \frac{n(n-1)}{2} = 2^{\mu-1} \cdot \bar{\nu}. \]
The degree of the resultant thus has a smaller $\mu$ than the degree of $f$; consequently the resultant has a root, which we may denote by $v = \sqrt{w}$, since $P_{(u)}$ is quadratic in $u$.\footnote{Translator's note: For a fixed root \ensuremath{w} of the resultant in the reduced variable, it is the equation \ensuremath{u^2=w} that is quadratic. The resultant \ensuremath{P_{(u)}} is a polynomial in \ensuremath{u^2}, of degree \ensuremath{n(n-1)} in \ensuremath{u}, as stated above.} If we put this value $u = v$ into $f = f(x+u)$ and $\varphi = \tfrac{f(x+u) - f(x-u)}{2u}$, then $R_{f,\varphi}$ vanishes, that is, $f(x+v)$ and $\varphi$ have a common divisor, and so $f(x)$ itself has a factor as well. If $v$ is real, so is this factor. But if $v$ is complex or purely imaginary, the factor of $f$ will in general be imaginary as well.

\Art{162}{162}{162. The exceptional case}\textit{The exceptional case.} The only case still to be dealt with, then, is the one in which this factor of $f(x)$ is complex and of degree $\tfrac{n}{2}$, namely
\[ \FolioM{172}\varphi(x) = p(x) + iq(x), \]
with $p(x)$ and $q(x)$ having no common divisor.

Let us, then, suppose that $\varphi(x)$ is of degree $\tfrac{n}{2}$. The other factor, its \Example{10}complex conjugate, is then
\begin{gather*}
\psi(x) = p(x) - iq(x) \quad \text{and}\\
f(x) = \varphi(x) \cdot \psi(x) = p^2 + q^2 \tag{1}
\end{gather*}
is assumed to be the only possible factorization of $f(x)$. But if $f(x)$ has the factor $\varphi(x)$, then $f(x+v)$ has the factor $\varphi(x+v)$, and $f(x+v)$ is of the form
\weq{2}{f(x+v) = \varphi(x+v) \cdot \psi(x+v).}
Likewise,
\weq{3}{f(x-v) = \varphi(x-v) \cdot \psi(x-v).}
Now by assumption $f(x+v)$ is to admit no factorization other than the one indicated in (1); and since in addition
\[ \Phi = \frac{f(x+v) - f(x-v)}{2v} \]
has a common factor with $f(x+v)$, this factor is common not only to
\begin{align*}
f(x+v) &= \varphi(x+v)\cdot\psi(x+v),\\
\tag*{but also to} f(x-v) &= \varphi(x-v)\cdot\psi(x-v).
\end{align*}
This is possible only if either
\[
\begin{array}{@{}l@{\quad}l@{}}
1) & \varphi(x+v) = \varphi(x-v) \quad \text{or}\\
2) & \psi(x+v) = \psi(x-v) \quad \text{or}\\
3) & \varphi(x+v) = \psi(x-v) \quad \text{or}\\
4) & \psi(x+v) = \varphi(x-v).
\end{array}
\]
We can first show that the first two assumptions lead to contradictions.

For in the first case
\[ \varphi(x-v) - \varphi(x+v) \]
would have to be identically zero. This is possible only if the coefficients of the powers of $x$ vanish individually. But this expression is of degree $\tfrac{n}{2} - 1$ in $x$, and the term with the power $x^{\frac{n}{2}-1}$ comes solely from the difference $(x-v)^{\frac{n}{2}} - (x+v)^{\frac{n}{2}}$, so it has the
\Folio{173}coefficient $-n \cdot v$. Since $v$ is not zero, this identity is impossible. The same reasoning shows that the second case cannot occur either.

As for the third assumption
\[ \varphi(x+v) = \psi(x-v), \]
let us first suppose that $v$ is a complex quantity, so that the identity
\weq{I}{\varphi(x+\alpha+i\beta) = \psi(x-\alpha-i\beta)}
holds, or, written out in full,
\[ p(x+\alpha+i\beta) + iq(x+\alpha+i\beta) = p(x-\alpha-i\beta) - iq(x-\alpha-i\beta). \]
If we interchange $i$ and $-i$ here, we get
\[ p(x+\alpha-i\beta) - iq(x+\alpha-i\beta) = p(x-\alpha+i\beta) + iq(x-\alpha+i\beta), \]
or
\weq{II}{\psi(x+\alpha-i\beta) = \varphi(x-\alpha+i\beta).}
Replacing $x$ by $x-2\alpha$ in (I) gives
\weq{III}{\varphi(x-\alpha+i\beta) = \psi(x-3\alpha-i\beta),}
and so, comparing (II) and (III), we get
\[ \psi(x-i\beta+\alpha) = \psi(x-i\beta-3\alpha). \]
Since this identity is to hold for every value of $x$, the coefficients of the powers of $x$ must vanish individually. So in particular the coefficient of the highest power still occurring in the identity, $x^{\frac{n}{2}-1}$, must be zero. This coefficient comes solely from the difference
\[ \{x + (\alpha - i\beta)\}^{\frac{n}{2}} - \{x - (3\alpha + i\beta)\}^{\frac{n}{2}}, \]
so it is
\[ \frac{n}{2}(\alpha - i\beta) + \frac{n}{2}(3\alpha + i\beta) = 2n\alpha. \]
It follows that $\alpha$ itself must vanish, that is, $v$ cannot be a complex quantity. But if $v$ is purely imaginary, so that
\[ v = i\beta, \]
our assumption (3) becomes
\[ \varphi(x+i\beta) = \psi(x-i\beta) \]
\begin{equation*}
\tag*{or:} \FolioM{174}p(x+i\beta) + iq(x+i\beta) = p(x-i\beta) - iq(x-i\beta).
\end{equation*}
Thus if the left side has the form
\[ A + iB, \]
the right side, since it comes from the left by interchanging $i$ and $-i$, must be given by
\[ A - iB. \]
But since the two expressions are to be equal, we must have
\[ B = 0. \]
Then, however, $\varphi(x+i\beta)$ has only real coefficients, so $f(x+v)$ has a real factor $A(x)$ and thus also has a linear factor. The same results follow in the same way when we discuss the fourth assumption.

We come to the conclusion: If the imaginary factor $\varphi = p(x) + iq(x)$ of $f$ is of degree $\tfrac{n}{2}$, then, provided $p(x)$ and $q(x)$ have no common divisor, $f(x+v)$ has a real factor, hence a linear factor, and so $f(x)$ too has a linear factor.

This proves, then, that $f(x) = 0$ must in every case have a linear factor. We find it by applying the operations described in no.~\XR{161} over and over until we finally reach a resultant for which $\mu = 0$, and which is thus of odd degree.

\textit{Remark.} From the fact that every equation of the $n^{\mathrm{th}}$ degree has at least one root, it follows at once that it has $n$ roots. For if we divide the equation by the one linear factor, the quotient is a function of the $(n-1)^{\mathrm{th}}$ degree, which, when set equal to zero, must have a root just as the original equation does.

\SecMark{Relation between the resultant and the roots of equations}\GSec{13}{Relation between the resultant and the roots of equations.}

\Art{163}{163}{163. Computing the common roots of two equations}\textit{Computing the common roots of two equations.} If
\[
\begin{aligned}
f(x) &= x^m + a_1x^{m-1} + a_2x^{m-2} + \cdots + a_m = 0\\
\varphi(x) &= x^n + b_1x^{n-1} + b_2x^{n-2} + \cdots + b_n = 0
\end{aligned}
\]
are two equations of the $m^{\mathrm{th}}$ and $n^{\mathrm{th}}$ degrees, both satisfied by the common value $x = \alpha$, then we can find the
\Folio{175}value of this \Example{32}common root as follows. We form the $m+n-2$ equations
\weq{I}{
\left\{
\begin{array}{@{\,}l@{\quad}l@{}}
\alpha^0 f(\alpha) = 0, & \alpha f(\alpha) = 0, \cdots \alpha^{n-2} f(\alpha) = 0\\
\alpha^0 \varphi(\alpha) = 0, & \alpha \varphi(\alpha) = 0, \cdots \alpha^{m-2} \varphi(\alpha) = 0.
\end{array}
\right.
}
They are linear and homogeneous in the $m+n-1$ unknowns
\[
\alpha^0, \quad \alpha^1, \quad \alpha^2 \ldots \alpha^{m+n-2},
\]
so by no.~\XR{102} we can determine their values uniquely.

In the special case $m=n$, instead of the system of equations (I) we can use $n-1$ equations of the system
\weq{II}{
p_i = c_{i1}\alpha^{n-1} + c_{i2}\alpha^{n-2} + \cdots c_{in}\alpha^0 = 0.
}
These are (cf. no.~\XR{148})\footnote{Translator's note: The expansion referred to is formula (I) of no.~\XR{151}.} the coefficients of $y^{n-i}$ in the expansion of the function
\[
\frac{1}{y-x}\{f(x)\varphi(y) - \varphi(x)f(y)\} = \sum_{i=1}^{i=n} p_i y^{n-i},
\]
and they plainly vanish for $x=\alpha$ whenever both $f(\alpha)$ and $\varphi(\alpha)$ vanish.

The system (II) is again linear and homogeneous in the $n$ unknowns
\[
\alpha^0, \quad \alpha^1, \quad \alpha^2 \ldots \alpha^{n-1}.
\]
If the two functions $f$ and $\varphi$ have more than one linear factor in common, then of course we cannot determine them this way, as is already clear from the fact that both system (I) and system (II) are systems of homogeneous linear equations and as such admit only a single solution.

\Art{164}{164}{164. The derivatives of the resultant}\textit{The derivatives of the resultant.} In no.~\XR{131} we had found the following expression for the resultant $R_{f,\varphi}$:
\[
R_{f,\varphi} = \overline{A}\GDeg{n-1}{x}\,f\GDeg{m}{x} + \overline{B}\GDeg{m-1}{x}\,\varphi\GDeg{n}{x}.
\]
Differentiating this equation with respect to a coefficient of $f$ or $\varphi$, say $a_\nu$, we get\footnote{Translator's note: By no.~\XR{163}, \ensuremath{a_\nu} is the coefficient of \ensuremath{x^{m-\nu}} in \ensuremath{f}, not of \ensuremath{x^{n-\nu}}. The differentiated display should therefore have \ensuremath{x^{m-\nu}}; (1) should have \ensuremath{\alpha^{m-\nu}}; (2) should have \ensuremath{\alpha^{m-\mu}}; and the right-hand side of the resulting proportion should read \ensuremath{\alpha^{m-\nu}:\alpha^{m-\mu}}.}
\[
\frac{\partial R_{f,\varphi}}{\partial a_\nu} = \frac{\partial \overline{A}}{\partial a_\nu}\cdot f + \overline{A}\cdot x^{n-\nu} + \frac{\partial \overline{B}}{\partial a_\nu}\cdot \varphi.
\]
Now if $\alpha$ is a common root of the two equations $f$ and $\varphi$, then, since $f(\alpha)=0$, $\varphi(\alpha)=0$, this gives the relation
\weq{1}{
\frac{\partial R_{f,\varphi}}{\partial a_\nu} = \overline{A}\GDeg{n-1}{\alpha}\cdot \alpha^{n-\nu}.
}
\Folio{176}Since we likewise get
\weq{2}{
\frac{\partial R_{f,\varphi}}{\partial a_\mu} = \overline{A}\GDeg{n-1}{\alpha}\cdot \alpha^{n-\mu},
}
these two relations give the proportion
\[
\frac{\partial R_{f,\varphi}}{\partial a_\nu} : \frac{\partial R_{f,\varphi}}{\partial a_\mu} = \alpha^{n-\nu} : \alpha^{n-\mu}.
\]
Thus we see that the partial derivatives of the resultant with respect to the coefficients of $f$ or $\varphi$ are proportional, in order, to the various powers of the common root $\alpha$. Among other things, we can use this property to derive a series of partial differential equations that are characteristic equations for the resultant.

\Art{165}{165}{165. Relation between the coefficients and roots of an equation}\textit{Relation between the coefficients and \Example{74}roots of an equation.} The fact that every equation of the $n^{\mathrm{th}}$ degree has $n$ roots $\alpha_1 \alpha_2 \ldots \alpha_n$ and can therefore be split into a product of $n$ linear factors shows that the coefficients of the equation are intimately related to its roots. In fact, we find these relations directly by comparing coefficients of equal powers of $x$ in the two representations of the equation $f$:\footnote{Translator's note: The last factor in the first display should be \ensuremath{(x-\alpha_n)}, not \ensuremath{(x-\varrho_n)}: the roots have just been enumerated with the letter \ensuremath{\alpha}.}
\[
\begin{aligned}
f &= (x-\alpha_1)(x-\alpha_2)\cdots(x-\varrho_n) = 0\\
f &= x^n + a_1 x^{n-1} + a_2 x^{n-2} \cdots + a_{n-1}x + a_n = 0.
\end{aligned}
\]

In the familiar way, this gives the quantities $a_i$ expressed as \Example{67}symmetric functions of the roots
\[
\alpha_1 \quad \alpha_2 \quad \alpha_3 \ldots \alpha_n.
\]
We can also find these symmetric functions as follows.

We form the $n$ equations
\[
f(\alpha_1) = 0, \quad f(\alpha_2) = 0, \quad f(\alpha_3) = 0 \ldots f(\alpha_n) = 0,
\]
which are linear in the $n$ coefficients $a_1, a_2 \ldots a_n$ and therefore just suffice to compute them if all the roots are distinct.

The matrix of this system of equations for $a_0, a_1 \ldots a_n$ is given by
\weq{$A$}{
\begin{vmatrix}
\alpha_1{}^n, & \alpha_1{}^{n-1}, & \alpha_1{}^{n-2} & \ldots & 1\\
\alpha_2{}^n, & \alpha_2{}^{n-1}, & \alpha_2{}^{n-2} & \ldots & 1\\
\alpha_3{}^n, & \hdotsfor{3} & 1\\
\hdotsfor{5}\\
\alpha_n{}^n, & \alpha_n{}^{n-1}, & \alpha_n{}^{n-2} & \ldots & 1
\end{vmatrix}.
}
\Folio{177}As before (cf. no.~\XR{112}), let us denote by\footnote{Translator's note: The last of them should be \ensuremath{p_n}, as in the formulas below.}
\[
p_0, \quad p_1, \quad p_2 \ldots p_x
\]
the $n+1$ determinants of this matrix, taken with alternating signs, that result from omitting the $1^{\mathrm{st}}$, $2^{\mathrm{nd}}$, $\ldots (n+1)^{\mathrm{th}}$ columns, respectively. Then we have
\[
a_n = \frac{p_n}{p_0}, \quad a_{n-1} = \frac{p_{n-1}}{p_0}, \quad a_{n-2} = \frac{p_{n-2}}{p_0}, \ldots a_1 = \frac{p_1}{p_0}.
\]
Now the determinant $p_0$ is given by
\[
p_0 =
\begin{vmatrix}
\alpha_1{}^{n-1}, & \alpha_1{}^{n-2} & \ldots & 1\\
\alpha_2{}^{n-1}, & \alpha_2{}^{n-2} & \ldots & 1\\
\alpha_3{}^{n-1}, & \hdotsfor{2} & 1\\
\hdotsfor{4}\\
\alpha_n{}^{n-1}, & \alpha_n{}^{n-2} & \ldots & 1
\end{vmatrix}.
\]
But this determinant is nothing other than the product of differences\footnote{Translator's note: An ellipsis is missing between the second group of factors and the last. The complete product is \ensuremath{\prod_{1\le i<j\le n}(\alpha_i-\alpha_j)}: the determinant with powers in descending order has one factor for every pair of rows.} (cf. examples 2 and 3 in no.~\XR{40})
\[
\begin{array}{@{}r@{}l@{}r@{}}
\Delta_\alpha = (\alpha_1-\alpha_2) & (\alpha_1-\alpha_3)\,\ldots\, & (\alpha_1-\alpha_n)\\
 & (\alpha_2-\alpha_3)\,\ldots\, & (\alpha_2-\alpha_n)\\
 & & (\alpha_{n-1}-\alpha_n)\rlap{,}
\end{array}
\]
and from the example cited we see likewise that all the determinants of the matrix ($A$) are divisible by this product of differences; so in this way we do indeed get the coefficients $a_i$ expressed as integral symmetric functions of the roots.

\Art{166}{166}{166. Example}\textit{Example.} Let
\begin{gather*}
f(x) = x^4 + a_1 x^3 + a_2 x^2 + a_3 x + a_4 = 0\\
\tag*{and let} \alpha_1, \quad \alpha_2, \quad \alpha_3, \quad \alpha_4
\end{gather*}
be the roots of this equation. Then
\[
\begin{aligned}
f(\alpha_1) &= \alpha_1{}^4 + a_1\alpha_1{}^3 + a_2\alpha_1{}^2 + a_3\alpha_1 + a_4 = 0\\
f(\alpha_2) &= \alpha_2{}^4 + a_1\alpha_2{}^3 + a_2\alpha_2{}^2 + a_3\alpha_2 + a_4 = 0\\
f(\alpha_3) &= \alpha_3{}^4 + a_1\alpha_3{}^3 + a_2\alpha_3{}^2 + a_3\alpha_3 + a_4 = 0\\
f(\alpha_4) &= \alpha_4{}^4 + a_1\alpha_4{}^3 + a_2\alpha_4{}^2 + a_3\alpha_4 + a_4 = 0.
\end{aligned}
\]

The matrix of this system is
\weq{$A$}{
\begin{vmatrix}
\alpha_1{}^4 & \alpha_1{}^3 & \alpha_1{}^2 & \alpha_1 & 1\\
\alpha_2{}^4 & \alpha_2{}^3 & \alpha_2{}^2 & \alpha_2 & 1\\
\alpha_3{}^4 & \alpha_3{}^3 & \alpha_3{}^2 & \alpha_3 & 1\\
\alpha_4{}^4 & \alpha_4{}^3 & \alpha_4{}^2 & \alpha_4 & 1
\end{vmatrix}.
}
\Folio{178}The determinant
\[
p_0 =
\begin{vmatrix}
\alpha_1{}^3 & \alpha_1{}^2 & \alpha_1 & 1\\
\alpha_2{}^3 & \alpha_2{}^2 & \alpha_2 & 1\\
\alpha_3{}^3 & \alpha_3{}^2 & \alpha_3 & 1\\
\alpha_4{}^3 & \alpha_4{}^2 & \alpha_4 & 1
\end{vmatrix}
= \Delta_\alpha
\]
has the value
\[
p_0 = (\alpha_1-\alpha_2)(\alpha_1-\alpha_3)(\alpha_1-\alpha_4)(\alpha_2-\alpha_3)(\alpha_2-\alpha_4)(\alpha_3-\alpha_4) = \Delta_\alpha.
\]
Similarly we find
\[
\begin{aligned}
p_4 &= +\alpha_1\alpha_2\alpha_3\alpha_4 \cdot \Delta_\alpha \\
p_3 &= -(\alpha_1\alpha_2\alpha_3 + \alpha_1\alpha_2\alpha_4 + \alpha_1\alpha_3\alpha_4 + \alpha_2\alpha_3\alpha_4) \cdot \Delta_\alpha \\
p_2 &= +(\alpha_1\alpha_2 + \alpha_1\alpha_3 + \alpha_1\alpha_4 + \alpha_2\alpha_3 + \alpha_2\alpha_4 + \alpha_3\alpha_4) \cdot \Delta_\alpha \\
p_1 &= -(\alpha_1 + \alpha_2 + \alpha_3 + \alpha_4) \cdot \Delta_\alpha.
\end{aligned}
\]
Consequently, the relations we get between the coefficients and the roots of $f$ are
\[
\left.
\begin{aligned}
a_1 &= -\sum_{1}^{4} \alpha_i \\
a_2 &= +\sum_{1}^{4} \alpha_i \alpha_k \\
a_3 &= -\sum_{1}^{4} \alpha_i \alpha_k \alpha_\varrho \\
a_4 &= +\alpha_1 \alpha_2 \alpha_3 \alpha_4
\end{aligned}
\right\}
\quad i < k < \varrho.
\]

\Art{167}{167}{167. The power sums of the roots}\textit{The \Example{57}power sums of the roots.} Of the many other kinds of relations between the coefficients $a_i$ and the roots $\alpha_i$ of an equation, we will mention here only the relations between the coefficients and the sums
\[
s_\varrho = \alpha_1{}^\varrho + \alpha_2{}^\varrho + \alpha_3{}^\varrho + \cdots \alpha_n{}^\varrho
\]
of the powers of all the roots of an equation. If we form the first derivative of $f(x)$ in the form
\[
f'(x) = nx^{n-1} + (n-1)a_1 x^{n-2} + (n-2)a_2 x^{n-3} + \cdots a_{n-1}
\]
and also in the form
\[
f'(x) = \frac{f(x)}{x-\alpha_1} + \frac{f(x)}{x-\alpha_2} + \frac{f(x)}{x-\alpha_3} + \cdots \frac{f(x)}{x-\alpha_n},
\]
and compare the coefficients of equal powers of $x$ in the two expressions, we get the formulas known as ``\Example{52}Newton's identities'':\footnote{Translator's note: In the third line of (I), \ensuremath{a_2 s_3} should read \ensuremath{a_2 s_1}. In Newton's identity of index 3, the coefficient \ensuremath{a_2} multiplies the power sum of index \ensuremath{3-2=1}.}
\weq{I}{\FolioM{179}
\left\{\begin{array}{@{\,}l@{}}
s_1 + 1\cdot a_1 = 0\\
s_2 + a_1s_1 + 2\cdot a_2 = 0\\
s_3 + a_1s_2 + a_2s_3 + 3\cdot a_3 = 0\\
\hdotsfor{1}\\
s_{n-1} + a_1s_{n-2} + a_2s_{n-3} + \cdots (n-1)a_{n-1} = 0.
\end{array}\right.
}
Here $s_1, s_2, s_3 \ldots s_{n-1}$ denote the sums of all the first, second, third, $\ldots$ $(n-1)^{\mathrm{th}}$ powers of all the roots.

We get a second series of formulas to go with (I), for the higher power sums, as follows. Multiply $f(x) = 0$ by $x^m$, giving
\[
x^{n+m} + a_1 x^{n+m-1} + a_2 x^{n+m-2} + \cdots a_n x^m = 0.
\]
Since this equation still vanishes for each of the $n$ roots $\alpha_i$, it follows that
\[
\alpha_i^{n+m} + a_1 \alpha_i^{n+m-1} + a_2 \alpha_i^{n+m-2} + \cdots a_n \alpha_i^m = 0.
\]
Set $i = 1, 2, 3 \ldots n$ and add all $n$ relations. This gives
\[
s_{n+m} + a_1 s_{n+m-1} + a_2 s_{n+m-2} + \cdots a_n s_m = 0.
\]
For $m = 0, 1, 2 \ldots$, since $s_0 = n$, this yields the relations
\weq{II}{
\left\{\begin{array}{@{\,}l@{}l@{}l@{}r@{}}
s_n & {}+ a_1s_{n-1} & {}+ a_2s_{n-2} & {}+ \cdots n\,a_n = 0\\
s_{n+1} & {}+ a_1s_n & {}+ a_2s_{n-1} & {}+ \cdots a_ns_1 = 0\\
s_{n+2} & {}+ a_1s_{n+1} & {}+ a_2s_n & {}+ \cdots a_ns_2 = 0\\
\hdotsfor{4}\\
s_{n+m} & {}+ a_1s_{n+m-1} & \ \ldots & {}+ a_ns_m = 0.
\end{array}\right.
}
We will make use of these formulas (I) and (II) presently. They are linear in $s$ and in $a$, and so by the methods given in \S~8 we can easily express both the values of $s_\varrho$ as a function of the coefficients $a_i$ and the values of $a_i$ as a function of the power sums $s_\varrho$.

\Art{168}{168}{168. The resultant as a product of differences of roots}\textit{The resultant as a product of differences of roots.} Let
\[
f\GDeg{m}{x} = 0 \quad \text{and} \quad \varphi\GDeg{n}{x} = 0
\]
be two equations of the $m^{\mathrm{th}}$ and $n^{\mathrm{th}}$ degrees, the first having the roots
\[
\alpha_1, \quad \alpha_2, \quad \alpha_3 \ldots \alpha_m
\]
and the second the roots
\[
\beta_1, \quad \beta_2, \quad \beta_3 \ldots \beta_n.
\]
We may then ask under what
\Folio{180}condition the two equations have a common root. Now by Gauss's theorem, the equation $f(x) = 0$ can be written in the form
\weq{1}{
f(x) = (x - \alpha_1)(x - \alpha_2)(x - \alpha_3) \ldots (x - \alpha_m) = 0,
}
and likewise
\weq{2}{
\varphi(x) = (x - \beta_1)(x - \beta_2)(x - \beta_3) \ldots (x - \beta_n) = 0.
}
Substituting the roots $\beta_\varrho$ of the second equation into the first in turn, we get the results
\[
\begin{gathered}
f(\beta_\varrho) = (\beta_\varrho - \alpha_1)(\beta_\varrho - \alpha_2)(\beta_\varrho - \alpha_3) \ldots (\beta_\varrho - \alpha_m),\\
\varrho = 1, 2, 3 \ldots n.
\end{gathered}
\]
If any root $\beta_\varrho$ equals a root $\alpha_k$, then $f(\beta_\varrho)$ vanishes; conversely, the necessary and sufficient condition for a root $\beta_\varrho$ to equal a root $\alpha_k$ is that the product
\weq{3}{
f(\beta_1) \cdot f(\beta_2) \cdot f(\beta_3) \ldots f(\beta_n).
}
vanish. In exactly the same way,
\weq{4}{
\varphi(\alpha_1) \cdot \varphi(\alpha_2) \cdot \varphi(\alpha_3) \ldots \varphi(\alpha_m) = 0
}
expresses that $f$ and $\varphi$ have a common root. If we denote this last product (4) by
\[
U = \begin{array}[t]{@{}l@{}}
(\alpha_1 - \beta_1)(\alpha_1 - \beta_2)(\alpha_1 - \beta_3) \ldots (\alpha_1 - \beta_n)\,\times\\
(\alpha_2 - \beta_1)(\alpha_2 - \beta_2) \GDots (\alpha_2 - \beta_n)\,\times\\
\hdotsfor{1}\\
\llap{$\times\,$}(\alpha_m - \beta_1)(\alpha_m - \beta_2)(\alpha_m - \beta_3) \ldots (\alpha_m - \beta_n),
\end{array}
\]
which accordingly has $m \cdot n$ linear factors, then the preceding product (3) is nothing other than $(-1)^{m \cdot n} U$ (cf. also no.~\XR{139}). But we had already given (cf. no.~\XR{131}) a rational integral function $R_{f,\varphi}$ of the coefficients of $f$ and $\varphi$, whose vanishing likewise signaled the presence of a common linear factor. Our problem is therefore to find the relation between $U$ and $R_{f,\varphi}$. It will turn out that the direct relation is
\[
U = R_{f,\varphi}.
\]
We give three proofs of this assertion below.

\Art{169}{169}{169. First proof}\textit{First proof.} It rests on the theorem stated in no.~\XR{154}:
\[
R_{f,\varphi \cdot \psi} = R_{f,\varphi} \cdot R_{f,\psi}.
\]
\Folio{181}For since $\varphi(x) = (x - \beta_1)(x - \beta_2) \ldots (x - \beta_n),$ we have\footnote{Translator's note: In the first resultant on the right, \ensuremath{x-\kappa_2} should read \ensuremath{x-\beta_2}. Both the factorization just given and the ensuing product of resultants use the second root \ensuremath{\beta_2}.}
\[
R_{f,\varphi} = R_{f,(x-\beta_1)(x-\kappa_2)\ldots(x-\beta_n)} = R_{f,x-\beta_1} \times R_{f,x-\beta_2} \times R_{f,x-\beta_3} \ldots \times R_{f,x-\beta_n}.
\]
Now in general
\[
R_{f,x-\beta} =
\begin{vmatrix}
1 & a_1 & a_2 & a_3 & \hdotsfor{2} & a_m\\
1 & -\beta & 0 & 0 & \hdotsfor{2} & 0\\
0 & 1 & -\beta & 0 & \hdotsfor{2} & 0\\
\hdotsfor{7}\\
0 & 0 & \hdotsfor{2} & 1 & -\beta & 0\\
0 & 0 & \hdotsfor{2} & 0 & 1 & -\beta
\end{vmatrix}.
\]
Suppose we multiply the first column by $\beta^m$, the second by $\beta^{m-1}$, the third by $\beta^{m-2}$, and so on through the next-to-last, which we multiply by $\beta$. Adding these to the last column, we get
\[
R_{f,x-\beta} =
\begin{vmatrix}
1 & a_1 & a_2 & a_3 & \hdotsfor{2} & f(\beta)\\
1 & -\beta & 0 & 0 & \hdotsfor{2} & 0\\
0 & 1 & -\beta & 0 & \hdotsfor{2} & 0\\
\hdotsfor{7}\\
0 & 0 & \hdotsfor{2} & 1 & -\beta & 0\\
0 & 0 & \hdotsfor{2} & 0 & 1 & 0
\end{vmatrix}
= (-1)^m \cdot f(\beta).
\]
Consequently,
\[
\begin{aligned}
R_{f,\varphi} &= (-1)^{m \cdot n} \cdot f(\beta_1) \cdot f(\beta_2) \cdot f(\beta_3) \ldots f(\beta_n) \\
&= \varphi(\alpha_1)\cdot\varphi(\alpha_2) \ldots \varphi(\alpha_m) = U.
\end{aligned}
\]

\Art{170}{170}{170. Second proof}\textit{Second proof.} Forming first the resultant of $f(x)$ and $\varphi(x) - y$, we get
\[
R_{f(x),\varphi(x)-y} =
\begin{vmatrix}
1 & a_1 & a_2 & a_3 & \ldots & a_m & 0 & 0 & \ldots & 0\\
0 & 1 & a_1 & a_2 & \hdotsfor{2} & a_m & 0 & \ldots & 0\\
0 & 0 & 1 & a_1 & \hdotsfor{3} & a_m & \ldots & 0\\
\hdotsfor{10}\\
0 & 0 & \hdotsfor{7} & a_m\\
1 & b_1 & b_2 & \ldots & b_n-y & 0 & \hdotsfor{3} & 0\\
0 & 1 & b_1 & \hdotsfor{3} & b_n-y & \hdotsfor{2} & 0\\
\hdotsfor{10}\\
0 & 0 & \hdotsfor{6} & b_{n-1} & b_n-y
\end{vmatrix}
= F(y).
\]
This resultant $F(y)$ is of degree $m$ in $y$, and the coefficient of the highest power is $(-1)^m$. The constant term of this function $F(y)$
\Folio{182}is the value of this determinant for $y = 0$. It is therefore precisely the function we previously called $R_{f,\varphi}$. On the other hand, by the relations between the coefficients and roots of an equation (cf. nos.~\XR{165} and \XR{166}), this constant term in $F(y)$ equals the product of all the roots of $F(y)$ up to the sign $(-1)^m$.\footnote{Translator's note: The sign applies to the constant term divided by the leading coefficient, as in the calculation below. The leading coefficient itself is \ensuremath{(-1)^m}, and the two signs cancel in the constant term of \ensuremath{F(y)}.} Now these roots are nothing other than the quantities
\[
\varphi(\alpha_1), \quad \varphi(\alpha_2) \ldots \varphi(\alpha_m),
\]
for the two functions
\begin{gather*}
f(x) = (x - \alpha_1)(x - \alpha_2) \ldots (x - \alpha_m) = 0\\
\tag*{and} \varphi(x) - \varphi(\alpha_i) = 0
\end{gather*}
have the common factor $x - \alpha_i$, and consequently
\[
R_{f(x),\varphi(x)-y}
\]
is identically zero for $y = \varphi(\alpha_i)$. Hence
\begin{gather*}
\frac{p_m}{(-1)^m} = \frac{R_{f,\varphi}}{(-1)^m} = (-1)^m \cdot \varphi(\alpha_1) \varphi(\alpha_2) \ldots \varphi(\alpha_m)\\
\tag*{or} R_{f,\varphi} = \varphi(\alpha_1) \varphi(\alpha_2) \varphi(\alpha_3) \ldots \varphi(\alpha_m) = U.
\end{gather*}

\Art{171}{171}{171. Third proof}\textit{Third proof.} First we form the matrices from the powers of the roots:\footnote{Translator's note: In the next-to-last column of the second row of (II), \ensuremath{\beta_1} should read \ensuremath{\beta_2}, since the row is formed from powers of \ensuremath{\beta_2}.}
\begin{gather*}
\begin{vmatrix}
\alpha_1{}^{m+n-1}, & \alpha_1{}^{m+n-2}, & \ldots & \alpha_1{}^2 & \alpha_1 & 1\\
\alpha_2{}^{m+n-1}, & \alpha_2{}^{m+n-2}, & \ldots & \alpha_2{}^2 & \alpha_2 & 1\\
\alpha_3{}^{m+n-1}, & \hdotsfor{4} & 1\\
\hdotsfor{6}\\
\alpha_m{}^{m+n-1}, & \alpha_m{}^{m+n-2}, & \ldots & \alpha_m{}^2 & \alpha_m & 1
\end{vmatrix}. \tag{I}\\
\begin{vmatrix}
\beta_1{}^{m+n-1}, & \beta_1{}^{m+n-2}, & \beta_1{}^{m+n-3} & \ldots & \beta_1{}^2 & \beta_1 & 1\\
\beta_2{}^{m+n-1}, & \beta_2{}^{m+n-2}, & \beta_2{}^{m+n-3} & \ldots & \beta_2{}^2 & \beta_1 & 1\\
\hdotsfor{7}\\
\beta_n{}^{m+n-1}, & \beta_n{}^{m+n-2}, & \beta_n{}^{m+n-3} & \ldots & \beta_n{}^2 & \beta_n & 1
\end{vmatrix}, \tag{II}
\end{gather*}
and likewise, from the coefficients of $f$ and $\varphi$, the matrices
\begin{gather*}
\begin{vmatrix}
1 & a_1 & a_2 & a_3 & \ldots & a_m & 0 & 0 & \ldots & 0\\
0 & 1 & a_1 & a_2 & \hdotsfor{2} & a_m & 0 & \ldots & 0\\
0 & 0 & 1 & a_1 & \hdotsfor{3} & a_m & \ldots & 0\\
\hdotsfor{10}\\
0 & 0 & 0 & \hdotsfor{5} & a_{m-1} & a_m
\end{vmatrix}
\quad (n\text{ rows}), \tag{III}\\
\FolioM{183}\begin{vmatrix}
1 & b_1 & b_2 & b_3 & \ldots & b_n & 0 & 0 & \ldots & 0\\
0 & 1 & b_1 & b_2 & \hdotsfor{2} & b_n & 0 & \ldots & 0\\
0 & 0 & 1 & b_1 & \hdotsfor{3} & b_n & \ldots & 0\\
\hdotsfor{10}\\
0 & 0 & 0 & \hdotsfor{5} & b_{n-1} & b_n
\end{vmatrix}
\quad (m\text{ rows}). \tag{IV}
\end{gather*}
Matrices (I) and (III), and likewise matrices (II) and (IV), are corresponding matrices here. For if we combine (I) with (III) and (II) with (IV) into a matrix in each case by multiplying row by row, we get matrices whose elements all vanish.

Let $\varrho$ and $\sigma$ then be the factors of proportionality. If we denote the determinants of matrices (I) and (II) by $\Delta(\alpha)$, $\Delta(\beta)$ and those of the corresponding matrices (III) and (IV) by $\Delta(a)$, $\Delta(b)$, the following relations hold (cf. no.~\XR{92}):
\[
\begin{aligned}
\Delta(\alpha) &= (-1)^\nu\cdot\varrho\cdot\Delta(a),\\
\Delta(\beta) &= (-1)^\mu\cdot\sigma\cdot\Delta(b).
\end{aligned}
\]
Here $\nu$ and $\mu$ are the sums of the double indices of the diagonal term in $\Delta(\alpha)$ and $\Delta(\beta)$, respectively.

\Art{172}{172}{172. The resultant Rf,φ as a product of differences of roots}If for the determinant $\Delta(a)$ we take the determinant $\Delta_1(a)$ of the first $n$ columns of matrix (III), the corresponding determinant is
\[
(-1)^\nu\Delta_1(\alpha) =
\begin{vmatrix}
\alpha_1^{m-1}, & \alpha_1^{m-2}, & \ldots & \alpha_1{}^2 & \alpha_1 & 1\\
\alpha_2^{m-1}, & \alpha_2^{m-2}, & \ldots & \alpha_2{}^2 & \alpha_2 & 1\\
\hdotsfor{6}\\
\alpha_m^{m-1}, & \alpha_m^{m-2}, & \ldots & \alpha_m^2 & \alpha_m & 1
\end{vmatrix}
= \Delta_\alpha.
\]
But the determinant $\Delta_1(a)$ has the value 1. Consequently, for the factor of proportionality $\varrho$ we get the value
\begin{gather*}
\Delta_1(\alpha) = \Delta_\alpha = (-1)^\nu\cdot\varrho\cdot\Delta_1(a) = \varrho,\\
\tag*{since} \nu = 2\sum_{k=n}^{n+m} k,
\end{gather*}
and is thus in any case an even number.\footnote{Translator's note: The lower limit in the sum for \ensuremath{\nu} should read \ensuremath{k=n+1}. The complementary diagonal occupies the last \ensuremath{m} positions, from \ensuremath{n+1} through \ensuremath{n+m}; the doubled sum is still even.} Likewise we find
\[
\sigma = \Delta_\beta.
\]
Now if on the one hand we put matrices (I) and (II) together to make the matrix of a determinant,
\[
\FolioM{184}\Delta =
\begin{vmatrix}
\alpha_1^{m+n-1}, & \alpha_1^{m+n-2}, & \alpha_1^{m+n-3}, & \ldots & \alpha_1^2 & \alpha_1 & 1\\
\alpha_2^{m+n-1}, & \alpha_2^{m+n-2}, & \alpha_2^{m+n-3}, & \ldots & \alpha_2^2 & \alpha_2 & 1\\
\hdotsfor{7}\\
\alpha_m^{m+n-1}, & \alpha_m^{m+n-2}, & \alpha_m^{m+n-3}, & \ldots & \alpha_m^2 & \alpha_m & 1\\
\beta_1^{m+n-1}, & \beta_1^{m+n-2}, & \beta_1^{m+n-3}, & \ldots & \beta_1^2 & \beta_1 & 1\\
\beta_2^{m+n-1}, & \beta_2^{m+n-2}, & \hdotsfor{5}\\
\hdotsfor{7}\\
\beta_n^{m+n-1}, & \beta_n^{m+n-2}, & \beta_n^{m+n-3}, & \ldots & \beta_n^2 & \beta_n & 1
\end{vmatrix},
\]
and likewise put matrices (III) and (IV) together to make the matrix of the determinant
\[
D =
\begin{vmatrix}
1 & a_1 & a_2 & a_3 & \ldots & a_m & 0 & \ldots & 0\\
0 & 1 & a_1 & a_2 & \hdotsfor{2} & a_m & \ldots & 0\\
\hdotsfor{9}\\
0 & 0 & \hdotsfor{6} & a_m\\
1 & b_1 & b_2 & b_3 & \ldots & b_n & 0 & \hdotsfor{2}\\
0 & 1 & b_1 & \hdotsfor{2} & b_{n-1} & b_n & \ldots & 0\\
\hdotsfor{9}\\
0 & 0 & \hdotsfor{6} & b_n
\end{vmatrix},
\]
the first determinant has the value
\[
\Delta = \Delta_\alpha\cdot\Delta_\beta\cdot U,
\]
since it vanishes 1) for $\alpha_i=\alpha_k$, 2) for $\beta_i=\beta_k$, 3) for $\alpha_i=\beta_k$. But we recognize the second determinant at once as the resultant $R_{f,\varphi}$. If we expand this resultant $R_{f,\varphi}$ by the determinants of the first $n$ rows according to Laplace's theorem, its value takes the form
\[
R_{f,\varphi} = \sum(-1)^{\bar\nu}\cdot\Delta(a)\cdot\Delta(b),
\]
where $\nu$ can always be taken to be the sum of all the double indices of the diagonal term in $\Delta(a)$.\footnote{Translator's note: The exponent being defined here is \ensuremath{\bar\nu}, the one in the preceding Laplace expansion. Its value is the sum of the row and column indices selected for \ensuremath{\Delta(a)}.}

If we replace $\Delta(a)$ in this by
\begin{gather*}
\frac{\Delta(\alpha)}{(-1)^\nu\cdot\Delta_\alpha}\\
\tag*{and $\Delta(b)$ by} \frac{\Delta(\beta)}{(-1)^\mu\cdot\Delta_\beta},
\end{gather*}
\Folio{185}we get
\[
R_{f,\varphi} = \sum\dfrac{(-1)^{\bar\nu}\cdot\Delta(\alpha)\cdot\Delta(\beta)}{(-1)^{\mu+\nu}\cdot\Delta_\alpha\cdot\Delta_\beta}
= \dfrac{1}{\Delta_\alpha\cdot\Delta_\beta}\cdot\sum(-1)^{\bar\nu}\Delta(\alpha)\Delta(\beta),
\]
since $(-1)^{\mu+\nu}=+1$, as $\Delta(a)$ and $\Delta(b)$ are corresponding determinants and the sum of all the double indices of their diagonal terms is thus equal to twice the sum of all their first or second indices. But the sum
\[
\sum(-1)^{\bar\nu}\Delta(\alpha)\Delta(\beta)
\]
is nothing other than the Laplace expansion of the determinant $\Delta$;\footnote{Translator's note: With the normalizations on p.~183, \ensuremath{(-1)^{\mu+\nu}=(-1)^{mn}}, and the second expression for the resultant needs this factor in front of the sum. The sum with exponent \ensuremath{\bar\nu} expands the determinant with the \ensuremath{\beta}-rows first, since the sign is that for the first \ensuremath{n} rows. This determinant is \ensuremath{(-1)^{mn}\Delta}. The two signs cancel, leaving the final relation unchanged.} we therefore get the relation
\[
R_{f,\varphi} = \dfrac{1}{\Delta_\alpha\cdot\Delta_\beta}\cdot\Delta = U.
\]

\SecMark{The discriminant}\GSec{14}{The \Example{20}discriminant.}

\Art{173}{173}{173. Definition of the discriminant}\textit{Definition of the discriminant.} Let us imagine for a moment that the function of the $n^{\mathrm{th}}$ degree
\[
f(x) = x^n + a_1x^{n-1} + a_2x^{n-2} + \cdots a_{n-1}x + a_n
\]
has been made homogeneous in the variables $x_1$ and $x_2$. Then, setting
\[
\frac{1}{n}\frac{\partial f}{\partial x_1} = f_1 \quad\text{and}\quad \frac{1}{n}\frac{\partial f}{\partial x_2} = f_2,
\]
we can also write $f$, by Euler's theorem, in the form
\[
f = x_1f_1 + x_2f_2.
\]
We now define the discriminant of the function $f$ as the resultant of $f$, $f_1$, and write
\[
R_{f_1,f} = \Delta_f.
\]
By two properties of the resultant (cf. no.~\XR{146}),
\[
R_{f_1,f} = R_{f_1,\,x_1f_1+x_2f_2} = \varrho\cdot R_{f_1,f_2} = \Delta_f,
\]
that is, the discriminant is also the resultant of the two first derivatives with respect to $x_1$ and $x_2$, up to a constant $\varrho$, here $= 1$.

From the definition of the discriminant as a resultant it follows, first, that it is a homogeneous integral function of the coefficients $a_0\,a_1\ldots a_m$ of degree $2(m-1)$; for $\Delta_f = R_{f_1,f_2}$, and $f_1$ and $f_2$ are both of degree $(m-1)$ in $x$ (cf. no.~\XR{131})\footnote{Translator's note: In the degree and weight statements of no.~\XR{173}, \ensuremath{m} should read \ensuremath{n} throughout. The coefficient list ends at \ensuremath{a_n}; the two derivatives have degree \ensuremath{n-1}, giving coefficient degree \ensuremath{2(n-1)} for their resultant. The weight in the continuation is \ensuremath{n(n-1)}, the product of the degrees of \ensuremath{f} and \ensuremath{f_1}.}. On the other hand, if we view the discriminant as the resultant of $f$ and $f_1$, the
\Folio{186}weight of this isobaric function of the coefficients is the product of the degrees of the two functions $f$ and $f_1$, that is, the number $m(m-1)$ (cf. no.~\XR{141}).

\Art{174}{174}{174. Computing the discriminant}\textit{Computing the discriminant.} From the definition
\[
\Delta_f = R_{f_1,\,f} = (-1)^{n(n-1)}R_{f,f_1} = R_{f,f_1}
\]
we get at once the value of the discriminant expressed in terms of the roots of the function $f(x)$ set equal to zero. For by no.~\XR{168}, (4), we have
\[
R_{f,f_1} = f_1(\alpha_1)\cdot f_1(\alpha_2)\cdot f_1(\alpha_3)\ldots f_1(\alpha_n).
\]
Now if we think of $f$ as the product of its linear factors, we have
\[
f_1(x) = \frac{1}{n}\frac{\partial f}{\partial x_1}
= \frac{1}{n}\sum(x-\alpha_1)(x-\alpha_2)\ldots(x-\alpha_{k-1})(x-\alpha_{k+1})\ldots(x-\alpha_n),
\]
where the sum extends over all those products that leave out any one of the $n$ linear factors. But if we now substitute a root $\alpha_k$ of the equation for $x$, the sum reduces to the one product from which the linear factor
\[
(x - \alpha_k)
\]
was absent to begin with. Hence
\[
f_1(\alpha_k) = \frac{1}{n}(\alpha_k-\alpha_1)(\alpha_k-\alpha_2)\ldots(\alpha_k-\alpha_{k-1})(\alpha_k-\alpha_{k+1})\ldots(\alpha_k-\alpha_n),
\]
and so
\[
\begin{gathered}
R_{f,f_1} = \dfrac{1}{n^n}(\alpha_1-\alpha_2)(\alpha_1-\alpha_3)\ldots(\alpha_1-\alpha_n)\times(\alpha_2-\alpha_1)(\alpha_2-\alpha_3)\ldots(\alpha_2-\alpha_n)\times{}\\
{}\times(\alpha_3-\alpha_1)(\alpha_3-\alpha_2)(\alpha_3-\alpha_4)\ldots(\alpha_3-\alpha_n)\ldots(\alpha_n-\alpha_1)(\alpha_n-\alpha_2)\ldots(\alpha_n-\alpha_{n-1}).
\end{gathered}
\]
In this product each difference occurs twice, once with a positive sign and once with a negative sign, and since we can form $\tfrac{n(n-1)}{2}$ such differences from $n$ elements, we have
\weq{I}{\Delta_f = R_{f,f_1} = \dfrac{(-1)^{\frac{n(n-1)}{2}}}{n^n}\cdot\prod_{\substack{i=1\\k=2}}^{\substack{k=n\\i=n-1}}(\alpha_i-\alpha_k)^2\,,\quad i<k.}
On the other hand, since
\[
\Delta_f = R_{f_1,f_2},
\]
we get the value of the discriminant in terms of the coefficients of $f$ expressed by the determinant:
\weq{II}{\FolioM{187}
\setlength{\arraycolsep}{4pt}
R_{f_1,f_2} = \begin{vmatrix}
1, & \dfrac{n-1}{n}a_1, & \dfrac{n-2}{n}a_2 & \ldots & \dfrac{a_{n-1}}{n} & 0 & 0 & \ldots & 0\\[2ex]
0 & 1, & \dfrac{n-1}{n}a_1 & \hdotsfor{2} & \dfrac{a_{n-1}}{n}, & 0 & \ldots & 0\\[2ex]
\hdotsfor{9}\\[9pt]
0 & 0 & \hdotsfor{2} & 1, & \dfrac{n-1}{n}a_1, & \dfrac{n-2}{n}a_2 & \ldots & \dfrac{a_{n-1}}{n}\\[2ex]
\dfrac{a_1}{n} & \dfrac{2a_2}{n} & \dfrac{3a_3}{n} & \ldots & a_n & 0 & 0 & \ldots & 0\\[2ex]
0 & \dfrac{a_1}{n} & \dfrac{2a_2}{n} & \ldots & \dfrac{(n-1)}{n}a_{n-1}, & a_n & 0 & \ldots & 0\\[2ex]
\hdotsfor{9}\\[9pt]
0 & 0 & \hdotsfor{2} & \dfrac{a_1}{n} & \dfrac{2a_2}{n} & \ldots & \dfrac{(n-1)}{n}a_{n-1}, & a_n
\end{vmatrix}.
}
Thus we have expressed the discriminant of $f$ in two different forms, and will now give two further proofs that expressions (II) and (I) agree.

\Art{175}{175}{175. Second proof}\textit{Second proof.} We know (cf. no.~\XR{40}, examples 2 and 3) that the product of differences\footnote{Translator's note: In the penultimate line of the product, the second factor should be \ensuremath{(\alpha_{n-2}-\alpha_n)}. It is the difference between the root \ensuremath{\alpha_{n-2}} and the last root.}
\[
\begin{array}{@{}r@{\,}l@{}}
P = (\alpha_1 - \alpha_2)(\alpha_1 - \alpha_3)(\alpha_1 - \alpha_4)\ \ldots\ (\alpha_1 - \alpha_n) & \times\\
(\alpha_2 - \alpha_3)(\alpha_2 - \alpha_4)\ \ldots\ (\alpha_2 - \alpha_n) & \times\\
\hdotsfor{1} & \\
(\alpha_{n-2} - \alpha_{n-1})({}_{n-2} - \alpha_n) & \times\\
(\alpha_{n-1} - \alpha_n) &
\end{array}
\]
can be represented by the determinant\footnote{Translator's note: With the rows in the order printed, the determinant equals \ensuremath{\prod_{i<k}(\alpha_k-\alpha_i)}. To represent \ensuremath{P} as defined above, the right-hand side needs the factor \ensuremath{(-1)^{n(n-1)/2}}. The square used below is unaffected.}
\[
P =
\begin{vmatrix}
1 & 1 & 1 & 1 & \ldots & 1\\
\alpha_1 & \alpha_2 & \alpha_3 & \alpha_4 & \ldots & \alpha_n\\
\alpha_1{}^2 & \alpha_2{}^2 & \alpha_3{}^2 & \alpha_4{}^2 & \ldots & \alpha_n{}^2\\
\alpha_1{}^3 & \alpha_2{}^3 & \hdotsfor{3} & \alpha_n{}^3\\
\hdotsfor{6}\\
\alpha_1{}^{n-1} & \alpha_2{}^{n-1} & \alpha_3{}^{n-1} & \alpha_4{}^{n-1} & \ldots & \alpha_n{}^{n-1}
\end{vmatrix}.
\]
Let us now denote by $s_\nu$ the sum of the $\nu^{\mathrm{th}}$ powers of all the roots, setting, as before (no.~\XR{168})\footnote{Translator's note: The sums of powers were introduced in no.~\XR{167}.},
\[
s_\nu = \alpha_1{}^\nu + \alpha_2{}^\nu + \alpha_3{}^\nu + \cdots + \alpha_n{}^\nu.
\]
The square of this determinant, which we will form by multiplying row by row, is given by the new determinant:
\[
\FolioM{188}P^2 =
\begin{vmatrix}
s_0 & s_1 & s_2 & \ldots & s_{n-1}\\
s_1 & s_2 & s_3 & \ldots & s_n\\
s_2 & s_3 & s_4 & \ldots & s_{n+1}\\
\hdotsfor{5}\\
s_{n-1} & s_n & s_{n+1} & \ldots & s_{2n-2}
\end{vmatrix}.
\]
We now want to transform it so that, with the help of Newton's formulas, it becomes determinant (II) of no.~\XR{174}, up to a numerical factor.

\Art{176}{176}{176. Computing the discriminant}Let us first turn the matrix of the first $(n-1)$ rows of the determinant $P^2$ upside down. Since in doing so all elements remain in their columns, so that no derangements arise in the second indices, the sign changes by a factor of $(-1)^\nu$. Here $\nu$ equals the total number of derangements of the $n-1$ first indices of this matrix, that is,
\[
\nu = \sum_{k=1}^{k=n-2} k = \dfrac{(n-1)(n-2)}{2} .
\]
If we then multiply the last row as well by $(-1)$, we get
\[
(-1)^{\frac{(n-1)(n-2)}{2}+1} \cdot P^2 =
\begin{vmatrix}
s_{n-2} & s_{n-1} & s_n & \ldots & s_{2n-3}\\
s_{n-3} & s_{n-2} & s_{n-1} & \ldots & s_{2n-4}\\
s_{n-4} & \hdotsfor{3} & s_{2n-5}\\
\hdotsfor{5}\\
s_0 & s_1 & s_2 & \ldots & s_{n-1}\\
-s_{n-1} & -s_n & -s_{n+1} & \ldots & -s_{2n-2}
\end{vmatrix}.
\]
But this determinant is one of the two factors into which the determinant
\[
D =
\begin{vmatrix}
s_0 & s_1 & s_2 & \ldots & s_{n-2} & s_{n-1} & s_n & \ldots & s_{2n-3}\\
0 & s_0 & s_1 & \ldots & s_{n-3} & s_{n-2} & \hdotsfor{2} & s_{2n-4}\\
0 & 0 & s_0 & \ldots & s_{n-4} & \hdotsfor{3} & s_{2n-5}\\
\hdotsfor{9}\\
0 & 0 & \hdotsfor{2} & s_0 & s_1 & s_2 & \ldots & s_{n-1}\\
-s_1 & -s_2 & -s_3 & \ldots & -s_{n-1} & -s_n & -s_{n+1} & \ldots & -s_{2n-2}\\
s_0 & 0 & 0 & \ldots & 0 & 0 & 0 & \ldots & 0\\
0 & s_0 & 0 & \ldots & 0 & 0 & 0 & \ldots & 0\\
0 & 0 & s_0 & \ldots & 0 & 0 & 0 & \ldots & 0\\
\hdotsfor{9}\\
0 & 0 & 0 & \ldots\ s_0 & 0 & 0 & 0 & \ldots & 0
\end{vmatrix}
\]
splits by Laplace's theorem.
\Folio{189}The other factor of this determinant is
\[
s_0{}^{n-2} \cdot (-1)^\mu,
\]
where (cf. no.~\XR{55}) $\mu$ equals the sum of all the second and first indices of the determinant with diagonal term $s_0{}^{n-2}$, that is,
\[
\begin{aligned}
\mu &= (1+2+\cdots n-2) + \{(n+1)+(n+2)+\cdots(2n-2)\}\\
&= (n-1)(n-2) + n(n-2).
\end{aligned}
\]
Now this sum is even or odd along with $n$; hence, since $s_0 = n$, the second factor is
\[
(-1)^n \cdot n^{n-2},
\]
and consequently
\[
D = (-1)^n \cdot n^{n-2} \cdot (-1)^{\frac{(n-1)(n-2)}{2}+1} \cdot P^2 = (-1)^{\frac{n(n-1)}{2}} \cdot n^{n-2} \cdot P^2 .
\]

\Art{177}{177}{177. Computing the discriminant}Now the determinant $D$ comes from the determinant
\[
\Delta =
\begin{vmatrix}
s_0 & s_1 & s_2 & \ldots & s_{n-2} & s_{n-1} & s_n & \ldots & s_{2n-3}\\
0 & s_0 & s_1 & \ldots & s_{n-3} & s_{n-2} & s_{n-1} & \ldots & s_{2n-4}\\
0 & 0 & s_0 & \ldots & s_{n-4} & s_{n-3} & \hdotsfor{2} & s_{2n-5}\\
\hdotsfor{9}\\
0 & 0 & 0 & \ldots & s_0 & s_1 & s_2 & \ldots & s_{n-1}\\
-s_1 & -s_2 & -s_3 & \ldots & -s_{n-1} & -s_n & -s_{n+1} & \ldots & -s_{2n-2}\\
0 & -s_1 & -s_2 & \ldots & -s_{n-2} & -s_{n-1} & -s_n & \ldots & -s_{2n-3}\\
0 & 0 & -s_1 & \ldots & -s_{n-3} & \hdotsfor{3} & -s_{2n-4}\\
\hdotsfor{9}\\
0 & 0 & 0 & \ldots & -s_1 & -s_2 & -s_3 & \ldots & -s_n
\end{vmatrix}
\]
by adding the first row to the $(n+1)^{\mathrm{th}}$, the second to the $(n+2)^{\mathrm{th}}$, and so on, finally adding the $(n-1)^{\mathrm{th}}$ to the $2(n-1)^{\mathrm{th}}$, that is, to the last row.\footnote{Translator's note: It is the \ensuremath{(n-2)}th row that is added to the \ensuremath{2(n-1)}th: the rows are taken in the order \ensuremath{1} to \ensuremath{n+1}, \ensuremath{2} to \ensuremath{n+2}, and so on, up to \ensuremath{n-2} to \ensuremath{2n-2}.} So we also have
\[
\Delta = (-1)^{\frac{n(n-1)}{2}} \cdot n^{n-2} \cdot P^2 .
\]
But if we multiply the determinant $\Delta$ by the determinant\footnote{Translator's note: The first entry in the third row of \ensuremath{T} should be \ensuremath{a_2}, not \ensuremath{a_3}. Pairing that row with the first row of \ensuremath{\Delta} gives the entry \ensuremath{s_0a_2+s_1a_1+s_2} displayed on the next page.}
\[
T =
\begin{vmatrix}
1 & 0 & 0 & \hdotsfor{5} & 0\\
a_1 & 1 & 0 & \hdotsfor{5} & 0\\
a_3 & a_1 & 1 & \hdotsfor{5} & 0\\
\hdotsfor{9}\\
a_n & a_{n-1} & a_{n-2} & \ldots & 1 & 0 & \hdotsfor{2} & 0\\
0 & a_n & a_{n-1} & \ldots & a_1 & 1 & 0 & \ldots & 0\\
0 & 0 & a_n & \ldots & a_2 & a_1 & 1 & \ldots & 0\\
\hdotsfor{9}\\
0 & 0 & 0 & \ldots & a_n & a_{n-1} & \hdotsfor{2} & 1
\end{vmatrix},
\]
\Folio{190}which reduces to its diagonal term because all elements to the right of the diagonal vanish, and so has the value 1, we get
\[
\begin{gathered}
\Delta \cdot T = (-1)^{\frac{n(n-1)}{2}} \cdot n^{n-2} \cdot P^2 =\\
\left|\begin{array}{@{\,}llll@{\,}}
s_0, & s_0a_1+s_1, & s_0a_2+s_1a_1+s_2,\cdots, & s_0a_{n-1}+s_1a_{n-2}+\cdots s_{n-2}a_1+s_{n-1}\cdots\\
0 & s_0, & s_0a_1+s_1,\GDots, & s_0a_{n-2}+s_1a_{n-3}+\cdots\cdots+s_{n-2},\cdots\\
0 & 0, & s_0,\GDots, & s_0a_{n-3}+s_1a_{n-4}+\cdots\cdots+s_{n-3},\cdots\\
\hdotsfor{4}\\
0, & 0, & 0,\GDots s_0, & s_0a_1+s_1,\quad s_0a_2+s_1a_1+s_2,\ \ldots\\
-s_1, & -(s_1a_1+s_2), & -(s_1a_2+s_2a_1+s_3),\cdots, & -(s_1a_{n-1}+s_2a_{n-2}+s_3a_{n-3}\cdots+s_n),\cdots\\
0 & -s_1, & -(s_1a_1+s_2),\GDots & -(s_1a_{n-2}+s_2a_{n-3}\cdots\cdots+s_{n-1})\cdots\\
0 & 0, & -s_1,\hfill -(s_1a_1+s_2), & \hdotsfor{1}\\
\hdotsfor{4}\\
0, & 0, & 0,\GDots -s_1, & -(s_1a_1+s_2),\cdots,\ -(s_1a_{n-1}+\cdots+s_n)
\end{array}\right|.
\end{gathered}
\]
Now if we put in the values of the individual elements according to Newton's identities, we get\footnote{Translator's note: The next-to-last entry in the last row of the upper block should be \ensuremath{2a_{n-2}}, not \ensuremath{a_{n-2}}. The third entry of the second row of the lower block should be \ensuremath{2a_2}, not \ensuremath{2a_1}. Newton's identities give \ensuremath{(n-j)a_j} in the upper block and \ensuremath{ja_j} in the lower block, with the respective row shifts.}
\[
\begin{gathered}
(-1)^{\frac{n(n-1)}{2}} \cdot n^{n-2} \cdot P^2 =\\
\left|\begin{array}{@{\,}lllllllll@{\,}}
n, & (n-1)a_1, & (n-2)a_2 & \ldots & a_{n-1}, & 0, & 0 & \ldots & 0\\
0 & n, & (n-1)a_1 & \ldots & 2a_{n-2}, & a_{n-1} & 0 & \ldots & 0\\
0 & 0, & n & \hdotsfor{3} & a_{n-1} & \ldots & 0\\
\hdotsfor{9}\\
0 & 0 & \hdotsfor{1} & \ldots\ n, & (n-1)a_1, & \hdotsfor{2} & a_{n-2} & a_{n-1}\\
a_1 & 2a_2, & 3a_3, & \ldots & na_n & 0, & 0 & \ldots & 0\\
0 & a_1 & 2a_1, & \ldots & (n-1)a_{n-1} & na_n & 0 & \ldots & 0\\
\hdotsfor{9}\\
0 & 0 & 0 & \ldots & a_1 & 2a_2, & 3a_3 & \ldots & na_n
\end{array}\right|\\
= n^{2n-2} \Delta_f,
\end{gathered}
\]
and consequently
\[
R_{f_1,f_2} = \Delta_f = \dfrac{(-1)^{\frac{n(n-1)}{2}}}{n^n} \cdot \prod_{\substack{i=1 \\ k=2}}^{\substack{k=n \\ i=n-1}} (\alpha_i - \alpha_k)^2, \quad i<k.
\]

\Art{178}{178}{178. On the occurrence of a multiple root of f in the first derivative of f}\textit{On the occurrence of a multiple root of $f$ in the \Example{27}first derivative of $f$.} We see from the product of differences
\Folio{191}that if $f$ has a \Example{22}double root, the discriminant must vanish. But since the discriminant is the resultant of $f$ and $f_1$, it follows that $f_1$ too must have the double factor of $f$ at least once. The question now is, if $f$ has a $\nu$-fold linear factor, with what multiplicity does it occur in the first derivative $f_1$?

To find out, we write the function $f$ in the form
\[
f = (x-t)^\nu \cdot \varphi(x),
\]
where $(x-t)$ is the $\nu$-fold factor of $f$, and the equation $\varphi(x)=0$ no longer has the root $x=t$.

The first derivative of $f$ is then
\[
\begin{aligned}
f' &= \nu (x-t)^{\nu-1} \varphi(x) + (x-t)^\nu \varphi'(x)\\
&= (x-t)^{\nu-1} \{\nu \varphi(x) + (x-t) \varphi'(x)\}.
\end{aligned}
\]
Since the expression $\nu \varphi(x) + (x-t) \varphi'(x)$ does not vanish for $x=t$, because by assumption $\varphi(t) \gtrless 0$, $f'$ has the factor $(x-t)$ only $(\nu-1)$ times. Thus, for example, if $(x-t)$ is a double factor of $f$, it is a simple factor of $f'$.

\textit{Remark.} There is then a relation
\[
Af + Bf_1 = 0
\]
in which $A$ and $B$ have no common factor. $B$ contains all the multiple factors\footnote{Translator's note: The first \ensuremath{x-t_2} should read \ensuremath{x-t_1}; the product for \ensuremath{\Phi} immediately below begins with the factors indexed 1 and 2.}
\[
x - t_2, \qquad x - t_2 \ldots
\]
of $f$, each as a simple factor, and the greatest common factor $\Phi$ of $f$ and $B$ is their product:
\[
\Phi = (x-t_1)(x-t_2) \ldots.
\]

\Art{179}{179}{179. Computing the double root of a function f=0}\textit{Computing the double root of a function $f=0$.} In no.~\XR{167}\footnote{Translator's note: The relation was shown in no.~\XR{173}.} we showed that, whenever the coefficient of the highest power in $f=1$, the following relation always holds:
\[
R_{f_1,f} = R_{f_1,f_2}.
\]

So if $f$ has a double root, it is the common factor of the two derivatives $f_1$ and $f_2$ of $f$. If $\alpha$ is the double root, then \gesperrt{Cayley}'s expression\footnote{Translator's note: Since \ensuremath{f_1} and \ensuremath{f_2} are of degree \ensuremath{n-1}, \ensuremath{n} is to be replaced by \ensuremath{n-1} in the expansion that follows and in the equations \ensuremath{p_i=0}. In the example of no.~\XR{183}, where \ensuremath{n=3}, there are accordingly two of them.}
\[
\frac{1}{y-x} \{f_1(x)f_2(y) - f_1(y)f_2(x)\} = \sum_{i=1}^{i=n} p_i y^{n-i}
\]
vanishes identically for $x=\alpha$. This is possible only if the coefficients of $y$ in the sum on the right vanish individually.

\Folio{192}So to compute the double root $x=\alpha$ we have the $n$ equations
\[
\begin{array}{@{}l@{}}
p_1 = c_{11}\alpha^{n-1} + c_{12}\alpha^{n-2} \cdots + c_{1n} = 0\\
p_2 = c_{21}\alpha^{n-1} + c_{22}\alpha^{n-2} \cdots + c_{2n} = 0\\
\hdotsfor{1}\\
p_n = c_{n1}\alpha^{n-1} + c_{n2}\alpha^{n-2} \cdots + c_{nn} = 0,
\end{array}
\]
which are linear and homogeneous in the $n$ quantities
\[
\alpha^{n-1}, \alpha^{n-2}, \ldots \alpha^2, \alpha, 1.
\]
Hence
\[
\alpha^{n-1} : \alpha^{n-2} : \ldots \alpha : 1 = A_{i1} : A_{i2} \ldots A_{in},
\]
if the quantities $A_{ik}$ are the minors of a row of the determinant of the $c_{ik}$, taken with alternating signs. Here again the computation is unique, and consequently we can use it to find only one double root and no higher power of a linear factor.

\Art{180}{180}{180. The first partial derivatives of the discriminant}\textit{The first partial derivatives of the discriminant.} The discriminant $\Delta_f = R_{f,f_1}$ can also be written (by no.~\XR{131}) in the form
\weq{I}{\Delta_f = R_{f,f_1} = A(x)f + B(x)f_1.}

Differentiating this equation with respect to $a_\nu$, we get
\[
\frac{\partial \Delta_f}{\partial a_\nu} = \frac{\partial A}{\partial a_\nu} f(x) + x^{n-\nu} A(x) + \frac{\partial B}{\partial a_\nu} f_1 + \frac{(n-\nu)}{n} x^{n-\nu-1} \cdot B(x).
\]
If $x=\alpha$ is again a double root of $f$, then substituting $x=\alpha$ into this equation gives, since by the remark in no.~\XR{178} we also have $B(\alpha)=0$,
\[
\frac{\partial \Delta_f}{\partial a_\nu} = \alpha^{n-\nu} A(\alpha)
\]
and likewise
\[
\frac{\partial \Delta_f}{\partial a_\mu} = \alpha^{n-\mu} A(\alpha),
\]
so
\[
\frac{\partial \Delta_f}{\partial a_\nu} : \frac{\partial \Delta_f}{\partial a_\mu} = \alpha^{n-\nu} : \alpha^{n-\mu}.
\]
Thus the partial derivatives of $\Delta_f$ with respect to the coefficients $a_1$ through $a_n$ are proportional to the first through the $n^{\mathrm{th}}$ powers of the double factor of $f$.\footnote{Translator's note: By the proportion just obtained, they are proportional to \ensuremath{\alpha^{n-1}, \alpha^{n-2}, \ldots, \alpha^0}.} We can again use these results to set up characteristic differential equations for the discriminant. These characteristic differential equations, both for the discriminant and for the resultant, were first set up by \gesperrt{Brioschi} (Crelle's Journal, vol. 53, and Annali di Matem., vol. 2, 1859); later \gesperrt{Noether} (Faà di Bruno, translated
\Folio{193}into German by Walter, Teubner 1881) investigated their inner connection in greater depth.

\Art{181}{181}{181. Third proof of the agreement of the two representations (I) and (II) of the discriminant in no. 174}\textit{Third proof of the agreement of the two representations} (I) \textit{and} (II) \textit{of the discriminant in} no.~\XR{174}. Suppose we form the resultant of $f(x)$ and $f(x+y)$, say by Sylvester's method. It is of degree $n^2$ in $y$, since the coefficients $b_i$ of $f(x+y)$ are spread over $n$ rows and every row contains in a different column the coefficient $b_n$, which is of the $n^{\mathrm{th}}$ degree in $y$.

Of the $n^2$ roots $y$ of this resultant, $n$ are, to begin with, equal to zero; for whenever
\[
\alpha_i + y = \alpha_i, \qquad i = 1, 2 \ldots n,
\]
the resultant $R_{f(x),f(x+y)}$ vanishes. The remaining $n(n-1)$ roots are nothing other than the differences of the roots taken once positively and once negatively,
\[
\alpha_k - \alpha_i;
\]
for the resultant $R_{f(x),f(x+y)}$ also vanishes whenever
\[
\alpha_i + y = \alpha_k, \qquad i \gtrless k,
\]
that is, whenever
\begin{align*}
y &= \alpha_k - \alpha_i,\\
\tag*{or} &= \alpha_i - \alpha_k.
\end{align*}
Now it follows from the properties of the resultant (cf. no.~\XR{146}) that
\[
R_{f(x),f(x+y)} = R_{f(x),\,\{f(x+y)-f(x)\}} = R_{f(x),\,\tfrac{y\{f(x+y)-f(x)\}}{y}}
\]
and further (cf. nos.~\XR{153}, \XR{154}, \XR{155}) that
\[
R_{f(x),\,y\,\tfrac{\{f(x+y)-f(x)\}}{y}} = R_{f(x),y} \cdot R_{f(x),\,\tfrac{f(x+y)-f(x)}{y}}.
\]
But since $R_{f(x),y} = y^n$, we finally get
\[
R_{f(x),f(x+y)} = y^n \cdot R_{f(x),\,\tfrac{f(x+y)-f(x)}{y}} = y^n \cdot F(y).
\]
Here $F(y)$ is still of degree $n(n-1)$ in $y$ and has the roots $(\alpha_k - \alpha_i)$, where we may have $k \gtrless i$.

The coefficient $c_0$ of the highest power of $y$ in this function $F(y)$ is 1. For since the coefficient of $x^n$ in $f(x)$ itself is 1, the diagonal terms of the first $n-1$ rows in the resultant
\[
R_{f,\,\tfrac{f(x+y)-f(x)}{y}}
\]
have, to begin with, the value 1. And since the powers $y^{n-1}$, which can occur only in the
\Folio{194}diagonal terms of the last $n$ rows, are the last terms of the binomial expansions $(x+y)^n$, they too can have only the coefficient 1. So in fact the coefficient in $F(y)$ is $c_0 = 1$. Hence the last term\footnote{Translator's note: With the coefficients indexed in descending powers from \ensuremath{c_0}, the constant term should be labeled \ensuremath{c_{n(n-1)}}, since \ensuremath{F(y)} has degree \ensuremath{n(n-1)}.} $c_n$ in $F(y) = 0$ is the product of all the roots $(\alpha_k - \alpha_i)$, taken with a positive sign since $F(y)$ is of even degree. But we get this last term by setting $y=0$ in
\[
F(y) = R_{f,\,\tfrac{f(x+y)-f(x)}{y}}.
\]
The right-hand side of this equation then becomes
\[
R_{f,\,\tfrac{\partial f}{\partial x}} = R_{f,\,nf_1} = n^n R_{f,f_1},
\]
and since by no.~\XR{139}
\[
R_{f,f_1} = (-1)^{n(n-1)} R_{f,f_1} = R_{f_1,f},
\]
we finally get
\begin{gather*}
n^n R_{f_1,f} = (-1)^{\frac{n(n-1)}{2}} \prod (\alpha_i - \alpha_k)^2, \qquad k>i,\\
\tag*{or} \Delta_f = \frac{(-1)^{\frac{n(n-1)}{2}}}{n^n} \cdot \prod_{\substack{i=1\\k=2}}^{\substack{k=n\\i=n-1}} (\alpha_i - \alpha_k)^2, \qquad i<k.
\end{gather*}

\Art{182}{182}{182. Example}\textit{Example.} The discriminant of the quadratic equation
\[
f(x) = x^2 + a_1 x + a_2 = 0
\]
is
\[
4\Delta_f = (-1)^{\frac{2\cdot 1}{2}} (\alpha_1-\alpha_2)^2 = -(\alpha_1-\alpha_2)^2 = \begin{vmatrix} 2 & a_1 \\ a_1 & 2a_2 \end{vmatrix} = 4a_2 - a_1{}^2.
\]
So if the roots $\alpha_1$ and $\alpha_2$ are real, then $\Delta_f$ is negative; if they are imaginary, then $\Delta_f$ is positive; if $\alpha_1 = \alpha_2$, then
\[
\Delta_f = 0.
\]

To compute the double root of $f$, since it is a simple root of the first derivatives, we have either the equation
\begin{gather*}
2x + a_1 = 0,\\
\tag*{or} a_1 x + 2a_2 = 0.
\end{gather*}

\Art{183}{183}{183. Example}\textit{Example.} The discriminant of the cubic equation
\[
f(x) = x^3 + px + q = 0
\]
is
\[
\FolioM{195}\begin{aligned}
27\Delta_f &= (-1)^{3\cdot\frac{2}{2}}(\alpha_1-\alpha_2)^2(\alpha_1-\alpha_3)^2(\alpha_2-\alpha_3)^2\\
&= -(\alpha_1-\alpha_2)^2(\alpha_1-\alpha_3)^2(\alpha_2-\alpha_3)^2
\end{aligned}
\]
or (cf. no.~\XR{174}, (II))
\[
81\Delta_f = \begin{vmatrix} 3 & 0 & p & 0 \\ 0 & 3 & 0 & p \\ 0 & 2p & 3q & 0 \\ 0 & 0 & 2p & 3q \end{vmatrix} = 3(27q^2+4p^3),
\]
hence
\[
27\Delta_f = 27q^2+4p^3.
\]
If all three roots are real, the product
\[
(\alpha_1-\alpha_2)^2(\alpha_1-\alpha_3)^2(\alpha_2-\alpha_3)^2
\]
is positive, and so the discriminant $\Delta_f$ is negative.

If two roots are imaginary, the product of the squared differences of the roots is negative, hence $\Delta_f$ is positive. If $f(x)=0$ has a double root, then $\Delta_f=0$, and we can compute this double root from the derivative
\[
f_2 = 2px+3q=0.
\]
If we take the cubic equation in its general form,
\[
f = x^3+a_1x^2+a_2x+a_3=0,
\]
we still have
\[
\Delta_f = -\frac{1}{27}\{(\alpha_1-\alpha_2)(\alpha_1-\alpha_3)(\alpha_2-\alpha_3)\}^2.
\]
But the best way to find the expression for the discriminant in the coefficients of $f$ is to use \gesperrt{Cayley}'s determinant. For\footnote{Translator's note: Here \ensuremath{f_1} and \ensuremath{f_2} are taken without the factor \ensuremath{\tfrac13} of the definition in no.~\XR{173}. In the last summand of the fourth line, \ensuremath{3a} should be \ensuremath{3a_3}.}
\[
\begin{aligned}
\frac{1}{x-y}\cdot\{f_1(x)f_2(y)-f_2(x)f_1(y)\} &=\\
&= \begin{vmatrix} 3x^2+2a_1x+a_2, & a_1x^2+2a_2x+3a_3 \\ 3y^2+2a_1y+a_2, & a_1y^2+2a_2y+3a_3 \end{vmatrix}\cdot\frac{1}{x-y}\\
&= \begin{vmatrix} 3 & 2a_1 & a_2 \\ a_1 & 2a_2 & 3a_3 \end{vmatrix}\cdot\begin{vmatrix} x^2 & x & 1 \\ y^2 & y & 1 \end{vmatrix}\cdot\frac{1}{x-y}\\
&= \begin{vmatrix} 3 & 2a_1 \\ a_1 & 2a_2 \end{vmatrix}\cdot\begin{vmatrix} x^2 & x \\ y^2 & y \end{vmatrix}\cdot\frac{1}{x-y} + \begin{vmatrix} 3 & a_2 \\ a_1 & 3a_3 \end{vmatrix}\begin{vmatrix} x^2 & 1 \\ y^2 & 1 \end{vmatrix}\frac{1}{x-y}\\
&\quad + \begin{vmatrix} 2a_1 & a_2 \\ 2a_2 & 3a \end{vmatrix}\begin{vmatrix} x & 1 \\ y & 1 \end{vmatrix}\cdot\frac{1}{x-y} =\\
&= \begin{vmatrix} 3 & 2a_1 \\ a_1 & 2a_2 \end{vmatrix} xy + \begin{vmatrix} 3 & a_2 \\ a_1 & 3a_3 \end{vmatrix}(x+y) + \begin{vmatrix} 2a_1 & a_2 \\ 2a_2 & 3a_3 \end{vmatrix}.
\end{aligned}
\]
\Folio{196}If we arrange the right-hand side in powers of $y$, we get
\[
\left\{\begin{vmatrix} 3 & 2a_1 \\ a_1 & 2a_2 \end{vmatrix} x + \begin{vmatrix} 3 & a_2 \\ a_1 & 3a_3 \end{vmatrix}\right\} y
+ \left\{\begin{vmatrix} 3 & a_2 \\ a_1 & 3a_3 \end{vmatrix} x + \begin{vmatrix} 2a_1 & a_2 \\ 2a_2 & 3a_3 \end{vmatrix}\right\} = p_1y+p_2.
\]
Eliminating $x$ from the two equations
\[
p_1=0, \qquad p_2=0
\]
gives the discriminant:
\[
-81\cdot\Delta_f=
\begin{vmatrix}
\begin{vmatrix} 3 & 2a_1 \\ a_1 & 2a_2 \end{vmatrix}, & \begin{vmatrix} 3 & a_2 \\ a_1 & 3a_3 \end{vmatrix} \\
\begin{vmatrix} 3 & a_2 \\ a_1 & 3a_3 \end{vmatrix}, & \begin{vmatrix} 2a_1 & a_2 \\ 2a_2 & 3a_3 \end{vmatrix}
\end{vmatrix}
= 4(3a_2-a_1{}^2)(3a_3a_1-a_2{}^2)-(9a_3-a_1a_2)^2,
\]
or\footnote{Translator's note: The term \ensuremath{-4a_1{}^3a_2} should be \ensuremath{-4a_1{}^3a_3}. The term cubic in \ensuremath{a_1} comes from multiplying \ensuremath{-a_1{}^2} by \ensuremath{3a_3a_1} in the preceding product, with coefficient \ensuremath{-4} after division by 3.}
\[
-27\Delta_f = 18a_1a_2a_3 - 4a_1{}^3a_2 - 4a_2{}^3 + a_1{}^2a_2{}^2 - 27a_3{}^2.
\]
The negative sign on the left comes from the fact (cf. no.~\XR{150}) that the resultant $R'$ computed by Cayley's method and the resultant $R$ formed by Sylvester's method are related by
\[
(-1)^{\frac{n(n-1)}{2}} R'_{f_1,f_2} = R_{f_1,f_2}.
\]
If we want to compute the double root of $f$, we can use either of the two equations $p_1=0$, $p_2=0$ for this purpose (cf. no.~\XR{179}).

\SecMark{Simultaneous system of homogeneous linear Diophantine equations}\GSec[(Appendix to \S\,8.)]{15}{Simultaneous system of homogeneous linear \Example{19}Diophantine equations.}

\Art{184}{184}{184. Finding integer solutions in general}\textit{Finding integer solutions in general.} In no.~\XR{109} we discussed the most general solution of a system of linear equations in which the number of unknowns exceeds the number of equations by more than 1. In some cases, especially in certain principal problems of the theory of invariants, we are interested not in the most general solution but in those solutions that contain only integer
\Folio{197}values of the unknowns, or even only positive integers. Although the method developed below for finding such systems of values does not call on the theory of determinants, this nevertheless seems the right place to discuss those points of the problem that we will use in the second and third volumes. In practice, the theory we develop here for solving such Diophantine equations will hardly be followed in the general case; for the proofs that follow, however, it serves our purpose extremely well.

\textit{Solving a single Diophantine equation.} Let the linear equation in $n$ unknowns be given:
\weq{I}{a_1x_1 + a_2x_2 + a_3x_3 + \cdots a_nx_n = 0.}
All the coefficients are integers, and the problem is to find integer values of the unknowns that satisfy it. To do so, we take the coefficient $a_i$ of the equation with the smallest absolute value and divide all the other $a_k$ by it. If $q_k$ is the quotient and $r_k$ the remainder, then
\[
a_k = q_ka_i + r_k.
\]
Putting these values of $a_k$ into (I) gives
\[
a_i\left(x_i + \sum_k q_kx_k\right) + r_1x_1 + r_2x_2 + r_3x_3 + \cdots r_nx_n = 0,
\]
or, if we set
\[
x_i + \sum_k q_kx_k = \lambda_i,
\]
it follows that
\weq{II}{a_i\lambda_i + r_1x_1 + r_2x_2 + \cdots r_nx_n = 0.}
The coefficients of this new equation are now smaller than those of the first, so we have reduced the problem to an easier one. We repeat this procedure until the smallest coefficient, that of some unknown, is the number 1, that is, until we reach the equation\footnote{Translator's note: The coefficient of \ensuremath{\lambda_2} should be \ensuremath{\varrho_2}, following the indexing of the other coefficients.}
\weq{III}{\lambda_i = \varrho_1\lambda_1 + \varrho_3\lambda_2 + \varrho_3\lambda_3 + \cdots \varrho_{n-1}\lambda_{n-1},}
where the quantities $\varrho_i$ are some integers and the $\lambda_i$ are partly newly introduced unknowns and partly unknowns of the first equation still in use. By elimination we then get a value for each unknown:
\weq{IV}{\FolioM{198}x_i = \xi_i\lambda_1 + \eta_i\lambda_2 + \cdots \pi_i\lambda_{n-1},}
where $\xi_i$, $\eta_i \ldots \pi_i$ are integers, at least one of them nonzero. This gives the most general solution of the Diophantine equation. The number of parameters $\lambda$ in (IV) is always one less than the number of unknowns.

\Art{185}{185}{185. Example}\textit{Example.}
\weq{1}{5x+8y+12z-43t=0.}
Since the smallest coefficient is the number 5, we set
\weq{2}{x+2y+2z-9t=\lambda_1}
and get
\[
5\lambda_1 - 2y + 2z + 2t = 0.
\]
If we substitute in this
\weq{3}{2\lambda_1-y+z+t=\lambda_2,}
we get the equation
\weq{4}{-2\lambda_2=\lambda_1.}
Putting this value of $\lambda_1$ into (3) gives
\weq{5}{t=y-z+5\lambda_2.}
To this we add\footnote{Translator's note: In (6), \ensuremath{-12z} should be \ensuremath{-11z}. Substituting (4) and (5) in (2) gives \ensuremath{x=-2\lambda_2-2y-2z+9(y-z+5\lambda_2)=7y-11z+43\lambda_2}.}
\weq{6}{x=7y-12z+43\lambda_2,}
which we get by substituting the values of $\lambda_1$ and $t$ from (4) and (5) into (2). These two equations (5) and (6), together with
\[
y=y, \qquad z=z,
\]
give the general solution of the Diophantine equation (1). For
\[
\begin{array}{@{}r@{\quad}r@{\quad}r@{}}
y=1, & z=0, & \lambda_2=0\\
z=1, & y=0, & \lambda_2=0\\
\lambda_2=1, & y=0, & z=0
\end{array}
\]
we get the particular solutions\footnote{Translator's note: The middle entry in the row for \ensuremath{x} should be \ensuremath{-11}. For this solution, \ensuremath{y=0}, \ensuremath{z=1}, and \ensuremath{t=-1}; equation (1) then gives \ensuremath{5x+55=0}. In the third row \ensuremath{q} stands for \ensuremath{y}.}
\[
\begin{array}{@{}r@{}r@{\quad}r@{\quad}r@{}}
t={} & 1, & -1, & 5\\
x={} & 7, & -12, & 43\\
q={} & 1\phantom{,} & 0\phantom{,} & 0\\
z={} & 0\phantom{,} & 1\phantom{,} & 0,
\end{array}
\]
and we see that the coefficients $\xi_i$, $\eta_i \ldots \pi_i$ in (IV) are nothing other than these simple solutions of the given equation.

\NextFolio{199}\Art{186}{186}{186. Solving several simultaneous Diophantine equations}\textit{Solving several simultaneous Diophantine equations.} The general solution of a single equation is thus given by
\[ x_i = \lambda_1 \xi_i + \lambda_2 \eta_i + \lambda_3 \zeta_i + \cdots \lambda_{n-1} \pi_i, \quad i = 1, 2 \ldots n, \]
where all the quantities on the right are integers. If we then have two Diophantine equations in $n$ unknowns to solve, we can first treat the first equation by the preceding method (no.~\XR{184}) and put the resulting values of the $x_i$ into the second equation. Since there is one fewer parameter $\lambda_i$ than there are unknowns, this gives an equation in $\lambda_i$ with $n - 1$ unknowns. We treat it just as we did the first equation for $x_i$, and we get a system of values
\[ \lambda_i = \mu_1 \alpha_i + \mu_2 \beta_i + \mu_3 \gamma_i \cdots + \mu_{n-2} \varphi_i, \]
which, when substituted into the solutions for $x_i$, gives the general solution of the two simultaneous Diophantine equations. We repeat the operations in exactly the same way when solving three, four, or more Diophantine equations, and for $\varrho$ equations with $n$ unknowns, $\varrho < n$, we get
\weq{V}{x_i = \xi_i \nu_1 + \eta_i \nu_2 + \zeta_i \nu_3 + \cdots \pi_i \nu_{n-\varrho}.}

\Art{187}{187}{187. Positive integer solutions}\textit{Positive integer solutions.} To find the positive integer solutions we have no systematic method like the one above. We can see from the outset that the equation
\[ a_x = a_1 x_1 + a_2 x_2 + a_3 x_3 + \cdots a_n x_n = 0 \]
admits no positive solution at all as soon as the coefficients $a_i$ themselves are all positive, apart from the trivial solution $x_i = 0$. The same holds for a system of Diophantine equations as soon as there is a single combination with all positive coefficients, since positive solutions cannot satisfy it. We may therefore assume that a number of coefficients are negative; we denote them\footnote{Translator's note: If \ensuremath{b_i} denotes the negative coefficients themselves, (VI) should read \ensuremath{a_x=-b_y}, since their terms are moved to the other side. The positive values in no.~\XR{188} show that the printed equation is intended to use \ensuremath{b_i} for the magnitudes of those coefficients.} by $b_i$ and hence write equation (I) in the form
\weq{VI}{a_x = b_y.}
We claim two things about this equation: first, it always has positive solutions; second, the number of simple positive solutions it has is finite. By simple solutions we mean those solutions $x_i$ that can no longer be made up of others in the form
\[ x_i = \xi_i + \eta_i. \]
\Folio{200}Solutions that can be made up in this way we call composite.

\Art{188}{188}{188. Particular integer solutions}\textit{Particular integer solutions.} As for the first claim, it is easy to see that it is right. First, we set all but one unknown on each side equal to zero and get
\[ a_i x_i = b_k y_k. \]
Equation (VI) is satisfied by the positive values\footnote{Translator's note: The zero assignments in the following display should read \ensuremath{x_j=0} for \ensuremath{j\ne i} and \ensuremath{y_\ell=0} for \ensuremath{\ell\ne k}. The two selected unknowns must be excluded from these assignments, since they are given positive values.}
\[ x_i = b_k, \quad y_k = a_i, \quad x_1 = x_2 = \cdots y_\varrho = y_\sigma = \cdots \text{etc.} = 0. \]
There are $m \cdot n$ such solutions. Besides these there are a great many other simple positive solutions; but the total number of them must be finite. For if we have a solution $x_i = \xi_i$ and $y_k = \eta_k$ such that both
\[
\begin{aligned}
\xi_i &> b_k\\
\eta_k &> a_i
\end{aligned}
\]
hold, then this solution is no longer simple but composite. For the difference between it and the solution mentioned above also satisfies equation (VI). Thus the values $\xi_i, \eta_k \ldots$ and so on of simple solutions have upper bounds and can therefore occur only in finite number. [The objection that $\xi_i$ alone could grow beyond all bounds while $\eta_k$ did not exceed the bound $a_i$ is untenable from the outset, since equation (VI) has to hold.]

\Art{189}{189}{189. General positive integer solutions}\textit{General positive integer solutions.} Now if $N$ is the number of all the simple positive solutions, say
\[
\begin{array}{@{}r@{}lllll@{}}
x_1 = {} & \xi_1 & \eta_1 & \zeta_1 & \ldots & \pi_1\\
x_2 = {} & \xi_2 & \eta_2 & \zeta_2 & \ldots & \pi_2\\
\hdotsfor{6}\\
y_1 = {} & \alpha_1 & \beta_1 & \gamma_1 & \ldots & \psi_1\\
y_2 = {} & \alpha_2 & \beta_2 & \gamma_2 & \ldots & \psi_2,\\
\hdotsfor{6}
\end{array}
\]
we get the most general positive solution, as before (no.~\XR{184}), by multiplying the columns of this system by
\[ \lambda_1, \quad \lambda_2, \quad \lambda_3 \ldots \lambda_N \]
and adding the products in each row, namely
\weq{VII}{\left\{\begin{array}{@{\,}l@{}} x_i = \xi_i \lambda_1 + \eta_i \lambda_2 + \cdots \pi_i \lambda_N\\ y_k = \alpha_k \lambda_1 + \beta_k \lambda_2 + \cdots \psi_k \lambda_N \end{array}\right..}
\Folio{201}Now if, in addition to the first equation (VI)
\[ a_x = b_y, \]
there is a second simultaneous equation
\[ c_x = d_y, \]
we put the values of $x_i$ and $y_k$ from (VII) into this second equation, as before. We thus get a new equation in $N$ unknowns $\lambda_i$. The number of its simple positive solutions must be finite, as before, and its general positive solution is of the form
\[ \lambda_i = \mathfrak{a}_i \mu_1 + \mathfrak{b}_i \mu_2 + \mathfrak{c}_i \mu_3 + \mathfrak{d}_i \mu_4 + \cdots + \mathfrak{r}_i \mu_M. \]
We put these values into system (VII) and get the general positive solution of the two simultaneous Diophantine equations. The simple solutions come from it when we take one quantity $\mu_i = 1$ and set all the others equal to zero.

In the same way we see that an arbitrary system of Diophantine equations has only a finite number of simple positive solutions.

\GOrnament

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{German–English glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{German–English glossary}
\noindent Each entry links to an example in both texts. The two numbers on the right are pages of this reader. The line below the terms gives the printed page of the example and a \Go{sources}{work in English} where the concept or the usage is explained; if that work uses another word, it stands in parentheses.

Some words have here a sense that differs from later usage. A \emph{derangement} is a pair of elements in the wrong order, not a permutation without fixed elements. \emph{Well ordered} says that the indices increase. The \emph{modulus} of a substitution is its sign. \emph{Reihe} means a column where it stands beside \emph{Zeile}, and a row where it stands beside \emph{Colonne}; the translation has the one that is meant. \emph{Stürzen} (pp.~\Go{de-f-150}{150}, \Go{de-f-156}{156}, \Go{de-f-188}{188}) is to turn upside down, that is, to reverse the order of the rows or columns.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{German term}English equivalent\hfill
\makebox[.082\linewidth][r]{German}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\newcommand{\TermRow}[7]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{5pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright\foreignlanguage{ngerman}{\Go{de-example-#1}{\bfseries\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-example-#1}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{de-example-#1}{\PageFor{de-example-#1}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-example-#1}{\PageFor{en-example-#1}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent S.~#4\enspace\textcolor{Hairline}{/}\enspace\Go{ref-#5}{[#5] #6}, #7\strut\par\endgroup
\vskip 5pt\Rule\end{minipage}\par\penalty0}

\vfill
\TermRow{1}{Absolutglied}{constant term}{117}{3}{Burnside and Panton}{Introduction, p.~2 (absolute term)}
\vfill
\TermRow{2}{adjungirte Determinante}{adjoint determinant}{88}{2}{Bôcher}{\S\,11, p.~30}
\vfill
\TermRow{3}{alternirende Function}{alternating function}{121}{1}{Scott}{ch.~XII, art.~1, p.~149}
\vfill
\TermRow{4}{Axencoordinaten}{axis coordinates}{100}{2}{Bôcher}{\S\,35, pp.~110–111 (line-coordinates in space)}
\vfill
\TermRow{5}{Bézout'sche Determinante}{Bézout's determinant}{158}{1}{Scott}{ch.~XI, arts.~15–16, pp.~141–142}
\vfill
\TermRow{6}{binäre Form}{binary form}{V}{7}{Grace and Young}{ch.~I, art.~4, p.~3}
\vfill
\TermRow{7}{Cayley'sche Methode}{Cayley's method}{158}{4}{Salmon}{art.~87, p.~83}
\vfill
\TermRow{8}{Colonne}{column}{18}{3}{Burnside and Panton}{art.~107, p.~232}
\vfill
\TermRow{9}{Complexion}{complexion}{1}{1}{Scott}{ch.~II, art.~2, p.~9 (arrangement)}
\vfill
\TermRow{10}{conjugirt complex}{complex conjugate}{172}{5}{Dickson}{ch.~II, p.~22}
\vfill
\TermRow{11}{correspondirende Determinante}{corresponding determinant}{55}{2}{Bôcher}{\S\,7, Definition~5, p.~23 (algebraic complement)}
\clearpage\TermHeading
\vfill
\TermRow{12}{correspondirende Matrices}{corresponding matrices}{94}{2}{Bôcher}{\S\,18, pp.~49–50 (equations and a fundamental system of their solutions)}
\vfill
\TermRow{13}{cyclische Vertauschung}{cyclic interchange}{28}{1}{Scott}{ch.~II, arts.~5–7, pp.~11–12 (cyclical permutation)}
\vfill
\TermRow{14}{Cyclus}{cycle}{5}{8}{Netto}{ch.~II, p.~19}
\vfill
\TermRow{15}{Derangement}{derangement (inversion)}{1}{1}{Scott}{ch.~II, art.~1, p.~8 (inversion)}
\vfill
\TermRow{16}{Determinante}{determinant}{17}{1}{Scott}{ch.~II, art.~8, p.~13}
\vfill
\TermRow{17}{Diagonalglied}{diagonal term}{23}{1}{Scott}{ch.~II, art.~8, p.~13 (leading term)}
\vfill
\TermRow{18}{Differenzenproduct}{product of differences}{4}{1}{Scott}{ch.~II, art.~4, p.~11}
\vfill
\TermRow{19}{diophantische Gleichung}{Diophantine equation}{196}{6}{Chrystal}{ch.~XXXII, \S\,10, p.~473}
\vfill
\TermRow{20}{Discriminante}{discriminant}{185}{3}{Burnside and Panton}{art.~147, p.~331}
\vfill
\TermRow{21}{Doppelindex}{double index}{15}{1}{Scott}{ch.~II, art.~8, p.~13 (double suffixes)}
\vfill
\TermRow{22}{Doppelwurzel}{double root}{191}{5}{Dickson}{ch.~I, \S\,7, p.~8}
\vfill
\TermRow{23}{einfache Vertauschung}{simple interchange}{5}{1}{Scott}{ch.~II, arts.~2 and 5, pp.~9, 12}
\vfill
\TermRow{24}{Element}{element}{19}{1}{Scott}{ch.~II, art.~8, p.~13}
\vfill
\TermRow{25}{Elimination}{elimination}{108}{3}{Burnside and Panton}{art.~140, p.~318}
\vfill
\TermRow{26}{Entwicklung nach Unterdeterminanten}{expansion by subdeterminants}{35}{5}{Dickson}{ch.~XI, \S\,4, p.~130}
\vfill
\TermRow{27}{erste Abgeleitete}{first derivative}{190}{3}{Burnside and Panton}{art.~6, p.~8 (derived function)}
\clearpage\TermHeading
\vfill
\TermRow{28}{Formensystem}{system of forms}{V}{7}{Grace and Young}{ch.~VI, art.~95, p.~101 (complete system)}
\vfill
\TermRow{29}{Functionaldeterminante}{Jacobian (functional determinant)}{120}{4}{Salmon}{art.~88, p.~84}
\vfill
\TermRow{30}{Fundamentalsatz der Algebra}{fundamental theorem of algebra}{166}{5}{Dickson}{ch.~V, p.~47}
\vfill
\TermRow{31}{ganze Function}{integral function}{102}{3}{Burnside and Panton}{Introduction, p.~1}
\vfill
\TermRow{32}{gemeinschaftliche Wurzel}{common root}{175}{3}{Burnside and Panton}{art.~148, p.~333}
\vfill
\TermRow{33}{geränderte Determinante}{bordered determinant}{72}{2}{Bôcher}{\S\,10, p.~28}
\vfill
\TermRow{34}{Gewicht}{weight}{148}{4}{Salmon}{art.~56, p.~58}
\vfill
\TermRow{35}{Glied}{term}{18}{1}{Scott}{ch.~II, art.~8, p.~13}
\vfill
\TermRow{36}{grösster gemeinsamer Factor}{greatest common factor}{131}{2}{Bôcher}{\S\,66, p.~188 (greatest common divisor)}
\vfill
\TermRow{37}{gut geordnet}{well ordered}{1}{1}{Scott}{ch.~II, art.~1, p.~8 (natural order)}
\vfill
\TermRow{38}{Hauptdiagonale}{principal diagonal}{31}{1}{Scott}{ch.~II, art.~8, p.~13}
\vfill
\TermRow{39}{Hauptklasse}{principal class}{5}{1}{Scott}{ch.~II, art.~1, p.~8 (the two classes of permutations)}
\vfill
\TermRow{40}{homogene lineare Gleichungen}{homogeneous linear equations}{101}{2}{Bôcher}{\S\,17, p.~47}
\vfill
\TermRow{41}{identische Lösung}{trivial solution}{101}{2}{Bôcher}{\S\,17, Theorem~3, p.~47}
\vfill
\TermRow{42}{Invariante}{invariant}{153}{7}{Grace and Young}{ch.~I, art.~9, p.~7}
\vfill
\TermRow{43}{isobare Function}{isobaric function}{148}{2}{Bôcher}{\S\,79, p.~222}
\clearpage\TermHeading
\vfill
\TermRow{44}{Kettenbruch}{continued fraction}{133}{6}{Chrystal}{ch.~XXXII, \S\,1, p.~423}
\vfill
\TermRow{45}{Laplace'scher Satz}{Laplace's theorem}{74}{1}{Scott}{ch.~IV, art.~5, pp.~30–32}
\vfill
\TermRow{46}{linear unabhängig}{linearly independent}{114}{2}{Bôcher}{\S\,12, Definition~2, p.~35}
\vfill
\TermRow{47}{linearer Factor}{linear factor}{167}{5}{Dickson}{ch.~VI, \S\,1, p.~55}
\vfill
\TermRow{48}{Matrix}{matrix}{18}{2}{Bôcher}{\S\,7, Definition~1, p.~20}
\vfill
\TermRow{49}{Modul}{modulus (sign of a substitution)}{15}{1}{Scott}{ch.~II, art.~4, p.~11 (sign of an arrangement)}
\vfill
\TermRow{50}{Multiplication von Determinanten}{multiplication of determinants}{73}{2}{Bôcher}{\S\,9, p.~26}
\vfill
\TermRow{51}{Näherungswerth}{convergent}{133}{6}{Chrystal}{ch.~XXXII, \S\,6, p.~431}
\vfill
\TermRow{52}{Newton'sche Identitäten}{Newton's identities}{178}{5}{Dickson}{ch.~VII, \S\,5, p.~70 (Newton's formulæ)}
\vfill
\TermRow{53}{\(n\)-gliedrig}{\(n\)-rowed}{19}{2}{Bôcher}{\S\,7, p.~22 (\(r\)-rowed determinant)}
\vfill
\TermRow{54}{Partialdeterminante}{partial determinant}{48}{1}{Scott}{ch.~IV, art.~1, p.~28 (minor)}
\vfill
\TermRow{55}{partieller Differentialquotient}{partial derivative}{120}{3}{Burnside and Panton}{art.~147, p.~331 (differential coefficient)}
\vfill
\TermRow{56}{Permutation}{permutation}{1}{1}{Scott}{ch.~II, art.~1, p.~8}
\vfill
\TermRow{57}{Potenzsumme}{power sum}{178}{5}{Dickson}{ch.~VII, \S\,5, p.~69}
\vfill
\TermRow{58}{Proportionalitätsfactor}{factor of proportionality}{99}{2}{Bôcher}{\S\,12, p.~34 (proportional sets of constants)}
\vfill
\TermRow{59}{Reihe}{row or column}{26}{3}{Burnside and Panton}{art.~107, p.~232 (line)}
\clearpage\TermHeading
\vfill
\TermRow{60}{Rest}{remainder}{131}{2}{Bôcher}{\S\,66, pp.~188–189}
\vfill
\TermRow{61}{Resultante}{resultant}{102}{3}{Burnside and Panton}{art.~140, p.~318}
\vfill
\TermRow{62}{schiefsymmetrisch}{skew-symmetric}{78}{1}{Scott}{ch.~VIII, art.~4, p.~90}
\vfill
\TermRow{63}{Strahlencoordinaten}{ray coordinates}{100}{2}{Bôcher}{\S\,35, pp.~110–111 (line-coordinates in space)}
\vfill
\TermRow{64}{Substitution}{substitution}{3}{8}{Netto}{ch.~I, \S\,13, p.~12}
\vfill
\TermRow{65}{symbolische Methode; Symbolik}{symbolism}{V}{7}{Grace and Young}{ch.~I, p.~1 (symbolical notation)}
\vfill
\TermRow{66}{symmetrische Determinante}{symmetric determinant}{78}{1}{Scott}{ch.~VIII, art.~1, p.~88}
\vfill
\TermRow{67}{symmetrische Function}{symmetric function}{176}{5}{Dickson}{ch.~VII, \S\,1, p.~63}
\vfill
\TermRow{68}{ternäre Form}{ternary form}{VI}{7}{Grace and Young}{ch.~I, art.~4, p.~3}
\vfill
\TermRow{69}{Transposition}{transposition}{23}{2}{Bôcher}{\S\,7, Definition~2 and note, p.~21}
\vfill
\TermRow{70}{unabhängige Veränderliche}{independent variable}{120}{5}{Dickson}{ch.~VII, \S\,1, p.~63}
\vfill
\TermRow{71}{Unterdeterminante (Minor)}{subdeterminant (minor)}{31}{5}{Dickson}{ch.~XI, \S\,3, p.~129}
\vfill
\TermRow{72}{verschwindet identisch}{vanishes identically}{38}{2}{Bôcher}{\S\,1, p.~3}
\vfill
\TermRow{73}{Vertauschung}{interchange}{10}{1}{Scott}{ch.~II, art.~3, p.~10}
\vfill
\TermRow{74}{Wurzel}{root}{176}{3}{Burnside and Panton}{Introduction, p.~2}
\vfill
\TermRow{75}{Zeile}{row}{18}{3}{Burnside and Panton}{art.~107, p.~232}
\vfill\clearpage
\Drop{sources}{0}{References for the glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{References for the glossary}
\noindent The numbers after each reference lead back to the entries that cite it.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize Entries\enspace #3\strut}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{Robert Forsyth Scott, The Theory of Determinants and their Applications, second edition, revised by G.~B. Mathews, Cambridge University Press, 1904.\enspace\href{https://archive.org/details/theoryofdetermin00scotuoft}{\sffamily\footnotesize [Online]}}{\Go{g-3}{3},\hskip.5em plus.15em\relax \Go{g-5}{5},\hskip.5em plus.15em\relax \Go{g-9}{9},\hskip.5em plus.15em\relax \Go{g-13}{13},\hskip.5em plus.15em\relax \Go{g-15}{15},\hskip.5em plus.15em\relax \Go{g-16}{16},\hskip.5em plus.15em\relax \Go{g-17}{17},\hskip.5em plus.15em\relax \Go{g-18}{18},\hskip.5em plus.15em\relax \Go{g-21}{21},\hskip.5em plus.15em\relax \Go{g-23}{23},\hskip.5em plus.15em\relax \Go{g-24}{24},\hskip.5em plus.15em\relax \Go{g-35}{35},\hskip.5em plus.15em\relax \Go{g-37}{37},\hskip.5em plus.15em\relax \Go{g-38}{38},\hskip.5em plus.15em\relax \Go{g-39}{39},\hskip.5em plus.15em\relax \Go{g-45}{45},\hskip.5em plus.15em\relax \Go{g-49}{49},\hskip.5em plus.15em\relax \Go{g-54}{54},\hskip.5em plus.15em\relax \Go{g-56}{56},\hskip.5em plus.15em\relax \Go{g-62}{62},\hskip.5em plus.15em\relax \Go{g-66}{66},\hskip.5em plus.15em\relax \Go{g-73}{73}}
\GRef{2}{Maxime Bôcher, Introduction to Higher Algebra, prepared with the co-operation of E.~P.~R. Duval, Macmillan, New York, 1907 (page numbers of the printing of 1915).\enspace\href{https://archive.org/details/introductiontohi00bc}{\sffamily\footnotesize [Online]}}{\Go{g-2}{2},\hskip.5em plus.15em\relax \Go{g-4}{4},\hskip.5em plus.15em\relax \Go{g-11}{11},\hskip.5em plus.15em\relax \Go{g-12}{12},\hskip.5em plus.15em\relax \Go{g-33}{33},\hskip.5em plus.15em\relax \Go{g-36}{36},\hskip.5em plus.15em\relax \Go{g-40}{40},\hskip.5em plus.15em\relax \Go{g-41}{41},\hskip.5em plus.15em\relax \Go{g-43}{43},\hskip.5em plus.15em\relax \Go{g-46}{46},\hskip.5em plus.15em\relax \Go{g-48}{48},\hskip.5em plus.15em\relax \Go{g-50}{50},\hskip.5em plus.15em\relax \Go{g-53}{53},\hskip.5em plus.15em\relax \Go{g-58}{58},\hskip.5em plus.15em\relax \Go{g-60}{60},\hskip.5em plus.15em\relax \Go{g-63}{63},\hskip.5em plus.15em\relax \Go{g-69}{69},\hskip.5em plus.15em\relax \Go{g-72}{72}}
\GRef{3}{William Snow Burnside and Arthur William Panton, The Theory of Equations, with an Introduction to the Theory of Binary Algebraic Forms, second edition, Dublin University Press Series, 1886.\enspace\href{https://archive.org/details/theoryofequat2ed00burnuoft}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1},\hskip.5em plus.15em\relax \Go{g-8}{8},\hskip.5em plus.15em\relax \Go{g-20}{20},\hskip.5em plus.15em\relax \Go{g-25}{25},\hskip.5em plus.15em\relax \Go{g-27}{27},\hskip.5em plus.15em\relax \Go{g-31}{31},\hskip.5em plus.15em\relax \Go{g-32}{32},\hskip.5em plus.15em\relax \Go{g-55}{55},\hskip.5em plus.15em\relax \Go{g-59}{59},\hskip.5em plus.15em\relax \Go{g-61}{61},\hskip.5em plus.15em\relax \Go{g-74}{74},\hskip.5em plus.15em\relax \Go{g-75}{75}}
\GRef{4}{George Salmon, Lessons Introductory to the Modern Higher Algebra, fourth edition, Hodges, Figgis and Co., Dublin, 1885.\enspace\href{https://archive.org/details/salmonalgebra00salmrich}{\sffamily\footnotesize [Online]}}{\Go{g-7}{7},\hskip.5em plus.15em\relax \Go{g-29}{29},\hskip.5em plus.15em\relax \Go{g-34}{34}}
\GRef{5}{Leonard Eugene Dickson, Elementary Theory of Equations, John Wiley and Sons, New York, 1914.\enspace\href{https://archive.org/details/elementarytheory00dickuoft}{\sffamily\footnotesize [Online]}}{\Go{g-10}{10},\hskip.5em plus.15em\relax \Go{g-22}{22},\hskip.5em plus.15em\relax \Go{g-26}{26},\hskip.5em plus.15em\relax \Go{g-30}{30},\hskip.5em plus.15em\relax \Go{g-47}{47},\hskip.5em plus.15em\relax \Go{g-52}{52},\hskip.5em plus.15em\relax \Go{g-57}{57},\hskip.5em plus.15em\relax \Go{g-67}{67},\hskip.5em plus.15em\relax \Go{g-70}{70},\hskip.5em plus.15em\relax \Go{g-71}{71}}
\GRef{6}{George Chrystal, Algebra, an Elementary Text-Book for the Higher Classes of Secondary Schools and for Colleges, Part~II, second edition, Adam and Charles Black, London, 1906.\enspace\href{https://archive.org/details/algebraelementar02chryuoft}{\sffamily\footnotesize [Online]}}{\Go{g-19}{19},\hskip.5em plus.15em\relax \Go{g-44}{44},\hskip.5em plus.15em\relax \Go{g-51}{51}}
\GRef{7}{John Hilton Grace and Alfred Young, The Algebra of Invariants, Cambridge University Press, 1903.}{\Go{g-6}{6},\hskip.5em plus.15em\relax \Go{g-28}{28},\hskip.5em plus.15em\relax \Go{g-42}{42},\hskip.5em plus.15em\relax \Go{g-65}{65},\hskip.5em plus.15em\relax \Go{g-68}{68}}
\GRef{8}{Eugen Netto, The Theory of Substitutions and its Applications to Algebra, revised by the author and translated by F.~N. Cole, Ann Arbor, 1892.\enspace\href{https://archive.org/details/theoryofsubstitu00nett}{\sffamily\footnotesize [Online]}}{\Go{g-14}{14},\hskip.5em plus.15em\relax \Go{g-64}{64}}
\clearpage
\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent The signs below have the meanings given at the places named. The two links beside each open the printed page in the German and in the English text.
\newcommand{\UseSymbol}[3]{\par\addvspace{7pt}\noindent\begin{minipage}{\linewidth}
\raggedright\noindent{\color{Ink}\large #2}\hfill{\sffamily\small\Go{de-f-#1}{German #1}\quad\Go{en-f-#1}{English #1}}\par\smallskip
#3\par\vskip 6pt\Rule\end{minipage}\par}

\UseSymbol{1}{\((1\ 2\ 3\ 4\ 5)\)}{A permutation, written by its elements or by their indices. It is \emph{well ordered} if no index stands before a smaller one; every pair in the wrong order is a \emph{derangement} (inversion).}
\UseSymbol{4}{\(S=\begin{pmatrix}5&1&2&4&3\\4&5&1&3&2\end{pmatrix}\)}{A substitution: every number of the upper row is replaced by the number below it. The columns may stand in any order. In a cycle the lower row is the upper one moved on by one place.}
\UseSymbol{15}{\(\varepsilon_S\)}{The modulus of the substitution \(S\), \(+1\) or \(-1\) according to the class: the sign of the permutation in later usage.}
\UseSymbol{19}{\(a_{ik}\)}{An element of a matrix. The first index gives the row, the second the column. A matrix stands between single vertical lines, like the determinant formed from it.}
\UseSymbol{23}{\(\Sigma\pm a_{11}a_{22}\ldots a_{nn},\quad (a_1b_2c_3),\quad (ab)\)}{Three abbreviations of a determinant by its diagonal term. In the last the indices \(1,2\) are left out. With indices outside the parenthesis, as in \((ab)_{12}\) on \Go{de-f-64}{p.~64} (\Go{en-f-64}{English}), they name the columns.}
\UseSymbol{29}{\((ir),\ (ks)\)}{The number of derangements in a sequence of indices, here 0 or 1. On \Go{de-f-30}{p.~30} (\Go{en-f-30}{English}) the same for three indices.}
\UseSymbol{29}{\(i\gtrless r\)}{The indices are different. In the same way \(\Delta\gtrless0\) says that \(\Delta\) is not zero.}
\UseSymbol{32}{\(A_{ik}\)}{The minor of the element \(a_{ik}\), with its sign \((-1)^{i+k}\): the cofactor in later usage.}
\UseSymbol{48}{\(A_{\begin{subarray}{l}ir\\ks\end{subarray}}\)}{A minor of the second order, with its sign. The upper row gives the suppressed rows, the lower one the suppressed columns. Minors of higher order have more indices. The order counts the suppressed rows: a minor of order \(p\) of a determinant of degree \(n\) is itself a determinant of degree \(n-p\) (\Go{de-f-61}{p.~61}, \Go{en-f-61}{English}).}
\UseSymbol{39}{\(a_x,\ b_x,\ c_x\)}{Linear forms, \(a_x=a_1x_1+a_2x_2+\cdots\). The brackets \((bcd)\) are determinants. In the author's note on \Go{de-f-127}{p.~127} (\Go{en-f-127}{English}) \(a_x^{n-1}\) is a symbolic power, as in the second volume.}
\UseSymbol{107}{\(\varrho x_i=p_i\)}{The unknowns are proportional to the \(p_i\). The letter \(\varrho\) stands for an undetermined factor; elsewhere it is an index.}
\UseSymbol{120}{\(\begin{pmatrix}y_1&y_2&\ldots&y_n\\x_1&x_2&\ldots&x_n\end{pmatrix}\)}{The Jacobian (functional determinant) of the \(y\) with respect to the \(x\). The upper row is called the numerator, the lower one the denominator; equal quantities that stand one above the other may be left out. The sign has the form of a substitution, but another meaning.}
\UseSymbol{133}{\(f\GDeg{m}{x},\ \varphi\GDeg{n}{x}\)}{The index above the variable is the degree of the function in \(x\), not a power.}
\UseSymbol{137}{\(D_0,\ D_1,\ D_2,\ldots\)}{The common denominators in the expressions for the remainders of degree \(0,1,2,\ldots\) in the algorithm of the greatest common factor. \(D_0\) is the resultant; the others are its minors.}
\UseSymbol{138}{\(R_{f,\varphi}\)}{The resultant of \(f\) and \(\varphi\), in this order: \(R_{f,\varphi}=(-1)^{mn}R_{\varphi,f}\) (\Go{de-f-146}{p.~146}, \Go{en-f-146}{English}).}
\UseSymbol{149}{\(\xi_k\)}{Takes the place of the power \(x^k\), so that the multiples of \(f\) and \(\varphi\) by powers of \(x\) become linear functions of independent quantities.}
\UseSymbol{155}{\((b_0a_1),\ (a_ib_k)\)}{The determinants \(b_0a_1-b_1a_0\), \(a_ib_k-a_kb_i\); on \Go{de-f-159}{p.~159} (\Go{en-f-159}{English}) and after it also written \(d_{ik}\).}
\UseSymbol{178}{\(s_\varrho\)}{The sum of the \(\varrho\)th powers of the roots.}
\UseSymbol{185}{\(\Delta_f\)}{The discriminant, defined as the resultant \(R_{f_1,f}\), where \(f_1\) is the derivative of \(f\) divided by the degree \(n\). By formula (I) on \Go{de-f-187}{p.~187} (\Go{en-f-187}{English}) it is \((-1)^{\frac{n(n-1)}2}n^{-n}\) times the product of the squared differences of the roots. Later books usually call this product itself the discriminant.}
\Subhead{Signs of this edition}
\noindent The numbers of formulas stand at the left, also where the print has them at the right. Low and centred dots, letter-spaced words, italics and bold letters follow the print. Letters that the print sets in different forms, such as \(\varrho\) and \(\varkappa\), keep them.
\clearpage
\Drop{misprints}{0}{Misprints of the print}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints of the print}
\noindent The German text keeps the readings of the print, and the English text its formulas. This list gives the misprints and slips of the pen that were found, with the reading that the context requires. The page number opens the German text. In the English text a translator's note explains most of them where they occur.\par\medskip
\newcommand{\Mis}[4]{\par\noindent\hangindent=2.6em\hangafter=1\makebox[2.6em][l]{\sffamily\Go{de-f-#1}{#1}}\ifstrempty{#2}{}{{\color{Ink}#2:\ }}#3\hskip.5em\relax\textcolor{Ochre}{\(\rightarrow\)}\nobreak\hskip.5em\relax#4\par\vskip 1.8pt}
\begingroup\footnotesize\setlength\columnsep{20pt}\begin{multicols}{2}\raggedright\relpenalty=50\binoppenalty=100

\Mis{4}{product, line after the dots}{$(a_{n-2}-a_n)(a_{n-2}-a_n)$}{$(a_{n-2}-a_{n-1})(a_{n-2}-a_n)$}
\Mis{9}{$S_2$, upper row, last number}{3}{2}
\Mis{9}{}{\foreignlanguage{ngerman}{so ist Gesammtsumme}}{\foreignlanguage{ngerman}{so ist die Gesammtsumme}}
\Mis{12}{first line}{\foreignlanguage{ngerman}{mindestens zwei Einheiten}}{see the note in the English text}
\Mis{13}{$\beta$), second cycle, lower row, first number}{2}{5}
\Mis{13}{$\delta$), second cycle}{$(8\ 2)$, $(8\ 4)$}{$(8\ 4)$, $(8\ 2)$}
\Mis{14}{$S_2$, lower row, fifth number}{8}{9}
\Mis{14}{$\eta$)}{\foreignlanguage{ngerman}{die drei einfachen}}{\foreignlanguage{ngerman}{die zwei einfachen}}
\Mis{14}{$\zeta$), $S$, lower row, seventh number}{0}{8}
\Mis{15}{numbers of derangements}{8; 19; 12}{14; 25; 18}
\Mis{16}{$\gamma$)}{$\varepsilon_S=-1$}{$\varepsilon_S=+1$}
\Mis{16}{$\gamma$), sign of the product}{$G=-a_{01}a_{10}$}{$G=+a_{01}a_{10}$}
\Mis{18}{last row of the matrix}{$a_{m2}\ a_{m1}$}{$a_{m1}\ a_{m2}$}
\Mis{18}{}{\foreignlanguage{ngerman}{in Beispiel 4}}{\foreignlanguage{ngerman}{in Beispiel $\gamma$)}}
\Mis{19}{sums of nos.\ 14 and 15 (also p.~20)}{$\Sigma\pm G_i$}{$\Sigma G_i$}
\Mis{20}{}{\foreignlanguage{ngerman}{Permutanten benutzt}}{\foreignlanguage{ngerman}{Permutationen benutzt}}
\Mis{20}{$\Delta_4$, line 4, third term}{$+a_{31}a_{22}a_{34}a_{14}$}{$+a_{31}a_{22}a_{43}a_{14}$}
\Mis{20}{$\Delta_4$, line 5, second term}{$-a_{21}a_{24}a_{31}a_{43}$}{$-a_{21}a_{42}a_{13}a_{34}$}
\Mis{20}{$\Delta_4$, line 6, second term}{$+a_{21}a_{24}a_{33}a_{41}$}{$+a_{21}a_{42}a_{33}a_{14}$}
\Mis{21}{first line}{$a_{32}=b_{23}$}{$a_{23}=b_{32}$}
\Mis{22}{}{von $\Delta$}{von $D$}
\Mis{23}{}{\foreignlanguage{ngerman}{in Verbindung mit Gleichung (1)}}{\foreignlanguage{ngerman}{in Verbindung mit Gleichung (2)}}
\Mis{23}{transposed determinant, row 3}{$c\ b\ r\ v$}{$c\ f\ r\ v$}
\Mis{24}{after $\Delta_1$}{$\Delta = (a_1 b_2)$}{$\Delta_1 = (a_1 b_2)$}
\Mis{24}{after $\Delta_2$}{$\Delta = (a_1 b_2 c_3)$}{$\Delta_2 = (a_1 b_2 c_3)$}
\Mis{25}{$G_i$, terms 4 to 6}{$+a_{12}a_{21}a_{31},\ -a_{13}a_{21}a_{32},\ +a_{13}a_{22}a_{31}$}{$+a_{12}a_{23}a_{31},\ +a_{13}a_{21}a_{32},\ -a_{13}a_{22}a_{31}$}
\Mis{25}{$\overline{G}_i$, terms 5 and 6}{$+b_{23}b_{11}b_{32},\ -b_{33}b_{12}b_{31}$}{$-b_{23}b_{11}b_{32},\ +b_{23}b_{12}b_{31}$}
\Mis{25}{}{\foreignlanguage{ngerman}{ersten Lehrsatz (16)}}{\foreignlanguage{ngerman}{ersten Lehrsatz (17)}}
\Mis{26}{$D$}{$ayz$}{$ayr$}
\Mis{28}{both diagonal products}{$(a_{11}\ldots$}{$(a_{ik}\,a_{11}\ldots$}
\Mis{28}{$S$ in no.\ 21}{$1\ 2\ldots h$}{without $i$ above, without $k$ below}
\Mis{29}{$S$ in no.\ 22}{$1\ 2\ldots h$}{without $i$, $r$ above, without $k$, $s$ below}
\Mis{34}{}{$\alpha_{12}$}{$a_{12}$}
\Mis{34}{three times}{\foreignlanguage{ngerman}{die Unterdeterminante $A_{1i}$}}{\foreignlanguage{ngerman}{das Product $a_{1i}A_{1i}$}}
\Mis{35}{first bracket}{$ury$}{$urg$}
\Mis{35}{second determinant, row 2, last element}{$y$}{$g$}
\Mis{35}{}{\foreignlanguage{ngerman}{der Zahl $n$}}{\foreignlanguage{ngerman}{der Zahl $i$ in $\nu=1+i$}}
\Mis{36}{Example 4, all four determinants, after $n$}{$0$}{$o$, as in the row of letters $n,o,p$}
\Mis{36}{large determinant, row 2}{$0\ p\ r\ q$}{$0\ p\ q\ r$}
\Mis{40}{second row, last element}{$d_3$}{$d_2$}
\Mis{41}{}{$\Delta=\Delta_1+\Delta_2+\Delta_2$}{$\Delta=\Delta_1+\Delta_2+\Delta_3$}
\Mis{41}{first row, third element}{$\gamma_1-\gamma_1+\gamma_3$}{$\gamma_1-\gamma_2+\gamma_3$}
\Mis{42}{}{$b_{ii}$}{$b_{1i}$}
\Mis{44}{last two determinants, row 4 (also p.~45)}{$\frac{\alpha_2^2-\alpha_1^2}{\alpha_2-\alpha_1}$}{$\frac{\alpha_2^3-\alpha_1^3}{\alpha_2-\alpha_1}$}
\Mis{44}{last determinant, row 5}{$\frac{\alpha_2^3-\alpha_1^3}{\alpha_2-\alpha_1}$}{$\frac{\alpha_2^4-\alpha_1^4}{\alpha_2-\alpha_1}$}
\Mis{45}{denominator inside the product}{$\frac{(\alpha_i-\alpha_k)}{\alpha_5-\alpha_4}$}{$\alpha_5-\alpha_4$ once, under the whole product}
\Mis{47}{value of the determinant, prefactor}{$(\varrho+\sigma+\tau)$}{$-(\varrho+\sigma+\tau)$}
\Mis{51}{end of no. 46}{\foreignlanguage{ngerman}{die Elemente $a_{11}$ $a_{12}$}}{\foreignlanguage{ngerman}{die Elemente $a_{11}$ $a_{22}$}}
\Mis{52}{}{\foreignlanguage{ngerman}{jene Zeilen}}{\foreignlanguage{ngerman}{jene Zeilen und Colonnen}}
\Mis{54}{large determinant, second row}{$a_{32}$}{$a_{22}$}
\Mis{54}{large determinant, row $i+1$, second element}{$a_{i+1,1}$}{$a_{i+1,2}$}
\Mis{56}{large determinant, first row}{$a_{22}$}{$a_{12}$}
\Mis{61}{}{$\varrho_2\cdots<\varrho_3$}{$\varrho_2\cdots<\varrho_{n-3}$}
\Mis{61}{first sum, range}{\foreignlanguage{ngerman}{$i,k,r$ from 1 to $n$}}{$1\leqq i<k<r\leqq n$}
\Mis{65}{first row}{$a_{1p}\ a_{1p}$}{$a_{1p}$ (once)}
\Mis{66}{}{$q=n-p+1$}{$q=n-p-1$}
\Mis{68}{(3)}{$a_{21}a_{1,k-1}$}{$a_{21}a_{1k}$}
\Mis{68}{twice}{$A_{\substack{1k\\1i}}$}{$A_{\substack{1i\\1k}}$}
\Mis{69}{excluded indices}{$\varrho_n$}{$\varrho_1,\ldots,\varrho_{n-2}$}
\Mis{70}{second row}{$\alpha_{44}$}{$a_{44}$}
\Mis{71}{first sum, limits}{$i=3$ below, $i=1$ above}{$i=1$ below, $i=3$ above}
\Mis{71}{$A_{\substack{41\\43}}$}{$(1-)^{\nu_5}$}{$(-1)^{\nu_5}$}
\Mis{72}{first braced group, beside $x_1$, twice}{$y_2$}{$y_1$}
\Mis{73}{}{\foreignlanguage{ngerman}{angesetzte Zeile}}{\foreignlanguage{ngerman}{angesetzte Zeilen}}
\Mis{75}{end of the list}{\foreignlanguage{ngerman}{multiplicirte $n^{\mathrm{te}}$ Zeile}}{multiplicirte erste, zweite, dritte $\ldots$ $n^{\mathrm{te}}$ Zeile}
\Mis{75}{element beginning with $a_{11}b_{31}$}{$a_{12}b_{31}$}{$a_{12}b_{32}$}
\Mis{75}{second determinant, first row, last element}{$a_{n1}b_{n1}$}{$a_{n1}b_{11}$}
\Mis{78}{first product}{$(ab)_{14}$}{$(ab)_{34}$}
\Mis{78}{}{\foreignlanguage{ngerman}{vier Minoren}}{\foreignlanguage{ngerman}{sechs Minoren}}
\Mis{79}{}{\foreignlanguage{ngerman}{keine dieser Determinante}}{\foreignlanguage{ngerman}{keine dieser Determinanten}}
\Mis{81}{last row, second and last elements}{$a_{21}b_{\nu n}$; $a_{\nu 1}b_{\nu n}$}{$a_{21}b_{\nu 1}$; $a_{\nu 1}b_{\nu 1}$}
\Mis{81}{second determinant, row 4, first element}{$a_{1n}b_{1n}$}{$a_{1n}b_{4n}$}
\Mis{81}{}{$[(\nu+1)(\nu+2)+\cdots(\nu+n)]$}{$[(\nu+1)+(\nu+2)+\cdots+(\nu+n)]$}
\Mis{82}{(B), second row, last element}{$a_{\nu i_3}$}{$a_{\nu i_2}$}
\Mis{82}{(B), third row}{$a_{1i_2}$}{$a_{1i_3}$}
\Mis{83}{(A) and (C)}{$\varrho$ in two meanings}{two letters}
\Mis{83}{lower block, first row, second $b_{1i_2}$}{$b_{1i_2}$}{$b_{1i_3}$}
\Mis{83}{lower block, second row, first $b_{2i_{\nu+3}}$}{$b_{2i_{\nu+3}}$}{$b_{2i_{\nu+2}}$}
\Mis{84}{second row, first element, twice}{$b_{2i_2}\ b_{2i_2}$}{$b_{2i_1}\ b_{2i_2}$}
\Mis{84}{}{$D_\varrho^{(\nu)}$}{$\Delta_\varrho^{(\nu)}$}
\Mis{84}{end of the sum of indices}{)}{]}
\Mis{85}{second sum}{$i_{r+\varrho}$}{$i_{\nu+\varrho}$}
\Mis{85}{second line}{$(\nu^2+\nu+n^2+n+n^2-2\nu n+\nu^2+n-\tfrac12)$}{$\tfrac12(\nu^2+\nu+n^2+n+n^2-2\nu n+\nu^2+n-\nu)$}
\Mis{85}{$(F)$, second determinant, second row}{$a_{2i_1}$}{$b_{2i_1}$}
\Mis{86}{first determinant of the sum, first row}{$a_{2i_2}$}{$a_{1i_2}$}
\Mis{87}{last line, first determinant, second row}{$b_1\ b_2$}{$a_1\ a_2$}
\Mis{87}{product determinant, first column}{$v_1a$}{$u_1a$}
\Mis{88}{value of the determinant for $\sin^2v$}{$-\sin^2v$ as printed}{1 on the diagonal, $\cos v$ beside it}
\Mis{88}{upper right element}{$\cos\gamma+\cos\gamma_1$}{$\cos\gamma\cos\gamma_1$}
\Mis{89}{last row, second element}{$A_{1n}$}{$A_{2n}$}
\Mis{89}{last element}{dots missing}{$a_{n1}A_{n1}+\cdots+a_{nn}A_{nn}$}
\Mis{90}{fifth row of the product}{$a_{\varrho,\varrho-2}$}{$a_{\varrho,\varrho+2}$}
\Mis{92}{}{$A_{i_\mu k_\mu}$; $a_{i_\mu k_\mu}$}{$A_{i_\alpha k_\beta}$; $a_{i_\alpha k_\beta}$}
\Mis{94}{first matrix, last element}{$a_{\mu\nu}$}{$a_{\mu n}$}
\Mis{94}{end of the page}{\foreignlanguage{ngerman}{ent- $\mid$ entsprechenden}}{\foreignlanguage{ngerman}{entsprechenden}}
\Mis{94}{}{\foreignlanguage{ngerman}{jede Zeile der ersten mit dem entsprechenden jeder der zweiten}}{\foreignlanguage{ngerman}{mit den entsprechenden jeder der zweiten}}
\Mis{95}{running head}{§ 8}{§ 7}
\Mis{96}{product array, both indices of $c$ (also nos.\ 92 ff.)}{$c_{1,\mu+1}$}{$c_{\mu+1,1}$}
\Mis{96}{$A$, second row}{$c_{\nu,+2,1}$}{$c_{\nu+2,1}$}
\Mis{96}{range}{$\nu+\sigma=\nu$ to $n$}{$\nu+\sigma=\nu+1$ to $n$}
\Mis{96}{range}{$\mu+\varrho=\mu$ to $n$}{$\mu+\varrho=\mu+1$ to $n$}
\Mis{98}{row 3, second element}{$a_{32}b_{\nu+2,1}$}{$a_{31}b_{\nu+2,1}$}
\Mis{101}{(I), first equation}{$a_{12}x_3$}{$a_{12}x_2$}
\Mis{103}{$D^{(\mu+1)}$}{comma after $a_{n,\mu+1}$}{no comma}
\Mis{104}{(IV)}{$x_1$, $x_2$}{$x_\mu$, $x_{\mu+1}$}
\Mis{105}{(V)}{$A_{\mu+1,\mu}+$}{$A_{\mu+1,\mu}f_{\mu+1}+$}
\Mis{105}{}{\foreignlanguage{ngerman}{Systemes (II)}}{\foreignlanguage{ngerman}{Systemes (III)}}
\Mis{106}{number of equations, twice}{$n-\mu$}{$\mu$}
\Mis{107}{last label and number of equations}{$(n)$; $n$}{$(n-1)$; $n-1$}
\Mis{109}{no. 104}{$x_4:=A_{11}$}{$x_4=A_{11}$}
\Mis{109}{(I), second equation}{$a_{21}x_2$}{$a_{21}x_1$}
\Mis{109}{(I), last equation}{$a_{\mu3}+x_3$}{$a_{\mu3}x_3$}
\Mis{110}{first mention}{\foreignlanguage{ngerman}{Matrix (2)}}{\foreignlanguage{ngerman}{Matrix (1)}}
\Mis{111}{(III), second row}{$a_{2n}a_n$}{$a_{2n}x_n$}
\Mis{112}{suppressed columns}{$n-1$; $n+k$}{$\mu-1$; $\mu+k$}
\Mis{113}{appended row}{$b_1\ b_2\ b_2$}{$b_1\ b_2\ b_3$}
\Mis{114}{ranges}{$i=1\cdots n-1$; $k=2\cdots n$}{$i=1\cdots\nu$; $k=2\cdots\nu+1$}
\Mis{114}{theorem}{\foreignlanguage{ngerman}{Zeilen der Matrix (2)}}{\foreignlanguage{ngerman}{Zeilen der Matrix (1)}}
\Mis{114}{(I), first equation}{$u_3 x_4$}{$u_4 x_4$}
\Mis{115}{}{\foreignlanguage{ngerman}{dieser Gleichung}}{\foreignlanguage{ngerman}{dieser Gleichungen}}
\Mis{115}{}{$y_1q_{11}$}{$y_2q_{12}$}
\Mis{116}{$\varrho\cdot q_{34}$; $\sigma\cdot q_{34}$}{$p_{14}$; $\bar p_{14}$}{$p_{12}$; $\bar p_{12}$}
\Mis{116}{(3), first row, third element}{$x_2$}{$x_3$}
\Mis{117}{last column, third element}{$a_{3,n-1}$}{$a_{3,n+1}$}
\Mis{117}{last element}{$a_{nn+1}$}{$a_{n,n+1}$}
\Mis{118}{right-hand side}{$y$}{$y_k$}
\Mis{119}{$p_4$, second row}{$-7$}{$+7$}
\Mis{119}{example 3}{$p_2=-80$}{$p_2=80$}
\Mis{119}{third equation, constant term (also the matrix, p.~120)}{$-7$}{$+7$}
\Mis{122}{(2)}{$(-1)^{i+k}$}{\foreignlanguage{ngerman}{omit}}
\Mis{122}{$A_{\substack{ir\\ks}}$}{$(-1)^{\nu}$}{\foreignlanguage{ngerman}{omit}}
\Mis{122}{the element 1}{\foreignlanguage{ngerman}{Colonne}}{\foreignlanguage{ngerman}{Zeile}}
\Mis{123}{}{\foreignlanguage{ngerman}{Producte der Functionaldeterminante}}{\foreignlanguage{ngerman}{Producte der Functionaldeterminanten}}
\Mis{123}{second row, first element}{$\partial y^n$}{$\partial y_n$}
\Mis{123}{last row, first element, second product}{$\partial y_n$}{$\partial y_2$}
\Mis{123}{last row, last element, first product}{$\partial y_1/\partial x_1$}{$\partial y_1/\partial x_n$}
\Mis{124}{}{$f_1(x)$}{$f_i(x)$}
\Mis{124}{function symbol}{$\varphi$}{$\varphi_i$}
\Mis{125}{(3), last member}{$A_{ik}$}{$A_{ki}$}
\Mis{125}{number of the article}{\foreignlanguage{ngerman}{119 (a second time)}}{—}
\Mis{126}{(I), third factor, lower row}{$x_1\ x_2\ x_3$}{$y_1\ y_2\ x_3$}
\Mis{127}{product, last factor, lower row}{second dots}{$x_{n-1}$}
\Mis{127}{derivatives of $R$}{alternating signs}{\foreignlanguage{ngerman}{omit}}
\Mis{127}{author's note, sum}{$b_x^{n-1}$}{$b_x^{m-1}$}
\Mis{127}{last line but one}{$A_{ik}$}{$A_{ki}$}
\Mis{129}{}{\foreignlanguage{ngerman}{Relation (1)}}{\foreignlanguage{ngerman}{Relation (2)}}
\Mis{131}{both sums}{$A_{i1}$, $A_{i2}$}{$A_{1i}$, $A_{2i}$}
\Mis{132}{3) and 4)}{closing parenthesis missing}{$(b-q_1(a-bq))$}
\Mis{134}{degree of $B_1$}{$B_1\GDeg{n-m}{x}$}{$B_1\GDeg{m-n}{x}$}
\Mis{135}{degree of $B_3$}{$B_3\GDeg{2}{x}$}{$B_3\GDeg{m-n+2}{x}$}
\Mis{135}{degree of $q$ in the last term}{$q\GDeg{n-m}{x}$}{$q\GDeg{m-n}{x}$}
\Mis{135}{$D_{n-\mu}$ times}{$f$}{$f_\mu$}
\Mis{135}{}{\foreignlanguage{ngerman}{also vorhin}}{\foreignlanguage{ngerman}{als vorhin}}
\Mis{136}{}{$D_\mu\cdot f_\mu$}{$D_{n-\mu}\cdot f_\mu$}
\Mis{136}{vanishing denominators}{$D_{n-\nu+1}$; $D_{n-\nu}$}{$D_{\nu-1}$; $D_\nu$}
\Mis{136}{$B_n$, last coefficient}{$q_{n-1}$}{$q_{m-1}$}
\Mis{137}{(II), third equation}{$b_2q_2$}{$b_0q_2$}
\Mis{138}{third row of the $b$}{$b$}{$b_n$}
\Mis{138}{first two multipliers}{$x^{n-m-1}$; $x^{n-m-2}$}{$x^{m+n-1}$; $x^{m+n-2}$}
\Mis{138}{second row of each block}{$0\ a_1\ a_2$; $0\ b_1\ b_2$}{$0\ a_0\ a_1$; $0\ b_0\ b_1$}
\Mis{139}{degree of $\varphi$}{$\varphi\GDeg{m}{x}$}{$\varphi\GDeg{n}{x}$}
\Mis{139}{(I), second equation}{$b_1q_1$}{$b_0q_1$}
\Mis{139}{(I), equations with $a_mp_0$, $a_mp_1$ and the last}{indices of the $q$}{\foreignlanguage{ngerman}{up to $q_{m-2}$; last: $q_{m-4}$, $q_{m-3}$, $q_{m-2}$}}
\Mis{140}{(2) and (3)}{$q_{n-2}$}{$q_{m-2}$}
\Mis{141}{multiplier of $\varphi$}{$B_{n-1}$}{$\bar B_{n-1}$}
\Mis{141}{first powers compared}{$x^{m+n-1}$; $x^{m+n-2}$}{$x^{m+n-3}$; $x^{m+n-4}$}
\Mis{141}{(1), last equation; (2)}{indices}{see the note in the English text}
\Mis{141}{no.\ 133}{Nr.~130}{Nr.~131}
\Mis{142}{}{\foreignlanguage{ngerman}{System (1)}}{\foreignlanguage{ngerman}{System (1), (2)}}
\Mis{142}{}{\foreignlanguage{ngerman}{Reste $D_0$, $D_1$ und $D_2$}}{\foreignlanguage{ngerman}{Determinanten $D_0$, $D_1$ und $D_2$}}
\Mis{143}{}{\foreignlanguage{ngerman}{bis zur $\varrho^{\mathrm{ten}}$ Potenz}}{\foreignlanguage{ngerman}{bis zur $(\varrho+1)^{\mathrm{ten}}$ Potenz}}
\Mis{143}{(1)}{plus signs at the end of lines}{\foreignlanguage{ngerman}{omit}}
\Mis{144}{constant terms}{$a^4$; $b_4$}{$a_4$; $b_3$}
\Mis{144}{$D_1$, row 3, last element}{$b_4$}{0}
\Mis{144}{multiplier in (III)}{$p_0x$}{$p_0$}
\Mis{145}{$D_2p_0$, row 2, column 3}{0}{$b_0$}
\Mis{145}{$D_2q_1$, row 3, column 3}{0}{1}
\Mis{146}{}{\foreignlanguage{ngerman}{die $m$ ersten Zeilen}}{\foreignlanguage{ngerman}{die $n$ ersten Zeilen}}
\Mis{147}{second row}{$\lambda^{m-1}a_2$}{$\lambda^{m-1}a_1$}
\Mis{147}{last element}{$\lambda_0b_n$}{$\lambda^0b_n$}
\Mis{148}{}{$b_2x_2^{n-2}$}{$b_2x_1^{n-2}$}
\Mis{150}{$\psi$}{$c_0x^{q-1}+c_1x^{q-2}$}{$c_0x^q+c_1x^{q-1}$}
\Mis{151}{$z_1$}{$\alpha_1\xi_3$}{$a_1\xi_3$}
\Mis{151}{$\eta_3$}{$b_1\xi_2+b_2\xi_1$}{$b_1\xi_3+b_2\xi_2$}
\Mis{151}{$\eta_5$}{$b_0\xi_0$}{$b_0\xi_2$}
\Mis{152}{last term}{$a^m$}{$a_m$}
\Mis{153}{(3)}{$x^nf(1/x)$, $x^m\varphi(1/x)$}{$x^n\varphi(1/x)$, $x^mf(1/x)$}
\Mis{153}{}{one linear expression for $f$, one for $\varphi$}{both are the arguments of each form}
\Mis{154}{}{$a^3$}{$a_3$}
\Mis{154}{}{$\xi_1$, $\xi_3$, $\xi_2$}{$\xi_4$, $\xi_3$, $\xi_2$}
\Mis{154}{}{\foreignlanguage{ngerman}{der linearen Function}}{\foreignlanguage{ngerman}{der linearen Functionen}}
\Mis{155}{}{\foreignlanguage{ngerman}{durch Division $y_4$}}{\foreignlanguage{ngerman}{durch Division mit $y_4$}}
\Mis{155}{(3)}{$(b_0b_2)$}{$(b_0a_2)$}
\Mis{155}{determinant, upper right element}{\foreignlanguage{ngerman}{sign $+$}}{\foreignlanguage{ngerman}{sign $-$}}
\Mis{155}{(7)}{$\frac{(b_0a_1)}{b_0}$}{$\frac{(b_0a_1)}{b_0^2}$}
\Mis{156}{before $x^0f$}{dots missing}{$\ldots$}
\Mis{156}{}{\foreignlanguage{ngerman}{von gleichem Grade in $x$}}{\foreignlanguage{ngerman}{von gleichem Grade in $x$ sind}}
\Mis{156}{$A_{n-2}$; $B_{n-1}$}{$a^0x^{n-2}$; $b^0x^{n-1}$}{$a_0x^{n-2}$; $b_0x^{n-1}$}
\Mis{156}{}{Zahlenfactor}{\foreignlanguage{ngerman}{Factor $(-1)^{mn}b_0^m$}}
\Mis{157}{last of the upper $n$ rows, diagonal}{$b_0$}{$-b_0$}
\Mis{157}{first factor, last row}{$-b^{n-2}$}{$-b_{n-2}$}
\Mis{157}{value of $A$}{$(-1)^{n^2}b_0$}{$(-1)^{n^2}b_0^n$}
\Mis{158}{second element of the numerator}{$(b_0x+b_1f)$}{$(b_0x+b_1)f$}
\Mis{158}{first element of the denominator}{$x_0$}{$x^0$}
\Mis{158}{both formulas}{factor $(-1)^{\frac{n(n-1)}2}$}{\foreignlanguage{ngerman}{omit}}
\Mis{159}{last row, second element}{$c_{n-2,0}$}{$c_{n-1,1}$}
\Mis{159}{first row, last parenthesis}{$x_{n-1}$}{$x^{n-1}$}
\Mis{159}{divisor}{$y-x$}{$x-y$}
\Mis{159}{second parenthesis of the sum}{times $x^{n-2}$}{times $y^{n-2}$}
\Mis{159}{}{\foreignlanguage{ngerman}{ändert sich hierbei nicht}}{\foreignlanguage{ngerman}{um den Factor $(-1)^{\frac{n(n-1)}2}$}}
\Mis{160}{(III), limits of the sum}{$\lambda=0$ to $\varrho-\sigma$}{$\max(0,\varrho-\sigma)$ to $\min(\varrho,n-1-\sigma)$}
\Mis{160}{(IV)}{last terms}{see the note in the English text}
\Mis{161}{second element of the numerator}{$(b_0x-b_1)f$}{$(b_0x+b_1)f$}
\Mis{161}{}{$i,k\leqq\sigma$}{$i,k\leqq6$}
\Mis{162}{second element of the numerator}{$x^{p+q-2}$}{$x^{p+q-2}f$}
\Mis{162}{$B$, denominator, first group}{$x^m$}{$x^q$}
\Mis{164}{}{$a_1x$}{$a_2x$}
\Mis{165}{$y_6$}{$a^3$}{$a_3$}
\Mis{165}{}{$x^2\varphi$}{$x^2\psi$}
\Mis{165}{$R_{f,\psi}$, third term}{$c_0{}^2a_2c_0$}{$c_0{}^2a_2c_1$}
\Mis{166}{example 2}{$\varphi$}{$\psi$}
\Mis{166}{last term}{$a^n$}{$a_n$}
\Mis{167}{end points}{$\Sigma a_g$}{$\xi_1$}
\Mis{168}{first alternative}{$2^{\varrho}\cdot\nu$}{$2^{\varrho}\cdot\nu'$}
\Mis{168}{before “Ist hier”}{comma}{full stop}
\Mis{170}{second index of $R$}{$\Phi(u)$}{$\Phi(x)$}
\Mis{170}{twice, also p.~171}{$R_{f,\varphi}$}{$R_{f,\Phi}$}
\Mis{171}{$\Phi$, leading term}{$x^{n-1}$}{$nx^{n-1}$}
\Mis{175}{}{Nr.~148}{Nr.~151}
\Mis{175}{derivative; (1) (also (2), p.~176)}{$x^{n-\nu}$; $\alpha^{n-\nu}$}{$x^{m-\nu}$; $\alpha^{m-\nu}$}
\Mis{176}{last factor}{$(x-\varrho_n)$}{$(x-\alpha_n)$}
\Mis{177}{difference product, before the last factor}{row of dots missing}{$\ldots$}
\Mis{177}{last of the $n+1$ determinants}{$p_x$}{$p_n$}
\Mis{179}{(I), third equation}{$a_2s_3$}{$a_2s_1$}
\Mis{179}{}{\foreignlanguage{ngerman}{Gebrauch machen Sie}}{\foreignlanguage{ngerman}{Gebrauch machen. Sie}}
\Mis{180}{}{\foreignlanguage{ngerman}{Poduct}}{\foreignlanguage{ngerman}{Product}}
\Mis{181}{index of the first resultant}{$\kappa_2$}{$\beta_2$}
\Mis{182}{(II), second row, last column but one}{$\beta_1$}{$\beta_2$}
\Mis{183}{lower limit}{$k=n$}{$k=n+1$}
\Mis{184}{}{$\nu$}{$\bar\nu$}
\Mis{185}{second expression for the resultant}{without a sign factor}{factor $(-1)^{mn}$ before the sum}
\Mis{185}{degree and weight}{$a_m$; $2(m-1)$}{$a_n$; $2(n-1)$}
\Mis{186}{weight}{$m(m-1)$}{$n(n-1)$}
\Mis{187}{$P$, last line but one}{$({}_{n-2}-\alpha_n)$}{$(\alpha_{n-2}-\alpha_n)$}
\Mis{187}{the determinant for $P$}{without a sign factor}{factor $(-1)^{\frac{n(n-1)}2}$}
\Mis{187}{}{Nr.~168}{Nr.~167}
\Mis{189}{}{$(n-1)^{\mathrm{te}}$}{$(n-2)^{\mathrm{te}}$}
\Mis{189}{$T$, third row}{$a_3$}{$a_2$}
\Mis{190}{upper block, last row}{$a_{n-2}$}{$2a_{n-2}$}
\Mis{190}{lower block, second row}{$2a_1$}{$2a_2$}
\Mis{191}{first factor $x-t_2$}{$x-t_2$}{$x-t_1$}
\Mis{191}{}{Nr.~167}{Nr.~173}
\Mis{191}{expansion of Cayley's expression (also p.~192)}{$n$}{$n-1$}
\Mis{192}{}{\foreignlanguage{ngerman}{der ersten bis $n^{\mathrm{ten}}$ Potenz}}{\foreignlanguage{ngerman}{der $(n-1)^{\mathrm{ten}}$ bis $0^{\mathrm{ten}}$ Potenz}}
\Mis{194}{constant term of $F(y)$}{$c_n$}{$c_{n(n-1)}$}
\Mis{194}{}{$R_{f,f_1}$}{$R_{f_1,f}$}
\Mis{195}{fourth line}{$3a$}{$3a_3$}
\Mis{196}{}{$4a_1{}^3a_2$}{$4a_1{}^3a_3$}
\Mis{197}{}{$\varrho_3\lambda_2$}{$\varrho_2\lambda_2$}
\Mis{198}{(6)}{$-12z$}{$-11z$}
\Mis{198}{row for $x$, middle number}{$-12$}{$-11$}
\Mis{198}{third row}{$q$}{$y$}
\Mis{199}{(VI)}{$b_i$ for the coefficients themselves}{their magnitudes}
\Mis{200}{values set equal to zero}{all $x$ and $y$}{all but $x_i$ and $y_k$}
\end{multicols}\endgroup
\clearpage
\Drop{edition}{0}{Texts, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Texts, sources and credits}
\noindent Paul Gordan's lectures on the theory of invariants were edited by Georg Kerschensteiner in two volumes, \emph{Determinanten} (Leipzig: B.\,G. Teubner, 1885) and \emph{Binäre Formen} (1887). This reader contains the whole of the first volume, from the title page to p.~201. The publisher's advertisements bound in after p.~201 are left out.

\Subhead{Reading the two texts}
The \Go{list-1}{contents} give the pages of every section in both languages. The table of contents of the print, at the beginning of each text, lists all articles and leads to them. The numbers in the outer margin are the pages of the print. Each opens the same printed page in the other language, as does the name of the language at the head of a page. The number of a part, a section or an article opens the same place in the other language. References from one article to another are links as well. The number 119 stands twice in the print (\Go{de-119}{p.~124} and \Go{de-119b}{p.~125}); references lead to the first.

\Subhead{The German text}
The German text is an AI transcription of the print, made from the copy of the Göttingen State and University Library (\href{https://gdz.sub.uni-goettingen.de/id/PPN588632619}{Göttinger Digitalisierungszentrum, PPN~588632619}). Readers of this copy have corrected some formulas in ink. A \href{https://archive.org/details/drpaulgordansvo01gordgoog}{second copy} at the Internet Archive was therefore compared with it page by page, by script, and the text gives the reading of the print. Spelling, italics, bold and letter-spaced words and paragraphs follow the print. Lines and pages are set anew, and a formula that runs over the end of a printed page stands whole at the place where it begins. The \Go{misprints}{misprints of the print} are kept in the text. The figure on \Go{de-f-6}{p.~6} is redrawn. The printer's mark of the title page is not reproduced.

\Subhead{The English text}
The English text is an AI translation of the whole volume, and its running text is new. The first translation, made in October and November 2026, was accurate, but often stiff. On 24 December 2026 the running text was translated again from the German. The first translation is kept in the \href{https://github.com/KokunoYumeto/paul-gordan/tree/main/vorlesungen/translation}{repository}, with a selection of passages that shows the German, the first English and the new one side by side. The formulas are those of the German text. The notes marked *) are the author's or the editor's own. Footnotes that begin with “Translator's note” belong to the translation. The \Go{glossary}{glossary} gives the terms used, with a reference to a work in English for each.

The translator worked in whole paragraphs and had this glossary. The main points of its instructions, which stand in full in the same place of the repository, were these. Every sentence is translated in full; nothing is left out and nothing is added. The formulas are copied, and a mistake of the original is translated as it stands and reported. People read such a book for the person who wrote it, so the English lets that person speak as they would today: with the same temper and the same pace, in words that people use now, neither old-fashioned nor slangy. The author's images stay. The English is exactly as formal as the author meant to sound. What the author stresses stays stressed, and a short sentence stays short. The terms follow the glossary, and negations, conditions and words such as “at most” or “only” keep their exact force.

Four readers then compared all of the new English with the German, sentence by sentence. Twenty-eight mistakes had been put into their copies on purpose; they found 27 of them. What they reported was checked and corrected.

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent OpenAI models in ChatGPT and Codex (reasoning effort ultra) transcribed the front matter and pp.~1–14 and made their first translation. Anthropic Claude Sonnet~5 (max) transcribed pp.~15–201, and OpenAI GPT-6.2 Sol (max) made their first translation. The new English of the running text, preface included, is by GPT-6.2 Sol (max); no.~8 and the headings are by Anthropic Claude Opus~5.6 (max), and the title page and the dedication keep the first translation. The four readers of the new English were Claude Opus~5.6 (high). Anthropic Claude Opus~5.5 (max) assembled the volume and made the first checks. Claude Opus~5.6 (max) read the whole German text against the print, corrected it, checked the formulas of the two languages against each other by script, compiled the glossary, the notation and the list of misprints, entered the corrections of the readers, and prepared this reader.\par\smallskip
\noindent The lectures of Paul Gordan (1837–1912) and the work of their editor Georg Kerschensteiner (1854–1932) are in the public domain. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The source files are also in the \href{https://github.com/KokunoYumeto/paul-gordan}{project's repository}.\par\endgroup

\end{document}